\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[american]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=14cm,vmargin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage[prevent-all]{widows-and-orphans}
\usepackage{needspace,etoolbox}
\pretocmd{\part}{\needspace{14\baselineskip}}{}{}
\pretocmd{\section}{\needspace{8\baselineskip}}{}{}
\pretocmd{\subsubsection}{\needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\needspace{7\baselineskip}}{}{}
\BeforeBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\usepackage{booktabs,array,graphicx,tikz}
\usepackage[section]{placeins}

\usepackage[hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={How the expansion of space shapes order-invariant and Gibbs measures on sprinkled causal sets},pdfauthor={Benoit Vignali},pdflang={en-US},pdfsubject={MSC2020: 60C05, 06A07, 60G55, 60K35, 83F05},pdfkeywords={causal sets, order-invariant measures, linear extensions, Poisson sprinkling, cosmological horizons, Gibbs measures, random partial orders, formal verification}}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\vol}{vol}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\up}[1]{{\uparrow}#1}
\newcommand{\down}[1]{{\downarrow}#1}

\title{How the expansion of space shapes\\ order-invariant and Gibbs measures\\ on sprinkled causal sets}
\author{Benoit Vignali\\ Independent researcher, France\\
  ORCID: \href{https://orcid.org/0009-0007-3541-4077}{0009-0007-3541-4077}\\
  \href{mailto:b.vignali.research@gmail.com}{\texttt{b.vignali.research@gmail.com}}}
\date{December 29, 2026 (version 1.1)\\ \href{https://doi.org/10.5281/zenodo.25733559}{doi:10.5281/zenodo.25733559}}
\newcommand{\blur}{\mathfrak b}
\newcommand{\tabstyle}{\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.12}}
\newcommand{\tabgroup}[2]{\multicolumn{#1}{@{}l}{\emph{#2}}\\}
\newcommand{\tabnotes}[1]{\par\vspace{5pt}\begin{minipage}{\linewidth}\footnotesize #1\end{minipage}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newenvironment{recalled}[1]{\par\medskip\noindent\textbf{#1.}\ \itshape\ignorespaces}{\par\medskip}
\usepackage{longtable}

\makeatletter
\renewcommand*\l@part[2]{\addvspace{5pt}\noindent{\bfseries\@dottedtocline{0}{0pt}{1.8em}{#1}{#2}}}
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Scatter events as a Poisson process in a given expanding universe with flat infinite space, each with finitely many predecessors. The events and their causal order, a sprinkled causal set, are then fixed: in what order, or at what times, can they be born if causality is respected and no order that it allows is preferred? If the spacetime volume $V$ elapsed per unit of comoving space tends to infinity, they can be born in parallel, with no first event. This is a homogeneous Gibbs birth: random positive times of finite mean rate, translation-invariant jointly with the events, that, given the events and the times outside any finite set, are uniform among the values causality allows (a Gibbs measure). Birth one at a time is harder. It means an order-invariant measure (Brightwell and \L{}uczak): a random infinite list, which may omit events, closed under predecessors, in which, for every $k$, given the set of the first $k$ events, its causal orders are equally likely. Let $t$ run from $0$ to $\infty$, and let $a$ be the scale factor. If $\dot a$ is bounded at late times, as for static space, radiation and matter, there is almost surely no such list; with an event horizon and unbounded $V$ there is one. If $t\dot a/a=1+O(1/\log t)$, there is one if and only if the integral of $t/a^2$ converges at infinity or, equivalently, if a squared comoving length that we call the birth blur is finite. For $a=t(\log(e+t))^p$ this means $p>1/2$; a horizon requires $p>1$. For all expansions with $t\dot a/a=1+O(1/\log t)$, the birth blur also decides uniqueness in parallel: at each constant rate, homogeneous Gibbs births have one law if it is infinite, uncountably many if finite. If it is finite and there is no horizon, the births of a list can have any prescribed limiting distribution in space. For static space, radiation and matter, births in parallel at rate one on ever larger flat tori converge locally, in total variation, to the homogeneous Gibbs birth of rate one, which asymptotically follows $V$. An inequality and a proof scheme are from the companion article \emph{Who is born first?}
\end{abstract}

\noindent{\small\emph{2020 Mathematics Subject Classification.} Primary 60C05; Secondary 06A07, 60G55, 60K35, 83F05.
\emph{Version history.} Version 1.0 (December 29, 2026) had the title \emph{How can an infinite universe be born?} The results and proofs are the same.\par}
\clearpage
\section*{Foreword}
\addcontentsline{toc}{section}{Foreword}

A universe is given: space is infinite and flat, the scale factor $a(t)$ depends on time, and events are scattered at random, one on average per unit of spacetime volume, each with finitely many others in its past. Causality says which events precede which. In what order, or at what times, can they be born, if causality is respected and no order that it allows is preferred? For finitely many events one chooses an admissible order uniformly at random. For infinitely many events there is in general no such uniform choice, and we study what can take its place. There are two ways.

\emph{One event at a time.} There is a first event, then a second one, and so on, each born after all the events in its past; some events may never be born. Whatever set the first $k$ events form, all its causal orders are equally likely.

\emph{In parallel.} Every event has its own positive birth time; given the times outside a finite set, those inside are uniform among the times that causality allows.

\emph{The answer.} If the spacetime volume elapsed per unit of comoving space grows without bound, an infinite universe can always be born in parallel, with no preferred place and no first event. It can be born one event at a time only if it expands fast enough. Let $t$ run from $0$ to $\infty$. The statements about births one at a time hold for almost every sprinkling, that is, with probability one.
\begin{itemize}\setlength\itemsep{0pt}
\item If $\dot a$ is bounded at late times, as in static space or with radiation or matter, no birth one event at a time exists (Theorem~\ref{thm:nobirth}). If there is an event horizon, so that light can cover only a finite comoving distance in the whole future, and the volume grows without bound, one exists (Theorem~\ref{thm:threshold}(2)).
\item In between, for nearly linear expansions, $t\dot a/a=1+O(1/\log t)$, one exists if and only if $\int^\infty t\,a^{-2}\dd t<\infty$ or, equivalently, if a number that we call the \emph{birth blur} is finite (Theorem~\ref{thm:threshold}(1) and~\eqref{eq:intro-tdta}). For $a=t(\log t)^p$ at late times this means $p>\frac12$, whereas a horizon requires $p>1$. Without a horizon the births can then have any limiting distribution over space (Theorem~\ref{thm:distribution}).
\item If the birth blur is infinite, there is exactly one birth in parallel at each constant rate whose law is the same everywhere in space, for these expansions and also for static space, radiation and matter. If it is finite, for nearly linear expansions, there are uncountably many (Theorem~\ref{thm:parallel}).
\item For static space, radiation and matter, births on larger and larger flat tori, which are finite universes, look locally like a birth in parallel that follows the elapsed volume. In de Sitter space from an initial time no birth with the same law everywhere follows it (Theorem~\ref{thm:tori}).
\end{itemize}

\emph{Why it matters.} In models of growing causal sets events are born one at a time, in an order that is meant to carry no information~\cite{RideoutSorkin}. Whether scattered events can be born in this way was asked by Brightwell and \L{}uczak for a quadrant of the plane~\cite[Section~11, Problem~3]{BLfixed}, where they cannot~\cite[Theorem~B]{VignaliA}. In an expanding universe the expansion decides, and there is another way. For a probabilist, births in parallel are Gibbs measures whose only interaction is a random partial order, and the threshold for the uniqueness of the homogeneous ones is found exactly in a large class.

\emph{What is not claimed.} The spacetime is given, and nothing here creates it. The rank of an event in an order of births is not a physical time.

\clearpage
\setcounter{tocdepth}{1}
{\makeatletter\def\@pnumwidth{2.2em}\makeatother\small\tableofcontents}
\clearpage
\part{The question and the tools}\label{part:tools}
\section{Introduction: two ways to be born}\label{sec:intro}

\subsection{Events without a preferred order}\label{subsec:setting}
We consider the spatially flat universe
\begin{equation}\label{eq:frw}
-\dd t^2+a(t)^2\,\abs{\dd x}^2,\qquad x\in\R^d,\ d\ge 1,
\end{equation}
with $a>0$ locally Lipschitz, \label{ix:dbar}and put $\bar d=d+1$. \label{ix:com}The variable $x$ is the \emph{comoving} position: an observer at rest keeps the same $x$. \label{ix:eta}Conformal time $\eta$ is defined by $\dd\eta=\dd t/a$ and runs over an interval $(\eta_-,\eta_+)$. In the coordinates $(\eta,x)$ light travels at unit speed. \label{ix:hor}A \emph{cosmological event horizon}, in short a horizon, is present when $\eta_+<\infty$: two comoving observers can then lose contact forever (drawn in Figure~\ref{fig:light}, page~\pageref{fig:light}).

\label{ix:spr}To \emph{sprinkle} this spacetime is to take a Poisson process $X$ on it whose intensity is the spacetime volume. This is the standard way to obtain a causal set, a discrete partial order proposed as the microscopic structure of spacetime~\cite{BLMS}, that resembles a given universe. The points of $X$ are the \emph{events}, and an event $y$ precedes $z$ if a signal from $y$ can reach $z$. A realization of $X$, and with it the causal order, is then given. What we shall draw at random, among the possibilities that this order allows, is the order of the births or their times. (In phrases such as ``an event of small probability'' the word has its usual meaning.) We assume throughout that causal pasts have finite volume. Then almost surely every event has finitely many predecessors. This excludes, for example, a spatially flat de Sitter space extended without a beginning, where every event has infinitely many predecessors and no list can begin. Fix a height $\eta$ and a point at a later conformal time $\eta'$: at every time before $\eta$ its past contains a ball of radius $\eta'-\eta$. As this past has finite volume, the integral
\[
V(\eta)=\int_{\eta_-}^{\eta}a^{\bar d}\dd\eta',
\]
\label{ix:V}the spacetime volume elapsed per unit of comoving space, is finite. One length governs our results:
\begin{equation}\label{eq:ell}
\ell=\frac{V}{a^{\bar d}}=\Bigl(\frac{\dd\log V}{\dd\eta}\Bigr)^{-1},
\end{equation}
\label{ix:ell}the comoving distance traveled by light while $\log V$ increases by one, to first order. Write $v=\log V$, so that $\dd\eta=\ell\dd v$. We use $v$, \label{ix:level}the \emph{level}, as a clock.

\emph{A family to keep in mind.} For $p\ge0$ let
\begin{equation}\label{eq:family}
a(t)=t\,(\log(e+t))^p,\qquad t>0 .
\end{equation}
Here $\ell$ is of order $v^{-p}$ at late times, and there is a horizon if and only if $p>1$. For $p=0$ the expansion is linear. Static space, $a=1$, is slower, and so are radiation and matter; \label{ix:words}these words always mean $a=t^{1/2}$ and $a=t^{2/3}$ in $3+1$ dimensions, unless another dimension is named. The powers $a=t^s$ with $s>1$, and de Sitter space from an initial time, $a=e^t$ for $t>0$, are faster, and have a horizon.

\subsection{One event at a time: a threshold for the expansion}\label{subsec:intro-one}
\begin{definition}\label{def:history}
Let $P$ be a countably infinite partially ordered set in which every element has finitely many predecessors. An \label{ix:oim}\emph{order-invariant measure} on $P$ is the law of a random sequence $x_1,x_2,\dots$ of distinct elements of $P$ such that, for every $k$,
\begin{enumerate}
\item \label{ix:Xi}the set $\Xi_k=\{x_1,\dots,x_k\}$ contains every predecessor of each of its elements;
\item conditionally on the set $\Xi_k$, the order $(x_1,\dots,x_k)$ is uniform among the orders of $\Xi_k$ compatible with that of $P$.
\end{enumerate}
We say that $x$ \emph{is born} if $x=x_i$ for some $i$. The measure is \label{ix:faith}\emph{faithful} if almost surely every element of $P$ is born, and \label{ix:ext}\emph{extremal} if it is not a nontrivial mixture of two others.
\end{definition}
The notion is due to Brightwell and \L{}uczak~\cite{BLgeneral,BLfixed}; Vershik calls such measures \emph{central}~\cite{VershikGroups,VershikChains}. We call $x_1,x_2,\dots$ a \label{ix:list}\emph{list} of births, and we say that $X$ \emph{has a list}, or can be born one event at a time, if it carries an order-invariant measure. A list may leave some events out forever; it is almost surely an enumeration of $X$ exactly when the measure is faithful. This use of the word is that of~\cite{BLfixed} and has nothing to do with the faithful embeddings of causal set theory. The uniformity in~(2) is the whole point. Without it, every countably infinite order with finite pasts can be enumerated compatibly with causality.

A finite set $D$ of events that contains the predecessors of its elements (a finite \emph{down-set}) has a uniform random order compatible with causality; this is a \label{ix:ule}\emph{uniform linear extension} of $D$. In an infinite homogeneous space there are infinitely many candidates for the first event, and no uniform choice among them. One would like to pass to the limit from finite sets, but the first event may escape to infinity.

\begin{maintheorem}[Slow expansion: no list]\label{thm:nobirth}
Let $t$ range over $(0,\infty)$ and suppose that $\dot a$ is essentially bounded on $[t_1,\infty)$ for some $t_1$. Then almost surely the sprinkling $X$ carries no order-invariant measure, faithful or not. More precisely, almost surely, for every bounded region $B\subset\R^d$, the probability that the first element of a uniform linear extension of $D$ has its position in $B$ tends to zero as $\abs D\to\infty$, uniformly over the finite sets $D\subset X$ that contain their causal pasts.
\end{maintheorem}

\emph{The simplest case} is static space. An event of age $t$ has on average of the order of $t^{\bar d}$ predecessors. A set of $K$ events that contains their pasts can only use events with fewer than $K$ predecessors, and over a unit of space there are on average only about $K^{1/\bar d}$ of these, far fewer than $K$. If the first birth could be kept near one place, the same would be possible, by homogeneity, near a positive proportion of all other places, each time with $K$ events; but space does not contain so many (Section~\ref{sec:nohistory}). These sets of $K$ events may overlap, but this does not help. When a set is enlarged, its size times the probability that a given event comes first does not decrease (Lemma~\ref{lem:contraction}). So each of these places would account for a number of events of order $K$ in the union of the sets, and as the first event lies at only one place, these numbers add up. With $M$ disjoint places in a region of volume of order $M$, for large $M$, the union would contain at least of order $MK$ events, while on average only about $MK^{1/\bar d}$ are available there. This is the contradiction. In $3+1$ dimensions the first of $N$ events can be localized in advance, on average, only up to a distance of order $N^{1/4}$ in static space, $N^{1/8}$ with radiation and $N^{1/12}$ with matter (Corollary~\ref{cor:powers}).

\emph{What may surprise.} The obstacle is not at the beginning. A uniform order of a very large finite set that contains its pasts does have a first event; as the set grows, the probability that it lies in a given bounded region tends to zero. What forbids a list is the far future.

\emph{What the theorem does not say.} It does not say that such a universe cannot be born: if causal futures have infinite volume, in particular if $V\to\infty$, it can, in parallel (Theorem~\ref{thm:parallel}). Nor is a bounded $\dot a$ necessary for its conclusion, as the next theorem shows.

\begin{definition}\label{def:blur}
For levels $v\le w$, \label{ix:blur}the \emph{birth blur} between them is
\[
\blur(v,w)=\int_v^w\ell(u)^2\dd u .
\]
If $V\to\infty$, the birth blur of the expansion is $\blur=\blur(0,\infty)$, where $V=1$ is our reference level.
\end{definition}
It is a squared comoving length, and $\sqrt\blur$ \label{ix:width}is the \emph{width} of the blur. If it is finite, the heat kernel at the time $\blur$, for the equation $\partial_sG=\Delta G$, has covariance $2\blur I$, hence standard deviation $\sqrt{2\blur}$ in each direction. The integral $\int\ell\dd v$ is the comoving distance that light travels, and it converges when there is a horizon; the birth blur integrates the square. In the proofs it is the total time for which a heat equation runs; Theorem~\ref{thm:order} gives it a meaning in terms of births. The reference level $V=1$ means one event, on average, per unit of comoving volume, and depends on the comoving unit of length: if all comoving lengths are multiplied by $\lambda$, the birth blur becomes $\lambda^2\blur(d\log\lambda,\infty)$. Whether it is finite does not depend on this choice.

The next theorem needs some regularity. In cosmic time the condition is simple: $t$ is unbounded above and $t\dot a/a=1+O(1/\log t)$. This says more than linear growth up to powers of the logarithm: the derivative is controlled as well. The ratio $a/t$ may still tend to zero or to infinity. The proofs use the following equivalent form (Lemma~\ref{lem:regular-a}).

\begin{definition}\label{def:regular}
The expansion is \label{ix:nl}\emph{nearly linear at late times} if $V\to\infty$ as $\eta\to\eta_+$ and if, for some constant $C$, $\abs{\dd\log\ell/\dd v}\le C/v$ for almost every large $v$. It belongs to the \emph{class} \label{ix:R}\textup{(R)} if it is nearly linear at late times and $\ell$ is bounded, at all times. In this case $\ell_0$ denotes a bound of $\ell$.
\end{definition}
All expansions~\eqref{eq:family} belong to the class \textup{(R)}. Static space, radiation and matter are not nearly linear, and for them Theorem~\ref{thm:nobirth} answers; the powers $a=t^s$ with $s>1$ are not either, and for them part~(2) of the next theorem does. Figure~\ref{fig:blur} compares the birth blur with the reach of light.

\begin{figure}[t]
\centering
\includegraphics{figures/light_and_blur}
\caption{The birth blur can stay bounded although light travels as far as one likes. For $\ell(v)=(1+v)^{-p}$, each panel goes down from the levels $15$, $80$ and $255$ to the level $0$. Orange: the comoving distance that light travels, $\int\ell\dd v$. Green: the scale $\sqrt{2\blur}$ of the birth blur over the same levels, cut off at the reach of light; it is a scale, not a region that contains the births. For $p=\frac34$ light reaches $4$, $8$ and $12$, and farther from every later level, while the green bands end at $1.73$, $1.89$ and $1.94$, and the limit is $2$. Below: a list needs $p>\frac12$ and a horizon $p>1$; the triangles mark the three panels. The integrals are computed exactly and rounded, and the enlargement has the same levels. For $a=t(\log t)^p$ at late times $\ell$ has this order of magnitude. The levels are placed on the scale $(1+v)^{1/4}$.}
\label{fig:blur}
\end{figure}

\begin{maintheorem}[The threshold]\label{thm:threshold}
\leavevmode
\begin{enumerate}
\item Suppose that the expansion is nearly linear at late times. Then almost surely $X$ carries an order-invariant measure if and only if $\blur<\infty$, and in that case it carries a faithful one.
\item Suppose that $\eta_+<\infty$ and $V\to\infty$. Then almost surely $X$ carries a faithful order-invariant measure.
\end{enumerate}
\end{maintheorem}
If $t$ ranges over $(0,\infty)$ and the expansion is nearly linear at late times, then
\begin{equation}\label{eq:intro-tdta}
\blur<\infty\iff\int^\infty\frac{t\,\dd t}{a(t)^2}<\infty\iff\int^\infty\frac{\dd t}{a\,\dot a}<\infty
\end{equation}
(Proposition~\ref{prop:tdta}). Up to bounded factors $t/a(t)$ is the comoving distance that light has traveled since the time $t/2$. One adds its square each time the age is multiplied by $e$.

The statements of Theorems~\ref{thm:nobirth} and~\ref{thm:threshold}, with the hypotheses given here, have been verified in Lean~4~\cite{LEAN}, by variants of the proofs given here. The translation of the hypothesis of Theorem~\ref{thm:threshold}(1) into cosmic time (Lemma~\ref{lem:regular-a}), the equivalences~\eqref{eq:intro-tdta} and the other main theorems have not been formalized.

\emph{The simplest case} is the family~\eqref{eq:family}. With $y=\log t$ the first integral behaves like $\int^\infty y^{-2p}\dd y$, so there is a list if and only if $p>\frac12$.

\emph{What may surprise.} The threshold is neither a horizon nor acceleration. For $\frac12<p\le1$ there is a list although any two comoving observers can exchange signals forever. The expansion $a=2t-\log(1+t)$ accelerates forever and has no list, by Theorem~\ref{thm:nobirth}; others have one although phases of acceleration and deceleration alternate forever (Section~\ref{subsec:implications}).

\emph{What the theorem does not say.} Part~(1) fails without a hypothesis of regularity: brief contractions can make $\blur$ infinite although there is a horizon, and hence a list (Section~\ref{subsec:contractions}). A horizon, with $V\to\infty$, is sufficient and not necessary. If $V$ stays bounded, there is never a list (Corollary~\ref{cor:bounded}). To find a condition that is necessary and sufficient for every expansion is an open problem (Section~\ref{subsec:open}).

For a universe driven by a scalar field with an exponential potential the threshold is a number: in a given dimension only the exponent $\lambda$ of the potential counts, and not the other fluids that are allowed. In the statement the pressure of the $i$-th fluid is $w_i$ times its density.
\begin{recalled}{Proposition~\ref{prop:slope}}
Let $d\ge2$ and $8\pi G=1$. Consider a spatially flat universe with a canonical scalar field $\phi$ of potential $U_0e^{-\lambda\phi}$, $U_0>0$, $\lambda\ge0$, and finitely many fluids without interaction, of constant equations of state $w_i\in(-1+\frac2d,1]$ and nonnegative densities. Suppose that it is expanding at one time, that $t$ ranges over $(0,\infty)$ and that causal pasts have finite volume. Then almost surely $X$ carries an order-invariant measure if and only if $\lambda<2/\sqrt{d-1}$.
\end{recalled}
For $d=3$ the threshold is $\sqrt2$, and radiation and matter are allowed. The simplest case is $\lambda=0$, which contains a cosmological constant: there is a list. In this family a list exists exactly when there is a horizon, so exact exponentials do not visit the interval between the two conditions that~\eqref{eq:family} shows. The proposition is a statement about a model that is supposed to hold forever. It is not a prediction about our universe, which need not be born in this way.

\begin{maintheorem}[Every distribution of births]\label{thm:distribution}
Suppose that the expansion is nearly linear at late times, that $\blur<\infty$, and that there is no event horizon. Almost surely the following holds. For every probability measure $\beta$ on $\R^d$, $X$ carries a faithful extremal order-invariant measure under which
\[
\frac1k\sum_{i\le k}\delta_{q_i}\ \longrightarrow\ \beta\qquad\text{weakly, almost surely},
\]
where $q_i\in\R^d$ \label{ix:q}is the comoving position of the $i$-th birth. Different $\beta$ give mutually singular measures. Conversely, every order-invariant measure of $X$ is faithful, and under it the positions of the births have almost surely a limiting distribution, which is a probability measure on $\R^d$ and is not random if the measure is extremal.
\end{maintheorem}

\emph{The simplest case} is a point mass, $\beta=\delta_z$, for example with $p=\frac34$ in~\eqref{eq:family}. All but a vanishing proportion of the births crowd towards one position $z$, which may be any point of space, and yet every event of the universe is born.

\emph{What may surprise.} The distribution $\beta$ is prescribed infinitely late, and it is still felt by the first births. This is possible because the total amount of spreading, $\blur$, is finite. Infinite space thus has not one birth of this kind but at least one for each $\beta$.

\emph{What the theorem does not say.} It does not say that $\beta$ determines the measure. The measure that we construct is the only one that satisfies a stronger condition: its first $k$ births fill a certain region determined by $\beta$, up to $o(k)$ events on average (Theorem~\ref{thm:every-beginning}(2), and Proposition~\ref{cor:pure} in the class \textup{(R)}). Whether two extremal measures can share the same $\beta$ is open (Section~\ref{subsec:open}). With a horizon and $V\to\infty$ every list still has a limiting distribution, and Proposition~\ref{prop:horizon-profile} says which ones occur; there are again uncountably many extremal measures (Corollary~\ref{cor:many-lists}).

Two facts hold for every expansion with finite causal pasts. Almost surely, if $X$ has a list, it has one in which every event is born (Theorem~\ref{thm:faithful}), and it has infinitely many extremal ones (Proposition~\ref{prop:neveralone}). In infinite space a list is never the only one, and none can be selected in a translation-invariant way (Corollary~\ref{cor:nochoice}).

\subsection{In parallel: a birth without a first event, sometimes unique}\label{subsec:intro-parallel}
Below the threshold no enumeration is free of a preferred order. One can give up the enumeration instead: give each event a birth \emph{time} and not a rank. We say that $X$ is then born \emph{in parallel}.
\begin{definition}\label{def:gibbs}
\leavevmode
\begin{enumerate}
\item \label{ix:gb}A \emph{Gibbs birth} of $X$ assigns to its events \label{ix:T}random finite times $T_x>0$, increasing along the causal order, such that for each finite $F\subset X$, conditionally on $X$ and on the times outside $F$, the times in $F$ are uniform on the set of values allowed by the order. This set must have finite volume. A Gibbs birth of any other countable ordered set $P$ with finite pasts is defined in the same way, with $P$ in place of $X$.
\item \label{ix:hom}It is \emph{homogeneous} if the joint law of $X$ and $T$ is invariant under spatial translations and if the expected number of births before time $s$ per unit of comoving volume is finite for every $s$.
\item If $V\to\infty$, \label{ix:rate}it has \emph{rate} $c$ if, almost surely, for every $s>0$ the number of births before time $s$ in a large ball, divided by its comoving volume, tends to $cs$ as the ball grows.
\end{enumerate}
\end{definition}
In other words, a Gibbs birth is a Gibbs measure on the order-preserving assignments of birth times. An order with a maximal element has none: given the other times, the time of this element would be uniform on a half-line. A rate is a constant and not a mean: a homogeneous Gibbs birth \label{ix:Gam}may have a random rate $\Gamma$ (Theorem~\ref{thm:rate}), and it has rate $c$ if $\Gamma=c$ almost surely. If $V$ is bounded, the density of the births before time $s$ cannot exceed $\sup V$, and we do not speak of a rate.

The two kinds of birth are related. If only finitely many events are born before each time, a Gibbs birth is a list, drawn from a faithful order-invariant measure, whose births occur at the points of an independent Poisson process of constant rate, or a mixture of such births (Proposition~\ref{prop:clock}). A homogeneous birth in infinite space is never of this kind.

Uniqueness holds beyond the expansions that are nearly linear at late times.
\begin{definition}\label{def:classW}
\label{ix:W}The expansion belongs to the \emph{class} (W) if $V\to\infty$, causal pasts have finite volume, and for some $v_*$ and $C_0$
\begin{enumerate}
\item[(W1)] $\abs{\dd\log\ell/\dd v}\le C_0$ for almost every $v\ge v_*$;
\item[(W2)] for every $\delta>0$ there is $C_\delta$ with $\ell(v)\le C_\delta e^{\delta v'}\ell(v')$ whenever $v_*\le v\le v'$.
\end{enumerate}
\end{definition}
By the second condition $\ell$ may decrease from its value at any level, but more slowly than every power of the volume reached. Nothing is assumed at early times, except that pasts are finite. The class contains all expansions that are nearly linear at late times and the powers $a=t^s$ with $-1/d<s\le1$, hence static space, radiation and matter (Lemma~\ref{lem:W-examples}). It does not contain $a=t^s$ with $s>1$, nor de Sitter space.

\needspace{6\baselineskip}
\begin{maintheorem}[Birth in parallel]\label{thm:parallel}
Let causal pasts have finite volume. Then $X$ has a homogeneous Gibbs birth if and only if causal futures have infinite volume, which is always so if $V\to\infty$.
\begin{enumerate}
\item Let the expansion belong to the class \textup{(W)}, in which $V\to\infty$, and let $\blur=\infty$. For every constant $c>0$ there is one and only one law of a homogeneous Gibbs birth of rate $c$. Every homogeneous Gibbs birth is a mixture of these: it is obtained from the one of rate $1$ by dividing all times by an independent positive random variable of finite mean, and each such variable is allowed.
\item Let the expansion be nearly linear at late times with $\blur<\infty$, or let $\eta_+<\infty$ and $V\to\infty$. For every constant $c>0$ there is an uncountable family of laws of homogeneous Gibbs births of rate $c$, ergodic under translations and pairwise mutually singular. More generally, if $V\to\infty$ and $X$ carries an order-invariant measure with positive probability, then for every $c>0$ there are uncountably many such laws.
\item Let $V$ be bounded. If futures have finite volume there is no Gibbs birth, homogeneous or not. Otherwise there is one and only one law of a homogeneous Gibbs birth with $\sup_xT_x=1$, and every homogeneous Gibbs birth is obtained from it by multiplying all times by an independent positive random variable, which is arbitrary.
\end{enumerate}
Whenever a homogeneous Gibbs birth exists, there is no first event: infinitely many events are born before any positive time.
\end{maintheorem}

\emph{The simplest case} is again static space. There is exactly one homogeneous birth of rate one. Before the time $s$ there are on average $s$ births per unit of space, and for large $s$ they are, up to a small proportion, the events with $V\le s$. In the contracting universe $a=e^{-t}$, $t>0$, the volume $V$ is bounded, but futures have infinite volume. By part~(3) this universe has one homogeneous birth, up to the unit of time. It is complete after a finite time, although there are infinitely many events and none is the last.

\emph{What may surprise.} A birth with no preferred place has no beginning. Before any positive time infinitely many events are born, spread over infinite space, and none is the first, although every event has finitely many predecessors.

\emph{What the theorem does not say.} The words ``one and only one'' concern homogeneous births: of a given constant rate in part~(1), and of a given final time in part~(3). For every expansion of the class \textup{(R)} there are Gibbs births that are not homogeneous and advance in a direction of space (Theorem~\ref{thm:tilted}); they have no finite rate. Whether homogeneity is needed at a given finite rate, when $\blur=\infty$, is open. Part~(2) does not classify the homogeneous births that it finds.

Existence of a list and uniqueness in parallel are two sides of one threshold.
\begin{recalled}{Corollary~\ref{cor:equiv-W}}
In the class \textup{(W)} the following are equivalent: $\blur=\infty$; almost surely $X$ carries no order-invariant measure; for every $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate $c$.
\end{recalled}
In the family~\eqref{eq:family} all three hold for $p\le\frac12$ and none for $p>\frac12$. That a finite blur gives a list in the class (W) is Theorem~\ref{thm:list-W}. In this class a universe can thus be born one event at a time exactly when its homogeneous birth of a given rate is not unique. One implication has a direct reason. A list starts somewhere. Scatter independent sources homogeneously over space, and let each of them follow its own list, chosen by the same rule everywhere. At each stage only the first events of every list have been reached; give them times that are uniform among those that respect causality. Along a suitable sequence of larger and larger stages one obtains in the limit a homogeneous birth. With rarer and rarer sources one sees that no countable family contains the laws of all births obtained in this way (Section~\ref{subsec:lists-births}). This is the argument without a horizon; with one, Theorem~\ref{thm:horizon-parallel} gives uncountably many births directly. So the implication holds for every expansion with $V\to\infty$. The converse is proved in the class (W) only.

\subsection{From finite universes to infinite space}\label{subsec:intro-tori}
Nobody knows whether our own space is finite or infinite, and observations are compatible with both~\cite{Akrami}. How does the birth of a very large finite universe look to a local observer? Let $V\to\infty$ and \label{ix:As}let $A_s$ be the set of the events born up to time $s$. We compare this set with $\{V\le s\}$, the events of elapsed volume at most $s$. Cosmologists know the elapsed volume, for $d=3$, as four-volume or unimodular time~\cite{HenneauxTeitelboim,Unruh}; it has been used for causal sets in~\cite{AlJiddah}. For $s>0$ \label{ix:etas}let $\eta[s]$ be the conformal time at which $V=s$. The square brackets are a reminder that the argument is a volume and not a level.

\begin{definition}\label{def:follow}
\leavevmode
\begin{enumerate}
\item \label{ix:vf}Let $V\to\infty$. A homogeneous Gibbs birth of rate one is \emph{volume-following} if the expected number of elements of $A_s\triangle\{V\le s\}$ per unit of comoving volume is $o(s)$ as $s\to\infty$. A birth of rate $c$ is volume-following if it becomes so when its times are multiplied by $c$.
\item \label{ix:F}The \emph{class} \textup{(F)} consists of the expansions with $V\to\infty$ and causal pasts of finite volume for which, at late times, $\abs{\dd\log\ell/\dd v}$ is bounded and $V\ell^d$ grows faster than every power of $\log V$.
\end{enumerate}
\end{definition}
Up to a small proportion, the births of~(1) thus follow the elapsed volume. In~(2), up to a constant factor $V\ell^d$ is the mean number of events in a \phantomsection\label{ix:cell}\emph{causal cell}, the past of an event restricted to the last unit of $v$. The class \textup{(F)} contains (W) and all powers $a=t^r$, $r\ge0$ (Section~\ref{subsec:classF}). It does not contain de Sitter space, whose causal cells keep a bounded mean number of events.

\phantomsection\label{ix:XL}Let $X_L$ be the sprinkling over the flat torus of side $L$. If the expansion belongs to the class \textup{(F)}, uniform linear extensions of $\{x\in X_L:V(\eta_x)\le s\}$ converge for fixed $L$ as $s\to\infty$, almost surely, to a faithful order-invariant measure (Proposition~\ref{prop:torus-birth}). Let its births occur at the points of an independent Poisson process of rate $L^d$, and let $E^L_s(B)$ be the set of events with position in $B$ born before time $s$.

The next theorem compares two experiments on a torus of side $L$. In part~(1) we give times only to the finitely many events with $V\le\Theta$, and both $L$ and $\Theta$ tend to infinity. In part~(2) each torus is already infinite in time, with the list and the Poisson process just described, and only $L$ grows. In both we observe a bounded box at finitely many times.

\needspace{6\baselineskip}
\begin{maintheorem}[From finite to infinite space]\label{thm:tori}
Let $V\to\infty$ and let causal pasts have finite volume.
\begin{enumerate}
\item There is a volume-following homogeneous Gibbs birth of $X$ if and only if
\begin{equation}\label{eq:intro-flat}
s\,\bigl(\eta[(1+\alpha)s]-\eta[s]\bigr)^d\longrightarrow\infty\qquad(s\to\infty)\qquad\text{for every }\alpha>0 .
\end{equation}
It is then the only volume-following one of its rate. Assume~\eqref{eq:intro-flat}, and give the events of $X_L$ with $V\le\Theta$ random times that are uniform among the assignments of times in $[0,\Theta]$ that respect the causal order. As $L,\Theta\to\infty$, in any manner, the joint law of the sprinkling over a bounded box $B$ and of the sets of births over $B$ before $s_1,\dots,s_k$ converges in total variation to that of the corresponding objects for the volume-following birth of rate one.
\item Let the expansion belong to the class \textup{(F)}. Then there is a volume-following birth of rate one. Let $E_s(B)$ be the set of its births over $B$ before time $s$. For every bounded box $B$ and all $s_1,\dots,s_k$, the joint law of the sprinkling over $B$ and of $E^L_{s_1}(B),\dots,E^L_{s_k}(B)$ converges in total variation, as $L\to\infty$, to that of the corresponding objects for $X$. Proposition~\ref{prop:epsL} bounds the distance explicitly; for $a=t^r$, $r\ge0$, from $t=0$, it is $O(L^{-c})$ for some $c>0$, for fixed $B$ and $s_1,\dots,s_k$.
\item If $V\le Ca^d$ at late times, for example in de Sitter space from an initial time, no homogeneous Gibbs birth is volume-following.
\end{enumerate}
\end{maintheorem}
Condition~\eqref{eq:intro-flat} concerns the events with $V\le s$ over a cube whose side light crosses while the volume grows from $s$ to $(1+\alpha)s$: their mean number must tend to infinity. If $V$ is bounded and causal futures have infinite volume, uniform labels on large tori converge as well, with an explicit bound (Proposition~\ref{thm:tori-bounded}).

\emph{The simplest case} is static space, where $\eta=V$ and the left side of~\eqref{eq:intro-flat} is $\alpha^ds^{\bar d}$. To an observer of a bounded region at finitely many times, the birth of a large finite static universe looks almost like that of infinite static space. The finite universe has a first event, but it is typically far away.

\emph{What may surprise.} The volume is not always the clock of a birth. De Sitter space from an initial time can be born in both ways, by Theorems~\ref{thm:threshold}(2) and~\ref{thm:parallel}(2), but none of its homogeneous births follows the elapsed volume. For $a=t^r$ with $r>1$ there are uncountably many homogeneous births at each rate, and exactly one of them is volume-following. An accelerated expansion can have such a birth, but not one whose rate $\dot a/a$ stays bounded away from zero, as in de Sitter space: $a=\exp(t^p)$ from an initial time has one for $0<p<1$ and none for $p=1$ (Lemma~\ref{lem:F-examples} and Theorem~\ref{thm:criterion}).

\emph{What the theorem does not say.} The volume-following birth is the only one of its kind at its rate, not the only birth: if $X$ has a list there are uncountably many others. The convergence is local, for a bounded box and finitely many times. We do not know whether the births of large tori have a local limit when there is no volume-following birth (Section~\ref{subsec:open}).

\emph{One universe, two births.} Take $p=\frac34$ in~\eqref{eq:family}. There is no horizon. Almost every sprinkling has a list with every event in it, hence a first event. The same sprinkling also has a homogeneous birth in parallel, which follows the volume and has no first event. These are two laws on the same causal set, not two epochs of its evolution. Figure~\ref{fig:two} shows both for one sprinkling of an expansion with the same behavior at late times, and Table~\ref{tab:who} collects the cases.

\begin{figure}[t]
\centering
\includegraphics{figures/two_births}
\caption{One sprinkling born in two ways: around a place, one event after another, or everywhere at once. Dots are its events in dimension $1+1$, at their comoving position $x$ and at the volume $V$ elapsed before them. Both draws are made on finite sets (Section~\ref{subsec:drawn}), for $\ell=(1+\log V)^{-3/4}$ from $V=1$ on, where $\blur$ is finite and there is no horizon. Color and shape give the stage of birth. Left: the first $k$ births of a list; the curves bound the regions that these births fill to leading order as $k\to\infty$ (Theorem~\ref{thm:profile}). Right: the births before time $s$ of the volume-following birth of rate one; to leading order they are the events below the line $V=s$ (Theorem~\ref{thm:criterion}). Births are random, so some fall outside their region and some events inside it are still missing; their number is $o(k)$ on the left and, on average per unit of space, $o(s)$ on the right.}
\label{fig:two}
\end{figure}

\begin{table}[tbp]
\centering\tabstyle
\caption{How many lists, in infinite space and on a torus, and how many homogeneous Gibbs births each kind of expansion has.}
\label{tab:who}
\begin{tabular}{@{}L{136pt}lllll@{}}
\toprule
 & Event & \multicolumn{2}{l}{Lists} & \multicolumn{2}{l@{}}{Gibbs births}\\
\cmidrule(r){3-4}\cmidrule{5-6}
Kind of expansion & horizon & in $\R^d$ & on a torus & in all & follow $V$\\
\midrule
$V$ bounded, futures of finite volume & either & none & one$^{\mathrm a}$ & none & --\\
\addlinespace
$V$ bounded, futures of infinite volume: $a=e^{-t}$ & no & none & one$^{\mathrm a}$ & one$^{\mathrm b}$ & --\\
\addlinespace
Class (W), $\blur=\infty$: static space, radiation, matter, $a=t$ & no & none & one & one & one\\
\addlinespace
Class (W), $\blur<\infty$, no horizon: $t(\log(e+t))^p$, $\frac12<p\le1$ & no & many & many & many & one\\
\addlinespace
Horizon, $V\to\infty$, \eqref{eq:intro-flat} holds: $a=t^s$, $s>1$ & yes & many & many & many & one\\
\addlinespace
Horizon, $V\to\infty$, \eqref{eq:intro-flat} fails: de Sitter space & yes & many & many & many & none\\
\bottomrule
\end{tabular}
\tabnotes{Lists are counted by their extremal order-invariant measures, almost surely, and homogeneous Gibbs births in $\R^d$ by their laws, at each given rate. ``Many'' means uncountably many. The last column counts the volume-following ones. ``Either'': with or without a horizon. $a=e^{-t}$ and de Sitter space start at an initial time. $^{\mathrm a}$~The torus then has finitely many events, and a uniform order. $^{\mathrm b}$~If $V$ is bounded there is no rate, hence the dashes; ``one'' means one law up to the unit of time, which may be random and independent of the rest. Not covered: universes without a horizon and with $V\to\infty$ outside the class (W), which have homogeneous Gibbs births of every rate (Theorem~\ref{thm:always}); Propositions~\ref{prop:unbounded} and~\ref{prop:nec} exclude lists for many of them. The counts are Theorems~\ref{thm:nobirth} to~\ref{thm:tori} and~\ref{thm:torus-W}, Proposition~\ref{thm:density} and Corollaries~\ref{cor:bounded} and~\ref{cor:many-lists}.}
\end{table}

\subsection{How far the answer reaches}\label{subsec:intro-reach}
Four further results complete the answer. Some of them are stated here in a simplified form.

\emph{The beginning.} The criterion $\blur<\infty$ looks at late times only. For a nearly linear expansion with finite blur the sprinkling itself almost surely has a list, whatever its early expansion. Now keep the late sprinkling and replace the early events. Some very uneven replacements forbid every list, and we know exactly which ones do. Think of a Brownian path that starts at a point $x$ at infinitely late times and runs towards the past, with the blur accumulated on the way as its clock. The beginning allows a list exactly when, for some $x$, such a path has few initial events in its past at every level reached late enough.
\begin{recalled}{Theorem~\ref{thm:every-beginning}, simplified}
Let the expansion be nearly linear at late times, without a horizon, and let $\blur<\infty$. Keep the sprinkling after a late date, and replace the earlier events by \phantomsection\label{ix:init}any set of \emph{initial events}, all before that date, such that every event has finitely many of them in its past. For almost every sprinkling the following holds for all such beginnings at once. The resulting ordered set carries an order-invariant measure if and only if there is a point $x\in\R^d$ with the following property. Let $W$ be a standard Brownian motion in $\R^d$, and consider for each level $j$ the point of space $x+\sqrt2\,W(\blur(j,\infty))$ at the time when $\log V=j$; here $V$, and with it $\blur(j,\infty)$, is counted from that date. Almost surely, for all large integers $j$, this point has at most $e^j$ initial events in its past.
\end{recalled}
The simplest case is the beginning of the sprinkling itself, for example a big bang. Every $x$ then has this property, and only $\blur$ matters (Proposition~\ref{thm:hombeginning}). What may surprise is that some beginnings confine a list: for some expansions with $a=t(\log t)^p$ at late times and $\frac12<p<1$, there is an initial density for which lists exist and, under each of them, all births but a vanishing proportion lie over one fixed ball (Corollary~\ref{cor:uneven}). A beginning can also forbid every list and yet leave a birth in parallel (Proposition~\ref{prop:nolist}). With a horizon and $V\to\infty$ it cannot forbid a list (Proposition~\ref{prop:horizon-beginning}). The Brownian path is a means of counting. We do not claim that births follow it.

\emph{Finite space.} In a finite universe the same number decides something else.
\begin{recalled}{Theorem~\ref{thm:torus-W}, simplified}
Let space be a flat torus and let the expansion belong to the class \textup{(W)}. If $\blur=\infty$, then almost surely $X$ carries exactly one order-invariant measure. If $\blur<\infty$, then almost surely it carries uncountably many extremal ones.
\end{recalled}
For static space there is exactly one. A finite universe with $V\to\infty$ always has a list (Corollary~\ref{cor:finite}); if $V$ is bounded, it has finitely many events, and a uniform order. So in the class (W), where infinite space has no list, finite space has exactly one, and where infinite space has some, finite space has uncountably many. With $V\to\infty$ but outside this class we count them only in some cases, for example when there is a horizon.

\emph{A length.} When it is finite, the size of the birth blur can be read from the births, up to constant factors.
\begin{recalled}{Theorem~\ref{thm:order}, second part}
Let the expansion belong to the class \textup{(R)} with $\blur<\infty$. There are constants $0<c<C$, which depend only on $d$, on the bound $\ell_0$ of $\ell$, on a constant $C_0$ with $\abs{\dd\log\ell/\dd v}\le C_0/v$ for almost every $v\ge1$, and on a positive lower bound for $\ell(1)$, such that for every $r>0$
\[
c\,\min\Bigl(1,\frac r{\sqrt\blur}\Bigr)^d\le\EE\,\sup_m m(\abs{q_1}\le r)\le C\,\min\Bigl(1,\frac r{\sqrt\blur}\Bigr)^d ,
\]
where $q_1$ is the position of the first birth, the supremum is over all order-invariant measures of $X$, and the mean is an outer expectation.
\end{recalled}
In words, $\sqrt\blur$ is the scale below which the place of the first birth cannot be fixed in advance. When $\blur$ is large, the constants of the class (R) being fixed, the first birth of the measure that Theorem~\ref{thm:profile} constructs for $\beta=\delta_z$ has, for most sprinklings, a law close to the Gaussian law around $z$ with covariance $2\blur I$, and its mean square distance to $z$, also averaged over the sprinkling, is close to $2d\,\blur$ (Theorem~\ref{thm:firstbirths} and Proposition~\ref{prop:moments}). In the family~\eqref{eq:family} the width grows like $(p-\frac12)^{-1/2}$ as $p$ decreases to $\frac12$, and beyond that value the first birth of a large finite set that contains its pasts escapes (Corollary~\ref{cor:rates}). What may surprise is that no choice of the measure does better, even one that depends on the sprinkling. This is a mean over sprinklings, for a ball fixed in advance. If the ball is chosen after the sprinkling is seen, there is no such bound (Proposition~\ref{prop:chosen-ball}).

\emph{No shortcut.} The criterion~\eqref{eq:intro-tdta} uses the whole future of the expansion, and this cannot be avoided.
\begin{recalled}{Theorems~\ref{thm:noborder} and~\ref{thm:noverdict}, simplified}
\textup{(1)} For no function $g>0$ is it true that, for all expansions of the class \textup{(R)}, $\blur<\infty$ if and only if $a\ge g$ at late times. \textup{(2)} Consider a rule that decides between $\blur<\infty$ and $\blur=\infty$ at a finite time, almost surely for every expansion of the class \textup{(R)}. Let the decision and its time depend only on the observations made so far, and let the law of the observations up to any time depend only on the expansion up to that time. The supremum of its probability of error over these expansions is at least $\frac12$.
\end{recalled}
In the family~\eqref{eq:family} there is a separating expansion, $p=\frac12$, and one exact value of $a$ at a known time gives the verdict. The theorem says that nothing of this kind survives when the family is not known in advance, even if one knows that the expansion accelerates and stays close to $t(\log t)^{1/2}$ up to small powers of $\log t$. It does not say that the question has no answer: for each expansion of the class \textup{(R)}, \eqref{eq:intro-tdta} gives it.

\subsection{The ideas of the proofs}\label{subsec:ideas}
This section can be skipped at first reading; some of its words are defined later.

\emph{One comparison, used everywhere.} Let $D$ be a finite set of events that contains its causal past, order it uniformly at random, and let the \emph{share} $r_D(x)$ of an event $x$ be $\abs D$ times the probability that $x$ comes first. When $D$ grows, $r_D(x)$ can only increase (Lemma~\ref{lem:contraction}). This follows from correlation inequalities of Shepp~\cite{Shepp} and of Chan and Pak~\cite{ChanPak}, and it holds for every finite order.

\emph{Counting by translation} (Theorem~\ref{thm:nobirth}). If first births could stay near one place, they could stay near a positive proportion of all places, and by the comparison all these places would have to share the events of one set. For slow expansions there are not enough events. For $a=t$ the two volumes that one compares grow at the same speed and the count decides nothing. One must first show that the earliest births of a large set occupy a region much thinner than the set.

\emph{A barrier that spreads like heat} (Theorems~\ref{thm:nobirth}, \ref{thm:threshold}(1) and~\ref{thm:distribution}). Follow a uniform order of a large set from its last births to its first, one unit of $\log V$ at a time. In a large region the upper boundary of the births stays, with high probability and up to a factor close to one, under a barrier $V=e^v\varphi_v(x)$, where $e^v$ is now the approximate number of births; events far away are controlled separately. In the class (R) $-\partial_v\varphi=\ell^2\Delta\varphi$ up to small corrections; for Theorem~\ref{thm:nobirth} a cruder comparison function suffices (Section~\ref{subsec:bounded}). Why a heat equation, and why the square? Give the events uniform labels that increase along the order. The volume estimates say how much room the labelings close to a given function have, and the most likely functions satisfy, for a barrier that varies slowly in space, $\partial_v\varphi+\ell^2\Delta\varphi=0$ to leading order (Section~\ref{sec:descent}). In a step of length $h$ in the level $v$ light covers a distance of about $\ell h$, while the clock of this equation advances by about $\ell^2h$. The total time for which this heat equation runs is $\blur$. If it is infinite, the barrier sinks and no room is left for a first birth near a given place. If it is finite, a barrier of mass one can be prescribed infinitely late, and it survives; since about $e^v$ births must fit under a barrier that holds hardly more, they fill it, and this gives every distribution $\beta$. The difficulty is to turn the heuristic into a bound that holds, in a large box, for all regions of a suitable class (Definition~\ref{def:tame}) and one sprinkling at once. This is the role of the volume estimates (Theorem~\ref{thm:volume}) and of the barrier lemma (Lemma~\ref{lem:ceiling}). The heat equation is here a source of comparison functions only. A diffusion in the proper sense appears in the limit when one follows a late birth back through its ancestors, with a suitable random choice of the parents (Theorem~\ref{thm:lineages}).

\emph{Any beginning} (Theorem~\ref{thm:every-beginning}). An initial event hinders the births only where the barrier can see it. So one counts the initial events seen along the paths of the heat equation, and cuts away the paths that see too many. The delicate direction is necessity. If there is a list, a first comparison bounds the number of initial events that a path sees at the level $j$ only by a constant times $e^j$, and the criterion asks for at most $e^j$. The paths turn out to have a small margin, and this margin pays for the constant (Lemma~\ref{lem:margin}).

\emph{Existence in parallel} (Theorem~\ref{thm:parallel}). If $V$ is bounded, a monotone sequence suffices. If $V\to\infty$ and there is a horizon, the births follow observers whom causality finally separates; without a horizon we take limits of births of large tori. The danger is that times accumulate at zero or escape to infinity. A bound for the mean number of births excludes the first. In the construction from tori the second is excluded by a concentration estimate for the number of births in a region at a time that may be very early compared with the last one (Theorem~\ref{thm:concentration}). This estimate holds for the points of a Poisson process in every fixed order with enough symmetries, and may be of use elsewhere.

\emph{Many births as soon as there is a list} (Proposition~\ref{prop:lists-births}). The idea was given after Corollary~\ref{cor:equiv-W} above. Without a horizon the work is to show that rare sources leave a trace in the earliest births, which no countable family of laws can reproduce.

\emph{Only one when the blur is infinite} (Theorem~\ref{thm:parallel}(1)). Compare how high a homogeneous birth reaches over two places, measured by the volume $V$ relative to the elapsed time. Towards earlier births the mean difference between the two does not grow, up to an error that is small at late times; it can only be inherited (Proposition~\ref{prop:wA-mono}), and an infinite blur erases what is inherited (Proposition~\ref{thm:wD-D}). A few very high peaks could still hide a part of the mass. To exclude this in all of space, for a birth that one has not constructed, is the hardest step of the article (Proposition~\ref{prop:wF-F}). The birth is then volume-following (Proposition~\ref{thm:wD-D}), and there is only one such birth at each rate (Proposition~\ref{prop:one-flat}).

\emph{Following the volume} (Theorem~\ref{thm:tori}). Cut space into cubes whose diagonal light crosses while $V$ grows from $s$ to $(1+\alpha)s$. If the births over a cube already reach above this layer, all events of the cube with $V\le s$ are born. So the set of births is controlled by its number, and the number by the concentration estimate. Condition~\eqref{eq:intro-flat} makes the mean number of births over a cube tend to infinity, so that its relative fluctuations vanish in the mean.

\subsection{What was known and what is added}\label{subsec:known}
\emph{Order-invariant measures.} Brightwell and \L{}uczak proved that an element born under an order-invariant measure is the bottom of an infinite chain, characterized extremality by the triviality of the tail, and gave sufficient conditions for existence and for uniqueness~\cite{BLgeneral,BLfixed}. They also noted that one order-invariant measure of a Poisson process in the quadrant should entail infinitely many; Proposition~\ref{prop:neveralone} is a rigorous and general form of this remark. They asked whether a Poisson process in the quadrant has such a measure~\cite[Section~11, Problem~3]{BLfixed}. This was settled, together with the case of light cones, in our companion paper~\cite[Theorem~B]{VignaliA}. The case $d=1$, $a=t$ of Theorem~\ref{thm:nobirth} is the quadrant; what we add is every other expansion with $\dot a$ bounded at late times.

For finite space of infinite total volume and without a horizon, existence is~\cite[Corollary~7.2]{BLfixed}. With a horizon and $V\to\infty$, finite space or not, the existence of an order-invariant measure also follows from the second part of~\cite[Theorem~7.1]{BLfixed}, applied to the infinite set of events that precede a member of a suitable infinite chain (Section~\ref{sec:horizon}). What we add in Theorem~\ref{thm:threshold}(2) is this observation and a measure that is faithful. Brightwell and \L{}uczak also ask which orders carry a (faithful) order-invariant measure~\cite[Section~11, Problem~1]{BLfixed}. Under a finiteness hypothesis on successors, Proposition~\ref{prop:faithful} reduces the word ``faithful'' in this question to a condition on each element; it does not describe the class of these orders. For the sprinklings of expansions that are nearly linear at late times, Theorems~\ref{thm:threshold} and~\ref{thm:every-beginning} do say which of them carry an order-invariant measure. They also proved uniqueness for ordered sets in which the number of elements incomparable to a given one is bounded~\cite[Theorem~8.1]{BLfixed}; what is ours is uniqueness without such a bound (Proposition~\ref{prop:one-torus}) and, in Theorem~\ref{thm:torus-W}, the threshold when $\ell$ stays bounded and there is no horizon. They ask for a simple description of the orders that carry exactly one such measure~\cite[Section~11, Problem~2]{BLfixed}; for sprinklings of a torus Theorem~\ref{thm:torus-W} gives one, in the class (W), and says nothing about other orders. For the sprinklings of Theorem~\ref{thm:distribution}, Proposition~\ref{prop:profile-determines} answers a question of Vershik~\cite[Problem~1]{VershikGroups}: the asymptotic frequencies of births in the down-sets, the sets of events that contain their pasts, do not determine the measure. Vershik's main examples, the lattices $\N^d$, are not covered, and for another order a negative answer is already contained in an example of Brightwell~\cite[Example~5]{BLfixed} (Section~\ref{subsec:criterion}).

For large finite regions, Al-Jiddah~\cite{AlJiddah} found in simulations that typical linear extensions follow the slicing by elapsed volume, up to a residual in $3+1$ dimensions, and conjectured a concentration statement~\cite[Conjecture~7.1]{AlJiddah}; limit shapes are proved in~\cite{VignaliA}. We have not found the condition of Theorem~\ref{thm:tori}(1), nor the equivalence of Corollary~\ref{cor:equiv-W}, in the literature. Growth without a beginning has been studied for causal sets that are infinite towards the past~\cite{BDZ}. Here every event has finitely many ancestors. A list of births always has a first element; in a homogeneous birth in parallel it is the set of birth times that has none.

\emph{Diffusion that comes to an end.} That diffusion in an expanding medium can come to an end, because the total diffusion time is finite, is known for growing populations~\cite{LKN} and for Brownian motion~\cite{YAE}; in both cases the exponent $\frac12$ separates two regimes. The diffusion time there is $\int\dd t/a^2$, whereas $\blur$, for expansions that are nearly linear at late times, is finite or infinite together with $\int^\infty\dd t/(a\dot a)$ and $\int^\infty t\dd t/a^2$ (Proposition~\ref{prop:tdta}); for $a=t$ the first integral converges at infinity and these diverge. The integral $\int t\dd t/a^2$ also decides, by March's criterion~\cite{March} in dimension three, whether the metric $\dd r^2+a(r)^2\dd\theta^2$ on $\R^3$, with $a$ smoothed and modified near $r=0$, has nonconstant bounded harmonic functions; we have not found it stated that this integral and $\blur$ are finite together. P\'olya urns whose colors are points of $\R^d$, in which one adds the law of an independent displacement of the drawn color, have Gaussian limits as well, if the displacements have enough moments: after centering and rescaling, the normalized composition of the urn converges to a Gaussian law. Bandyopadhyay and Thacker~\cite{BandyopadhyayThacker} obtain this in probability on lattices, for bounded displacements, Mailler and Marckert~\cite{MaillerMarckert} almost surely under an exponential moment, and Janson~\cite{Janson} almost surely under a second moment, also when a single displaced color is added.

\emph{Uniform times.} Gibbs measures for real labels that are uniform given an order are known for growing Young diagrams~\cite{BorodinOlshanski} and for the bead model~\cite{Boutillier,Gordenko,Johnston}; see also~\cite{VershikPetrov} for central measures on graphs whose vertices are vectors of real numbers, and~\cite{LammersToninelli} for locally uniform integer-valued monotone functions on a directed tree. For gradient models on lattices the slope, or in a random environment the expected tilt, determines the measure within a suitable class~\cite{CotarKulskeU,Sheffield}; for dimers see~\cite{KOS}. In Theorem~\ref{thm:tori} the condition that births follow the volume plays this role. Local limits of uniform linear extensions of deterministic orders are constructed in~\cite{ADHV,BBFM}. These results concern deterministic orders, fixed lattices, cylinders and trees, or a random potential on a fixed lattice, and do not cover a random order. The precise statements, and the differences, are at the end of Section~\ref{subsec:unique-equiv}.

\emph{The companion articles.} Two ingredients come from \emph{Who is born first?}~\cite{VignaliA}: Lemma~\ref{lem:contraction}, for which we indicate two other derivations, and the scheme of the proof of Theorem~\ref{thm:volume}, which is carried out here in full. The scheme enters most results that involve the birth blur (Table~\ref{tab:proofs}). The compactification argument of Lemma~\ref{lem:delete} is also from there; it is proved here in full.

From a second article~\cite{VignaliE} we use one fact: a limit of uniform linear extensions of finite orders whose sizes tend to infinity is extremal, if it is an order-invariant measure~\cite[Theorem~1.2]{VignaliE}. It gives the extremality of the measures of Propositions~\ref{cor:torus-many} and~\ref{prop:horizon-profile}(3), and so Corollary~\ref{cor:many-lists}; for Theorem~\ref{thm:distribution} we also give a direct argument (proof of Proposition~\ref{cor:pure}).

\subsection{What this article does not say}\label{subsec:not-said}
The spacetime is given throughout, and space is flat; curved space is not treated. We study the orders in which the events of a given universe can be listed, not a law that produces the universe, and the rank of an event is not a physical time. A model of growth whose outcome, regarded without labels, looks like a sprinkling is not excluded by the absence of a list (Section~\ref{sec:observed}).

In the class (W) the criterion $\blur<\infty$ decides the existence of a list and, at each constant rate, the uniqueness of the homogeneous births (Corollary~\ref{cor:equiv-W}). For a finite blur without a horizon, all limiting distributions of births are described only for expansions that are nearly linear at late times (Theorem~\ref{thm:distribution}); in the rest of the class (W) we only construct lists for certain densities (Proposition~\ref{thm:density}). Without a hypothesis of regularity the criterion fails (Section~\ref{subsec:contractions}). The open questions, among them a condition for every expansion and a classification of the homogeneous births in parallel when $\blur<\infty$ or when there is a horizon, are collected in Section~\ref{subsec:open}.

\subsection{How to read this article}\label{subsec:guide}
Part~\ref{part:tools} contains this introduction and the common tools. Part~\ref{part:one} is about births one event at a time, Part~\ref{part:parallel} about births in parallel. Part~\ref{part:conditions} drops homogeneity, admits uneven beginnings, and says what the birth blur measures. Part~\ref{part:limits} is about the limits of the answer. Long proofs are in the appendices, mostly in the order of the text. An index of terms and symbols precedes the references.

\emph{If you know probability or combinatorics, but no cosmology.} Read an expansion as a density: in the coordinates $(\eta,x)$ of Section~\ref{subsec:setting} the sprinkling is a Poisson process of intensity $a^{\bar d}\dd\eta\dd x$ with the order of Minkowski space, and nothing else about spacetime is used in the proofs, except in Sections~\ref{sec:consequences} and~\ref{subsec:potentials} and in Appendix~\ref{app:potentials}. Section~\ref{sec:lattice} shows on a lattice, without geometry, how a list can fail to exist. Then read the idea at the beginning of Section~\ref{sec:descent}: it explains both sides of the threshold, and Sections~\ref{sec:nolist} and~\ref{sec:distribution} carry it out. To see the harder half of the uniqueness theorem, read the explanation before Section~\ref{subsec:assembly-D} and then Appendix~\ref{app:unique-W}. Three tools can be used without the rest: the volume estimates of Section~\ref{sec:volume}, the concentration of births for an order with symmetries (Section~\ref{subsec:slab}, Appendix~\ref{sec:concentration}), and the construction of a faithful measure from unfaithful ones (Section~\ref{subsec:faithful}). Skip Section~\ref{sec:observed} and Appendix~\ref{app:potentials}.

\begin{table}[!tbp]
\centering\tabstyle\renewcommand{\arraystretch}{1.05}\setlength{\tabcolsep}{3.3pt}
\caption{Where each part of Theorems~\ref{thm:nobirth} to~\ref{thm:tori} is proved, and the appendices on which the proof rests, directly or not.}
\label{tab:proofs}
\begin{tabular}{@{}lllll@{}}
\toprule
Theorem & Case & Proof & Key results & Appendices\\
\midrule
\ref{thm:nobirth} & $\ell$ unbounded at late times & \S\ref{subsec:slow} & \ref{prop:counting} & none\\
 & $\ell$ bounded at late times & \S\ref{subsec:bounded} & \ref{lem:ceiling}, \ref{lem:lowcount}, \ref{lem:slowceiling} & \ref{app:volume}\\
\addlinespace
\ref{thm:threshold}(1) & no list, class (R) & \S\ref{subsec:escape} & \ref{thm:escape}, \ref{prop:early} & \ref{app:volume}, \ref{subsec:regularenvelope}\\
 & no list, not (R), $\ell$ bounded & \S\ref{subsec:criterion} & \ref{thm:beginning}, \ref{thm:hombeginning} & \ref{app:volume}--\ref{app:beginning}\\
 & no list, $\ell$ unbounded & \S\ref{subsec:criterion} & \ref{prop:unbounded}, \ref{lem:regular-a} & none\\
 & a list, class (R), no horizon & \S\ref{sec:distribution} & \ref{thm:profile}, \ref{cor:pure} & \ref{app:volume}\\
 & a list, not (R), no horizon & \S\ref{subsec:criterion} & \ref{thm:hombeginning}, \ref{thm:every-beginning} & \ref{app:volume}--\ref{app:every}\\
\ref{thm:threshold}(1), (2) & a list, event horizon & \S\ref{sec:horizon} & \ref{prop:assembly} & none\\
\addlinespace
\ref{thm:distribution} & existence, class (R) & \S\ref{sec:distribution} & \ref{thm:profile}, \ref{cor:pure} & \ref{app:volume}\\
 & existence, not (R) & \S\ref{subsec:criterion} & \ref{thm:hombeginning}, \ref{thm:every-beginning} & \ref{app:volume}--\ref{app:every}\\
 & converse: limiting distribution & App.~\ref{app:every} & \ref{thm:every-profile} & \ref{app:volume}--\ref{app:every}\\
 & converse: every event is born & \S\ref{subsec:every-setting} & \ref{cor:nopartial} & \ref{app:volume}--\ref{app:every}\\
\addlinespace
\ref{thm:parallel} & existence, no horizon & \S\ref{subsec:nohorizon} & \ref{thm:always}, \ref{thm:concentration} & \ref{sec:concentration}\\
 & existence, event horizon & \S\ref{sec:horizon-parallel} & \ref{thm:horizon-parallel} & none\\
 & no first event & \S\ref{subsec:rate} & \ref{thm:rate} & none\\
\ref{thm:parallel}(1) & one law at each rate & App.~\ref{app:unique-W} & \ref{thm:unique-W}, \ref{thm:wD-D}, \ref{prop:one-flat} & \ref{app:volume}, \ref{sec:concentration}, \ref{app:unique-W}\\
 & mixtures & \S\ref{subsec:assembly-D} & \ref{thm:rate}, \ref{thm:unique-W} & \ref{app:volume}, \ref{sec:concentration}, \ref{app:unique-W}\\
\ref{thm:parallel}(2) & event horizon & \S\ref{sec:horizon-parallel} & \ref{thm:horizon-parallel} & none\\
 & no horizon, class (R) & App.~\ref{app:many} & \ref{thm:many} & \ref{app:volume}, \ref{app:many}\\
 & no horizon, not (R) & App.~\ref{app:many} & \ref{thm:many} & \ref{app:volume}--\ref{app:every}, \ref{app:many}\\
 & whenever $X$ has a list & \S\ref{subsec:lists-births} & \ref{prop:lists-births} & none\\
\ref{thm:parallel}(3) & $V$ bounded & \S\ref{sec:bounded} & \ref{thm:bounded} & none\\
\addlinespace
\ref{thm:tori}(1) & \eqref{eq:intro-flat} is necessary & \S\ref{subsec:bounded-cell} & \ref{thm:F-none} & none\\
 & at most one at each rate & \S\ref{subsec:one-flat} & \ref{prop:one-flat} & none\\
 & existence and limits & \S\S\ref{subsec:which-flat}, \ref{subsec:crit-proof} & \ref{thm:criterion}, \ref{prop:uniform-flat} & \ref{sec:concentration}\\
\ref{thm:tori}(2) & limits from tori, error bound & \S\ref{subsec:tori-limit} & \ref{lem:F-defect}--\ref{prop:epsL} & \ref{sec:concentration}\\
\ref{thm:tori}(3) & $V\le Ca^d$ at late times & \S\S\ref{subsec:bounded-cell}, \ref{subsec:which-flat} & \ref{thm:F-none} & none\\
\bottomrule
\end{tabular}
\tabnotes{The hypotheses are those of each part; ``$\ell$ bounded'' is meant at late times; existence in Theorem~\ref{thm:parallel} is for $V\to\infty$. In Theorem~\ref{thm:threshold}(1) the expansion is nearly linear at late times; without a horizon this is also assumed in the first statement of Theorem~\ref{thm:parallel}(2), with $\blur<\infty$, but not when $X$ is assumed to have a list. The appendices contain the volume estimates~(\ref{app:volume}), a heat kernel~(\ref{subsec:regularenvelope}), the proof that a beginning never creates a list~(\ref{app:beginning}), the criterion for all beginnings~(\ref{app:every}), the concentration of births~(\ref{sec:concentration}), an explicit family of births~(\ref{app:many}) and uniqueness~(\ref{app:unique-W}).}
\end{table}

\emph{If you are a physicist.} After Sections~\ref{subsec:intro-one} to~\ref{subsec:intro-reach} of this introduction go to Section~\ref{sec:reading}: it translates the birth blur into the scale factor and says what a list requires of the contents of a universe, with the case of an exponential potential. Section~\ref{subsec:implications} says which of the usual descriptions, such as horizon or acceleration, imply what. Section~\ref{subsec:notmeasured} says how the birth blur should not be read. Sections~\ref{subsec:nofinite} and~\ref{sec:observed} are about observations and about models of sequential growth. The proofs can be skipped. The idea of most of the long ones is given in words before they begin, often in a paragraph marked \emph{Idea}. The word ``birth'' never refers to a process that creates spacetime.

\emph{If you check the proofs.} The proofs of the main theorems are not each in one place. Table~\ref{tab:proofs} says where each part is proved, and on which appendices it rests. Much of it needs none: births one at a time with an event horizon and for $\ell$ unbounded at late times, births in parallel with an event horizon or with $V$ bounded, and the necessity of~\eqref{eq:intro-flat}. The proof of Theorem~\ref{thm:parallel} is put together in Section~\ref{subsec:assembly-D}. The families of expansions that the theorems name are compared in Table~\ref{tab:families}.

\begin{table}[tbp]
\centering\tabstyle
\caption{The named families of expansions are nested, and the results hold in different ones. From the largest to the smallest; the last one is a second branch inside (W).}
\label{tab:families}
\begin{tabular}{@{}L{54pt}L{108pt}llL{95pt}@{}}
\toprule
Family & Condition & Inside & Outside & Proved there\\
\midrule
$V\to\infty$ & the elapsed volume is unbounded & $e^t$ & $e^{-t}$ & a homogeneous Gibbs birth of each rate (Thm.~\ref{thm:always})\\
\addlinespace
(F) & (W1), and the mean number of events in a causal cell grows faster than every power of $\log V$ & $t^2$ & $e^t$ & exactly one volume-following birth of each rate (Thm.~\ref{thm:tori})\\
\addlinespace
(W) & (W1), and if $\ell$ falls, it does so more slowly than every power of $V$, uniformly in the level where the fall begins & $1$ & $t^2$ & no list $\Leftrightarrow$ $\blur=\infty$ $\Leftrightarrow$ exactly one homogeneous Gibbs birth of each rate (Cor.~\ref{cor:equiv-W})\\
\addlinespace
nearly linear at late times & $\abs{\dd\log\ell/\dd v}\le C/v$ & $t/\log t$ & $1$ & a list $\Leftrightarrow$ $\blur<\infty$ (Thm.~\ref{thm:threshold}(1))\\
\addlinespace
(R) & the same, and $\ell$ is bounded at all times & $t$ & $t/\log t$ & an upper bound for first births near a place, which escape if $\blur=\infty$ (Thm.~\ref{thm:escape}); explicit lists if $\blur<\infty$ (Thm.~\ref{thm:profile})\\
\midrule
(U), inside (W) & no horizon, and $\log a^{\bar d}$ has a slope between $\alpha>-1$ and $A$ in $\log\eta$ & $t^{1/2}$ & $t$ & $\blur=\infty$ and no list (Lem.~\ref{lem:W-examples}(3), Cor.~\ref{cor:equiv-W})\\
\bottomrule
\end{tabular}
\tabnotes{In all families $V\to\infty$ and causal pasts have finite volume; the other conditions concern late times, except in (R). (W1) says that $\dd\log\ell/\dd v$ is bounded. The examples are scale factors $a(t)$ for $t>0$, and for $t\ge t_0>1$ in the case of $t/\log t$. Two conditions are not in this table: $\dot a$ bounded at late times (Theorem~\ref{thm:nobirth}) and an event horizon (Theorem~\ref{thm:threshold}(2)). The precise conditions are in Definitions~\ref{def:regular} and~\ref{def:classW} and in Section~\ref{subsec:classF}. The class (B) of Section~\ref{subsec:ceilings} serves in Section~\ref{sec:nolist} only.}
\end{table}

\section{Comparing and counting uniform orders of finite sets}\label{sec:histories}
Most of what follows rests on uniform orders of finite sets. This section says how such an order changes when events are added, and why first births that stay near many places at once need many events. It ends with a lattice model that shows, without geometry, how a list can fail to exist. The letters $c$ and $C$ denote positive constants that may change from line to line. Unless stated otherwise they depend only on the dimension and on the expansion, not on the sprinkling, on the down-set or on the level considered.

Throughout, $P$ is a countably infinite partially ordered set in which every element has finitely many predecessors. \label{ix:down}A \emph{down-set} is a subset containing the predecessors of its elements; combinatorialists also say \emph{order ideal}, and a finite down-set is called a \emph{stem} in the theory of causal sets. For $x\in P$ write $\down x=\{y:y\le x\}$ and $\up x=\{y:y\ge x\}$. An \emph{up-set} is a subset containing the successors of its elements. An \emph{antichain} is a set of pairwise incomparable elements.

Let $D$ be a finite partially ordered set and \label{ix:lam}let $\lambda$ be uniform on the set of nondecreasing maps $D\to[0,1]$. Almost surely the labels $\lambda_x$ are distinct, and the order in which they increase is a uniform linear extension of $D$. Write $\PP_D$ for the law of $\lambda$ and \label{ix:PD}$A_\tau=A_\tau(D)=\{x\in D:\lambda_x\le\tau\}$, a down-set. For $0<\tau\le1$ and conditionally on $A_\tau$, the labels $\lambda_x/\tau$, $x\in A_\tau$, again follow the law $\PP_{A_\tau}$.

For a finite nonempty down-set $D$, \phantomsection\label{ix:pD}let $p_D$ be the law of the first element of a uniform random linear extension of $D$, and put $r_D(x)=\abs{D}\,p_D(x)$, with $r_D(x)=0$ if $x\notin D$, and $r_\emptyset=0$. Thus $\sum_x r_D(x)=\abs D$, the sum being over the minimal elements of $D$. The following monotonicity is used throughout.

\begin{lemma}[Contraction]\label{lem:contraction}
If $A\subset B$ are finite nonempty down-sets of $P$, then $r_A(x)\le r_B(x)$ for every $x\in A$. Consequently
\begin{equation}\label{eq:contraction}
p_B(A)\ \ge\ \frac{\abs A}{\abs B}.
\end{equation}
\end{lemma}
\begin{proof}
We deduce the lemma from the FKG inequality, through Lemma~\ref{lem:compare}(1) below, whose proof does not use it. Let $\lambda$ be uniform on the nondecreasing maps $D\to[0,1]$. The order of the labels is a uniform linear extension, independent of the set of their values, which are those of $\abs D$ independent uniform variables. The probability that two labels are at most $\tau$ is $O(\tau^2)$. So $\PP_D(\lambda_x\le\tau)=p_D(x)\abs D\tau+O(\tau^2)=\tau r_D(x)+O(\tau^2)$ as $\tau\to0$. By Lemma~\ref{lem:compare}(1) $\PP_A(\lambda_x\le\tau)\le\PP_B(\lambda_x\le\tau)$ for $x\in A$. Divide by $\tau$ and let $\tau\to0$. Summing the first inequality over $x\in A$ gives the second.
\end{proof}
The lemma is~\cite[Lemma~13.3 and Corollary~13.4]{VignaliA}, where it is a consequence of the correlation inequality of Chan and Pak~\cite[Theorem~3.4]{ChanPak}. It is also a limit case of an inequality of Shepp~\cite[Theorem~2]{Shepp}: add to $B\setminus A$ an antichain of $n$ points, compare the probabilities that $x$ precedes all of them with and without the relations between $A$ and $B\setminus A$, multiply by $n$ and let $n\to\infty$. Fishburn~\cite{Fishburn} proved a related inequality for order ideals.

A first use of \eqref{eq:contraction} is a comparison of whole initial segments. \label{ix:nu}Let $\nu^D$ denote the law of a uniform random linear extension of $D$. After the first $i$ births have removed a set of $i$ elements of $A$, the remaining sets are again down-sets of the remaining order. Applying Lemma~\ref{lem:contraction} at each step shows that, for every sequence $u=(u_1,\dots,u_k)$ of elements of $A$,
\begin{equation}\label{eq:words}
\nu^B(u\text{ comes first})\ \ge\ \prod_{i=0}^{k-1}\frac{\abs A-i}{\abs B-i}\ \nu^A(u\text{ comes first}),\qquad k\le\abs A .
\end{equation}

This is the prefix bound of Aguilera~\cite[Theorem~7]{Aguilera}, with the filter $B\setminus A$; for one maximal element at a time see also~\cite[Lemma~3.1]{VignaliE}. We also need three facts from~\cite{BLfixed}. A sequence $u=(u_1,\dots,u_k)$ is \emph{admissible} if each $\{u_1,\dots,u_i\}$ is a down-set of size $i$.

\needspace{5\baselineskip}
\begin{lemma}[Brightwell--\L{}uczak]\label{lem:BL}
\leavevmode
\begin{enumerate}
\item Let $f$ be a nonnegative function on admissible sequences with $f(\varnothing)=1$ and $\sum_z f(u,z)=f(u)$ for every $u$, where $z$ runs over the elements that can follow $u$. Then $f$ gives the probabilities of initial segments of a unique random sequence.
\item An element that is born with positive probability in some order-invariant measure is the bottom of an infinite strictly increasing chain.
\item An order-invariant measure is extremal if and only if its tail $\sigma$-algebra $\bigcap_K\sigma(\Xi_K,x_{K+1},x_{K+2},\dots)$ is trivial, and every order-invariant measure is a mixture of extremal ones.
\end{enumerate}
\end{lemma}
\begin{proof}
See~\cite{BLfixed}: Lemma~3.2 for (1), Proposition~6.2 for (2), and Theorem~5.1 with the discussion of extremal measures for (3).
\end{proof}

By part~(1), a limit of the laws $\nu^{D_n}$ on initial segments is an order-invariant measure as soon as no mass is lost: condition~(2) of Definition~\ref{def:history} says that two admissible sequences with the same set of elements have the same probability, and this passes to the limit. The danger is that the next birth escapes to infinity. Controlling this escape is the common theme of all the existence proofs below; making it unavoidable is the theme of the nonexistence proofs.

Condition~(2) of Definition~\ref{def:history} remains true when the later births are known: given $\Xi_n$ and $x_{n+1},x_{n+2},\dots$, the order of $\Xi_n$ is uniform. Indeed, two admissible orders of $\Xi_n$ followed by the same $x_{n+1},\dots,x_m$ have the same terminal set $\Xi_m$, hence the same probability. Let $m\to\infty$ and use the convergence of conditional expectations.

\subsection{How a uniform order changes when events are added}\label{subsec:compare}
The next lemma compares the uniform orders of two sets that share many events. Adding later events to a down-set can only lower, in law, the labels of the events that were there.

\begin{lemma}\label{lem:compare}
Let $D$ and $D'$ be finite down-sets of $P$.
\begin{enumerate}
\item If $I\subset D$ is a down-set, then $\EE_Df(\lambda_x,x\in I)\le\EE_If(\lambda_x,x\in I)$ for every bounded nondecreasing function $f$ on $[0,1]^I$. So $\PP_I$ and $\PP_D$ can be coupled such that the labels on $I$ are at least as large under $\PP_I$ as under $\PP_D$, and then $A_\tau(I)\subset A_\tau(D)$. In particular $\PP_D(\lambda_x\le\tau)\ge\PP_I(\lambda_x\le\tau)$ for $x\in I$. For $0\le\tau\le1$
\[
\sum_{x\in I}\bigl[\PP_D(\lambda_x\le\tau)-\PP_I(\lambda_x\le\tau)\bigr]+\sum_{x\in D\setminus I}\PP_D(\lambda_x\le\tau)=\tau\abs{D\setminus I}.
\]
\item $\PP_D$ and $\PP_{D'}$ can be coupled such that $\EE\abs{A_\tau(D)\triangle A_\tau(D')}\le\tau\abs{D\triangle D'}$ for $0\le\tau\le1$. Hence, for every finite set $F\subset P$,
\[
\bigl|\EE_D\abs{A_\tau\triangle F}-\EE_{D'}\abs{A_\tau\triangle F}\bigr|\le\tau\abs{D\triangle D'}.
\]
\item If $k<\min(\abs D,\abs{D'})$, the laws of the first $k$ elements of uniform linear extensions of $D$ and $D'$ are at distance at most $k\abs{D\triangle D'}/(\min(\abs D,\abs{D'})-k)$ in total variation.
\item If $J\subset D$ is an up-set, then $\PP_J$ and $\PP_D$ can be coupled such that the labels on $J$ are at most as large under $\PP_J$ as under $\PP_D$. Then $A_\tau(D)\cap J\subset A_\tau(J)$ and
\[
\EE\abs{A_\tau(J)\setminus A_\tau(D)}=\EE_D\abs{A_\tau\setminus J}-\tau\abs{D\setminus J}\le(1-\tau)\abs{D\setminus J}.
\]
\end{enumerate}
\end{lemma}

The point of (2) is that the error is multiplied by $\tau$. When we go down from one scale to the next, the relative error that is inherited from the larger scale is not amplified.

\begin{proof}
(1) Under $\PP_D$ the restriction of $\lambda$ to $I$ has a density with respect to $\PP_I$ proportional to the volume of the labels of $D\setminus I$ compatible with it. Since $D\setminus I$ is an up-set of $D$, this density is nonincreasing in every label. Nondecreasing maps form a lattice under pointwise minimum and maximum, so the FKG inequality gives the first claim. Strassen's theorem gives the coupling. For the identity, note that the increasing rearrangement of the labels of $D$ is that of $\abs D$ independent uniform variables, so $\sum_{x\in D}\PP_D(\lambda_x\le\tau)=\tau\abs D$, and likewise for $I$.

(2) Let $I=D\cap D'$. By~(1) $A_\tau(I)\subset A_\tau(D)$ in a coupling, and the difference has mean $\tau\abs{D\setminus I}$. Do the same for $D'$, and glue the two couplings along $\PP_I$. The second claim follows from the triangle inequality.

(3) If $k>\abs I$, then $\abs{D\setminus I}>\abs D-k$ and the bound exceeds one. Otherwise \eqref{eq:words} shows that every sequence $u$ of $k$ elements of $I$ satisfies
\[
\nu^D(u\text{ comes first})\ge\prod_{i<k}\Bigl(1-\frac{\abs{D\setminus I}}{\abs D-i}\Bigr)\,\nu^I(u\text{ comes first}).
\]
The product is at least $1-k\abs{D\setminus I}/(\abs D-k)$. So the distance between the laws for $D$ and $I$ is at most $k\abs{D\setminus I}/(\abs D-k)$. The same holds for $D'$.

(4) Under $\PP_D$ the restriction of $\lambda$ to $J$ has a density with respect to $\PP_J$ proportional to the volume of the compatible labels of $D\setminus J$, which is a down-set of $D$. This density is nondecreasing in every label, so the FKG inequality and Strassen's theorem give the coupling. The means of $\abs{A_\tau(J)}$ and $\abs{A_\tau(D)}$ are $\tau\abs J$ and $\tau\abs D$.
\end{proof}

\subsection{First births in many places must share the events}\label{subsec:count}
The early births at a place are paid for by what lies above them. For a subset $F$ of an ordered set let $\up F$ be the set of elements above or equal to an element of $F$.
\begin{lemma}\label{lem:count-local}
Let $D$ be a finite ordered set and $F\subset D$. Then $\EE_D\abs{A_\tau\cap F}\le\tau\abs{\up F}$ for $0\le\tau\le1$, and $\sum_{x\in F}r_D(x)\le\abs{\up F}$.
\end{lemma}
\begin{proof}
The set $I=D\setminus\up F$ is a down-set. If it is empty, both claims are clear. The identity in Lemma~\ref{lem:compare}(1), whose first sum is nonnegative, gives $\sum_{x\in\up F}\PP_D(\lambda_x\le\tau)\le\tau\abs{\up F}$. For the second claim, \eqref{eq:contraction} gives $p_D(I)\ge\abs I/\abs D$, so $p_D(F)\le1-\abs I/\abs D=\abs{\up F}/\abs D$.
\end{proof}

If a first birth can be localized near one place, then by translation near many, and all these births have to share the elements above them. This is the basis of our nonexistence proofs. Let $\mathbb A$ be $\R^d$ or $\Z^d$, let $\abs{\,\cdot\,}$ be Lebesgue or counting measure on it, and suppose that every element $x$ of $P$ has a position $x_x\in\mathbb A$.
\begin{lemma}[Counting]\label{lem:count}
Let $Y,B\subset\mathbb A$ be Borel sets, $G\subset P$ and $K>0$. For $y\in Y$ let $\mathcal D_y$ be a set of finite down-sets with at least $K$ elements, such that the union $U$ of all of them, for all $y$, is finite, and suppose that $\{y\in Y:D\in\mathcal D_y\}$ is a Borel set for every $D$. Let $F$ be the set of $x\in U\cap G$ with $x_x\in B+y$ for some $y\in Y$. Then
\[
\int_Y\sup_{D\in\mathcal D_y}p_D\bigl(\{x\in G:x_x\in B+y\}\bigr)\dd y\le\frac{\abs B}K\,\abs{\up F\cap U},
\]
where the supremum is zero if $\mathcal D_y=\varnothing$, and $0\cdot\infty=0$ on the right.
\end{lemma}
\begin{proof}
We have $p_D\le K^{-1}r_D\le K^{-1}r_U$ by Lemma~\ref{lem:contraction}. So the integrand is at most $K^{-1}\sum_{x\in F}r_U(x)\mathbf 1\{x_x\in B+y\}$. The integral over $y$ replaces the indicator by at most $\abs B$. Use Lemma~\ref{lem:count-local} for $U$.
\end{proof}

\subsection{Sprinklings: the Mecke formula and measurable choices}\label{subsec:sprinklings}
Throughout, $X$ denotes a Poisson process on a spacetime $M$ with intensity its volume measure. Almost surely every event of $X$ has finitely many predecessors when causal pasts have finite volume. We repeatedly use the Mecke formula~\cite[Theorem~4.1]{LastPenrose}: for measurable $F\ge0$,
\[
\EE\sum_{x\in X}F(x,X)=\int_M\EE\,F(x,X\cup\{x\})\dd\vol(x).
\]
To see it, condition on $X$ outside a set of finite volume and on the number of points of $X$ in this set, which are then independent and uniform there; then exhaust $M$ by such sets. The formula turns a statement about a fixed point added to $X$ into one about all points of $X$ at once.

A word on measurability. We fix a measurable enumeration of the events of $X$ and identify $X$ with $\N$. The order becomes a random element of $\{0,1\}^{\N\times\N}$. Whether a given finite set of integers is a down-set, and the law of its uniform linear extensions, are then measurable functions of $X$. So are suprema over the finite down-sets of $X$, which are suprema over the countable family of finite subsets of $\N$, and limits of such laws. Couplings that are constructed given $X$ are understood in this sense.

Some arguments choose an order-invariant measure for each realization of a random order. This can be done measurably. We encode $P$ as an order on $\N$. The set of pairs $(P,\mu)$ such that $\mu$ is an order-invariant measure of $P$ is Borel, since this is a countable family of conditions on the relation and on the masses of cylinders; so is the set of pairs for which $\mu$ is faithful. By the Jankov--von Neumann theorem one can choose an order-invariant measure $\mu_P$, for all orders $P$ that have one, universally measurably, hence measurably after a change on a null set of the law of $P$. The same holds for faithful measures. 
\subsection{A lattice model in which growth does not help}\label{sec:lattice}
Before turning to sprinklings, we show in a simple model without a horizon how an order-invariant measure can fail to exist. The absence of a horizon is not enough by itself to exclude a list, as Theorem~\ref{thm:distribution} shows. The model keeps the two relevant features: space is infinite and homogeneous, and the pasts of late events cover ever more space.

\subsubsection{No list when pasts outgrow the volume per site}\label{subsec:SHIFT}
Fix a finite set $E\subset\Z^d$ and integers $w_0,w_1,\dots\ge1$. The order $R=R(E,w)$ has $w_j$ elements at each pair $(z,j)$ consisting of a site $z\in\Z^d$ and a level $j\ge0$. Its relations are generated by declaring every element at $(z,j)$ to be larger than every element at $(z+e,j-1)$, for $e\in E$. The number $w_j$ plays the role of the volume of a layer of spacetime per unit of comoving space, so an increasing sequence $w$ represents an expanding universe. Figure~\ref{fig:share} shows an example, and the mechanism of the proof.

\begin{figure}[t]
\centering
\includegraphics{figures/shifted_copies}
\caption{Shifted copies of one past overlap: together they have few elements, and each of them claims its part. In the order $R(\{0,1\},w)$ of Section~\ref{subsec:SHIFT} with $w_j=1$ each element above the lowest level lies above two elements of the level below; here every level is drawn half a site to the right of the one below. Left: the past $D$ of an element of level $3$, with that element. The share of a minimal element is $\abs D=10$ times its probability of coming first in a uniform order of $D$. Right: five translates of $D$, each with one large dot, which has the share $\frac{45}{16}$ in its own copy. By Lemma~\ref{lem:contraction} a share can only grow when the set grows, so each large dot has at least this share in the union, where all shares add up to $26$. This example shows the mechanism and is no contradiction, since $5\cdot\frac{45}{16}<26$. For the past of an element of level $j$ the same count leaves each minimal element at most the probability $2/(j+2)$, which tends to zero: no first birth can stay in one place.}
\label{fig:share}
\end{figure}

Let $V_j=w_0+\dots+w_j$ be the number of elements per site up to level $j$, and let $v_j$ be the number of elements in $\down x$ for $x$ at level $j$. Both are independent of the site.

\begin{theorem}[Slow growth: no list]\label{thm:lattice}
If $\sup_j v_j/V_j=\infty$, then $R(E,w)$ has no order-invariant measure. This is the case whenever $E$ has at least two elements and $w_j/V_j\to0$.
\end{theorem}

The condition $w_j/V_j\to0$ holds when $w_j$ is comparable to $(j+1)^m$ for some $m\ge0$. It fails for geometric growth, which corresponds to $a(t)=t$: there $a=e^\eta$, and the intensity $e^{\bar d\eta}$ grows by a constant factor from one layer of fixed conformal thickness to the next. Theorem~\ref{thm:lattice-all} below covers this case too. The hypothesis on $E$ cannot be dropped: if $E$ has one element, then $R$ is a disjoint union of copies of an order with one site per level. Such a union has an order-invariant measure, obtained by choosing at each step one of the copies according to fixed positive weights of total mass one and then a uniformly chosen minimal element among those remaining in that copy.

The idea of the proof is that a first birth localized near the origin would be localized near every site, by translation, and that all these localized births would have to share too few elements.

\begin{proof}
Suppose first that $\sup_jv_j/V_j=\infty$. Then $E\ne\varnothing$, since otherwise $v_j=1$ for all $j$. Suppose that $R$ has an order-invariant measure. The site of $x_1$ is a random element of $\Z^d$, so there is a finite set $I$ of sites with $\PP(\text{the site of }x_1\text{ lies in }I)\ge\frac12$.

Fix $j\ge0$ and put $K=v_{j+1}-1$. An element at level $j+1$ is strictly larger than some element at level $j$, hence $K\ge v_j$. Conditionally on $\Xi_K$, the order of the first $K$ births is uniform. Averaging over $\Xi_K$, we find a down-set $D$ with $\abs D=K$ whose first birth has its site in $I$ with probability at least $\frac12$.
No element of $D$ has level larger than $j$, since its past would contain at least $v_{j+1}>K$ elements.

We claim that for every finite nonempty down-set $D$ without elements above level $j$, and every finite set $I$ of sites,
\begin{equation}\label{eq:lattice-count}
\abs D\,p_D(\text{the site lies in }I)\le\abs I\,V_j .
\end{equation}
Apply Lemma~\ref{lem:count} to $\mathcal D_i=\{D+i\}$, $i\in[-M,M]^d\cap\Z^d$, with $B=I$ and $G=P=R$. By translation invariance the left side is $(2M+1)^dp_D(\text{the site lies in }I)$. If the sites of $D$ lie in $[-\Lambda,\Lambda]^d$, the union $U$ lies in the levels up to $j$ over $[-M-\Lambda,M+\Lambda]^d$, so $\abs U\le(2M+2\Lambda+1)^dV_j$. Let $M\to\infty$.

For our set $D$ this gives $v_j\le K\le2\abs I\,V_j$. Since $I$ does not depend on $j$, the ratio $v_j/V_j$ is bounded, a contradiction. This proves the first assertion.

For the second, let $e\ne e'$ be elements of $E$. The sums of $k$ elements of $E$ include $\ell e+(k-\ell)e'$ for $0\le\ell\le k$, which are $k+1$ distinct sites. Hence the past of an element at level $j$ contains at least $(j-i+1)w_i$ elements at each level $i<j$. For fixed $\delta\ge1$ and $j\ge\delta$ this gives $v_j\ge(\delta+1)V_{j-\delta}$. If $w_j/V_j\to0$, then $V_{j-\delta}/V_j\to1$, so $\liminf_j v_j/V_j\ge\delta+1$. As $\delta$ is arbitrary, $v_j/V_j\to\infty$.
\end{proof}

\needspace{8\baselineskip}
\subsubsection{Layers of any size: a list only when influence does not spread}
Theorem~\ref{thm:lattice} assumes that the layers do not grow too fast. This is not needed.

\begin{theorem}[A list only for a single step]\label{thm:lattice-all}
Let $E\subset\Z^d$ be finite and let $w_0,w_1,\dots\ge1$ be arbitrary integers. The order $R(E,w)$ has an order-invariant measure if and only if $E$ has exactly one element.
\end{theorem}

So in this model growth does not help, in contrast with the sprinklings, where fast growth can produce order-invariant measures (Theorem~\ref{thm:threshold}). For $E=\{0,1\}$ and $w_j=1$ the order $R(E,w)$ is, in other coordinates, the one on which Angel, Dauvergne, Holroyd and Vir\'ag construct a stationary random labeling by real numbers~\cite[Theorem~2]{ADHV}; no order-invariant measure exists there, by Theorem~\ref{thm:lattice}. The reason for the general statement is that two different steps of $E$ lead to sites a fixed distance apart, however large the layers are, whereas in a sprinkling the corresponding distances can shrink.

\emph{Idea.} All $w_j$ elements at a site of level $j$ have the same predecessors. Let $l$ be the time at which the last of these predecessors is born, with $l=0$ if $j=0$, and $u$ the time at which the last of the $w_j$ elements is born. Given $l$ and $u$, the other $w_j-1$ elements move freely in $[l,u]$, which gives a volume $(u-l)^{w_j-1}$. We use levels $j$ that carry a fixed fraction of the volume. On such a level only a bounded number of sites are completed almost as early as the first one. Delay these completions a little, that is, increase $u$ at these sites. The labels at these sites gain room; at sites of a later level $l$ increases, and labels lose some. But a finite set $F\subset\Z^d$ is not invariant under a translation, so there are fewer sites of the later level that depend only on $F$ than there are sites in $F$. The balance is a gain in volume, so such configurations are unlikely on each of these levels. But if there were an order-invariant measure, they would occur on arbitrarily high levels. The proof is in Appendix~\ref{app:lattice}.

\subsubsection{What changes in the continuum}
In the universe \eqref{eq:frw} let $\mathcal V(y)$ be the volume of the past of an event at conformal time $y$, and recall that $V(y)$ is the volume below time $y$ per unit of comoving volume. The argument above suggests to compare $\mathcal V$ with $V$. An unbounded ratio is not enough for a proof: the fluctuations of the Poisson process must be controlled, and $V$ must not grow too fast from one level to the next. For $a(t)=t^s$ from $t=0$, with $0\le s<1$, where $\mathcal V/V$ is proportional to $t^{d(1-s)}$, both can be done (Section~\ref{sec:nohistory}). For $a(t)=t$ the ratio stays bounded, and another idea is needed (Section~\ref{subsec:critical}).

\part{Born one event at a time: when is there a list of births?}\label{part:one}
\section{Two clear cases: slow expansion, and a horizon with infinite elapsed volume}\label{sec:nohistory}
We now prove Theorem~\ref{thm:nobirth}, except for one case, which is completed in Section~\ref{subsec:bounded}. Then we prove Theorem~\ref{thm:threshold}(2), the positive answer for universes of infinite elapsed volume with a horizon. Passing to conformal time $\dd\eta=\dd t/a$, the causal order becomes that of Minkowski space, and $X$ is a Poisson process of intensity $\varrho(\eta)\dd\eta\dd x$ \label{ix:rho}with $\varrho=a^{\bar d}$, $\bar d=d+1$. Put
\[
V(y)=\int_{\eta<y}\varrho\,\dd\eta,\qquad \mathcal V(y)=\omega_d\int_{\eta<y}\varrho(\eta)(y-\eta)^d\dd\eta,
\]
where $\omega_d$ is the volume of the unit ball. We call the conformal time of a point its \label{ix:height}\emph{height}. So $V(y)$ is the volume below height $y$ per unit of comoving space, and \label{ix:calV}$\mathcal V(y)$ is the volume of the whole past of a single point at height $y$.

Suppose that $\dot a$ is bounded for $t\ge t_1$. Then $a$ grows at most linearly, so $\eta$ is unbounded above, and $\abs{(\log\varrho)'}=\bar d\abs{\dot a}\le C$ on some half-line $[\eta_1,\infty)$. The growth rate $1/\ell=\varrho/V=(\log V)'$ satisfies $(1/\ell)'=(1/\ell)\bigl((\log\varrho)'-1/\ell\bigr)$. Hence $1/\ell$ is bounded by a constant $\kappa_1$ on $[\eta_1,\infty)$, and $\log\ell$ is Lipschitz there. Consequently
\begin{equation}\label{eq:regular}
V(y+\delta)\le e^{\kappa_1\delta}V(y),\qquad \mathcal V(y)\ge\omega_dV(y-1)\qquad(y\ge\eta_1,\ \delta\ge0).
\end{equation}
The proof of Theorem~\ref{thm:nobirth} distinguishes two cases, according to whether $\ell$ is unbounded or bounded at late times. The first case contains the static universe and $a=t^s$ with $-1/d<s<1$. The second contains $a=t$.

\subsection{If few events have small pasts, first births escape}\label{subsec:counting}
For a finite nonempty down-set $D\subset X$ and a Borel set $B\subset\R^d$ let $p_D(B)$ be the probability that the first birth of $D$ has its position in $B$, and let $s_K(B)$ be the supremum of $p_D(B)$ over the down-sets $D$ with at least $K$ elements. There are countably many finite down-sets, so this is a random variable, and its law does not change if $B$ is translated. If one removes the last element of a uniform linear extension of $D$, the first element does not change (for $\abs D\ge2$), and the rest is a uniform linear extension of a random down-set with $\abs D-1$ elements. So it is enough to consider the sets $D$ with exactly $K$ elements. If $s_K(B)\to0$ almost surely for every bounded $B$, then first births escape uniformly, as stated in Theorem~\ref{thm:nobirth}. Moreover $X$ then has no order-invariant measure: conditioning on the set of the first $K$ births shows that $\PP(x_1\in B)\le s_K(B)$ for every $K$ and $B$. (Brightwell and \L{}uczak exclude births by such uniform bounds in~\cite[Proposition~6.2 and Example~6]{BLfixed}.) As $s_K(B)$ decreases with $K$, it suffices to prove for every bounded $B$ that
\begin{equation}\label{eq:source-goal}
\inf_K\EE\,s_K(B)=0 .
\end{equation}
We average over translations of $B$ with Lemma~\ref{lem:count}. In~\cite[Section~13.3]{VignaliA}, one counts instead the places from which a first birth can come; the average gives a sharper inequality.

Let $\mathsf W_K$ be the set of events of $X$ whose past, themselves included, has at most $K$ elements. It contains every down-set with $K$ elements. Let $\mathsf m_K$ be the mean number of its elements per unit of comoving volume. By the Mecke formula,
\begin{equation}\label{eq:mK}
\mathsf m_K=\int\varrho(\eta)\,\PP\bigl(\mathrm{Poisson}(\mathcal V(\eta))\le K-1\bigr)\dd\eta=\EE V(Y_K),
\end{equation}
where $Y_K$ is the lowest height at which the past of the point at position $0$ contains $K$ events, with $Y_K=\eta_+$ if there is none. It is estimated as follows: for every height $y$ and every integer $1\le K\le\frac12\mathcal V(y)$
\begin{equation}\label{eq:mK-bound}
\mathsf m_K\le V(y)+\int_y^{\eta_+}e^{-\mathcal V/8}\dd V .
\end{equation}
Indeed $\PP(Y_K>u)=\PP(\mathrm{Poisson}(\mathcal V(u))\le K-1)\le e^{-\mathcal V(u)/8}$ for $u\ge y$, by Chernoff's bound. Counting alone gives the following criterion, for every expansion.

\begin{proposition}\label{prop:counting}
Let the expansion be arbitrary, with finite pasts. For every integer $K\ge1$ and every Borel set $B\subset\R^d$, with $0\cdot\infty=0$,
\[
\EE\,s_K(B)\le\abs B\,\frac{\mathsf m_K}K .
\]
In particular, if $\liminf_K\mathsf m_K/K=0$, then almost surely first births escape uniformly and $X$ carries no order-invariant measure.
\end{proposition}
\begin{proof}
If $\abs B=0$, almost surely no event has its position in $B$. Let $\mathsf m_K<\infty$. We may take $\abs D=K$. Let $\Lambda>0$, and for $y\in\R^d$ let $q_\Lambda(y)$ be the supremum of $p_D(B+y)$ over the down-sets $D$ with $K$ elements and positions within $\Lambda$ of $y$, and zero if there is none. Its law does not depend on $y$. For $y\in[-M,M]^d$ all these $D$ are contained in the set of the elements of $\mathsf W_K$ over $[-M-\Lambda,M+\Lambda]^d$, which is finite almost surely. Lemma~\ref{lem:count} gives $K\int_{[-M,M]^d}q_\Lambda(y)\dd y\le\abs B\,\abs U$ for their union $U$. Take expectations: $(2M)^dK\,\EE q_\Lambda(0)\le\abs B(2M+2\Lambda)^d\,\mathsf m_K$. Let $M\to\infty$, and then $\Lambda\to\infty$ by monotone convergence.
\end{proof}

\begin{corollary}[Bounded volume]\label{cor:bounded}
If $V$ is bounded, then almost surely $X$ carries no order-invariant measure.
\end{corollary}
\begin{proof}
Here $\mathsf m_K\le\sup V$ for all $K$.
\end{proof}
So an infinite universe that produces a finite volume per unit of space cannot be born one event at a time, with or without a horizon. If the future of an event has finite volume, this also follows from Lemma~\ref{lem:BL}(2), because $X$ then has no infinite chain. In this case there is no Gibbs birth either: such an order has maximal elements, and the time of a maximal element would have to be uniform on a half-line. If futures have infinite volume, as for $a=e^{-t}$ from an initial time, there is exactly one homogeneous birth in parallel up to the unit of time, which may be random and independent of everything else, and it ends in finite time (Theorem~\ref{thm:bounded}).

The criterion also settles expansions for which light travels, in comoving distance, farther and farther while the elapsed volume grows by a constant factor. Recall that $\ell$ is regarded as a function of $v=\log V$.

\begin{proposition}[Unbounded causal length]\label{prop:unbounded}
Let causal pasts have finite volume and $V\to\infty$, and suppose that $\limsup_{v\to\infty}\ell(v)=\infty$ and that for some $c>0$
\begin{equation}\label{eq:nofall}
\ell(v')\ge c\,\ell(v)\,e^{-(v'-v)/(2d)}\qquad\text{for all large }v\le v' .
\end{equation}
Then almost surely first births escape uniformly and $X$ carries no order-invariant measure.
\end{proposition}
The condition~\eqref{eq:nofall} holds if $\abs{\dd\log\ell/\dd v}\le C/v$ at late times. It also holds in the class (U) of Section~\ref{subsec:classF}, where $\ell$ is of the order of the conformal time.

Compare with Theorem~\ref{thm:nobirth}. Since $\bar d\dot a\,\ell=1-\dd\log\ell/\dd v$, the derivative $\dot a$ is essentially bounded at late times in the class (U), and also if $\abs{\dd\log\ell/\dd v}\le C/v$ and $\ell$ is bounded away from zero at late times; if moreover $t$ ranges over $(0,\infty)$, that theorem already applies. The proposition adds expansions for which $\ell$ oscillates, such as $\ell(v)=v^{\sin(\log\log v)}$ for large $v$. Here $\abs{\dd\log\ell/\dd v}\le2/v$ and $\limsup\ell=\infty$, but $\liminf\ell=0$ and $\dot a$ is unbounded.
\begin{proof}
Let $\eta(v)$ be the height at which $\log V=v$. Let $v$ be large, $L=\ell(v)\ge1$ and $v'\ge v$. By~\eqref{eq:nofall} light travels at least the distance $c_1\ell(v')$ between the levels $v'$ and $v'+1$. So the past of a point of height $\eta(v'+1)$ contains all points of height at most $\eta(v')$ within this horizontal distance, and
\[
\mathcal V(\eta(v'+1))\ge c_2\,e^{v'}\ell(v')^d\ge2c_3\,e^{v}L^d\,e^{(v'-v)/2} .
\]
Let $K=\lfloor\frac12\mathcal V(\eta(v+1))\rfloor$, which is at least $\frac12c_3e^vL^d$ if $v$ is large. By~\eqref{eq:mK-bound}
\[
\mathsf m_K\le e^{v+1}+\int_v^\infty e^{v'+1}\exp\bigl(-\tfrac14c_3e^vL^de^{(v'-v)/2}\bigr)\dd v'\le Ce^v ,
\]
and $\mathsf m_K/K\le C'L^{-d}$. Let $v\to\infty$ along a sequence with $\ell(v)\to\infty$. Proposition~\ref{prop:counting} applies.
\end{proof}

\subsection{Slow expansion: no list when pasts outgrow the volume}\label{subsec:slow}
\begin{proof}[Proof of Theorem~\ref{thm:nobirth} when $\ell$ is unbounded at late times]
Choose heights $y_m\to\infty$ along which $\ell\to\infty$. As $\log\ell$ is Lipschitz, there are lengths $\delta_m\to\infty$ such that $\delta_m$ times the maximum of $1/\ell$ over $[y_m-\delta_m,y_m]$ tends to zero. Then $V(y_m-\delta_m)\ge(1-o(1))V(y_m)$, and heights below $y_m-\delta_m$ contribute to $\mathcal V(y_m)$ with a factor at least $\omega_d\delta_m^d$. Hence
\begin{equation}\label{eq:pastlarge}
\frac{V(y_m)}{\mathcal V(y_m)}\ \longrightarrow\ 0 .
\end{equation}
This is the fact that drives the proof: the past of a late event is much larger than the volume below it per unit of space.

By~\eqref{eq:regular} $\mathcal V\ge cV$ at large heights, so $\int_{y_m}^\infty e^{-\mathcal V/8}\dd V\le8/c$. Let $K=\lfloor\frac12\mathcal V(y_m)\rfloor$, which tends to infinity by~\eqref{eq:pastlarge}. By~\eqref{eq:mK-bound} $\mathsf m_K\le V(y_m)+8/c=o(K)$, and Proposition~\ref{prop:counting} applies.
\end{proof}

\begin{corollary}[Powers]\label{cor:powers}
Let $a=t^s$ from $t=0$, $0\le s<1$, and $R_N=N^{(1-s)/(d+1)}$. There are constants $c,C>0$, which depend on $d$ and $s$, such that for all $r>0$ and $N\ge1$
\[
c\min\Bigl(1,\frac r{R_N}\Bigr)^d\le\EE\,\sup\bigl\{p_D(B(0,r)):\abs D\ge N\bigr\}\le C\min\Bigl(1,\frac r{R_N}\Bigr)^d .
\]
\end{corollary}
In $3+1$ dimensions the smallest scale at which the first birth among $N$ events can be localized, near a place fixed in advance and on average, is thus of order $N^{1/4}$ in a static universe, $N^{1/8}$ with radiation and $N^{1/12}$ with matter; for $a=t$ it is only $(\log N)^{1/2}$ (Theorem~\ref{thm:order}).
\begin{proof}
We may take $N$ to be an integer. Here $V(y)=c_1y^{1+s\bar d/(1-s)}$ and $\mathcal V(y)=c_2y^{\bar d/(1-s)}$, so $\mathcal V/V=c_3y^d$ is increasing. Let $\mathcal V(y)=2N$, so that $y$ is of order $R_N$. The integral in~\eqref{eq:mK-bound} is at most $8V(y)/\mathcal V(y)\le4V(y)$, so $\mathsf m_N\le5V(y)\le CNR_N^{-d}$. By Proposition~\ref{prop:counting} this gives the upper bound. For the lower bound let $D_z$ be the set of events in the past of the point $(y,z)$. Then $\abs{D_z}\ge N$ with probability at least $\frac12$, as the median of a Poisson variable of mean $2N$ is at least $2N-1$. All positions in $D_0$ have norm at most $y$. By translation invariance
\begin{align*}
&\int_{\abs z\le2y}\EE\bigl[p_{D_z}(B(0,r));\abs{D_z}\ge N\bigr]\dd z\\
&\qquad=\EE\Bigl[\int_{\abs z\le2y}p_{D_0}(B(-z,r))\dd z;\abs{D_0}\ge N\Bigr]\\
&\qquad\ge c\min(r,y)^d .
\end{align*}
So for some $z$ the integrand is at least $c\min(1,r/y)^d$, and the supremum is not smaller.
\end{proof}

\subsection{Linear expansion: where counting is not enough}\label{subsec:critical}
Still under the assumptions of Theorem~\ref{thm:nobirth}, if $\ell$ is bounded at late times, then $V/\mathcal V$ is bounded above and below at late times, for example for $a=t$, where both volumes grow like $e^{\bar dy}$, and counting alone gives nothing: it bounds $\EE\,s_K(B)$ by a constant that need not be small. What helps is that a uniform linear extension of a large set flattens as one looks at earlier and earlier births. We shall see in Section~\ref{sec:nolist} that, for every sufficiently large down-set $D$, the set of its first births at a suitable scale has as small a density as we like. The counting argument then applies to this set. The proof is given in Section~\ref{subsec:bounded}, with the same tool as that of the nonexistence part of Theorem~\ref{thm:threshold}.

\subsection{If the elapsed volume is infinite, an event horizon or a finite space gives a list}\label{sec:horizon}
We prove Theorem~\ref{thm:threshold}(2) and treat finite space with the same construction. With a horizon, almost surely the events that precede a member of a given infinite chain form an infinite down-set in which each event is comparable to all but finitely many others. An observer at rest may see only finitely many events, although $V$ and the age of the universe are infinite: with $\chi=\eta_+-\eta$, this is the case for $a=\chi^{-1}(\log(1/\chi))^{-p}$ near $\chi=0$ if $\frac1{\bar d}<p\le1$, since $\int\chi^da^{\bar d}\dd\eta<\infty$. An infinite down-set in which each event is comparable to all but finitely many others is easy to enumerate, and countably many of them cover the universe. The following statement assembles the enumerations.

\begin{proposition}\label{prop:assembly}
Let $P$ be the union of a finite or countable family of infinite down-sets $Y_1,Y_2,\dots$ such that every $x\in Y_i$ is incomparable to only finitely many elements of $Y_i$. Then $P$ carries a faithful order-invariant measure.
\end{proposition}
If a single $Y_i$ is enough, this is~\cite[Corollary~7.2]{BLfixed}, a case of their Theorem~7.1. The second part of that theorem, applied to $Y_1$ only, already gives the existence of an order-invariant measure of $P$. What the union of countably many $Y_i$ adds is that the measure is faithful.

\begin{proof}
Fix weights $w_i>0$ of sum one and a linear extension of each $Y_i$ of order type $\N$. Let $A_{i,n}$ consist of the first $\lceil w_in\rceil$ elements of $Y_i$, and put $D_n=\bigcup_{i\le\sqrt n}A_{i,n}$. This is a down-set of $P$, and $w_1n\le\abs{D_n}\le n+\sqrt n$.

\emph{No mass escapes.} Let $u$ be an admissible sequence of length $k$ with set of elements $A$, fix $m$, and let $n$ be so large that $A\subset D_n$, $m\le\sqrt n$ and $w_1n>k$. Let $F_m$ be the set of minimal elements of $(Y_1\cup\dots\cup Y_m)\setminus A$. It is finite: an element of $F_m$ that lies in $Y_i$ is minimal in $Y_i\setminus A$, and these minimal elements are pairwise incomparable elements of $Y_i$. The set $B=(A_{1,n}\cup\dots\cup A_{m,n})\setminus A$ is a down-set of $D_n\setminus A$ whose minimal elements belong to $F_m$. By Lemma~\ref{lem:contraction}, the element that follows $u$ in a uniform linear extension of $D_n$ lies in $F_m$ with probability at least
\[
\frac{\abs B}{\abs{D_n\setminus A}}\ \ge\ 1-\frac{n\sum_{i>m}w_i+\sqrt n}{w_1n-k}.
\]
The limit of this lower bound as $n\to\infty$ tends to one as $m\to\infty$. If the family is finite, all indices stay in its range; when $m$ is the last one, $B=D_n\setminus A$ and the probability is one. For fixed $u$ the law of the next element is therefore tight in $n$.

\begin{sloppypar}\emph{Passage to the limit.} After a diagonal extraction, the limit $f(u)$ of $\nu^{D_n}(u\text{ comes first})$ exists for every admissible $u$. Tightness gives $\sum_zf(u,z)=f(u)$. Two admissible sequences with the same elements have equal probabilities under $\nu^{D_n}$, hence in the limit, so Lemma~\ref{lem:BL}(1) yields an order-invariant measure.\end{sloppypar}

\emph{Every element is born.} Applying Lemma~\ref{lem:contraction} to $A_{i,n}\setminus A\subset D_n\setminus A$, we see that the element following $u$ lies in $Y_i$ with conditional probability at least $\lim_n(w_in-k)/(n+\sqrt n)=w_i$, whatever the past $u$. Hence almost surely infinitely many elements of $Y_i$ are born. If $x\in Y_i$ were never born, no successor of $x$ would be born either. The elements of $Y_i$ that are born would then be predecessors of $x$ or incomparable to $x$, and there are finitely many of these. So $x$ is born almost surely.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}(2)]
Almost surely the following hold: $X$ is locally finite; the past of every point of the spacetime contains finitely many points of $X$ (it suffices to know this for a countable dense set of points, since every point lies in the past of one of them); and every cylinder $(\eta_+-r,\eta_+)\times B(q,r')$ with $q\in\mathbb Q^d$ and rational $r,r'>0$ contains infinitely many points of $X$, because its volume is infinite.

For any $z=(\eta,y)$ the set of the points $(s,q)$ with $\abs{q-y}<s-\eta$ contains such a cylinder. Hence any $x\in X$ is the bottom $c_1$ of an infinite chain $c_1\prec c_2\prec\cdots$ in $X$, $c_n=(\eta_n,x_n)$, with $\abs{x_{n+1}-x_n}<\eta_{n+1}-\eta_n$ for all $n$. Since $\abs{x_n-x_m}\le\abs{\eta_n-\eta_m}$ and $\eta_n<\eta_+<\infty$, the positions $x_n$ converge to some $p\in\R^d$. Moreover $\eta_n\to\eta_+$, since otherwise the chain would accumulate in the spacetime. Let
\[
Y=\{z\in X: z\preceq c_n\text{ for some }n\}.
\]
This is an infinite down-set containing $x$, and $\abs{q-p}\le\eta_+-s$ for every $(s,q)\in Y$.

We claim that each $z_0=(\eta,y)\in Y$ is incomparable to only finitely many elements of $Y$. Since $z_0\preceq c_{n-1}$ for large $n$, we have $\abs{y-x_n}<\eta_n-\eta$. Since also $\abs{x_n-p}\le\eta_+-\eta_n$, the number $\delta=\eta_+-\eta-\abs{y-p}$ is positive. If $(s,q)\in Y$ does not lie above $z_0$, then
\[
s-\eta\le\abs{q-y}\le(\eta_+-s)+(\eta_+-\eta-\delta),
\]
that is, $s\le\eta_+-\delta/2$. Put $h=\eta_+-\delta/4$. The segment from $q$ to $p$, or $q$ itself if $\abs{q-p}\le\delta/4$, contains a point $q'$ with $\abs{q'-p}\le\delta/4$ and $\abs{q-q'}\le h-s$. Choose finitely many points $q_j$ such that every point of the ball of radius $\delta/4$ about $p$ is within $\delta/8$ of one of them. Then $(s,q)$ lies in the past of one of the points $(h+\delta/8,q_j)$, which belong to the spacetime because $h+\delta/8<\eta_+$. These finitely many pasts contain finitely many points of $X$. This proves the claim.

There is one such set $Y$ for each $x\in X$, and together they cover $X$. Proposition~\ref{prop:assembly} concludes the proof.
\end{proof}

In finite space no horizon is needed if $V\to\infty$.

\begin{corollary}[Finite space]\label{cor:finite}
Let space be a flat torus instead of $\R^d$, with causal pasts of finite volume and $V\to\infty$. Then almost surely the sprinkling carries a faithful order-invariant measure.
\end{corollary}

If $V$ is bounded, the sprinkling of a torus is a finite set, and its uniform linear extension answers the question.

\begin{proof}
If $\eta_+=\infty$, an event lies above all events that are lower by more than the diameter of the torus, and below all those that are higher by more than this diameter. It is therefore incomparable to finitely many events only, and Proposition~\ref{prop:assembly} applies with the single set $Y_1=X$. In this case the result is~\cite[Corollary~7.2]{BLfixed}. If $\eta_+<\infty$, the proof of Theorem~\ref{thm:threshold}(2) above applies without change, with distances and segments in the torus.
\end{proof}

In finite space there may be only one order-invariant measure. In infinite space there are infinitely many as soon as there is one (Proposition~\ref{prop:neveralone}).
\begin{proposition}\label{prop:one-torus}
Let space be a flat torus of diameter $\delta$, with causal pasts of finite volume, $V\to\infty$ and $\eta_+=\infty$, and suppose that
\begin{equation}\label{eq:thin-top}
\liminf_{y\to\infty}\frac{V(y)-V(y-\delta)}{V(y)}=0 .
\end{equation}
Then almost surely the sprinkling carries exactly one order-invariant measure. It is faithful and extremal.
\end{proposition}
Condition~\eqref{eq:thin-top} holds if $\ell$ tends to infinity at late times, because $\log V$ then grows by a quantity that tends to zero while light crosses the torus. So it holds for static space, for $a=t^s$ with $0<s<1$, and for radiation followed by matter. It fails if $\ell$ remains bounded. For expansions of the class \textup{(R)} with $\blur<\infty$ there are then uncountably many extremal measures (Proposition~\ref{cor:torus-many}). If $\blur=\infty$, there is again exactly one in the large class (W) of expansions, which contains $a=t$ and all expansions of the class \textup{(R)} (Theorem~\ref{thm:torus-W}). With a horizon and $V\to\infty$ there are uncountably many extremal order-invariant measures, on a torus as well (Corollary~\ref{cor:many-lists}). When the number of elements incomparable to a given one is bounded, uniqueness is~\cite[Theorem~8.1]{BLfixed}. Under the hypotheses of the proposition this number is finite but need not be bounded, and finiteness alone does not suffice~\cite[Example~5]{BLfixed}; condition~\eqref{eq:thin-top} takes the place of the bound.
\begin{proof}
Choose $y_1<y_2<\cdots$ tending to infinity along which the ratio in~\eqref{eq:thin-top} tends to zero. Let $S_i$ be the set of events of height at most $y_i$, $n_i$ its cardinality and $r_i$ the number of events with height in $[y_i-\delta,y_i]$. By the law of large numbers for the Poisson process, almost surely $n_i/V(y_i)$ and $(n_i-r_i)/V(y_i-\delta)$ tend to the volume of the torus, so $r_i=o(n_i)$.

Let $D$ be a down-set with $n_i$ elements. If $D\ne S_i$, then $D$ has an element of height greater than $y_i$. Its past contains all events of height less than $y_i-\delta$, so they all belong to $D$. In both cases $\abs{D\triangle S_i}=2\abs{S_i\setminus D}\le2r_i$. By Lemma~\ref{lem:compare}(3) the first $k$ births of uniform linear extensions of $D$ and of $S_i$ have laws at distance at most $2kr_i/(n_i-k)$, whatever $D$ is. Under an order-invariant measure the law of the first $k$ births is the mean over $D=\Xi_{n_i}$ of these laws. So it is the limit of the laws of the first $k$ elements of uniform linear extensions of $S_i$ as $i\to\infty$, and there is at most one order-invariant measure. By Corollary~\ref{cor:finite} there is a faithful one. It is extremal, since every order-invariant measure is a mixture of extremal ones.
\end{proof}

Return now to infinite space. The remaining expansions have infinite elapsed volume and no horizon, and their $\dot a$ is not bounded. For those among them that are nearly linear at late times the birth blur decides. The next section says for which expansions it is finite; Sections~\ref{sec:descent} to~\ref{sec:beginning} prove that it decides.

\section{Which expansions have a finite birth blur?}\label{sec:reading}
Which universes of cosmology can be born one event at a time? For an expansion that is nearly linear at late times Theorem~\ref{thm:threshold}(1) answers: those with $\blur<\infty$. Before we prove this theorem, in Sections~\ref{sec:descent} to~\ref{sec:beginning}, we say what its condition means. We first translate $\blur<\infty$ into conditions on the scale factor $a(t)$. The result is an integral without derivatives, volumes or dimension. It cannot be replaced by a comparison with one critical expansion, and its value cannot be known from the past (Section~\ref{sec:limits}). We then ask what the answer says about the content of the universe. Besides Theorem~\ref{thm:threshold} and Section~\ref{sec:nohistory}, this section uses the second case of Theorem~\ref{thm:nobirth}, whose proof is completed in Section~\ref{subsec:bounded}, and, in Table~\ref{tab:cosmology} and in remarks, a few later results. Until Section~\ref{sec:limits} the later proofs use from it only Lemmas~\ref{lem:reading} and~\ref{lem:regular-a}, which are proved here directly.

\subsection{Reading the birth blur from the scale factor}
If $\dot a$ varies slowly and stays away from zero, $\ell$ is close to $1/(\bar d\dot a)$, and the birth blur is finite exactly when $\int^\infty\dd t/(a\dot a)$ is. The next lemma says how slowly.

\begin{lemma}\label{lem:reading}
Suppose that $t$ is unbounded above, that causal pasts have finite volume, and that for large $t$ the function $\dot a$ is locally Lipschitz, $\dot a\ge c>0$ and
\[
\Bigl|\frac{\dd\log\dot a}{\dd\log a}\Bigr|\le\frac{C}{\log a}\qquad\text{almost everywhere.}
\]
Then $V\to\infty$, and for large $v$ we have $\ell=\frac1{\bar d\dot a}\bigl(1+O(1/\log a)\bigr)$, $\ell$ is bounded and $\abs{\dd\log\ell/\dd v}\le C'/v$. Moreover $\blur$ is finite if and only if $\int^\infty\dd t/(a\dot a)<\infty$. If in addition $\ell$ is bounded at early times, the expansion belongs to the class \textup{(R)}.
\end{lemma}
\begin{proof}
Integrating the hypothesis gives $c\le\dot a\le C(\log a)^{C}$. In particular $a\to\infty$. Take $u=a$ as a variable. Since $\dd V=a^d\dd t=u^{\bar d-1}\dd u/\dot a$, an integration by parts gives
\[
V=\frac{a^{\bar d}}{\bar d\dot a}+\mathcal I+O(1),\qquad
\mathcal I=\int^a\frac{u^{\bar d-1}}{\bar d\dot a}\,\frac{\dd\log\dot a}{\dd\log u}\,\dd u .
\]
The part $u\le\sqrt a$ of $\mathcal I$ is $O(a^{\bar d/2})$, because $\dot a\ge c$, and this is negligible compared with $a^{\bar d}/(\dot a\log a)$. On $[\sqrt a,a]$ the logarithmic derivative is at most $2C/\log a$, and this part is at most $\frac{2C}{\bar d\log a}V$. Hence $V=\frac{a^{\bar d}}{\bar d\dot a}(1+O(1/\log a))$, which tends to infinity, and dividing by $a^{\bar d}$ gives the formula for $\ell$. It also gives $v\sim \bar d\log a$. Finally $\dd\log a^{\bar d}/\dd\eta=\bar d\dot a$ and $\dd v/\dd\eta=1/\ell$, so
\[
\frac{\dd\log\ell}{\dd v}=1-\bar d\dot a\,\ell=O(1/\log a)=O(1/v),
\]
and $\ell^2\dd v=\ell\dd\eta=\ell\dd t/a$ is comparable to $\dd t/(a\dot a)$.
\end{proof}

The next lemma says what \emph{nearly linear} means for the scale factor, and when $\ell$ stays bounded.

\begin{lemma}\label{lem:regular-a}
Suppose that causal pasts have finite volume.
\begin{enumerate}
\item The expansion is nearly linear at late times if and only if $t$ is unbounded above and, for some $C$ and almost every large $t$,
\[
\Bigl|\frac{t\dot a}a-1\Bigr|\le\frac C{\log t} .
\]
\item Let the expansion be nearly linear at late times. Then $\ell$ is bounded at late times if and only if $a\ge ct$ at late times for some $c>0$. This is the case if $\blur<\infty$, in particular if there is a horizon. If $\ell$ is not bounded at late times, then $\blur=\infty$, and almost surely $X$ carries no order-invariant measure.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $r=V/a^d=\ell a$. As $\dd V=a^d\dd t$, almost everywhere $(\log V)^{\cdot}=1/r$, $\dot r=1-d\ell\dot a$ and $\dd\log\ell/\dd v=1-\bar d\ell\dot a$.

(1) Let the expansion be nearly linear at late times. Then $\ell\dot a=\frac1{\bar d}+O(1/v)$, hence $\dot r=\frac1{\bar d}+O(1/v)$. If $t$ were bounded, $r$ would be bounded below by a positive number at late times and $\log V=\int\dd t/r$ would be bounded, which is excluded. So $t\to\infty$ and $r=(1+o(1))t/\bar d$, which gives $v=(\bar d+o(1))\log t$. Integrating once more, $r=\frac t{\bar d}(1+O(1/\log t))$. Therefore $t\dot a/a=t\ell\dot a/r=1+O(1/\log t)$.

Conversely, the condition gives $a=t^{1+o(1)}$ and $(ta^d)^{\cdot}=\bar d a^d(1+O(1/\log t))$. Since $\int_{t_0}^ta^d(\log s)^{-1}\dd s=O(ta^d/\log t)$, it follows that $V=\frac1{\bar d}\,ta^d(1+O(1/\log t))$. So $V\to\infty$, $v$ is comparable to $\log t$, and $1-\bar d\ell\dot a=1-(t\dot a/a)(1+O(1/\log t))=O(1/v)$.

(2) In both directions $r=\ell a=\frac t{\bar d}(1+O(1/\log t))$, so $\ell$ is bounded at late times if and only if $t/a$ is. For large $v$ and $v'\in[v,2v]$ we have $\ell(v')\ge c\,\ell(v)$, so $\ell(v)^2\le\frac Cv\int_v^{2v}\ell^2\dd v'$ and $\ell(v)\le\frac Cv\int_v^{2v}\ell\dd v'$. If $\blur$ or $\eta_+$ is finite, $\ell$ thus tends to zero, and $\blur<\infty$ in the second case as well. The last claim is Proposition~\ref{prop:unbounded}, because $\ell(v')\ge c\,\ell(v)(v/v')^C$ for large $v\le v'$, which implies~\eqref{eq:nofall}.
\end{proof}
In both directions of~(1) we have $V=\frac1{\bar d}\,ta^d(1+O(1/\log t))$. So, for an expansion that is nearly linear at late times, $\ell\,\dd\eta=Va^{-(d+2)}\dd t$ is comparable to $t\,a^{-2}\dd t$ at late times, whether or not $t$ is bounded below, and $\blur$ is finite if and only if $\int^\infty t\,a^{-2}\dd t$ is.
For $a(t)=t(\log(e+t))^p$, $p\ge0$, the hypotheses of Lemma~\ref{lem:reading} hold and $\ell\to1/\bar d$ as $t\to0$. As $\int^\infty\dd t/(a\dot a)$ behaves like $\int^\infty\dd t/(t(\log t)^{2p})$, the birth blur is finite exactly for $p>\frac12$. There is a horizon exactly for $p>1$. In terms of the comoving Hubble radius $r_H=1/\dot a$ and of the number $N_a=\log a$ of e-folds,
\[
\text{horizon}\iff\int^\infty r_H\dd N_a<\infty,\qquad\blur<\infty\iff\int^\infty r_H^2\dd N_a<\infty .
\]
Table~\ref{tab:cosmology} collects the usual examples.

\begin{table}[t]
\centering\tabstyle
\caption{As the expansion becomes faster, a list becomes possible before an event horizon appears. Dimension $3+1$, from the slowest expansion to the fastest; $L=\log(e+t)$.}
\label{tab:cosmology}
\begin{tabular}{@{}llllL{112pt}@{}}
\toprule
 & & Event & & Scale at which the first of\\
Scale factor $a(t)$ & Birth blur & horizon & List & $N$ births can be placed\\
\midrule
$1$ (static space) & infinite & no & no & $N^{1/4}$\\
$t^{1/2}$ (radiation) & infinite & no & no & $N^{1/8}$\\
$t^{2/3}$ (matter) & infinite & no & no & $N^{1/12}$\\
$t$ & infinite & no & no & $(\log N)^{1/2}$\\
\addlinespace
$tL^p$, $0<p<\frac12$ & infinite & no & no & $(\log N)^{1/2-p}$\\
$tL^p$, $p=\frac12$ & infinite & no & no & $(\log\log N)^{1/2}$\\
$tL^p$, $\frac12<p\le1$ & finite & \textbf{no} & \textbf{yes} & bounded, of order $\blur^{1/2}$\\
$tL^p$, $p>1$ & finite & yes & yes & bounded, of order $\blur^{1/2}$\\
\addlinespace
$t^s$, $s>1$ & finite & yes & yes & \\
$e^t$, $t>0$ (de Sitter space) & finite & yes & yes & \\
\bottomrule
\end{tabular}
\tabnotes{``Yes'' and ``no'' hold almost surely. The scales are comoving lengths, up to constant factors that depend on the expansion and not on $N$. They say how close to a place fixed in advance the first birth among at least $N$ events can be kept, on average over sprinklings, with a probability that does not tend to zero (Corollaries~\ref{cor:powers} and~\ref{cor:rates}, Theorem~\ref{thm:order}). Empty cells: we prove no scale.}
\end{table}

\subsection{A criterion that uses only the age and the scale factor}
In cosmic time $V(t)=\int_0^ta(s)^d\dd s$ if $t$ ranges over $(0,\infty)$, and $\ell\,\dd\eta=V\,a^{-(d+2)}\dd t$, because $\dd\eta=\dd t/a$. The statements below use these forms.
\begin{proposition}\label{prop:tdta}
Suppose that $t$ ranges over $(0,\infty)$, that $V$ is finite and tends to infinity, and in~(3) also that causal pasts have finite volume.
\begin{enumerate}
\item For $0<t_0<t_1$,
\begin{equation}\label{eq:hardy}
\int_{t_0}^{t_1}\frac{t-t_0}{a(t)^2}\,\dd t\le \bar d\int_{t_0}^{t_1}\frac{V(t)-V(t_0)}{a(t)^{d+2}}\,\dd t .
\end{equation}
\item If $a$ is eventually nondecreasing, then
\[
\int^\infty\ell\,\dd\eta<\infty\iff\int^\infty\frac{t\,\dd t}{a(t)^2}<\infty .
\]
\item For an expansion that is nearly linear at late times, $\blur$, $\int^\infty\dd t/(a\dot a)$ and $\int^\infty t\,a^{-2}\dd t$ are finite or infinite together, and $X$ almost surely carries an order-invariant measure if and only if they are finite.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $F=t-t_0$, $W=V(t)-V(t_0)=\int_{t_0}^ta^d$ and $z=Fa^d/W$. The function $G=F^{2+2/d}W^{-2/d}$ vanishes at $t_0$, and
\[
G'=-\frac2d\,z^{2/d}(z-\bar d)\,\frac F{a^2}.
\]
The numbers $z-\bar d$ and $\bar d^{-1-2/d}-z^{-1-2/d}$ have the same sign, so their product is nonnegative. Multiply it by $z^{2/d}$: $\frac{z-\bar d}z\le \bar d^{-1-2/d}z^{2/d}(z-\bar d)$, and
\[
\frac F{a^2}-\bar d\,\frac W{a^{d+2}}=\frac{z-\bar d}z\,\frac F{a^2}\le\bar d^{-1-2/d}z^{2/d}(z-\bar d)\,\frac F{a^2}=-\frac d2\,\bar d^{-1-2/d}\,G' .
\]
Integrate and use $G(t_0)=0\le G$.

(2) Note that $\ell\dd\eta=Va^{-(d+2)}\dd t$. If $a$ is nondecreasing on $[t_a,\infty)$, then $V(t)\le V(t_a)+t\,a(t)^d\le Ct\,a(t)^d$ for large $t$, which gives one implication. The other follows from~\eqref{eq:hardy} and does not need monotonicity.

(3) Such an expansion is eventually increasing, since $\bar d\dot a\,\ell=1-\dd\log\ell/\dd v$, and its proper time is unbounded above by Lemma~\ref{lem:regular-a}(1). As $\dd\log\ell/\dd v\to0$, moreover, $\bar d\dot a\,\ell\to1$ almost everywhere, and $\ell\dd\eta=\ell\dd t/a$. The last assertion is Theorem~\ref{thm:threshold}(1).
\end{proof}
Part~(3) remains true when $t$ ranges over any interval that is unbounded above, if causal pasts have finite volume. Indeed, by the proof of Lemma~\ref{lem:regular-a}, $V=(1+o(1))\,ta^d/\bar d$ and $t\dot a/a\to1$ almost everywhere at late times, so $\ell\,\dd\eta$, $\dd t/(a\dot a)$ and $t\,a^{-2}\dd t$ are comparable; the last assertion is Theorem~\ref{thm:threshold}(1).

For expansions that are nearly linear at late times, $t/a(t)$ is, up to bounded factors, the comoving size of the region that has been able to exchange signals since the time $t/2$. One adds its square each time the age is multiplied by $e$. Inequality~\eqref{eq:hardy} is of the type of Hardy's inequality with a power of the function in the denominator, studied by Beesack~\cite{Beesack}. We have not found the equivalence between $\blur<\infty$ and the convergence of $\int^\infty t\,a^{-2}\dd t$ stated in the literature. The integral itself is not new. For the metric $\dd r^2+g(r)^2\dd\theta^2$ on $\R^n$, March~\cite{March} proved that nonconstant bounded harmonic functions exist if and only if $\int^\infty g^{n-3}(r)\int_r^\infty g^{1-n}(s)\dd s\dd r<\infty$. Exchanging the order of integration, one sees that for $n=d+3$ this is the finiteness of $\int^\infty\ell\dd\eta$, and for $n=3$ it is that of $\int^\infty t\,a^{-2}\dd t$, if $g$ is comparable to $a$ at late times; near $r=0$ the function $g$ must be modified, and it must be smooth, for the metric to be defined on $\R^n$. The threshold $t(\log t)^{1/2}$ is thus also that of March's criterion for bounded harmonic functions, for every $n\ge3$. Grigor'yan and Saloff-Coste~\cite[Remark~6.9, (6.13)]{GSC} state the criterion already in this order of integration, and give its history, to which Losev, March and Murata contributed. We know of no direct correspondence between the two problems.

\begin{corollary}\label{cor:compare}
Consider expansions of the class \textup{(R)}.
\begin{enumerate}
\item If $\tilde a\ge ca$ at late times for some $c>0$ and $\blur(a)<\infty$, then $\blur(\tilde a)<\infty$: a faster expansion cannot prevent the birth.
\item Let $L_1=\log t$ and $L_{i+1}=\log L_i$. For $a=t(L_1\cdots L_{k-1})^{1/2}L_k^q$ at late times, where $q\ge0$ if $k=1$, an order-invariant measure exists if and only if $q>\frac12$.
\item If $\blur<\infty$, then $a(t)/(t(\log t)^{1/2})\to\infty$. The converse is false.
\end{enumerate}
\end{corollary}
\begin{proof}
(1) and (2) follow from Proposition~\ref{prop:tdta}; in (2) the integral is $\int^\infty y^{-2q}\dd y$ with $y=L_k$, and the expansion belongs to the class \textup{(R)} by Lemma~\ref{lem:reading}. In (3), $v\,\ell(v)^2\le C\blur(v,2v)\to0$ by the bound on $\dd\log\ell/\dd v$, while $a^{\bar d}=V/\ell$ gives $t=\int a\dd\eta=\int e^{v/\bar d}\ell^{d/\bar d}\dd v\sim \bar d e^{v/\bar d}\ell^{d/\bar d}$ and hence
\begin{equation}\label{eq:aequiv}
a(t)=(1+o(1))\,\frac t{\bar d\,\ell(\bar d\log t)} .
\end{equation}
The expansions of (2) with $k=2$ and $0<q\le\frac12$ show that the converse fails.
\end{proof}

\subsection{Brief contractions: where the criterion fails}\label{subsec:contractions}
Theorem~\ref{thm:threshold}(1) is stated for expansions that are nearly linear at late times, and some hypothesis is needed. On $(\eta_-,\eta_+)=(-1,0)$ let $\varrho=\abs\eta^{-\bar d}$, except on disjoint intervals of length $8^{-n}$ around $-2^{-n}$, $n\ge2$, where $\varrho$ dips, as a locally Lipschitz function, to a value at most $8^{-n}$ on half of the interval. The total volume is still infinite, and there is a horizon. By Theorem~\ref{thm:threshold}(2) there is a faithful order-invariant measure. Yet $\ell=V/\varrho$ is at least $c8^n$ on a set of length $8^{-n}/2$, so $\blur=\int\ell\dd\eta=\infty$. During a brief contraction $\ell$ is huge, but births cannot spread faster than light. This suggests cutting $\ell$ off at one, but it matters in which integral. The condition $\int^\infty\min(1,\ell)^2\dd v<\infty$ is not the right one, since it forgets how far light travels during the contraction. For example, for $v\ge2$ let $\ell(v)$ be the sum of $1/v$ and of triangular bumps of height $2j^3$ on the intervals $[j,j+j^{-2}]$, $j\in\N$, and start the expansion at an initial time. This integral is finite. But light travels at least the distance $j-1$ between the levels $j-1$ and $j$. So for $v\ge3$ the past of a point of level $v$ has volume $\mathcal V\ge c\,e^vv^d$. With $K=\lfloor\frac12ce^vv^d\rfloor$ we get $\mathsf m_K\le Ce^v$ from~\eqref{eq:mK-bound}, and there is no order-invariant measure. In terms of conformal time the cut-off gives $\int\min(1,\ell)\dd\eta=\int\min(\ell,\ell^2)\dd v$, which is infinite in this example. We do not know whether the convergence of this integral is the right condition in general.

\subsection{What a list requires of the contents of the universe}\label{sec:consequences}
Which contents of the universe allow it to be born one event at a time? Suppose that the expansion is eternal and that, from some time $t_0$ on,
\begin{equation}\label{eq:nec}
H=\frac{\dot a}a>0\quad\text{is nonincreasing}.
\end{equation}
For $d\ge2$ and a smooth spatially flat universe in general relativity, that $H$ does not increase is the null energy condition for the total content; that $H$ stays positive says that the expansion never stops. As $a$ is only locally Lipschitz, we choose for $H$ its nonincreasing representative and put $\dot a=aH$ everywhere. We keep the assumption that causal pasts and $V$ are finite.

\begin{proposition}\label{prop:nec}
Assume~\eqref{eq:nec} and $\liminf_{t\to\infty}\dot a=0$. Then there is no event horizon, and almost surely $X$ carries no order-invariant measure.
\end{proposition}

\begin{proof}
The argument is that of Section~\ref{subsec:slow}, but $\dot a$ need not be bounded. Since $H$ is monotone, there are $t_n\to\infty$ with $\dot a(t_n)=1/(2L_n)$ and $L_n\to\infty$. Write $a_n=a(t_n)$, $y_n=\eta(t_n)$ and $H_n=H(t_n)=1/(2a_nL_n)$; then $H_n\to0$. As $\partial_\eta(1/a)=-H\ge-H_n$ after $t_n$, we have
\[
a_n\le a\le2a_n\qquad\text{for }y_n\le\eta\le y_n+L_n .
\]
In particular $y_n+L_n<\eta_+$, since $t$ is bounded on this window. So $\eta_+=\infty$.

By Proposition~\ref{prop:counting} it remains to find $K_n\to\infty$ with $\mathsf m_{K_n}=o(K_n)$, where $\mathsf m_K$ is given by~\eqref{eq:mK}.

\emph{Choice of $K_n$.} Let $\mathcal V_n=\mathcal V(y_n+L_n/2)$ and $K_n=\lfloor\frac12\mathcal V_n\rfloor$. Heights below $y_n$, and heights in the first half of the window, give
\[
\mathcal V_n\ge c\,L_n^dV(y_n),\qquad \mathcal V_n\ge c\,(a_nL_n)^{\bar d}=c'H_n^{-\bar d}.
\]
Since $V(y_n+L_n)\le V(y_n)+2^{\bar d}a_n^{\bar d}L_n$, it follows that $V(y_n+L_n)\le CL_n^{-d}\mathcal V_n$. So the first term in~\eqref{eq:mK-bound} for $y=y_n+L_n/2$, and the part of the integral over the window, are $o(K_n)$.

\emph{Later heights.} By Tonelli's theorem $\mathcal V$ is locally absolutely continuous, and almost everywhere \[ \frac{\dd\mathcal V}{\dd t}=\frac{d\,\omega_d}{a(t)}\int_{s<t}\bigl(\eta(t)-\eta(s)\bigr)^{d-1}a(s)^d\dd s . \] Let $t$ be after the middle of the window, which comes at least $a_nL_n/2=1/(4H_n)$ later than $t_n$, and keep only the times $s\in[t-1/(4H_n),t]$. There $H\le H_n$, so $a(t)\ge a(s)\ge e^{-1/4}a(t)$ and $\eta(t)-\eta(s)\ge(t-s)/a(t)$. This gives $\dd\mathcal V/\dd t\ge cH_n^{-d}$ with $c=\omega_de^{-d/4}4^{-d}$. Let $\theta$ be $H_n$ times the time elapsed since the middle of the window. After the window $\theta\ge\frac14$, $\mathcal V\ge c\,\theta H_n^{-\bar d}$ and $a\le2a_ne^{\theta}$. As $\dd V=\varrho\dd\eta=a^d\dd t$, this part of the integral is at most
\[
(2a_n)^dH_n^{-1}\int_{1/4}^\infty\exp\bigl(d\theta-\tfrac18c\,\theta H_n^{-\bar d}\bigr)\dd\theta .
\]
Since $H_n^{-1}=2a_nL_n\ge a_n$ and $H_n^{-1}\to\infty$, this tends to zero.
\end{proof}

If there is matter, another component of positive energy density must eventually dominate it, for a list as for a horizon.

\begin{corollary}\label{cor:darkenergy}
Let $d=3$ and $3H^2=\rho_m+\rho_X$, where $0<\rho_m\le Ca^{-2-\epsilon}$ for some $\epsilon>0$ and the sign of $\rho_X$ is not prescribed. Assume~\eqref{eq:nec}. If $X$ carries an order-invariant measure with positive probability, or if there is an event horizon, then from some time on $\rho_X\ge c\,a^{\epsilon}\rho_m>0$ for some $c>0$.
\end{corollary}

For dust $\epsilon=1$ and for radiation $\epsilon=2$. The component $\rho_X$ contains everything that is not ordinary matter. Under these hypotheses it is positive from some date on and eventually dominates; it may still tend to zero. This is a necessary condition in a model where the spacetime is given. It is not a prediction about our universe: nothing says that our universe must be born in this way.

\begin{proof}
By Proposition~\ref{prop:nec}, $\dot a\ge c'>0$ at late times. Hence $a\to\infty$ and $\rho_m+\rho_X=3\dot a^2/a^2\ge3c'^2a^{-2}$. As $\rho_m\le Ca^{-2-\epsilon}$, we get $\rho_X\ge2c'^2a^{-2}$ at late times, and $a^{-2}\ge C^{-1}a^\epsilon\rho_m$.
\end{proof}

\subsection{Exponential potentials: a threshold for the slope}\label{subsec:potentials}
Dark energy is often modeled by a scalar field that rolls down a potential. For exponential potentials the answer is a number.

\begin{proposition}\label{prop:slope}
Let $d\ge2$ and $8\pi G=1$. Consider a spatially flat universe with a canonical scalar field $\phi$ of potential $U=U_0e^{-\lambda\phi}$, $U_0>0$, $\lambda\ge0$, and finitely many fluids without interaction, of constant equations of state $w_i\in(-1+\frac2d,1]$ and densities $\rho_i\ge0$, for example radiation, and matter if $d\ge3$. Suppose that it is expanding at one time, that $t$ ranges over $(0,\infty)$ and that causal pasts have finite volume. Then almost surely $X$ carries an order-invariant measure if and only if
\[
\lambda<\lambda_c=\frac2{\sqrt{d-1}} .
\]
For $\lambda<\lambda_c$ there is an event horizon, and for $\lambda\ge\lambda_c$ $\dot a$ is eventually bounded.
\end{proposition}
The proof is in Appendix~\ref{app:potentials}. For $d=3$ the threshold is $\sqrt2$. The dynamics is classical~\cite{CLW,Halliwell}, and $\lambda_c$ is also the slope below which the scaling solution of the field alone accelerates~\cite{CLW} and below which there is a horizon~\cite{Rudelius}; for one fluid with a constant equation of state, that a horizon exists exactly when the expansion accelerates is shown in~\cite{FKMP,HKS}. In this family the birth of an infinite universe one event at a time and the existence of an event horizon impose the same condition. The interval between the two criteria, which exists for $t(\log t)^p$, is not visited by exact exponentials. It is visited by potentials of class $C^2$ that are positive with negative derivative on $\R$ and equal to $\phi^pe^{-\lambda_c\phi}$ for large $\phi$, with $\frac12<p\le1$: for these $\dot a$ is of order $(\log a)^p$ (Proposition~\ref{prop:logpotential}). For exact exponentials, a fluid of positive density with $w_i=-1+\frac2d$, such as matter when $d=2$, can be allowed too; the criterion remains the same, but at $\lambda=\lambda_c$ the derivative $\dot a$ is then unbounded and $a$ is of order $t(\log t)^{1/2}$ (Proposition~\ref{prop:edge}). For $\lambda=0$ the field contributes a cosmological constant and, unless it is at rest, a component proportional to $a^{-2d}$. In this case the sprinkling has order-invariant measures. For every $\lambda$ with $0\le\lambda<\lambda_c$ it also has uncountably many homogeneous births in parallel at each rate, by Theorem~\ref{thm:parallel}(2), since there is a horizon and $V\to\infty$. For $d=3$, one fit of the spatially flat model, to the baryon acoustic oscillation data of DESI DR2 combined with Planck distance priors, the supernovae of DES Y5 and a nucleosynthesis prior, gives $\lambda=0.698^{+0.173}_{-0.202}$ at the $68.3\,\%$ level~\cite[Table~I]{Slope}; other combinations of data give other values. If the model held forever, this interval would lie below the threshold, where there is a horizon and an infinite universe can be born one event at a time. As above, this is a condition within a model, for infinite space and births one at a time.

\section{One argument for both answers: births under a barrier that spreads like heat}\label{sec:descent}
For expansions of the class (R), whether an infinite universe can be born one event at a time will now be decided by a single argument. In Section~\ref{sec:nolist} it proves the nonexistence part of Theorem~\ref{thm:threshold}, with a bound on how fast first births escape, and completes the proof of Theorem~\ref{thm:nobirth}; in Section~\ref{sec:distribution} it gives existence, with every limiting distribution of births.

\emph{Idea.} Let a finite down-set $D$ be ordered uniformly at random, and suppose that its first $e^v$ births, approximately, \label{ix:phi}fit under a \emph{barrier}: over the position $x$, in a ball that grows with $v$, they reach at most the height where $V=e^v\varphi_v(x)$, up to a small margin; farther away much less is asked (Definition~\ref{def:under}). Then, with overwhelming probability, the first $e^{v-1}$ births fit under the barrier $\varphi_{v-1}$, as soon as
\[
-\partial_v\varphi\ge\ell^2\Delta\varphi
\]
with a small margin, that is, as soon as $\varphi$ is a strict supersolution of the heat equation read towards the past, provided that the margin dominates the second time derivative and the other errors in~\eqref{eq:ceilgain}, under the conditions of size and slope of Definition~\ref{def:ceiling}. Here $v$ indexes the barrier; the point of the barrier over $x$ is at the level $v+\log\varphi_v(x)$.

Why this equation? Give the events labels in $[0,1]$, uniform among those that increase along the order, and let $\psi$ be a smooth function close to the labels. Cut the region into small boxes, each at rest with respect to $\nabla\psi$, that contain the same mean number of events. In each box the labels are confined to an interval whose length is, in suitable units, the Lorentzian length $\abs{\nabla\psi}$ of the gradient. So one expects the logarithm of the volume of the labelings close to $\psi$ to be $\int\log\abs{\nabla\psi}\dd\mu$, up to small errors and a term that does not depend on $\psi$, where $\mu$ is the intensity of the sprinkling. Theorem~\ref{thm:volume} proves what we need of this: a lower bound for the volume of all labelings and upper bounds for families of them, which together imply that a uniform labeling is close to a near-maximizer. Formally, at a smooth interior maximizer the current $\varrho\,(\psi_\eta,-\nabla_x\psi)/\abs{\nabla\psi}^2$ has divergence zero, by the Euler--Lagrange equation. If $\psi$ is proportional to $e^v$ on the surface $V=e^v\varphi_v(x)$, then for expansions of the class (R) and slowly varying $\varphi$ this current is, to leading order, proportional to $(\varphi,\ell\nabla\varphi)$. As $\partial_\eta=\ell^{-1}\partial_v$, its divergence vanishes when $\partial_v\varphi+\ell^2\Delta\varphi=0$; the exact formula is~\eqref{eq:divergence}. For the quadrant this equation appears, as a heuristic, in~\cite[(2.4)]{VignaliA}. The total time for which this heat equation runs is the birth blur $\blur$. If $\blur=\infty$, the barrier sinks to zero, and there is no room left for a first birth in a bounded region. If $\blur<\infty$, we can start from a barrier whose total mass is close to one. A set of about $e^v$ events under a barrier of volume $e^v(1+o(1))$ must fill it, once we know that few of them are far away. This approximate filling determines the law of every finite prefix. Figure~\ref{fig:barrier} shows what is left of the same limiting distribution in the two cases, when it is prescribed later and later.

\begin{figure}[tb]
\centering
\includegraphics{figures/barrier}
\caption{With infinite blur no room is left for a first birth near any given place; with finite blur there is room. The masses $0.7$ and $0.3$, at $x=-4$ and $x=4$ (dashed lines), are prescribed as limiting distribution at the level $J$; the curves show what remains of them at level $0$, for $J=15$, $255$ and $4095$. Left, $\ell=(1+v)^{-1/4}$: the later the start, the lower the highest point of the barrier, and the barrier tends to zero everywhere. Right, $\ell=(1+v)^{-3/4}$, as in Figure~\ref{fig:two}: the curves converge, and both masses remain visible. The curves are exact solutions of $-\partial_v\varphi=\ell^2\Delta\varphi$ for $d=1$. These are main terms only: the barriers of Section~\ref{sec:nolist} carry corrections and are used at high levels. The barrier is a function with which births are compared; the figure does not say that births diffuse.}
\label{fig:barrier}
\end{figure}

Only a bound from one side is needed, for which strict supersolutions with such a margin suffice. In this section and the next we do not describe the typical set, and we do not prove convergence to a diffusion.

\subsection{Volume estimates: how much room each approximate shape has}\label{sec:volume}\label{subsec:volume-statement}
The argument needs one quantitative fact. It says how the volume of the set of increasing labelings of a large region splits according to the approximate shape of the labeling. We prove it once, in a form that covers all later uses.

\label{ix:OQ}For a finite ordered set $Q$ let $\mathcal O(Q)$ be the set of nondecreasing maps $Q\to[0,1]$ and $Z(Q)$ its volume. If $Q$ has $n$ elements and $e(Q)$ linear extensions, $Z(Q)=e(Q)/n!$. Space is $\R^d$, or a flat torus of side between $N^{-\delta}$ and $N^{\delta}$; $N$ is a large parameter and $\delta>0$ a small one. The process $X$ is Poisson with intensity $\mu=\varrho(\eta)\dd\eta\dd x$.

For a function $\psi$ of $(\eta,x)$ write $\abs{\nabla\psi}=(\psi_\eta^2-\abs{\nabla_x\psi}^2)^{1/2}$ when $\psi_\eta\ge\abs{\nabla_x\psi}$, with $\log0=-\infty$, and $\abs{\nabla\psi}_e$ for the Euclidean length. Put
\[
\varepsilon=\frac1{1000\bar d^2},\qquad \alpha=N^{-10\varepsilon}.
\]

\begin{definition}\label{def:tame}
A region $R=\{b(x)<\eta<c(x)\}$, where $b$ and $c$ are Lipschitz with constant at most one, is \label{ix:tame}\emph{tame} if its diameter is at most $N^{\delta}$ and if on its $N^{-5\varepsilon}$-neighborhood $\log\varrho$ is Lipschitz and
\[
N^{1-\delta}\le\varrho\le N^{1+\delta},\qquad \abs{(\log\varrho)'}\le N^{\delta}.
\]
A function $\psi$ is \emph{admissible} if on the $2\alpha$-neighborhood of $R$ it is nondecreasing, of class $C^{1,1}$, with values in $[0,1]$, and
\[
\abs{\nabla\psi}_e\le N^{11\varepsilon},\qquad \abs{D^2\psi}\le N^{21\varepsilon},\qquad \abs{\nabla\psi}\ge N^{-11\varepsilon}.
\]
\end{definition}

The set $\{b\ge c\}$ is allowed, and $R$ may be thin. If $z\prec z'$ are in $R$, the segment from $z$ to $z'$ stays in $R$, because $b$ and $c$ have slope at most one. We write $N^{O(\delta)}$ for bounds whose exponent is at most $C\delta$ with $C$ depending on $\bar d$ only, and take $\delta\le\delta_0(\bar d)$ small enough for all comparisons with $\varepsilon$ below. In particular $\mu(R)\le N^{1+O(\delta)}$.

\begin{theorem}[Volume estimates]\label{thm:volume}
There are $\delta_0(\bar d)>0$ and $N_0(\bar d,\delta)$ such that the following holds for $\delta\le\delta_0$ and $N\ge N_0$. Fix a box $\mathfrak B$, the product of an interval of heights and a cube of space or the torus, of diameter at most $N^\delta$. There are a number $\alpha_*=\alpha_*(N,\bar d)$ with $\abs{\alpha_*}\le C\log N$ and, for every tame region $R\subset\mathfrak B$, a finite set $\mathcal K=\mathcal K_R$ of admissible functions, which do not depend on $X$. Every $\theta\in\mathcal K$ is defined on the $3\alpha$-neighborhood of $R$, with values in $[0,1]$ and $\abs{\nabla\theta}_e\le CN^{10\varepsilon}$, $\abs{D^2\theta}\le CN^{20\varepsilon}$ and $\abs{\nabla\theta}\ge N^{-10\varepsilon-3\delta}$ there. Put
\[
S[\psi]=\int_R\Bigl(\log\abs{\nabla\psi}-\frac1{\bar d}\log\varrho+\alpha_*\Bigr)\dd\mu .
\]
Outside an event for $X$ of probability at most $\exp(-N^{0.3})$ the following holds for all tame regions $R\subset\mathfrak B$ at once:
\begin{enumerate}
\item $\log Z(X\cap R)\ge S[\psi]-N^{1-\varepsilon}$ for every admissible $\psi$;
\item to every $\lambda\in\mathcal O(X\cap R)$ one can attach $\theta=\theta(\lambda)\in\mathcal K$, measurably, such that for every nonempty $\mathcal K'\subset\mathcal K$ the volume of $\{\lambda:\theta(\lambda)\in\mathcal K'\}$ is at most $\max_{\theta\in\mathcal K'}\exp(S[\theta]+N^{1-\varepsilon})$;
\item $\displaystyle\int_R\abs{\theta(\lambda)-\tau_\lambda}\dd\mu\le N^{1-\varepsilon}$ for every $\lambda\in\mathcal O(X\cap R)$, where $\tau_\lambda(z)=\sup\{\lambda_x:x\in X\cap R,\ x\preceq z\}$ and $\sup\varnothing=0$.
\end{enumerate}
Moreover, let $R\subset\mathfrak B$ be tame and let $s$ be a nondecreasing Borel function on $R$ with values in $(0,1]$. Outside an event of probability at most $\exp(-N^{0.4})$, which depends on $R$ and $s$, the volume of $\{\lambda\in\mathcal O(X\cap R):\lambda\le s\}$ is at least $\exp(S[\psi]-N^{1-\varepsilon})$ for every admissible $\psi\le s-N^{-100\varepsilon}$.
\end{theorem}

The theorem excludes two events for $X$. The first serves for all tame regions at once. The second depends on $R$ and $s$, so these may not be chosen after seeing the sprinkling. Outside the first one, if $\lambda$ is uniform on $\mathcal O(X\cap R)$, then
\begin{equation}\label{eq:near-max}
\PP\bigl(S[\theta(\lambda)]<S[\psi]-4N^{1-\varepsilon}\text{ for some admissible }\psi\bigr)\le\exp(-2N^{1-\varepsilon})
\end{equation}
given $X$. Outside both, the same holds for $\lambda$ uniform on $\{\lambda\le s\}$, with $\psi$ as in the last statement of the theorem. The unknown constant $\alpha_*$ cancels in the difference $S[\theta]-S[\psi]$. So a labeling is unlikely to have a certain shape $\theta$ if there is a competitor $\psi$ for which the integral over $R$ of $\log\abs{\nabla\psi}$ with respect to $\mu$ is larger by $4N^{1-\varepsilon}$ than that of $\log\abs{\nabla\theta}$.

\emph{Example.} Take a static slab $0<\eta<1$ over a flat torus of volume one, with $\varrho=N$. On each vertical line Jensen's inequality gives $\int_0^1\log\abs{\nabla\psi}\dd\eta\le\int_0^1\log\psi_\eta\dd\eta\le0$, with equality for $\psi=\eta$. So, up to a small change near the two faces, \eqref{eq:near-max} says that uniform labels are close to the height $\eta$.

Parts (1)--(3) hold for all regions at once because they concern the volumes of sets of labelings attached to finitely many codes, and a small change of $R$ affects few points.

The idea is simple. Cut $R$ into small boxes, each at rest with respect to $\nabla\psi$, on which $\varrho$ is nearly constant. Their sizes are such that, once $\varrho$ is replaced by a constant in each box, all have the same mean number $\kappa$ of points. A Lorentz transformation and a dilation turn every box into the same standard box, so each contributes the same constant, up to the length of the interval of labels available to it. That length is $\abs{\nabla\psi}$ times the proper height of the box, which gives $S[\psi]$. For the lower bound one makes the boxes independent by deleting points; for the upper bound one forgets relations.

The proof is given in Appendix~\ref{app:volume}. It uses only Poisson fluctuations, the Brunn--Minkowski inequality and the invariance just described. The scheme, with codes, insertion of labels and an average over translations, is that of~\cite[Appendix~C.2]{VignaliA} for the square; here it is made uniform in the region and in the density, in every dimension.

\section{Nearly linear expansions, infinite blur: no list}\label{sec:nolist}
We now prove that an expansion of the class \textup{(R)} with $\blur=\infty$ has no order-invariant measure, which is the nonexistence part of Theorem~\ref{thm:threshold}(1) for these expansions, and we bound the speed at which first births escape. Sections~\ref{subsec:onestep} to~\ref{subsec:ceillemma} make the idea of Section~\ref{sec:descent} precise: births that fit under a barrier still fit under it, lowered, one step earlier. Then we count under a low barrier. At the end the same method completes the proof of Theorem~\ref{thm:nobirth}. The lemmas on barriers do not suppose that $\blur=\infty$, and Section~\ref{sec:distribution} uses them again for $\blur<\infty$.

\subsection{One step down: early births stay under a lower barrier}\label{subsec:onestep}
We compare the shape of a uniform labeling with a given function, which will describe the barrier. Labels and births are read in opposite directions: an event that is born early in spite of its height has a label that is too small. So births stay below a barrier if labels stay above the corresponding function.
For a function $W$ with timelike future-directed gradient put
\[
Y_W=\frac{(W_\eta,-\nabla_xW)}{W_\eta^2-\abs{\nabla_xW}^2}.
\]
The next lemma does not mention $X$. It says that a near-maximizer of the functional $S$ of Theorem~\ref{thm:volume} cannot lie much below a supersolution. For later use the inequality for $U$ is required only below a certain height: let $c^\circ\le c$ be the function $c$ or the minimum of $c$ and a constant, and $R^\circ=\{b<\eta<c^\circ\}$.
\begin{lemma}\label{lem:near-max}
Let $R=\{b<\eta<c\}$ be tame, let $\delta$ be small and $N$ large. Let $U$ be a continuous nondecreasing function on the $4\alpha$-neighborhood of $R$, and $\varepsilon_1\in(0,1)$. Suppose that where $U>\varepsilon_1$
\begin{enumerate}
\item $U$ is locally Lipschitz, $\abs{\nabla U}_e\le N^{2\delta}$ and $\abs{\nabla U}\ge N^{-6\varepsilon}$ almost everywhere, and $U-\varepsilon_1\le1$ on the $3\alpha$-neighborhood of $R$;
\item on $R^\circ$, $U$ is of class $C^{1,1}$, with bounded second derivatives, and $\operatorname{div}(\varrho Y_U)\le-e_1\varrho$ almost everywhere, with a number $e_1>0$.
\end{enumerate}
Let $\theta\in\mathcal K$ and $\psi=(1-N^{-5\varepsilon})k_\alpha*\max(\theta,U-\varepsilon_1)$, where $k_\alpha=\alpha^{-\bar d}k(\cdot/\alpha)$ with a fixed smooth probability density $k$ in the unit ball. This function is admissible. Suppose that $S[\theta]\ge S[\psi]-4N^{1-\varepsilon}$. Let $w=(U-\varepsilon_1-\theta)^+$, and let $\Phi$ be the integral of $w\varrho\abs{Y_U\cdot\nu}$ over the lower face of $R^\circ$, the graph of $b$ over $\{b<c^\circ\}$. Then
\[
e_1\int_{R^\circ}w\dd\mu\le\Phi+C\log N\,\mu(\{w>0\}\cap R\setminus R^\circ)+6N^{1-\varepsilon}.
\]
\end{lemma}
\begin{proof}
The function $\psi_0=\max(\theta,U-\varepsilon_1)$ is defined on the $3\alpha$-neighborhood of $R$, with values in $[0,1]$. As $U$ is continuous and $\abs{\nabla U}_e\le N^{2\delta}$ almost everywhere on the open set $\{U>\varepsilon_1\}$, the function $(U-\varepsilon_1)^+$ is locally Lipschitz. Hence so is $\psi_0=\max(\theta,(U-\varepsilon_1)^+)$, and almost everywhere $\nabla\psi_0$ is $\nabla\theta$, or $\nabla U$ at a point where $U>\varepsilon_1$. Hence $\abs{\nabla\psi}_e\le CN^{10\varepsilon}$ and $\abs{D^2\psi}\le C\alpha^{-1}N^{10\varepsilon}=CN^{20\varepsilon}$ on the $2\alpha$-neighborhood, and $\abs{\nabla(k_\alpha*\psi_0)}\ge k_\alpha*\abs{\nabla\psi_0}\ge N^{-10\varepsilon-3\delta}$ by the reverse triangle inequality. So $\psi$ is admissible. The function $\log\abs{\,\cdot\,}$ is concave on the cone of future timelike vectors, so by Jensen's inequality $\log\abs{\nabla(k_\alpha*\psi_0)}\ge k_\alpha*\log\abs{\nabla\psi_0}$. After a change of variables, replacing the right side by $\log\abs{\nabla\psi_0}=O(\log N)$ in the integral over $R$ costs at most $C\log N$ times the mass of the $\alpha$-neighborhood of $\partial R$ plus the variation of $\varrho$ over a distance $\alpha$, that is, at most $N^{1-8\varepsilon}$. The factor $1-N^{-5\varepsilon}$ costs at most $N^{1-4\varepsilon}$. Therefore
\[
-4N^{1-\varepsilon}\le S[\theta]-S[\psi]\le\int_{\{w>0\}}\log\frac{\abs{\nabla\theta}}{\abs{\nabla U}}\dd\mu+2N^{1-4\varepsilon}.
\]
Outside $R^\circ$ the integrand is at most $C\log N$. On $R^\circ$ we have $\dd\theta(Y_U)\ge\abs{\nabla\theta}/\abs{\nabla U}$ by the reverse Cauchy--Schwarz inequality, while $\dd U(Y_U)=1$. As $\log s\le s-1$, the integral over $R^\circ$ is at most
\[
\begin{aligned}
\int_{R^\circ\cap\{w>0\}}(\dd\theta-\dd U)(Y_U)\,\varrho&=-\int_{R^\circ}\dd w(Y_U)\,\varrho\\
&=\int_{R^\circ}w\operatorname{div}(\varrho Y_U)-\int_{\partial R^\circ}w\,\varrho\,Y_U\cdot\nu .
\end{aligned}
\]
The boundary integral is over the graphs of $b$ and $c^\circ$ over the open set $\{b<c^\circ\}$ only. To see this, let $F=w\varrho Y_U$ on $R^\circ$, with $F=0$ where $w=0$. Where $w>0$ we have $U>\varepsilon_1$, so there $F$ is bounded, with bounded first derivatives, by the bounds for $\nabla U$ and $D^2U$, and $F$ tends to zero where $w$ does. So $F$ is Lipschitz along every segment in $R^\circ$, and it has limits on the two graphs over $\{b<c^\circ\}$, which are meant in the boundary integral. Let $F_x$ be its spatial part, $\bar c=\max(b,c^\circ)$ and $h=\bar c-b$. The function $H(x)=\int_b^{\bar c}F_x\dd\eta=h\int_0^1F_x(b+\sigma h,x)\dd\sigma$ is locally Lipschitz, with a uniform constant where $h>0$, and hence everywhere, because $\abs H\le Ch$. It vanishes outside a bounded set or is periodic, so $\int\nabla\cdot H\dd x=0$, and $\nabla\bar c=\nabla b$ almost everywhere on $\{c^\circ\le b\}$. On the upper face $\nu$ is a future causal covector and $Y_U$ a future vector, so the flux there is nonnegative. The first integral is at most $-e_1\int_{R^\circ}w\dd\mu$.
\end{proof}

We apply this to the sprinkling. The conclusion is that uniform labels hardly fall below such a supersolution $W$: with high probability the integral over $R$ of the amount by which they lie below $W-\varepsilon_1$ is small compared with $N$, up to a term from the lower face, which vanishes if $W\le\varepsilon_1$ there.

\begin{proposition}\label{prop:onestep}
Fix a box as in Theorem~\textup{\ref{thm:volume}}, let $\delta$ be small and $N$ large. Outside the event of this theorem the following holds for all tame regions $R=\{b<\eta<c\}$ in the box and all functions $W$. Let $W$ be nondecreasing, of class $C^{1,1}$, with $\abs{\nabla W}_e,\abs{D^2W}\le N^\delta$ and $\abs{\nabla W}\ge N^{-\delta}$ on the $4\alpha$-neighborhood of $R$, and $W\le1$ on $R$. Suppose that for some $e_1\ge N^{-\delta}$
\[
\operatorname{div}(\varrho Y_W)\le-e_1\varrho\qquad\text{almost everywhere on }R .
\]
Let $\varepsilon_1\in(0,1)$, and let $\Phi$ be the integral of $(W-\varepsilon_1)^+\varrho\abs{Y_W\cdot\nu}$ over the lower face, the graph of $b$ over $\{b<c\}$; so $\Phi=0$ if $W\le\varepsilon_1$ there. Let $\lambda$ be uniform on $\mathcal O(X\cap R)$ and $\tau_\lambda(z)=\sup\{\lambda_x:x\in X\cap R,\,x\preceq z\}$. Then
\[
\PP\Bigl(\int_R(W-\varepsilon_1-\tau_\lambda)^+\dd\mu>2e_1^{-1}\Phi+N^{1-\varepsilon/4}\,\Big|\,X\Bigr)\le\exp(-N^{1-\varepsilon}).
\]
\end{proposition}
\begin{proof}
Lemma~\ref{lem:near-max} applies to $U=(1-N^{-5\varepsilon})W$ and $R^\circ=R$, for all $\lambda$ outside the exceptional set in~\eqref{eq:near-max}. Indeed $U\le1$ on the $4\alpha$-neighborhood of $R$, and $Y_U=(1-N^{-5\varepsilon})^{-1}Y_W$. So
\[
\int_R(U-\varepsilon_1-\theta(\lambda))^+\dd\mu\le e_1^{-1}\bigl((1-N^{-5\varepsilon})^{-1}\Phi+6N^{1-\varepsilon}\bigr).
\]
By Theorem~\ref{thm:volume}(3), replacing $\theta(\lambda)$ by $\tau_\lambda$ adds at most $N^{1-\varepsilon}$, and replacing $U$ by $W$ adds at most $N^{1-4\varepsilon}$.
\end{proof}

The barriers used below depend on the down-set $D$, which may itself depend on $X$. This is allowed, since the proposition holds for all regions and all functions at once.

We compare an arbitrary down-set, which may depend on $X$ in a complicated way, with all the points of $X$ in a fixed region.

\begin{lemma}\label{lem:sandwich}
Let $D$ be a finite down-set of an ordered set, $H$ an up-set and $Q$ a finite down-set of $H$ with $D\cap H\subset Q$. Then $\PP_D(\lambda_x\le\tau)\le\PP_Q(\lambda_x\le\tau)$ for $x\in D\cap H$ and $0\le\tau\le1$.
\end{lemma}
\begin{proof}
The set $D\cap H$ is an up-set of $D$ and a down-set of $Q$. Use Lemma~\ref{lem:compare}(4) and then~(1).
\end{proof}

\subsection{Barriers made of heat kernels}\label{subsec:ceilings}
We use $v=\log V$ as a coordinate instead of $\eta$, so that $\dd\eta=\ell\dd v$. We treat two classes of expansions together. The first is the class (R) of Definition~\ref{def:regular}. \label{ix:B}In class (B) $\ell_1\le\ell\le\ell_0$ and $\abs{\dd\log\ell/\dd v}\le C_0$ for large $v$, with $\ell_1>0$, and causal pasts have finite volume; nothing else is assumed at early times. This is the second case of Theorem~\ref{thm:nobirth}: there the growth rate $1/\ell$ lies between two positive constants at late times, and its logarithm is Lipschitz. Until Section~\ref{subsec:bounded} the reader may think of expansions of the class \textup{(R)} only.

In class (R) $\ell(v')/\ell(v)$ is bounded above and below for $v'\in[v/2,2v]$, and $\ell\ge v^{-C}$ for large $v$. The constants $c$, $C$, $K$ and the thresholds $v_0,y_0$ below depend only on $d$ and on four numbers: the bound $\ell_0$, the constant $C_0$ and the level $v_1\ge1$ in $\abs{\dd\log\ell/\dd v}\le C_0/v$ for $v\ge v_1$, and a positive lower bound for $\ell(v_1)$. We call these the \emph{constants of the class \textup{(R)}}. The estimates are thus uniform over all expansions that share them; in them we choose the origin of conformal time so that $V(0)=1$. In class (B) constants depend on $d,\ell_0,\ell_1,C_0$ and the level from which the bounds hold.

Let $\varphi_v(x)>0$ be locally of class $C^{1,1}$ in $(v,x)$. Here and below, inequalities between second derivatives are meant almost everywhere. Put
\[
\ell_*=\ell\bigl(v+\log\varphi_v(x)\bigr),\qquad p=1+\frac{\partial_v\varphi}\varphi,\qquad q=1-\ell_*^2\frac{\abs{\nabla\varphi}^2}{\varphi^2}.
\]
Thus $\ell_*$ is the value of $\ell$ at the height where $V=e^v\varphi_v(x)$. On an interval of levels $S$ on which $p>0$ for a given $x$, the equation
\begin{equation}\label{eq:S}
V(\eta)=e^S\varphi_S(x)
\end{equation}
has at most one solution $S=S(\eta,x)$, and $S\le v$ if and only if $V\le e^v\varphi_v(x)$. Where also $q>0$, its derivatives are $S_\eta=1/(p\ell_*)$ and $\nabla S=-\nabla\varphi/(p\varphi)$, taken at $(S,x)$, and its gradient is timelike and future-directed. Let $W=e^{S-y}$ for a number $y$. We have $\varrho=e^S\varphi/\ell_*$. By the chain rule, on functions of $(S,x)$ the derivative in $\eta$ at fixed $x$ is $(p\ell_*)^{-1}\partial_v$, and the gradient in $x$ at fixed $\eta$ is $\nabla-\frac{\nabla\varphi}{p\varphi}\,\partial_v$. This gives almost everywhere
\begin{equation}\label{eq:divergence}
\varrho Y_W=e^y\,\frac pq\,(\varphi,\ell_*\nabla\varphi),\qquad\operatorname{div}(\varrho Y_W)=\frac{e^y}{p\,\ell_*}\,\mathcal R[\varphi],
\end{equation}
\[
\mathcal R[\varphi]=\partial_v\Bigl(\frac{p\varphi}q\Bigr)+p\ell_*\nabla\cdot\Bigl(\frac{p\ell_*\nabla\varphi}q\Bigr)-\ell_*\frac{\nabla\varphi}\varphi\cdot\partial_v\Bigl(\frac{p\ell_*\nabla\varphi}q\Bigr).
\]
The main part of $\mathcal R[\varphi]$ is $\partial_v\varphi+\ell_*^2\Delta\varphi$. In class (R) $\ell_*$ is close to $\ell(v)$. In class (B) it need not be, and we ask for an inequality that holds with every number between $\ell_1^2$ and $\ell_0^2$ in place of $\ell_*^2$. Accordingly put
\[
\begin{aligned}
&\text{(R)}\quad\bar\ell_v=\ell(v),\quad\omega_v=\frac{1+\log v}v,\quad\mathcal S_v=\{\ell(v)^2\};\\
&\text{(B)}\quad\bar\ell_v=\ell_0,\quad\omega_v=1,\quad\mathcal S_v=[\ell_1^2,\ell_0^2].
\end{aligned}
\]
We need functions with $\mathcal R[\varphi]<0$. The next lemma compares $\mathcal R[\varphi]$, for sums of simple functions, with an expression that is easier to handle, and a barrier will be a function for which this expression is negative.

\begin{lemma}\label{lem:error}
Let $\varphi=\sum_\gamma\varphi_\gamma$ with $\varphi_\gamma>0$, or an integral of such functions against a finite measure that may be differentiated twice under the integral sign. Suppose that for some numbers $0\le\zeta_\gamma\le\xi_\gamma\le\xi_*$, with $\zeta_\gamma=\xi_\gamma$ in class \textup{(R)},
\[
\begin{gathered}
\bar\ell\,\abs{\nabla\varphi_\gamma}\le\zeta_\gamma^{1/2}\varphi_\gamma,\qquad\bar\ell^{\,2}\abs{D^2\varphi_\gamma}\le\xi_\gamma\varphi_\gamma,\\
\abs{\partial_v\varphi_\gamma}\le\xi_\gamma\varphi_\gamma,\qquad\bar\ell\,\abs{\nabla\partial_v\varphi_\gamma}\le\xi_\gamma^{3/2}\varphi_\gamma,
\end{gathered}
\]
and that $\abs{\log\varphi}\le\Lambda(1+\log v)$ with $\Lambda\ge1$. If $\xi_*$ is small enough and $v$ large, depending on $\Lambda$, then $p,q\ge\frac12$ and for some $s\in\mathcal S_v$
\[
\bigl|\mathcal R[\varphi]-\partial_v\varphi-s\Delta\varphi-\partial_v^2\varphi\bigr|\le C_e\Lambda\sum_\gamma\bigl(\xi_\gamma^2+\omega_v\zeta_\gamma\bigr)\varphi_\gamma .
\]
\end{lemma}
\begin{proof}
Let $\mathsf a=\ell_*^2\abs{\nabla\varphi}^2/\varphi^2=1-q$. The terms with $\partial_v^2\varphi/q$ coming from the first and the third term of $\mathcal R$ combine exactly, and
\[
\mathcal R[\varphi]=\partial_v\varphi+\partial_v^2\varphi+\frac{(\partial_v\mathsf a)\,p\,\varphi}{2q}+p\ell_*\nabla\cdot\Bigl(\frac{p\ell_*\nabla\varphi}q\Bigr).
\]
No second derivative in $v$ is left outside the displayed one. Let $\langle f\rangle$ be the mean of $f_\gamma$ with weights $\varphi_\gamma/\varphi$. We have $\ell_*\le2\bar\ell$, so $\abs{p-1}\le\langle\xi\rangle$ and $\mathsf a\le4\langle\zeta^{1/2}\rangle^2\le4\langle\zeta\rangle$, and a derivative of $\log\ell_*$ is at most $C\omega_v$ times the same derivative of $v+\log\varphi$. Therefore, with $\nabla p=\nabla\partial_v\varphi/\varphi-\partial_v\varphi\nabla\varphi/\varphi^2$,
\[
\begin{aligned}
\abs{\partial_v\mathsf a}+\ell_*\frac{\abs{\nabla\ell_*\cdot\nabla\varphi}}\varphi+\ell_*^2\frac{\abs{\nabla\varphi\cdot\nabla\mathsf a}}\varphi&+\ell_*^2\frac{\abs{\nabla\varphi\cdot\nabla p}}\varphi+\Bigl|\frac{p^2}q-1\Bigr|\,\frac{\ell_*^2\abs{\Delta\varphi}}\varphi\\
&\le C\bigl(\omega_v\langle\zeta\rangle+\langle\zeta^{1/2}\rangle\langle\xi^{3/2}\rangle+\langle\xi\rangle^2\bigr).
\end{aligned}
\]
So the last two terms of $\mathcal R[\varphi]$ differ from $\ell_*^2\Delta\varphi$ by at most $C(\omega_v\langle\zeta\rangle+\langle\xi^2\rangle)\varphi$, by Jensen's inequality in the form $\langle\zeta^{1/2}\rangle\langle\xi^{3/2}\rangle\le\langle\xi^{1/2}\rangle\langle\xi^{3/2}\rangle\le\langle\xi^2\rangle$ and $\langle\xi\rangle^2\le\langle\xi^2\rangle$. In class (B) take $s=\ell_*^2$. In class (R) $\abs{\ell_*^2-\ell^2}\le C\Lambda\omega_v\ell^2$, and $\ell^2\abs{\Delta\varphi}\le C\langle\xi\rangle\varphi=C\langle\zeta\rangle\varphi$.
\end{proof}

Up to the term $\partial_v^2\varphi$, which is small for the barriers that we use, a barrier is a strict supersolution of the heat equation read towards the past; those that we use in the class (R) are solutions up to corrections. The weights of its components measure how fast they vary over the length $\ell$. In~\eqref{eq:ceilgain} the last sum pays for the errors of Lemma~\ref{lem:error}, and the right side is the gain that the descent needs to keep births below the barrier.

\begin{definition}\label{def:ceiling}
Let $K\ge1$ and $C_1=C_e(K+12)$. A function $\varphi$, given with its components $\varphi_\gamma$ and their weights $\zeta_\gamma\le\xi_\gamma$, which may change with $v$, is a \emph{barrier} on an interval of levels if for these levels and $\abs x\le2v^4$ the hypotheses of Lemma~\ref{lem:error} hold for $\Lambda=K+12$,
\begin{equation}\label{eq:ceilsize}
e^{-1}v^{-K}\le\varphi_v\le e\,v^K,\qquad\abs{\partial_v^2\varphi}\le v^K\varphi,
\end{equation}
and
\begin{equation}\label{eq:ceilgain}
\mathcal L^*[\varphi]:=\sup_{s\in\mathcal S_v}\bigl(\partial_v\varphi+s\Delta\varphi\bigr)+\partial_v^2\varphi+C_1\sum_\gamma\bigl(\xi_\gamma^2+\omega_v\zeta_\gamma\bigr)\varphi_\gamma\le-\frac2{v^2}\,\varphi .
\end{equation}
In class (R), where $\zeta_\gamma=\xi_\gamma$, we call this number the weight.
\end{definition}

The condition~\eqref{eq:ceilgain} is homogeneous in $\varphi$, and $\mathcal L^*$ is subadditive when families of components are put together, while $\mathcal R$ is not. As long as $\abs{\log\varphi}\le(K+12)\log v$, Lemma~\ref{lem:error} gives $\mathcal R[\varphi]\le\mathcal L^*[\varphi]$.

For expansions of the class \textup{(R)} we need two barriers, which are made of heat kernels. The barrier of Lemma~\ref{lem:sinking} is low after a large blur; that of Lemma~\ref{lem:resting} has a mass close to one. Both are exact solutions of $-\partial_v\varphi=\ell^2\Delta\varphi$ to which a small positive function is added, multiplied by a factor $e^{E(v)}$ between one and two that decreases as $v$ grows. The growth of this factor on the way down is the gain that~\eqref{eq:ceilgain} asks for. \phantomsection\label{ix:Gs}Let $G_s(x)=(4\pi s)^{-d/2}e^{-\abs x^2/4s}$, so that $\partial_sG_s=\Delta G_s$. We shall also use the kernel $k_t$, $t\ge t_0$, of Lemma~\ref{lem:kernel}: a probability density with $\partial_tk_t=\Delta k_t$, whose heavy tail makes its logarithmic derivatives small.

\begin{lemma}[A sinking barrier]\label{lem:sinking}
Let the expansion belong to the class \textup{(R)}. For every $C'>0$ and every sufficiently large $K$ there are $A$ and $v_0$ with the following property, where $C_2=C'A^{d/2}$. Let $\kappa\in(0,1]$, let $J$ be larger than $v_0$ and $\kappa^{-1/K}$, and put
\[
t(v)=A\,\ell(J)^2+\blur(v,J+1),\qquad t_0=A\,\ell(J)^2 .
\]
For every positive measure $\nu$ on $\R^d$ of mass at most $C_2$ there is a barrier on the levels from $\max(v_0,\kappa^{-1/K})$ to $J+1$ of the form
\[
\varphi_v=e^{E(v)}\bigl(\kappa+k_{t(v)}*\nu\bigr),\qquad0\le E\le\log2,
\]
where, for given $K$ and $C'$, $E$ depends only on $v$, $J$ and the expansion.
\end{lemma}
\begin{proof}
Let $u=k_{t(v)}*\nu$ and $n=J+1-v$. The factor $e^E$ is defined by $E(J+1)=0$ and
\[
-E'=\mathsf D:=B\Bigl(\hat x^2+\hat x\,\frac{\log v}v+\Bigl(\frac{\log v}v\Bigr)^2\Bigr),\qquad\hat x(v)=\frac{1+\log(1+n/A)}{A+n}.
\]
The constants are chosen in the order $K$, $C_1$, $B$, $A\ge16d$, $C_2$, $v_0$. In this proof a prime is $\partial_v$. As $u'=-\ell^2\Delta u$, we have exactly
\begin{equation}\label{eq:sinkid}
e^{-E}(\partial_v+\ell^2\Delta+\partial_v^2)\varphi=(-\mathsf D+\mathsf D^2-\mathsf D')(\kappa+u)+\bigl(2\mathsf D\ell^2-(\ell^2)'\bigr)\Delta u+\ell^4\Delta^2u .
\end{equation}
Since $\abs{\hat x'}\le2\hat x/(A+n)$ and $\abs{(\log v/v)'}\le(\log v/v)/v$, we have $\abs{\mathsf D'}\le4\bigl(\frac1{A+n}+\frac1v\bigr)\mathsf D$. Also $\hat x\le1/A$.

\emph{Size.} The integral of $\mathsf D$ over the levels between $v_0$ and $J+1$ is at most $CB/A+CB(\log J)^3/J+CB(\log v_0)^2/v_0$, hence at most $\log2$ if $A\ge CB$ and $v_0$ is large. We have $\kappa\ge v^{-K}$ by assumption. For $v\ge J/2$, $u\le CC_2t_0^{-d/2}\le v^K$; for $v\le J/2$, $t(v)\ge cv\ell(v)^2$ and $u\le v^K$ again, if $K$ is larger than an exponent determined by the constants of the class \textup{(R)}.

\emph{Levels $v\ge J/2$.} Here $\ell(v)$ is comparable to $\ell(J)$ and $t(v)$ to $\ell(J)^2(A+n)$, so Lemma~\ref{lem:kernel} gives $\ell^i\abs{D^iu}\le(C\hat x)^{i/2}u$ for $i\le4$. The right side of~\eqref{eq:sinkid} is at most
\[
-\mathsf D\Bigl(1-\mathsf D-\frac4A-\frac4v\Bigr)(\kappa+u)+C\Bigl(\mathsf D\hat x+\frac{\hat x}v+\hat x^2\Bigr)u\le-\frac34\mathsf D(\kappa+u)+C\Bigl(\hat x^2+\frac{\hat x}v\Bigr)u .
\]
We take the two components $e^E\kappa$, of weight $\mathsf D+1/v$, and $e^Eu$, of weight $C(\hat x+\mathsf D+1/v)$, which is omitted if $\nu=0$; the bounds on mixed derivatives follow from $\partial_v(e^Eu)=-e^E(\mathsf Du+\ell^2\Delta u)$. The last sum in~\eqref{eq:ceilgain}, divided by $e^E$, is then at most
\[
CC_1\Bigl(\hat x^2+\hat x\frac{\log v}v+\Bigl(\frac{\log v}v\Bigr)^2\Bigr)(\kappa+u)+CC_1\Bigl(\mathsf D+\frac{\log v}v\Bigr)\mathsf D(\kappa+u).
\]
The first term is at most $(CC_1/B)\mathsf D(\kappa+u)$. If $B$ is large compared with $C_1$, then $A$ large compared with $B$, and then $v_0$ large, the total is at most $-\frac12\mathsf D\varphi\le-2v^{-2}\varphi$.

\emph{Levels $v\le J/2$.} Now $t(v)-t_0\ge\blur(v,\frac32v)\ge cv\ell(v)^2=:\underline t$, and $u$ is a mixture of functions $G_s*\nu$ with $s\ge\underline t$. The second part of Lemma~\ref{lem:kernel}, with $\kappa'=\kappa/C_2$, where we may assume $C_2>1$, gives $\abs{D^iu}\le C(\Lambda'/\underline t)^{i/2}(\kappa+u)$ with $\Lambda'\le1+\log^+(v^CC_2/\kappa)\le C\log v$, because $\kappa\ge v^{-K}$. Hence $\ell^i\abs{D^iu}\le(C\log v/v)^{i/2}(\kappa+u)$. We regard $\varphi$ as a single component, of weight $C(\log v/v+\mathsf D)$. As $n\ge J/2$, $\hat x\le C\log v/v$, so that $B(\log v/v)^2\le\mathsf D\le CB(\log v/v)^2$ and $\abs{\mathsf D'}\le C\mathsf D/v$. In~\eqref{eq:sinkid} and in~\eqref{eq:ceilgain} all terms other than $-\mathsf D(\kappa+u)$ are at most $CC_1(\log v/v)^2(\kappa+u)$ or $o(\mathsf D)(\kappa+u)$, and the conclusion is the same. The same bounds give $\abs{\partial_v^2\varphi}\le\varphi$.
\end{proof}

If the birth blur is finite, the heat equation runs only for a finite time, and the barrier can start at infinity from any positive measure $\beta$ of mass at most one.

\begin{lemma}[A barrier of mass close to one]\label{lem:resting}
Let the expansion belong to the class \textup{(R)} with $\blur<\infty$, and let \label{ix:sigma}$\sigma(v)=\blur(v,\infty)$. Let $\psi(x)=c_d(1+\abs x^2)^{-(d+3)/2}$, normalized to have integral one, and $\psi_\lambda(x)=\lambda^{-d}\psi(x/\lambda)$. There are $K$, $B$, $c_1>0$ and $C$ with the following property. Let $v_0\ge C$ and $1\le\lambda\le v_0^2$ be such that
\begin{equation}\label{eq:foot}
v\,\ell(v)^2\le c_1\lambda^2\quad\text{for }v\ge v_0,\qquad\sigma(v_0)\le v_0^{7/2}.
\end{equation}
Then for every positive measure $\beta$ on $\R^d$ of mass at most one
\[
\varphi_v^\beta=e^{E(v)}\Bigl(\beta*G_{\sigma(v)}+\frac{\psi_\lambda}{v^2}\Bigr),\qquad E(v)=B\int_v^\infty\Bigl(\frac{\log s}s\Bigr)^2\dd s,
\]
is a barrier on $[\frac12v_0,\infty)$. Its mass is $\abs\beta+O(\varepsilon_v)$ with
\[
\varepsilon_v=\frac{(\log v)^2}v .
\]
\end{lemma}
For a given expansion with $\blur<\infty$ one may take $\lambda=1$ and $v_0$ large, by~\eqref{eq:sigma} below. The freedom in $\lambda$ will serve when $\blur$ is large. The second condition in~\eqref{eq:foot} is used only in Section~\ref{sec:distribution}.
\begin{proof}
By the bound on $\dd\log\ell/\dd v$, $\ell(v)\le C\ell(v_0)$ for $v\in[\frac12v_0,v_0]$, so the first part of~\eqref{eq:foot} gives $v\,\ell(v)^2\le Cc_1\lambda^2$ for all $v\ge\frac12v_0$; also $\lambda\le v_0^2\le4v^2$ there. These are the only properties of $v_0$ and $\lambda$ that we use. By the bound on $\dd\log\ell/\dd v$ again
\begin{equation}\label{eq:sigma}
\frac{\ell(v)^2}{\sigma(v)}\le\frac Cv,\qquad\ell(v),\ \sigma(v)\ge v^{-C}\qquad(v\text{ large}),
\end{equation}
so $v\ell(v)^2\le C\sigma(v)\to0$. Let $u=\beta*G_\sigma$ and suppose $\beta\ne0$. With $M=(4\pi\sigma)^{-d/2}\ge u$ we have
\begin{equation}\label{eq:gauss}
\abs{D^iu}\le C\sigma^{-i/2}\Bigl(1+\log\frac Mu\Bigr)^{i/2}u\qquad(1\le i\le4).
\end{equation}
Indeed $\abs{D^iG_\sigma(z)}\le C\sigma^{-i/2}(1+\abs z^2/\sigma)^{i/2}G_\sigma(z)$. Split the convolution at $\abs z^2=4\sigma\log(M/u)$ and bound the outer part by $C\sigma^{-i/2}M(1+\log(M/u))^{i/2}u/M$. Let $w=u+\psi_\lambda/v^2$. For $\abs x\le2v^4$ we have $w\ge\psi_\lambda/v^2\ge v^{-C}$, and $M\le v^C$. As $s\mapsto s(1+\log^+(M/s))^{i/2}$ is increasing up to constants, \eqref{eq:sigma} and~\eqref{eq:gauss} give $\ell^i\abs{D^iu}\le\zeta^{i/2}w$ with $\zeta=C\log v/v$. The same holds for $\psi_\lambda/v^2$, since $\ell^i\abs{D^i\psi_\lambda}\le C(\ell/\lambda)^i\psi_\lambda$ and $\ell^2/\lambda^2\le Cc_1/v$. As $\partial_vu=-\ell^2\Delta u$, these bounds for $i=2,3$ also give the bounds on $\partial_v\varphi$ and $\nabla\partial_v\varphi$ required in Lemma~\ref{lem:error}, because $\abs{E'}=B(\log v/v)^2\le\zeta$ for large $v$. We regard $\varphi$ as one component of weight $C\zeta$.

The main part, divided by $e^E$, is
\[
E'w-\frac{2\psi_\lambda}{v^3}+\frac{\ell^2\Delta\psi_\lambda}{v^2}\le E'w-\frac{3\psi_\lambda}{2v^3},
\]
since $\ell^2\abs{\Delta\psi_\lambda}\le C(\ell/\lambda)^2\psi_\lambda\le\psi_\lambda/(2v)$ if $c_1$ is small. As $\partial_v^2u=\ell^4\Delta^2u-(\ell^2)'\Delta u$, the term $e^{-E}\partial_v^2\varphi$ is at most $C(\log v/v)^2w$ for $v\ge v_B$, with $C$ independent of $B$ (we take $v_0\ge2v_B$), and the last sum in~\eqref{eq:ceilgain} is at most $CC_1(\log v/v)^2\varphi$. A large $B$ gives~\eqref{eq:ceilgain}. The bounds~\eqref{eq:ceilsize} are clear, and $E(v)\le CB\varepsilon_v$.
\end{proof}

\subsection{Births stay under a barrier as it sinks}\label{subsec:ceillemma}
This is the difficult step announced in Section~\ref{subsec:ideas}. Over a large ball a down-set is compared with the barrier. Farther out, where a down-set may extend in any way, only a much weaker bound is asked for.
\begin{definition}\label{def:under}
A finite down-set $D\subset X$ is \emph{under $\varphi$ at scale $v$} if every $z=(\eta_z,x_z)\in D$ satisfies
\begin{enumerate}
\item[(i)] $V(z)<e^{1/v}\,e^v\varphi_v(x_z)$ if $\abs{x_z}\le v^4$;
\item[(ii)] $\log V(z)\le\abs{x_z}^{1/3}$ if $\abs{x_z}>v^4$.
\end{enumerate}
\end{definition}

Recall that $\lambda$ is uniform on $\mathcal O(D)$ under $\PP_D$, and $A_\tau=\{x\in D:\lambda_x\le\tau\}$.

\begin{lemma}[Barrier lemma]\label{lem:ceiling}
For each $K$ there are $L,y_0$ and events $\mathcal B_n$ for $X$, $n\in\N$, with $\PP(\mathcal B_n)\le\exp(-e^{0.2n})$, such that the following holds outside $\mathcal B_n$. Let $y\in[n,n+1]$, $y\ge y_0$, let $\varphi$ be any barrier on $[y-L\log y,y+1]$ with constant $K$, let $D$ be any finite down-set under $\varphi$ at scale $y$, and let $h\in[\frac12,1]$. Then
\[
\PP_D\bigl(A_{e^{-h}}\text{ is under $\varphi$ at scale }y-h\bigr)\ge1-\exp(-e^{y/4}).
\]
\end{lemma}
\emph{Idea.} Let $S(z)$ be the scale at which the barrier passes through $z$, and $W=e^{S-y}$. The inequality~\eqref{eq:ceilgain} makes $W$ a strict supersolution, so by Proposition~\ref{prop:onestep} the labels of a uniform order hardly lie below $W$. Suppose that an event $z$ is above the barrier at scale $y-h$ and still has a label at most $e^{-h}$. Then this label is below $W(z)$ by a definite amount, and so are the labels in a whole small cube in the past of $z$; this makes the integral in Proposition~\ref{prop:onestep} too large. Two points need care. The set $D$ may extend far. So we add to the barrier a lateral wall, which cuts out a bounded region, and compare $D$ with all the events of this region (Lemma~\ref{lem:sandwich}). And the bound must hold for all $D$ and all barriers at once. This is why Theorem~\ref{thm:volume} was proved for all tame regions outside a single exceptional event.
\begin{proof}
Let $L=2K+20$, and let $\mathcal B_n$ be the exceptional event of Theorem~\ref{thm:volume} for $N=e^n$, a small $\delta$, and the box of radius $2(n+1)^4$ and levels $\abs{v-n}\le C_K\log n$, to which we add the event that this box contains more than $N^2$ events; for the finitely many $n<y_0-1$, which play no role, let $\mathcal B_n=\varnothing$. We write $\varphi$ for $e^{1/y}\varphi$, which still satisfies~\eqref{eq:ceilgain}. The constants are chosen in the order $K$, $C_1$, $L$, $C_4$, $\vartheta$, $y_0$.

\emph{A lateral wall.} Proposition~\ref{prop:onestep} needs a bounded region, although $D$ may extend far, and we choose it so that its lower face contributes nothing. To cut out such a region we add to the barrier a function that is negligible in the ball of radius $y^4-2y^2$ and very large outside the ball of radius $y^4$. Let $\lambda_1=\vartheta/\ell(y)$, $\langle x\rangle=(\lambda_1^{-2}+\abs x^2)^{1/2}$, $\sigma_1=C_4\vartheta^2$, $r=y^4-y^2$, and
\begin{equation}\label{eq:wall}
f(v,x)=\exp\bigl(\sigma_1(y-v)+\lambda_1(\langle x\rangle-r)\bigr),\quad\hat\varphi=\varphi+f,\quad I=[y-L\log y,\,y+1].
\end{equation}
On $I$, $\ell(v)$ is comparable to $\ell(y)$. So $\bar\ell^{\,i}\abs{D^if}\le(C\vartheta)^if$ and $\partial_vf=-\sigma_1f$, and $f$ is a component with weights $\xi=C\sigma_1$, and $\zeta=C\vartheta^2$ in class (B), $\zeta=\xi$ in class (R). So $\omega_v\zeta\le C\vartheta^2$ in class (B), and $\omega_v\zeta=C\omega_v\sigma_1$ in class (R), where $\omega_v\to0$. Hence
\[
\mathcal L^*[f]\le\bigl(-\sigma_1+C\vartheta^2+\sigma_1^2+CC_1(\sigma_1^2+\vartheta^2)+\tfrac14\sigma_1\bigr)f\le-\tfrac12\sigma_1f,
\]
if $C_4$ is large, depending on $C_1$, then $\vartheta$ small, and finally, in class (R), $y_0$ large.

\emph{The region.} Let $\bar v=y+(K+1)\log y$ and $r'=r+(K+8)\lambda_1^{-1}\log y$, define $\eta_0$ by $V(\eta_0)=y^{-K-6}e^y$, and let
\[
\underline\eta(x)=\eta_0+\tfrac14(\abs x-r')^+,\qquad\overline\eta(x)=\min\bigl(\hat\eta(x),\eta(\bar v)\bigr),\quad V(\hat\eta(x))=e^y\hat\varphi_y(x).
\]
Put $R=\{\underline\eta<\eta<\overline\eta\}$ and $H=\{\eta>\underline\eta(x)\}$, an up-set. On $R$ we have $\abs x-r'\le4(\eta(\bar v)-\eta_0)\le C_K\ell(y)\log y$. Hence on $R$, and at distance at most $\ell(y)$ from it, for $v\in I$ and $y$ large,
\begin{equation}\label{eq:wallsize}
\log f\le(K+9)\log y,\qquad\abs{\log\hat\varphi_v}\le(K+10)\log y,\qquad\abs x\le2v^4 .
\end{equation}
So Lemma~\ref{lem:error} applies to $\hat\varphi$, and
\begin{equation}\label{eq:gainhat}
\mathcal R[\hat\varphi]\le\mathcal L^*[\varphi]+\mathcal L^*[f]\le-\frac2{v^2}\varphi-\frac{\sigma_1}2f\le-\frac{\hat\varphi}{v^2} .
\end{equation}

\emph{The function $S$.} For fixed $x$ in the projection of this neighborhood of $R$, the function $g(s)=s+\log\hat\varphi_s(x)$, $s\in I$, has derivative at least $\frac12$. A point $z$ of $R$, or at distance at most $N^{-\delta}$ from it, satisfies $y-(K+7)\log y\le v_z\le g(y)+\frac14$, where $v_z=\log V(z)$. On the other hand $g(y-L\log y)\le y-(L-K-10)\log y$ and $g(y+1)\ge g(y)+\frac12$. So $g(S)=v_z$ has a unique solution $S\in I$, and $W=e^{S-y}$ is defined there, of class $C^{1,1}$, with $W<1$ on $R$. It is nondecreasing on the $4\alpha$-neighborhood of $R$, where $\alpha=N^{-10\varepsilon}$ is the scale of Section~\ref{sec:volume}. Indeed, since the faces have slope at most $\frac12$ (see below), and since $\{\underline\eta<\overline\eta\}$ is a ball near whose boundary $\overline\eta-\underline\eta$ is linear in $\abs x$, a causal segment between two points of this neighborhood stays at distance at most $C\alpha$ from $R$. There $W$ is defined, its gradient is timelike and future-directed, and $\abs{\nabla W}=W\sqrt q/(p\ell_*)\ge y^{-C}$.

\emph{The lower face.} There $W\le y^{-5}$. Let $s=y-5\log y$. If $\abs x\le r'$, the level of the face is $y-(K+6)\log y<g(s)$, because $\varphi_s\ge e^{-1}s^{-K}$. If $\abs x\ge r'$, the level is at most $\bar v$, while $g(s)\ge s+\log f(s,x)\ge y+(K+3)\log y>\bar v$. In both cases $S<s$.

\emph{One step.} The faces have slope at most $\frac12$: for the upper one, where $\hat\eta\le\eta(\bar v)$, the slope is $\ell_*\abs{\nabla\hat\varphi}/\hat\varphi$, which is small. For $\abs x\ge r'$ we have $f(y,x)\ge y^{K+8}$, so $\overline\eta(x)=\eta(\bar v)$, and for $\abs x>2y^4$ moreover $\underline\eta>\overline\eta$. The region $R$ is tame, of diameter at most $Cy^4$, and $1/\ell$, $1/W$, the derivatives of $W$ of order at most two and $\abs{\dd\log\varrho}$ are at most $y^C$, by~\eqref{eq:wallsize} and~\eqref{eq:ceilsize}. By~\eqref{eq:divergence} and~\eqref{eq:gainhat}
\[
\operatorname{div}(\varrho Y_W)\le-\frac{e^y\hat\varphi}{p\,\ell_*S^2}=-\frac{\varrho}{p\,W S^2}\le-cy^{-2}\varrho .
\]
Outside $\mathcal B_n$ we can use Proposition~\ref{prop:onestep} with $\varepsilon_1=y^{-5}$. If there is a horizon, the graph of $\underline\eta$ may leave the spacetime; this has no effect, because $R$ and its neighborhood stay below the level $\bar v+1$.

\emph{The set $D$ in the region.} We check that $D\cap H\subset R$. Let $z\in D$. If $\abs{x_z}\le y^4$, then $V(z)\le e^y\varphi_y<e^y\hat\varphi_y$ and $v_z\le y+K\log y+2<\bar v$. If $\abs{x_z}>y^4$ and $v_z>\log V(\eta_0)$, then by (ii)
\[
\eta_z-\eta_0\le\ell_0\bigl(\abs{x_z}^{1/3}-y+(K+6)\log y\bigr)<\tfrac14(\abs{x_z}-r'),
\]
since at $\abs x=y^4$ the left side is $O(y^{4/3})$ and the right side about $\frac14y^2$, and afterwards the right side grows faster. So $z\notin H$.

\emph{Labels.} The set $X\cap R$ is a finite down-set of $X\cap H$. By Lemma~\ref{lem:sandwich}, $\PP_D(\lambda_z\le e^{-h})\le\PP_{X\cap R}(\lambda_z\le e^{-h})$ for $z\in D\cap H$. Outside an event of $\PP_{X\cap R}$-probability at most $\exp(-N^{1/2})$, every $z\in X\cap R$ with $\lambda_z\le e^{-h}$ satisfies $W(z)\le e^{-h}(1+y^{-3})$. Indeed, if this fails, $z$ is not close to the lower face, where $W\le y^{-5}$, and a cube of side $y^{-C}$ in the past of $z$ and close to $z$ lies in $R$. On it $\tau_\lambda\le\lambda_z\le e^{-h}$, so $W-y^{-5}-\tau_\lambda\ge cy^{-3}$, and the integral in Proposition~\ref{prop:onestep} would exceed $N^{1-\varepsilon/4}$. We sum over the at most $N^2$ points $z$.

\emph{Conclusion.} Outside an event of the announced probability the following holds for every $z\in D$ with $\lambda_z\le e^{-h}$. Let first $\abs{x_z}\le(y-h)^4\le r-y^2$; then $f\le\exp(-cy^2)$ at $x_z$ and levels in $I$. If $z\in H$, then $S(z)\le y-h+y^{-3}$, hence $V(z)\le e^{y-h}\varphi_{y-h}(x_z)(1+Cy^{-3})$. This is allowed by~(i) at scale $y-h$, because the factor $e^{1/y}$ contained in $\varphi$ becomes $e^{1/(y-h)}\ge e^{1/y}(1+\frac1{2y^2})$. If $z\notin H$, then $V(z)\le y^{-K-6}e^y$, and (i) holds too. Let finally $(y-h)^4<\abs{x_z}\le y^4$. Then (i) at scale $y$ gives $v_z\le y+K\log y+2\le\abs{x_z}^{1/3}$, which is~(ii). For $\abs{x_z}>y^4$ nothing has changed.
\end{proof}

We use the lemma repeatedly. Let $v\ge y_0$, let $\varphi$ be a barrier on $[v-L\log v,Y+1]$ and let $D$ be under $\varphi$ at scale $Y$. Go down through scales $Y=w_0>w_1>\cdots>w_m=v$ with $w_i-w_{i+1}\in[\frac12,1]$. Given the set $A_{e^{w-Y}}$ and the labels outside it, the labels in it, divided by $e^{w-Y}$, are uniform. So if none of the events $\mathcal B_n$ with $n\ge v-1$ occurs, the sets $A_{e^{w_i-Y}}$ are under $\varphi$ at the scales $w_i$ for all $i$, except with $\PP_D$-probability at most
\begin{equation}\label{eq:iterate}
\sum_i\exp(-e^{w_i/4})\le C\exp(-e^{v/4}).
\end{equation}
\subsection{A low barrier leaves no room for a localized first birth}
The lower the barrier, the less the first birth of a large down-set under it can be localized, on average over the sprinkling: such sets would otherwise exist near many places at once. We use Lemma~\ref{lem:count} in a form that allows large sets far away.

For a Borel set $B\subset\R^d$ let $p_D(B)$ be the probability that the first birth of $D$ has its position in $B$, and $r_D(B)=\abs Dp_D(B)$. Let $\mathcal M(B)$ be the number of minimal elements of $X$ with position in $B$; the first element of a linear extension of a nonempty finite down-set is minimal in $X$, so $p_D(B)\le\mathbf 1\{\mathcal M(B)\ge1\}$ for every nonempty finite down-set $D$.

\begin{lemma}\label{lem:lowcount}
Suppose that causal pasts have finite volume and that $\ell\le\ell_0$ at late times. For $\theta\in(0,1]$ and $n\ge1$ let
\[
\mathcal Z=\{(\eta,x):V\le\theta e^n\}\cup\{(\eta,x):\abs x>\tfrac12n^4,\ \log V\le2\abs x^{1/3}\},
\]
and for $B\subset[0,1]^d$ let $q^*(B)$ be the supremum of $p_A(B)$ over the finite down-sets $A$ of $X$ contained in $\mathcal Z$ and with at least $\frac12e^n$ elements, and zero if there is none. If $n$ is large, depending on $d$, $\ell_0$, a level $v_1$ from which $\ell\le\ell_0$ holds, and an upper bound for $\eta(v_1)$, then
\[
\EE\,q^*(B)\le\abs B\bigl(C\theta+V(-n^2)\bigr),
\]
where $V$ is extended by zero below $\eta_-$.
\end{lemma}
If pasts have finite volume, then $\int_1^\infty r^{d-1}V(-r)\dd r<\infty$, so $r^dV(-r)\to0$ as $r\to\infty$.
\begin{proof}
Let $\rho=n^2$. For $\abs y\le\rho$ let $q^*(y)$ be the same supremum for $B+y$ and $\mathcal Z+y$ in place of $B$ and $\mathcal Z$. Its law does not depend on $y$. Split $p_A(B+y)=p'_A+p''_A$ according to whether the first birth has height at least $-\rho$ or not. The second part is at most the number of points of $X$ over $B+y$ with height below $-\rho$, whose mean is $\abs BV(-\rho)$.

For the first part consider at first only sets $A$ with positions in a fixed large ball, also after the translation by $y$. There are finitely many of them; let $U$ be their union. Lemma~\ref{lem:count}, with $G=\{\eta\ge-\rho\}$, gives
\[
\int_{\abs y\le\rho}\sup_Ap'_A(B+y)\dd y\le2e^{-n}\abs B\,\abs{\up F\cap U},
\]
where $F$ consists of points with $\abs x\le\rho+d$ and $\eta\ge-\rho$. Let $z=(\eta',x')\in\up F\cap U$. Then $\abs{x'}\le2\rho+d+\eta'$, and $z\in\mathcal Z+y$ for some $\abs y\le\rho$. If $\abs{x'}>\frac12n^4-\rho$, then $\eta'\ge\frac12\abs{x'}$ and hence $\log V(z)\ge\abs{x'}/(2\ell_0)-C$, whereas $z\in\mathcal Z+y$ gives $\log V(z)\le n$ or $\log V(z)\le2(\abs{x'}+\rho)^{1/3}$. This is impossible if $n$ is large. So $\abs{x'}\le\frac12n^4-\rho$, and then $V(z)\le\theta e^n$, $\eta'\le Cn$ and $\abs{x'}\le4\rho$. The mean number of such points is at most $C\rho^d\theta e^n$, whatever the ball to which positions were restricted. Let this ball grow to $\R^d$, by monotone convergence; then the integrand has the same mean for all $y$. Divide by the volume of the ball of radius $\rho$.
\end{proof}

\subsection{How first births escape, and why there is no list}\label{subsec:escape}
We can now prove more than the nonexistence part of Theorem~\ref{thm:threshold}: a bound on first births that holds for all down-sets at once, whether $\blur$ is finite or not.

\begin{theorem}[Speed of escape]\label{thm:escape}
Let the expansion belong to the class \textup{(R)}. There is a constant $C$, which depends only on $d$ and the constants of the class \textup{(R)}, such that for every $J\ge2$ and every Borel set $B\subset\R^d$
\[
\EE\,\sup\bigl\{p_D(B):D\subset X\text{ a finite down-set},\ \abs D\ge e^J\bigr\}\le C\,\frac{\abs B}{\blur(0,J)^{d/2}} .
\]
\end{theorem}
The supremum is inside the expectation: $D$ may depend on $X$ in any way and may be as narrow as one likes. The set $B$ must be fixed in advance.

If the expansion is nearly linear at late times only, and $\ell$ is bounded there, the bound is the same up to an early term.
\begin{proposition}\label{prop:early}
Let the expansion be nearly linear at late times, with $\ell$ bounded at late times and finite pasts, and choose the origin of conformal time so that $V(0)=e^{v_1}$, where $v_1\ge1$ is a level from which $\ell\le\ell_0$ and the bound of Definition~\ref{def:regular} hold. For $J\ge v_1$ let $\mathsf S=\blur(v_1,J)$. For every Borel set $B$
\[
\EE\,\sup\{p_D(B):\abs D\ge e^J\}\le\abs B\bigl(C(1+\mathsf S)^{-d/2}+V(-c\,\mathsf S^2)\bigr),
\]
where $V$ is extended by zero below $\eta_-$, and $C,c>0$ depend only on $d$, $v_1$, the bounds at late times and a positive lower bound for $\ell(v_1)$.
\end{proposition}
\emph{The early term.} The last term is what the early universe can add. It vanishes for large $\mathsf S$ if the conformal age is finite, and for an expansion with finite pasts $r^dV(-r)\to0$, so it is $o(\mathsf S^{-2d})$. So for a fixed expansion with $\blur=\infty$ the upper bound is $C\abs B\,\mathsf S^{-d/2}$ for large $\mathsf S$, as in Theorem~\ref{thm:escape}, with a constant that depends on the early times only through $v_1$ and the lower bound for $\ell(v_1)$; the value of $\mathsf S$ from which it holds may depend on them in other ways.

\emph{Infinite blur.} Let $s_J(B)$ be the supremum in the proposition, that is, the number written $s_K(B)$ in Section~\ref{subsec:counting} for $K=\lceil e^J\rceil$. These variables decrease with $J$. So if $\blur=\infty$, almost surely $s_J(B)\to0$ for every Borel set $B$ with $\abs B<\infty$ that is fixed in advance. Unlike Theorem~\ref{thm:every-beginning}, this says nothing about inhomogeneous beginnings.

\emph{Idea of the proof.} A down-set with about $e^J$ elements lies under a barrier at scale $J$, because an event that is too high would have too many events in its past. We go down from there to the scale $J_*$ at which half of the blur $\mathsf S$ has been used. There the barrier is at most $C\mathsf S^{-d/2}$, and Lemma~\ref{lem:lowcount} bounds the first births of all sets under it at once.

\begin{proof}[Proof of Proposition~\ref{prop:early}]
The supremum $s_J(B)$ is measurable, being over a countable family. Removing the last elements of a uniform linear extension, as in Section~\ref{subsec:counting}, we see that it is the supremum over the sets $D$ with exactly $\lceil e^J\rceil$ elements. It is subadditive in $B$ and its law is invariant under translations of $B$, so we may assume $B\subset[0,1]^d$.

\emph{Minimal elements.} By the Mecke formula $\EE\mathcal M(B)=\abs B\int e^{-\mathcal V}\dd V$. If two points are minimal, the past of the higher one is empty. So for a cube $Q$
\[
\EE\,\mathcal M(Q)(\mathcal M(Q)-1)\le2\abs Q^2\int V\,e^{-\mathcal V}\dd V .
\]
Both integrals are at most a constant: for $v\ge v_1$ light travels at least the distance $cv^{-C}$ between the levels $v$ and $v+1$, so $\mathcal V\ge ce^vv^{-C}$ at the level $v+1$. Consequently $\EE s_J(B)\le\EE\mathcal M(B)\le C\abs B$ always, and we may assume that $\mathsf S$ is as large as we like. As $\ell\le\ell_0$ at late times, then $J\ge\mathsf S/\ell_0^2$ is large too.

\emph{The scales.} Let $\kappa=\mathsf S^{-d/2}$ and let $J_*<J$ be such that $\blur(J_*,J)=\mathsf S/2$. Since $\blur(v_1,J_*)=\mathsf S/2$ we have $J_*\ge v_1+\mathsf S/(2\ell_0^2)$. All levels used below are at least $J_*-C\log J_*$; the elements of $D$ at lower levels enter Lemma~\ref{lem:ceiling} only through the comparison of labels in Lemma~\ref{lem:sandwich}, which holds for every finite order. Take $K\ge2d$ large enough in Lemma~\ref{lem:sinking}, with the constant $C'$ found below, which depends on $d$ and the constants of the class \textup{(R)} only. Then $\kappa^{-1/K}\le\mathsf S^{1/4}$, which is smaller than $J_*-L\log J_*$ if $\mathsf S$ is large. We use the barriers $\varphi$ of Lemma~\ref{lem:sinking} for these $\kappa$ and $J$; they may be used in Lemma~\ref{lem:ceiling} at all scales $y\in[J_*,J]$. The proof of Lemma~\ref{lem:sinking} uses the expansion only at levels $v\ge v_0$.

\emph{Departure.} We claim that, outside an event of probability at most $\exp(-e^{J/2})$, every down-set $D$ with $\lceil e^J\rceil$ elements is under one of these barriers at scale $J$. For $z\in X$ with $v_z=\log V(z)\ge J+\log\kappa$ let $\mathsf P(z)$ be the set of points at positions within $c\ell(v_z)$ of $x_z$ and at heights between $\eta_z-2c\ell(v_z)$ and $\eta_z-c\ell(v_z)$. It lies in the past of $z$, and its mass is at least $c'V(z)\ell(v_z)^d$. By the Mecke formula, all $z$ with $\abs{x_z}\le J^4$ and $v_z\ge J+\log\kappa$, and all $z$ with $\abs{x_z}>J^4$ and $v_z>\abs{x_z}^{1/3}$, have in $\mathsf P(z)$ at least half the expected number of events, except with probability at most
\[
\begin{split}
&CJ^{4d}\int_{J+\log\kappa}^\infty e^v\exp(-ce^vv^{-C})\dd v\\
&\qquad+C\int_{J^{4/3}}^\infty v^{3d}e^v\exp(-ce^vv^{-C})\dd v\le\exp(-e^{J/2}).
\end{split}
\]
Outside this event no $z\in D$ violates condition~(ii) of Definition~\ref{def:under}, since $\abs D\le2e^J$. Let $D'$ be the set of $z\in D$ with $\abs{x_z}\le J^4$; nothing is claimed about the other elements. For $z\in D'$ with $V(z)>\kappa e^J$ we get $V(z)\ell(v_z)^d\le Ce^J$, so $v_z\le J+C\log J$, and $\ell(v_z)$ is comparable to $\ell(J)$. For each cell $\mathcal Q$ of a grid of mesh $\ell(J)$ in which $D'$ has an element with $V>\kappa e^J$, let $u_{\mathcal Q}$ be the maximum of $V/e^J$ over $D'\cap\mathcal Q$, and $x_{\mathcal Q}\in\mathcal Q$. The sets $\mathsf P(z)$, for the elements $z$ that realize these maxima, overlap boundedly, and the events in them belong to $D$. Hence $\sum_{\mathcal Q}u_{\mathcal Q}\ell(J)^d\le C$. Put
\[
\nu=C''A^{d/2}\sum_{\mathcal Q}u_{\mathcal Q}\,\ell(J)^d\,\delta_{x_{\mathcal Q}},
\]
a measure of mass at most $CC''A^{d/2}=:C_2$. For $x\in\mathcal Q$ we have $\abs{x-x_{\mathcal Q}}^2\le d\,\ell(J)^2\le t(J)\le CA\ell(J)^2$, because $A\ge16d$, so $k_{t(J)}(x-x_{\mathcal Q})\ge c\,(A\ell(J)^2)^{-d/2}$ by Lemma~\ref{lem:kernel}. If $C''$ is large, which does not depend on $A$, then $\varphi_J\ge\max(\kappa,u_{\mathcal Q})$ on $\mathcal Q$, and $D$ is under $\varphi$ at scale $J$.

\emph{Descent.} Go down from scale $J$ to scale $J_*$ by steps $h\in[\frac12,1]$. By~\eqref{eq:iterate}, outside events $\mathcal B_n$ of total probability at most $\exp(-e^{cJ_*})$, the set $A=A_{e^{J_*-J}}$ is under $\varphi$ at scale $J_*$, except with $\PP_D$-probability at most $\exp(-e^{cJ_*})$, for all $D$ at once. At this scale the barrier is low: as $k_t\le Ct^{-d/2}$ and $t(J_*)\ge\mathsf S/2$,
\[
\varphi_{J_*}\le2\bigl(\kappa+CC_2(\mathsf S/2)^{-d/2}\bigr)\le C\kappa .
\]
So $A$ is contained in the set $\mathcal Z$ of Lemma~\ref{lem:lowcount}, with $n=J_*$ and $\theta=C\kappa$; the same is true with $\mathcal Z+y$ in place of $\mathcal Z$ for $\abs y\le\sqrt d$. Also $\abs A\ge\frac12e^{J_*}$ except with $\PP_D$-probability at most $\exp(-ce^{J_*})$, since $\abs A$ is binomial. The first birth of $D$ is that of $A$, and given the set $A$ its order is uniform.

\emph{Conclusion.} Let $\mathcal E$ be the exceptional event for $X$, so that $\PP(\mathcal E)\le\exp(-e^{cJ_*})$. For $\abs y\le\sqrt d$ we have found that
\[
s_J(B+y)\le q^*(y)+\bigl(e^{-e^{cJ_*}}+\mathbf 1_{\mathcal E}\bigr)\mathbf 1\{\mathcal M(B+y)\ge1\},
\]
where $q^*(y)$ is the supremum of Lemma~\ref{lem:lowcount} for $B+y$ and $\mathcal Z+y$. Integrate over $y\in[0,1]^d$. As $\int\mathcal M(B+y)\dd y\le\abs B\mathcal M([0,2]^d)$, the second term contributes at most $C\abs B(e^{-e^{cJ_*}}+\PP(\mathcal E)^{1/2})$ to the mean, by the Cauchy--Schwarz inequality. The first contributes $\EE q^*(0)\le\abs B(C\kappa+V(-J_*^2))$. Here $J_*^2\ge c\,\mathsf S^2$, $V$ is nondecreasing, and the other terms are smaller than $\kappa=\mathsf S^{-d/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:escape}]
Let $v_1\ge1$ and $\ell_0$ be the numbers in the constants of the class \textup{(R)}. The origin of conformal time does not enter the statement; let $V(0)=e^{v_1}$. As $\ell\le\ell_0$ at all times, $V(-r)\le e^{v_1-r/\ell_0}$. For $J\ge v_1$ we have $\blur(0,J)\le\ell_0^2v_1+\mathsf S$, and the claim follows from Proposition~\ref{prop:early}. For $J<v_1$, $\blur(0,J)\le\ell_0^2v_1$, and the bound $\EE\mathcal M(B)\le C\abs B$ of the preceding proof suffices.
\end{proof}

\begin{proof}[Proof of nonexistence in Theorem~\ref{thm:threshold}\textup{(1)}]
Let the expansion belong to the class \textup{(R)} and $\blur=\infty$. The variables $s_J(B)$ decrease with $J$ and their means tend to zero, so almost surely $s_J(B)\to0$ for every bounded $B$: first births escape uniformly, as in Theorem~\ref{thm:nobirth}. If $x_1,x_2,\dots$ had an order-invariant law, conditioning on $\Xi_k$ with $k=\lceil e^J\rceil$ would give $\PP(x_1\in B)\le s_J(B)$ for all $J$ and all bounded $B$, for the given $X$, which is absurd. Existence when $\blur<\infty$ is proved in Section~\ref{sec:distribution} without a horizon and in Section~\ref{sec:horizon} with one. The case of expansions that are nearly linear at late times only is completed in Proposition~\ref{thm:hombeginning}.
\end{proof}

\emph{The first $k$ births, and laws with a preference.} Theorem~\ref{thm:escape} has two variants. They show that the negative answers do not hinge on exact uniformity.

\needspace{7\baselineskip}
\begin{proposition}\label{prop:firstk}
\leavevmode
\begin{enumerate}
\item Let $D$ be a finite ordered set with at least $k$ elements. The probability that a given minimal element $c$ is among the first $k$ births of $D$ is at most $k\,p_D(c)$. Hence Theorem~\ref{thm:escape} and Proposition~\ref{prop:counting} hold, with an additional factor $k$ on the right, for the mean number of minimal events over $B$ among the first $k$ births of $D$, if $\abs D\ge k$.
\item Let $X$ be an ordered set with positions, and $s_n(B)$ the supremum of $p_D(B)$ over the down-sets $D$ with $n$ elements. Let $x_1,x_2,\dots$ be a random sequence of distinct elements of $X$ for which every $\Xi_n$ is a down-set. Suppose that for infinitely many $n$, given the set $\Xi_n$, the law of $x_1$ has a density at most $C_n$ with respect to $p_{\Xi_n}$. If $C_ns_n(B)\to0$ along these $n$ for every bounded $B$, this is impossible.
\end{enumerate}
\end{proposition}
Part (1) is~\cite[Lemma~6.1]{BLfixed} for the reversed order; part (2) is immediate.
\begin{proof}
(1) Let $S$ be the set of the first $k$ births. If $c\in S$, Lemma~\ref{lem:contraction} gives $r_S(c)\ge r_{\{c\}}(c)=1$, so $p_S(c)\ge1/k$. Given $S$ its order is uniform. So $p_D(c)=\EE\,p_S(c)\ge\frac1k\PP(c\in S)$.

(2) $\PP(x_1\in B)=\EE\,\PP(x_1\in B\mid\Xi_n)\le C_ns_n(B)\to0$ for every bounded $B$.
\end{proof}
In every case of nonexistence in Theorems~\ref{thm:nobirth} and~\ref{thm:threshold}(1), $s_n(B)\to0$ almost surely, and a preference bounded by a constant changes nothing. For expansions that are nearly linear at late times only this uses Proposition~\ref{prop:early}, if $\ell$ is bounded at late times. For $a=t^s$, $0\le s<1$, a preference by a factor $C_n=o(R_n^d)$, with $R_n$ as in Corollary~\ref{cor:powers}, is not enough to have a birth, if the $C_n$ and the infinite set of indices $n$ at which the bound holds are fixed in advance: $\EE\,C_ns_n(B)\to0$ by this corollary, so $C_ns_n(B)\to0$ almost surely along a subsequence of these indices, the same for all balls $B$ of integer radius about the origin. Without any bound the question is void.

\subsection{Linear expansion: the end of the proof of Theorem~\ref{thm:nobirth}}\label{subsec:bounded}
Now let the expansion be in class (B). The diffusion time available is proportional to the number of steps, and we can afford a kernel that decays much more slowly than the heat kernel. It is a supersolution for all diffusion constants between $\ell_1^2$ and $\ell_0^2$ at once.

\begin{lemma}\label{lem:slowkernel}
Let $M=8\ell_0^2$, $0<a\le\frac1{10}$, $b=a\ell_1^2/(8\ell_0^2)$ and $k(T,x)=T^{-b}(1+\abs x^2/T)^{-a}$ for $T>0$, $x\in\R^d$. For every $s\in[\ell_1^2,\ell_0^2]$
\[
M\partial_Tk-s\Delta k\ \ge\ a\ell_1^2\,\frac kT,\qquad\abs{\nabla k}\le\frac{a\,k}{\sqrt T},
\]
and $T\abs{D^2k}$, $T\abs{\partial_Tk}$, $T^{3/2}\abs{\nabla\partial_Tk}$, $T^2\abs{\partial_T^2k}$ are at most $Cak$.
\end{lemma}
\begin{proof}
Let $u=T/(T+\abs x^2)\in(0,1]$. A direct computation gives
\[
\frac Tk\bigl(M\partial_Tk-s\Delta k\bigr)=-Mb+a(1-u)\bigl(M-4(1+a)su\bigr)+2adsu .
\]
As $Mb=a\ell_1^2$ and $4(1+a)su\le4.4\,\ell_0^2$, this is at least $-a\ell_1^2+a\bigl(3.6\,\ell_0^2(1-u)+2\ell_1^2u\bigr)\ge a\ell_1^2$. The other bounds are immediate.
\end{proof}

With a small constant added, and multiplied by $e^{3/v}$, superpositions of these kernels are barriers.

\begin{lemma}\label{lem:slowceiling}
For every $C_2$ there are $a$, $A$, $J_0$ and $C_5$ with the following property. Let $J\ge J_0$, $\kappa=J^{-b}$ and
\[
\begin{gathered}
\varphi_v(x)=e^{3/v}\Bigl[\kappa+B'\int k(T(v),x-z)\dd\nu(z)\Bigr],\\
T(v)=A+M(J+1-v),\qquad B'=(A+M)^b\Bigl(1+\frac{d\ell_0^2}{A+M}\Bigr)^a,
\end{gathered}
\]
with a positive measure $\nu$ of mass at most $C_2$. This is a barrier with constant $K=1$ on the levels $\frac13J\le v\le J+1$. It satisfies $\varphi\le C_5$, and $\varphi_v\le C_5J^{-b}$ if $v\le\frac12J$.
\end{lemma}
\begin{proof}
The constant component has the weights $\zeta=0$ and $\xi=3v^{-2}$. The components with the kernel have $\zeta=Ca^2/T$ and $\xi=C(\sqrt a/T+v^{-2})$; for the mixed derivative note $aT^{-3/2}\le(\sqrt a/T)^{3/2}$. Let $\varphi_1$ be the part with the kernel. By Lemma~\ref{lem:slowkernel}, for all $s\in\mathcal S_v$,
\[
(\partial_v+s\Delta)\varphi\le-\frac3{v^2}\varphi-\frac{a\ell_1^2}T\varphi_1,\qquad\partial_v^2\varphi\le\frac C{v^3}\varphi+C\Bigl(\frac a{T^2}+\frac a{v^2T}\Bigr)\varphi_1,
\]
and the last sum in~\eqref{eq:ceilgain} is at most $CC_1v^{-4}\varphi+CC_1(aT^{-2}+a^2T^{-1})\varphi_1$. The term with $a^2$ is absorbed by $a\ell_1^2/T$ if $a$ is small, the terms with $a/T^2$ if $A$ is large, and the rest by $v^{-2}\varphi$ if $J$ is large. This gives~\eqref{eq:ceilgain}. As $T\ge A$ and $B'\le C(A+M)^b$, $\varphi\le C_5$. For $v\le\frac12J$ we have $T\ge\frac12MJ$, which gives the last claim. Finally $\kappa\ge(3v)^{-b}\ge e^{-1}v^{-1}$, and~\eqref{eq:ceilsize} holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nobirth} in the second case]
\emph{Departure.} The proof of Proposition~\ref{prop:early} uses in this paragraph only bounds that hold in class (B) too. So outside an event of probability at most $\exp(-e^{J/2})$, for every down-set $D$ with $\lceil e^J\rceil$ elements no $z\in D$ violates condition~(ii) of Definition~\ref{def:under} at scale $J$, and $\sum u_{\mathcal Q}\ell(J)^d\le C$, where the numbers $u_{\mathcal Q}$, for the cells of a grid of mesh $\ell(J)$, are defined as there with $\kappa=J^{-b}$. Put $\nu=\sum u_{\mathcal Q}\delta_{x_{\mathcal Q}}$; its mass is bounded, as $\ell\ge\ell_1$. For $x\in\mathcal Q$ we have $\abs{x-x_{\mathcal Q}}^2\le d\ell_0^2$ and $T(J)=A+M$, so $B'k(T(J),x-x_{\mathcal Q})\ge1$ and $\varphi_J\ge\max(\kappa,u_{\mathcal Q})$ on $\mathcal Q$. Hence $D$ is under the barrier $\varphi$ of Lemma~\ref{lem:slowceiling} at scale $J$.

\emph{Descent.} Let $J_*=\frac12J$. By Lemma~\ref{lem:ceiling} and~\eqref{eq:iterate}, outside an event for $X$ of probability at most $\exp(-e^{cJ})$, and except with $\PP_D$-probability at most $\exp(-e^{cJ})$, the set $A=A_{e^{J_*-J}}$ is under $\varphi$ at scale $J_*$, for all $D$ at once. So $A\subset\mathcal Z$ with $n=J_*$ and $\theta=CJ^{-b}$. As before $\abs A\ge\frac12e^{J_*}$ except with $\PP_D$-probability at most $\exp(-ce^{J_*})$, the first birth of $D$ is that of $A$, and given the set $A$ its order is uniform. By Lemma~\ref{lem:lowcount}, for every Borel set $B\subset[0,1]^d$,
\[
\EE\sup\{p_D(B):\abs D\ge e^J\}\le\abs B\bigl(CJ^{-b}+V(-J^2/4)\bigr)+\exp(-e^{cJ})\longrightarrow0 .
\]
By subadditivity and translation invariance the mean tends to zero for every bounded $B$. This gives~\eqref{eq:source-goal}, which is enough, as explained in Section~\ref{subsec:counting}.
\end{proof}

So in the class (R) an infinite birth blur forbids a list. The next section shows that a finite one allows it.

\section{Nearly linear expansions, finite blur: a list for every limiting distribution of births}\label{sec:distribution}
In this section the expansion belongs to the class \textup{(R)} and $\blur<\infty$, with or without a horizon. We prove the direct part of Theorem~\ref{thm:distribution}, a measure for each $\beta$ and its properties, and the existence part of Theorem~\ref{thm:threshold}(1) in this case; Section~\ref{sec:beginning} extends them to expansions that are nearly linear at late times only. The idea is to choose the limiting distribution $\beta$ of births over space and to let the barrier of Lemma~\ref{lem:resting} start from it. The births that fit under a barrier of mass close to one have no choice but to fill it.

\subsection{Choosing the limiting distribution}\label{subsec:profile}
\label{ix:sig}Let $\sigma(v)=\blur(v,\infty)$, let $\varphi^b_v$ be the barrier of Lemma~\ref{lem:resting} for a measure $b$ of mass at most one (not to be confused with the blur $\blur$), and fix $v_0$ and $\lambda$ that satisfy the hypotheses of that lemma. For a probability measure $\beta$ on $\R^d$ let $\beta_v$ be its restriction to the closed ball $\{\abs x\le\frac18v^4\}$, which is not normalized, and
\[
R_\beta(v)=\{(\eta,x):V(\eta)\le e^v\varphi_v^{\beta_v}(x)\},\qquad D_v=D_v^\beta=X\cap R_\beta(v),\qquad v\ge v_0 .
\]
As $v$ decreases, the main term of the barrier, which the births fill up to small errors, is close, for large $v$, to $\beta*G_{\sigma(v)}$, which evolves by the heat equation for a total time that is finite; replacing $\beta$ by $\beta_v$ changes it in $L^1$ by at most the number $\beta^{\mathrm{far}}(v)$ below. This is why $\beta$ can be read off at infinity and still be felt by the first births. Recall $\varepsilon_v=(\log v)^2/v$, and put
\[
\beta^{\mathrm{far}}(v)=\beta\bigl(\{\abs x\ge\tfrac1{16}v^4\}\bigr).
\]

\emph{The set $D_v$ is a finite down-set, under $\varphi^{\beta_v}$ at scale $v$, and $D_v\subset D_{v'}$ for $v<v'$.} For $\abs x\le2v^4$ the slope of the boundary of $R_\beta(v)$, which is $\ell_*\abs{\nabla\varphi}/\varphi$, is small by Lemma~\ref{lem:resting}. For $\abs x>2v^4$ the function $\beta_v*G_\sigma$ and its derivatives are at most $v^Ce^{-\abs x^2/16\sigma}$, which is negligible compared with $\psi_\lambda/v^2$ since $\sigma(v)\le v^{7/2}$, and $\ell_*\abs{\nabla\psi_\lambda}/\psi_\lambda\le C/\abs x$. So the slope is less than one everywhere, and $p>0$. If $\abs x>v^4$ and $V\le e^v\varphi_v$, then $\log V\le v<\abs x^{1/3}$. Finally let $v<v'$. For $v\le s\le v'$ the measure $\beta_v$ is supported in $\{\abs x\le\frac18s^4\}$, so the same argument gives $p>0$ for $\varphi_s^{\beta_v}$, and $e^s\varphi_s^{\beta_v}$ increases with $s$. As $\beta_v\le\beta_{v'}$, we get $e^v\varphi_v^{\beta_v}\le e^{v'}\varphi_{v'}^{\beta_{v'}}$. The mass of $R_\beta(v)$ is $e^v(\abs{\beta_v}+O(\varepsilon_v))$.

\begin{theorem}[A list for every limiting distribution]\label{thm:profile}
Let the expansion belong to the class \textup{(R)} with $\blur<\infty$, and let $v_0$ and $\lambda$ satisfy the hypotheses of Lemma~\ref{lem:resting}, with a constant $C$ there that is large enough for the lemmas used below. There is a random $n_X\ge v_0+1$ with $\PP(n_X>n)\le Ce^{-cn}$ for $n\ge v_0+1$ such that almost surely the following holds for all probability measures $\beta$ on $\R^d$ at once. Uniform linear extensions of $D_v^\beta$ converge, as $v\to\infty$ through real values, \label{ix:mb}to an order-invariant measure $m^\beta$ on $X$. Let $\mathrm{law}_k(m)$ be the law of the first $k$ births under $m$, and $\norm{\cdot}$ the distance in total variation. For $v\ge n_X$ and $k\le\abs{D_v}$
\begin{equation}\label{eq:profile-rate}
\bigl\|\mathrm{law}_k(\nu^{D_v})-\mathrm{law}_k(m^\beta)\bigr\|\le C\,k\,\bigl(\varepsilon_v+\beta^{\mathrm{far}}(v)\bigr).
\end{equation}
Under $m^\beta$, almost surely, $\abs{\Xi_k\triangle D_{\log k}}=o(k)$ and
\[
\frac1k\sum_{i\le k}\delta_{q_i}\longrightarrow\beta\qquad\text{weakly},
\]
where $q_i$ is the position of the $i$-th birth. The constants $C,c$ depend on $d$ and the constants of the class \textup{(R)} only, and not on $v_0$ and $\lambda$.
\end{theorem}

The measures $m^\beta$ are extremal, and $\beta$ tells which events are born.

\begin{proposition}\label{cor:pure}
Almost surely, for all $\beta$ at once:
\begin{enumerate}
\item $m^\beta$ is extremal, and it is the only order-invariant measure on $X$ with $\EE\abs{\Xi_k\triangle D_{\log k}^\beta}=o(k)$;
\item if there is no horizon, $m^\beta$ is faithful;
\item if there is a horizon, \label{ix:ball}let $\mathbb B_x$ be the open ball of radius $\eta_+-\eta_x$ about the position of $x\in X$, which contains the positions of all successors of $x$. Under $m^\beta$ the event $x$ is born almost surely if $\beta(\mathbb B_x)>0$, and almost surely never born if $\beta(\mathbb B_x)=0$. \label{ix:Dv}In particular $m^\beta$ is faithful if and only if $\beta$ charges every nonempty open set;
\item for $\beta\ne\beta'$ the measures $m^\beta$ and $m^{\beta'}$ are mutually singular, and their laws of the first $k$ births differ by at most $Ck\abs{\beta-\beta'}$ in total variation.
\end{enumerate}
\end{proposition}
Figure~\ref{fig:light} shows the second and the third statement when the births concentrate at one place.

\begin{figure}[t]
\centering
\includegraphics{figures/horizon}
\caption{Which events are born when the births concentrate at one place $z$. In conformal time $\eta$ light moves at $45^\circ$; the vertical line is the place $z$. A full black dot is an event that is born, an open one an event that is never born. Left: without a horizon conformal time has no end, and the light from $x$ (orange) reaches $z$, as does the light from every other event. Every event is born almost surely. Right: with an event horizon conformal time ends at a finite value $\eta_+$, although cosmic time does not, and light from $x$ travels less than $r=\eta_+-\eta_x$. The place $z$, at the distance $\frac32r$ in both panels, is outside the open ball $\mathbb B_x$, whose ends are the open orange dots, so $x$ is almost surely never born under $m^{\delta_z}$. Other lists of the same sprinkling do give birth to every event (Theorem~\ref{thm:threshold}(2)). To scale, for Proposition~\ref{cor:pure}(2) and~(3) with $\beta=\delta_z$; the expansion belongs to the class \textup{(R)} and $\blur<\infty$.}
\label{fig:light}
\end{figure}

The measure $m^\beta$ does not depend on the choice of $v_0$ and $\lambda$: the sets $D_v$ for two choices differ by at most $C\varepsilon_ve^v$ elements if $v$ is large, by the counts below, and Lemma~\ref{lem:compare}(3) applies. In the same way a translation of $X$ and $\beta$ by the same vector $e$ translates $m^\beta$. The truncated measures then differ by at most $\beta(\{\abs x\ge\frac18v^4-\abs e\})=o(1)$ in mass, which adds $o(e^v)$ elements.

For expansions of the class \textup{(R)} these statements contain the direct part of Theorem~\ref{thm:distribution}, and existence in Theorem~\ref{thm:threshold}(1): take $\beta=\delta_0$ without a horizon and a Gaussian measure with one.

\needspace{7\baselineskip}
\subsection{What the proof needs from the sprinkling}
The only information on $X$ that the proof of Theorem~\ref{thm:profile} needs, besides the barrier lemma, is a control of the number of events in a few explicit families of regions (Lemma~\ref{lem:counts}).

\begin{lemma}\label{lem:counts}
Let $\delta'>0$ be small and $C'$ large. There are $c,C$ such that, outside an event of probability at most $Ce^{-cn}$, where $n\ge v_0$, the following holds for every integer $n'\ge n$, written again $n$.
\begin{enumerate}
\item[(N1)] Let $g$ be a function on $\{\abs x\le2(n+1)^4\}$ with slope at most $\frac12$ and $e^nn^{-C'}\le V(g)\le e^nn^{C'}$, and let $Q\subset\{\abs x\le2(n+1)^4\}$ be a cube, or a ball or an annulus centered at the origin, or the intersection of a cube with one of these. The number of points of $X$ with $x\in Q$, $V>e^{(1-\delta')n}$ and $\eta<g(x)$ differs from its mean by at most $e^{(1-c)n}$. The same holds with $\eta\le g(x)$.
\item[(N2)] There are at most $n^Ce^{(1-\delta')n}$ points of $X$ with $\abs x\le2(n+1)^4$ and $V\le e^{(1-\delta')n}$.
\item[(N3)] There are at most $Ce^nn^{-3}$ points of $X$ with $\abs x>n^4$ and $V\le C'e^n\psi_\lambda(x)/n^2$.
\item[(N4)] No point of $X$ has $\abs x\ge n$ and $\eta<-\abs x/4$, or $\abs x\le2(n+1)^4$ and $\eta<-C'n$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (N1), round $g$, the radii and the faces of the cubes to a mesh $e^{-c'n}$, once upwards and once downwards, as in Section~\ref{subsec:deviations}. Every region, with or without the graph of $g$, lies between two of the resulting ones. This leaves at most $\exp(e^{c''n})$ regions, with $c''$ as small as we like when $c'$ is small, and each rounding changes the mass by at most $e^{(1-c)n}$. By Bernstein's inequality the claim fails for one of them with probability at most $\exp(-e^{cn})$. The regions in (N2) and (N3) are fixed, with mass at most $Cn^{4d}e^{(1-\delta')n}$ and
\[
C'\frac{e^n}{n^2}\int_{\abs x>n^4}\psi_\lambda\dd x\le Ce^n\frac{\lambda}{n^2\cdot n^4}\le Ce^nn^{-3},
\]
since $\lambda\le v_0^2\le n^2$. As $\ell\le\ell_0$, $V(-s)\le Ce^{-s/\ell_0}$, and the masses in (N4) are at most $Cn^de^{-n/(4\ell_0)}$ and $Cn^{4d}e^{-n}$ if $C'$ is large. Sum over $n$.
\end{proof}

Let $v\in[n,n+1]$. In $\{\abs x\le v^4\}$ the graphs of the barriers $\varphi_v^b$ with $\abs b\le1$, of $e^{1/v}\varphi_v^b$, and of the maximum and minimum of two of them, satisfy the condition in (N1), whatever $b$ is; beyond $\abs x=v^4$ we continue them with slope at most $\frac12$. By (N1) and (N2) every region between two such graphs, or below one, and over $Q\cap\{\abs x\le v^4\}$, contains a number of points equal to its mass up to $e^{(1-c)n}$. The parts of $D_v$ over $\{\abs x>v^4\}$ contain at most $Ce^vv^{-3}$ points, by (N3). In particular
\begin{equation}\label{eq:size}
\abs{D_v}=e^v\bigl(\abs{\beta_v}+O(\varepsilon_v)\bigr).
\end{equation}
All this holds for all $\beta$ at once, because $\beta$ enters only through $g$. From now on we fix $X$ outside the events $\mathcal B_n$ of Lemma~\ref{lem:ceiling} and the exceptional events of Lemma~\ref{lem:counts} for $n\ge n_X-1$, where $n_X\ge v_0+1$.

\subsection{The births fill a barrier of mass close to one}
We now carry out the idea stated at the beginning of this section. The barrier controls the births inside a growing ball only. So we first bound, for all scales of the descent at once, the fraction of births that can be far away~\eqref{eq:farmax}. The remaining births almost fill the available region~\eqref{eq:filling}. Lemma~\ref{lem:compare}(3) then turns this estimate on sets into an estimate in total variation for the first $k$ births~\eqref{eq:cauchy-profile}.

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
\emph{Going down from $Y$.} Let $v\ge n_X$, $Y\ge v+\frac12$, and order $D_Y$ uniformly at random. We go down from $Y$ to $v$ through scales $w$ with steps $h\in[\frac12,1]$, and write $A_w$ for the set of points with label at most $e^{w-Y}$. Let $\mathcal F_w$ be generated by the sets $A_{w'}$ with $w'\ge w$. Given $\mathcal F_w$ the labels in $A_w$, divided by $e^{w-Y}$, are uniform. By~\eqref{eq:iterate}, except with probability at most $C\exp(-e^{v/4})$, all $A_w$ are under $\varphi^{\beta_Y}$ at their scales. Here Lemma~\ref{lem:ceiling} is applied at scales $y\ge v_0+1$, and it uses the barrier on $[y-L\log y,y+1]\subset[\frac12v_0,\infty)$. We say that $A_w$ \emph{exits} if this fails.

\emph{Far away.} The barrier says little about the points with $\abs x>w^4$, and we have to show that they are few. Let
\[
F_w=\{(\eta,x):\abs x+\eta\ge\tfrac12w^4\},\qquad h_w=e^{-w}\abs{A_w\cap F_w}.
\]
The set $F_w$ is an up-set. Lemma~\ref{lem:count-local}, applied to $A_w$ and $A_w\cap F_{w-h}$, gives
\begin{equation}\label{eq:farstep}
\EE[h_{w-h}\mid\mathcal F_w]\le e^{-w}\abs{A_w\cap F_{w-h}}=h_w+e^{-w}\abs{A_w\cap(F_{w-h}\setminus F_w)} .
\end{equation}
Suppose that $A_w$ has not exited. A point of $A_w$ outside $F_w$ has $\abs x\le w^4$, since otherwise $\abs x+\eta\ge\frac34\abs x$ by (N4), and hence $-C'w\le\eta\le Cw$. Those in $F_{w-h}$ have their positions in the spatial annulus
\[
\mathcal A_w=\bigl\{\tfrac12(w-h)^4-Cw\le\abs x\le\tfrac12w^4+Cw\bigr\}.
\]
Let $\mathcal A_w^+$ be the same annulus enlarged by $w^2$ on both sides. As $\sigma(w)\le w^{7/2}$, $\int_{\mathcal A_w}G_{\sigma(w)}(x-z)\dd x\le\mathbf 1\{z\in\mathcal A_w^+\}+Ce^{-cw^{1/2}}$ for every $z$. As $\lambda\le w^2\le\abs x$ there, $\psi_\lambda(x)\le C\lambda\abs x^{-d-1}$, and the part $\psi_\lambda/w^2$ of the barrier has mass at most $Cw^{4d-1}\lambda w^{-4(d+1)}w^{-2}\le Cw^{-4}$ over $\mathcal A_w$. By the counts, the last term of~\eqref{eq:farstep} is at most a number that is deterministic once $X$, $Y$ and $\beta$ are given,
\[
s_w=C\bigl(\beta(\mathcal A_w^+)+w^{-4}\bigr).
\]
Since consecutive scales differ by at least $\frac12$, the width of the annuli is of order $w^3$, and every point belongs to a bounded number of the sets $\mathcal A_w^+$. For $w-h\ge v$ they are contained in $\{\abs x\ge\frac14v^4\}$. Therefore, uniformly in $Y$,
\[
\sum_ws_w\le C\bigl(\beta^{\mathrm{far}}(v)+v^{-3}\bigr).
\]
At the start, $\beta_Y$ is supported in $\{\abs x\le\frac18Y^4\}$ and a point of $D_Y\cap F_Y$ has $\abs x\ge\frac14Y^4$; so $h_Y\le CY^{-3}$. Let $\tilde h_w$ be $h_w$ plus the sum of the $s_{w'}$ over the steps still to be made, stopped at the first exit. So each cost $s_{w'}$ leaves this reserve at the step at which it may enter the mean of $h$. By~\eqref{eq:farstep} this is a nonnegative supermartingale as $w$ decreases, with initial value at most $C(\beta^{\mathrm{far}}(v)+v^{-3})$. The maximal inequality yields, for $\alpha>0$,
\begin{equation}\label{eq:farmax}
\PP\bigl(h_w>\alpha\text{ for some scale $w$ of the chain}\bigr)\le\frac C\alpha\bigl(\beta^{\mathrm{far}}(v)+v^{-3}\bigr)+C\exp(-e^{v/4}).
\end{equation}
In the same way $\EE h_v\le C(\beta^{\mathrm{far}}(v)+v^{-3})$; the contribution of the exits is negligible by the Cauchy--Schwarz inequality, because $\abs{A_v}$ is binomial with mean at most $Ce^v$.

\emph{Filling.} Let $\mathsf B$ be the set of points of $X$ with $\abs x\le v^4$ and $V\le e^{1/v}e^v\varphi_v^{\beta_Y}(x)$. If $A_v$ has not exited, then $A_v\setminus\mathsf B\subset F_v$, so $\abs{A_v\setminus\mathsf B}\le h_ve^v$ and
\[
\abs{A_v\triangle\mathsf B}=\abs{\mathsf B}-\abs{A_v}+2\abs{A_v\setminus\mathsf B}.
\]
Here lies the reason why nothing else is needed: $\mathsf B$ has at most $e^v(1+C\varepsilon_v)$ points, and $A_v$ has almost as many. Indeed $\abs{A_v}$ is binomial with mean $e^{v-Y}\abs{D_Y}\ge e^v(1-C(\varepsilon_v+\beta^{\mathrm{far}}(v)))$ by~\eqref{eq:size}, since $\varepsilon$ and $\beta^{\mathrm{far}}$ are nonincreasing. Moreover $\abs{\mathsf B\triangle D_v}\le Ce^v(\varepsilon_v+\beta^{\mathrm{far}}(v))$, because $\beta_v\le\beta_Y$ and $\abs{\beta_Y-\beta_v}\le \beta^{\mathrm{far}}(v)$. Outside an event of probability at most $C\exp(-e^{v/4})$ we conclude that
\begin{equation}\label{eq:filling}
\abs{A_v\triangle D_v}\le C\bigl(h_v+\varepsilon_v+\beta^{\mathrm{far}}(v)\bigr)e^v .
\end{equation}

\emph{The limit.} Given the set $A_v$, its order is uniform. If $k(\varepsilon_v+\beta^{\mathrm{far}}(v))$ is small, then $k$ is small compared with $e^v$, while $\abs{A_v}\ge\frac14e^v$ except with probability at most $\exp(-ce^v)$, and Lemma~\ref{lem:compare}(3) with the mean of~\eqref{eq:filling} gives
\begin{equation}\label{eq:cauchy-profile}
\bigl\|\mathrm{law}_k(\nu^{D_Y})-\mathrm{law}_k(\nu^{D_v})\bigr\|\le Ck\bigl(\varepsilon_v+\beta^{\mathrm{far}}(v)\bigr)
\end{equation}
for $Y\ge v+\frac12$, and then for $v\le Y<v+\frac12$ by comparing both with the law for $D_{Y+1}$. If $k(\varepsilon_v+\beta^{\mathrm{far}}(v))$ is not small there is nothing to prove. So these laws form a Cauchy sequence in total variation. No mass is lost and no subsequence is needed, and the limit $m^\beta$ is an order-invariant measure by Lemma~\ref{lem:BL}(1). This is~\eqref{eq:profile-rate}.

\emph{Almost sure statements.} Fix a finite window of scales $w\in v+\N$, all at least $v$, and use steps $h=1$. Let $Y-v$ be an integer so large, depending on the window, that $\abs{D_Y}e^{-Y}$ differs from $1$ by less than $\frac12e^{-w/3}$ for all its scales $w$; this is possible because $\abs{D_Y}e^{-Y}\to1$. Then, as $\abs{A_w}$ is binomial, the set $A_w$ lies between $\Xi_k$ and $\Xi_{k'}$ with $k=\lfloor e^w(1-e^{-w/3})\rfloor$ and $k'=\lceil e^w(1+e^{-w/3})\rceil$ for all $w$ in the window, up to probability at most $\sum_w\exp(-ce^{w/3})$. By~\eqref{eq:farmax} and~\eqref{eq:filling}, whose version at scale $w$ has the same proof, letting $Y\to\infty$ and then increasing the window we find under $m^\beta$
\[
\PP\Bigl(\sup_{w\in v+\N}e^{-w}\abs{\Xi_{\lfloor e^w\rfloor}\triangle D_w}>C(\alpha+\varepsilon_v+\beta^{\mathrm{far}}(v))\Bigr)\le\frac C\alpha\bigl(\beta^{\mathrm{far}}(v)+v^{-3}\bigr)+o(1)
\]
as $v\to\infty$. Let $v\to\infty$ through the integers and then $\alpha\to0$: almost surely $e^{-w}\abs{\Xi_{\lfloor e^w\rfloor}\triangle D_w}\to0$ as $w\to\infty$ in $\N$. The same argument applies to the scales in $i/j+\N$, $0\le i<j$, and gives the same limit along $j^{-1}\N$. A real scale $s$ lies between two consecutive points $w\le s\le w'=w+1/j$ of this grid. As $\Xi_k$ and $D_s$ increase with $k$ and $s$, and $\abs{D_s}e^{-s}\to1$, the upper limit of $e^{-s}\abs{\Xi_{\lfloor e^s\rfloor}\triangle D_s}$ is at most $C(e^{1/j}-1)$. Let $j\to\infty$. This proves $\abs{\Xi_k\triangle D_{\log k}}=o(k)$ almost surely.

\emph{Positions.} By the counts, $e^{-v}\abs{\{x\in D_v:q_x\in Q\}}=(\beta_v*G_{\sigma(v)})(Q)+o(1)$ for every rational cube $Q$, where $q_x$ is the position of $x$. For given $\beta$, $e^{-v}\abs{D_v}\to1$, and $\beta_v*G_{\sigma(v)}\to\beta$ weakly because $\sigma(v)\to0$. Comparing the empirical measure of the positions in $D_v$ with $\beta_v*G_{\sigma(v)}$ on finite partitions of large boxes into small rational cubes, we see that it converges weakly to $\beta$, whether or not $\beta$ charges the faces of the cubes, and so does that of $\Xi_k$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cor:pure}]
(1) The ratio $\abs{\Xi_k\triangle D_{\log k}}/k$ is bounded and tends to zero $m^\beta$-almost surely, so its mean tends to zero. Let $m$ be any order-invariant measure with this property. Given $\Xi_n$ and the later births, the law of $x_1,\dots,x_k$ is $\mathrm{law}_k(\nu^{\Xi_n})$, and by Lemma~\ref{lem:compare}(3) and~\eqref{eq:profile-rate} its distance to $\mathrm{law}_k(m^\beta)$ is at most $Ck\abs{\Xi_n\triangle D_{\log n}}/n+o(1)$, which tends to zero in $L^1$. Hence $m=m^\beta$. Moreover, conditional probabilities given $\Xi_n$ and the later births converge to constants, so the tail $\sigma$-algebra is trivial, and Lemma~\ref{lem:BL}(3) applies. Extremality also follows from a general fact: for every sequence of finite orders whose sizes tend to infinity, a limit of uniform linear extensions is extremal~\cite[Theorem~1.2]{VignaliE}.

(2), (3) If $x\in X$ is not born, nothing above $x$ is born. Let $\mathbb B$ be an open ball about the position of $x$, of any radius if there is no horizon, and of radius less than $\eta_+-\eta_x$ if there is one. A point over $\mathbb B$ that is not above $x$ has height less than $\eta_x$ plus the radius, which is less than $\eta_+$. So all but finitely many events over $\mathbb B$ lie above $x$. The frequency of births over $\mathbb B$ would thus be zero, while its lower limit is at least $\beta(\mathbb B)$. This is positive for a suitable $\mathbb B$ without a horizon, and with a horizon if $\beta(\mathbb B_x)>0$.

Let there be a horizon and $\beta(\mathbb B_x)=0$. We first note that if a set $\up y$ satisfies $\abs{\Xi_n\cap\up y}=o(n)$ almost surely, then $y$ is almost surely not born. Indeed, for $\tau=K/n$ and given $\Xi_n$, the first $k$ births lie in $A_\tau$ unless a binomial variable of mean $K$ is less than $k$, and by Lemma~\ref{lem:count-local} $y$ is in $A_\tau$ with probability at most $K\abs{\Xi_n\cap\up y}/n$. Let $n\to\infty$ and then $K\to\infty$. Now let $y$ be a strict successor of $x$. As no two events are lightlike related, the closed ball $\overline{\mathbb B}_y$ is contained in $\mathbb B_x$, and all of $\up y$ has its positions in $\overline{\mathbb B}_y$. The empirical measures converge weakly to $\beta$ and $\beta(\overline{\mathbb B}_y)=0$, so $\abs{\Xi_n\cap\up y}=o(n)$, and $y$ is not born. Hence $\Xi_n\cap\up x\subset\{x\}$ for all $n$, and $x$ is not born either. If $\beta(O)=0$ for some nonempty open set $O$, then $\mathbb B_x\subset O$ for some $x\in X$, because every cylinder that ends at the horizon contains events; so $m^\beta$ is not faithful.

(4) The two almost sure limits differ. The last bound follows from $\abs{D_v^\beta\triangle D_v^{\beta'}}\le e^v(\abs{\beta-\beta'}+o(1))$ and Lemma~\ref{lem:compare}(3) with $v\to\infty$.
\end{proof}

The same construction works in finite space.

\begin{proposition}[Finite space]\label{cor:torus-many}
Let space be a flat torus $(\R/L\Z)^d$ and let the expansion belong to the class \textup{(R)} with $\blur<\infty$. Almost surely, for every probability measure $\beta$ on the torus, $X$ carries an extremal order-invariant measure under which almost surely the positions of the first $k$ births have the limiting distribution $\beta$ as $k\to\infty$. For distinct $\beta$ these measures are mutually singular. Without a horizon all order-invariant measures of $X$ are faithful.
\end{proposition}
So a finite universe with $a=t(\log(e+t))^p$, $t>0$, $\frac12<p\le1$, has uncountably many extremal order-invariant measures, although it has no horizon.
\begin{proof}
We repeat the construction, which becomes simpler because there is no far away. Constants may now depend on the torus. Let $G_s$ be the heat kernel of the torus, the sum of the translates of the Gaussian one, and
\[
\varphi_v=\varphi^\beta_v=e^{E(v)}\bigl(\beta*G_{\sigma(v)}+v^{-2}\bigr),
\]
with $E$ as in Lemma~\ref{lem:resting}. Put $D_v=\{x\in X:V\le e^v\varphi_v\}$.

\emph{This is a barrier for large $v$.} Let $u=\beta*G_\sigma$. If $\sigma\le1$, then $u\le M:=C\sigma^{-d/2}$, and~\eqref{eq:gauss} holds: lift $\beta$ to a periodic measure on $\R^d$, split the convolution at $\abs z^2=16\sigma\log(M/u)$, and note that $(1+\abs z^2/\sigma)^{i/2}e^{-\abs z^2/4\sigma}\le Ce^{-\abs z^2/16\sigma}\,e^{-\abs z^2/16\sigma}$, where the first factor is at most $u/M$ in the outer part and the integral of the second one is at most $C\sigma^{d/2}M$. The rest of the proof of Lemma~\ref{lem:resting} applies with the constant $1$ in place of $\psi_\lambda$. In the main part the floor contributes $E'v^{-2}-2v^{-3}$, which is negative, and~\eqref{eq:ceilgain} follows as before from $E'=-B(\log v/v)^2$, for $B$ large. The mass of $\varphi_v$ is $1+O(\varepsilon_v)$. Moreover, for large $v$, $D_v$ is a finite down-set and increases with $v$: the slope of the graph $V=e^v\varphi_v$ is $\ell_*\abs{\nabla\varphi_v}/\varphi_v$, where $\ell_*$ is the value of $\ell$ on the graph, and this is small, and $\partial_v(v+\log\varphi_v)\ge\frac12$.

\emph{Descent.} We say that a down-set $D$ is under $\varphi$ at scale $v$ if $V(z)<e^{1/v}e^v\varphi_v(x_z)$ for all $z\in D$. The conclusion of Lemma~\ref{lem:ceiling} holds, and its proof is shorter. No wall is needed: take $f=0$, and let $R$ be the region over the whole torus between the constant height $\eta_0$ with $V(\eta_0)=y^{-K-6}e^y$ and the graph on which $V=e^{1/y}e^y\varphi_y$. Theorem~\ref{thm:volume} covers tori whose side lies between $N^{-\delta}$ and $N^\delta$; here $N=e^n$. The two comparisons of labels are the same: for $z\in D$ above $\eta_0$ the label of $z$ in $D$ is stochastically at least its label in $X\cap R$ (Lemma~\ref{lem:sandwich}), and if $z\in X\cap R$ has $\lambda_z\le e^{-h}$ and $W(z)>e^{-h}(1+y^{-3})$, the integral in Proposition~\ref{prop:onestep} is too large. On the lower face $W\le y^{-5}$ because $\varphi_s\ge e^{-1}s^{-K}$, and $D\cap\{\eta>\eta_0\}\subset R$ because $D$ is under $\varphi$. At the end of the proof the inequality is again strict, because $e^{1/y}(1+Cy^{-3})<e^{1/(y-h)}$ for large $y$.

\emph{Filling and limit.} The counts (N1) and (N2) of Lemma~\ref{lem:counts} hold on the torus with the same proof, and hence for all $\beta$ at once, because the finite net of rounded graphs used there can be taken periodic. Order $D_Y$ uniformly and go down to $v$. Except with probability $C\exp(-e^{v/4})$ the set $A_v$ is under $\varphi$ at scale $v$. It is then contained in a set $\mathsf B\supset D_v$ with at most $e^v(1+C\varepsilon_v)$ elements, by (N1) and (N2), and it has at least $e^v(1-C\varepsilon_v)$ elements, being binomial. So $\abs{A_v\triangle D_v}\le C\varepsilon_ve^v$. As in the proof of Theorem~\ref{thm:profile}, now without a far part, so with $\beta^{\mathrm{far}}(w)=h_w=0$ at every scale $w$, the laws of the first $k$ births converge in total variation as $Y\to\infty$, the limit is an order-invariant measure under which $\abs{\Xi_k\triangle D_{\log k}}=o(k)$ almost surely, and the positions have the limiting distribution $\beta$. It is extremal by~\cite[Theorem~1.2]{VignaliE}. Distinct limiting distributions give mutually singular measures. Without a horizon each event $x$ is comparable to all but finitely many others, because every point of height more than $\eta_x$ plus the diameter of the torus is above $x$. So it is almost surely born under every order-invariant measure.
\end{proof}

Part~(1) of Proposition~\ref{cor:pure} singles out $m^\beta$ by the condition $\EE\abs{\Xi_k\triangle D_{\log k}^\beta}=o(k)$, which prescribes the set of the first $k$ births up to $o(k)$ events. Prescribing the limiting distribution alone gives no explicit control of this symmetric difference. Without a horizon the births have a limiting distribution under every order-invariant measure, and the measure is faithful, whether or not it is one of the $m^\beta$; this is shown in Section~\ref{subsec:every-setting}. Whether the limiting distribution determines an extremal measure, so that the $m^\beta$ are all of them, is open here (Section~\ref{subsec:open}).

\section{Which beginnings allow a list, and how its births are distributed}\label{sec:beginning}
The criterion $\blur<\infty$ looks at late times only. We now show that the beginning of the universe, however irregular, can never create a birth one event at a time. If it is the beginning of the sprinkling itself, and the expansion is nearly linear at late times, it cannot prevent one either. A very uneven beginning can. For expansions that are nearly linear at late times, with $\blur<\infty$ and no horizon, we say exactly which ones do (Theorem~\ref{thm:every-beginning}): it is enough to count, along a Brownian path, the initial events in its past. On the way we find, again for expansions that are nearly linear at late times, that every birth, and not only those constructed in Section~\ref{sec:distribution}, spreads its events over space according to a definite limiting distribution, and that without a horizon no birth is partial. The last two subsections describe the possible distributions when there is a horizon, for every expansion of infinite volume. Examples of uneven beginnings are in Section~\ref{sec:uneven}.

\emph{Order of the proofs.} Theorem~\ref{thm:threshold}(1) is already proved for the class \textup{(R)}, in Sections~\ref{sec:nolist} and~\ref{sec:distribution}. Corollary~\ref{cor:nopartial} and Theorem~\ref{thm:every-beginning} use this case only, together with Theorem~\ref{thm:beginning} and, when $\ell$ is unbounded at late times, Lemma~\ref{lem:regular-a}(2). Proposition~\ref{thm:hombeginning}, whose proof comes after them, uses all of these and gives Theorem~\ref{thm:threshold}(1) in general.

\subsection{A beginning never creates a list}\label{subsec:cannot}
Let $P$ be an ordered set as in Section~\ref{sec:histories}. The example to keep in mind is the set of all events of a sprinkling before a fixed time: it is infinite, and it has no list of its own. In general, \label{ix:beg}a \emph{beginning} of $P$ is a down-set $Z$, usually infinite, that carries no order-invariant measure: it has no list of its own. The question is whether adding $Z$ can create a list that the other events do not have. It cannot. A down-set is a beginning if it contains no infinite chain, by Lemma~\ref{lem:BL}(2). For example, if $M$ is one of our spacetimes and $X\subset M$ is any set with finite pasts, homogeneous or not, the events of $X$ before a fixed time $\eta_0$ form a beginning, provided that $X$ is locally finite: a chain that starts at $x$ and stays below $\eta_0$ lies in a compact set.  As before, $\mathrm{law}_k(m)$ is the law of the first $k$ births under $m$.

\begin{theorem}[A beginning never adds a list]\label{thm:beginning}
Let $Z$ be a beginning of $P$ and $Q=P\setminus Z$, with the induced order.
\begin{enumerate}
\item Under every order-invariant measure of $P$, $\abs{\Xi_k\cap Z}/k\to0$ in probability.
\item There is an affine injective map $m\mapsto m_Q$ from the order-invariant measures of $P$ to those of $Q$, given by
\[
\mathrm{law}_k(m_Q)=\lim_{n\to\infty}\EE_m\,\mathrm{law}_k(\nu^{\Xi_n\cap Q}),
\]
and it sends extremal measures to extremal measures.
\end{enumerate}
\end{theorem}
In particular, if $Q$ has no order-invariant measure, neither has $P$. A beginning weighs nothing, and it never adds a possibility. It can remove some, or all. For instance, let $Q$ be a chain $y_1<y_2<\cdots$ and let $Z$ consist of $a_k$ events below $y_k$ and not below $y_{k-1}$, unrelated to each other. By~\cite[Proposition~9.3]{BLfixed} $P$ has an order-invariant measure if and only if $\sum_{k\ge2}a_k/b_k<\infty$, where $b_k$ is the number of events below $y_k$. This is equivalent to $\sum a_k/k<\infty$: we have $b_k\ge k-1$, and if the first sum is finite, then $b_k=O(k)$, because $b_k-a_k=b_{k-1}+1$.

The proof of Theorem~\ref{thm:beginning} is in Appendix~\ref{app:beginning}. If a positive proportion of the births were in $Z$, one could look at the births in $Z$ only, at every scale, and extract from them an order-invariant measure of $Z$. The FKG inequality says that this extraction loses no compactness.

The frequencies of births in a down-set converge almost surely, for a general reason. For $U\subset P$ let $f_n(U)=\abs{\Xi_n\cap U}/n$, and let $\mathcal G_n$ be generated by $\Xi_n$ and $x_{n+1},x_{n+2},\dots$. These $\sigma$-algebras decrease with $n$.

\begin{lemma}[Frequencies]\label{lem:freq}
Let $U$ be an up-set of $P$.
\begin{enumerate}
\item For $1\le k\le n$, $\EE_m[f_k(U)\mid\mathcal G_n]\le f_n(U)$. Hence $f_n(U)$ converges, almost surely and in $L^1$, to a limit $f(U)$ which is measurable with respect to the tail $\sigma$-algebra, and $\EE_mf_k(U)\le\EE_mf(U)$ for every $k$. For a down-set all inequalities are reversed.
\item If $f(U)=0$ almost surely, then almost surely no element of $U$ is born.
\item Let $m$ be extremal. Then $f(U)$ is a constant, and $x\in P$ is born almost surely if $f(\up x)>0$ and almost surely never born if $f(\up x)=0$. If $\mathsf M$ is a set of minimal elements, $f(\up{\mathsf M})\ge m(x_1\in\mathsf M)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Given $\mathcal G_n$ the order of $D=\Xi_n$ is uniform. Let $I=D\setminus U$, a down-set of $D$, and let $A_i$ be the set of the first $i$ births. If $i<n$ and $I\setminus A_i\ne\emptyset$, then by~\eqref{eq:contraction}, applied to the order $D\setminus A_i$, the next birth is in $I$ with conditional probability at least $\abs{I\setminus A_i}/(n-i)$. So $\abs{I\setminus A_i}/(n-i)$ is a supermartingale for $i<n$, and $\EE\abs{I\setminus A_k}\le(1-k/n)\abs I$. Therefore $\EE\abs{A_k\cap I}\ge\frac kn\abs I$, which is the claim. As $f_k(U)$ is $\mathcal G_k$-measurable, the $f_n(U)$, read for decreasing $n$, form a bounded supermartingale, and the backward convergence theorem applies. The limit does not depend on the order of the first $k$ births, for every $k$.

(2) $\EE f_k(U)\le\EE f(U)=0$ for every $k$.

(3) The tail $\sigma$-algebra is trivial by Lemma~\ref{lem:BL}(3). If $f(\up x)>0$, some element above or equal to $x$ is born, hence $x$ is. The last claim is $\EE f_1(\up{\mathsf M})\le f(\up{\mathsf M})$.
\end{proof}
The frequencies of down-sets under extremal measures were introduced by Vershik~\cite[Section~2]{VershikGroups}, who states that they exist and are constant; for chains see also~\cite[Section~1.3]{VershikChains} and~\cite[Example~1]{BLfixed}. We give a proof because we need the inequalities. There is a consequence for beginnings.

\begin{corollary}\label{cor:beginning-as}
Let $Z$ be a beginning of $P$. For every order-invariant measure $m$ of $P$, $\abs{\Xi_k\cap Z}/k\to0$ $m$-almost surely, and $m(\sup_{k\ge K}\abs{\Xi_k\cap Z}/k>r)\le r^{-1}\,\EE_m\abs{\Xi_K\cap Z}/K$ for all integers $K\ge1$ and all $r>0$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:beginning}(1) the ratio tends to zero in probability, hence in mean, since it is at most one. By Lemma~\ref{lem:freq} it converges almost surely, so its limit is zero. For decreasing $k$ it is a nonnegative submartingale, and Doob's inequality applies to $k=n,n-1,\dots,K$; let $n\to\infty$.
\end{proof}

\subsection{For nearly linear expansions the sprinkling's own beginning never prevents a list}\label{subsec:homogeneous-beginning}
The early events of the sprinkling change nothing: if the expansion is nearly linear at late times, the birth blur alone decides. The proof uses two properties of this beginning: its law is the same everywhere in space, and the mean number of early events in the past of a point is finite.

\begin{proposition}\label{thm:hombeginning}
Suppose that the expansion is nearly linear at late times. Then almost surely $X$ carries an order-invariant measure if and only if $\blur<\infty$, and in this case it carries a faithful one. If $\blur<\infty$ and there is no horizon, the conclusions of Theorem~\ref{thm:distribution} hold.
\end{proposition}
The proof is in Section~\ref{subsec:criterion}. This completes the proofs of Theorems~\ref{thm:threshold}(1) and~\ref{thm:distribution}, which the preceding sections give for expansions of the class \textup{(R)}, except for the converse part of Theorem~\ref{thm:distribution}; that part is Theorem~\ref{thm:every-profile} with Corollary~\ref{cor:nopartial} below. Nothing is assumed about early times except that pasts are finite. It does not matter whether the universe begins with a singularity or on a smooth slice, whether there is a particle horizon, or whether its age is finite. For example, $a(t)=e^{-t^2}$ as $t\to-\infty$ is allowed for $d\ge2$. If pasts are infinite, as for a spatially flat de Sitter space without a beginning, or if $a$ tends to a positive limit as $t\to-\infty$, no nonempty finite down-set exists and there is nothing to be born first. Table~\ref{tab:beginnings} in Section~\ref{sec:uneven} collects these cases and others.

\subsection{Every list of a nearly linear expansion has a limiting distribution of births}\label{subsec:every-setting}
\emph{Setting.} Let $P\subset(\eta_-,\eta_+)\times\R^d$ be a random set, ordered by the light cones, such that the past of each point of $(\eta_-,\eta_+)\times\R^d$ contains finitely many elements of $P$. Suppose that for some $\eta_0<\eta_+$ the set $Q$ of the elements of $P$ later than $\eta_0$ is the sprinkling, after $\eta_0$, of an expansion that is nearly linear at late times, and that $\int^{\eta_+}\ell\dd\eta<\infty$. We may choose $\eta_0$ as late as we like. With $\hat V=V-V(\eta_0)$ and $\hat\ell=\hat V/a^{\bar d}$ we have
\begin{equation}\label{eq:late-part}
1-\frac{\dd\log\hat\ell}{\dd\log\hat V}=\frac{\hat V}V\Bigl(1-\frac{\dd\log\ell}{\dd v}\Bigr),
\end{equation}
and $\hat\ell/\ell=\hat V/V\to1$; also $\hat\ell^2\,\dd\log\hat V=(\hat V/V)\,\ell^2\dd v$, so the birth blur of the new expansion is finite if and only if $\blur<\infty$. So if $\eta_0$ is late, $Q$ is the sprinkling of an expansion of the class \textup{(R)} that begins at $\eta_0$, with $V(\eta_0)=0$; if $\ell$ is bounded at late times, this is also true when the integral of $\ell$ is infinite. \emph{From now on $V,\ell,\sigma,\eta(v)$ refer to this new expansion}, and $\blur<\infty$. (When $\blur<\infty$, $\ell$ is bounded at late times by Lemma~\ref{lem:regular-a}(2).)

The rest, $Z=P\setminus Q$, is a beginning. Indeed an infinite chain in $Z$ that starts at $z$ would stay at heights between $\eta_z$ and $\eta_0$ and at positions within $\eta_0-\eta_z$ of $x_z$. This set is covered by the pasts of finitely many points of height between $\eta_0$ and $\eta_+$. Nothing else is assumed on $Z$, which may depend on $Q$. The setting contains the sprinklings of all expansions that are nearly linear at late times with $\blur<\infty$, and the uneven beginnings of Section~\ref{subsec:criterion}.

The \label{ix:lim}\emph{limiting distribution} of an order-invariant measure is that of the positions of its first $n$ births as $n\to\infty$, if it exists almost surely. It may be random.

\begin{theorem}[Every list has a limiting distribution]\label{thm:every-profile}
In this setting, for almost every $Q$ the following holds for all sets $Z$ and all order-invariant measures $m$ of $P=Z\cup Q$ at once. Under $m$, almost surely, the positions of the first $n$ births have a limiting distribution as $n\to\infty$, which is a probability measure $\beta$ on $\R^d$. If $m$ is extremal, $\beta$ is not random.
\end{theorem}

\emph{Idea of the proof.} Let $\mu_n$ be the empirical distribution of the positions of the first $n$ births. Given the set $\Xi_n$ and the later births, look at the events of $\Xi_n\cap Q$ over a cube $C$ that are not very far away, together with their pasts in $Q$. This is a down-set of $Q$. If it is ordered alone, the expected number of births outside $C^\varepsilon$, again not very far away, among the labels up to $k/n$ is $o(k)$ as $k\to\infty$, if $n$ is large enough for $k$ (Lemma~\ref{lem:notravel}), because the total time $\sigma(\log k)$ during which births can still spread is small. If the rest of $\Xi_n$ is added, the FKG inequality for uniform labels says that no birth is lost at the scale $k$, apart from what the beginning costs. The proportion of births very far away tends to zero. Hence $\EE[\mu_k(C^\varepsilon)\mid\mathcal G_n]$ is at least $\mu_n(C)$, up to small errors: mass cannot leave a place. As the total mass is one, it cannot arrive either. The details are in Appendix~\ref{app:every}.

\begin{corollary}[No birth is partial]\label{cor:nopartial}
If moreover $\eta_+=\infty$, then for almost every $Q$ and all $Z$ every order-invariant measure of $P$ is faithful. In particular, for a homogeneous sprinkling with an expansion that is nearly linear at late times and without a horizon, every order-invariant measure is faithful.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:BL}(3) we may take $m$ extremal. Let $\beta$ be its limiting distribution, $\mathbb B$ an open ball with $\beta(\mathbb B)>0$, and $x\in P$. An element of $Q$ over $\mathbb B$ that is not above $x$ has bounded height, so there are finitely many. There are also finitely many elements of $Z$ over $\mathbb B$, because all of them lie in the past of one late point. By Theorem~\ref{thm:every-profile} infinitely many events over $\mathbb B$ are born. So one of them belongs to $Q$ and is above $x$, and $x$ is born. In the second claim, if $\blur=\infty$ there is no order-invariant measure, by Lemma~\ref{lem:regular-a}(2) if $\ell$ is unbounded at late times and by Theorems~\ref{thm:threshold}(1) and~\ref{thm:beginning} if not, and otherwise the setting applies.
\end{proof}
The restriction to $\eta_+=\infty$ is necessary: with a horizon $m^\beta$ is not faithful if $\beta$ does not charge some nonempty open set. In that case the proof of Proposition~\ref{cor:pure}(3) and Lemma~\ref{lem:freq} show that, for every extremal $m$, an event $x\in Q$ is born if and only if $\beta(\mathbb B_x)>0$.

\begin{corollary}\label{cor:as-profile}
In the setting of Section~\ref{subsec:every-setting}, for almost every $Q$ the following holds for all sets $Z$, all probability measures $\beta$ on $\R^d$ and all order-invariant measures $m$ of $P$ at once. If $\EE_m\abs{\Xi_k\triangle D^\beta_{\log k}}=o(k)$, where $D^\beta_v\subset Q$ is the set of Theorem~\ref{thm:profile}, then under $m$ the positions of the first $k$ births have the limiting distribution $\beta$ almost surely.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:every-profile} the empirical distributions converge almost surely to some $\beta'$. By the hypothesis they have the same limit, in probability along a subsequence, as those of $D^\beta_{\log k}$, which is $\beta$ by the end of the proof of Theorem~\ref{thm:profile}.
\end{proof}
The word ``all'' matters here: the exceptional set of sprinklings depends neither on $\beta$ nor on the beginning.

\subsection{Uneven beginnings: an exact criterion, counted along Brownian paths}\label{subsec:criterion}
We keep the setting of Section~\ref{subsec:every-setting} and suppose that there is no horizon. The time $\eta_0$, late enough as there, is fixed, and we translate time so that $\eta_0=0$. Then $V(r)$ is the volume that the universe produces after $\eta_0$, per unit of comoving space, until light emitted at $\eta_0$ has traveled the distance $r$. The initial events $Z$ may be any subset of $\{\eta\le0\}\times\R^d$, homogeneous or not, such that for all $y\in\R^d$ and $r>0$
\[
N_y(r)=\abs{\{z\in Z:\eta_z+\abs{x_z-y}<r\}}
\]
is finite. We write $z=(\eta_z,x_z)$. This is the number of initial events in the chronological past of the point at height $r$ and position $y$.

The births of a large level $v$ sit at the height $\eta(v)$, and in our proofs the density of their positions is controlled, as one goes down from $v=\infty$, by the heat kernel at time $\sigma(v)=\blur(v,\infty)$. The criterion is stated with the corresponding Brownian motion. This is an auxiliary process; we do not claim that the births themselves converge to it. Let $W$ be a standard Brownian motion in $\R^d$ and
\[
\mathsf W^x_v=x+\sqrt2\,W(\sigma(v)),\qquad\mathsf W^x_\infty=x\in\R^d .
\]
We say that the path \emph{sees} $z$ at level $v$ if $z$ is \label{ix:GZ}in the past of the point $(\eta(v),\mathsf W^x_v)$, that is, if $\eta_z+\abs{\mathsf W^x_v-x_z}<\eta(v)$. So $N_{\mathsf W^x_v}(\eta(v))$ is the number of initial events that it sees at level $v$. Let
\[
\mathsf G_Z=\bigl\{x\in\R^d:\ \text{almost surely }N_{\mathsf W^x_j}(\eta(j))\le e^j\text{ for all large integers }j\bigr\}.
\]
Here $Z$ is given, and ``almost surely'' refers to $W$. The event depends on $W$ near time zero only, so by Blumenthal's zero--one law its probability is zero or one. The set $\mathsf G_Z$ is Borel: $Z$ is countable, so $N_{\mathsf W^x_j}(\eta(j))$ is a Borel function of $x$ and of the path.

\begin{theorem}[Exact criterion for uneven beginnings]\label{thm:every-beginning}
Suppose that the expansion is nearly linear at late times and has no horizon, let $\blur<\infty$, and let $P=Z\cup Q$ be as above. For almost every sprinkling $Q$ the following holds for all sets $Z$ at once, whether they depend on $Q$ or not.
\begin{enumerate}
\item $P$ carries an order-invariant measure if and only if $\mathsf G_Z\ne\emptyset$. All its order-invariant measures are faithful.
\item A probability measure $\beta$ on $\R^d$ is the limiting distribution of an extremal order-invariant measure of $P$ if and only if $\beta(\mathsf G_Z)=1$. In this case there is exactly one order-invariant measure with $\EE\abs{\Xi_k\triangle D^\beta_{\log k}}=o(k)$, and it is extremal.
\end{enumerate}
\end{theorem}
\emph{A universe can be born around $x$, with $\delta_x$ as the limiting distribution of its births, if and only if the Brownian path from $x$ almost surely sees, for all large $j$, at most $e^j$ initial events at the level $j$}, where $e^j$ is about the number of births that have then taken place. One only has to count. If $\blur=\infty$, there is no order-invariant measure, whatever $Z$ is, by Theorems~\ref{thm:threshold}(1) and~\ref{thm:beginning}, applied to the events after a late time. So for expansions that are nearly linear at late times and have no horizon the theorem answers the question for all beginnings. For these ordered sets it also answers a problem of Brightwell and \L uczak~\cite[Section~11, Problem~1]{BLfixed}, who ask for a reasonably simple description of the ordered sets that carry a (faithful) order-invariant measure; for downward-branching trees they have a criterion~\cite[Proposition~9.3]{BLfixed}. Uniqueness is claimed in (2) only under the condition stated there, and not among all measures with the limiting distribution $\beta$. The beginning may contain chains of any finite length, and the proof also allows one to keep only a part of the relations inside $Z$, provided that $P$ remains an ordered set.

The number $e^j$ in the definition of $\mathsf G_Z$ is not delicate. It can be replaced by $j^ae^j$, and the bound by the condition that the number of initial events is $o(e^j)$, in the following sense.

\begin{proposition}\label{prop:count}
For $x\in\R^d$ the following are equivalent.
\begin{enumerate}
\item \textup{(E)} There are numbers $v_z$, $z\in Z$, with $\sum_ze^{-v_z}<\infty$ such that almost surely the path $\mathsf W^x$ sees $z$ at level $v_z$ for finitely many $z\in Z$ only.
\item For some $a\ge0$, with positive probability $N_{\mathsf W^x_j}(\eta(j))\le j^ae^j$ for all large integers $j$.
\item Almost surely $N_{\mathsf W^x_v}(\eta(v))=o(e^v)$ as $v\to\infty$.
\end{enumerate}
They hold if and only if $x\in\mathsf G_Z$. Moreover the numbers $v_z$ in \textup{(E)} can be chosen independently of $x\in\mathsf G_Z$.
\end{proposition}
By (3) the set $\mathsf G_Z$ can only become smaller when initial events are added, and $\mathsf G_{Z_1\cup Z_2}=\mathsf G_{Z_1}\cap\mathsf G_{Z_2}$ for two beginnings $Z_1$ and $Z_2$, since $N_y$ is monotone and subadditive as a function of the beginning. Nor does this set depend on the time that separates the beginning from the later events: for two admissible choices of $\eta_0$, almost surely the two sets coincide, because each of them is the set of the $x$ for which $\delta_x$ is the limiting distribution of an extremal order-invariant measure of $P$ (Theorem~\ref{thm:every-beginning}(2)).

The equivalence is proved in Appendix~\ref{app:every}. Condition (E) says what each initial event costs. The number $v_z$ is to be chosen; it is the level at which one accepts to pay for $z$. Being born before the first $e^v$ births of $Q$, the event $z$ takes up a proportion $e^{-v}$ of them, and the total price must be finite. At that level $z$ must be out of sight, with finitely many exceptions. For the chain with side branches of Section~\ref{subsec:cannot}, where there is no space and hence no path, the same sum $\sum_ka_k/k$ remains.

\emph{Idea of the proof.} Suppose $\beta(\mathsf G_Z)=1$, and go down from a late set of births spread according to $\beta$. From the level $v_z$ on, remove $z$ together with everything above it. Up to small errors the barrier of Lemma~\ref{lem:resting} is a heat flow; with the removals it becomes, again up to small errors, the heat flow restricted to the paths that have not yet seen a removed initial event. By (E) almost no path is lost, so that almost no birth is, and below the level $v_z$ the event $z$ costs at most a constant times $e^{-v_z}$. Conversely, suppose that there is a birth, and take an extremal one. It has a limiting distribution $\beta$, which is not random. At large scales the normalized number of births in a fixed cube is bounded, up to an additive error that tends to zero, by the mass of the paths that reach the cube and satisfy the avoidance conditions~\eqref{eq:slackJ}. Up to a small margin, such a path cannot see an initial event $z$ before the births include an event above $z$, and by then $z$ is born itself. As only about $e^w$ events are born before the scale $w$, this bounds the number of initial events that are seen at each level by a constant times $e^w$, for $\beta$-almost every starting point. A path that avoids a countable family of moving balls near time zero avoids them with a margin (Lemma~\ref{lem:margin}), and this margin pays for the constant.

\begin{proof}[Proof of Proposition~\ref{thm:hombeginning}]
If $\ell$ is not bounded at late times, then $\blur=\infty$ and there is no order-invariant measure, by Lemma~\ref{lem:regular-a}(2). Let $\ell$ be bounded at late times. If $\eta_+<\infty$, then $\int^{\eta_+}\ell\dd\eta<\infty$, and Theorem~\ref{thm:threshold}(2) applies. Let $\eta_+=\infty$, and let $Q$ and $Z$ be the parts of $X$ after and before a late time $\eta_0$. As we have seen, $Q$ is the sprinkling of an expansion of the class \textup{(R)}. If $\int\ell\dd\eta=\infty$, then $Q$ has no order-invariant measure by Theorem~\ref{thm:threshold}(1), already proved for the class \textup{(R)} in Section~\ref{subsec:escape}, and neither has $X$ by Theorem~\ref{thm:beginning}. Let the integral be finite, and $\eta_0=0$. The volume of the past of a point is finite, so $\int_{\eta<0}a^{\bar d}(1+\abs\eta)^d\dd\eta<\infty$, and the mean of $N_0(r)$ is at most $C(1+r)^d$. By the Borel--Cantelli lemma along the powers of two, and by monotonicity, almost surely $N_0(r)\le C_X(1+r)^{2d}$ for all $r$. As $\eta(j)\le Cj$ and the path is bounded, it sees at level $j$ at most $C'(1+j)^{2d}$ initial events. So $\mathsf G_Z=\R^d$, and Theorem~\ref{thm:every-beginning} gives, for every $\beta$, a faithful extremal order-invariant measure with limiting distribution $\beta$. For different $\beta$ these measures are mutually singular. The converse part of Theorem~\ref{thm:distribution} is Theorem~\ref{thm:every-profile} with Corollary~\ref{cor:nopartial}.
\end{proof}

Vershik asks whether an ergodic central measure of an ordered set is determined by the frequencies of the ideals, and how many such measures give frequency zero to all proper ideals~\cite[Problem~1]{VershikGroups}. His orders have a least element. One can be added to $P$, always born first, without changing the order-invariant measures or the frequencies. He also assumes that there are no maximal elements. This is so here as soon as there is an order-invariant measure: every element is then born (Corollary~\ref{cor:nopartial}), hence the bottom of an infinite chain (Lemma~\ref{lem:BL}(2)).

\begin{proposition}[Frequencies are trivial]\label{prop:profile-determines}
In the setting of Section~\ref{subsec:every-setting} let $\eta_+=\infty$. For almost every $Q$ the following holds for all sets $Z$ and all order-invariant measures $m$ of $P=Z\cup Q$ at once: $m$-almost surely $\abs{\Xi_n\cap J}/n\to0$ for all down-sets $J\ne P$ simultaneously. In particular, under the hypotheses of Theorem~\ref{thm:distribution}, almost surely $X$ carries uncountably many faithful extremal order-invariant measures under which every down-set has the same frequency.
\end{proposition}
\begin{proof}
Let $x\in P$ and $J_x=P\setminus\up x$, a down-set. An order-invariant measure of $J_x$ would be an order-invariant measure of $P$ under which $x$ is never born, contrary to Corollary~\ref{cor:nopartial}. If $J_x$ is infinite, it is therefore a beginning, and its frequency is almost surely zero by Corollary~\ref{cor:beginning-as}; if it is finite, this is clear. There are countably many $x$, and every down-set $J\ne P$ is contained in some $J_x$. For the last claim take the measures of Theorem~\ref{thm:distribution} with $\beta=\delta_z$, $z\in\R^d$: they are mutually singular, and every down-set has frequency zero or, if it is $X$, one.
\end{proof}
So for the sprinklings of Theorem~\ref{thm:distribution} the answer to the first question is no, and the number asked for in the second is infinite, even uncountable. The proposition says nothing about the lattices $\N^d$ that are Vershik's main example; there, finitely many distinct frequencies of sum one, attached to the chains that make up a one-dimensional ideal in a way that agrees with the order of these chains, determine a unique one-dimensional ergodic central measure~\cite[Theorems~1 and~2]{VershikChains}. That frequencies need not suffice can also be seen from an example of Brightwell~\cite[Example~5]{BLfixed}: there every element is incomparable to finitely many others only, so that there is no infinite proper down-set at all, and yet there are at least two order-invariant measures.

What distinguishes the measures of Theorem~\ref{thm:distribution} is their limiting distribution. Theorem~\ref{thm:every-profile} says that every order-invariant measure has one. It does not say that the limiting distribution determines the measure among the extremal ones, and we leave this open here (Section~\ref{subsec:open}).

\emph{Related results.} For given $x$ the condition on the path in Theorem~\ref{thm:every-beginning} is a classical one. By (E) it says that the union of the sets $\{\sigma(v_z)\}\times\{y:\abs{y-x_z}<\eta(v_z)-\eta_z\}$ is avoided by space-time Brownian motion immediately after it leaves $(0,x)$. Questions of this kind go back to Petrovsky~\cite{Petrovsky} and are the subject of the parabolic Wiener test~\cite{EvansGariepy}, whose probabilistic form is in~\cite[Theorem~1]{Uchiyama}, with an analogue for random walks in~\cite[Theorem~1]{FukaiUchiyama}. What we have not found in the literature is the count that decides here, and the link with random orders. On order-invariant measures, the closest results that we know are the criterion of~\cite{BLfixed} for fixed downward-branching trees and, for random orders, the counting argument of~\cite{VignaliA}, which excludes order-invariant measures on the sprinkled quadrant and light cone. That spreading can exclude Gibbs measures is classical on the line of times. For a convolution semigroup with positive densities on a locally compact separable abelian group, a Gibbs measure exists only if the group is compact~\cite[Theorem~6.1 and Proposition~6.3]{DangNgocYor}; for random walks with positive transition probabilities on countable abelian groups this was shown by Spitzer~\cite[Section~3]{Spitzer}. In particular Brownian motion in $\R^d$ has none. Kesten extended Spitzer's result to strictly positive matrices $Q$ on a countable set with $Q^2$ finite: there is no Gibbs measure if $\sum_{n=1}^mQ^n(x,x)$ is at least a positive constant for some $m$ and all $x$, unless $Q$ is of the form $Q(x,y)=\lambda v(x)P(x,y)/v(y)$ with $\lambda>0$, $v>0$ and $P$ a positive recurrent stochastic matrix~\cite[Theorem~2]{Kesten}. An upper bound on a density has served to bound its spread from below since Nash~\cite{Nash}. The necessity of the criterion is of this type. Here, however, the total spread is finite, and there are measures without the beginning; the obstruction is that the beginning leaves less room than the spread requires.

\subsection{With a horizon: poles, special points of the future boundary}\label{subsec:poles}
In this subsection and the next there is a horizon, $\eta_+<\infty$, causal pasts have finite volume and $V\to\infty$. No regularity is assumed, there is no separate beginning, and $V$ refers to the whole expansion again.

Write $\chi_x=\eta_+-\eta_x$ and denote positions by the same letter as events when no confusion arises. We work on the almost sure event used in the proof of Theorem~\ref{thm:threshold}(2), on which moreover no two events have the same height. For $p\in\R^d$ let $Y_p=\{z\in X:\abs{z-p}<\chi_z\}$, a down-set.

Let $x\in X$. Its future is infinite, lies over a bounded region and has finitely many events below each height $h<\eta_+$. Let $c_1=x$ and let $c_{j+1}$ be the lowest event in the future of $c_j$. As in Section~\ref{sec:horizon}, the chain $(c_j)$ converges to a boundary point, whose position we call $p(x)$, and the down-set generated by the chain is $Y_{p(x)}$: the inequality that defines $Y_{p(x)}$ is strict, so each of its elements lies below $c_j$ for large $j$. In particular $x\in Y_{p(x)}$. The proof given there shows that for $p=p(x)$
\begin{equation}\label{eq:cones}
\begin{gathered}
Y_p\text{ is infinite, has finitely many events below each height }h<\eta_+,\\
\text{and all but finitely many of its events lie above any given one.}
\end{gathered}
\end{equation}
Call $p(x)$, $x\in X$, \label{ix:pole}the \emph{poles}. They form a countable set. It is dense, because over each ball of $\R^d$ there are events so close to the horizon that their future lies over the ball. If $p\ne p'$ are poles, then $Y_p\cap Y_{p'}$ is finite, because $\chi_z>\frac12\abs{p-p'}$ for its elements. The union of the sets $Y_p$ is $X$.

\subsection{With a horizon: which limiting distributions occur}\label{subsec:horizon-lists}
When there is a horizon, almost every list under every order-invariant measure has a limiting distribution, whatever the expansion, and we can say which ones occur. For $x\in X$ let $\mathbb B_x$ be the open ball of radius $\chi_x$ about the position of $x$, so that $x\in Y_p$ if and only if $p\in\mathbb B_x$. Let $\mathsf E$ be the set of all points $p$ of space for which $Y_p$ is infinite. It is a Borel set, because $\mathsf E=\bigcap_n\bigcup_{\chi_x<1/n}\mathbb B_x$ by the first fact in the proof below. It contains the poles, but it can be small. For the expansion given at the beginning of Section~\ref{sec:horizon}, in which an observer at rest sees finitely many events, $\mathsf E$ has almost surely Lebesgue measure zero, by Fubini's theorem.

\begin{proposition}[Lists with a horizon]\label{prop:horizon-profile}
Suppose that $\eta_+<\infty$, that causal pasts have finite volume and that $V\to\infty$; space is $\R^d$ or a flat torus. Almost surely the following holds.
\begin{enumerate}
\item Under every order-invariant measure of $X$, almost surely the positions of the first $n$ births have a limiting distribution $\beta$, which is a probability measure with $\beta(\mathsf E)=1$. If the measure is extremal, $\beta$ is not random.
\item Under an extremal order-invariant measure an event $x$ is almost surely born if $\beta(\mathbb B_x)>0$ and almost surely never born if $\beta(\mathbb B_x)=0$. So the measure is faithful if and only if $\beta$ charges every nonempty open set.
\item Every probability measure $\beta$ with $\beta(\mathsf E)=1$ is the limiting distribution of some extremal order-invariant measure.
\end{enumerate}
\end{proposition}
In $\R^d$ and for expansions that are nearly linear at late times~(1) is contained in Theorem~\ref{thm:every-profile}, except for the statement on $\mathsf E$; if the expansion belongs to the class \textup{(R)}, $\mathsf E$ is the whole space by~(1) and Theorem~\ref{thm:profile}. The proposition does not say whether an extremal measure is determined by $\beta$.

\emph{Idea.} The measure $\beta$ is recovered from the limiting frequencies of up-sets. Conversely, a given $\beta$ is approximated by orders of finitely many cones.
\begin{proof}
We work on the same almost sure event as above. We use two facts, whose proofs are those given for a single $Y$ in the proof of Theorem~\ref{thm:threshold}(2). First, for $h<\eta_+$ and a bounded set $K$ of space, finitely many events of $\bigcup_{p\in K}Y_p$ have height at most $h$, and finitely many events over $K$ do. Second, if $x,z\in Y_p$, $\chi_x-\abs{x-p}\ge\delta>0$ and $\chi_z<\frac12\delta$, then $z\succ x$, because $\abs{z-x}<\chi_z+\chi_x-\delta<\chi_x-\chi_z=\eta_z-\eta_x$.

Let $m$ be an order-invariant measure, $\mu_n$ the empirical distribution of the positions of the first $n$ births, and $f(U)$ the limiting frequency of an up-set $U$ given by Lemma~\ref{lem:freq}(1). If up-sets $U_i$ increase to $U$, then $f(U_i)\uparrow f(U)$ almost surely, because
\[
\EE f(U)=\lim_k\EE f_k(U)=\lim_k\lim_i\EE f_k(U_i)\le\lim_i\EE f(U_i).
\]
For a finite set $F\subset X$ put $\mathbb B_F=\bigcup_{x\in F}\mathbb B_x$. Everything below takes place on an event of probability one on which countably many such statements hold.

\emph{Tightness.} Let $F_i$ consist of the first $i$ events in an enumeration of $X$. Then $f(\up F_i)\uparrow f(X)=1$, and $\up F_i$ lies over the bounded set $\mathbb B_{F_i}$. So the sequence $(\mu_n)$ is tight. Let $\beta$ be a limit point.

\emph{Cones and balls.} We claim that $f(\up F)=\beta(\mathbb B_F)$ for every finite $F\subset X$. Let $G$ be open with compact closure in $\mathbb B_F$. The number $\max_{x\in F}(\chi_x-\abs{x-q})$ is bounded below by some $\delta>0$ for $q\in G$, so every event over $G$ with $\chi_z<\delta$ belongs to $\up F$, and finitely many events over $G$ do not. Hence $\beta(G)\le\liminf\mu_n(G)\le f(\up F)$ along the subsequence, and $\beta(\mathbb B_F)\le f(\up F)$. Conversely let $y_1,y_2,\dots$ be the strict successors of elements of $F$. As no two events lie on a common light ray, the closed ball $\overline{\mathbb B}_{y_j}$ is contained in $\mathbb B_F$. The set $\up\{y_1,\dots,y_i\}$ lies over the union of the first $i$ of these closed balls, so its frequency is at most $\beta(\mathbb B_F)$. As $i\to\infty$ these up-sets increase to a set that contains all of $\up F$ except elements of $F$. This proves the claim.

\emph{The limit.} For $h<\eta_+$ the events of height less than $h$ form a down-set without infinite chain, hence a beginning, and have frequency zero by Corollary~\ref{cor:beginning-as}. The others form an up-set, the union of the cones $\up F$ with $F$ finite and contained in it. So the claim gives $\beta\bigl(\bigcup_{\eta_x\ge h}\mathbb B_x\bigr)=1$. Let $h\uparrow\eta_+$ along a sequence: for $\beta$-almost every $p$ the set $Y_p$ has events arbitrarily close to the horizon, that is, $p\in\mathsf E$. If $G$ is open, $G\cap\mathsf E$ is covered by the balls $\mathbb B_x\subset G$, because each $p\in\mathsf E$ lies in $\mathbb B_x$ for events $x$ with $\chi_x$ as small as we like. So $\beta(G)$ is the supremum of the numbers $f(\up F)$ over the finite sets $F$ of events with $\mathbb B_x\subset G$ for $x\in F$. It does not depend on the limit point. Therefore $\mu_n\to\beta$, and $\beta$ is measurable with respect to the tail, up to null sets, hence constant if $m$ is extremal. This is~(1). By the claim $f(\up x)=\beta(\mathbb B_x)$, so~(2) is Lemma~\ref{lem:freq}(3); for the last assertion note that every nonempty open set contains some $\mathbb B_x$.

\emph{Every $\beta$ occurs.} Let $\beta(\mathsf E)=1$. For $j\in\N$ let $\mathbb B_x^j\subset\mathbb B_x$ be the open ball of radius $\chi_x-\frac1j$, empty if $\chi_x\le\frac1j$. By the law of large numbers there is a sequence $p_1,p_2,\dots$ in $\mathsf E$ such that for each finite union $G$ of balls $\mathbb B_x$ or $\mathbb B_x^j$ the proportion of the $p_i$, $i\le k$, that lie in $G$ tends to $\beta(G)$. If $p\ne q$, then $Y_p\cap Y_q$ is finite, because $\chi_z>\frac12\abs{p-q}$ for its elements. For $p\in\{p_1,\dots,p_k\}$ let $c_p$ be its multiplicity in $p_1,\dots,p_k$, take the first $c_pn_k$ elements of a fixed linear extension of $Y_p$ of type $\N$, and let $D_k$ be the union of these sets. It is a finite down-set, and if $n_k$ is large enough $(k-1)n_k\le\abs{D_k}\le kn_k$. An element of $Y_p$ that lies above $x$ exists only if $p\in\mathbb B_x$. Hence for every finite $F\subset X$
\begin{equation}\label{eq:profile-upper}
\limsup_{k\to\infty}\frac{\abs{D_k\cap\up F}}{\abs{D_k}}\le\beta(\mathbb B_F).
\end{equation}
\emph{No mass escapes.} Let $u$ be an admissible sequence with set of elements $A$, and $\epsilon>0$. The balls $\mathbb B_x^j$ with $x\notin A$ and $j\in\N$ cover $\mathsf E$, so a finite union $G$ of them has $\beta(G)>1-\epsilon$; we may take the same $j$ for all, with $x$ in a finite set $F$. Let $I_k$ be the union of the pieces of $D_k$ that belong to points $p_i\in G$, $i\le k$, without $A$. For large $k$ it has at least $(1-2\epsilon)\abs{D_k}$ elements, and if $A\subset D_k$ it is a down-set of $D_k\setminus A$. Let $z\in Y_p$, $p\in G$, be a minimal element of $I_k$ with $\chi_z<\frac1{2j}$. By the second fact it is above some $x\in F$; as $x\notin A$, $x$ belongs to $I_k$, a contradiction. So the minimal elements of $I_k$ have heights at most $\eta_+-\frac1{2j}$ and belong to $\bigcup_{p\in G}Y_p$. By the first fact they belong to a finite set $F'$ that does not depend on $k$. By Lemma~\ref{lem:contraction}, for all large $k$, the probability that a uniform linear extension of $D_k$ begins with $u$ followed by an element of $F'$ is at least $1-2\epsilon$ times the probability that it begins with $u$. (If $A\not\subset D_k$ both are zero.) As in the proof of Proposition~\ref{prop:assembly} a subsequence of the laws $\nu^{D_k}$ converges to an order-invariant measure $m$, which is extremal by~\cite[Theorem~1.2]{VignaliE}. Let $\beta'$ be its limiting distribution. The first inequality in the proof of Lemma~\ref{lem:freq}, for the finite order $D_k$, and~\eqref{eq:profile-upper} give $\EE_mf_i(\up F)\le\beta(\mathbb B_F)$ for every $i$, and $i\to\infty$ gives $\beta'(\mathbb B_F)\le\beta(\mathbb B_F)$. Since both measures are carried by $\mathsf E$, it follows as above that $\beta'(G)\le\beta(G)$ for every open set $G$. Two probability measures with this property are equal.
\end{proof}

The poles give an explicit example. For a countable union of disjoint chains, Brightwell and \L{}uczak obtain a faithful extremal order-invariant measure for each choice of positive weights of sum one~\cite[Section~6, after Proposition~6.3]{BLfixed}. The sets $Y_p$ play the part of the chains. For a point mass $\beta=\delta_p$, $p\in\mathsf E$, the existence in~(3) follows from~\cite[Corollary~7.2]{BLfixed}, applied to $Y_p$: each of its events is incomparable to finitely many others only. The set $Y_p$ is a minimal infinite down-set, because each of its events precedes all but finitely many others. For the lattice of finite down-sets of an arbitrary order, Vershik conjectured a description of all extremal measures by functions on the set of minimal infinite down-sets~\cite[Section~6.1, Conjecture~2]{Vershik16}.

\begin{corollary}\label{cor:many-lists}
Under the hypotheses of Proposition~\ref{prop:horizon-profile}, almost surely the following holds. For every family of weights $\alpha_p>0$ of sum one on the set of poles, $X$ carries a faithful extremal order-invariant measure under which almost surely
\[
\frac1k\sum_{i\le k}\delta_{q_i}\longrightarrow\sum_p\alpha_p\delta_p\qquad\text{weakly},
\]
where $q_i$ is the position of the $i$-th birth. Different families give mutually singular measures, so there are uncountably many of them.
\end{corollary}
\begin{proof}
The poles belong to $\mathsf E$, and they are dense. So the measure given by Proposition~\ref{prop:horizon-profile}(3) for $\beta=\sum_p\alpha_p\delta_p$ is faithful, by~(2). Different families have different limits.
\end{proof}

\section{From one list to a faithful one, and to infinitely many}\label{sec:hinge}
The preceding sections decide, for several classes of expansions, when there is an order-invariant measure. Two facts do not depend on the expansion. If there is such a measure for the sprinkling, there is also one under which every event is born. And there are then infinitely many, none of which treats all places alike.

\subsection{If there is a list, there is one in which every event is born}\label{subsec:faithful}
An order-invariant measure may leave events out. The first statement concerns general orders. Under a finiteness condition on successors, it is enough that each element is born with positive probability under some order-invariant measure.

\begin{proposition}\label{prop:faithful}
Let $P$ be a countably infinite order with finite pasts. Suppose that for every $x\in P$ and every $m$ only finitely many successors of $x$ have at most $m$ predecessors. If every element of $P$ is born with positive probability under some order-invariant measure of $P$, which may depend on the element, then $P$ carries a faithful order-invariant measure.
\end{proposition}

For a sprinkling it is enough that there is one order-invariant measure.

\begin{theorem}[From a list to a faithful one]\label{thm:faithful}
Let $\varrho>0$ be locally integrable, and let causal pasts have finite volume. Almost surely, if $X$ carries an order-invariant measure, then it carries a faithful one.
\end{theorem}
A faithful order-invariant measure is a mixture of extremal ones, and almost all of these are faithful. So there is then one that is faithful and extremal.

\emph{Idea.} Take countably many independent lists with order-invariant laws, such that almost surely every event occurs in one of them, and let $D_n$ be the union of the first $2^{-i}n$ elements of the $i$-th one, $i\ge1$. This is a finite down-set. Forget the lists and order $D_n$ uniformly at random. Elements that are added to a down-set make the uniform labels of its elements smaller, stochastically (Lemma~\ref{lem:compare}). So the place of a given element is tight as $n\to\infty$, although $D_n$ grows. At other places the element may escape to infinity in the limit; Lemma~\ref{lem:delete} below removes these places. Two lists are superposed at different speeds in~\cite[Section~10]{BLfixed}, and the compactification and the deletion below are as in the proof of~\cite[Lemma~13.11]{VignaliA}; here the down-sets may be random, and the law of the places that remain is identified. We have not found the proposition or the theorem in the literature.

\begin{lemma}\label{lem:delete}
Let $P$ be a countably infinite ordered set with finite pasts, in which for all $x$ and $k$ only finitely many $y\succeq x$ have $\abs{\down y}\le k$. Compactify the discrete set $P$ by a point $\partial$. Let $D_n$ be finite down-sets of $P$, which may be random, with $\abs{D_n}\to\infty$ in probability, and let $(\xi_i)_{i\ge1}$ be a limit in law, along a subsequence, of uniform linear extensions of $D_n$, each continued by $\partial$ after its last term, in the compact space $(P\cup\{\partial\})^{\N}$. Call the terms $\xi_i\ne\partial$ finite. Almost surely there are no finite terms or infinitely many, and they have an asymptotic density $\rho$, which is positive in the second case. Given $\rho$, on the event $\rho>0$, the sequence of the finite terms has an order-invariant law, and it is independent of the set of their places, which contains each $i\in\N$ independently with probability $\rho$.
\end{lemma}
\begin{proof}
Elements of $P$ in the sequence are distinct and preceded by their predecessors: for given elements and places this is an open and closed condition, which holds for linear extensions, and there are countably many of these conditions.

\emph{The symbols $\partial$ can be moved freely.} Prescribe for each $i\le k$ either $\xi_i=u_i$ or $\xi_i\notin G$, where $G$ is a finite set that contains the $u_i$, their pasts, and all their successors with at most $k$ predecessors. In a linear extension of $D_n$ an element outside $G$ at one of the first $k$ places is not comparable to any $u_i$: it is no predecessor, and as a successor it would have more than $k$ predecessors, all before it. So, given $D_n$ with $\abs{D_n}\ge k$, exchanging adjacent places, one of which has a prescribed element and the other one outside $G$, gives a bijection between the linear extensions with one pattern and with the other. Let $n\to\infty$ along the subsequence and then $G\uparrow P$. We see that exchanging a finite term with an adjacent $\partial$ does not change the law of $(\xi_i)$. In the same way, exchanging two incomparable finite terms that are adjacent does not change it, and hence neither does exchanging two such terms that are separated by symbols $\partial$ only.

\emph{Density.} So the indicators of the finite terms are exchangeable, and this remains true given the sequence of the finite terms, which the exchanges with $\partial$ do not affect. An exchangeable sequence of indicators has almost surely no or infinitely many ones, and a density $\rho$, positive in the second case. By de Finetti's theorem, given $\rho$ and the sequence of the finite terms, the indicators are independent with mean $\rho$.

\emph{Order invariance.} Two admissible sequences with the same elements differ by finitely many exchanges of adjacent incomparable terms. These exchanges, applied to the first finite terms, do not change $\rho$. So given $\rho$, on the event $\rho>0$, the sequence of the finite terms has an order-invariant law.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:faithful}]
For each $x\in P$ choose an order-invariant measure under which $x$ is born with positive probability. Let $m_1,m_2,\dots$ be a sequence in which each of the chosen measures occurs infinitely often, and let $L_1,L_2,\dots$ be independent lists, $L_i$ with law $m_i$. Almost surely every $x\in P$ belongs to some $L_i$. Let $F_i(n)$ be the set of the first $n$ elements of $L_i$. For $n\ge2$ let $n_i=\lfloor2^{-i}n\rfloor$ and $D_n=\bigcup_iF_i(n_i)$. This is a down-set with $\frac13n\le\abs{D_n}\le n$. Given the lists, let $\lambda$ have the law $u^1_{D_n}$, the uniform law on $\mathcal O(D_n)$ written $\PP_{D_n}$ at the beginning of Section~\ref{sec:histories}: the values of $\lambda$ on $D_n$, arranged in increasing order, are those of $\abs{D_n}$ independent uniform variables, and their order is a uniform linear extension $\xi^n$ of $D_n$, independent of the set of values.

\emph{Places are tight.} Let $x\in P$, $i,k\ge1$, $0<t\le n$ and $n_i\ge k$. Condition on the other lists, on $F=F_i(n_i)$ and on the part of $L_i$ after its first $n_i$ elements. This determines $D_n$, and the order of $F$ in $L_i$ is a uniform linear extension of $F$. Let $x\in F$. By Lemma~\ref{lem:compare}(1) the conditional probability of $\lambda_x>t/n$ is at most $u^1_F(\lambda_x>t/n)$, hence at most the conditional probability that the rank of $x$ in $L_i$ exceeds $k$, plus the probability that the $k$-th smallest of $n_i$ independent uniform points of $[0,1]$ exceeds $t/n$. The mean number of values of $\lambda$ below $t/n$ is at most $t$. So for $1\le K\le\frac13n$
\[
\begin{aligned}
\PP\bigl(x\in L_i,\ x\notin\{\xi^n_1,\dots,\xi^n_K\}\bigr)&\le\PP\bigl(x\in L_i\text{ has a rank}>k\bigr)\\
&\quad+\PP\bigl(\mathrm{Bin}(n_i,t/n)<k\bigr)+\frac tK .
\end{aligned}
\]
As $n\to\infty$, $\mathrm{Bin}(n_i,t/n)$ converges in law to a Poisson variable of mean $2^{-i}t$. Let $(\xi_i)$ be a limit in law of $(\xi^n_i)$, jointly with the lists. On the left replace $\{x\in L_i\}$ by the smaller event $\{x\in F_i(r)\}$, where $r$ is fixed; this is an open and closed condition. Let $n\to\infty$ along the subsequence, then $K\to\infty$, $t\to\infty$ and $k\to\infty$: almost surely, if $x\in F_i(r)$, then $x$ is one of the terms $\xi_1,\xi_2,\dots$. This holds for every $r$, hence if $x\in L_i$. So almost surely every element of $P$ is one of them.

\emph{Conclusion.} By Lemma~\ref{lem:delete}, $\rho>0$ almost surely, and given $\rho$ the law of the sequence of the finite terms is order-invariant. For almost every $\rho$ it is faithful.
\end{proof}

The next lemma says that without a horizon the futures of a homogeneous set of early events, if it is not empty, cover, from some time on, a region that is wider than the light cone of the origin.

\begin{lemma}\label{lem:covering}
Let $\eta_+=\infty$, let $h\in\R$, and let $Z\subset X$ be a random set of events of height at most $h$ whose law is invariant under translations. Let $0<\epsilon<1$. Almost surely, if $Z\ne\varnothing$, there is $u_0$ such that every point $(\eta,q)$ of spacetime with $\eta\ge u_0$ and $\abs q\le\eta/\epsilon$ lies above an element of $Z$.
\end{lemma}
\begin{proof}
Let $C=[0,1)^d$. The number of elements of $Z$ over $C$ has mean at most $V(h)<\infty$. So by the ergodic theorem $Z$ has a spatial density $\zeta<\infty$, an invariant variable. As $\EE[\abs{Z\cap C};\zeta=0]=\EE[\zeta;\zeta=0]=0$, almost surely $\zeta>0$ if $Z\ne\varnothing$. Let $\zeta>0$. Cover the ball $\{\abs q\le1/\epsilon\}$ by finitely many boxes $J_1,\dots,J_k$ with rational corners and diameter less than $\frac12$. The number of elements of $Z$ over a dilated box $uJ_i$ is asymptotic to $\zeta\abs{J_i}u^d$ as $u\to\infty$; for boxes with a corner at the origin this is the ergodic theorem, and the others are signed combinations of these. So there is $u_0>2\abs h$ such that for $u\ge u_0$ every $uJ_i$ contains the position of an element of $Z$. If $\eta=u\ge u_0$ and $\abs q\le u/\epsilon$, then $q$ lies in some $uJ_i$, together with the position of some $z\in Z$. As $\abs{q-z}<u/2<u-h\le\eta-\eta_z$, the point lies above $z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:faithful}]
If $V$ is bounded, there is no order-invariant measure, by Corollary~\ref{cor:bounded}. If $V\to\infty$ and $\eta_+<\infty$, there is always a faithful one, by Theorem~\ref{thm:threshold}(2). In the introduction $a$ is locally Lipschitz, but the proofs of these two statements use only that $\varrho$ is locally integrable and that causal pasts have finite volume. Let $V\to\infty$ and $\eta_+=\infty$. Whether $X$ carries an order-invariant measure is invariant under translations, so this has probability zero or one. Let it have probability one. We verify the hypotheses of Proposition~\ref{prop:faithful} for $P=X$.

\emph{Successors with few predecessors.} Let $x\in X$ and $m\ge1$. For an integer $j\ge1$ let $y\succ x$ have a height in $[j,j+1]$. Its position is at distance at most $j+1-\eta_x$ from that of $x$. The past of $y$ contains the points of height at most $\frac34j$ whose positions are within $\frac18j$ of that of $y$. For $j\ge\abs{\eta_x}+\abs x$ the position of $y$ lies in the ball $\{\abs q\le4j\}$. Cover this ball by $C_d$ cubes of diameter $\frac18j$. For each of them the number of events over it of height at most $\frac34j$ is a Poisson variable of mean at least $c_dj^dV(\frac34j)$. So the probability that for one of them this number is at most $m$ is summable in $j$. By the Borel--Cantelli lemma, almost surely for all $x\in X$ and all $m$, the successors of $x$ with at most $m$ predecessors have bounded heights. They lie in a compact set, so there are finitely many of them.

\emph{Every event can be born.} Let $U$ be the set of the events of $X$ that are born with positive probability under some order-invariant measure of $X$. It is a down-set, it commutes with translations, and it is universally measurable, as a projection of a Borel set (see the end of Section~\ref{subsec:sprinklings}). Suppose that $X\setminus U\ne\varnothing$ with positive probability. Then for some integer $h$ the set $Z_h$ of the events of $X\setminus U$ of height at most $h$ is not empty with positive probability. On this event Lemma~\ref{lem:covering}, with $\epsilon=\frac12$, gives a random $u_0$. Take an order-invariant measure of $X$ and a list with this law, and let $I$ be the set of the events in the list. As $X$ is countable, almost surely $I\subset U$. Given $I$, the law of the list is an order-invariant measure of $I$ under which every element is born, because the order of its first $n$ events remains uniform when this set and the later part of the list are given. By Lemma~\ref{lem:BL}(2), applied to $I$, the set $I$ contains an infinite chain $c_1\prec c_2\prec\cdots$. Its heights tend to infinity, since a chain that starts at $c_1$ and has bounded heights lies in a compact set, and $\abs{c_i-c_1}\le\eta_{c_i}-\eta_{c_1}$. So some $x=c_i$ has $\eta_x\ge u_0$ and $\abs x\le2\eta_x$, and there is $y\in Z_h$ with $y\prec x\in U$. Hence $y\in U$, a contradiction. So $U=X$ almost surely.
\end{proof}

\emph{The hypothesis on the element is necessary.} Let $P$ consist of two chains $b_1\prec b_2\prec\cdots$ and $c_0\prec c_1\prec\cdots$ with the additional relations $b_j\prec c_i$ for $j<2^i$. Brightwell and \L{}uczak show that $c_0$ is born with probability zero under every order-invariant measure of $P$~\cite[Example~6]{BLfixed}. There is an order-invariant measure, since the $b_j$ form an infinite chain that is a down-set, but no faithful one, and each element has finitely many successors with at most $m$ predecessors. What Theorem~\ref{thm:faithful} says is that this does not happen in a sprinkling, by homogeneity.

\subsection{In infinite space a list is never the only one}\label{subsec:neveralone}
The next statement holds for every expansion, and for more general random orders.
\begin{proposition}\label{prop:neveralone}
Let $X$ be a simple, locally finite point process in $(\eta_-,\eta_+)\times\R^d$, whose law is invariant under the translations of $\Z^d$, and which almost surely is an infinite order with finite pasts. Almost surely, if $X$ carries an order-invariant measure, then
\begin{enumerate}
\item $\inf_mm(x_1\text{ has its position in }B)=0$ for every bounded Borel set $B$, where $m$ ranges over the order-invariant measures of $X$;
\item $X$ carries infinitely many extremal order-invariant measures.
\end{enumerate}
The same is true with ``faithful order-invariant'' everywhere.
\end{proposition}
Brightwell and \L{}uczak noted for the quadrant that one order-invariant measure should entail infinitely many, because it distinguishes a finite region and the process does not~\cite[Section~11, Problem~3]{BLfixed}. We make this remark precise. It needs no hypothesis on the expansion. In a finite space the argument fails, and so can the conclusion (Proposition~\ref{prop:one-torus}).
\begin{proof}
Let $\mathsf a_B(X)$ be the infimum in~(1), or zero if there is no such measure. Being an order-invariant measure of $X$ is a Borel condition on the pair, so $\{\mathsf a_B<c\}$ is the union of an analytic and a coanalytic set, and $\mathsf a_B$ is measurable for the completed law of $X$. For $L\in\N$ and $i\in\Z^d$ let $Q_i=Li+[0,L)^d$. For every order-invariant $m$, $\sum_i\mathsf a_{Q_i}(X)\le\sum_im(x_1\in Q_i)=1$, where $x_1\in Q_i$ refers to the position. The means $\EE\mathsf a_{Q_i}$ are all equal by invariance, and their sum is at most one, so they vanish. Every bounded set is contained in one of countably many translates of such cubes. This is~(1). If there were only finitely many extremal measures $m_1,\dots,m_n$, choose a bounded $B$ with $m_j(x_1\in B)\ge\frac12$ for all $j$. Every order-invariant measure is a mixture of them by Lemma~\ref{lem:BL}(3), contrary to~(1). Almost every component of a faithful measure is faithful.
\end{proof}

\begin{corollary}\label{cor:nochoice}
In the situation of Proposition~\ref{prop:neveralone} there is no measurable way to choose an order-invariant measure $m_X$ of $X$ that commutes with the translations of $\Z^d$.
\end{corollary}
\begin{proof}
The cube $Li+[0,L)^d$ that contains the first birth would have, under the mean of $m_X$, a law on $\Z^d$ invariant under translations.
\end{proof}
So an infinite homogeneous universe may be born one event at a time, but not in a homogeneous way. Birth in parallel is the homogeneous substitute. We turn to it now.

\part{Born in parallel: in how many ways?}\label{part:parallel}
\section{What all births in parallel share}\label{sec:tori}
We now assign times to events. This section contains what all births in parallel have in common: how the uniform times of a finite set are compared, when a birth in parallel is a list in disguise, and why, if $V\to\infty$, a homogeneous birth has a rate, which may be random.

\subsection{Comparing birth times with uniform times}
A Gibbs birth is defined by conditions on finite sets of events. We first compare its times with the uniform times of finite sets, to which Section~\ref{sec:histories} applies.
For a finite ordered set $Q$ and $t>0$ let \label{ix:u}$u_Q^t$ be the uniform law on nondecreasing maps $Q\to[0,t]$; under it the times, as a set, are $\abs Q$ independent uniform points of $[0,t]$. For a Gibbs birth $T$ of $X$ let $A_t=\{x:T_x\le t\}$, a down-set, and let $\mathcal G_t$ be generated by $X$, $A_t$ and the times $T_y$, $y\notin A_t$. It decreases with $t$. We write $\preceq_{\mathrm{st}}$ for stochastic order. We use the same notation for every assignment $T$ of times in $(0,\infty]$ to the events, random or not, that is nondecreasing along the order. \label{ix:upto}We say that $T$ is \emph{Gibbs up to time $t$} if for every finite set $F$ of events, chosen measurably from the sprinkling, the following holds: given the sprinkling, the times outside $F$, and $T_x\le t$ for all $x\in F$, the times in $F$ are uniform on the set of values in $[0,t]^F$ that are allowed by the order, and this set has positive volume. A Gibbs birth is Gibbs up to every time $t$. The uniform times $u_Q^\Theta$ of a finite down-set $Q$, extended by $\infty$ outside $Q$, are Gibbs up to every time $t\le\Theta$, although they are not a Gibbs birth. This is why we need the notion: it holds for the finite approximations from which births will be constructed.

\begin{lemma}\label{lem:gibbs}
Let $t>0$, let $T$ be Gibbs up to time $t$, and let $Y$ be a down-set and $U$ an up-set, both determined by $X$, such that $Y\cap A_t$ and $U\cap A_t$ are finite almost surely. Conditionally on $\mathcal G_t$,
\[
T|_{Y\cap A_t}\preceq_{\mathrm{st}}u^t_{Y\cap A_t},\qquad T|_{U\cap A_t}\succeq_{\mathrm{st}}u^t_{U\cap A_t}.
\]
If $A_t$ is finite, then $T|_{A_t}$ has conditional law $u^t_{A_t}$. In particular, for $s<t$ the number of elements of $Y$ born before $s$ dominates a binomial variable with parameters $\abs{Y\cap A_t}$ and $s/t$, and the number of elements of $U$ born before $s$ is dominated by one with parameters $\abs{U\cap A_t}$ and $s/t$.
\end{lemma}
\begin{proof}
Let $F\subset Y$ be finite. The event $\{Y\cap A_t=F\}$ is the intersection of $\{T_x\le t,\ x\in F\}$ and of an event that depends on times outside $F$ only. On it, the times in $F$ are uniform on the labelings with values in $[0,t]$ compatible with the times outside $F$. The predecessors of elements of $F$ lie in $Y$ and are born before $t$, hence lie in $F$. Outside constraints are therefore upper bounds. They define a decreasing event for $u_F^t$, and the FKG inequality gives the first claim, conditionally on all times outside $F$. The bound depends only on $F$, so it survives averaging. For $U$ the successors that are born before $t$ lie in $F$, and the constraints are lower bounds. The remaining statements are immediate.
\end{proof}

Two elementary facts are used throughout. (a) An order with a maximal element $x$ has no Gibbs birth: given the other times, $T_x$ would be uniform on a half-line. (b) Under a Gibbs birth the times are almost surely pairwise distinct, and strictly increasing along the order, since given the other times a pair is uniform on a set of positive finite area. \label{ix:Nt}Write $C=[0,1)^d$, $N_t(B)$ for the number of births over a set $B\subset\R^d$ before $t$, $N_t(Y)$ for the number of births before $t$ in a set $Y$ of events, and $V_\infty=\sup V\in(0,\infty]$.

\subsection{A birth in parallel with a first event is a list with a Poisson clock}\label{subsec:clock}
This subsection is about general orders (Definition~\ref{def:gibbs}(1)). If a Gibbs birth has a first event, only finitely many events are born before each time, so that the births can be listed.

\begin{lemma}\label{lem:first-or-none}
Let $P$ be a countably infinite order with finite pasts and let $T$ be a Gibbs birth of $P$. Almost surely one of the following holds.
\begin{enumerate}
\item $A_t$ is finite for all $t$, and there is a first event.
\item For every $t>0$ the set $A_t$ contains infinitely many minimal elements of $P$, and there is no first event.
\end{enumerate}
If $P$ has finitely many minimal elements, \textup{(1)} holds almost surely.
\end{lemma}
\begin{proof}
Let $0<s<t$, and let $Y_i$ be finite down-sets increasing to $P$. By Lemma~\ref{lem:gibbs}, conditionally on $A_t$ the number of elements of $Y_i$ born before $s$ dominates a binomial variable with parameters $\abs{Y_i\cap A_t}$ and $s/t$. Let $i\to\infty$: almost surely, if $A_t$ is infinite, so is $A_s$. As $A_t$ increases with $t$, it suffices to know this for rational $s$ and $t$, and almost surely either all sets $A_t$, $t>0$, are finite or all are infinite.

In the first case there is a first event, since some event is born. In the second case suppose that for some $s>0$ the set $F$ of the minimal elements of $P$ in $A_s$ is finite. For $0<s'<s$ the set $A_{s'}$ is not empty, and with each of its elements it contains a minimal element of $P$, which belongs to $F$. So $\min_FT\le s'$ for every $s'>0$, which contradicts $T>0$. Hence $A_t$ contains infinitely many minimal elements for every $t>0$, and there are births before every positive time.
\end{proof}

If only finitely many events are born before each finite time, a birth in parallel is a list read with a Poisson clock. The rate of the clock may be random; given the rate, the clock is independent of the list.

\begin{proposition}\label{prop:clock}
Let $P$ be a countably infinite order with finite pasts, and let $T$ be a Gibbs birth of $P$ with $N(t)=\abs{A_t}<\infty$ for all $t$ almost surely. Let $\omega$ be the list of the elements of $P$ in the order of their births. The limit $R=\lim_{t\to\infty}N(t)/t$ exists almost surely and lies in $(0,\infty)$. Conditionally on $R$, the list $\omega$ and the process $N$ are independent, the law of $\omega$ is a faithful order-invariant measure, and $N$ is a Poisson process of rate $R$. Conversely, all births so described are Gibbs births, for an arbitrary joint law of $R$ and $\omega$ with these conditional properties.

If $P$ has finitely many minimal elements, every Gibbs birth of $P$ is of this kind. In this case $P$ has a Gibbs birth if and only if it has a faithful order-invariant measure.
\end{proposition}
In particular all Gibbs births of the sprinkling of a torus, if $V\to\infty$ and there is no horizon, are obtained from its order-invariant measures: a minimal event is incomparable to finitely many events only, so there are finitely many minimal ones. Nothing here is far from known results. For the process $N$ alone, without the order, it is the characterization of mixed Poisson processes by uniform order statistics~\cite{Feigin}, proved without a condition on moments by Puri~\cite{Puri} and by Huang and Shoung~\cite[Theorem~2]{HuangShoung}. For growing Young diagrams, the analogue is the theorem of Borodin and Olshanski that the boundary of the Young bouquet is a cone over that of the Young graph~\cite[Theorem~3.4.7]{BorodinOlshanski}; there the diagram need not fill all of $\N^2$, whereas here all elements are born.
\begin{proof}
All elements are born, so $N(t)\to\infty$, and $\omega$ is well defined by~(b). Let $\mathcal H_n$ be generated by $\omega$ and by $N(t)$, $t\ge n$. It decreases with $n$. By Lemma~\ref{lem:gibbs}, given $\mathcal G_n$ the times in $A_n$ are uniform on nondecreasing labelings with values in $[0,n]$. So their order is a uniform linear extension of $A_n$, and independently of it they form a set of $N(n)$ independent uniform points of $[0,n]$. As $\mathcal H_n$ is contained in the $\sigma$-algebra generated by $\mathcal G_n$ and the order of $A_n$, given $\mathcal H_n$ the birth times before $n$ are $N(n)$ independent uniform points of $[0,n]$.

Hence $\PP(N(1)=0\mid\mathcal H_n)=(1-1/n)^{N(n)}$ for $n\ge2$. This bounded backward martingale converges, so $N(n)/n$ converges to some $R\in[0,\infty]$, and so does $N(t)/t$, because $N$ is nondecreasing. With $\mathcal H_\infty=\bigcap_n\mathcal H_n$ we get $\PP(N(s)=0\mid\mathcal H_\infty)=e^{-sR}$ for $s=1$ and, in the same way, for every $s>0$. If $R=\infty$ had positive probability, there would be births before every $s>0$ on this event, although $N(s)<\infty$, so the first birth would have time zero. If $R=0$ had positive probability, nothing would ever be born there. So $0<R<\infty$. For disjoint intervals $I_1,\dots,I_k\subset[0,s]$ the numbers of births are, for $n\ge s$, multinomial given $\mathcal H_n$, with $N(n)$ trials and probabilities $\abs{I_j}/n$; the other births before $n$ fall outside these intervals. As $n\to\infty$ their conditional law given $\mathcal H_\infty$ is that of independent Poisson variables of means $R\abs{I_j}$. Since $R$ and $\omega$ are measurable for $\mathcal H_\infty$, given $(R,\omega)$ the process $N$ is Poisson of rate $R$. Finally let $u$ and $u'$ be two admissible orders of the same finite set $E$. On $\{E\subset A_n\}$ the probabilities given $\mathcal G_n$ that $\omega$ begins with $u$ or with $u'$ are equal, and $R$ is $\mathcal G_n$-measurable. Let $n\to\infty$: $\omega$ is order-invariant given $R$. It is faithful since all elements are born.

Conversely, let $R$ and $\omega$ have a joint law as described, and let the $n$-th element of $\omega$ be born at the $n$-th point $t_n$ of the process $N$. As all elements are born, none is maximal, by Lemma~\ref{lem:BL}(2). Let first $R$ be given. Let $F$ be finite and let $n>\abs F$ be fixed. Given $\Xi_n$, the later births and their times $t_{n+1},t_{n+2},\dots$, the times in $\Xi_n$ are uniform on increasing labelings with values in $[0,t_{n+1}]$. Consider the event that $\Xi_n$ contains $F$ and, for each point of $F$, an element that lies strictly above it. As $F$ is finite, this element can be taken outside $F$. So the event says that each $x\in F$ has a successor among the first $n-\abs F$ births outside $F$: if this is so, all of $F$ is born before the last of these. Hence the event is determined by $P$ and the times outside $F$, and on it they determine $\Xi_n$ and make the upper bound $t_{n+1}$ redundant. Conditioning on the times outside $F$, one obtains the uniform law of the definition. The probability of this event tends to one as $n\to\infty$. Finally $R$ is a function of the times outside any finite set, so the same is true if $R$ is random.

The last assertions follow from Lemma~\ref{lem:first-or-none} and from what has been proved.
\end{proof}

\subsection{Descent from finitely many events: without a list, no birth in parallel}
A universe without order-invariant measure may still be born in parallel, but not if it descends from finitely many events.

\begin{proposition}\label{prop:ancestor}
Let $P$ be an infinite ordered set with finite pasts, in which all but finitely many elements lie above some element of a finite set $F_0$. If $P$ has no order-invariant measure, then it has no Gibbs birth.
\end{proposition}
\begin{proof}
A minimal element of $P$ belongs to $F_0$ or is one of the finitely many exceptions. So $P$ has finitely many minimal elements, and Proposition~\ref{prop:clock} applies.
\end{proof}

For example, take $a=t^s$ with $0\le s\le1$ and add to $X$ one event below all others. The set obtained has no birth of either kind, although removing this single event restores a birth in parallel, by Theorem~\ref{thm:parallel}. When there is no order-invariant measure, birth in parallel needs, for every finite set of events, infinitely many events that lie above none of them.

\subsection{If $V\to\infty$, every homogeneous birth has a rate, possibly random}\label{subsec:rate}
We return to the sprinkling $X$.

\begin{theorem}[The rate of a homogeneous birth]\label{thm:rate}
Let $T$ be a homogeneous Gibbs birth of $X$, with or without a horizon, with $V_\infty$ finite or not. There is a random variable $\Gamma\in(0,\infty)$, invariant under translations and independent of $X$, such that almost surely, for all $t>0$,
\[
\frac{N_t(B_r)}{\abs{B_r}}\longrightarrow\min(\Gamma t,V_\infty)\qquad(r\to\infty),
\]
and the convergence holds in $L^1$ for each $t$. In particular infinitely many events are born before any positive time.
\begin{enumerate}
\item If $V_\infty=\infty$, then $\EE\Gamma=\EE N_1(C)<\infty$, and $\sup_xT_x=\infty$.
\item If $V_\infty<\infty$, then $\Gamma=V_\infty/S$ with $S=\sup_xT_x<\infty$: the birth ends in finite time. No event is born at time $S$.
\end{enumerate}
\end{theorem}

\noindent If $V_\infty<\infty$ the condition $\EE N_t(C)<\infty$ in the definition of homogeneity is automatic, and $\EE\Gamma$ may be infinite (Theorem~\ref{thm:bounded}).

\emph{Idea.} The events born over a large ball lie between a down-set and an up-set that occupy nearly the same ball. Given the times after $t$, the times before $t$ are compared with uniform ones on these two sets. So, as long as some events are born after $t$, the number of births before $s<t$ is $s/t$ times the number before $t$, up to $o(r^d)$ for a ball of radius $r$: the density of births is proportional to time until the births, if they come to an end, are over.

\begin{proof}
If $\eta_-=-\infty$, we measure $\eta$ from a fixed instant, so that $\eta=0$ is always an interior point of the range of $\eta$; this matters when the usual choice puts the horizon at $\eta=0$. Put $S=\sup_xT_x\in(0,\infty]$, an invariant variable. The event $\{t<S\}=\{A_t\ne X\}$ belongs to $\mathcal G_t$. By the ergodic theorem $\Gamma_t=\lim_rN_t(B_r)/\abs{B_r}$ exists almost surely for all rational $t$, and in $L^1$; it is invariant, and $\EE[\Gamma_t;J]=\EE[N_t(C);J]$ for every invariant event $J$.

\emph{Step 1: heights are negligible.} We claim that almost surely on $\{t<S\}$, for every $\epsilon\in(0,1)$ and all large $r$,
\begin{equation}\label{eq:flat}
\abs{\eta_x}\le\epsilon\max(r,\abs x)\qquad\text{for all }x\in A_t .
\end{equation}
\emph{Upper bound.} It is trivial if $\eta_+<\infty$. Let $\eta_+=\infty$. For $h\in\N$ let $Z_h=\{z\in X:T_z>t,\ \eta_z\le h\}$. Almost surely on $\{t<S\}$ some $Z_h$ is not empty; take $u_0$ from Lemma~\ref{lem:covering}, for this $h$. Suppose that $r\ge u_0/\epsilon$ and that $x\in A_t$ has $\eta_x>\epsilon\max(r,\abs x)$. Then $\eta_x\ge u_0$ and $\abs x\le\eta_x/\epsilon$, so there is $z\in Z_h$ with $z\prec x$, and $T_z<T_x\le t$, a contradiction.

\emph{Lower bound.} It is trivial if $\eta_->-\infty$. If $\eta_-=-\infty$, then $\int_{\eta_-}^0(1+\abs\eta)^d\varrho\,\dd\eta<\infty$, because pasts have finite volume. So the number of events $x$ with $\eta_x\le-1$ and $\abs x\le\abs{\eta_x}/\epsilon$ has finite mean, and almost surely it is finite. For $r$ large, none of these satisfies $\eta_x<-\epsilon r$.

\emph{Step 2: proportionality.} Let $s<t$ be rational, $0<\epsilon\le\frac12$, and work on $\{t<S\}$. Let $U_r$ be the up-set generated by the events over $B_r$ and $Y_r=\{x\in X:\abs x\le r-\eta_x\}$, a down-set. For large $r$:
\begin{itemize}
\item $U_r\cap A_t\subset B_{(1+4\epsilon)r}$. If $x\in A_t$ lies above $y$ over $B_r$, then $y\in A_t$, $\eta_y\ge-\epsilon r$ and $\abs x\le r+\eta_x-\eta_y\le(1+\epsilon)r+\epsilon\max(r,\abs x)$. So $\abs x\le\frac{1+\epsilon}{1-\epsilon}r\le(1+4\epsilon)r$ if $\abs x>r$.
\item $A_t\cap B_{(1-\epsilon)r}\subset Y_r$, by the upper bound in~\eqref{eq:flat}.
\item $Y_r\subset B_{(1+\epsilon)r}$. An event of $Y_r$ that is not over this ball has $\eta_x<-\epsilon r$ and $\abs x\le r+\abs{\eta_x}\le(1+\epsilon^{-1})\abs{\eta_x}$; as in Step~1 there is none for large $r$.
\end{itemize}
Since $N_t(B)$ has finite mean for bounded $B$, the sets $U_r\cap A_t$ and $Y_r\cap A_t$ are finite on $\{t<S\}$ for large $r$, hence for all $r$, because they increase with $r$. By~(a) and~(b), $S$ is also the supremum of the times outside any finite set. So the event $\{t<S\}$, which belongs to $\mathcal G_t$, does not depend on finitely many times; conditioning on it preserves the Gibbs property, and then Lemma~\ref{lem:gibbs} applies. Given $\mathcal G_t$, $N_s(U_r)$ is dominated by a binomial variable with parameters $N_t(U_r)$ and $s/t$, and $N_s(Y_r)$ dominates one with parameters $N_t(Y_r)$ and $s/t$. By Chebyshev's inequality, for each $\delta>0$ and with probability tending to one on $\{t<S\}$,
\begin{align*}
N_s(B_r)&\le N_s(U_r)\le\tfrac stN_t(B_{(1+4\epsilon)r})+\delta r^d,\\
N_s(B_{(1+\epsilon)r})&\ge N_s(Y_r)\ge\tfrac stN_t(B_{(1-\epsilon)r})-\delta r^d .
\end{align*}
Divide by $\abs{B_r}$, let $r\to\infty$, then $\delta,\epsilon\to0$: $\Gamma_s=\frac st\Gamma_t$ almost surely on $\{t<S\}$. So there is an invariant $\Gamma\ge0$ with $\Gamma_t=\Gamma t$ for all rational $t<S$.

\emph{Step 3: $\Gamma>0$.} As $\EE[N_t(C);\Gamma_t=0]=0$, almost surely on $\{\Gamma=0\}$ nothing is born before any rational $t<S$. Then all times are at least $S=\sup T$, hence equal, which is impossible for comparable events, and also if $S=\infty$.

\emph{Step 4: the end.} Let $V_\infty=\infty$. If $\PP(S<\infty)>0$, some rational $t$ has $\PP(t>S)>0$; on this event $A_t=X$ and $N_t(C)=\infty$, contrary to $\EE N_t(C)<\infty$. So $S=\infty$, and $\EE\Gamma=\EE\Gamma_1=\EE N_1(C)$. Let $V_\infty<\infty$. The density of $X$ is $V_\infty$, so $\Gamma t\le V_\infty$ for rational $t<S$, and $S<\infty$. By~(a) and~(b) no event has $T_x=S$. So $A_t\uparrow X$ as $t\uparrow S$. Let $t_n$ be the largest multiple of $2^{-n}$ that is smaller than $S$. It is invariant with countably many values, so for invariant $J$, dominated convergence gives
\[
\EE[\Gamma t_n;J]=\EE[N_{t_n}(C);J]\longrightarrow\EE[\abs{X\cap C};J]=V_\infty\,\PP(J),
\]
where the last equality holds because the density of $X$ is almost surely $V_\infty$. The left side increases to $\EE[\Gamma S;J]$, so $\Gamma S=V_\infty$. For $t\ge S$ we have $\Gamma_t=V_\infty$. By monotonicity in $t$ and continuity of the limit, the convergence holds for all $t$ at once.

\emph{Step 5: independence.} For a Borel set $I$ the variable $\PP(\Gamma\in I\mid X)$ is invariant under translations, and the law of $X$ is ergodic, so it is constant.
\end{proof}

\begin{lemma}\label{rem:normalize}
Let $T$ be a homogeneous Gibbs birth of $X$, and let $\Gamma$ be the variable of Theorem~\ref{thm:rate}.
\begin{enumerate}
\item For every Borel set $I$ with $\PP(\Gamma\in I)>0$, $T$ is a homogeneous Gibbs birth of $X$ conditionally on $\{\Gamma\in I\}$.
\item $\Gamma T$ is a homogeneous Gibbs birth of $X$, with density $\min(t,V_\infty)$ of births before~$t$.
\end{enumerate}
\end{lemma}
\begin{proof}
The variable $\Gamma$ does not change if finitely many times are changed. For finite $F$ it is thus a function of $X$ and of the times outside $F$. Hence conditioning on $\{\Gamma\in I\}$ preserves the Gibbs property. By independence $X$ keeps its law; if $V_\infty=\infty$ the intensity remains finite because $\EE\Gamma<\infty$. This is~(1). For the same reason $\Gamma T$ has the Gibbs property, and it is homogeneous, with the density stated in~(2). Only the finite mean for $V_\infty=\infty$ needs a word. Let $q_n$ be the smallest multiple of $2^{-n}$ with $q_n\ge t/\Gamma$. It is invariant and has countably many values, so $\EE N_{t/\Gamma}(C)\le\EE N_{q_n}(C)=\EE[\Gamma q_n]\le t+2^{-n}\EE\Gamma<\infty$.
\end{proof}
If $V_\infty<\infty$ no birth has a rate in the sense of the introduction, and we use the word only if $V_\infty=\infty$.

A homogeneous birth is a mixture of ergodic ones, which are births themselves.

\begin{lemma}[Ergodic components]\label{lem:components}
Let $T$ be a homogeneous Gibbs birth. Almost every ergodic component, under spatial translations, of the joint law of $(X,T)$ is the joint law of a homogeneous Gibbs birth of $X$, on which $\Gamma$ is constant. If $T$ has rate $c$, so has almost every component. Two different ergodic laws are mutually singular.
\end{lemma}
\begin{proof}
Regard $(X,T)$ as a point process with marks and let $\mathcal I$ be the $\sigma$-algebra of invariant events. Let $K$ be a bounded region of space and $J\in\mathcal I$. For $\epsilon>0$ there is an event $J'$ that depends on the marked process over a bounded region $K'$ only, with $\PP(J\triangle J')<\epsilon$. Translate by a vector $z$ such that $K'+z$ does not meet $K$: the translated event is within $\epsilon$ of $J$ and depends on the marked process outside $K$ only. So $J$ belongs, up to a null set, to the $\sigma$-algebra generated by the marked process outside $K$. Let $F$ be a finite set of events over $K$ chosen measurably from $X$, let $f$ be bounded and measurable, and let $\mathsf Kf$ be the mean of $f$ over the values allowed for $T|_F$. For bounded $g$ depending on $X$ and the times outside $F$, the Gibbs property gives $\EE[(f(T|_F)-\mathsf Kf)\,g\,\mathbf 1_J]=0$ for all $J\in\mathcal I$, so the same mean without $\mathbf 1_J$ vanishes under almost every component. Countably many $K,F,f,g$ suffice. So almost every component has the Gibbs property. Its times are finite and positive. Its mean number of births before $t$ over $C$ is the value of $\Gamma_t$, which is finite. Its first marginal is Poisson: the law of $X$ is ergodic, hence extremal among invariant laws, and it is the mixture of these marginals. The last two assertions are clear.
\end{proof}

\begin{lemma}[Rate one]\label{lem:rate-one}
Let $V_\infty=\infty$, let $T$ be a homogeneous Gibbs birth, and let $\nu$ be a random measure such that the joint law of $(X,T,\nu)$ is invariant under $\Z^d$ and the averages of $\nu(C+z)$ over the $z\in\Z^d$ in large cubes tend to one almost surely. If $\EE\abs{N_t(C)/t-\nu(C)}\to0$ along a sequence $t\to\infty$, then $T$ has rate one.
\end{lemma}
\begin{proof}
The averages of $N_t(C+z)/t$ over $z$ in large cubes tend to $\min(\Gamma t,V_\infty)/t=\Gamma$: this is Theorem~\ref{thm:rate} with cubes in place of balls, and the ergodic theorem used in its proof gives the same limit for both. By Fatou's lemma $\EE\abs{\Gamma-1}\le\EE\abs{N_t(C)/t-\nu(C)}$ for every $t$.
\end{proof}

\begin{remark}\label{rem:integrable}
In the introduction $a$ is locally Lipschitz. This regularity could serve only through the intensity $\varrho=a^{\bar d}$. Theorems~\ref{thm:rate}, \ref{thm:horizon-parallel} and~\ref{thm:bounded}, and Lemmas~\ref{rem:normalize}, \ref{lem:gibbs-limit}, \ref{lem:F-couple}, \ref{lem:components} and~\ref{lem:rate-one} do not need this. With their other hypotheses and the same proofs they hold for every locally integrable $\varrho>0$ for which causal pasts have finite volume. We use them in this generality in Proposition~\ref{prop:lists-births}, in Theorem~\ref{thm:always} and in Section~\ref{sec:criterion}, in particular in Theorems~\ref{thm:criterion} and~\ref{thm:F-pure}.
\end{remark}

\section{A homogeneous birth exists exactly when futures have infinite volume}\label{sec:existence}
A homogeneous birth in parallel exists under one condition only: the future of every event must have infinite volume. This is much weaker than what births one at a time require.

\begin{theorem}[Existence of a homogeneous birth]\label{thm:always}
Let $\varrho>0$ be locally integrable, and let causal pasts have finite volume. Then $X$ has a homogeneous Gibbs birth if and only if causal futures have infinite volume. If $V\to\infty$ this is always so, and there is a homogeneous Gibbs birth of every rate.
\end{theorem}

The proof distinguishes three cases. If $V$ is bounded, one labels finite down-sets uniformly and lets them grow (Section~\ref{sec:bounded}). If $V\to\infty$ and there is a horizon, the births follow points of the future boundary (Section~\ref{sec:horizon-parallel}). If $V\to\infty$ and there is no horizon, one starts from large tori (Section~\ref{subsec:nohorizon}), where the proof is concluded. The first two cases give more than existence. We begin with the passage to the limit. The last two cases use all of it, the first only some of its lemmas.

\subsection{Passing to the limit from finite sets}\label{subsec:limit}
To pass to a limit one must know that the times neither merge, nor vanish, nor escape to infinity. The next lemma keeps the times of a uniform labeling apart.

\begin{lemma}\label{lem:hole}
Let $Q$ be a finite ordered set and $\Theta>0$. For $x\in Q$ let $L_x$ be the length of the interval of values allowed for $T_x$ by the other times. Then, under $u_Q^\Theta$,
\[
\EE\,[1/L_x]\le\frac1\Theta\sum_{y}r_Q(y),
\]
where the sum is over the minimal elements $y\le x$ of $Q$. If $y$ is minimal, then $u^\Theta_Q(T_y>s)\le e^{-s\,r_Q(y)/\Theta}$ for $0\le s\le \Theta$.
\end{lemma}
\begin{proof}
Let $\mathsf e(\cdot)$ be the number of linear extensions and $q=\abs Q$. The labelings of $Q$ have volume $\mathsf e(Q)\Theta^q/q!$. Integrating $1/L_x$ against their uniform law amounts to integrating over $T_x$ the constant $1/L_x$, which gives one. What remains is the volume of the labelings of $Q\setminus\{x\}$ with the induced order. So
\[
\EE\,[1/L_x]=\frac{\mathsf e(Q\setminus\{x\})}{\mathsf e(Q)}\cdot\frac q\Theta .
\]
For minimal $x$ the right side is $r_Q(x)/\Theta$. It remains to show that $\mathsf e(Q\setminus\{x\})\le\sum_y\mathsf e(Q\setminus\{y\})$. Take a linear extension of $Q\setminus\{x\}$ and regard $x$ as a hole. Move into the hole the largest label among those of the predecessors of the hole; the hole moves down. Repeat until the hole is at a minimal element $y\le x$. The result is a linear extension of $Q\setminus\{y\}$. Given $y$, the map can be inverted, by moving the hole up from $y$, each time to the successor with the smallest label, until it reaches $x$. So it is injective for each $y$, which proves the claim.

For the second assertion, $u_Q^\Theta(T_y>s)$ is a log-concave function of $s$, by the Brunn--Minkowski inequality applied to the convex set of labelings. It equals one at $s=0$, and its right derivative there is minus the density of $T_y$ at $0$, which is $-r_Q(y)/\Theta$.
\end{proof}

If $\eta_-=-\infty$, no bounded window contains the causal past of a point. We therefore cut the past off at a low level as well as the future at a high one, and use that causal pasts have finite volume. We state the passage to the limit once, for all the constructions in which it is needed.

A \emph{window} is a set $K=(h_1,h_2)\times B$ with $\eta_-<h_1<h_2<\eta_+$ and $B\subset\R^d$ a bounded box. For $b>0$ and $\eta_-<h_0<\eta_+$ put $W=\{x:\eta_x\le h_0,\ \abs x\le b\}$ and
\begin{equation}\label{eq:lowtail}
\lambda(r)=\int_{\eta_-}^{r}\abs{B_{b+h_0-\eta}}\,\varrho(\eta)\dd\eta ,\qquad \eta_-<r\le h_0 ,
\end{equation}
where $B_\rho$ is a ball of radius $\rho$. The integral is finite. Indeed, fix $h_0'\in(h_0,\eta_+)$ and let $c=1+b/(h_0'-h_0)$. For $\eta\le h_0$ we have $b+h_0-\eta\le c\,(h_0'-\eta)$, so $\lambda(h_0)$ is at most $c^d$ times the volume of the past of a point of height $h_0'$. Hence $\lambda(r)\to0$ as $r\to\eta_-$.

Whether random times are Gibbs up to time $t$ can be checked for one event at a time.

\begin{lemma}\label{lem:one-event}
Let $T$ be nondecreasing along the order. If the condition that defines ``Gibbs up to time $t$'' holds for every set $F$ with one element, it holds for every finite set $F$.
\end{lemma}
\begin{proof}
Fix the sprinkling and the times outside $F$, and let $\mu$ be the conditional law of $T|_F$ given that these times are at most $t$. Let $O\subset(0,t)^F$ be the set of points that satisfy all constraints strictly, those with the elements outside $F$ being $a_x<\tau_x<b_x$, where $a_x$ is the supremum of the times of the predecessors of $x$ outside $F$ and $b_x$ the infimum of those of its successors. This is an open convex set, and $\mu(O)=1$, because a uniform variable is almost surely not at an end of its interval. Let $\varphi$ be a smooth function with compact support in $O$ and $x\in F$. Given in addition the times in $F\setminus\{x\}$, $T_x$ is uniform on an interval, and $\varphi$, as a function of $\tau_x$, vanishes near its ends. So the conditional mean of $\partial_x\varphi(T|_F)$ is zero, and $\int\partial_x\varphi\,\dd\mu=0$. A measure on a connected open set whose derivatives all vanish is a multiple of Lebesgue measure.
\end{proof}

The next lemma says when a limit of births is a birth. Its third condition excludes that early births escape to heights close to $\eta_+$. In the limit no finite window would show such a birth, and yet it would keep the times of the events below it small.

\begin{lemma}\label{lem:gibbs-limit}
For $i\in\N$ let $X_i$ be the sprinkling $X$ of $\R^d$ or that of a torus whose side tends to infinity with $i$, and let $T^{(i)}$ be random times on $X_i$, with values in $(0,\infty]$ and nondecreasing along the order. Let $T$ be random times on $X$. Suppose that
\begin{enumerate}
\item for every window $K$, every bounded measurable $\phi$, every $m$ and every continuous function $g$ on $[0,\infty]^m$,
\[
\EE\,\phi(X_i\cap K)\,g\bigl(T^{(i)}_{x_1},\dots,T^{(i)}_{x_m}\bigr)\longrightarrow\EE\,\phi(X\cap K)\,g\bigl(T_{x_1},\dots,T_{x_m}\bigr),
\]
where $x_1,x_2,\dots$ are the events in $K$ in a fixed measurable enumeration, and $T_{x_j}=\infty$ if there are fewer than $j$;
\item for every $t$ and every window $K_0$, if $i$ is large, the condition that defines ``Gibbs up to time $t$'' holds for $T^{(i)}$ and the sets $F\subset X_i\cap K_0$ with one element;
\item for every window $K_0$ and every $t$, the upper limit $\epsilon_h$, as $i\to\infty$, of the probability that an event above an element of $X_i\cap K_0$ and of height at least $h$ is born before $t$ in $T^{(i)}$ tends to zero as $h\to\eta_+$;
\item almost surely the times of $T$ are finite, positive and pairwise distinct, and none is equal to a given $t$.
\end{enumerate}
Suppose also that $X$ almost surely has no maximal element. Then $T$ is a Gibbs birth of $X$.
\end{lemma}
\emph{Idea.} For one event $x$ the condition is an identity between means, in which the interval of the values allowed for $T_x$ appears. This interval depends on infinitely many other times. So we first keep only the predecessors of $x$ above a low height $r$ and the successors below a height $h$. The identity for $T^{(i)}$ then holds up to a small error, the probability that a neglected event matters. With the two cutoffs only a window is involved, and the identity passes to the limit $i\to\infty$. Finally we let $r\to\eta_-$ and $h\to\eta_+$; Condition~(3) makes the error tend to zero.
\begin{proof}
\emph{Continuity.} Let $K$ be a window, and write $\omega=X\cap K$ and $\tau\in[0,\infty]^m$ for the times of its first $m$ events. Condition~(1) extends from products $\phi g$ to bounded functions $\Psi(\omega,\tau)$ that are measurable in $\omega$ and continuous in $\tau$. Indeed $\omega\mapsto\Psi(\omega,\cdot)$ is a measurable map to the separable space of continuous functions on a compact set, so it is uniformly close to a function with finitely many values outside a set of $\omega$ of small probability, and for large $i$ the law of $\omega$ is the same for $X_i$ and $X$. It extends further to every bounded measurable $\Psi$ such that almost surely $\Psi(\omega,\cdot)$ is continuous at the point $(T_{x_1},\dots,T_{x_m})$. To see this let $\Psi_k(\omega,\tau)=\sup_{\tau'}[\Psi(\omega,\tau')-k\rho(\tau,\tau')]$, where $\rho$ is a distance on $[0,\infty]^m$. This is Lipschitz in $\tau$ and measurable in $\omega$ for the completed $\sigma$-algebra, it is at least $\Psi$, and as $k\to\infty$ it decreases to $\Psi$ at the points of continuity. So the upper limit in $i$ of the means of $\Psi$ is at most the mean of $\Psi_k$ under $T$, which tends to that of $\Psi$. Apply this to $-\Psi$ as well.

Fix $W$ and $t$. By Lemma~\ref{lem:one-event} to see that $T$ is Gibbs up to time $t$ it suffices to consider one event. The set $X\cap W$ is finite. Enumerate it by decreasing height, let $x$ be the element with a given index, and $F=\{x\}$, or $F=\varnothing$ if there are too few elements. It suffices to treat these countably many choices, for integers $b$ and a sequence of heights $h_0\to\eta_+$. Let $r_0<h_0$, and replace $F$ by $\varnothing$ if $x$ has height at most $r_0$. This has probability at most $\lambda(r_0)$, and we let $r_0\to\eta_-$ at the end. As the enumeration is by decreasing height, $F$ is now a function of the elements of $X\cap W$ of height above $r_0$, which lie in a window $K_0$. In $X_i$ we choose $F$ by the same rule. Below we suppose $F=\{x\}$; if $F=\varnothing$, all quantities are zero.

\emph{Two cutoffs.} For $\eta_-<r<r_0$ and $h_0<h<\eta_+$ let $\mathsf A_{r,h}$ be the interval $[\mathsf a,\mathsf b]$, where $\mathsf a$ is the largest time of the predecessors $y$ of $x$ with $\eta_y>r$, or zero, and $\mathsf b$ the smallest of $t$ and the times of the successors $y$ with $\eta_y<h$. Let $\mathsf K_{r,h}f$ be the mean of $f$ over $\mathsf A_{r,h}$, where $f$ is a continuous function on $[0,t]$ with $\abs f\le1$, and $\mathsf K_{r,h}f=0$ if $\mathsf a\ge\mathsf b$. The events that occur here lie in a window that depends on $K_0$, $r$ and $h$ only. Fix a window $K_Z$, and let $K$ be a window that contains the first one, $K_0$ and $K_Z$. For large $i$ the law of $X_i\cap K$ and the order in $K$ are the same as for $X$. Let $Z$ be the product of a bounded function of $X_i\cap K_Z$ and a continuous function on $[0,\infty]^m$ of the times of $m$ events of $K_Z$ other than $x$, $\abs Z\le1$, and let $\mathcal C=\{T_x\le t\}$. We claim that for large $i$, with $T^{(i)}$ for $T$ and $X_i$ for $X$,
\begin{equation}\label{eq:gibbs-cut}
\Bigl|\EE\bigl[Z\mathbf 1_{\mathcal C}\bigl(f(T_x)-\mathsf K_{r,h}f\bigr)\bigr]\Bigr|\le2\lambda(r)+2\PP(\mathcal E^{(i)}_h),
\end{equation}
where $\mathcal E_h^{(i)}$ is the event in~(3) for this $K_0$. Let $\mathcal L_r$ be the event that some element of $X_i$ of height at most $r$ is in the past of a point of $W$. In $\R^d$ such an element has its position within $b+h_0-\eta$ of the origin, if $\eta$ is its height; on a torus it is the projection of such a point. So the mean number of these elements is at most $\lambda(r)$, in $X$ and in every $X_i$, and $\PP(\mathcal L_r)\le\lambda(r)$. On $\mathcal C$, a successor that is born after $t$ is no constraint. So outside $\mathcal L_r\cup\mathcal E_h$ the set $\mathsf A_{r,h}$ is exactly the set of values in $[0,t]$ allowed for $T_x$. The events $\mathcal L_r$, the event that a successor $y$ of $x$ with $\eta_y\ge h$ is born before $t$, the variable $Z$ and the mean $\mathsf K_{r,h}f$ depend only on $X_i$ and on the other times. By~(2) the expectation in~\eqref{eq:gibbs-cut}, restricted to the complement of these two events, vanishes. The rest is at most the right side.

\emph{The limit $i\to\infty$.} We may restrict to the event that $K$ contains at most $m$ events, at a cost that is the same for all large $i$ and tends to zero as $m\to\infty$. Consider $\Psi=Z\mathbf 1_{\mathcal C}(f(T_x)-\mathsf K_{r,h}f)$ at the times $T$. The times of $T$ are nondecreasing along the order: for two events in a window, the condition that they violate the order is open in the times, so its probability under $T$ is zero by~(1). So by~(4), almost surely either $T_x>t$, and $\Psi$ vanishes nearby, or $\mathsf a<T_x<\mathsf b$. In the second case $\Psi$ is continuous at this point, because $\mathsf a$ and $\mathsf b$ are continuous functions of finitely many times. By the first paragraph~\eqref{eq:gibbs-cut} passes to $T$, with the right side $2\lambda(r)+2\epsilon_h$.

\emph{Removing the cutoffs.} First let $r\to\eta_-$ with $h$ fixed. The event $x$ has finitely many predecessors, so almost surely $\mathsf K_{r,h}f$ does not depend on $r$ when $r$ is close to $\eta_-$. By dominated convergence~\eqref{eq:gibbs-cut} holds for $T$ with all predecessors and the right side $2\epsilon_h$. For $h<h'<\eta_+$ the successors of $x$ with height in $[h,h')$ lie in a window. By~(1) and~(4), in the same way, the probability that one of them is born before $t$ under $T$ is at most $\epsilon_h$. Let $h'\to\eta_+$: the same is true for all successors of height at least $h$. Since $\epsilon_h\to0$, almost surely only finitely many successors of $x$ are born before $t$, and the kernel, on $\mathcal C$, does not depend on $h$ when $h$ is close to $\eta_+$. Let $h\to\eta_+$: the expectation in~\eqref{eq:gibbs-cut} vanishes for $T$ and the kernel with all constraints. The functions $Z$ generate, as $K_Z$ increases, the $\sigma$-algebra of $X$ and of the other times. By a monotone class argument the condition holds for $T$ and this $F$; the allowed interval has positive length because $\mathsf a<T_x<\mathsf b$. Now let $r_0\to\eta_-$, and let $W$ increase.

\emph{The upper bound $t$.} As $X$ has no maximal element, every element of a finite set $F$ is followed by an infinite chain, hence has a successor outside $F$. Its time is finite. So the set of values allowed by the order is bounded, for large $t$ it is contained in $[0,t]^F$, and it has positive volume because $T$ is Gibbs up to time $t$. As the times in $F$ are finite, $t\to\infty$ gives the uniform law on the allowed values. This is the Gibbs property.
\end{proof}

We shall mostly apply Lemma~\ref{lem:gibbs-limit} to times $T^{(i)}$ for which only finitely many events are born before any given time. If they are Gibbs up to a time that tends to infinity with $i$, a bound for the mean number of births gives its conditions along a subsequence, except~(3) and the finiteness of the times, which remain to be checked; this is Proposition~\ref{prop:construct} below. (In Appendix~\ref{app:tilted} infinitely many events can be born before a given time, and the conditions are checked directly.) Such a bound will often come from the following lemma.

\begin{lemma}\label{lem:means}
Let $\beta_1,\beta_2,\dots$ be measures on $\R^d$ such that $\beta_n(\R^d)\le\kappa_n(2n)^d$ with $\kappa_n\to\kappa<\infty$, and $\beta_n(B+w)\ge\beta_m(B)$ for all $m\le n$, all $w\in\R^d$ with $\abs w_\infty\le n-m$ and all Borel sets $B$. Then $\beta_n(B)\le\kappa\abs B$ for all $n$ and $B$.
\end{lemma}
\begin{proof}
With $w=0$ we see that $\beta_n$ increases with $n$ to a measure $\beta$, and then that $\beta(B+w)\ge\beta(B)$ for all $w$. So $\beta$ is invariant under translations. The translates of $C=[0,1)^d$ by $\Z^d$ are disjoint. Hence $(2(n-m)+1)^d\beta_m(C)\le\kappa_n(2n)^d$ for $n>m$. Let $n\to\infty$, then $m\to\infty$: $\beta(C)\le\kappa$, and $\beta$ is $\beta(C)$ times Lebesgue measure.
\end{proof}

Such limits exist, by compactness, if the mean number of early births is bounded.

\begin{proposition}\label{prop:construct}
Let $\varrho>0$ be locally integrable, and let causal pasts have finite volume and causal futures infinite volume. Let either $X_i=X_{L_i}$ with $L_i\to\infty$, or $X_i=X$ for all $i$. Let $T^{(i)}$ be random times on $X_i$, with values in $(0,\infty]$ and nondecreasing along the order; if $X_i=X$, they may depend on a further variable, with values in a standard Borel space, whose joint law with $X$ does not depend on $i$. Suppose that for every $t>0$, if $i$ is large, $T^{(i)}$ is Gibbs up to time $t$ and almost surely finitely many events are born before or at $t$. This is so if $T^{(i)}$ has the law $u^{\Theta_i}_{Q_i}$ on a finite down-set $Q_i$, chosen measurably from these data, and is infinite outside $Q_i$, with $\Theta_i\to\infty$. Suppose also that for every bounded box $B$ and all large $i$ we have $\EE N^{(i)}_s(B)\le s\abs B$ for all $s>0$, where $N_s^{(i)}(B)$ is the number of births over $B$ before $s$. Then every subsequence contains one along which Condition~\textup{(1)} of Lemma~\ref{lem:gibbs-limit} holds for some random times $T$ on $X$ with values in $[0,\infty]$. For every such limit the following is true.
\begin{enumerate}
\item The times are nondecreasing along the order and positive. The finite ones are pairwise distinct, and none is equal to a given $s$. For every $B$ and $s$, $\EE N_s(B)\le s\abs B$.
\item If Condition~\textup{(3)} of Lemma~\ref{lem:gibbs-limit} holds and all times of $T$ are finite, $T$ is a Gibbs birth of $X$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Compactness.} For a window $K$ and $m\in\N$ consider the joint law of $X_i\cap K$ and of the times of the first $m$ events of $K$. For large $i$ the first marginal does not depend on $i$, and the times have values in the compact space $[0,\infty]^m$. So we have a bounded sequence in the dual of the separable space of functions $L^1(\PP_{X\cap K};\mathcal C([0,\infty]^m))$, and it has a weak-$*$ convergent subsequence. This dual consists of the bounded weakly-$*$ measurable families of signed measures on $[0,\infty]^m$, indexed by the configuration. Positivity and total mass one pass to the limit, so the limit is again a family of probability measures, that is, a conditional law of the times. By a diagonal argument this holds for countably many windows that exhaust spacetime and all $m$, and if $X_i=X$ also with bounded functions of $X$ and of the further variable in place of $\phi$, since the $L^1$ space of their joint law is separable too. The limits are consistent: if $K\subset K'$, then up to a small probability $K'$ has at most $m$ events, and the positions of the events of $K$ in the enumeration of $K'$ are functions of the configuration. So they define times $T$ on $X$. That two events violate the order is an open condition on their times, so its probability is zero.

\emph{Means.} The condition that at least $k$ of finitely many times are smaller than $s'$ is open. So $\EE N_s(B)\le s'\abs B$ for all $s'>s$, first for the events of a window. Hence $\EE N_s(B)\le s\abs B$, and the times are positive.

\emph{Gaps.} Fix $t>0$, a set $W$ as in~\eqref{eq:lowtail} and a box $B'$ that contains the positions of its points. Then fix $i$, large enough for these choices, and omit it. Let $A_t$ be the finite set of the events born before or at $t$. By Lemma~\ref{lem:gibbs}, given the sprinkling and $A_t$, the times in $A_t$ have the law $u^t_{A_t}$; we write $\EE'$ for means under this conditional law. For $x\in A_t$ let $L_x$ be the length of the interval of values in $[0,t]$ allowed for $T_x$ by the other times. By Lemma~\ref{lem:hole}, $\EE'[1/L_x]\le\sum_y\EE'[1/L_y]$, where the sum is over the minimal elements $y\le x$, since for these $\EE'[1/L_y]=r_{A_t}(y)/t$. For minimal $y$ the interval begins at $0$, so that $T_y\le s$ has the conditional probability $\EE'\min(1,s/L_y)$. Let $\mathsf R=\sum_y\EE'[1/L_y]$ be the sum over the minimal $y\in A_t$ over $B'$. By the hypothesis $\EE\sum_y\min(1,s/L_y)\le s\abs{B'}$ for $s\le t$. Divide by $s$ and let $s\to0$. By monotone convergence $\EE\mathsf R\le\abs{B'}$.

Given the other times, $T_x$ falls in a given interval of length $2\epsilon$ with probability at most $2\epsilon/L_x$. So for all $n$ and $M$ the probability that two events of $X_i\cap W$ are born before $t$ at times that differ by less than $\epsilon$ is at most
\begin{equation}\label{eq:gaps}
\begin{aligned}
\PP(\abs{X_i\cap W}>n)&+\PP(\text{some event of }W\text{ has a predecessor outside }B')\\
&+\frac{\abs{B'}}M+2\epsilon n^2M ,
\end{aligned}
\end{equation}
and the same bound holds for the probability that the time of an event of $X_i\cap W$ is within $\epsilon<t-s$ of a given $s<t$. The first term tends to zero as $n\to\infty$, uniformly in $i$. If $B'$ contains the ball of radius $\rho\ge b$ about the origin, the second is at most $\lambda(b+h_0-\rho)$, or zero if $b+h_0-\rho\le\eta_-$, because a predecessor of $W$ of height $\eta$ has its position within $b+h_0-\eta$ of the origin. This tends to zero as $\rho\to\infty$. For the events of a window these are open conditions on the times. So the bound passes to $T$. Let $\epsilon\to0$, then $M\to\infty$, let $B'$ and $n$ increase, and then the window and $t$. This proves~(1).

\emph{The Gibbs property.} We apply Lemma~\ref{lem:gibbs-limit}. Condition~(2) is one of the hypotheses, and~(4) is~(1) together with the finiteness of all times. As futures have infinite volume, $X$ has no maximal element.
\end{proof}

\subsection{Bounded volume: at most one homogeneous birth, up to the unit of time}\label{sec:bounded}
In this subsection $V_\infty<\infty$. An infinite universe of this kind cannot be born one event at a time (Corollary~\ref{cor:bounded}). It can be born in parallel, in finite time, as soon as every event has infinitely many successors.

\begin{theorem}[Bounded volume]\label{thm:bounded}
Let $V_\infty<\infty$.
\begin{enumerate}
\item There is a homogeneous Gibbs birth of $X$ if and only if futures have infinite volume, that is, $\eta_+=\infty$ and $\int^\infty\eta^d\varrho\,\dd\eta=\infty$.
\item In this case there is one, $T^\circ$, with $\sup_xT^\circ_x=1$, and its joint law with $X$ is unique. The homogeneous Gibbs births of $X$ are exactly the products $T=S\,T^\circ$, where $S\in(0,\infty)$ is independent of $(X,T^\circ)$ and has an arbitrary law.
\item Under $T=ST^\circ$ the density of births before time $t$ is $V_\infty\min(t/S,1)$. Infinitely many events are born before any positive time, all are born before $S$, and none is the last.
\item For almost every $X$ and every finite down-set $D\subset X$, the law of $T^\circ$ on $D$ given $X$ is the limit, as $D'\uparrow X$ through finite down-sets, of the restriction to $D$ of the uniform law on nondecreasing labelings $D'\to[0,1]$. Given $X$ it is extremal among the Gibbs births of the ordered set $X$, and it dominates all those with values in $[0,1]$.
\end{enumerate}
\end{theorem}

For $a=e^{-t}$ from an initial time $t=0$ we have $\varrho=(1+\eta)^{-d-1}$ and $V_\infty=1/d$. The future of an event has infinite volume, by a logarithm. So this contracting universe has one homogeneous birth, up to the unit of time, and it is finished at a finite time $S$, although the universe contains infinitely many events and none is the last. This is the critical power: for $\varrho=(1+\eta)^{-q}$ with $q>d+1$ there is no Gibbs birth. An event horizon with $V_\infty<\infty$ also excludes one.

\emph{Idea.} Label a large finite down-set uniformly by numbers in $[0,1]$. When the set grows, all labels decrease, so there is a limit. Labels could collapse to zero. They do not, because the mean number of labels below $s$ is exactly $s$ times the number of events, and there are only $V_\infty$ events per unit of space. Among Gibbs births with values in $[0,1]$ this limit is the latest one. All homogeneous births that end at time $1$ have the same density, so there is no other homogeneous one. The scheme ``a largest state and equal means, hence uniqueness'' is that of Ferrari and Grynberg for bounded spins~\cite[Theorem~1]{FerrariGrynberg}.

\begin{proof}[Proof of (1), first half]
If $\eta_+<\infty$, the future of a point of height $\eta_0$ has volume at most $\omega_d(\eta_+-\eta_0)^dV_\infty<\infty$. If $\eta_+=\infty$, its volume is $\omega_d\int_{\eta_0}^\infty(\eta-\eta_0)^d\varrho\,\dd\eta$, which is finite for all $\eta_0$ or for none. If it is finite, almost surely every event has finitely many successors, by the Mecke formula, so $X$ has maximal elements and no Gibbs birth, by~(a).
\end{proof}

In the rest of this subsection futures have infinite volume. Almost surely every event has infinitely many successors, so $X$ has no maximal element. We need a lemma on a general order.

\begin{lemma}\label{lem:largest}
Let $P$ be a countably infinite order with finite pasts and without maximal element. For minimal $y$ put $r_\infty(y)=\sup_Dr_D(y)$, over the finite down-sets $D$.
\begin{enumerate}
\item $P$ has a Gibbs birth with bounded times if and only if $r_\infty(y)<\infty$ for every minimal $y$.
\item In this case the laws $u_D^1$, extended by the value $1$ outside $D$ (and not by $\infty$, as elsewhere), decrease stochastically to the law of a Gibbs birth $T^\circ$ as $D\uparrow P$. We have $T^\circ_x<1$ for all $x$ and $\sup_xT^\circ_x=1$ almost surely. Every Gibbs birth $T$ with values in $[0,1]$ satisfies $T\preceq_{\mathrm{st}}T^\circ$, and $T^\circ$ is extremal among all Gibbs births of $P$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Monotone limit.} If $D\subset D'$ are finite down-sets, the restriction of $u^1_{D'}$ to $D$ is dominated by $u_D^1$, by Lemma~\ref{lem:compare}(1). With the value $1$ outside, $u^1_{D'}\preceq_{\mathrm{st}}u_D^1$ on $[0,1]^P$. Let $D_n\uparrow P$. By Strassen's theorem, applied successively, there are on one space $T^{(1)}\ge T^{(2)}\ge\cdots$ with $T^{(n)}$ of law $u^1_{D_n}$. Let $T^\circ$ be the limit. Comparing two exhaustions one sees that its law does not depend on $(D_n)$.

\emph{Times are positive, distinct and less than $1$.} Suppose $r_\infty<\infty$. Under $u_D^1$ and given the other labels, $T_x$ is uniform on an interval of length $L_x$, so an interval of length $\delta$ is hit with conditional probability at most $\delta/L_x$. By Lemma~\ref{lem:hole}, $\EE[1/L_x]\le K_x$ with $K_x=\sum_{y\le x}r_\infty(y)$, over minimal $y$. Therefore, for distinct $x,x'\in D$ and $\delta>0$,
\[
u_D^1(T_x<\delta)\le\delta K_x,\qquad u_D^1(\abs{T_x-T_{x'}}<\delta)\le2\delta K_x .
\]
The events are open and $T^{(n)}\to T^\circ$ almost surely, so the bounds hold for $T^\circ$. Hence its times are positive and distinct, and increasing along the order. Finally $T^\circ_x\le T^{(n)}_x<1$ if $x\in D_n$.

\emph{Gibbs property.} By Lemma~\ref{lem:one-event}, whose proof applies to every order, to see that $T^\circ$ is Gibbs up to time $1$ it suffices to consider one element $x$. Let $a_x$ be the largest time of a predecessor of $x$, or $0$, and $b_x$ the infimum of the times of its successors. If $x\in D_n$, then given the other times $T^{(n)}_x$ is uniform on $[a^{(n)}_x,b^{(n)}_x]$: the value $1$ outside $D_n$ is no constraint. There are finitely many predecessors, so $a^{(n)}_x\to a^\circ_x$, and $b^{(n)}_x\downarrow b^\circ_x$, because
\[
\inf_n\inf_{y\succ x}T^{(n)}_y=\inf_{y\succ x}\inf_nT^{(n)}_y=\inf_{y\succ x}T^\circ_y .
\]
As $a_x^\circ<T_x^\circ\le b_x^\circ$, the limit interval has positive length, and the mean of a continuous function over $[a_x^{(n)},b_x^{(n)}]$ tends to its mean over $[a_x^\circ,b_x^\circ]$. Multiply by a continuous function of finitely many other times and take expectations: given the other times, $T_x^\circ$ is uniform on $[a_x^\circ,b_x^\circ]$. So $T^\circ$ is Gibbs up to time $1$. As $P$ has no maximal element, each element of $F$ has a successor outside $F$, at a time less than $1$, so the upper bound $1$ is no constraint. This is the Gibbs property.

\emph{Domination.} Let $T$ be a Gibbs birth with values in $[0,1]$. Then $A_1=P$, and Lemma~\ref{lem:gibbs} with $t=1$ and $Y=D$ gives $T|_D\preceq_{\mathrm{st}}u_D^1$ for every finite down-set $D$. Hence $T\preceq_{\mathrm{st}}T^\circ$. Let $S^\circ=\sup_xT^\circ_x\le1$. By~(a) and~(b) it is also the supremum over the complement of any finite set, so $T^\circ/S^\circ$ is a Gibbs birth with values in $[0,1]$. It is at least $T^\circ$ and it is dominated by $T^\circ$ in law, so all its coordinates have the same law as those of $T^\circ$, and $S^\circ=1$. If the law of $T^\circ$ is a mixture $\frac12(\mu_1+\mu_2)$ of laws of Gibbs births, these have values in $[0,1]$, so $\mu_i(T_x\le s)\ge\PP(T^\circ_x\le s)$ for all $x$ and $s$, and there is equality. With a monotone coupling, $\mu_1=\mu_2$ is the law of $T^\circ$.

\emph{Necessity in (1).} Let $T$ be a Gibbs birth with $\sup_xT_x<\infty$ and choose $c$ with $\PP(\sup T\le c)>0$. This event does not depend on the times in a finite set, so we may condition on it. By Lemmas~\ref{lem:gibbs} and~\ref{lem:hole}, $\PP(T_y>s)\le u_D^c(T_y>s)\le e^{-s\,r_D(y)/c}$ for minimal $y$ and every $D\ni y$. As $T_y>0$, $\sup_Dr_D(y)<\infty$.
\end{proof}

The lemma is the counterpart, for births in finite time, of a familiar fact. If the uniform linear extensions of finite down-sets $D_n\uparrow P$ converge to an order-invariant measure under which $y$ comes first with probability $p>0$, then $r_{D_n}(y)\sim p\abs{D_n}\to\infty$.

\begin{lemma}\label{lem:mean}
Almost surely $r_\infty(y)<\infty$ for every minimal element $y$ of $X$. The birth $T^\circ$ given by Lemma~\ref{lem:largest} for almost every $X$ is a homogeneous Gibbs birth of $X$, and $\EE N_s(C)\le sV_\infty$ for $0\le s\le1$.
\end{lemma}
\begin{proof}
For $n,H\in\N$ let $\abs\cdot_{n}$ be the distance to the cube $Q_n=[-n,n)^d$ and let $D_{n,H}$ be the set of events $x$ with $\eta_x\le H$ and $\abs x_n\le H-\eta_x$. It is a down-set, contained in finitely many pasts, so it is finite; it increases with $n$ and $H$, and $D_{n,n}\uparrow X$. As $n\to\infty$ with $H$ fixed, $\EE\abs{D_{n,H}}=\int_{\eta_-}^H\abs{\{q:\abs q_n\le H-\eta\}}\varrho\,\dd\eta\sim(2n)^dV(H)$ by dominated convergence. Let $\phi_D(x)$, for a finite down-set $D$ and $x\in D$, be either $u_D^1(T_x\le s)$, or $r_D(x)$ if $x$ is minimal and zero if it is not. In both cases $\phi_D(x)$ increases with $D$, by Lemmas~\ref{lem:compare}(1) and~\ref{lem:contraction}, is equivariant, and $\sum_{x\in D}\phi_D(x)=\kappa\abs D$ with $\kappa=s$ or $\kappa=1$. If $m\le n$ and $\abs w_\infty\le n-m$, the translate of $D_{m,H}$ by $w$, formed with the translated process, is contained in $D_{n,H}$. So Lemma~\ref{lem:means} applies to $\beta_n(B)=\EE\sum_{x\in D_{n,H}}\mathbf 1\{x\text{ over }B\}\,\phi_{D_{n,H}}(x)$, with limit constant $\kappa V(H)$. Let $n=H\to\infty$: $\EE\sum_{x\text{ over }C}\sup_D\phi_D(x)\le\kappa V_\infty$, where $\phi_D(x)=0$ for $x\notin D$. With $\phi=r$ this proves the first assertion. With the first choice, $\{T_x^\circ<s\}\subset\bigcup_n\{T_x^{(n)}<s\}$ gives $\PP(T^\circ_x<s\mid X)\le\sup_Du_D^1(T_x\le s)$, so the mean number of events over $C$ with $T^\circ_x<s$ is at most $sV_\infty$. For $s<1$ apply this to $s'>s$ and let $s'\downarrow s$; for $s=1$ the bound is $\EE\abs{X\cap C}=V_\infty$. The conditional law of $T^\circ$ given $X$ is a limit along $D_{n,n}$, so it is a measurable function of $X$, and it is equivariant because it does not depend on the exhaustion.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:bounded}]
Existence and~(4) are contained in Lemmas~\ref{lem:largest} and~\ref{lem:mean}, and $\sup T^\circ=1$. \emph{Uniqueness.} Let $T$ be a homogeneous Gibbs birth with $\sup T=1$. By Theorem~\ref{thm:rate} both $T$ and $T^\circ$ satisfy $\EE N_s(C)=sV_\infty$ for $s\le1$. For almost every $X$ the conditional law of $T$ given $X$ is that of a Gibbs birth of the order $X$, with values in $[0,1]$, so it is dominated by that of $T^\circ$. The sum over $x\in C$ of the nonnegative differences $\PP(T_x\le s\mid X)-\PP(T^\circ_x\le s\mid X)$ has mean zero, for all rational $s$. So all these differences vanish, and a monotone coupling given $X$ shows that the conditional laws coincide.

\emph{All births.} Let $T$ be a homogeneous Gibbs birth, $S=\sup T=V_\infty/\Gamma$. By Theorem~\ref{thm:rate} $S$ is independent of $X$. For every Borel set $I$ with $\PP(S\in I)>0$, Lemma~\ref{rem:normalize} shows that under $\PP(\cdot\mid S\in I)$ the variable $T/S$ is a homogeneous Gibbs birth of $X$ with supremum one. So its joint law with $X$ is always that of $(X,T^\circ)$, whatever $I$ is, which is the asserted independence. Conversely, let $S$ be independent of $(X,T^\circ)$. For given $S$, $ST^\circ$ has the Gibbs property, and $S$ is the supremum of its times outside any finite set, so it has the Gibbs property without conditioning. It is invariant and its intensity is at most $V_\infty$. Part~(3) follows from Theorem~\ref{thm:rate}.
\end{proof}

\noindent Uniqueness is proved among homogeneous births. Whether $X$ has other Gibbs births with $\sup_xT_x=1$, which would then not be homogeneous, is not addressed in this article.

\subsubsection{The same birth as a limit from large tori}
Let $X_L$ be the sprinkling of the same expansion over the torus of side $L$. It is a finite set. Label it uniformly by numbers in $[0,1]$, let $T^L$ be the labels and $E^L_s(B)$ the set of events over $B$ with label at most $s$; let $E_s(B)$ be the same set for $T^\circ$. For $\eta_-<-G<H<\infty$ put
\[
\varepsilon(L;G,H)=1-\frac{V(H)}{V_\infty}+\frac{V(-G)}{V_\infty}+\frac{2d(H+G)}L+2\omega_d\int_{\eta_-}^{-G}(H-\eta)^d\varrho(\eta)\dd\eta .
\]
If $\eta_->-\infty$ we also allow $-G=\eta_-$, and then the second and the last term vanish. Let $\varepsilon_L$ be the infimum over $G$ and $H$. It tends to zero as $L\to\infty$: choose $H$, then $G$, then $L$.

\begin{proposition}\label{thm:tori-bounded}
Suppose $V_\infty<\infty$ and that futures have infinite volume. For every box $B$ of sides at most $L$ and $0\le s_1,\dots,s_k\le s\le1$ the distance in total variation between the joint laws of the sprinkling over $B$ with $E^L_{s_1}(B),\dots,E^L_{s_k}(B)$, and of the sprinkling over $B$ with $E_{s_1}(B),\dots,E_{s_k}(B)$, is at most $2^{d+1}k\,sV_\infty\abs B\,\varepsilon_L$. For $a=e^{-t}$ from $t=0$, $\varepsilon_L\le C_dL^{-d/(d+1)}$ for $L\ge1$.
\end{proposition}
\begin{proof}
Let $\mathbb B$ be the centered cube of side $L$, a fundamental domain of the torus. Let $X_L$ be the projection of the events of $X$ over $\mathbb B$, so that the two sprinklings coincide over $\mathbb B$ and $X_L$ is a function of $X$. Given $X$, $T^\circ$ has its conditional law given $X$ and $T^L$ its conditional law given $X_L$; their joint law is chosen below. Let $Y$ be the set of $x\in X$ with
\[
-G\le\eta_x\le H,\qquad\abs x_\infty\le\tfrac L2-(\eta_x+G),
\]
that have no predecessor of height below $-G$, neither in $X$ nor in $X_L$. If $y\prec x\in Y$ in $X$, then $\eta_y\ge-G$ and $\abs y_\infty\le\abs x_\infty+\eta_x-\eta_y\le\frac L2-(\eta_y+G)$, so $y\in Y$. If $y\prec x$ in $X_L$, the lift of $y$ that lies in the past of $x$ satisfies the same inequality, so it lies over $\mathbb B$ and $y\prec x$ in $X$. Thus $Y$ is a finite down-set of $X$ and of $X_L$, with the same order.

The events over $\mathbb B$ that are not in $Y$ are of height above $H$, or below $-G$, or close to the boundary, or have a low predecessor. Since $L^d-(L-2(\eta+G))_+^d\le2dL^{d-1}(\eta+G)$, and by the Mecke formula for the last kind, their mean number is at most $V_\infty L^d\varepsilon$, $\varepsilon=\varepsilon(L;G,H)$.

Given $X$, the restrictions to $Y$ of $T^L$ and of $T^\circ$ are both dominated by $u_Y^1$: the first by Lemma~\ref{lem:compare}(1), the second because the laws $u^1_D$, $D\supset Y$, have this property and decrease to that of $T^\circ$ (Lemma~\ref{lem:largest}(2)). Let $W$ have law $u_Y^1$, with $W\ge T^L$ and $W\ge T^\circ$ on $Y$; the two monotone couplings, which can be chosen measurably because the monotone couplings of two laws form a nonempty compact set that depends measurably on them, are glued along $W$, and the times outside $Y$ are then drawn from their conditional laws. The number of $x\in Y$ with $W_x\le s$ has mean $s\,\EE\abs Y\ge sV_\infty L^d(1-\varepsilon)$. These events belong to $E^L_s(\mathbb B)$ and to $E_s(\mathbb B)$. Both sets have mean size exactly $sV_\infty L^d$, the first because the labels of $X_L$ form a sample of $\abs{X_L}$ uniform variables, the second by Theorem~\ref{thm:rate}. So $\EE\abs{E^L_s(\mathbb B)\triangle E_s(\mathbb B)}\le2sV_\infty L^d\varepsilon$.

If $\abs B=0$, there is almost surely no event over $B$. Otherwise we may take $B$ half-open, and the cube $\mathbb B$ contains at least $2^{-d}L^d/\abs B$ disjoint translates of $B$. Choose one of them uniformly and independently of the rest. The laws of $(X,T^\circ)$ and of $(X_L,T^L)$ are each invariant, so the marginal laws are those over $B$, the sprinklings coincide, and the mean of the symmetric difference is at most $2^{d+1}sV_\infty\abs B\varepsilon$. Add over $s_1,\dots,s_k$ and use Markov's inequality.

For $a=e^{-t}$, $\eta_-=0$ in the coordinate $\eta=e^t-1$, $1-V(H)/V_\infty=(1+H)^{-d}$, and we take $G=0$ and $H=L^{1/(d+1)}$.
\end{proof}
So the finite birth is what one sees locally in a large finite universe that is labeled uniformly by times in $[0,1]$. This is the counterpart of Theorem~\ref{thm:tori}, where $V\to\infty$ and time is unbounded.

\needspace{11\baselineskip}
\subsection{With a horizon and infinite elapsed volume: uncountably many births at each rate}\label{sec:horizon-parallel}
With a horizon and $V\to\infty$ there is a direct construction. It needs no regularity and yields many laws at once.

\begin{theorem}[Many births with an event horizon]\label{thm:horizon-parallel}
Suppose that $\eta_+<\infty$, that causal pasts have finite volume and that $V\to\infty$. For every constant $c>0$ there is an uncountable family of laws of homogeneous Gibbs births of rate $c$, ergodic under translations and pairwise mutually singular. For any two of them and almost every $X$, the conditional laws of the times given $X$ are mutually singular as well. The starting time $\eta_-$ may be finite or not.
\end{theorem}

\emph{Idea.} A point $p$ of the future boundary sees the events of a cone. If this set is infinite, it is easy to enumerate, since each of its events lies below all but finitely many others. Choose from the sprinkling itself, in a translation-invariant way, countably many boundary points $p$ and weights $w_p$ of mean mass one per unit volume. Let the births follow these observers, at rate $w_p$ in the cone of $p$. The only danger is that births are lost at the horizon. An exact balance excludes it: the total rate per unit volume is one, and the cones already account for all of it. The masses $w_p$ can be read off from the late births.

\subsubsection{Observers and weights chosen from the sprinkling}
We use the poles $p(x)$ and the sets $Y_p$ of Section~\ref{subsec:poles}. Fix a positive function $g$ with $\int g\varrho\,\dd\eta=1$ and a number $\theta>0$. Put
\[
q_p=\sum_{x:\,p(x)=p}g(\eta_x),\qquad w_p=c_\theta\min(q_p,\theta),\qquad\nu=\sum_pw_p\delta_p ,
\]
with a constant $c_\theta>0$ that we choose now. Let each event $x$ send the mass $g(\eta_x)$ to the point $p(x)$. By stationarity, the unit cube $C=[0,1)^d$ receives on average as much mass as is sent from it: the mean of $\sum_{p\in C}q_p$ is the mean of $\sum_{x\in C}g(\eta_x)$, which is one. So we can choose $c_\theta$ such that $\EE\nu(C)=1$. Then $\nu$ is a function of $X$ that commutes with translations, $\EE\nu(B)=\abs B$ for every Borel set $B$, and all weights $w_p$ are positive.

\subsubsection{Births that follow the observers}
Let $\Theta\ge1$ be an integer and $F$ a finite set of poles. Let $D^\Theta_F$ be the union over $p\in F$ of the $\lfloor \Theta w_p\rfloor$ lowest events of $Y_p$. This is a finite down-set with at most $\Theta\nu(F)$ elements. Let $T^{\Theta,F}$ have law $u^\Theta_{D^\Theta_F}$ given $X$, with $T^{\Theta,F}_x=\infty$ for $x\notin D^\Theta_F$. As in the proof of Lemma~\ref{lem:compare}(1), the FKG inequality shows that $T^{\Theta,F'}\preceq_{\mathrm{st}}T^{\Theta,F}$ if $F\subset F'$. For $n\in\N$ let $Q_n=[-n,n)^d$, and let $T^{\Theta,n}$ correspond to the set $F_{\Theta,n}$ of the poles $p\in Q_n$ with $w_p\ge1/\Theta$. It has at most $\Theta\nu(Q_n)$ elements, and the other poles in $Q_n$ would contribute nothing. As $n\to\infty$ it converges in law, given $X$, to some $T^\Theta$, since expectations of increasing continuous functions of finitely many coordinates of the compact space $[0,\infty]^X$ are monotone in $n$. Any other exhaustion by finite sets gives the same limit, so the joint law of $X$ and $T^\Theta$ is invariant under translations. We write $N^{\Theta,n}_s$ and $N^\Theta_s$ for numbers of births before $s$.

\begin{lemma}\label{lem:obs-mean}
For all integers $\Theta,n\ge1$, all $s\ge0$ and all Borel sets $B$ we have $\EE N^{\Theta,n}_s(B)\le s\abs B$ and $\EE N^{\Theta}_s(B)\le s\abs B$.
\end{lemma}
\begin{proof}
Fix $\Theta$ and $s$. We apply Lemma~\ref{lem:means} to $\beta_n(B)=\EE N_s^{\Theta,n}(B)$, with $\kappa_n=s$. The set $D^\Theta_{F_{\Theta,n}}$ has at most $\Theta\nu(Q_n)$ elements, and given this set the mean number of them born before $s$ is $\min(1,s/\Theta)$ times their number. So the mean total number of births before $s$ is at most $s\,\EE\nu(Q_n)=s(2n)^d$. If $m\le n$ and $w\in\R^d$ with $\abs w_\infty\le n-m$, the poles in $Q_m+w$ are among those in $Q_n$, so monotonicity and stationarity give $\beta_n(B+w)\ge\beta_m(B)$. This proves the first bound. For every $s'>s$ the condition $T^\Theta_x<s'$ is open, so $\EE N_s^\Theta(B)\le\liminf_n\EE N_{s'}^{\Theta,n}(B)\le s'\abs B$.
\end{proof}

\needspace{6\baselineskip}
\subsubsection{No birth is lost at the horizon}
\begin{lemma}\label{lem:no-loss}
Let $s>0$ and let $B$ be a bounded Borel set. For every $\epsilon>0$ there are $h<\eta_+$ and $\Theta_0$ such that for all $\Theta\ge \Theta_0$ and all large $n$ the mean number of events over $B$ of height above $h$ born before $s$ in $T^{\Theta,n}$ is at most $\epsilon$. Moreover, if $z$ is a pole in $B$ chosen measurably from $X$, there are $h$ and $\Theta_0$ such that for $\Theta\ge \Theta_0$ and large $n$ the probability that $T^{\Theta,n}$ gives birth before $s$ to an event of $Y_z$ of height above $h$ is at most $\epsilon$.
\end{lemma}
\begin{proof}
Let $C$ be a cube containing $B$, let $\delta>0$, and let $C^\delta$ be its open $\delta$-neighborhood. All heights $h$ below exceed $\eta_+-\delta$.

\emph{One cone.} We begin with the second assertion. Events of $Y_z$ of height above $\eta_+-\delta$ lie over $C^\delta$. Let $m$ be an integer and consider the $m$ lowest such events. By~\eqref{eq:cones} the probability that some event of $Y_z$ of height above $h$ does not lie above all $m$ of them tends to zero as $h\to\eta_+$. If it does lie above them and is born before $s$, then $N^{\Theta,n}_s(C^\delta)\ge m$, which has probability at most $s\abs{C^\delta}/m$. Choose first $m$, then $h$.

\emph{The balance.} The lemma concerns births before the fixed time $s$. We first count the births before a large time $t$, because finitely many events are then negligible after division by $t$, and come back to $s$ at the end. Let $z_1,z_2,\dots$ be the poles in $C$ in order of decreasing weight, ties being broken by the lexicographic order. Fix $k$, and let $M$ be the number of events that belong to two of the sets $Y_{z_1},\dots,Y_{z_k}$, or to one of them without lying over $C^\delta$. It is finite. Let $t\ge s$, and suppose from now on that $\Theta\ge t$. In $T^{\Theta,n}$ let $R_j$ be the number of births before $t$ in $Y_{z_j}$, and $R_j'$ the number of those of height at most $h$. If $C\subset Q_n$, comparison with $T^{\Theta,\{z_j\}}$ shows that, given $X$, $R_j$ dominates a binomial variable $Z_j$ with parameters $\lfloor \Theta w_{z_j}\rfloor$ and $t/\Theta$. For $\mu,\kappa>0$, the number $N^{\mathrm{low}}$ of births before $t$ over $C^\delta$ at height at most $h$ satisfies
\[
\frac{N^{\mathrm{low}}}t\ \ge\ \mathbf 1\{M\le\mu\}\Bigl(\sum_{j\le k}\min\bigl(R_j'/t,\kappa\bigr)-\frac{k\mu}t\Bigr).
\]
Take expectations and replace $R'_j$ by $R_j$; by the first part, applied with $t$ in place of $s$, the cost tends to zero as $h\to\eta_+$, uniformly in large $\Theta$ and $n$. Then replace $R_j$ by $Z_j$. As $\Theta\to\infty$ and then $t\to\infty$, $Z_j/t\to w_{z_j}$ in probability. So the lower bound can be made as close as we like to $\EE\,\mathbf 1\{M\le\mu\}\sum_{j\le k}\min(w_{z_j},\kappa)$, and this is close to $\EE\nu(C)=\abs C$ if $\mu$ and $\kappa$ are large, depending on $k$, and $k$ is large. In short, there are $t\ge s$, $h$ and $\Theta_0$ such that $\EE N^{\mathrm{low}}\ge t(\abs C-\epsilon)$ for $\Theta\ge \Theta_0$ and large $n$. By Lemma~\ref{lem:obs-mean} the mean number of births before $t$ over $C^\delta$ at heights above $h$ is at most $t(\abs{C^\delta\setminus C}+\epsilon)$.

\emph{Back to time $s$.} Let $U$ be the up-set generated by the events over $C$ of height above $h$. It lies over $C^\delta$ and above $h$. Given the finite set $A_t$ of births before $t$, their times are uniform on $\mathcal O(A_t)$, rescaled to $[0,t]$. The identity in Lemma~\ref{lem:compare}(1), with $D=A_t$ and $I=A_t\setminus U$, shows that the mean number of births in $U$ before $s$ is at most $\frac st\abs{U\cap A_t}$. Hence the mean number of births before $s$ over $C$ above height $h$ is at most $s(\abs{C^\delta\setminus C}+\epsilon)$. Since $\delta$ and $\epsilon$ are arbitrary, this proves the lemma.
\end{proof}

\needspace{8\baselineskip}
\subsubsection{The limit, and why different weights give different births}
Let $\Theta_i\to\infty$. By Lemma~\ref{lem:obs-mean} we can apply Proposition~\ref{prop:construct} to $T^{(i)}=T^{\Theta_i,n_i}$ for every choice of the integers $n_i$. Let $n_i$ increase so fast that $T^{(i)}$ and $T^{\Theta_i}$ have the same limits, and that the estimates of Lemma~\ref{lem:no-loss} hold for $T^{(i)}$ if $i$ is large. Let $T$ be a limit along a subsequence. As the laws of $(X,T^{\Theta_i})$ are invariant under translations, so is that of $(X,T)$. By the proposition the times of $T$ are positive, the finite ones are distinct, and $\EE N_s(B)\le s\abs B$. In Condition~(1) of Lemma~\ref{lem:gibbs-limit} the test function $\phi$ may here be any bounded measurable function of $X$.

\begin{lemma}\label{lem:backward}
Let $T$ be a Gibbs birth of $X$, and let $Y$ be a down-set determined by $X$ such that $\EE[N_t(Y)\mid X]<\infty$ almost surely for every $t$. Then $N_t(Y)/t$ converges almost surely to a finite limit as $t\to\infty$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:gibbs}, $\EE[N_s(Y)/s\mid\mathcal G_t]\ge N_t(Y)/t$ for $s<t$. The $\sigma$-algebras $\mathcal G_t$ decrease with $t$ and contain $\sigma(X)$. So, given $X$, $(N_n(Y)/n)_{n\in\N}$ is a nonnegative backward submartingale, and it converges. As $N_t(Y)$ is monotone in $t$, this extends to real $t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:horizon-parallel}]
\emph{Every event is born.} Let $z$ be a pole in a unit cube, chosen measurably from $X$, and let $s>0$. For $\Theta\ge s$, and $n$ so large that $Q_n$ contains the cube, the number of births of $T^{\Theta,n}$ in $Y_z$ before $s$ dominates, given $X$, a binomial variable with parameters $\lfloor \Theta w_z\rfloor$ and $s/\Theta$. We pass to the limit after multiplying by a measurable function $\phi(X)\in[0,1]$. Fix $k\ge1$. By Lemma~\ref{lem:no-loss} we may count only births of height at most $h$ in $\EE\,\phi\,\mathbf 1\{N^{\Theta,n}_s(Y_z)\ge k\}$, with an error that tends to zero as $h\to\eta_+$, uniformly in large $\Theta$ and $n$. Below $h$ the set $Y_z$ is finite. So, up to a small probability, its events there lie in a fixed window $K$ and are among the first $m$ in the enumeration of the events of $K$. The condition that at least $k$ of these finitely many times are at most $s$ is closed. So in the limit the mean can only increase. Letting $K$ and $m$ grow, and then $h\to\eta_+$, we get, for a variable $\zeta$ that is, given $X$, Poisson of mean $w_zs$,
\[
\EE\,\phi\,\mathbf 1\{N_s(Y_z)\ge k\}\ge\EE\,\phi\,\PP(\zeta\ge k\mid X).
\]
As $\phi$ is arbitrary, given $X$
\begin{equation}\label{eq:obs-poisson}
N_s(Y_z)\ \text{dominates a Poisson variable of mean }w_zs .
\end{equation}
So infinitely many events of $Y_z$ are born. If $x\in Y_z$ had $T_x=\infty$, no event above $x$ would be born, and by~\eqref{eq:cones} only finitely many events of $Y_z$ are not above $x$. Every pole in the cube can be chosen as $z$, and the sets $Y_z$ cover $X$. Almost surely all times are therefore finite.

\emph{The late births reveal $\nu$.} Let $B$ be a cube. Almost surely no pole lies on its boundary. All but finitely many events of $Y_z$ lie over $B$ if $z$ is a pole in $B$, and distinct cones share finitely many events. By~\eqref{eq:obs-poisson} the negative part of $N_s(B)/s-\nu(B)$ thus tends to zero in probability as $s\to\infty$. It is at most $\nu(B)$, so its mean tends to zero. Since $\EE N_s(B)/s\le\abs B=\EE\nu(B)$, the mean of the positive part tends to zero too:
\begin{equation}\label{eq:obs-trace}
N_s(B)/s\longrightarrow\nu(B)\quad\text{in }L^1 .
\end{equation}

\emph{The Gibbs property.} Condition~(3) of Lemma~\ref{lem:gibbs-limit} is Lemma~\ref{lem:no-loss}, because the heights in a window are bounded below and so its future lies over a bounded region. All times are finite, and as $V\to\infty$ and there is a horizon, the future of every point has infinite volume. So $T$ is a Gibbs birth of $X$, by Proposition~\ref{prop:construct}(2). The past may be infinite in conformal time; only the finite volume of causal pasts is used.

\emph{Rate.} By~\eqref{eq:obs-trace} and Lemma~\ref{lem:rate-one} the rate is one: $\nu$ is a function of $X$ that commutes with translations, and its spatial averages converge to one.

\emph{Many laws.} Write $w_p=w_p^\theta$ for the weights. We claim that almost surely
\begin{equation}\label{eq:pole}
N_t(Y_p)/t\longrightarrow w_p\qquad\text{for every pole }p .
\end{equation}
Let $B$ be a cube with rational corners that contains $p$ in its interior. All but finitely many events of $Y_p$ lie over $B$, and $\EE N_t(B)\le t\abs B$, so Lemma~\ref{lem:backward} applies, after a measurable enumeration of the poles. By~\eqref{eq:obs-poisson} the limit is at least $w_p$, and by~\eqref{eq:obs-trace} it is at most $\nu(B)$. Let $B$ shrink to $p$.

The event~\eqref{eq:pole} has probability one, so it has probability one under almost every ergodic component. By Lemma~\ref{lem:components} we can choose for each $\theta$ a component $\mathsf Q_\theta$ that is the law of an ergodic homogeneous Gibbs birth of rate one and satisfies~\eqref{eq:pole} with $w^\theta$ almost surely. The law of $X$ is ergodic, so the supremum of $q_p$ over all poles is almost surely equal to a constant $q_*\in(0,\infty]$. Let $0<\theta<q_*$. Almost surely there is a pole with $q_p\ge\theta$, and $\sup_pw^\theta_p=\theta\,c_\theta$. Now
\[
\frac1{\theta\,c_\theta}=\EE\sum_{p\in C}\min(q_p/\theta,1),\qquad C=[0,1)^d,
\]
is strictly decreasing in $\theta$, because each unit cube contains infinitely many poles while the sum of their weights is finite, so that some have $q_p<\theta$. Hence $\theta\,c_\theta$ is strictly monotone in $\theta$, and for $\theta\ne\theta'$ the events~\eqref{eq:pole} for $w^\theta$ and for $w^{\theta'}$ are disjoint up to a null set of $X$, and $\mathsf Q_\theta\perp\mathsf Q_{\theta'}$. The laws before decomposition are pairwise mutually singular for the same reason. If a set $E$ of pairs $(X,T)$ has probability one under $\mathsf Q_\theta$ and zero under $\mathsf Q_{\theta'}$, almost every section of $E$ has these properties for the conditional laws, because both laws have the same marginal on $X$. Dividing the times by $c$ gives the rate $c$.
\end{proof}

In particular de Sitter space from an initial time, and the powers of the cosmic time with an exponent above one, from time zero, have many homogeneous births in parallel at each rate. In these births the numbers of births over bounded regions, divided by the time, tend in $L^1$ to the masses of countably many boundary points. So these births are not volume-following. It is enough to see this at rate one. Let $B$ be a cube. By~\eqref{eq:pole}, applied to finitely many poles in $B$ at a time, the lower limit of $N_s(B)/s$ is almost surely at least $\nu(B)$, and $\EE N_s(B)/s\le\abs B=\EE\nu(B)$. So $N_s(B)/s\to\nu(B)$ in $L^1$, as in~\eqref{eq:obs-trace}. A bounded Borel set $B$ can be approximated by finite unions $A$ of cubes, at the cost of a mean error of at most $2\abs{A\triangle B}$. For a volume-following birth of rate one the limit is $\abs B$. Were this so here, then almost surely $\nu(B)=\abs B$ for all cubes with rational corners, and $\nu$ would be Lebesgue measure, whereas it is a sum of point masses. In de Sitter space no homogeneous birth is volume-following, by Theorem~\ref{thm:F-none}, whereas for these powers there is exactly one volume-following birth at each rate, by Theorem~\ref{thm:tori}, besides those constructed here.

\subsection{Without a horizon: births as limits from large tori}\label{subsec:nohorizon}
Let now $V\to\infty$ and $\eta_+=\infty$. We label a slab of a large torus uniformly and let both grow. Let $X_L$ be the sprinkling of the same expansion over the torus of side $L$, and \label{ix:St}write $S_t=\{V(\eta_x)\le t\}$ for the slab of the events of elapsed volume at most~$t$, in $X$ or in $X_L$.

\subsubsection{Numbers of births concentrate if symmetries exchange the places}\label{subsec:slab}
Take the points of a finite Poisson process, ordered by a fixed relation, label them uniformly by times in $[0,\Theta]$, and look at the births before a much earlier time $s$. How many of them lie over a given box? Lemma~\ref{lem:compare} compares two consecutive scales, and its errors add up when the ratio $\Theta/s$ grows. We now estimate the number directly, with an error bound that involves only the mean number and does not grow with $\Theta/s$ otherwise. Besides the Poisson law only symmetries that exchange the boxes are needed, and no geometry.

Let $E$ be a standard Borel space with a measure $\nu$ without atoms, of finite total mass $m>0$, with a measurable relation $\prec$ whose restriction to a Poisson process $X$ of intensity $\nu$ is almost surely a strict partial order. Let $E$ be divided into $b\ge1$ parts of positive measure. Suppose that for any two parts there is a bijection of $E$, measurable together with its inverse, that preserves $\nu$ and $\prec$, permutes the parts, and carries the first part to the second. The example to keep in mind is a slab of a sprinkled torus over a partition into equal cubes.

\begin{theorem}[Concentration of births]\label{thm:concentration}
There is a numerical constant $C$ with the following property. In the above setting let $0<s\le \Theta$, let the times $\lambda$ of the elements of $X$ have law $u_X^\Theta$ given $X$, let $N_s(B)$ be the number of elements of a part $B$ with time at most $s$, and put
\[
K=\frac{ms}{b\Theta}=\EE N_s(B).
\]
Then
\[
\EE\,\bigl|N_s(B)-K\bigr|\le C\,K^{3/4}\log^{3/4}(2+K) .
\]
\end{theorem}

The constant depends neither on the order nor on $m$, $b$, $s$ and $\Theta$.

\emph{Idea of the proof}, which is in Appendix~\ref{sec:concentration}. There are two sources of randomness. For given $X$ the times are positively associated, and this controls the sum over the parts of the conditional variances. The conditional mean is a function of the Poisson process, and by the Poincaré inequality its variance is bounded by the effect of deleting one element. So we have to add the squares of these effects over all elements and all parts. Deleting $i$ changes the law of the other labels by the density $r_i$, proportional to the inverse length of the interval in which the label of $i$ can move. The functions $r_i$, centered and truncated, behave as if they were almost orthogonal, for every order: the sum of the squares of their covariances with a given statistic is at most a constant times a logarithm times its variance. This is the Bessel type inequality of Lemma~\ref{lem:bessel}, which rests on the convexity of the set of labelings. It would give a factor $\log\abs X$. To replace this by $\log K$ we split the statistic into its increments along the scales $2s,4s,8s,\dots$ and use that a label has little influence on what happens at much lower scales.

We use the theorem through the function
\[
g(K)=\min\bigl(1,\,K^{-1/4}\log^{3/4}(2+K)\bigr)\quad(K>0),\qquad g(0)=1 .
\]
The function $K^{-1/4}\log^{3/4}(2+K)$ is greater than one for $K\le90$ and decreasing for $K\ge11$. So $g$ is nonincreasing, and $g(cK)\le c^{-1/4}g(K)$ for $0<c\le1$.

\subsubsection{High successors are born late}
For $L\ge1$ and $\Theta>0$ let $T^{L,\Theta}$ be the times $u_{S_\Theta}^\Theta$ on $S_\Theta\subset X_L$, with $T^{L,\Theta}=\infty$ outside $S_\Theta$. By invariance, and because the times are, as a multiset, independent and uniform, the mean number of births over $B$ before $s$ is $s\abs B$ if $s\le \Theta$, and at most that otherwise. To apply Proposition~\ref{prop:construct} we have to check Condition~(3) of Lemma~\ref{lem:gibbs-limit}. 
Without a horizon the successors of an event lie over all of space, and we use another argument, which needs no hypothesis on the expansion.

\begin{lemma}\label{lem:late}
Let $\varrho>0$ be locally integrable, $V\to\infty$ and $\eta_+=\infty$, and let causal pasts have finite volume. Let $X_i$ and $T^{(i)}$ be as in Lemma~\ref{lem:gibbs-limit}. Suppose that for all large $i$ there are random times $\widetilde T^{(i)}$ on $X_i$, with values in $(0,\infty]$ and nondecreasing along the order, whose joint law with $X_i$ is invariant under translations, such that $\EE\widetilde N_s^{(i)}(B)\le s\abs B$ for their numbers of births and $\widetilde T^{(i)}\preceq_{\mathrm{st}}T^{(i)}$ given $X_i$. Then Condition~\textup{(3)} of Lemma~\ref{lem:gibbs-limit} holds.
\end{lemma}
For $T^{(i)}=T^{L_i,\Theta_i}$ we take $\widetilde T^{(i)}=T^{(i)}$. The general form serves in Section~\ref{subsec:lists-births} and in Appendix~\ref{app:many}, where $T^{(i)}$ is not homogeneous.
\begin{proof}
We write $s$ for the time $t$ in Condition~(3). The event in this condition becomes more likely if times decrease. So we may suppose that $T^{(i)}=\widetilde T^{(i)}$. We use the following maximal inequality. If a nonnegative stationary random measure $\xi$ on $\R^d$ has intensity at most $s$, then for $M>0$
\begin{equation}\label{eq:maximal}
\PP\Bigl(\sup_{\rho>0}\frac{\xi(B_\rho)}{\abs{B_\rho}}>Ms\Bigr)\le\frac{C_d}M ,
\end{equation}
where $B_\rho$ is the ball of radius $\rho$ about the origin. It follows from the maximal inequality of Hardy and Littlewood for the restriction of $\xi$ to a large ball, by stationarity. We apply it to the births before $s$ on $X_i$, continued periodically to $\R^d$ if $X_i$ is the sprinkling of a torus. No scale is singled out, and the bound does not depend on $i$.

Fix a height $a_0$ in the interior of the range of $\eta$, let $a_1>a_0$, and put $\Lambda=V(a_1)-V(a_0)$. Write $e_y=\eta_y-a_0$. There is $r$, depending on $K_0$ and $a_0$, such that every successor $y$ of an event of $K_0$ has position at distance at most $e_y+r$ from the origin. Let $e\ge\max(r,4(a_1-a_0))$ and $h=a_0+e$, and omit $i$. We regard positions as points of $\R^d$ and the sprinkling of the torus of side $L$ as a periodic set; for $X_i=X$ put $L=\infty$, and the last term in~\eqref{eq:deficit} is absent.

Let $y$ be a successor of an event of $K_0$ with $e_y\ge e$ that is born before $s$, and let $f=2^je$, $j\ge0$, with $f\le e_y<2f$. The past of $y$ contains all events of height in $[a_0,a_1]$ whose position is within $\frac34f$ of that of $y$. They are born before $s$, and their positions are in the ball $B_{4f}$. Let $\mathsf n(q,\rho)$ be the number of events with height in $[a_0,a_1]$ and position within $\rho$ of $q$. We claim that, except on an event of probability at most
\begin{equation}\label{eq:deficit}
C_d\sum_{j\ge0}\exp\bigl(-c_d\Lambda(2^je)^d\bigr)+C_d\exp(-c_d\Lambda L^d),
\end{equation}
we have $\mathsf n(q,\frac34f)\ge c_d\Lambda f^d$ for all $f=2^je$ and all $q\in B_{3f}$. If $f\le L$, choose a net of mesh $f/4$ in $B_{3f}$ with at most $C_d$ points $q'$. The numbers $\mathsf n(q',f/4)$ are Poisson variables of mean $\omega_d(f/4)^d\Lambda$, where $\omega_d$ is the volume of the unit ball. Each is at least half its mean, except with probability at most $\exp(-c_d\Lambda f^d)$, and $\mathsf n(q,\frac34f)\ge\mathsf n(q',f/4)$ for some $q'$. For $f>L$ one net of the torus, of mesh $L/4$, serves for all $f$: except with probability at most $C_d\exp(-c_d\Lambda L^d)$ every ball of radius $\frac12L$ contains at least $c_d\Lambda L^d$ positions of events with height in $[a_0,a_1]$, and a ball of radius $\frac34f$ contains at least $c_d(f/L)^d$ disjoint balls of radius $\frac12L$. This proves the claim.

Outside the exceptional event, the existence of $y$ implies that the number of births before $s$ over $B_{4f}$ is at least $c_d\Lambda f^d$. By~\eqref{eq:maximal} this has probability at most $C_ds/\Lambda$, for all $f$ at once. Keep $a_1$ fixed. Let $i\to\infty$, so that $L\to\infty$ if $L$ is finite, and then $e\to\infty$. The sum~\eqref{eq:deficit} tends to zero, and the upper limit in the statement is at most $C_ds/\Lambda$ for large $h$, up to a term that tends to zero as $h\to\infty$. Now let $a_1\to\eta_+=\infty$: since $V\to\infty$, $\Lambda$ is as large as we like. The order of these limits matters, because $e\ge4(a_1-a_0)$.
\end{proof}

\subsubsection{The end of the proof: a birth at every rate}
\begin{proof}[Proof of Theorem~\ref{thm:always}]
If $V$ is bounded, this is Theorem~\ref{thm:bounded}(1). Let $V\to\infty$. The volume of the future of a point of height $\eta_0$ is $\omega_d\int_{\eta_0}^{\eta_+}(\eta-\eta_0)^d\varrho\dd\eta\ge\omega_d(\eta_1-\eta_0)^d\int_{\eta_1}^{\eta_+}\varrho\dd\eta=\infty$, where $\eta_0<\eta_1<\eta_+$. So we have to construct births.

If $\eta_+<\infty$, this is contained in Theorem~\ref{thm:horizon-parallel}. Let $\eta_+=\infty$. It suffices to find one homogeneous Gibbs birth: by Theorem~\ref{thm:rate} it has a random rate $\Gamma\in(0,\infty)$, by Lemma~\ref{rem:normalize} $\Gamma T$ is a homogeneous Gibbs birth of rate one, and $\Gamma T/c$ has rate $c$.

Let $L_i\to\infty$ be integers, $\Theta_i\to\infty$ and $T^{(i)}=T^{L_i,\Theta_i}$.

By Proposition~\ref{prop:construct}, with $Q_i=S_{\Theta_i}$, a subsequence converges to random times $T$ on $X$. Their joint law with $X$ is invariant under translations, because those of $X_{L_i}$ and $T^{(i)}$ are. Condition~(3) of Lemma~\ref{lem:gibbs-limit} is Lemma~\ref{lem:late}. By part~(2) of the proposition $T$ is a Gibbs birth, which is homogeneous, as soon as all times are finite.

Let $K_0$ be a window and $B$ the unit cube. As $\eta_+=\infty$, there is a height $\eta_1$ such that every event over $B$ of height at least $\eta_1$ lies above all events of $K_0$. If some event of $K_0$ is not born before $s$, all births over $B$ before $s$ have height at most $\eta_1$. The number of events over $B$ of height at most $\eta_1$ is a Poisson variable $P$ of mean $V(\eta_1)$. So for $1\le s\le \Theta_i$ the probability that some event of $K_0$ has $T^{(i)}>s$ is at most
\[
\PP\bigl(N_s(B)\le\tfrac s2\bigr)+\PP\bigl(P\ge\tfrac s2\bigr)\le2C\,g(s)+\frac{2V(\eta_1)}s,
\]
by Theorem~\ref{thm:concentration} for the partition of the torus into unit cubes, for which $K=s$. The bound does not depend on $i$. It holds for $T$, because $(s,\infty]$ is open in $[0,\infty]$. Let $s\to\infty$.
\end{proof}

So an infinite universe with finite causal pasts can be born in parallel if and only if every event has infinitely many successors. What depends on the finer properties of the expansion is how many homogeneous births there are, and whether one of them follows the elapsed volume. The orders themselves are no obstacle. On a countable amenable group every invariant random partial order extends to an invariant random total order~\cite[Lemma~2.1]{AlpeevMR} (see also the references there); what can fail here is the uniformity.

\section{A list always yields uncountably many births in parallel}\label{subsec:lists-births}
For expansions with a horizon and $V\to\infty$ we have found both order-invariant measures and many homogeneous Gibbs births of the same rate. This is no coincidence: with or without a horizon, the first always produce the second. No regularity is needed for this, and nothing has to be known about the order-invariant measure.

\begin{proposition}\label{prop:lists-births}
Let $\varrho>0$ be locally integrable, and let causal pasts have finite volume. If $X$ carries an order-invariant measure with positive probability, then for every $c>0$ there are uncountably many ergodic laws of homogeneous Gibbs births of rate $c$. They are pairwise mutually singular, and for any two of them and almost every $X$ the conditional laws of the times given $X$ are mutually singular as well.
\end{proposition}

\emph{Idea.} An order-invariant measure singles out a place, so it cannot be used as it stands. We scatter many independent sources over space, with a small density $\lambda$, and let each of them choose its own list. All these lists run at once, each at a rate of about $1/\lambda$. More precisely, we take the first events of every list and give them new times, uniform among those that respect the causal order. The result is homogeneous. With a probability of order $\lambda$ a given window contains a source, and then two events of the window, one of them minimal, are likely to be born before a time of order $\lambda$. For a fixed ergodic law of rate one, two such births before the time $s$ have a probability $o(s)$. We use sources of infinitely many types at once, with smaller and smaller densities. If there were only countably many ergodic laws, we could choose the densities so that the first $j$ of these laws are too slow for the sources of type $j$, for every $j$, and the birth that we construct could not be a mixture of them.

\begin{proof}
By Corollary~\ref{cor:bounded} we have $V\to\infty$. If $\eta_+<\infty$, Theorem~\ref{thm:horizon-parallel} applies; it holds for locally integrable $\varrho$ (Remark~\ref{rem:integrable}). Let $\eta_+=\infty$. It suffices to treat $c=1$, since dividing all times by $c$ turns rate one into rate $c$.

\emph{Sources.} Whether $X$ carries an order-invariant measure is invariant under translations, so this has probability one, and by Theorem~\ref{thm:faithful} $X$ almost surely carries a faithful one. As recalled at the end of Section~\ref{subsec:sprinklings}, one can choose a faithful order-invariant measure $m_X$ of $X$ as a measurable function of $X$. The choice need not commute with translations. We fix a Borel version, defined arbitrarily on the null set where the choice fails. For $z\in\R^d$ let $m_{X,z}$ be the translate by $z$ of the measure chosen for $X-z$. For each $z$ it is almost surely a faithful order-invariant measure of $X$. Let $b_j=2^{-j}$ and $\lambda_j\in(0,1]$, $j\ge1$; the numbers $\lambda_j$ are chosen at the end of the proof, and until then they are arbitrary. Let $\Pi$ be the union of independent Poisson processes $\Pi_j$ on $\R^d$ of intensities $b_j\lambda_j$, independent of $X$. The points of $\Pi_j$ are of \emph{type} $j$. As $\sum_jb_j\lambda_j\le1$, $\Pi$ is locally finite. By Campbell's formula, almost surely $m_{X,z}$ is a faithful order-invariant measure of $X$ for all $z\in\Pi$ at once. Given $X$ and $\Pi$, let the \emph{sources} $z\in\Pi$ have independent lists of laws $m_{X,z}$. Each list contains every event of $X$. We write $F_z(n)$ for the set of the first $n$ events of the list of $z$, and $\mathcal Z$ for $X$, $\Pi$ with the types, and all lists. The law of $\mathcal Z$ is invariant and ergodic under translations. Indeed, let $\Phi(Y,\cdot)$ turn a uniform variable into a list whose law is the measure $m_Y$ chosen for $Y$, let the sources carry independent uniform marks $u_z$, and let the list of $z$ be $z+\Phi(X-z,u_z)$. Then $\mathcal Z$ is obtained from $X$ and the marked process $\Pi$ by a measurable map that commutes with translations, and these two independent Poisson processes are jointly mixing.

\emph{Finite approximations.} Let $\Theta\ge1$ be an integer and $Q_n=[-n,n)^d$. For a source $z$ of type $j$ put $n_\Theta(z)=\lfloor \Theta/\lambda_j\rfloor$, which is at least $\Theta$. Let $T^{\Theta,n}$ have the law $u^\Theta_D$ given $\mathcal Z$, with $D=D^{\Theta,n}=\bigcup_{z\in\Pi\cap Q_n}F_z(n_\Theta(z))$, and $T^{\Theta,n}_x=\infty$ for $x\notin D$. As $n$ increases these laws decrease stochastically, given $\mathcal Z$, by Lemma~\ref{lem:compare}(1). Their limit $T^\Theta$ is the same for every exhaustion of $\Pi$ by finite sets, so the joint law of $\mathcal Z$ and $T^\Theta$ is invariant. Let $N^{\Theta,n}_s$ and $N^\Theta_s$ count the births before $s$. For all $s\ge0$ and all Borel sets $B$
\begin{equation}\label{eq:source-mean}
\EE N^{\Theta,n}_s(B)\le s\abs B,\qquad\EE N^\Theta_s(B)\le s\abs B .
\end{equation}
This is shown as Lemma~\ref{lem:obs-mean}. The set $D^{\Theta,n}$ has at most $\sum_j\abs{\Pi_j\cap Q_n}\,\Theta/\lambda_j$ elements, a number of mean $\sum_jb_j\lambda_j(2n)^d\Theta/\lambda_j=\Theta(2n)^d$. The mean number of them born before $s$, given $\mathcal Z$, is $\min(1,s/\Theta)$ times their number, and the sources in $Q_m+w$ are among those in $Q_n$ if $\abs w_\infty\le n-m$.

\emph{No event waits forever.} Let $x\in X$ and $z\in\Pi$ be chosen measurably from $X$ and $\Pi$, and let $1\le k\le \Theta$. We claim that
\begin{equation}\label{eq:source-tight}
\PP\bigl(z\in Q_n,\ T^{\Theta,n}_x>s\bigr)\le\PP\bigl(\operatorname{rank}_z(x)>k\bigr)+\PP\bigl(U_{(k)}>s\bigr),
\end{equation}
where $\operatorname{rank}_z(x)$ is the rank of $x$ in the list of $z$ and $U_{(k)}$ is the $k$-th smallest of $\Theta$ independent uniform points of $[0,\Theta]$. Condition on $X$, $\Pi$, the lists of the other sources, the set $F=F_z(n_\Theta(z))$ and the later part of the list of $z$. This determines $D^{\Theta,n}$, but not the order of $F$ in the list, which is a uniform linear extension of $F$. Let $z\in Q_n$; then $F$ is a down-set of $D^{\Theta,n}$. If $x\in F$, then $T^{\Theta,n}|_F\preceq_{\mathrm{st}}u_F^\Theta$ by Lemma~\ref{lem:compare}(1). Under $u^\Theta_F$ the order of the times is again a uniform linear extension of $F$, and it is independent of the set of the times. The $k$-th smallest time is that of $n_\Theta(z)\ge \Theta$ independent uniform points, so it exceeds $s$ with probability at most $\PP(U_{(k)}>s)$. So the conditional probability of $T_x^{\Theta,n}>s$ is at most the conditional probability that the rank of $x$ exceeds $k$, plus $\PP(U_{(k)}>s)$. If $x\notin F$, its rank exceeds $n_\Theta(z)\ge k$. Take expectations. Let $n\to\infty$: by monotonicity~\eqref{eq:source-tight} holds for $T^\Theta$, without the condition $z\in Q_n$. As $\Theta\to\infty$, $U_{(k)}$ converges in law to a variable $\gamma_k$ that is the sum of $k$ independent exponential variables of mean one.

\emph{The limit.} Let $\Theta_i\to\infty$. As in the proof of Theorem~\ref{thm:horizon-parallel} we apply Proposition~\ref{prop:construct} to $T^{(i)}=T^{\Theta_i,n_i}$, where $n_i\to\infty$ fast enough, now with $\mathcal Z$ as further variable. Let $T$ be a limit along a subsequence. The joint law of $\mathcal Z$ and $T$ is invariant, and $\EE N_s(B)\le s\abs B$. The condition $T_x>s$ is open. So~\eqref{eq:source-tight}, for the source $z$ closest to the origin, gives for each event $x$ of a measurable enumeration of $X$
\[
\PP(T_x>s)\le\PP\bigl(\operatorname{rank}_z(x)>k\bigr)+\PP(\gamma_k\ge s).
\]
Let $s\to\infty$ and then $k\to\infty$: $T_x<\infty$ almost surely. Condition~(3) of Lemma~\ref{lem:gibbs-limit} holds by Lemma~\ref{lem:late}, with $\widetilde T^{(i)}=T^{\Theta_i}$. As $V\to\infty$, futures have infinite volume. By Proposition~\ref{prop:construct}(2) $T$ is a Gibbs birth of $X$; it is homogeneous, and $\EE N_1(C)\le1$. Let $\Gamma\in(0,\infty)$ be its rate (Theorem~\ref{thm:rate}). Then $\EE\Gamma\le1$, and by Lemma~\ref{rem:normalize} $T^*=\Gamma T$ is a homogeneous Gibbs birth of rate one. Moreover $\Gamma$ is independent of $\mathcal Z$: for a Borel set $I$, $\PP(\Gamma\in I\mid\mathcal Z)$ is a function of $\mathcal Z$ that is invariant under translations, hence constant, since $\mathcal Z$ is ergodic.

\emph{Two births close to time zero.} For a window $W$, $s>0$ and a Gibbs birth, let $\mathsf A_s(W)$ be the event that a minimal element of $X$ in $W$ and another event of $W$ are both born before or at $s$. For every homogeneous Gibbs birth of rate one, but not uniformly over their laws,
\begin{equation}\label{eq:two-early}
\PP(\mathsf A_s(W))=o(s)\qquad(s\to0).
\end{equation}
Let $W$ lie over the box $B$. For a minimal element $y\in W$ let $b_y>0$ be the infimum of the times of its successors, and let $\mathsf E_y(s)$ be the event that an event of $W$ other than $y$ is born before or at $s$. Both depend on the times other than $T_y$ only, given which $T_y$ is uniform on $(0,b_y)$. So
\[
\EE\sum_y\min\Bigl(1,\frac s{b_y}\Bigr)\le\EE N_s(B)=s\abs B,\qquad\PP(\mathsf A_s(W))\le s\,\EE\sum_y\frac1{b_y}\mathbf 1_{\mathsf E_y(s)} .
\]
Divide the first relation by $s$ and let $s\to0$: by monotone convergence $\EE\sum_yb_y^{-1}\le\abs B$. The set $X\cap W$ is finite and all times are positive, so $\mathbf 1_{\mathsf E_y(s)}\to0$, and dominated convergence gives~\eqref{eq:two-early}.

\emph{Sources make two births early.} By stationarity the law of the list of a source $z$, translated by $-z$, does not depend on $z$, on average over $X$, nor on the numbers $\lambda_j$. So there is a window $W$, the same for all choices of these numbers, such that for each $z\in C=[0,1)^d$ the first two events of a list of law $m_{X,z}$ lie in $W$ with probability at least $0.95$. Fix $j$. Let $\mathsf S_j$ be the event that $\Pi_j\cap C\ne\varnothing$, so that $\PP(\mathsf S_j)=1-e^{-b_j\lambda_j}\ge\frac12b_j\lambda_j$, and on $\mathsf S_j$ let $z$ be the first source of type $j$ in $C$ in lexicographic order. Condition as in the proof of~\eqref{eq:source-tight}. The times of $T^{\Theta,n}$ on $F=F_z(n_\Theta(z))$ can be coupled with times $T'$ of law $u_F^\Theta$ such that $T^{\Theta,n}\le T'$ on $F$. The first two events of $T'$ have the same conditional law as the first two events of the list, and the first one is minimal in $X$. The second is born in $T'$ at the second smallest of $\lfloor \Theta/\lambda_j\rfloor$ independent uniform points of $[0,\Theta]$. As $\Theta\to\infty$ the probability that this time exceeds $5\lambda_j$ tends to $6e^{-5}<0.05$. So for all $n$ and all $\Theta$ that are large, depending on $j$, $\PP(\mathsf S_j\cap\mathsf A_{5\lambda_j}(W))\ge0.9\,\PP(\mathsf S_j)$ for $T^{\Theta,n}$. The event $\mathsf A_{5\lambda_j}(W)$ is a closed condition on the times of the finitely many events of $W$, so the same bound holds for $T$. By independence $\PP(\mathsf S_j\cap\{\Gamma>4\})\le\frac14\PP(\mathsf S_j)$. On $\{\Gamma\le4\}$ an event born in $T$ before or at $5\lambda_j$ is born in $T^*$ before or at $20\lambda_j$. Hence, for $T^*$,
\begin{equation}\label{eq:two-early-low}
\PP\bigl(\mathsf S_j\cap\mathsf A_{20\lambda_j}(W)\bigr)\ge\tfrac12\,\PP(\mathsf S_j)\qquad(j\ge1).
\end{equation}

\emph{Uncountably many ergodic laws.} Two different ergodic laws are mutually singular (Lemma~\ref{lem:components}). Both have the same marginal on $X$, so their conditional laws given $X$ are mutually singular for almost every $X$, as at the end of the proof of Theorem~\ref{thm:horizon-parallel}. Suppose that there were only countably many ergodic laws $\mathsf Q_1,\mathsf Q_2,\dots$ of homogeneous Gibbs births of rate one, repeated if they are finitely many. For each $j$ apply~\eqref{eq:two-early} to the first $j$ of them and to the window $W$: we can choose $\lambda_j\in(0,1]$ so that
\[
\mathsf Q_i(\mathsf A_{20\lambda_j}(W))\le\tfrac18b_j\lambda_j\le\tfrac14\PP(\mathsf S_j)\qquad(i\le j).
\]
By Lemma~\ref{lem:components} almost every ergodic component of the joint law of $X$ and $T^*$ is one of the $\mathsf Q_i$. Let $\mathsf J_j$ be the event that this component is one of $\mathsf Q_1,\dots,\mathsf Q_j$. It is an event for $(X,T^*)$ that is invariant under translations. So $\PP(\mathsf J_j\mid\mathcal Z)$ is an invariant function of $\mathcal Z$, hence constant, and $\mathsf J_j$ is independent of $\mathsf S_j$. Therefore, by~\eqref{eq:two-early-low},
\[
\tfrac12\,\PP(\mathsf S_j)\le\PP\bigl(\mathsf J_j\cap\mathsf A_{20\lambda_j}(W)\bigr)+\PP(\mathsf S_j\setminus\mathsf J_j)\le\bigl(\tfrac14+1-\PP(\mathsf J_j)\bigr)\PP(\mathsf S_j),
\]
and $\PP(\mathsf J_j)\le\frac34$ for every $j$. But $\PP(\mathsf J_j)\to1$ as $j\to\infty$, a contradiction.
\end{proof}

In the class (W) of Definition~\ref{def:classW} the converse holds as well (Corollary~\ref{cor:equiv-W}). In general it is open: we do not know whether several homogeneous Gibbs births of rate one can exist when there is no order-invariant measure (Section~\ref{subsec:open}).

So births in parallel can be numerous. The next section asks when a homogeneous birth follows the elapsed volume, and shows that at each rate at most one does.

\section{When do births follow the elapsed volume?}\label{sec:criterion}
Is there a homogeneous birth in which the events are born, up to a small proportion, in the order of the elapsed volume? Such a birth is called volume-following (Definition~\ref{def:follow}(1)). In other words, if the rate is one, late enough the set of events already born is close to the slab $\{V\le t\}$, with $o(t)$ exceptions on average per unit of comoving volume. At each rate there is at most one such birth, by a coupling. Take two of them, of rate one, on sprinklings that agree over a large region. At a late time $t$ the events already born fill the slab $\{V\le t\}$ in both, up to $o(t)$ events per unit of comoving volume. Given all other times, the times in every finite set of events are uniform among those that the order allows. So the two births can be coupled so that they are almost the same well inside the region, and the error is bounded by counting births (Lemma~\ref{lem:F-couple}). We also show when the picture fails. If condition (F1) below holds and the mean number of events in a causal cell does not tend to infinity, as in de Sitter space from an initial time, then in every homogeneous birth, at arbitrarily late times $t$, the mean number of exceptions is at least a fixed proportion of $t$ (Theorem~\ref{thm:F-none}). Then we give the exact condition for a volume-following birth, for all expansions, and obtain this birth as a limit of uniform births of finite parts of tori (Theorem~\ref{thm:criterion}). This proves parts~(1) and~(3) of Theorem~\ref{thm:tori}; part~(2) is proved in Section~\ref{subsec:tori-limit}.

\subsection{Causal cells, and two classes of expansions}\label{subsec:classF}
Whether births can follow the volume depends on how many events light can reach while the volume grows by a fixed factor. For the factor $e$ this number is, up to a constant, the following.
Recall $\ell=V/\varrho=\dd\eta/\dd v$ with $v=\log V$, and regard $\ell$ as a function of $v$. Put
\[
\label{ix:M}\mathsf M(v)=e^v\ell(v)^d ,\qquad \mathsf M=V\ell^d .
\]
At late levels, and under condition (F1) below, this is, up to a factor that depends on $d$ and $C_0$, the mean number of events in a causal cell of the infinite universe, the past of an event restricted to the last unit of $v$. We write $\mathsf M_t=\mathsf M(\log t)$ and $\ell_t=\ell(\log t)$.

We restate the definition of the class \textup{(F)} (Definition~\ref{def:follow}(2)), to give names to its two conditions at late times.
\begin{description}
\item[\textup{(F)}] $\varrho=a^{\bar d}$ is positive and locally Lipschitz, $V\to\infty$, causal pasts have finite volume, and at late times
\begin{enumerate}
\item[(F1)] $\abs{\dd\log\ell/\dd v}\le C_0$ almost everywhere;
\item[(F2)] $\mathsf M\ge v^K$ for every $K$, from a level that depends on $K$.
\end{enumerate}
\end{description}
No condition is made at early times, except that pasts are finite. We take $C_0\ge1$ and put $C_\ast=1+dC_0$, so that $\abs{\dd\log\mathsf M/\dd v}\le C_\ast$ at late times by (F1). Hence
\begin{equation}\label{eq:F-growth}
\mathsf M_t\le Ct^{C_\ast},\qquad \ell(v)\le Ce^{C_0v},\qquad \eta\le CV^{C_0}\ \text{at late times.}
\end{equation}

\emph{In cosmic time.} \label{ix:h}Let $h=V/a^d=\int(a(s)/a(t))^d\dd s$, a physical length, and $H=\dot a/a$. As $V=ha^d$ and $\ell=h/a$,
\begin{equation}\label{eq:F-cosmic}
\mathsf M=h^{\bar d},\qquad \dot h=1-dHh,\qquad \frac{\dd\log\ell}{\dd v}=\frac{\dd\ell}{\dd\eta}=1-\bar d Hh .
\end{equation}
So (F1) says that $\abs Hh$ is bounded at late times, and (F2) says that $h$ grows faster than every power of $\log V$.

Radiation followed by matter and the powers $t^s$ with $-1/d<s<1$ belong to a smaller class.
\begin{description}
\item[\textup{(U)}] $\varrho$ is positive and locally Lipschitz, causal pasts have finite volume, $\eta_+=\infty$, and at late times $\varrho$ lies between two powers of conformal time in the following sense: for some $\alpha\in(-1,0]$, $A\ge0$ and $\eta_1>0$ we have $\alpha/\eta\le(\log\varrho)'\le A/\eta$ for almost every $\eta\ge\eta_1$. Here $\eta$ is measured from some fixed instant.\phantomsection\label{ix:U}
\end{description}
A change of the instant is compensated by a slightly smaller $\alpha>-1$, or $\alpha=0$ if it was zero, and by larger $A$ and $\eta_1$. Put $\mathsf p=1+\alpha\in(0,1]$. The condition implies
\begin{equation}\label{eq:U-power}
u^A\varrho(\eta)\le\varrho(u\eta)\le u^{\mathsf p-1}\varrho(\eta)\qquad\text{for }0<u\le1\text{ and }u\eta\ge\eta_1 .
\end{equation}
In particular $\varrho(\eta)\ge c\,\eta^{\mathsf p-1}$ at late times, and $V\to\infty$. If $\varrho$ is nondecreasing at late times, one can take $\alpha=0$ and $\mathsf p=1$. The class contains radiation followed by matter, and $a=t^s$ from $t=0$ for $-1/d<s<1$: up to constants $\eta=t^{1-s}$ and $\varrho=\eta^{s\bar d/(1-s)}$, and $s\bar d/(1-s)>-1$ if and only if $s>-1/d$. Universes that contract slowly are thus included. The class imposes nothing on the earlier scale factor except that causal pasts are finite: the same expansions may be preceded by inflation from an initial time, for example. It is contained in the class (W), which also contains every expansion that is nearly linear at late times and is itself contained in (F) (Lemma~\ref{lem:W-examples}); for (W) Section~\ref{sec:unique} counts the homogeneous births. By Lemma~\ref{lem:F-examples}(1) and its proof $\ell$ is of order $\eta$ at late times. So~\eqref{eq:nofall} holds, and by Proposition~\ref{prop:unbounded} there is no order-invariant measure in this class.

\begin{lemma}\label{lem:F-examples}
\begin{enumerate}
\item The class \textup{(U)} above and all expansions of the class \textup{(R)} are contained in \textup{(F)}. For every $\epsilon>0$ there is $c>0$ with $\mathsf M\ge cV^{1-\epsilon}$ at late times.
\item Let $V\to\infty$. If $H$ is positive and nonincreasing at late times, then \textup{(F1)} holds, and $\mathsf M\to\infty$ if and only if $H\to0$. If moreover $1/H$ is locally Lipschitz with derivative at most $C$, then $h$ is of order $1/H$.
\item The expansion $a=t^s$ belongs to \textup{(F)} for every $s>-1/d$, from $t=0$, with $\mathsf M\ge cV^\kappa$ and $\kappa=\bar d/(sd+1)$. From a time $t_0>1$, the class \textup{(F)} also contains the expansion $a=t(\log t)^p$ for every real $p$ and $a=\exp((\log t)^m)$ for every $m\ge1$. If $H\ge H_0>0$ is nonincreasing at late times, then $\mathsf M$ is bounded at late times.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) In (U) let $\eta\ge2\eta_1$. By~\eqref{eq:U-power} $V(\eta)\ge\int_{\eta/2}^\eta\varrho\ge2^{-A-1}\eta\varrho(\eta)$, and $V(\eta)\le V(\eta_1)+\mathsf p^{-1}\eta\varrho(\eta)\le C\eta\varrho(\eta)$, because $\eta\varrho(\eta)\ge c\,\eta^{\mathsf p}$. So $c\eta\le\ell\le C\eta$. As $\dd\log\ell/\dd v=1-\ell(\log\varrho)'$ and $\abs{(\log\varrho)'}\le\max(A,1)/\eta$, this number is bounded. And $\mathsf M=V\ell^d\ge cV$. For an expansion of the class \textup{(R)} $\dd\log\ell/\dd v$ tends to zero and $\ell\ge v^{-C}$ for large $v$.

(2) As $H$ is bounded at late times and $V\to\infty$, cosmic time tends to infinity. Let $y=Hh>0$. Then $\dd y=h\,\dd H+H(1-dy)\dd t$, where $\dd H\le0$ is a measure, so $y$ remains below the maximum of $1/d$ and of a value that it takes. This is (F1). Let $s<t$ be late times. Since $H\le H(s)$ after $s$,
\[
h(t)\ge\int_s^te^{-dH(s)(t-r)}\dd r ,
\]
whose limit as $t\to\infty$ is $1/(dH(s))$. So $h\to\infty$ if $H\to0$. If $H$ does not tend to zero, it is bounded below, and $h=y/H$ is bounded. If $1/H$ is locally Lipschitz with derivative at most $C$, then $\dot H\ge-CH^2$ almost everywhere, $y$ is locally Lipschitz, and $\dot y\ge H(1-(d+C)y)$. Moreover $1/H$ grows at most linearly, so $\int H\,\dd t=\infty$, and the lower limit of $y$ is at least $1/(d+C)$.

(3) For $a=t^s$ we have $H=s/t$ and $h=t/(sd+1)$, so $Hh$ is constant, and $V=t^{sd+1}/(sd+1)$. Causal pasts have finite volume. Indeed, for $s\ge0$ the metric radius at time $r$ of the past of an event at time $t$ is $r^s\int_r^tu^{-s}\dd u$, and $r^{sd}\bigl(\int_r^tu^{-s}\dd u\bigr)^d\le(t-r)^d$; for $s<0$ the comoving radius is bounded, and $\int_0^tr^{sd}\dd r<\infty$ because $sd>-1$. For $a=t(\log t)^p$, $H\sim1/t$ and $\dot H\sim-1/t^2$. For $a=\exp((\log t)^m)$, $m>1$, $H=m(\log t)^{m-1}/t$ decreases at late times, $(1/H)\dot{}\le1$ for large $t$, and $\log V\sim d(\log t)^m$. The last assertion was proved in~(2).
\end{proof}

De Sitter space, and every universe with a positive cosmological constant whose expansion tends to that of de Sitter space, are thus outside the class; $H$ need not be monotone for this, because $\dot h=1-dHh$, so that $h$ is bounded as soon as $H$ is bounded below by a positive number at late times. By Theorem~\ref{thm:F-none} they have no volume-following birth.

\subsection{At most one volume-following birth at each rate}\label{subsec:one-flat}
Let $S_t=\{V(\eta_x)\le t\}$ be the slab in $X$ or in the sprinkling $X_L$ of the torus of side $L$, as in Section~\ref{subsec:nohorizon}. For random times whose joint law with the sprinkling is invariant under translations let $\delta(t)$ be the mean number of elements of $A_t\triangle S_t$ per unit of comoving volume, divided by $t$. \label{ix:def}We call it the \emph{defect}. By Definition~\ref{def:follow}(1) a homogeneous Gibbs birth of rate one is volume-following if and only if its defect tends to zero.

\label{ix:one}We regard $X_L$ and $X$ as defined together so that they coincide over a cube of side $L$; for two tori we use the smaller cube. Let $\eta[t]$ be the height at which $V=t$. As in the introduction, square brackets mark a height given by an elapsed volume, whereas $\eta(v)$ is the height at the level $v$. From here to the end of the next section, $s$ and $t$ are measured on the scale of the elapsed volume, which is also that of the birth times at rate one; cosmic time $t$, and the exponent $s$, appear only where an expansion is described in cosmic time. For $\eta_-<a<\eta[t]$ let
\[
J_L(a,t)=\int_{\eta_-}^a(L+2(\eta[t]-\eta))^d\varrho(\eta)\dd\eta .
\]
This bounds the mean number of events of height at most $a$ that can influence a region of side $L$ below the height $\eta[t]$. It is finite because pasts are. If $\eta_->-\infty$ we also allow $a=\eta_-$, with $J_L=0$.

\begin{lemma}\label{lem:F-couple}
Let $1\le\Lambda\le L\le L'\le\infty$, $\Lambda<\infty$ and $t\ge1$, and let $T$, $T'$ be random times on $X_L$, $X_{L'}$ that are Gibbs up to time $t$, jointly invariant with the sprinkling, with mean number of births $s\abs B$ over $B$ before time $s$ for $s\le t$. Let $\delta,\delta'$ be their defects at time $t$. Let $\eta_-<a<\eta[t]$, or $a=\eta_-$ if $\eta_->-\infty$, and suppose $\Delta=\eta[t]-a\le\Lambda/8$. For every box $B$, a product of bounded intervals, with sides at most $\Lambda$ there is a coupling of the restrictions of $(X_L,T)$ and $(X_{L'},T')$ to positions in $B$ in which the sprinklings coincide and, for every $s\le t$, the sets of births before $s$ over $B$ differ on average by at most
\[
Cs\abs B\Bigl(\frac\Delta\Lambda+J_\Lambda(a,t)+\delta+\delta'\Bigr)
\]
elements, with $C$ depending on $d$ only.
\end{lemma}
\emph{Idea.} Over a large cube both sprinklings contain the same finite down-set. We compare both births with one uniform labeling of this set by times in $[0,t]$. Each comparison is an inequality between times, and counting births shows that it is almost an equality. A translation chosen at random carries the estimate from the cube to the box $B$.
\begin{proof}
We define $X_L$, $X_{L'}$ and $X$ on one space so that they agree over the cube $\mathbb B$ below and are independent outside it, let $T$ be conditionally independent of the other sprinklings given $X_L$, and $T'$ given $X_{L'}$, and include the three sprinklings in $\mathcal G_t$. Let $\mathbb B$ be the centered cube of side $\Lambda$, and let $\mathsf G$ be the event that no point of height $\eta[t]$ over $\mathbb B$ has in its past an event of height at most $a$ of $X_L$, $X_{L'}$ or $X$. The mean number of such early events is at most $J_\Lambda(a,t)$ in each case, because their positions are within $\eta[t]-\eta$ of a cube of side $\Lambda$, or are projections of such positions. So $\PP(\mathsf G^c)\le3J_\Lambda(a,t)$. On $\mathsf G$ let $Y$ be the set of points of $X$ with $\eta\le\eta[t]$ and $\abs x_\infty\le\Lambda/2-(\eta-a)$ in the past of points of height $\eta[t]$ over $\mathbb B$, and let $Y=\varnothing$ otherwise. The past of a point of $Y$ is the same in $X_L$, $X_{L'}$ and $X$, and stays in $Y$, so $Y$ is a finite down-set of both sprinklings, with the same order. Conditionally on $\mathcal G_t$, both $T|_{Y\cap A_t}$ and the restriction of $u_Y^t$ to $Y\cap A_t$ are stochastically dominated by $u^t_{Y\cap A_t}$: the first by Lemma~\ref{lem:gibbs}, the second by Lemma~\ref{lem:compare}(1). By Strassen's theorem we can realize variables $T\le S$ and $W\le S$ on $Y\cap A_t$, with $S$ of law $u^t_{Y\cap A_t}$ and $W$ of law $u^t_Y$ given $\mathcal G_t$. The couplings may be chosen measurably: after enumerating the points of $Y$ measurably, the couplings of two given laws on a cube that are carried by a closed order relation form a compact set, which depends measurably on the two laws, here the conditional law of $T|_{Y\cap A_t}$ and the law $u^t_{Y\cap A_t}$.

Let $s\le t$. Since $\{S\le s\}\subset\{T\le s\}$, the mean number of points over $\mathbb B$, at any height, for which $T\le s$ but not $S\le s$ is
\[
s\abs{\mathbb B}-\frac st\EE\abs{Y\cap A_t}\le s\abs{\mathbb B}\Bigl(\frac{2d\Delta}\Lambda+4J_\Lambda(a,t)+\delta\Bigr).
\]
Indeed, the events above the height $a$ are independent of $\mathsf G$, and $V(a)\le\Lambda^dV(a)\le J_\Lambda(a,t)\le tJ_\Lambda(a,t)$, so
\[
\EE\abs Y\ge\bigl(1-3J_\Lambda(a,t)\bigr)^+\bigl(t-V(a)\bigr)(\Lambda-2\Delta)^d\ge t\Lambda^d\Bigl(1-\frac{2d\Delta}\Lambda-4J_\Lambda(a,t)\Bigr),
\]
and $\EE\abs{(S_t\setminus A_t)\cap\mathbb B}\le\delta t\abs{\mathbb B}$. In the same way $\{W\le s\}$ and $\{S\le s\}$ differ by at most $s\delta\abs{\mathbb B}$ elements on average. The law of $W$ given the sprinklings does not involve $T$. We do the same for $T'$ and glue the two constructions along the sprinklings and $W$. This proves the bound for $\mathbb B$ in place of $B$.

If $\abs B=0$, there is almost surely no event over $B$. Otherwise we may take $B$ half-open, and the cube $\mathbb B$ contains at least $2^{-d}\Lambda^d/\abs B$ disjoint translates of $B$. Choose one of them uniformly, independently of everything else, and look at it only. By invariance the marginal laws are those over $B$, and the mean error is divided by the number of translates.
\end{proof}

In particular a volume-following birth is characterized by its rate and by the fact that it follows the volume.

\begin{proposition}[At most one volume-following birth]\label{prop:one-flat}
Let $\varrho>0$ be locally integrable, $V\to\infty$, and let causal pasts have finite volume. For every $c>0$ there is at most one law of a volume-following homogeneous Gibbs birth of $X$ of rate $c$.
\end{proposition}
\begin{proof}
We may take $c=1$. Let $T$ and $T'$ be two such births. By Theorem~\ref{thm:rate} their mean numbers of births over $B$ before $s$ are $s\abs B$, and Lemma~\ref{lem:F-couple} applies with $L=L'=\infty$. Fix $t$ and $\theta\in(0,\frac18)$, and let $a=\eta[t]-\theta\Lambda$, or $a=\eta_-$ if this is larger. With $u=\eta[t]-\eta$ and $\varrho=0$ below $\eta_-$,
\begin{equation}\label{eq:J-zero}
J_\Lambda(a,t)\le(2+\theta^{-1})^d\int_{u>\theta\Lambda}u^d\varrho(\eta[t]-u)\dd u\longrightarrow0\qquad(\Lambda\to\infty),
\end{equation}
because the past of a point of height $\eta[t]$ has finite volume. So if $\Lambda\to\infty$, then $\theta\to0$, then $t\to\infty$, the bound of the lemma tends to zero. So for every box $B$ and all $s_1,\dots,s_k$ the sprinkling over $B$ and the sets of births over $B$ before these times have the same joint law for $T$ and $T'$, and $(X,T)$ and $(X,T')$ have the same law.
\end{proof}

\Needspace*{13\baselineskip}
\subsection{No volume-following birth when light reaches too few events}\label{subsec:bounded-cell}
For $t,w>0$ let $\lambda=\lambda(t,w)=\eta[t+8w]-\eta[t]$, the comoving distance that light travels while the elapsed volume grows from $t$ to $t+8w$.

\begin{theorem}[A necessary condition for following the volume]\label{thm:F-none}
Let $\varrho>0$ be locally integrable, $V\to\infty$, and let causal pasts have finite volume. There are $c_d,C_d>0$ such that every homogeneous Gibbs birth of $X$, with defect $\delta$, satisfies for all $t,w>0$
\[
\max_{s\in\{t,\,t+2w,\,t+4w\}}s\,\delta(s)\ \ge\ c_d\,w\,e^{-C_d\,w\lambda(t,w)^d} .
\]
So if there is a volume-following birth, then
\begin{equation}\label{eq:every-width}
t\,\bigl(\eta[(1+\alpha)t]-\eta[t]\bigr)^d\longrightarrow\infty\qquad(t\to\infty)\qquad\text{for every }\alpha>0 .
\end{equation}
If moreover $\varrho$ is locally Lipschitz and \textup{(F1)} holds at late times, this means $\mathsf M\to\infty$.
\end{theorem}

In words: however thin a slab of relative thickness $\alpha$ is, the mean number of events that light can reach within it must tend to infinity. In particular no homogeneous Gibbs birth is volume-following if $V\le Ca^d$ at late times, without any condition of regularity: then $\varrho\ge(V/C)^{\bar d/d}$, so $\eta[(1+\alpha)t]-\eta[t]=\int_t^{(1+\alpha)t}\dd V/\varrho\le C'\alpha t^{-1/d}$. This is the case in de Sitter space from an initial time and in the standard cosmological model with a positive cosmological constant. More generally, by Lemma~\ref{lem:F-examples}(2), this is so if $H>0$ is nonincreasing and does not tend to zero.

\emph{Idea.} Suppose that the defect is small at the three times, and look at the events of the thin layer $\{t\le V<t+w\}$. Few of them can wait: almost all have a successor that is born before the time $t+4w$. But if light reaches few events while the volume grows from $t$ to $t+8w$, a fixed proportion of them have no successor below the level $V=t+8w$. Their early successors then lie above this level and are exceptions. A low exception serves few events of the layer, and a high one forces many events between the levels $t+4w$ and $t+8w$ to be exceptions too. In both cases there are more exceptions than the defect allows.

\begin{proof}
Numbers of events are per unit of comoving volume. Put $V_x=V(\eta_x)$, $\mathsf D=\{x:t\le V_x<t+w\}$, let $b_x$ be the infimum of the times of the successors of $x$, $\mathsf m=\max(1,w\lambda^d)$, and let $\epsilon w$ be the maximum on the left side of the inequality. So $A_s\triangle S_s$ has on average at most $\epsilon w$ elements for each of the three times $s$. We may suppose $\epsilon\le1$.

\emph{Few events of $\mathsf D$ can wait.} Given the other times, $T_x$ is uniform on an interval $[a_x,b_x]$. If $b_x\ge t+4w$, at least half of this interval lies outside $[t,t+2w]$, wherever it begins. So with conditional probability at least $\frac12$ either $T_x<t$, and $x\in A_t\setminus S_t$ up to a null set, or $T_x>t+2w$, and $x\in S_{t+2w}\setminus A_{t+2w}$. Hence the mean number of $x\in\mathsf D$ with $b_x\ge t+4w$ is at most $4\epsilon w$.

\emph{Many events of $\mathsf D$ have no early successor in volume.} The future of $x\in\mathsf D$ below the level $t+8w$ has volume at most $\omega_d\lambda^d\cdot8w\le8\omega_d\mathsf m$, where $\omega_d$ is the volume of the unit ball. By the Mecke formula, the mean number of $x\in\mathsf D$ without a successor $y$ with $V_y<t+8w$ is at least $p_0w$, $p_0=e^{-8\omega_d\mathsf m}$.

Let $\mathsf D'$ be the set of those that satisfy moreover $b_x<t+4w$. It has mean number at least $(p_0-4\epsilon)w$. Each $x\in\mathsf D'$ has a successor $z$ with $T_z<t+4w$ and $V_z\ge t+8w$. So $z$ belongs to $Z=A_{t+4w}\setminus S_{t+4w}$, whose mean number is at most $\epsilon w$. The set $Z$ thus contains an event above every element of $\mathsf D'$. We show that $Z$ would have to be much larger.

\emph{Cubes.} Let $K\ge\mathsf m$, $\rho=(K/w)^{1/d}$, so that $\lambda\le\rho$. Divide $\R^d$ into cubes of side $\rho$, shifted by a uniform random vector that is independent of everything else. Let $\pi(\cdot)$ denote the probability that the cube that contains the origin has a given property. For $z\in Z$ with $V_z\ge t+8w$ let $r_z=\eta_z-\eta[t+8w]\ge0$. An element $x\in\mathsf D$ below $z$ satisfies $\abs{x_x-x_z}\le\eta_z-\eta_x\le r_z+\rho$.

\emph{Near events.} If $r_z<8\sqrt d\,\rho$, then the cube of $x$ is one of at most $C_d$ cubes around that of $z$. So the set $\mathcal Q_1$ of cubes that contain an element of $\mathsf D$ below such a $z$ satisfies $\pi(\mathcal Q_1)\le C_d\rho^d\cdot\epsilon w=C_dK\epsilon$.

\emph{Far events.} Let $r_z\ge8\sqrt d\,\rho$. An event $y$ with $t+4w<V_y<t+8w$ and $\abs{x_y-x_z}\le r_z$ is below $z$, because $\eta_z-\eta_y>r_z$. So it is born before $z$, and $y\in Z$. Let $\mathcal Q$ be the set of cubes contained in one of the balls $B(x_z,r_z)$ with such a $z$. A cube of $\mathcal Q$ contains an element of $Z$ or no event of level in $(t+4w,t+8w)$, so
\[
\pi(\mathcal Q)\le K\epsilon+e^{-4K}.
\]
Let $x\in\mathsf D$ be below $z$ and let $u$ be any point of the cube of $x$. Then $\abs{u-x_z}\le r_z+(1+\sqrt d)\rho\le2r_z$, so the ball $B(u,3r_z)$ contains $B(x_z,r_z)$, and the cubes of $\mathcal Q$ contained in the latter cover $B(x_z,r_z/2)$. So the maximal function of the indicator of the union $\mathsf U$ of $\mathcal Q$ is at least $6^{-d}$ at every point of the cube of $x$. The set $\mathsf U$ is stationary. The Hardy--Littlewood maximal inequality, applied to $\mathsf U\cap[-n'-R,n'+R]^d$ for the maximal function over balls of radius at most $R$, gives a bound for the volume of the set where this function is at least $6^{-d}$. Take expectations, divide by the volume of the cube, use stationarity, and let $n'\to\infty$ and then $R\to\infty$: the probability that the maximal function is at least $6^{-d}$ at the origin is at most $C_d\,\pi(\mathcal Q)$. So the set $\mathcal Q_2$ of cubes that contain an element of $\mathsf D$ below such a $z$ has $\pi(\mathcal Q_2)\le C_d(K\epsilon+e^{-4K})$.

\emph{Conclusion.} The number $n$ of elements of $\mathsf D$ in the cube of the origin is a Poisson variable of mean $K\ge1$, so $\EE n^2\le2K^2$. By the Cauchy--Schwarz inequality the mean number of elements of $\mathsf D'$, per unit volume, is at most
\[
\rho^{-d}\,\EE\bigl[n\,\mathbf 1_{\mathcal Q_1\cup\mathcal Q_2}\bigr]\le\frac wK\cdot\sqrt2K\,\pi(\mathcal Q_1\cup\mathcal Q_2)^{1/2}\le C_d\,w\,(K\epsilon+e^{-4K})^{1/2}.
\]
Hence $p_0\le4\epsilon+C_d(K\epsilon+e^{-4K})^{1/2}\le C_d'(K\epsilon)^{1/2}+C_de^{-2K}$. Choose $K=C_d''\mathsf m$ with $C_d''$ so large that the last term is at most $p_0/2$. Then $\epsilon\ge c\,p_0^2/\mathsf m$, which proves the inequality. For~\eqref{eq:every-width} take $w=\alpha t/8$. If a birth of rate $c$ is volume-following, multiply its times by $c$: this gives a homogeneous Gibbs birth whose defect tends to zero. For it the left side of the inequality is $o(t)$, so $w\lambda^d\to\infty$. If $\varrho$ is locally Lipschitz and (F1) holds, integration of (F1) shows that $\lambda(t,\alpha t/8)$ is of order $\ell_t$ for fixed $\alpha$, and $t\lambda(t,\alpha t/8)^d$ of order $\mathsf M_t$.
\end{proof}

Without (F1) the width of the slab matters: the condition in~\eqref{eq:every-width} for one value of $\alpha$ does not imply it for the others. In particular the last unit of $v=\log V$, which we used in Section~\ref{subsec:classF} to define a causal cell, does not decide.

\begin{proposition}\label{prop:one-width}
There is an expansion with $\varrho$ positive and locally Lipschitz, $V\to\infty$ and causal pasts of finite volume, for which the mean number of events in the past of an event, restricted to the last unit of $v$, tends to infinity with $v$, although no homogeneous Gibbs birth is volume-following.
\end{proposition}
\begin{proof}
Let $g:\R\to[0,1]$ be smooth and of period one, with $g=0$ on $[0,\frac14]$ and $g=1$ on $[\frac12,\frac34]$. Let
\[
\ell(v)=g(v)\,e^{-v/(2d)}+(1-g(v))\,e^{-v/d}\quad(v\ge1),\qquad\ell(v)=e^v\quad(v\le0),
\]
with a positive Lipschitz interpolation on $[0,1]$. Put $V=e^v$, $\dd\eta=\ell\dd v$ and $\varrho=e^v/\ell$. For $v\le0$ we have $\varrho=1$ and may take $\eta=e^v$, so the expansion begins at $\eta_-=0$ as a static one, and causal pasts have finite volume. Moreover $V\to\infty$. (There is a horizon, since $\int^\infty\ell\dd v<\infty$. Cosmic time is unbounded, because $\dd t=(e^v/\ell)^{1/\bar d}\ell\dd v$ and $\ell^d\ge e^{-v}$ for $v\ge1$.)

\emph{The cell is large.} Let $v\ge2$ and $v-1\le v'\le v-\frac78$. The interval $[v',v]$ has length between $\frac78$ and $1$, so it misses at most $\frac18$ of a period, and $g=1$ on a subset of it of length at least $\frac18$. There $\ell\ge e^{-v/(2d)}$, and light travels at least the distance $\frac18e^{-v/(2d)}$ between the levels $v'$ and $v$. So the past of an event of level $v$, restricted to the last unit of $v$, has volume at least
\[
\omega_d\int_{v-1}^{v-7/8}\Bigl(\tfrac18e^{-v/(2d)}\Bigr)^de^{v'}\dd v'\ \ge\ c_d\,e^{v/2}.
\]

\emph{No birth follows the volume.} For $n\in\N$ let $t=e^n$ and $t+8w=e^{n+1/4}$. Between these levels $\ell=e^{-v/d}$, so $\lambda(t,w)\le\frac14e^{-n/d}$ and $w\lambda(t,w)^d\le1$. By Theorem~\ref{thm:F-none}, for every homogeneous Gibbs birth there is $s\in[e^n,e^{n+1/4}]$ with $s\,\delta(s)\ge cw$, and $w/s$ is bounded below. So $\delta(s)$ does not tend to zero. This applies to every homogeneous Gibbs birth, also after a change of the unit of time, so none is volume-following.
\end{proof}
In this example $\mathsf M=1$ on the intervals $[n,n+\frac14]$, so $\mathsf M$ itself does not tend to infinity.

Theorem~\ref{thm:criterion} below shows that~\eqref{eq:every-width} is not only necessary but also sufficient for a volume-following birth, without any condition of regularity. A volume-following birth, if there is one, is in all cases the only volume-following birth of its rate, by Proposition~\ref{prop:one-flat}.

\subsection{The exact condition for a volume-following birth}\label{subsec:which-flat}
Recall the height $\eta[t]$ at which $V=t$, the slab $S_t$ and the defect $\delta(t)$ from Section~\ref{subsec:one-flat}. For $\alpha,t>0$ let
\[
\Delta_\alpha(t)=\eta[(1+\alpha)t]-\eta[t],
\]
the comoving distance that light travels while the elapsed volume grows from $t$ to $(1+\alpha)t$.
\begin{theorem}[Exact condition for a volume-following birth]\label{thm:criterion}
Let $\varrho>0$ be locally integrable, $V\to\infty$, and let causal pasts have finite volume.
\begin{enumerate}
\item There is a volume-following homogeneous Gibbs birth of $X$ if and only if
\begin{equation}\label{eq:criterion}
t\,\Delta_\alpha(t)^d\longrightarrow\infty\qquad(t\to\infty)\qquad\text{for every }\alpha>0 .
\end{equation}
For each rate it is then unique among volume-following births.
\item Suppose that~\eqref{eq:criterion} holds, and let $T$ be the volume-following birth of rate one. Its defect satisfies, for all $t>0$, with a constant $C$ that depends on $d$ only,
\begin{equation}\label{eq:defect-bound}
\delta(t)\le\inf_{0<\alpha\le1}\bigl[2\alpha+C\,g\bigl(t\,\Delta_\alpha(t)^d\bigr)\bigr].
\end{equation}
\item Suppose that~\eqref{eq:criterion} holds. As $L\to\infty$ and $\Theta\to\infty$, in any manner, the uniform times $u^\Theta_{S_\Theta}$ on the slab $S_\Theta\subset X_L$ converge to $T$: for every bounded box $B$ and all $s_1,\dots,s_k$ the joint law of the sprinkling over $B$ and of the sets of births over $B$ before $s_1,\dots,s_k$ converges in total variation.
\end{enumerate}
\end{theorem}

In words: a volume-following birth exists if and only if light reaches, during every fixed proportional growth of the elapsed volume, a mean number of events that tends to infinity. No regularity is assumed. If $\mathsf M=V\ell^d\to\infty$, then~\eqref{eq:criterion} holds, because with $M_*=\inf_{V\ge t}\mathsf M$
\begin{equation}\label{eq:M-implies}
\Delta_\alpha(t)=\int_{\log t}^{\log(1+\alpha)t}\ell\dd v\ge M_*^{1/d}\int_{\log t}^{\log(1+\alpha)t}e^{-v/d}\dd v\ge c_{\alpha,d}\,(M_*/t)^{1/d} .
\end{equation}
If moreover $\varrho$ is locally Lipschitz and \textup{(F1)} holds at late times, the two conditions are equivalent (Theorem~\ref{thm:F-none}), and with $\alpha=\mathsf M_t^{-1/(d+4)}$ in~\eqref{eq:defect-bound} we find
\begin{equation}\label{eq:defect-M}
\delta(t)\le C\,\mathsf M_t^{-1/(d+4)}\log^{3/4}(2+\mathsf M_t)\qquad\text{at late times,}
\end{equation}
where $C$ depends on $d$ and $C_0$. The local Lipschitz condition cannot be omitted here: if $\log\ell$ has jumps, a bound on its derivative almost everywhere says nothing about its growth. For example $a=\exp(t^p)$ with $0<p<1$, and $a=\exp(t/\log t)$ from an initial time $t_0>1$, have a volume-following birth, and it is the only volume-following one of its rate; de Sitter space from an initial time, which is the case $p=1$, has none.

This theorem contains Theorem~\ref{thm:tori}(1). Necessity of~\eqref{eq:criterion} is Theorem~\ref{thm:F-none}, and uniqueness is Proposition~\ref{prop:one-flat}. Theorem~\ref{thm:tori}(3) follows: if $V\le Ca^d$ for $V\ge t$, then $\varrho=a^{\bar d}\ge(V/C)^{1+1/d}$ and $\Delta_\alpha(t)=\int_t^{(1+\alpha)t}\dd V/\varrho\le C'\alpha\,t^{-1/d}$. The next proposition contains the main estimate.

\begin{proposition}\label{prop:uniform-flat}
Let $\varrho>0$ be locally integrable, $V\to\infty$, and let causal pasts have finite volume. Let $L>0$ and $0<s\le \Theta$, and let $\delta_{L,\Theta}(s)$ be the defect at time $s$ of the times $u^\Theta_{S_\Theta}$ on $X_L$. Then
\[
\delta_{L,\Theta}(s)\le\inf_{0<\alpha\le1}\bigl[2\alpha+C\,g\bigl(s\min(L,\Delta_\alpha(s))^d\bigr)\bigr],
\]
where $C$ depends on $d$ only.
\end{proposition}
\begin{proof}
Let $0<\alpha\le1$ and $\Delta=\Delta_\alpha(s)$. Divide the torus into equal cubes of side $w=L/k$, where $k$ is the least integer with $\sqrt d\,w\le\min(L,\Delta)$. Then $w\ge c_d\min(L,\Delta)$. Put $K=sw^d$. Let $B$ be one of the cubes, $N=\abs{A_s\cap B}$, $P=\abs{S_s\cap B}$, and let $\sigma$ be the number of points over $B$ with $s<V\le(1+\alpha)s$. We claim that
\begin{equation}\label{eq:two-cases}
\abs{(A_s\triangle S_s)\cap B}\le\abs{N-P}+2\sigma .
\end{equation}
Suppose first that some $z\in A_s$ over $B$ has $V_z>(1+\alpha)s$. A point $y$ of $S_s$ over $B$ satisfies $\abs{x_y-x_z}\le\sqrt d\,w\le\Delta\leq\eta_z-\eta_y$, so $y\prec z$, and $y$ is born before $z$. Hence $S_s\cap B\subset A_s$, and the left side of~\eqref{eq:two-cases} is $N-P$. If there is no such $z$, the set $(A_s\setminus S_s)\cap B$ has at most $\sigma$ elements, and the left side is twice this number plus $P-N$.

The mean of $\sigma$ is at most $\alpha K$. The number $P$ is a Poisson variable of mean $K$, so $\EE\abs{P-K}\le\min(2K,K^{1/2})\le CK\,g(K)$. Translations by multiples of $w$ preserve the order and the law of the sprinkling and permute the cubes. So Theorem~\ref{thm:concentration} applies to $S_\Theta\subset X_L$ with $m=\Theta L^d$ and $(L/w)^d$ parts, and $ms/(\Theta(L/w)^d)=K$. With the trivial bound $\EE\abs{N-K}\le2K$ it gives $\EE\abs{N-K}\le CK\,g(K)$. So the left side of~\eqref{eq:two-cases} has mean at most $K\,[2\alpha+C\,g(K)]$. Divide by $K$, use the invariance under all translations, and recall that $K\ge c_d\,s\min(L,\Delta)^d$.
\end{proof}

The errors made between the levels $s$ and $\Theta$ are not summed: they do not appear. This is what makes the exact criterion possible.

To obtain a birth as a limit we have to check Condition~(3) of Lemma~\ref{lem:gibbs-limit}: high successors are born late. Without a horizon this is Lemma~\ref{lem:late}. If~\eqref{eq:criterion} holds, it is easy when there is a horizon. Let $T^{L,\Theta}$ be the times $u^\Theta_{S_\Theta}$ on $S_\Theta\subset X_L$, with $T^{L,\Theta}=\infty$ outside $S_\Theta$, and let $s\le t\le \Theta$. The set $A_t\setminus S_t$ is an up-set of $A_t$, and given $A_t$ the times in $A_t$ have the law $u^t_{A_t}$. By the identity in Lemma~\ref{lem:compare}(1) the mean number of its elements born before $s$ is at most $\frac st\abs{A_t\setminus S_t}$. So, by invariance under translations and since $A_t\setminus S_t\subset A_t\triangle S_t$, for every box $B$
\begin{equation}\label{eq:late-horizon}
\EE\,\abs{\{x\text{ over }B:\ T^{L,\Theta}_x\le s,\ V(\eta_x)>t\}}\le s\abs B\,\delta_{L,\Theta}(t).
\end{equation}
\subsection{The volume-following birth as a limit from finite tori}\label{subsec:crit-proof}
Suppose that~\eqref{eq:criterion} holds, and put
\[
\bar\delta(t)=\sup_{s\ge t}\ \sup_{\Theta\ge s,\,L\ge1}\delta_{L,\Theta}(s).
\]
\begin{sloppypar}By Proposition~\ref{prop:uniform-flat}, $\limsup_{t\to\infty}\bar\delta(t)\le2\alpha$ for every $\alpha\in(0,1]$, because $s\min(L,\Delta_\alpha(s))^d\ge\min(s,s\Delta_\alpha(s)^d)$ for $L\ge1$. So $\bar\delta(t)\to0$.\end{sloppypar}

\emph{A limit.} Let $L_i\to\infty$ and $\Theta_i\to\infty$. We apply Proposition~\ref{prop:construct} to $T^{(i)}=T^{L_i,\Theta_i}$, with $Q_i=S_{\Theta_i}$. Let $T$ be a limit. Its joint law with $X$ is invariant under translations. Condition~(3) of Lemma~\ref{lem:gibbs-limit} is Lemma~\ref{lem:late} if $\eta_+=\infty$. With a horizon the successors of the events of a window lie over a bounded box $B$, and by~\eqref{eq:late-horizon} the probability that one of them of height at least $\eta[t]$ is born before $s$ is at most $s\abs B\,\bar\delta(t)$, which tends to zero as $t\to\infty$, that is, as $\eta[t]\to\eta_+$.

\emph{The defect.} Let $t>0$. As no time of $T$ equals $t$, the number of elements of $A_t\triangle S_t$ in a window is a continuous function of the times at almost every value of $T$. By Fatou's lemma the defect $\delta$ of $T$ satisfies $\delta(t)\le\liminf_i\delta_{L_i,\Theta_i}(t)$. By Proposition~\ref{prop:uniform-flat} it satisfies~\eqref{eq:defect-bound}. In particular $\delta(t)\to0$.

\emph{Every event is born.} This follows from $\delta(t)\to0$ alone, for invariant random times that are nondecreasing along the order. Let $\eta_*<\eta_+$. If $\eta_+<\infty$ let $r=\frac12(\eta_+-\eta_*)$, otherwise let $r=1$. Let $Q$ be a cube of diameter at most $r$, and let $p$ be the probability that some event over $Q$ of height at most $\eta_*$ has $T=\infty$. If there is one, no event over $Q$ of height at least $\eta_*+r$ is born. As $\abs{S_t\cap Q}/t\to\abs Q$ in $L^1$, the mean number of elements of $S_t\setminus A_t$ over $Q$ is at least $(p-o(1))\,t\abs Q$. Since $\delta(t)\to0$, $p=0$.

So $T$ is a homogeneous Gibbs birth. The number of elements of $S_t$ over the unit cube $\mathsf C$ is a Poisson variable of mean $t$, so $\EE\abs{N_t(\mathsf C)/t-1}\le\delta(t)+t^{-1/2}\to0$, and $T$ has rate one by Lemma~\ref{lem:rate-one}. This proves existence in~(1), and~(2).

\emph{Convergence.} Let now $L$ and $\Theta$ be arbitrary. By Theorem~\ref{thm:rate} the mean number of births of $T$ over $B$ before $s$ is $s\abs B$. So Lemma~\ref{lem:F-couple} applies to $T^{L,\Theta}$ and $T$ for $1\le t\le \Theta$, with $\Lambda=L$. Fix $B$ and $s_1,\dots,s_k$, and let $\mathrm{dist}(L,\Theta)$ be the distance in total variation between the laws in~(3) for $T^{L,\Theta}$ and for $T$. By that lemma and Markov's inequality,
\begin{equation}\label{eq:dist-new}
\mathrm{dist}(L,\Theta)\le C\abs B\sum_js_j\Bigl(\frac{\eta[t]-a}L+J_L(a,t)+\sup_{s\ge t}\bigl(\delta_{L,\Theta}(s)\mathbf 1_{s\le \Theta}+\delta(s)\bigr)\Bigr)
\end{equation}
if $\Theta\ge\max(t,s_1,\dots,s_k)$, $t\ge1$, $\eta[t]-a\le L/8$ and $L\ge1$ is at least the sides of $B$. For $s_j\le t$ this is the lemma. If $s_j>t$, both sets of births before $s_j$ are compared in the same coupling with the slab $S_{s_j}$ over $B$, and they differ on average by at most $s_j\abs B(\delta_{L,\Theta}(s_j)+\delta(s_j))$ elements. Given $t$ and $\theta\in(0,\frac18)$ take $a=\eta[t]-\theta L$, or $a=\eta_-$ if this is larger. Let $L,\Theta\to\infty$; then $J_L(a,t)\to0$ by~\eqref{eq:J-zero}. Then let $\theta\to0$ and $t\to\infty$: $\mathrm{dist}(L,\Theta)\to0$. This is~(3).\qed

\subsection{Given the sprinkling, the volume-following birth is extremal}
For a locally finite order $P$ with finite pasts and no maximal element, a \emph{Gibbs state} is a law of times on $P$ with the property in the definition of a Gibbs birth, for this fixed order. Gibbs states form a convex set. A Gibbs state is extremal if and only if it is trivial on the tail $\sigma$-algebra $\bigcap_F\sigma(T_y,\,y\notin F)$, where $F$ runs over the finite sets. This is the usual criterion~\cite[Theorem~2.29]{LeNy}; as our kernels are not defined for all configurations, here is the argument. If $E$ is a tail event with $0<\mu(E)<1$, then $\mu(\,\cdot\mid E)$ and $\mu(\,\cdot\mid E^c)$ are Gibbs states. Conversely let $\mu=\frac12(\nu_1+\nu_2)$ with Gibbs states $\nu_i$. For each finite $F$ the measures $\nu_1$ and $\mu$ have the same conditional law given the times outside $F$, so $\dd\nu_1/\dd\mu$ has a version $f_F$ that is a function of these times. The upper limit of $f_F$ along finite sets $F_1\subset F_2\subset\cdots$ that exhaust $P$ is a version that is measurable with respect to the tail, and it is constant if the tail is trivial. If $T$ is a Gibbs birth of $X$, then for almost every $X$ the conditional law of $T$ given $X$ is a Gibbs state on $X$, because the definition involves countably many conditions.

\begin{theorem}[Extremality]\label{thm:F-pure}
Let $\varrho>0$ be locally integrable, $V\to\infty$, with finite causal pasts, and let $T$ be a volume-following homogeneous Gibbs birth of $X$. For almost every $X$ the conditional law of $T$ given $X$ is an extremal Gibbs state.
\end{theorem}

So the only randomness left, once the sprinkling is known, is local: no hidden variable is attached to a volume-following birth. Homogeneity and uniqueness alone do not give this. They say that the joint law of $X$ and $T$ is not a mixture of homogeneous ones, whereas the statement excludes any decomposition for the given $X$, homogeneous or not. For births one at a time the corresponding fact is that limits of uniform linear extensions of finite orders are extremal~\cite[Theorems~1.2 and~1.3]{VignaliE}. It concerns the first ranks, and Theorem~\ref{thm:F-pure} does not follow from it directly.

\emph{Idea.} Given what happens outside a finite set, the coupling of Lemma~\ref{lem:F-couple} replaces the births over most of many disjoint boxes by uniform times on a set that depends on the sprinkling only. So the conditional mean of a local quantity, given the tail, is up to a small error a function of $X$.

\begin{proof}
By a change of the unit of time we may assume that $T$ has rate one. Enumerate $X$ measurably, let $F_n$ be the set of the first $n$ events, and
\[
\mathcal T=\bigcap_n\sigma\bigl(X,\ T_y,\ y\notin F_n\bigr).
\]
Let $B$ be a box of positive volume, $s_1,\dots,s_k>0$, and let $f$ be a function with values in $[0,1]$ of the sprinkling over $B$ and of the sets $E_{s_j}(B)$, $j\le k$. We first show that
\begin{equation}\label{eq:tail-X}
\EE[f\mid\mathcal T]=\EE[f\mid X]\qquad\text{almost surely.}
\end{equation}

\emph{A comparison given the outside.} Let $\epsilon>0$. We return to the proof of Lemma~\ref{lem:F-couple}, for $T$ alone and $L=\infty$. There, for given $t$, $\Lambda$ and $a$, a finite down-set $Y$ of $X$ is defined, which is a function of $X$. Let $\mathcal H$ be generated by $X$, $A_t$ and the times outside the finite set $Y\cap A_t$. As $Y$ is finite and determined by $X$, $\mathcal T\subset\mathcal H$ up to null sets. The proof of Lemma~\ref{lem:gibbs} conditions on all times outside $Y\cap A_t$, so it shows that $T|_{Y\cap A_t}\preceq_{\mathrm{st}}u^t_{Y\cap A_t}$ conditionally on $\mathcal H$. The coupling of $T$ with a variable $W$ whose conditional law is $u_Y^t$ can therefore be made conditionally on $\mathcal H$, and its mean error is the same. Let $\mathbb B$ be the cube of side $\Lambda$ in that proof and let $B_1,\dots,B_n$ be disjoint translates of $B$ in $\mathbb B$, with $n\abs B\ge2^{-d}\abs{\mathbb B}$. Let $f_i$ be the function $f$ transported to $B_i$, and let $g_i$ be its mean when the times are $W$, of law $u_Y^t$. This $g_i$ is a function of $X$. The function $f_i$ takes the same value for $T$ and $W$ unless for some $j$ the sets of births before $s_j$ over $B_i$ differ. Hence
\[
\frac1n\sum_{i=1}^n\EE\bigl|\EE[f_i\mid\mathcal H]-g_i\bigr|\le C\abs B\sum_js_j\Bigl(\frac{\eta[t]-a}\Lambda+J_\Lambda(a,t)+\delta(t)\Bigr)
\]
if $t\ge\max_js_j$. As in the proof of Proposition~\ref{prop:one-flat}, the right side is less than $\epsilon$ for suitable $t$, $a$ and $\Lambda$. So $\EE\abs{\EE[f_i\mid\mathcal H]-g_i}<\epsilon$ for some $i$. As $g_i$ is a function of $X$, and $\sigma(X)\subset\mathcal T\subset\mathcal H$, taking conditional expectations given $\mathcal T$ we get $\EE\abs{\EE[f_i\mid\mathcal T]-g_i}<\epsilon$.

\emph{Back to $B$.} Translate space by the vector that carries $B_i$ to $B$. The law of $(X,T)$ is invariant. The $\sigma$-algebra $\mathcal T$ does not depend, up to null sets, on the enumeration, because each finite set that is determined by $X$ is contained in some $F_n$ outside an event of $\sigma(X)$ of small probability; so it is carried to itself. We obtain a function $g$ of $X$ with $\EE\abs{\EE[f\mid\mathcal T]-g}<\epsilon$. Let $\epsilon\to0$: $\EE[f\mid\mathcal T]$ is a limit in $L^1$ of functions of $X$, hence a function of $X$. This is~\eqref{eq:tail-X}.

\emph{For almost every $X$.} Let $\mu_X$ be a regular conditional law of $T$ given $X$. For almost every $X$ and every $n$, $\EE[f\mid X,T_y,y\notin F_n]$ is, under $\mu_X$, a version of the conditional expectation of $f$ given the times outside $F_n$. As $n\to\infty$ it converges almost surely, by the theorem on reverse martingales: under $\PP$, to $\EE[f\mid\mathcal T]=\int f\,\dd\mu_X$, and under $\mu_X$ to the conditional expectation of $f$ given the tail. So the latter is constant $\mu_X$-almost surely, for almost every $X$. Apply this to the countably many functions $f$ that are finite products of indicators of events $\{$the $m$-th event over $B$ is born before $s\}$, for cubes $B$ centered at $0$ with integer sides, rational $s$, and an enumeration of the events over $B$ that is a measurable function of the sprinkling over $B$. For almost every $X$ this class is stable under products, since the same event over $B$ has some index over each larger cube and we may use one cube for each product, and it generates the $\sigma$-algebra of the times. So its span is dense in $L^1(\mu_X)$, and for almost every $X$ the tail is trivial under $\mu_X$.
\end{proof}

The next section obtains births that follow the volume as limits of births of finite universes.

\section{From large finite universes to infinite space}\label{subsec:tori-limit}
How does the birth of a finite universe that grows forever look locally, if the universe is very large? We now prove Theorem~\ref{thm:tori}(2), which says that it looks like the volume-following birth of infinite space.

\subsection{Volume-following births of large tori converge, with an error bound}
 The next lemma makes the estimate of Proposition~\ref{prop:uniform-flat} explicit when (F1) holds at late times and $\mathsf M\to\infty$. It is uniform in $\Theta\ge s$ and in all tori of side $L\ge s^{-1/(2d)}$, for all large $s$.

\begin{lemma}\label{lem:F-defect}
Suppose that $\varrho>0$ is locally Lipschitz, that \textup{(F1)} holds at late times, that $\mathsf M\to\infty$ and that causal pasts have finite volume. Let $0<c<1/(8C_\ast)$. There are $C$ and $t_0\ge1$ such that $\delta_{L,\Theta}(s)\le C\,\mathsf M_s^{-c}$ for all $s\ge t_0$, $\Theta\ge s$ and $L\ge s^{-1/(2d)}$.
\end{lemma}
\begin{proof}
Let $0<\alpha\le1$. By (F1) $\ell\ge2^{-C_0}\ell_s$ between the levels $s$ and $2s$, so $\Delta_\alpha(s)\ge c_1\alpha\ell_s$ and $s\Delta_\alpha(s)^d\ge c_1^d\alpha^d\mathsf M_s$. By~\eqref{eq:F-growth} $sL^d\ge s^{1/2}\ge c_2\mathsf M_s^{1/(2C_\ast)}$. As $g$ is nonincreasing, Proposition~\ref{prop:uniform-flat} with $\alpha=\mathsf M_s^{-1/(d+4)}$ gives
\[
\delta_{L,\Theta}(s)\le2\mathsf M_s^{-1/(d+4)}+C\,g\bigl(\mathsf M_s^{4/(d+4)}\bigr)+C\,g\bigl(\mathsf M_s^{1/(2C_\ast)}\bigr).
\]
Up to powers of logarithms the three terms are at most $\mathsf M_s^{-1/(d+4)}$, $\mathsf M_s^{-1/(d+4)}$ and $\mathsf M_s^{-1/(8C_\ast)}$, and $8C_\ast\ge8(d+1)>d+4$.
\end{proof}

For orders in which the number of elements incomparable to a given one is bounded, the next statement, apart from the equivariance, follows from~\cite[Theorem~8.1]{BLfixed} and its proof. In the class (F) this number need not be uniformly bounded.

\begin{proposition}\label{prop:torus-birth}
Let the expansion belong to the class \textup{(F)} and let $L>0$ be fixed. Almost surely the uniform linear extensions of $S_t\subset X_L$ converge as $t\to\infty$, in total variation on initial segments, to a faithful order-invariant measure $m_L$, equivariant under translations of the torus.
\end{proposition}
\begin{proof}
Let $t\le t'$. Under $u^{t'}_{S_{t'}}$ the order of $A_t$ is a uniform linear extension of $A_t$, and $\abs{A_t}$ and $\abs{S_t}$ are Poisson variables of mean $tL^d$. By Lemma~\ref{lem:compare}(3) the laws of the first $k$ births for $S_{t'}$ and $S_t$ are, for large $t$, at mean distance at most
\begin{equation}\label{eq:torus-cauchy}
C_{k,L}\,\delta_{L,t'}(t)+Ce^{-ct}\le C_{k,L}\,\mathsf M_t^{-c}+Ce^{-ct}\qquad\text{for all }t'\ge t,
\end{equation}
where the constants in the exponential terms depend on $L$. So these laws converge in mean as $t'\to\infty$, and the limit $m_L$ satisfies the same bound in place of the law for $S_{t'}$. For every $\vartheta>1$ the sum of the bounds over $t=\vartheta^i$ is finite by (F2). Hence, almost surely, the laws for $S_t$ converge to $m_L$ along the powers of every rational $\vartheta>1$. For $\vartheta^i\le t\le\vartheta^{i+1}$ the sets are nested, and Lemma~\ref{lem:compare}(3) bounds the additional distance by $2k(\vartheta-1)+o(1)$. Let $\vartheta\to1$.

The limit is an order-invariant measure by Lemma~\ref{lem:BL}(1), and no mass is lost since convergence is in total variation. It is equivariant because the sets $S_t$ are. We show after~\eqref{eq:F-flat} that it is faithful.
\end{proof}

Let the successive births of $m_L$ occur at the points of an independent Poisson process of rate $L^d$ on $[0,\infty)$, and let $T^L_x\in[0,\infty]$ be the time at which $x$ is born. The law of $(X_L,T^L)$ is invariant under translations and the number of births before $s$ is a Poisson variable of mean $sL^d$, so for every $s$ and every region $B$
\begin{equation}\label{eq:exact-rate}
\EE\,\abs{E^L_s(B)}=s\abs B .
\end{equation}
As $\Theta\to\infty$ with $L$ fixed, $T^{L,\Theta}$ converges in law to $T^L$ on every finite set of events, because the first points among $\abs{S_\Theta}$ uniform points of $[0,\Theta]$ converge to a Poisson process of rate $L^d$. By Fatou's lemma, first below a fixed height, and Lemma~\ref{lem:F-defect}, the defect $\delta_L$ of $T^L$ satisfies
\begin{equation}\label{eq:F-flat}
\delta_L(t)\le C\,\mathsf M_t^{-c}\qquad\text{for }t\ge t_0\text{ and }L\ge t^{-1/(2d)},
\end{equation}
whether or not all events are born. In particular $\delta_L(t)\to0$, so every event is born, by the argument given in Section~\ref{subsec:crit-proof}. This shows that $m_L$ is faithful. By Proposition~\ref{prop:clock} $T^L$ is a Gibbs birth of $X_L$.

Three remarks on what is compared here. By symmetry, the expected number of the first $k$ births that fall over $B$ is $k\abs B/L^d$. So at fixed rank a bounded box sees nothing in the limit of large tori, whereas at fixed time it sees a complete local law. The data are the coordinates of the events and the sets of events born by the given times; the comparabilities that arise around the torus are not among them. Finally, for expansions of the class \textup{(R)} this limit exists on both sides of the threshold of Theorem~\ref{thm:threshold} and does not show it. The threshold decides whether the limit is the only homogeneous birth of rate one, or only the volume-following one among many.

Fix $c$, for instance $c=1/(9C_\ast)$, and for $L\ge1$ put
\begin{equation}\label{eq:epsL}
\varepsilon_L=\inf_{t,a}\Bigl[\frac{\eta[t]-a}L+J_L(a,t)+e_*(t)\Bigr],\qquad e_*(t)=\sup_{s\ge t}\mathsf M_s^{-c},
\end{equation}
where $t\ge t_0$ with $t_0$ from Lemma~\ref{lem:F-defect}, and $a$ is as in Lemma~\ref{lem:F-couple}. The first term is the comoving distance that light travels between the levels $V(a)$ and $t$, divided by $L$. The other two bound, up to constants, the mean number of older events that can influence a region of side $L$, and the defects after the time $t$.

\begin{proof}[Proof of Theorem~\ref{thm:tori}\textup{(2)}]
By~\eqref{eq:M-implies} condition~\eqref{eq:criterion} holds, and Theorem~\ref{thm:criterion} gives a volume-following birth $T$ of rate one. By~\eqref{eq:defect-M} its defect is at most $C\,\mathsf M_t^{-c}$ at late times. Fix $B$ and $s_1,\dots,s_k$, let $L\ge1$ be at least the sides of $B$, $t\ge t_0$, $a$ as above and $\Theta\ge\max(t,s_1,\dots,s_k)$. We claim that
\[
\mathrm{dist}(L,\Theta)\le C\abs B\sum_js_j\Bigl(\frac{\eta[t]-a}L+J_L(a,t)+e_*(t)\Bigr).
\]
If $\eta[t]-a\le L/8$, this is~\eqref{eq:dist-new}, by Lemma~\ref{lem:F-defect}. Otherwise it is trivial, since the two sets of births before $s_j$ are empty except with probability at most $2s_j\abs B$. Let $\Theta\to\infty$. By Proposition~\ref{prop:torus-birth} the joint law of $X_L$ and of the births of $T^{L,\Theta}$ over $B$ before $s_1,\dots,s_k$ converges in total variation to that for $T^L$. Indeed, given $X_L$, the numbers of births of $T^{L,\Theta}$ in the intervals between $0,s_1,\dots,s_k$ (in increasing order) are multinomial, with $\abs{S_\Theta}$ trials, where $\abs{S_\Theta}/\Theta\to L^d$, and they converge in total variation to the independent Poisson variables that belong to $T^L$. In both cases they are independent of the order of the births given $X_L$. Outside an event of small probability they involve the first $K$ births only, to which the proposition applies; let $\Theta\to\infty$ and then $K\to\infty$. So the same bound holds for the distance between the laws in the theorem for $T^L$ and $T$. Take the infimum over $t$ and $a$. The distance is therefore at most $C\abs B\sum_js_j\,\varepsilon_L$. That $\varepsilon_L\to0$, and that for $a=t^s$ it is at most $CL^{-c'}$ for some $c'>0$, is contained in the next proposition.
\end{proof}

We record the bound, and its size in the cases of interest.

\begin{proposition}\label{prop:epsL}
In the class \textup{(F)}, $\varepsilon_L\to0$ as $L\to\infty$. If $L\ge1$ is at least the sides of $B$, the distance in Theorem~\ref{thm:tori}\textup{(2)} is at most $C\abs B\sum_js_j\,\varepsilon_L$, where $C$ depends only on the expansion.
\begin{enumerate}
\item If $\mathsf M\ge c_1V^\kappa$ at late times for some $c_1,\kappa>0$, then there is $c'>0$ with $\varepsilon_L\le CL^{-c'}$ for large $L$, if $\eta_->-\infty$, or if $\int_{-\infty}\abs\eta^{d+\theta}\varrho\,\dd\eta<\infty$ for some $\theta>0$. This contains all powers $a=t^s$, $s\ge0$, from $t=0$.
\item For an expansion that is nearly linear at late times, if $\ell$ is bounded at late times and $\eta_->-\infty$, or if $\ell$ is bounded at all times, $\varepsilon_L\le C(\log L)/L$ for large $L$. If moreover $\eta_-$ and $\eta_+$ are finite, then $\varepsilon_L\le C/L$.
\end{enumerate}
\end{proposition}
We do not claim that these rates are optimal, nor those of Theorems~\ref{thm:firstbirths} and~\ref{thm:F-rate} and of Section~\ref{sec:bounded}.
\begin{proof}
The bound for the distance was obtained in the proof of Theorem~\ref{thm:tori}(2). For the first claim take $a$ as in~\eqref{eq:J-zero}, with $\Lambda=L$, and let $L\to\infty$, then $\theta\to0$, then $t\to\infty$. For~(2) let $t=L^{C'}$ with $C'$ so large that $e_*(t)\le1/L$. If $\eta_->-\infty$ take $a=\eta_-$. If $\eta_-=-\infty$ and $\ell\le\ell_0$, let $V(a)=L^{-2d}$. Then $V(a-u)\le V(a)e^{-u/\ell_0}$ for $u\ge0$ and $\eta[t]-a\le C\log L$, so an integration by parts gives $J_L(a,t)\le CL^dV(a)\le CL^{-d}$. In both cases $\eta[t]-a\le C\log L$, and $\eta[t]-a\le\eta_+-\eta_-$ if these are finite.

For~(1) let $\mathsf M\ge c_1V^\kappa$ at late times. Then $e_*(t)\le Ct^{-c\kappa}$.

Let $t=L^\sigma$ with $\sigma>0$ small. By~\eqref{eq:F-growth} $\eta[t]\le CL^{C_0\sigma}\le L^{1/2}$. If $\eta_->-\infty$ take $a=\eta_-$. If $\eta_-=-\infty$, choose $\rho\in(\frac12,1)$ with $d/\rho<d+\theta$, and let $a=-L^\rho$. For $\eta<a$ we have $L+2(\eta[t]-\eta)\le C\abs\eta^{1/\rho}$, so
\[
J_L(a,t)\le C\int_{-\infty}^{-L^\rho}\abs\eta^{d/\rho}\varrho\,\dd\eta\le CL^{-\rho(d+\theta-d/\rho)} .
\]
In the first case $(\eta[t]-a)/L\le CL^{-1/2}$, in the second it is at most $CL^{\rho-1}$. For $a=t^s$ from $t=0$, $\eta_-$ is finite if $s<1$. If $s=1$, then $\eta=\log t$ and $\varrho=e^{\bar d\eta}$, so every $\theta$ is allowed. If $s>1$, $V$ is of order $\abs\eta^{-(sd+1)/(s-1)}$ as $\eta\to-\infty$, and one can take any $\theta<\bar d/(s-1)$.
\end{proof}

\needspace{10\baselineskip}
\subsection{Most late events of a volume-following birth are born near the time given by their volume}
How close to the time given by its volume is a single event born? If the causal cells grow like a power of the volume, the relative error is at most a negative power of the volume, for all but finitely many events of a large region.

\begin{theorem}[Birth time and volume, event by event]\label{thm:F-rate}
Suppose that $\varrho>0$ is locally Lipschitz, $V\to\infty$, pasts are finite, and that at late times $\abs{\dd\log\ell/\dd v}\le C_0$ and $V\ell^d\ge c_0V^\kappa$ with $\kappa>0$. Let $T$ be the volume-following birth of rate one. There is $\gamma>0$, depending on $d,C_0,\kappa$, such that almost surely
\[
\Bigl|\frac{T_x}{V_x}-1\Bigr|\le V_x^{-\gamma}
\]
for all but finitely many events $x$ with $V_x\ge V_0$ and $\abs{x_x}\le\ell(\log V_x)\,V_x^{\gamma}$, where $V_0$ is a level from which the two bounds hold.
\end{theorem}

If $\ell\ge V^{-\epsilon}$ for every $\epsilon>0$ at late times, in particular for every expansion of the class \textup{(R)} and in the class (U), the region contains $\abs x\le V_x^{\gamma/2}$. With a horizon it may shrink in comoving coordinates, for example for $a=t^s$ with $s>1$, but it always contains a number of causal cells that grows like a power of $V_x$.

\begin{proof}
By~\eqref{eq:defect-M}, $\delta(s)\le Cs^{-c'}$ for large $s$, with $c'>0$. Let $\gamma>0$ be small, $\tau$ large, $e_\tau=\tau^{-\gamma}$. Constants do not depend on $\tau$.

\emph{A deviation fills a cylinder.} Let $x$ have $\tau\le V_x<2\tau$, $\abs{x_x}\le\ell(\log V_x)V_x^\gamma$ and $T_x>(1+V_x^{-\gamma})V_x$. Put $\nu=V_x$ and $e=\nu^{-\gamma}\in[\frac12e_\tau,e_\tau]$. The successors of $x$ are born after $(1+e)\nu$. The height increases by at least $c\,e\,\ell_\tau$ between the levels $V=\nu$ and $V=(1+\frac e4)\nu$, by (F1). So all events $y$ with
\[
\abs{x_y-x_x}\le c\,e_\tau\ell_\tau,\qquad(1+\tfrac e4)\nu\le V_y\le(1+\tfrac e2)\nu
\]
are successors of $x$, and they belong to $S_s\setminus A_s$ for every $s$ in $((1+\frac e2)\nu,(1+e)\nu)$. If $T_x<(1-V_x^{-\gamma})V_x$, the predecessors of $x$ are born before $(1-e)\nu$, and in the same way all events $y$ over the same ball with $(1-\frac e2)\nu\le V_y\le(1-\frac e4)\nu$ belong to $A_s\setminus S_s$ for $s\in((1-e)\nu,(1-\frac e2)\nu)$.

\emph{Finitely many cylinders.} Let $\mathcal L_\tau$ be the set of numbers $s=\tau/2+ic_1e_\tau\tau\le4\tau$, $i\in\N$, and $\mathcal C_\tau$ the set of cylinders $\{\abs{x-n}\le\frac c4e_\tau\ell_\tau,\ s'\le V\le s'+c_1e_\tau\tau\}$, with $s'\in\mathcal L_\tau$ and with $n$ in the grid of mesh $\frac{c}{8\sqrt d}e_\tau\ell_\tau$ and $\abs n\le C\ell_\tau\tau^\gamma$. If $c_1$ is a small constant, then in each case there are $Q\in\mathcal C_\tau$ and $s\in\mathcal L_\tau$ with $X\cap Q\subset A_s\triangle S_s$. The number of pairs $(Q,s)$ is at most $C(\tau^\gamma/e_\tau)^de_\tau^{-2}=C\tau^{(2d+2)\gamma}$.

\emph{Probabilities.} The mean number of events in $Q$ is at least $c(e_\tau\ell_\tau)^de_\tau\tau=c\,e_\tau^{\bar d}\,\tau\ell_\tau^d\ge c\,\tau^{\kappa-\bar d\gamma}$. The probability that $Q$ contains less than half of this mean is at most $\exp(-c\tau^{\kappa/2})$ if $\bar d\gamma\le\kappa/2$. The mean number of elements of $A_s\triangle S_s$ over the base of $Q$ is $C(e_\tau\ell_\tau)^ds\,\delta(s)\le C(e_\tau\ell_\tau)^d\tau^{1-c'}$. By Markov's inequality the probability that $X\cap Q\subset A_s\triangle S_s$ is at most
\[
\exp(-c\tau^{\kappa/2})+C\,e_\tau^{-1}\tau^{-c'} .
\]
The sum over all pairs is at most $C\tau^{(2d+3)\gamma-c'}+C\tau^{C}\exp(-c\tau^{\kappa/2})$. For small $\gamma$ it is summable over $\tau=2^j$, and the Borel--Cantelli lemma concludes: almost surely there is no exceptional $x$ with $V_x\ge2^{j_0}$, for some random $j_0$. The events of the region with $V_0\le V_x<2^{j_0}$ are finite in number, because they are in a bounded set.
\end{proof}

\subsection{How Figure~\ref{fig:two} was drawn}\label{subsec:drawn}
The figure shows two births of one sprinkling for $d=1$, with $\ell=1$ for $V\le1$ and $\ell=(1+\log V)^{-3/4}$ afterwards. This has the late-time order of~\eqref{eq:family} with $p=\frac34$. The curves on the left are $V=k\,G_{\sigma(\log k)}(x)$, the main term of the region of Theorem~\ref{thm:profile} for $\beta=\delta_0$, where $G_s$ is the Gaussian density of variance $2s$ and $\sigma(v)=\blur(v,\infty)$. Nothing is fitted.

Both draws are exact, but on finite sets, which stand for the infinite one. They are made by a monotone coupling from the past, with the seed 20261228; the script and the samples are archived with this article. On the left it is a uniform linear extension of the $2965$ events that belong to the region for $k=e^8$ or to its past. On the right they are uniform times in $[0,300]$, given the causal order, for the $8277$ events with $V\le300$ on a circle of length $28$, as in Theorem~\ref{thm:tori}(1). At the stages $k=30$, $100$ and $300$ the births and the events of the region differ by about $0.63k$, $0.34k$ and $0.19k$ events. At the times $s=10$, $30$ and $100$ the births and the events with $V\le s$ differ, on the whole circle, by about $0.35$, $0.21$ and $0.14$ times $28s$, the mean number of births over all sprinklings. The figure illustrates the theorems and proves nothing. For this expansion there are other homogeneous births of rate one, by Theorem~\ref{thm:parallel}(2), and they do not follow the volume.

Is the volume-following birth the only homogeneous birth of its rate? The next section answers this question for a large class of expansions.

\section{When is there exactly one homogeneous birth at each rate?}\label{sec:unique}
Homogeneous births exist whenever causal futures have infinite volume (Section~\ref{sec:existence}). We now ask how many there are at a given rate when $V\to\infty$. In the class (W) of Definition~\ref{def:classW} the birth blur gives the answer: if $\blur=\infty$ there is exactly one, and if $\blur<\infty$ there are uncountably many (Corollary~\ref{cor:equiv-W} and Proposition~\ref{prop:lists-births}).

\Needspace*{13\baselineskip}
\subsection{The class (W) and what it contains}\label{subsec:classW}
We compare the class (W) with the classes (F) and (U) of Section~\ref{subsec:classF}.
\begin{lemma}\label{lem:W-examples}
\begin{enumerate}
\item The class \textup{(W)} is contained in \textup{(F)}, and $\mathsf M\ge c_\epsilon V^{1-\epsilon}$ at late times for every $\epsilon>0$.
\item Let $V\to\infty$, let causal pasts have finite volume, and suppose that $\dd\log\ell/\dd v$ is bounded at late levels and that its essential lower limit as $v\to\infty$ is not negative. Then the expansion belongs to \textup{(W)}. In particular all expansions that are nearly linear at late times belong to \textup{(W)}.
\item The class \textup{(U)} is contained in \textup{(W)}. In this class $\ell\to\infty$, so that $\blur=\infty$.
\item From a time $t_0>1$ the class \textup{(W)} contains $a=t(\log t)^p$ for every real $p$ and $a=t\exp(-\sqrt{\log t})$. It contains $a=t^s$ for $-1/d<s\le1$, from $t=0$ or from any time $t_0>0$, but not for $s>1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By (W2) with $v=v_*$, $\ell(v')\ge c_\delta e^{-\delta v'}$ for $v'\ge v_*$. So $\mathsf M=V\ell^d\ge c_\delta^dV^{1-d\delta}$, for every $\delta>0$. This implies (F2), and (F1) is (W1).

(2) Condition (W1) is assumed. Let $\delta>0$. There is $v_\delta\ge v_*$ with $\dd\log\ell/\dd v\ge-\delta$ for almost every $v\ge v_\delta$. For $v_*\le v\le v'$ we integrate this bound over the part of $[v,v']$ above $v_\delta$ and the bound $-C_0$ over the rest, which has a length of at most $v_\delta-v_*$:
\[
\log\frac{\ell(v)}{\ell(v')}\le C_0(v_\delta-v_*)+\delta(v'-v)\le C_0(v_\delta-v_*)+\delta v' ,
\]
if $v_*\ge0$, as we may assume. This is (W2). For expansions that are nearly linear at late times the derivative tends to zero.

(3) Let $\eta\ge2\eta_1$. It was shown in the proof of Lemma~\ref{lem:F-examples}(1) that $c\eta\le\ell\le C\eta$ and that $\dd\log\ell/\dd v$ is bounded. As $\eta$ increases with $v$, we have $\ell(v)\le C\eta(v)\le C\eta(v')\le(C/c)\,\ell(v')$ for $v\le v'$ at late levels. This is more than (W2). Since $\eta_+=\infty$, $\ell\to\infty$.

(4) Let $a=t(\log t)^p$ and $x=\log t$. An integration by parts gives
\[
V=\int e^{\bar d x}x^{dp}\dd x=\frac{e^{\bar d x}x^{dp}}{\bar d}\Bigl(1-\frac{dp}{\bar d x}+O(x^{-2})\Bigr),
\]
so that $\ell\sim x^{-p}/\bar d$, $v\sim \bar d x$ and, by~\eqref{eq:F-cosmic}, $\dd\log\ell/\dd v=1-\bar d Hh=-\frac p{\bar d x}+O(x^{-2})$. This expansion is thus nearly linear at late times. For the other two examples use also~\eqref{eq:F-cosmic}, $\dd\log\ell/\dd v=1-\bar d Hh$. If $a=t\exp(-\sqrt{\log t})$, then $H=t^{-1}\bigl(1-\frac12(\log t)^{-1/2}\bigr)$, and $h\sim t/\bar d$ by l'H\^opital's rule applied to $V/(ta^d)$, so the derivative tends to zero. If $a=t^s$ with $s>-1/d$, then $V$ is of order $t^{sd+1}$, $h\sim t/(sd+1)$ and
\[
\frac{\dd\log\ell}{\dd v}\longrightarrow1-\frac{\bar d\,s}{sd+1}=\frac{1-s}{sd+1} .
\]
For $s\le1$ the limit is not negative, and (2) applies. For $s>1$ it is negative, and $\ell$ decreases like a power of $V$, against~(1). From an initial time $t_0>0$ causal pasts have finite volume. From $t=0$ they do for $-1/d<s<1$, because $\eta_-$ is finite and $V<\infty$ at every time, and for $s=1$, because $\int_0^tr^d\log^d(t/r)\dd r<\infty$.
\end{proof}

\subsection{In this class, infinite blur, no list, and one homogeneous birth per rate are equivalent}\label{subsec:unique-equiv}
The equivalence is Corollary~\ref{cor:equiv-W}. The two theorems on which it rests are proved in Appendix~\ref{app:unique-W}. Here a birth is of rate $c$ if its rate $\Gamma$ equals $c$ almost surely.

\begin{theorem}[Infinite blur: uniqueness]\label{thm:unique-W}
Let the expansion be in the class \textup{(W)} and let $\blur=\int^\infty\ell^2\dd v=\infty$. Then for every $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate $c$, and it is volume-following. For the one of rate one there are $C,c'>0$ such that for large $h$
\begin{equation}\label{eq:flat-rate}
\EE\bigl|V(H_h(0))-h\bigr|\le Ch^{1-c'},\qquad \EE\,\bigl|(A_h\triangle\{x\in X:V(x)\le h\})\cap\mathsf Q\bigr|\le Ch^{1-c'},
\end{equation}
where $A_h$ is the set of births before $h$, $H_h(0)=\sup_{z\in A_h}(\eta_z-\abs{x_z})$, and $\mathsf Q$ is the set of events over the unit cube $[0,1)^d$.
\end{theorem}

If the birth blur is finite, there is a list.

\begin{theorem}[Finite blur: a list]\label{thm:list-W}
Let the expansion be in the class \textup{(W)} and let $\blur<\infty$. Then almost surely $X$ carries an order-invariant measure.
\end{theorem}

Together with Proposition~\ref{prop:lists-births} the two theorems show that three conditions are equivalent.

\begin{corollary}\label{cor:equiv-W}
In the class \textup{(W)} the following are equivalent:
\begin{enumerate}
\item $\blur=\infty$;
\item almost surely $X$ carries no order-invariant measure;
\item for every $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate $c$.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~\ref{thm:unique-W} shows that~(1) implies~(3). To deduce~(2) from~(3), note that whether $X$ carries an order-invariant measure is invariant under translations, so this has probability zero or one. If it has probability one, Proposition~\ref{prop:lists-births} gives uncountably many laws of each rate. That~(2) implies~(1) is Theorem~\ref{thm:list-W}, by contraposition.
\end{proof}
The proof of Theorem~\ref{thm:list-W} gives more: a faithful and extremal order-invariant measure for each density in an uncountable class, and different densities give different measures (Proposition~\ref{thm:density}). We have not found these statements in the literature. For some classes of gradient interface models with convex interaction, uniqueness of the ergodic Gibbs measure of given slope is known on lattices~\cite{Sheffield}, also in certain random environments~\cite{CotarKulskeU}.

The reason for uniqueness is the following. Go down from the births before a late time $t$ to the births before a much earlier time $h$. Let $R_t$ and $R_h$ be the regions below these two sets. By the volume estimates of Section~\ref{sec:volume}, $R_h$ is, up to small errors, determined by $R_t$: the sprinkling matters only through $R_t$. To compare $R_h$ with its translate $R_h+w$ we may therefore start from $R_t$ and $R_t+w$ on one and the same independent sprinkling. By Lemma~\ref{lem:compare}(2) the mean size of the difference is then multiplied by at most $h/t$. Hence the mean difference between the heights of the births over two places, measured by $V$ relative to the elapsed time, does not grow on the way down, up to an error that is small at late times; it can only be inherited from later times. On the other hand the boundary of the set of births smooths itself on the way down, over a distance $\ell$ for each unit of $\log V$, in the manner of heat. If $\int^\infty\ell^2\dd v=\infty$, this erases the differences between typical heights. It would still be possible that a few very high peaks carry a part of the mean. To exclude this is the hardest step (Proposition~\ref{prop:wF-F}). Then the boundary lies close to a level of $V$ (Proposition~\ref{thm:wD-D}), and by Proposition~\ref{prop:one-flat} there is only one volume-following birth of each rate.

\emph{Comparison with other models of uniform times.} Real labels that are uniform given the order are classical for growing Young diagrams: Gibbs measures on the paths of the Young bouquet, in the work of Borodin and Olshanski~\cite[Section~5.3]{BorodinOlshanski}, are, when the diagrams fill the whole quadrant, what we call Gibbs births, for another order. They pass from sequences to times by a Poisson process, as we do in Proposition~\ref{prop:clock}. Vershik and Petrov~\cite{VershikPetrov} study central measures on graphs whose vertices are vectors of real numbers, where the conditional law of the past given the present is a normalized Lebesgue measure, as it is for our birth times in a finite set, given all others. For the bead model, a field of times on a line of columns, Boutillier~\cite{Boutillier} constructed Gibbs measures as limits of dimer measures, with a one-parameter family at each density of beads. The model on tori and cylinders is studied in~\cite{Gordenko,Johnston}, and with finitely many columns there is only one Gibbs measure with given density and occupation number~\cite[Theorem~1.8]{Johnston}, a result attributed there to Gordenko~\cite{Gordenko}.

For locally uniform integer-valued monotone functions on a directed tree, in which each vertex has one parent and at least one child, Lammers and Toninelli describe all extremal gradient Gibbs measures~\cite[Theorem~2.11]{LammersToninelli}. For dimers on periodic bipartite planar graphs, the ergodic Gibbs measures whose slope is in the interior of the Newton polygon are limits from large tori conditioned on the slope~\cite[Theorem~2.1]{KOS}, a result due to Sheffield~\cite{Sheffield}, and for real-valued random surfaces on $\Z^d$ with periodic convex nearest-neighbor potentials of the increments Sheffield proved that each slope in the interior of the set where the surface tension is finite determines the ergodic gradient Gibbs measure of minimal specific free energy~\cite[Theorem~8.6.3]{Sheffield}; for integer-valued ones he has further conditions. His potentials may be infinite, but they must tend to infinity at both ends. The constraint that the heights increase along the product order of $\Z^d$ enters this class after one adds to the potential of each increment in the direction $e_i$ the same positive multiple of this increment. This does not change the conditional laws, because the added terms telescope. With disorder, and under hypotheses of convexity and on the law of the disorder, Cotar and K\"ulske proved uniqueness for a given expected tilt, among shift-covariant measures under which the gradients have finite second moments on average over the disorder, and whose average over the disorder is ergodic; one of their two models requires $d\ge3$~\cite[Theorem~1.10]{CotarKulskeU}. In Theorem~\ref{thm:tori} the condition that births follow the volume plays the role of the tilt; the interaction is a pure order constraint on a random graph, and the law is not stationary in time. These results are the closest that we know to Theorem~\ref{thm:parallel}. They concern fixed lattices, cylinders and trees, or a random potential on a fixed lattice, and do not cover a random order.

Local limits of uniformly random tableaux, that is, of linear extensions of deterministic orders, with ranks or with uniform times, are constructed in~\cite{ADHV,BBFM}. Here the order is random, comes from a spacetime of any dimension, and in Theorem~\ref{thm:tori}(2) the limit starts from tori that are already infinite in time.

\subsection{The proof of Theorem~\ref{thm:parallel}}\label{subsec:assembly-D}
\begin{proof}[Proof of Theorem~\ref{thm:parallel}]
The first statement is Theorem~\ref{thm:always}. The first statement of part (1) is Theorem~\ref{thm:unique-W}. Part (2) is Theorem~\ref{thm:horizon-parallel} with a horizon and Proposition~\ref{thm:many} without one, and its last statement is Proposition~\ref{prop:lists-births}. Part (3) is Theorem~\ref{thm:bounded}, with the first half of the proof of its part (1) for births that are not homogeneous. In all cases infinitely many events are born before any time $h>0$, by Theorem~\ref{thm:rate}. A first event would have a positive time, so there is none. It remains to describe the mixtures in part~(1). Let $T^\circ$ be the birth of rate one.

\emph{Mixtures.} The structure is that of the mixtures of Poisson processes in~\cite[Section~5.3]{BorodinOlshanski}. Let $T$ be any homogeneous Gibbs birth, with rate $\Gamma\in(0,\infty)$. By Theorem~\ref{thm:rate} $\Gamma$ is independent of $X$. Let $I\subset(0,\infty)$ be a Borel set with $\PP(\Gamma\in I)>0$. By Lemma~\ref{rem:normalize}, conditionally on $\{\Gamma\in I\}$ the pair $(X,\Gamma T)$ is a homogeneous Gibbs birth of rate one. So $(X,\Gamma T)$ has the law of $(X,T^\circ)$ given $\{\Gamma\in I\}$, whatever $I$ is. Thus $\Gamma T$ together with $X$ is independent of $\Gamma$, and $T=(\Gamma T)/\Gamma$ is of the announced form. Conversely, if $\Gamma>0$ is independent of $(X,T^\circ)$ and $\EE\Gamma<\infty$, then $T^\circ/\Gamma$ is a homogeneous Gibbs birth. Given $\Gamma$ it has the Gibbs property, and $\Gamma$ is determined by the times outside any finite set. The mean number of births before $h$ is $h\,\EE\Gamma$ per unit volume.
\end{proof}

\subsection{What the usual descriptions of an expansion imply}\label{subsec:implications}
Table~\ref{tab:implications} summarizes what the usual descriptions of an expansion say about births one at a time.

\begin{table}[t]
\centering\tabstyle
\caption{What the usual descriptions of an expansion say, and do not say, about lists. Acceleration at all times is not enough and is not needed; an event horizon is enough and is not needed.}
\label{tab:implications}
\begin{tabular}{@{}L{176pt}lL{114pt}@{}}
\toprule
Implication & True? & Reason or counterexample\\
\midrule
\tabgroup{3}{Event horizon and speed}
event horizon $\Rightarrow$ list & yes & Theorem~\ref{thm:threshold}(2)\\
list $\Rightarrow$ event horizon & no & $a=t(\log(e+t))^{3/4}$\\
$\dot a$ bounded at late times $\Rightarrow$ no list & yes & Theorem~\ref{thm:nobirth}\\
$\dot a\to\infty$ $\Rightarrow$ list & no & $a=t(\log(e+t))^{1/2}$\\
\addlinespace
\tabgroup{3}{Acceleration}
$\ddot a>0$ at all times $\Rightarrow$ list & no & $a=2t-\log(1+t)$\\
list $\Rightarrow$ $\ddot a>0$ from some time on & no & the oscillating $\dot a$ of~\eqref{eq:oscillation}\\
\addlinespace
\tabgroup{3}{Birth blur}
$\blur<\infty$ $\Leftrightarrow$ list, if nearly linear at late times & yes & Theorem~\ref{thm:threshold}(1)\\
$\blur=\infty$ $\Rightarrow$ no list, in general & no & brief contractions, with a horizon (Section~\ref{subsec:contractions})\\
\addlinespace
\tabgroup{3}{What one list, or none, entails}
list $\Rightarrow$ a list in which every event is born & yes & Theorem~\ref{thm:faithful}\\
list $\Rightarrow$ only one order-invariant measure & never & Proposition~\ref{prop:neveralone}: infinitely many\\
list $\Rightarrow$ many homogeneous Gibbs births & yes & Proposition~\ref{prop:lists-births}\\
no list $\Rightarrow$ only one homogeneous Gibbs birth & yes, in (W) & Corollary~\ref{cor:equiv-W}; open outside (W)\\
\bottomrule
\end{tabular}
\tabnotes{Space is infinite, flat and homogeneous, causal pasts have finite volume, $V\to\infty$, and $t$ ranges over $(0,\infty)$. ``List'' means that $X$ almost surely carries an order-invariant measure, ``no list'' that it almost surely carries none. Homogeneous Gibbs births are counted by their laws at each given rate, and ``many'' means uncountably many.}
\end{table}

For the oscillating example let $x=\log t$, $\frac12<p<A$, and at late times
\begin{equation}\label{eq:oscillation}
\dot a=x^p\exp(\sin(A\log x)).
\end{equation}
Then $\dd\log\dot a/\dd x=(p+A\cos(A\log x))/x$ changes sign infinitely often: phases of acceleration and of deceleration alternate forever. The hypotheses of Lemma~\ref{lem:reading} hold, and $\int\dd t/(a\dot a)$ is comparable to $\int x^{-2p}\dd x<\infty$.

\subsection{In finite space: exactly one list, or uncountably many}\label{subsec:torus-W}
In a finite space an order-invariant measure always exists if $V\to\infty$ (Corollary~\ref{cor:finite}). We have already counted these measures in three cases. There is exactly one if light crosses the space while $V$ hardly grows, at arbitrarily late times and without a horizon (Proposition~\ref{prop:one-torus}). There are uncountably many extremal ones for expansions of the class \textup{(R)} with $\blur<\infty$ (Proposition~\ref{cor:torus-many}), and for every expansion with a horizon (Corollary~\ref{cor:many-lists}). In the class (W) of Definition~\ref{def:classW} the birth blur decides in all cases.

Space is the flat torus $\mathbb T=(\R/L\mathbb Z)^d$; we choose the unit of length so that $L=1$, and $\mathbb T$ has volume one. Let $X$ be the sprinkling, $V(\eta)<\infty$ the mean number of events before $\eta$, $V\to\infty$, $v=\log V$, $\ell=\dd\eta/\dd v$, and $\blur=\int^\infty\ell^2\dd v$. For a finite down-set $D$ of $X$ let $\nu^D$ be the law of its uniform linear extension, and $d_k$ the distance in total variation between the laws of the first $k$ elements.

\needspace{16\baselineskip}
\begin{theorem}[Lists in finite space]\label{thm:torus-W}
Let space be the flat torus of side one, in the units chosen above, and let the expansion be in the class \textup{(W)}, with $V\to\infty$; of the condition on causal pasts in the definition of this class only $V<\infty$ is needed here.
\begin{enumerate}
\item If $\blur=\infty$, then almost surely $X$ carries exactly one order-invariant measure. It is faithful and extremal. Moreover, almost surely, for every $k$,
\[
\sup d_k(\nu^D,\nu^{D'})\longrightarrow0\qquad(n\to\infty),
\]
where the supremum is over the finite down-sets $D$ and $D'$ of $X$ with at least $n$ elements.
\item If $\blur<\infty$, then almost surely $X$ carries uncountably many extremal order-invariant measures.
\end{enumerate}
\end{theorem}
Suppose that causal pasts have finite volume in $\R^d$ as well. Then the threshold is the same as in infinite space, by Theorem~\ref{thm:list-W} and Corollary~\ref{cor:equiv-W}: where the infinite universe has no order-invariant measure, the finite one has exactly one; where the infinite universe has some, the finite one has uncountably many. For $a=t$ there is exactly one. The measures constructed for part~(2) are faithful; without a horizon every order-invariant measure of the finite universe is, because all but finitely many events lie above any given one.

\emph{Idea.} In infinite space the proof of Theorem~\ref{thm:unique-W} cuts space into cells whose size grows with the level. A torus needs no cells. If $\ell$ is unbounded at late levels, there are late times at which light crosses the torus while $V$ hardly grows, and Proposition~\ref{prop:one-torus} applies. If $\ell$ is bounded at late levels, then by (W2) the torus is, at every late level, a single region of the kind to which the volume estimates of Section~\ref{sec:volume} apply; they are stated for a torus too. So everything can be done for a fixed sprinkling and for all down-sets at once. Neither a homogeneous birth nor the ergodic theorem is needed. Part (1) has two steps: the mean number of births before $t$ that rise above $\Theta t$ is at most $Ct^{1-c}$, for a long range of times $t$ (Section~\ref{sec:wT-mass}), and at some late time common to two given down-sets they are almost level (Section~\ref{sec:wT-one}). The proof is in Appendix~\ref{app:torus-W}.

In this part the main theorems were about births whose law is the same everywhere in space, and about universes with a homogeneous beginning. The next two sections drop these hypotheses in turn.

\part{Direction, beginning, and place of a birth}\label{part:conditions}
\section{Without homogeneity: births that advance in a direction}\label{sec:tilted}
For an expansion of the class \textup{(R)} with $\blur=\infty$, a homogeneous birth of given rate is unique (Theorem~\ref{thm:parallel}). Without homogeneity and without a prescribed rate there are other Gibbs births: for every expansion of the class \textup{(R)} we construct births that advance in a direction $\xi\ne0$ of space. They have no finite rate. If $\blur=\infty$, we do not know whether a Gibbs birth other than the homogeneous one can have the same finite rate. One trivial way to lose homogeneity must be set aside. If $T$ is a homogeneous Gibbs birth and $\Gamma(X)>0$ is any function of the sprinkling, $T/\Gamma(X)$ is again a Gibbs birth, but it is no longer homogeneous if, for example, $\Gamma$ is one plus the number of events in a fixed region. This merely changes the unit of time. The births constructed here are of another kind.

In this section the expansion belongs to the class \textup{(R)} (Definition~\ref{def:regular}). It does not matter whether $\blur$ is finite, or whether there is a horizon. We use $v=\log V$ as a coordinate instead of $\eta$, so that $\dd\eta=\ell\dd v$, and write $v_z$, $x_z$ for the level and the position of an event $z$.

\subsection{Tilted births}
\label{ix:tilt}We replace the volume $V$, whose level surfaces are horizontal, by a function whose level surfaces rise in a direction of space.
For $\xi\in\R^d$ put
\begin{equation}\label{eq:Phixi}
\Phi_\xi(v,x)=\exp\Bigl(\int_0^v\pi_\xi\dd v'-\xi\cdot x\Bigr),\qquad \pi_\xi=\tfrac12\Bigl(1+\sqrt{1+4\abs\xi^2\ell^2}\Bigr).
\end{equation}
Thus $\Phi_0=V$. The surfaces $\{\Phi_\xi=h\}$ are spacelike graphs that rise in the direction $\xi$. For $a=t$ from $t=0$, where $\ell=1/\bar d$, we have $\Phi_\xi=\mathrm{const}\cdot e^{\kappa\eta-\xi\cdot x}$ with $\kappa^2-\bar d\kappa=\abs\xi^2$. For small $\ell\abs\xi$ we have $\pi_\xi\approx1+\abs\xi^2\ell^2$, and if $\int^\infty\ell^4\dd v<\infty$ then $\log\Phi_\xi-v+\xi\cdot x-\abs\xi^2\blur(0,v)$ converges as $v\to\infty$. So $\{\Phi_\xi\le h\}$ is approximately $\{V\le c_\xi h\,e^{\xi\cdot x-\abs\xi^2\blur(0,v)}\}$, in terms of the positive solution $e^{\xi\cdot x-\abs\xi^2\blur(0,v)}$ of the heat equation $-\partial_v\varphi=\ell^2\Delta\varphi$ of Section~\ref{sec:descent}.

\begin{theorem}[Tilted births]\label{thm:tilted}
Let the expansion belong to the class \textup{(R)} and $\xi\in\R^d$. There is a Gibbs birth $T$ of $X$ such that
\begin{enumerate}
\item almost surely $T_z/\Phi_\xi(z)\to1$ as $v_z\to\infty$ with $\abs{x_z}\le v_z^3$;
\item for every $w\in\R^d$ the joint law of $X$ and $T$ is invariant under the translation of space by $w$ combined with the multiplication of all times by $e^{-\xi\cdot w}$;
\item the expected number of births before any given time over any bounded region is finite.
\end{enumerate}
\end{theorem}

At a time $h$ the set of events already born looks, at high levels, like $\{\Phi_\xi\le h\}$. A birth with $\xi\ne0$ is thus a wave: a place that lies further in the direction $\xi$ sees the same births earlier. If $\xi\ne0$ it is not homogeneous, and it is not a homogeneous birth in other units either: $\Gamma T$ is not homogeneous for any random variable $\Gamma>0$, even one that depends on $X$ and $T$. Indeed, let $D_h$ be the upper spatial density of the births before time $h$, in large balls around the origin. It does not change under translations. So by~(2) $D_h$ and $D_{h\exp(\xi\cdot w)}$ have the same law, for every $w$, and the law of $D_h$ does not depend on $h$. If $T'=\Gamma T$ is homogeneous, with upper densities $D'_h$, then $\EE D'_h<\infty$ for every $h$ and $D'_h\to0$ almost surely as $h\to0$, by the ergodic theorem and monotonicity. As $D_h=D'_{\Gamma h}$, also $D_h\to0$ as $h\to0$. Hence $D_h=0$ for every $h$, and $D'_h=0$ for every $h$. By the ergodic theorem no event is ever born under $T'$, which is absurd.

A birth with $\xi\ne0$ has no finite rate. Indeed, let $0<c<\abs\xi$ and $0<\alpha\sup\pi_\xi<c$. On the events at levels between $\alpha R$ and $\alpha R+1$ with $\abs x\le R$ and $\xi\cdot x\ge cR$ the function $\Phi_\xi$ tends to zero uniformly as $R\to\infty$. By~(1) they are all born before any given time if $R$ is large, and almost surely their number is of order $R^de^{\alpha R}$ for large integers $R$.

\begin{proposition}\label{cor:tilted-many}
For every $\xi\in\R^d$, almost every sprinkling $X$ has a Gibbs birth with the asymptotics~\textup{(1)} that is extremal, that is, not a mixture of two different Gibbs births of the same $X$. Almost every $X$ has one for almost every $\xi$ at once. For distinct $\xi$ these are mutually singular, and none is obtained from another by a change of the unit of time, random or not. In particular almost every sprinkling has uncountably many extremal Gibbs births that are not related by such a change.
\end{proposition}

Without a tilt one finds the volume-following birth again.

\begin{corollary}\label{cor:asfirst}
Let the expansion belong to the class \textup{(R)}. The birth constructed in the proof of Theorem~\ref{thm:tilted} for $\xi=0$ is the volume-following homogeneous Gibbs birth of rate one of Theorem~\ref{thm:tori}. If $\blur=\infty$, it is the only homogeneous Gibbs birth of rate one.
\end{corollary}
By Theorem~\ref{thm:F-rate} it then satisfies~(1) with a much smaller error, a power of $V(z)$, and in a much larger region. By Theorem~\ref{thm:F-pure} it is extremal for almost every sprinkling.

\emph{Idea of the proof}, which is in Appendix~\ref{app:tilted}. Prescribe the times of all events above a high level $J$ to be exactly $\Phi_\xi$. Below, let them be uniform, given these, first in finite down-sets that exhaust space. We go down one level at a time. The function $\Phi_\xi$ is an exact solution of the Euler--Lagrange equation of the variational problem behind Theorem~\ref{thm:volume}, so given times close to $\Phi_\xi$ above level $m$, the times between $m-1$ and $m$ are close to $\Phi_\xi$ as well, with an additional error $O(m^{-2})$. The probability of an exception is so small, about $\exp(-e^{cm})$ per place, that we may exclude exceptions at all places within distance $m^3$. This domain shrinks, as $m$ decreases, faster than light travels. The errors have a finite sum. So the profile $\Phi_\xi$ survives down to a fixed level, uniformly in $J$, and we let $J\to\infty$. Conditioning on the times above a level, rather than on the events born before a time as in the preceding sections, is what makes this possible: for $\xi\ne0$ the surface $\{\Phi_\xi=h\}$ passes through all levels, including those where there are few events.

In dimension $1+1$ the relation $\pi_\xi^2-\pi_\xi=\abs\xi^2\ell^2$ already appears for $a=t$, where $\ell=\frac12$, in~\cite[Section~2.5]{VignaliA}, for a linearized equation.

\emph{Related results.} For $\log T$ the births of Theorem~\ref{thm:tilted} have a prescribed asymptotic slope, like the gradient Gibbs measures of Funaki and Spohn~\cite{FunakiSpohn} and of Sheffield~\cite{Sheffield}, and, for a slope prescribed in the mean, those of Cotar and K\"ulske~\cite{CotarKulske} in a random environment. These results do not apply here: the causal order is not an interaction of bounded range on a fixed lattice, the events are random and the intensity depends on time. Gibbs measures indexed by harmonic functions are classical for the massless Gaussian free field~\cite[Chapter~13]{Georgii}. For non-intersecting paths Borodin and Shlosman~\cite{BorodinShlosman} exhibited continuous families of Gibbs measures that are not translation invariant. For locally uniform integer-valued monotone functions on directed trees the extremal gradient Gibbs measures correspond to flows~\cite{LammersToninelli}. Uncountable families of extremal order-invariant measures are known on simpler orders~\cite[Example~1]{BLfixed}. We have not found an earlier construction for a Poisson process with its causal order.

\emph{What remains open.} The function $\Phi_\xi$ is one of many possible profiles. If $\int^\infty\ell^4\dd v<\infty$, there are births with the asymptotic times $V/m$, where the function $m$ is the superposition of the solutions $e^{\xi\cdot x-\abs\xi^2\blur(0,v)}$ of the heat equation against any finite nonzero positive measure of bounded support (Proposition~\ref{rem:mixtures}). We do not know whether a birth is determined by its asymptotics~(1). For $\xi=0$ and $\blur=\infty$ Theorem~\ref{thm:parallel} gives this among homogeneous births only. Nor do we know whether there are tilted births for $a=t^s$ with $-1/d<s<1$, in particular for radiation and matter. There $\ell\to\infty$, and the proof uses that $\ell$ is bounded. The function $\Phi_\xi$ is still an exact solution, but for $\xi\ne0$ its level surfaces become asymptotically null.

\section{What an uneven beginning can forbid}\label{sec:uneven}
What can a beginning that is not homogeneous change? We use the notation of Section~\ref{subsec:criterion}, and its setting except in Section~\ref{subsec:HB}: the expansion is nearly linear at late times, $Q$ is the sprinkling after the time $0$, the initial events $Z$ are at or before that time, each later event has finitely many of them in its past, and $P=Z\cup Q$. Without a horizon, and if $\blur<\infty$, there is an order-invariant measure if and only if the set $\mathsf G_Z$ is not empty (Theorem~\ref{thm:every-beginning}). We first show that a beginning can forbid every list and leave a birth in parallel, then that with a horizon and $V\to\infty$ no beginning forbids the lists, and finally we work out examples. Table~\ref{tab:beginnings} collects the cases.

\subsection{It can forbid every list and leave a birth in parallel}
An uneven beginning breaks the homogeneity on which our results on births in parallel rest. If $P$ carries a faithful order-invariant measure and its births occur at the points of an independent Poisson process of constant rate, one still obtains a Gibbs birth of $P$ (Proposition~\ref{prop:clock}). If $P$ carries none, it may still have a Gibbs birth. We show this by an example in which the times are bounded.

\begin{proposition}\label{prop:nolist}
In the setting of Section~\ref{subsec:criterion} there is a set $Z\subset\{\eta=0\}\times\R^d$, not random, with $N_y(r)<\infty$ for all $y$ and $r$, such that for almost every $Q$ the ordered set $P=Z\cup Q$ carries no order-invariant measure but has a Gibbs birth with bounded times.
\end{proposition}
\emph{Idea.} Put enormous groups of initial events so close together that every late event far away lies above a whole group. In a list all of them must come before this event, so it is out of reach. In parallel they can all be born within a bounded time. As they are so many, the last of them is born just before the end of this time, together with everything above it. So they hardly constrain the events closer to the origin.
\begin{proof}
For $q\in Q$ let $R_q=\abs{x_q}+\eta_q$. If $q\prec q'$, then $R_q<R_{q'}$, and if an initial event $z$ is below $q$, then $\abs{x_z}<R_q$. Let $Q_n=\{q\in Q:n-1<R_q\le n\}$, $n\ge1$. Its cardinality has finite mean. Choose numbers $\epsilon_n\in(0,\frac12)$ and integers $b_n$ such that
\[
\begin{aligned}
&\PP\bigl(\eta_q\le\epsilon_n\text{ or }R_q\le n-1+\epsilon_n\text{ for some }q\in Q_n\bigr)\le2^{-n},\\
&\PP(\abs{Q_n}>b_n)\le2^{-n} .
\end{aligned}
\]
Choose a finite set $\mathcal N_n$ of points whose balls of radius $c'_d\epsilon_n$ are disjoint and contained in $\{n-1<\abs x\le n\}$, such that every ball of radius $\frac12\epsilon_n$ contained in this annulus contains one of these small balls. For example, take the suitable points of a cubic lattice of mesh $3c'_d\epsilon_n$, where $c'_d>0$ is small. Let $Z$ consist of $m_n$ points of height zero in each of these small balls, for every $n$. We call the $m_n$ points in one ball a \emph{group}. The integers $m_n$ are chosen one after the other, so large that
\begin{equation}\label{eq:nolist-m}
m_n\ge V(2n)+1,\qquad\frac1{\sqrt{m_n}}\sum_{i<n}\bigl(\abs{\mathcal N_i}m_i+b_i\bigr)+b_n(2\sqrt{m_n})^{b_n}e^{-\sqrt{m_n}/2}\le2^{-n} .
\end{equation}
Bounded sets contain finitely many points of $Z$, so $N_y(r)<\infty$. By the Borel--Cantelli lemma, almost surely the two events above fail for all $n\ge n_0(Q)$. Then every $q\in Q_n$, $n\ge n_0$, lies above a whole group in $\{n-1<\abs x\le n\}$. Indeed, let $c$ be the point at distance $\eta_q-\frac12\epsilon_n$ from $x_q$ in the direction away from the origin. The ball of radius $\frac12\epsilon_n$ about $c$ lies in $B(x_q,\eta_q)$ and in $\{R_q-\epsilon_n\le\abs x\le R_q\}$, which is contained in the annulus because $R_q-\epsilon_n>n-1$. If $x_q=0$, any direction will do.

\emph{A Gibbs birth.} For a finite order $F$ let $\mathsf v(F)$ be the volume of the set of its nondecreasing maps to $[0,1]$. As this is the number of linear extensions divided by $\abs F!$, we have $r_F(y)=\mathsf v(F\setminus\{y\})/\mathsf v(F)$ for minimal $y$. Let $F_n$ consist of the points of $Z$ with $\abs x\le n$ and of $Q_1,\dots,Q_n$. These are finite down-sets of $P$, and $F_n\uparrow P$. Let $n>n_0$, $F=F_{n-1}$ and $F'=F_n\setminus F$. No element of $F$ is above an element of $F'$. For $\lambda\in[0,1]^F$ let $\mathsf w(\lambda)$ be the volume of the set of the nondecreasing maps of $F'$ to $[0,1]$ that are compatible with $\lambda$. Then $\mathsf w(\lambda)\le\mathsf v(F')$, so for minimal $y\in F$
\[
\mathsf v(F_n)=\mathsf v(F)\,\EE_F\mathsf w(\lambda),\qquad\mathsf v(F_n\setminus\{y\})\le\mathsf v(F\setminus\{y\})\,\mathsf v(F').
\]
We show that $\EE_F\mathsf w(\lambda)\ge(1-C_Q2^{-n})\mathsf v(F')$ for large $n$, where $C_Q$ depends on $Q$. Let $u=m_n^{-1/2}$. The largest label of $F$ is the largest of $\abs F$ independent uniform variables, so it is at most $1-u$ except with probability at most $u\abs F$. If it is at most $1-u$, a map of $F'$ can be incompatible with $\lambda$ only if some $q\in Q_n$ has a label at most $1-u$, since the other elements of $F'$ are minimal in $P$. Fix $q$. For labels $(\mu_{q'})$ of $Q_n$ let $\mathsf u_z$ be the least label of an element of $Q_n$ above $z$, or $1$ if there is none. Then $\mathsf v(F')=\int\prod_z\mathsf u_z\dd\mu$, where $z$ runs over $Z\cap F'$ and $\mu$ over the nondecreasing maps of $Q_n$. The map $\mu\mapsto1-\frac u2(1-\mu)$ preserves this set, multiplies volumes by $(u/2)^{\abs{Q_n}}$, does not decrease any $\mathsf u_z$, and makes each of them at least $1-\frac u2$. If $\mu_q\le1-u$, then $\mathsf u_z\le1-u$ for the $m_n$ elements of a group below $q$. Therefore the part of $\mathsf v(F')$ with $\mu_q\le1-u$ is at most
\[
\Bigl(\frac2u\Bigr)^{\abs{Q_n}}\Bigl(\frac{1-u}{1-u/2}\Bigr)^{m_n}\mathsf v(F')\le(2\sqrt{m_n})^{b_n}e^{-\sqrt{m_n}/2}\,\mathsf v(F').
\]
Sum over $q\in Q_n$. As $\abs F$ is at most $C_Q$ times the sum in~\eqref{eq:nolist-m}, the claim follows from~\eqref{eq:nolist-m}.

So $r_{F_n}(y)\le(1-C_Q2^{-n})^{-1}r_{F_{n-1}}(y)$ for large $n$, and $\sup_nr_{F_n}(y)<\infty$ for every minimal element $y$ of $P$. By Lemma~\ref{lem:contraction} this is $\sup_Dr_D(y)$ over all finite down-sets $D$. Pasts are finite, and no element of $P$ is maximal because $V\to\infty$. Lemma~\ref{lem:largest}(1) gives a Gibbs birth with bounded times.

\emph{No order-invariant measure.} Let $x\in\R^d$, and recall $\sigma(j)=\blur(j,\infty)$. As $\sigma(j)\to0$, almost surely $\abs{\mathsf W^x_j}\le\abs x+1$ for large $j$, so the path sees at level $j$ all initial events at a distance less than $\rho=\eta(j)-\abs x-1$ from the origin. Let $n$ be the largest integer less than $\rho$. For large $j$ the set $\mathcal N_n$ is not empty and $\eta(j)\le n+\abs x+2\le2n$, so
\[
N_{\mathsf W^x_j}(\eta(j))\ge m_n\ge V(2n)+1>e^j .
\]
So $\mathsf G_Z=\varnothing$, and by Theorem~\ref{thm:every-beginning}(1) $P$ carries no order-invariant measure.
\end{proof}
In this birth infinitely many minimal elements of $P$ are born before any positive time (Lemma~\ref{lem:first-or-none}: the times are bounded, so the first case is excluded). All but finitely many of them are initial events, since every $q\in Q_n$, $n\ge n_0$, lies above one. So nothing is counted. A beginning can thus forbid every list and yet leave a birth in parallel.

For an ordered set that does not come from a sprinkling, such a separation is easy to see. Take the chain $y_1<y_2<\cdots$ of Section~\ref{subsec:cannot} with $a_k=k$. Then $\sum a_k/k=\infty$, so there is no order-invariant measure, by~\cite[Proposition~9.3]{BLfixed}. On the other hand let $F_n$ be the past of $y_n$, with $y_n$ included, and put $\bar b_j=b_j+1=\abs{F_j}$. The volume $\mathsf v(F_n)$ is $\prod_{j\le n}\bar b_j^{-1}$, and if one of the $a_k$ minimal events below $y_k$ is removed, the factors with $j\ge k$ become $(\bar b_j-1)^{-1}$. As $\bar b_j\ge j^2/2$, the ratios $r_{F_n}$ stay bounded, and Lemma~\ref{lem:largest}(1) gives a Gibbs birth with bounded times. In Proposition~\ref{prop:nolist} the later events are those of a sprinkling without a horizon, and only the beginning is chosen.

We do not know which beginnings with $\mathsf G_Z=\varnothing$ leave a Gibbs birth. For births with bounded times Lemma~\ref{lem:largest}(1) gives a criterion.

\subsection{With a horizon and infinite elapsed volume it cannot forbid a list}\label{subsec:HB}
Without a horizon initial conditions far away can forbid a birth one event at a time although the late expansion would allow it: in Proposition~\ref{prop:nolist}, around every place the late events have too many initial events in their pasts for a list. With an event horizon and $V\to\infty$ this is impossible, since the past of every event, even in the limit of late times, reaches only a bounded part of the beginning.

\begin{proposition}\label{prop:horizon-beginning}
Let $\eta_+<\infty$ and $V\to\infty$, and let $Q$ be the sprinkling after the time $0$. The expansion need not be nearly linear. Almost surely the following holds for all sets $Z\subset\{\eta\le0\}\times\R^d$ at once, whether they depend on $Q$ or not: if $N_y(r)<\infty$ for all $y$ and $r$, then $P=Z\cup Q$ carries a faithful order-invariant measure.
\end{proposition}
\begin{proof}
Almost surely every cylinder $(\eta_+-r,\eta_+)\times B(q,r')$ with rational data contains infinitely many points of $Q$, and the past of each point of the spacetime contains finitely many points of $Q$. This event does not involve $Z$. Fix $Q$ in it and let $Z$ be as in the statement. The past of each point of the spacetime contains finitely many points of $P$. Every $x\in P$ is the bottom of an infinite chain $x=c_1,c_2,\dots$ with $c_{n+1}\in Q$ in the interior of the future of $c_n$. We follow the proof of Theorem~\ref{thm:threshold}(2), with this chain and with $\min(\delta,\eta_+)$ in place of the number $\delta$ there, so that the points chosen at the end of that proof have heights in $(0,\eta_+)$ also if $z_0$ is very old. That two points of $P$ may lie on a common light ray does no harm: if $z_0\preceq c_n$, then $z_0$ is in the interior of the past of $c_{n+1}$, which gives the strict inequality used there.
\end{proof}
Almost surely the condition on the numbers $N_y(r)$ means only that the past of each event of $Q$ contains finitely many elements of $Z$. For the converse let $0<s<\eta_+$ and cover the closed ball $\overline B(y,r)$ by finitely many balls of radius $s$ whose centers are positions of events of $Q$ of height above $s$. If $z$ is counted by $N_y(r)$, then $x_z$ is at distance at most $-\eta_z$ from $\overline B(y,r)$, so at distance less than $s-\eta_z$ from one of these positions, and $z$ is in the past of that event.

\subsection{Examples: few initial events, critical growth, half-spaces}\label{subsec:examples}
In this subsection the expansion belongs to the class \textup{(R)} with $\eta_-=0$, $\eta_+=\infty$ and $\blur<\infty$, and $Z$ is random and independent of $Q$. The proofs are in Appendix~\ref{app:every}. We first compare the two numbers $N_c(r)$ and $V(r)$. For a large constant $C_0$, which depends on $d$ and the expansion only, put
\[
\rho_j=\eta(j+C_0\log j)+C_0\sqrt{\sigma(j)\log j}.
\]

\begin{table}[t]
\centering\tabstyle
\caption{Which beginnings allow a list, when the expansion is nearly linear at late times. The beginning of a sprinkling with finite pasts changes nothing; an uneven one can.}
\label{tab:beginnings}
\begin{tabular}{@{}L{186pt}L{108pt}l@{}}
\toprule
Beginning & Is there a list? & Proof\\
\midrule
\tabgroup{3}{Homogeneous: the sprinkling itself}
big bang, $a\propto t^s$ with $s>0$ & if and only if $\blur<\infty$ & Prop.~\ref{thm:hombeginning}\\
smooth initial slice & if and only if $\blur<\infty$ & Prop.~\ref{thm:hombeginning}\\
infinite age, $a=e^{-t^2}$, $d\ge2$ & if and only if $\blur<\infty$ & Prop.~\ref{thm:hombeginning}\\
infinite age, $a=e^{Ht}$ or $a\to a_0>0$ & never: pasts are infinite & \S\ref{subsec:homogeneous-beginning}\\
\addlinespace
\tabgroup{3}{Uneven, no horizon, $\blur<\infty$}
any & if and only if $\mathsf G_Z\ne\emptyset$ & Thm.~\ref{thm:every-beginning}\\
few initial events: $N_c(r)\le V(\theta r)$ & always & \S\ref{subsec:examples}\\
many initial events: density $\ge V(\abs x)$ & never & Prop.~\ref{prop:confined}\\
critical density, in all directions & if and only if $A<0$ & Cor.~\ref{cor:uneven}\\
critical density, in a half-space, $d\ge2$ & if and only if $A<0$, or $A=0$ and $p>\frac34$ & Prop.~\ref{prop:half}\\
critical density, in a cone $x\cdot e\ge\varkappa\abs x$ & always & Cor.~\ref{cor:onesided}\\
certain enormous groups of initial events & never, but a birth in parallel & Prop.~\ref{prop:nolist}\\
\addlinespace
\tabgroup{3}{Uneven, event horizon}
any & always & Prop.~\ref{prop:horizon-beginning}\\
\bottomrule
\end{tabular}
\tabnotes{All answers hold almost surely, and pasts are finite except where it is said. For a big bang $a$ is given for $t\to0$, and for an infinite age for $t\to-\infty$. In the uneven rows the initial events lie at $\eta\le0$ and each later event has finitely many of them in its past; without a horizon the expansion belongs to the class \textup{(R)} from $\eta=0$ on, and if $\blur=\infty$ there is never a list. $N_c(r)$, $V(r)$ and $\mathsf G_Z$ are defined in Section~\ref{subsec:criterion}; $c\in\R^d$, $0<\theta<1$, $0<\varkappa<1$ and the unit vector $e$ are fixed; the two inequalities are for large $r$ and $\abs x$. Densities are those of a Poisson process on $\{\eta=0\}$, independent of the later events. The critical density is $\exp(c_*\abs x^q)$ with $q=1/(1-p)$ and $c_*=\bar d(1-p)^q$, for $a=t(\log t)^p$ at late times with $\frac12<p<1$, and $A$ is the constant in $\eta=(\log t)^{1-p}/(1-p)+A$ (Corollary~\ref{cor:uneven}). Figure~\ref{fig:sector} compares a cone with all directions.}
\end{table}

\begin{corollary}[Few initial events]\label{cor:few}
If $c\in\R^d$, $R>0$ and
\begin{equation}\label{eq:unevensum}
\sum_je^{-j}N_c(\rho_j+R)<\infty,
\end{equation}
then $B(c,R)\subset\mathsf G_Z$. If this holds for every $R$, with the same center, then $\mathsf G_Z=\R^d$, and every probability measure is the limiting distribution of an extremal order-invariant measure.
\end{corollary}
A cruder condition is enough if a fixed proportion of the distance is left. Suppose that $N_c(r)\le V(\theta r)$ for some $c$, some $0<\theta<1$ and all large $r$. The path $\mathsf W^x$ is bounded, say $\abs{\mathsf W^x_j-c}\le R$ for all large $j$, with a random $R$. As $\eta(j)\to\infty$, for large $j$
\[
N_{\mathsf W^x_j}(\eta(j))\le N_c(\eta(j)+R)\le V\bigl(\theta(\eta(j)+R)\bigr)\le V(\eta(j))=e^j ,
\]
and again $\mathsf G_Z=\R^d$.

In the other direction, the path $\mathsf W^x$ of the criterion is typically at a distance of order $\sqrt{\sigma(j)}$ from $x$ at level $j$. A beginning that leaves free only a region of this size, at infinitely many levels, forbids the birth.

\begin{proposition}[Confinement]\label{prop:confined}
In each of the following cases almost surely $P$ has no order-invariant measure.
\begin{enumerate}
\item There are an infinite set $\mathcal J$ of integers and numbers $r_j=O(\sqrt{\sigma(j)})$ such that almost surely, for all large $j\in\mathcal J$, every event $(\eta,x)$ of $Q$ with $V\ge1$ whose past contains at most $2e^j$ elements of $Z$ satisfies
\begin{equation}\label{eq:confined}
\abs x+\eta\le\eta(j)+r_j .
\end{equation}
\item $Z$ is a Poisson process on $\{\eta=0\}$ with a locally integrable density $w$, and for some constant $A_0$ and almost all large $\abs x$
\[
w(x)\ge V(\abs x)\exp\bigl(-A_0\sqrt{\log V(\abs x)}\bigr).
\]
\end{enumerate}
\end{proposition}
The two conditions leave a window. It is small when measured in distances, and the criterion decides inside it.

\begin{corollary}[Isotropic beginnings of critical growth]\label{cor:uneven}
Let $a=t(\log t)^p$ from some time on, with $\frac12<p<1$, and put $q=1/(1-p)$ and $c_*=\bar d(1-p)^q$. Let the beginning be a Poisson process on $\{\eta=0\}$ with density $\exp(c\abs x^q)$. The following holds almost surely.
\begin{enumerate}
\item If $c<c_*$, then $\mathsf G_Z=\R^d$. If $c>c_*$, then $\mathsf G_Z=\emptyset$.
\item Let $c=c_*$, and write $\eta=(\log t)^{1-p}/(1-p)+A$ at late times. If $A<0$, then $\mathsf G_Z$ is the open ball $B(0,\abs A)$: the limiting distributions of the extremal order-invariant measures are exactly the probability measures $\beta$ with $\beta(B(0,\abs A))=1$. If $A\ge0$, then $\mathsf G_Z=\emptyset$ and there is no order-invariant measure.
\end{enumerate}
\end{corollary}
The number $A$ has a meaning because the beginning is placed at $\eta=0$. It is the conformal age of the universe at late times, minus the value given by the late formula. For the same late expansion, a beginning during which less conformal time elapses makes $A$ smaller. It leaves fewer initial events in the past of an observer at a given late time; at the critical density this decides, and it even decides where the universe can be born.

If a beginning is heavy on one side only, births can sometimes move away from it.

\begin{proposition}[Half-spaces]\label{prop:half}
In the setting of Corollary~\ref{cor:uneven} let $d\ge2$, let $e$ be a unit vector and let $Z$ be a Poisson process on $\{\eta=0\}$ with density $\exp(c_*\abs x^q)\mathbf 1\{x\cdot e\ge0\}$. Almost surely $P$ carries an order-invariant measure if and only if
\[
A<0,\qquad\text{or}\quad A=0\ \text{ and }\ p>\tfrac34 .
\]
If $A=0$ and $p>\frac34$, then almost surely $\mathsf G_Z=\{-\Lambda e:\Lambda>0\}$.
\end{proposition}
For $d\ge2$ and $A=0$ a beginning that fills a closed half-space with the critical density leaves room for a birth only behind its edge, on one line. The past of an event at distance $\Lambda$ behind the edge reaches a distance smaller by about $\Lambda^2/2h$, $h=\eta(j)$, in the directions along the edge, and this must beat the blur $\sqrt{\sigma}$; the exponents of $1/h$ and $\sqrt\sigma$ agree at $p=\frac34$.

For $d=1$ there is always a birth: if $\Lambda>\abs A+1$, a path from $-\Lambda e$ sees at level $j$ only initial events at distance less than $\eta(j)-A-\frac12$ from the origin for large $j$, and there are fewer than $e^j$ of them.

\begin{corollary}[One-sided beginnings]\label{cor:onesided}
In the setting of Corollary~\ref{cor:uneven} let $e$ be a unit vector and $\varkappa\in(0,1)$. If $Z$ is a Poisson process on $\{\eta=0\}$ with density $\exp(c_*\abs x^q)\mathbf 1\{x\cdot e\ge\varkappa\abs x\}$, then almost surely $P$ carries a faithful order-invariant measure, whatever $A$ is.
\end{corollary}
With the same density in all directions there is none if $A\ge0$. So no condition on the numbers $N_0(r)$ alone can be exact. If the density in all directions is multiplied by the proportion of directions with $x\cdot e\ge\varkappa\abs x$, the numbers $N_0(r)$ have the same law as for the cone. The constant factor changes nothing in the proof of Corollary~\ref{cor:uneven}(2): in the lower bound for $m_j(y)$ that follows~\eqref{eq:critical} it changes the constant in front only. So for $A\ge0$ there is still no birth. Figure~\ref{fig:sector} compares the two beginnings.

\begin{figure}[t]
\centering
\includegraphics{figures/one_sector}
\caption{Two beginnings with equally many initial events within each distance, on average, can have opposite answers. The initial events form a Poisson process on the plane $\eta=0$, with $d=2$; gray says where its density is positive, not its value. Right: the density $\exp(c_*\abs x^q)$ in the sector $x\cdot e\ge\frac12\abs x$, a third of all directions, and zero elsewhere. Left: a third of this density in all directions. The number $N_0(r)$ of initial events in the circle has the same law in both panels, for every $r$. Here $a=t(\log t)^p$ at late times with $\frac12<p<1$, $q=1/(1-p)$, $c_*=3(1-p)^q$, and $\eta=(\log t)^{1-p}/(1-p)+A$ with $A\ge0$ (Corollary~\ref{cor:uneven}). Almost surely there is no list on the left and there is one on the right (Corollary~\ref{cor:onesided} and the remark after it). The criterion also counts initial events around other places, and on the right there are fewer of them on the empty side. To scale; no event is drawn.}
\label{fig:sector}
\end{figure}

Finally, for a family of isotropic beginnings the criterion becomes an integral test.

\begin{proposition}\label{prop:test}
Let $\phi>0$ be a nonincreasing function on some interval $(0,t_0]$ such that $g(v)=\sqrt{2\sigma(v)}\,\phi(\sigma(v))$ is nonincreasing and tends to zero and $\eta+g$ is increasing for large $v$. Let $Z$ be a Poisson process on $\{\eta=0\}$ whose density is a radial function, bounded at the smaller distances and equal to $e^v$ at distance $\eta(v)+g(v)$, $v\ge v_1$. Almost surely $P$ carries an order-invariant measure if and only if
\begin{equation}\label{eq:integral}
\int_0^{t_0}\phi(t)^de^{-\phi(t)^2/2}\,\frac{\dd t}t<\infty .
\end{equation}
In this case $\mathsf G_Z=\{0\}$, and there is exactly one possible limiting distribution, $\delta_0$.
\end{proposition}

The next corollary shows how sharp this test is.

\begin{corollary}\label{cor:lil}
Let $Z$ be a Poisson process as in Proposition~\ref{prop:test}. For $\theta>0$ let $g_\theta(v)=\theta\sqrt{4\sigma(v)\log\log(1/\sigma(v))}$, and let the radial density be $e^v$ at distance $\eta(v)+g_\theta(v)$ for large $v$, and bounded at the smaller distances. If $\theta>1$, almost surely $P$ carries a faithful order-invariant measure. If $\theta\le1$, almost surely it carries none.
\end{corollary}
So the width that decides is that of the law of the iterated logarithm. The curve $\abs x=\sqrt{4t\log\log(1/t)}$, with $t=\sigma(v)$, is the one that Petrovsky found for the heat equation~\cite{Petrovsky}; for $d=1$ the condition~\eqref{eq:integral} is that of his integral test~\cite[Section~5, p.~400]{Petrovsky}, in other variables. It lies between the two widths above, $O(\sqrt{\sigma(j)})$ in Proposition~\ref{prop:confined} and $C\sqrt{\sigma(j)\log j}$ in Corollary~\ref{cor:few}.

When a list exists, the value of the birth blur has a meaning too. This is the subject of the next section.

\section{What the birth blur measures: where the first birth can fall}\label{sec:blur}
For the sprinkling of an expansion that is nearly linear at late times, the birth blur decides whether it can be born one event at a time. For expansions of the class \textup{(R)} with fixed constants, and when it is finite and large, it also says how precisely the place of the first birth can be prescribed. Take the measure $m^{\delta_z}$ of Theorem~\ref{thm:profile}, under which almost all births crowd towards a single position $z$. The very first ones do not know $z$ exactly: in this regime they are scattered about it like a Gaussian cloud whose width is of order $\sqrt\blur$.

In this section the expansion belongs to the class \textup{(R)} with $v_1=1$ in the constants of that class of Section~\ref{subsec:ceilings}. The constants $c,C$ and $\blur_0$ depend on $d$ and on these constants only, and in Section~\ref{subsec:lineages} also on the exponent $\theta$ of the rule introduced there. So the quantitative estimates are uniform over a class of expansions; limits in the number of births or in the level are taken for a fixed expansion, unless we say that the expansion varies in such a class. We write $\delta_z$ for the point mass at $z$, and $q_1,q_2,\dots$ for the positions of the successive births.

\needspace{14\baselineskip}
\subsection{A large blur spreads the first births by a Gaussian}
The next theorem describes this cloud, for any limiting distribution $\beta$ in a ball of radius $\blur$.

\begin{theorem}[First births are nearly Gaussian when the blur is large]\label{thm:firstbirths}
There are $\blur_0$ and $C$, which depend on $d$ and the constants of the class \textup{(R)} only, with the following property. Let $\blur_0\le\blur<\infty$, let $\beta$ be a probability measure supported in a ball of radius $\blur$, and let $j\ge1$. The births $q_1,\dots,q_j$ of the measure $m^\beta$ of Theorem~\ref{thm:profile} can be coupled, given $X$, with independent points $\zeta_1,\dots,\zeta_j$ of law $\beta*G_\blur$ so that
\[
\EE\,m^\beta\Bigl(\max_{i\le j}\abs{q_i-\zeta_i}>C\blur^{2/5}\Bigr)\le C\,j\,\blur^{-1/10}.
\]
\end{theorem}

For $\beta=\delta_z$ the variables $\zeta_i$ are Gaussian with mean $z$ and covariance $2\blur I$. As $\blur\to\infty$ within the class, $(q_1-z)/\sqrt{2\blur}$ therefore converges in law to a standard Gaussian vector, for most sprinklings $X$, and finitely many first births become independent on this scale. The coupling controls a distance in space. For given $X$ the births lie at countably many points, so their law is never close to a Gaussian one in total variation. The factor $2$ comes from the convention $\partial_sG_s=\Delta G_s$.

\emph{Idea.} Up to small errors, the first $e^v$ births fill a known region, whose density is $\beta*G_{\sigma(v)}$. That region is so wide that what lies above the events over a cube is, up to a small proportion, over the same cube. So the next birth falls over this cube with a probability at most proportional to its number of events, and since the probabilities add up to one, there is nearly equality.

\begin{proof}
By translation invariance we may assume that $\beta$ is supported in $B(0,\blur)$. We may also assume $j\le\blur^{1/10}$, since otherwise there is nothing to prove. On the exceptional events below, which have probability at most $C\blur^{-1/10}$, we take the $\zeta_i$ independent of the births. Outside them the finite sets that occur have more than $j$ elements.

\emph{A barrier with a wide foot.} In Lemma~\ref{lem:resting} take $v_0=\blur^{3/10}$ and $\lambda=A\sqrt\blur$ with a large constant $A$. Condition~\eqref{eq:foot} holds: by the bound on $\dd\log\ell/\dd v$, $v\ell(v)^2\le C\int_{v/2}^v\ell^2\le C\blur\le c_1\lambda^2$ for $v\ge2$, and $\sigma(v_0)\le\blur\le v_0^{7/2}$. Also $1\le\lambda\le v_0^2$ if $\blur_0$ is large. Let $v=v_0+1$. Since $\frac1{16}v^4\ge\blur^{6/5}/16>\blur$, we have $\beta_v=\beta$ and $\beta^{\mathrm{far}}(v)=0$ in Theorem~\ref{thm:profile}. Outside an event of probability $Ce^{-cv}$,
\[
\bigl\|\mathrm{law}_j(\nu^{D_v})-\mathrm{law}_j(m^\beta)\bigr\|\le Cj\varepsilon_v\le Cj\blur^{-1/10}.
\]
It remains to study a uniform linear extension of the explicit set $D_v$, the points of $X$ with $V\le e^v\varphi_v$ and
\[
\varphi_v=(1+O(\varepsilon_v))\Bigl(\beta*G_{\sigma(v)}+\frac{\psi_\lambda}{v^2}\Bigr),\qquad\blur-\ell_0^2v\le\sigma(v)\le\blur .
\]

\emph{Cells.} The set $D=D_v$ is wide compared with its height, so few of its relations lead from one place to another. Let $\mathsf L=\blur^{2/5}$, and divide space into half-open cubes $\mathcal Q$ of side $\mathsf L$, with a grid whose origin is uniform in $[0,\mathsf L)^d$ and independent of $X$. The cubes that are not contained in $B(0,\frac12v^4)$ form together one cell $\mathcal Q_\infty$; the other cells are single cubes. Let $\pi(\mathcal Q)=(\beta*G_\blur)(\mathcal Q)$. For a cube $\mathcal Q$ let $\mathcal Q^+$ be the closed cube with the same center and side $\mathsf L+4Cv$. As $\varphi_v\le C$ and $\ell\le\ell_0$, all events of $D$ have height at most $Cv$. By (N4) of Lemma~\ref{lem:counts} those with $\abs{q_x}\le2v^4$ have height at least $-Cv$, and the others have $\eta_x\ge-\frac14\abs{q_x}$. If $y\in D$ is above $x$, then $\abs{q_y-q_x}\le\eta_y-\eta_x$. So the elements of $D$ above an event over a cube $\mathcal Q\ne\mathcal Q_\infty$ lie over $\mathcal Q^+$, and those above an event over $\mathcal Q_\infty$ satisfy $\abs{q_y}\ge\frac18v^4$. The latter are at most $C\blur^{-9/10}e^v$ in number: $v^4\ge\blur^{6/5}$ and $\beta$ is supported in $B(0,\blur)$, so the Gaussian part is negligible, and the floor contributes at most $Ce^v(\lambda v^{-6}+v^{-3})$, by (N1)--(N3).

\emph{One birth.} Let $i<j$, and let $A$ be the set of the first $i$ births of a uniform linear extension of $D$. The rest is a uniform linear extension of $D\setminus A$. By Lemma~\ref{lem:count-local} the next birth is over the cell $\mathcal Q$ with conditional probability $p(\mathcal Q)\le\abs{D\cap\mathcal Q^+}/(\abs D-j)$ if $\mathcal Q\neq\mathcal Q_\infty$, and $p(\mathcal Q_\infty)\le C\blur^{-9/10}$. Both $p$ and $\pi$ have total mass one, so their distance in total variation is $\sum_{\mathcal Q}(p(\mathcal Q)-\pi(\mathcal Q))^+$, and upper bounds for $p$ are enough:
\[
\sum_{\mathcal Q}(p(\mathcal Q)-\pi(\mathcal Q))^+\le\delta_X:=C\blur^{-9/10}+\sum_{\mathcal Q\ne\mathcal Q_\infty}\Bigl(\frac{\abs{D\cap\mathcal Q^+}}{\abs D-j}-\pi(\mathcal Q)\Bigr)^+ .
\]
By (N1) and (N2), $\abs{D\cap\mathcal Q^+}\le e^v\int_{\mathcal Q^+}\varphi_v\dd x+e^{(1-c)v}$ for each of the at most $\blur^C$ cubes, and $\abs D\ge e^v(1-C\varepsilon_v)$ by~\eqref{eq:size}. A point lies in at most $C$ of the sets $\mathcal Q^+$. Therefore
\[
\delta_X\le C\Bigl(\blur^{-9/10}+\varepsilon_v+\int\abs{\varphi_v-\beta*G_\blur}\dd x\Bigr)+\sum_{\mathcal Q}\int_{\mathcal Q^+\setminus\mathcal Q}\beta*G_\blur\dd x .
\]
Here the last sum is over all cubes of the grid, and
\[
\int\abs{\varphi_v-\beta*G_\blur}\dd x\le C\varepsilon_v+\|G_{\sigma(v)}-G_\blur\|_1\le C\varepsilon_v+\frac{Cv}\blur,
\]
because $\|\partial_sG_s\|_1\le C/s$. The mean of the last sum over the origin of the grid is at most $Cv/\mathsf L\le C\blur^{-1/10}$. So $\EE\,\delta_X\le C\blur^{-1/10}$.

\emph{Coupling.} The number $\delta_X$ depends neither on $i$ nor on $A$. So the cells of $q_1,\dots,q_j$ can be coupled, one after the other, with independent cells of law $\pi$, with an error of at most $j\delta_X$. In the cell drawn let $\zeta_i$ have the law $\beta*G_\blur$ conditioned to this cell. Two points in the same cube are at distance at most $\sqrt d\,\mathsf L$, and $\pi(\mathcal Q_\infty)\le C\blur^{-1}$.
\end{proof}

The convergence includes the second moment, on average over the sprinkling.
\begin{proposition}\label{prop:moments}
Let the expansion belong to the class \textup{(R)}. For every $p>0$ there is $C_p$, which depends on $p$, $d$ and the constants of the class \textup{(R)} only, such that for $\blur<\infty$ and $z\in\R^d$
\[
\EE\,\EE_{m^{\delta_z}}\abs{q_1-z}^p\le C_p(1+\blur)^{p/2}.
\]
As $\blur\to\infty$ among expansions with given constants of the class \textup{(R)},
\[
\EE\,\EE_{m^{\delta_z}}\abs{q_1-z}^2\sim2d\,\blur .
\]
\end{proposition}
\begin{proof}
Let $z=0$. We show that for every $P\ge3$ there are $C,c>0$ such that
\begin{equation}\label{eq:first-tail}
\EE\,m^{\delta_0}(\abs{q_1}>R)\le C\bigl(e^{-cR^2/(1+\blur)}+R^{1-P}\bigr)\qquad\text{for }R\ge C(1+\blur)^{1/2}.
\end{equation}
Constants in this proof may depend on $P$. As in Section~\ref{subsec:ceilings} the origin of $\eta$ is chosen so that $V(0)=1$; the positions do not depend on this choice. The first claim follows by integration, with $P>p+1$. The second follows from the first with $p=4$, which makes $\abs{q_1}^2/\blur$ uniformly integrable, and from the convergence in law in Theorem~\ref{thm:firstbirths}, whose constants depend on $d$ and the constants of the class \textup{(R)} only.

\emph{A smaller foot.} Let $\lambda=A(1+\blur)^{1/2}$. In Lemma~\ref{lem:resting} replace $\psi_\lambda/v^2$ by $\psi_\lambda/v^P$. The proof is unchanged, with $K$ and $B$ depending on $P$: on $\{\abs x\le2v^4\}$ the added term is still at least a negative power of $v$, and the gain is
\[
-\frac{P\psi_\lambda}{v^{P+1}}+\frac{\ell^2\Delta\psi_\lambda}{v^P}\le-\frac{(P-\frac12)\psi_\lambda}{v^{P+1}} .
\]
Condition~\eqref{eq:foot} holds for $v_0\ge C(1+\blur)^{1/2}$ if $A$ is large. We write $\varphi_v$ for these barriers with $\beta=\delta_0$ and $D_v$ for the points of $X$ below them. This is a down-set, as in the proof of Theorem~\ref{thm:profile}: for $\abs x\ge2v^4$ the Gaussian term and its derivatives are negligible compared with $\psi_\lambda/v^P$, and $\ell$ is bounded. The region below $\varphi_v$ and that of Theorem~\ref{thm:profile} differ by a mass $O(\varepsilon_ve^v)$. So along the integers the two sets differ by $o(e^v)$ points almost surely, and by Lemma~\ref{lem:compare}(3) uniform linear extensions of $D_Y$ converge to the same measure $m^{\delta_0}$ as $Y\to\infty$ through a sequence of integers.

\emph{Descent.} Let $n=\lfloor c_2R\rfloor$, where $c_2\le1$ is small and depends on $P$, $d$ and the constants of the class \textup{(R)} only, and then let $R\ge C(1+\blur)^{1/2}$ be so large that $n-1$ is an admissible $v_0$. For an integer $Y>n$ order $D_Y$ uniformly, put $q_1=0$ if $D_Y=\varnothing$, and let $A_w$, $w=Y,Y-1,\dots,n$, be the set of points with label at most $e^{w-Y}$. Expectations are now over $X$ and the labels. Let $\mathsf N_w$ be the event that $A_{w'}$ is under $\varphi$ at scale $w'$ for all $w'\ge w$ and that (N4) of Lemma~\ref{lem:counts} holds for the integers $n'\ge n$. The complement of $\mathsf N_n$ has probability at most $Ce^{-cn}$. Let $F_w$ be as in the proof of Theorem~\ref{thm:profile} and $h_w=e^{-w}\EE[\abs{A_w\cap F_w};\mathsf N_w]$. As $\mathsf N_w$ is determined by $X$ and the sets $A_{w'}$, $w'\ge w$, and $\mathsf N_{w-1}\subset\mathsf N_w$, Lemma~\ref{lem:count-local} gives
\[
h_{w-1}\le h_w+e^{-w}\EE\bigl[\abs{A_w\cap(F_{w-1}\setminus F_w)};\mathsf N_w\bigr].
\]
On $\mathsf N_w$ the points counted in the last term lie below $e^{1/w}e^w\varphi_w$ and over a fixed annulus, at distances of order $w^4$ from the origin. As $\sigma(w)\le\blur\le Cw^2$ and $\lambda\le Cw$, the mass of that region is at most $Ce^w(e^{-cw}+w^{-P})$. In the same way $h_Y\le CY^{-P}$. Summing, $h_n\le Cn^{1-P}$.

\emph{The first birth.} On $\mathsf N_n$ no event has $\abs x\ge n$ and $\eta<-\abs x/4$. If $\abs{q_1}>R$, the first birth thus lies in the up-set $U_R=\{\abs x+\eta\ge\frac34R\}$. Given $X$ and the sets $A_w$, $w\ge n$, which determine $\mathsf N_n$, the order of $A_n$ is uniform, so if $\abs{A_n}\ge\frac12e^n$, by Lemma~\ref{lem:count-local} the first birth is in $U_R$ with conditional probability at most $\abs{A_n\cap U_R}/\abs{A_n}$. This lower bound holds except with probability at most $Ce^{-cn}$, since $\abs{A_n}$ is binomial given the Poisson variable $\abs{D_Y}$, hence itself a Poisson variable, of mean $(1+o(1))e^n$ uniformly in $Y$. On $\mathsf N_n$ a point of $A_n$ outside $F_n$ has $\abs x\le n^4$ and height at most $C(n+\log n)\le\frac14R$, if $c_2$ is small; if it is in $U_R$, it has $\abs x\ge\frac12R$. So
\[
\begin{aligned}
\PP(\abs{q_1}>R)&\le Ce^{-cn}+2h_n+C\int_{\abs x\ge R/2}\varphi_n\dd x\\
&\le C\bigl(e^{-cn}+n^{1-P}+e^{-cR^2/(1+\blur)}+n^{-P}\bigr).
\end{aligned}
\]
Let $Y\to\infty$. This is~\eqref{eq:first-tail}.
\end{proof}

\subsection{The blur that remains after many births}
The next statement holds for each fixed universe of the class \textup{(R)} with $\blur<\infty$. It says that the remaining blur can be read at every scale.

\begin{proposition}\label{prop:scales}
Almost surely, for all $z\in\R^d$, under $m^{\delta_z}$ almost surely
\[
\frac1k\sum_{i\le k}f\Bigl(\frac{q_i-z}{\sqrt{2\blur(\log k,\infty)}}\Bigr)\longrightarrow\EE f(\mathsf Z)\qquad(k\to\infty)
\]
for every bounded continuous $f$, where $\mathsf Z$ is a standard Gaussian vector of $\R^d$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:profile} the set $\Xi_k$ may be replaced by $D_v$ with $v=\log k$. Let $\sigma=\sigma(v)$ and let $\mathcal Q$ be one of the cubes of side $\delta\sqrt\sigma$ of a fixed grid scaled by $\sqrt\sigma$ about $z$, at distance at most $M\sqrt\sigma$ from $z$. By (N1) and (N2) of Lemma~\ref{lem:counts} the number of points of $D_v$ over $\mathcal Q$ is
\[
e^v\int_{\mathcal Q}\varphi_v\dd x+O(e^{(1-c)v})=e^v\Bigl(\int_{\mathcal Q}G_\sigma(x-z)\dd x+o(1)\Bigr),
\]
since $\psi_\lambda/v^2$ has mass $1/v^2$. The integral does not depend on $v$. Let $v\to\infty$, then $\delta\to0$ and $M\to\infty$.
\end{proof}

So $\blur(\log k,\infty)$ is the blur of the first $k$ births. It tends to zero as $k\to\infty$, in accordance with the convergence of the frequencies to $\delta_z$, and it equals $\blur$ at $k=1$. The proposition holds as $k\to\infty$ and Theorem~\ref{thm:firstbirths} as $\blur\to\infty$; between them they describe both ends of the same family of Gaussian laws.

\needspace{8\baselineskip}
\Needspace*{13\baselineskip}
\subsection{How precisely the first birth can be placed in advance}
If $\blur$ is large, a first birth is unlikely to fall in a given place, whatever the order-invariant measure. The bound of Theorem~\ref{thm:escape} is of the right order.

\begin{theorem}[The blur as a limit of precision]\label{thm:order}
For $J\ge2$ and $r>0$ let $s_J(r)$ be the supremum of $p_D(B(0,r))$ over the finite down-sets $D\subset X$ with at least $e^J$ elements. Whether $\blur$ is finite or not,
\[
c\,\min\Bigl(1,\frac r{\sqrt{\blur(0,J)}}\Bigr)^d\le\EE\,s_J(r)\le C\,\min\Bigl(1,\frac r{\sqrt{\blur(0,J)}}\Bigr)^d .
\]
If $\blur<\infty$, then
\[
\begin{aligned}
c\,\min\Bigl(1,\frac r{\sqrt\blur}\Bigr)^d&\le\sup_z\EE\,m^{\delta_z}(\abs{q_1}\le r)\\
&\le\EE\,\sup_m m(\abs{q_1}\le r)\le C\,\min\Bigl(1,\frac r{\sqrt\blur}\Bigr)^d,
\end{aligned}
\]
where the second supremum is over all order-invariant measures of $X$, and its mean is understood as an outer expectation.
\end{theorem}
\emph{Idea.} The upper bounds are those of Theorem~\ref{thm:escape}. For the lower bounds we average the measures $m^{\delta_z}$ over the center $z$: on average the first birth has probability at least $\frac12$ to lie in a ball of radius of order $\sqrt\blur$, so that some ball of radius $r$ receives at least its share. For finite sets, the expansion is changed at very late times, so that its blur becomes finite and comparable to $\blur(0,J)$.
\begin{proof}
\emph{Upper bounds.} The first is Theorem~\ref{thm:escape}. For the second, conditioning on $\Xi_k$ gives $m(\abs{q_1}\le r)\le s_J(r)$ for all $J$; let $J\to\infty$.

\emph{A bounded region about $z$.} We claim that there is $\rho=C\sqrt\blur$ such that, if $\blur<\infty$,
\begin{equation}\label{eq:tight}
\EE\,m^{\delta_0}(\abs{q_1}\le\rho)\ge\tfrac12 .
\end{equation}
Note that $\blur\ge c$, because $\ell\ge c$ on $[1,2]$. If $\blur\ge\blur_0'$ with $\blur_0'$ large, \eqref{eq:tight} follows from Theorem~\ref{thm:firstbirths}. If $\blur\le\blur_0'$, then~\eqref{eq:foot} holds with constants $v_0$ and $\lambda$ that depend on the class only. Take $v\ge v_0+1$, again depending on the class only, so large that $n_X\le v$ with probability at least $\frac78$, that $C\varepsilon_v\le\frac18$ in~\eqref{eq:profile-rate}, and that $D_v\neq\varnothing$ with probability at least $\frac{15}{16}$. The mean number of points of $D_v$ outside $B(0,\rho)$ is at most $\frac1{16}$ if $\rho$ is a large constant. So the first birth of $D_v$ is in $B(0,\rho)$ with probability at least $\frac78$, and~\eqref{eq:tight} follows.

\emph{Averaging.} Let $\mathsf F(B)=\EE\,m^{\delta_0}(q_1\in B)$. By equivariance $\EE\,m^{\delta_z}(\abs{q_1}\le r)=\mathsf F(B(-z,r))$. For $r\le\rho$,
\[
\int_{\abs y\le2\rho}\mathsf F(B(y,r))\dd y\ge\abs{B(0,r)}\,\mathsf F(B(0,\rho))\ge\tfrac12\abs{B(0,r)},
\]
so $\mathsf F(B(y,r))\ge c(r/\rho)^d$ for some $y$. For $r\ge\rho$ take $z=0$.

\emph{Finite sets.} By the monotonicity of $s_J$ in $J$ and the bounds $c\le\blur(0,J)\le\ell_0^2J$ it is enough to consider $J\ge J_0$, a constant. We change the expansion at very late times, so that its blur becomes finite and comparable to $\blur(0,J)$ while the levels that matter stay the same. Let $\tilde\ell=\ell$ up to the level $2J$ and $\tilde\ell(v)=\ell(2J)(2J/v)^{C_0+1}$ beyond. This defines an expansion of the class \textup{(R)} whose constants are controlled by those of the class. Its birth blur $\tilde\blur$ is finite and comparable to $\blur(0,J)$, because $J\ell(J)^2\le C\blur(0,J)$. Couple the two sprinklings so that they agree below the level $2J$, and let $\tilde D$ be the set $D_{J+1}$ of Section~\ref{subsec:profile} for the new expansion and $\beta=\delta_0$. As $\tilde\sigma(J+1)\ge cJ\ell(J)^2\ge J^{-C}$, the barrier is at most $J^C$ at scale $J+1$. So all events of $\tilde D$ are below the level $J+1+C\log J\le2J$, and $\tilde D$ is a down-set of $X$. With probability close to one it has at least $e^J$ elements, and by~\eqref{eq:profile-rate} its first birth has nearly the law of that of $m^{\delta_0}$ in the new universe; here $J+1\ge v_0+1$ since $J\ge c\,\tilde\blur$ is large if $\tilde\blur$ is. Let $p^\circ=p_{\tilde D}$ if $\abs{\tilde D}\ge e^J$ and $p^\circ=0$ otherwise. Then~\eqref{eq:tight} holds for $p^\circ$, with $\frac14$ in place of $\frac12$ and $\rho=C\sqrt{\blur(0,J)}$. The averaging argument, applied to the measure $\EE\,p^\circ$ and to the translates of this construction, gives for each $r>0$ a $z$ for which the mean of $p^\circ(B(-z,r))$ is at least $c\min(1,r/\rho)^d$. As $\tilde D$ is admissible in $s_J$ when $p^\circ\ne0$, this is the lower bound.
\end{proof}

The case of a slightly superlinear expansion shows how the escape sets in.

\begin{corollary}\label{cor:rates}
Let $a(t)=t(\log(e+t))^p$ with $0\le p\le1$, and let $B$ be a fixed ball. Let $s(N)$ be the mean of the largest probability that the first birth of $D$ is in $B$, over the finite down-sets $D\subset X$ with at least $N$ elements. As $N\to\infty$ for fixed $p$, up to constant factors,
\[
s(N)\asymp(\log N)^{-(1-2p)d/2}\ \ (p<\tfrac12),\qquad s(N)\asymp(\log\log N)^{-d/2}\ \ (p=\tfrac12).
\]
If $p>\frac12$, $s(N)$ has a positive limit, which is of order $(p-\frac12)^{d/2}$ as $p\downarrow\frac12$. In the last regime the first birth of $m^{\delta_z}$ satisfies $(q_1-z)\sqrt{(d+1)(p-\frac12)}\to N(0,I)$ in law, in probability with respect to $X$.
\end{corollary}
For $d=1$ and $p=0$ this is the quadrant, with the order $(\log N)^{-1/2}$. The exponent $\frac12$ was suggested by a heuristic argument for one family of sets in~\cite[Remark~13.25]{VignaliA}. The two rates, a power of $\log N$ and a power of $\log\log N$, also occur in the local limit theorem for random walks with relocations~\cite[Theorem~3]{MaillerUribe}.
\begin{proof}
Here $\bar d=d+1$ again. By Lemma~\ref{lem:reading}, $\ell(v)^2=\bar d^{\,2p-2}v^{-2p}\bigl(1+O(\frac{\log v}v)\bigr)$, uniformly in $p\in[0,1]$, since $v=\bar d\log t+O(\log\log t)$; on bounded sets of levels $\ell$ and $\dd\log\ell/\dd v$ are continuous in $p$, and $\ell=V/a^{\bar d}\le t/a\le1$ at all levels, because $a$ is increasing and $V\le ta^d$. So the constants of the class \textup{(R)} are uniform, and
\begin{align*}
\blur(0,J)&\asymp J^{1-2p}\ (p<\tfrac12),\qquad\blur(0,J)\asymp\log J\ (p=\tfrac12),\\
\blur&=\frac{\bar d^{\,2p-2}}{2p-1}+O(1)\ (p>\tfrac12).
\end{align*}
As $p\downarrow\frac12$, $2\blur=(1+o(1))/(\bar d(p-\frac12))$. More precisely, uniformly for $p$ in compact subsets of $(0,1)$,
\[
\blur(0,J)=\bar d^{\,2p-2}\,\log J\,\frac{e^u-1}u+O(1),\qquad u=(1-2p)\log J,
\]
where the quotient is $1$ for $u=0$,
so the three regimes merge where $\abs{p-\frac12}$ is of order $1/\log J$. Apply Theorems~\ref{thm:order} and~\ref{thm:firstbirths} with $J=\log N$.
\end{proof}

\subsection{What the blur does not measure}\label{subsec:notmeasured}
\emph{A Gaussian law, not a variance.} The variance of $q_1-z$ is not what the birth blur is defined by, although Proposition~\ref{prop:moments} relates the two when $\blur\to\infty$. ``Width'' refers to the law of the first births on the scale $\sqrt\blur$, not to a standard deviation.

\emph{The class matters.} The constants depend on $d$, on the constants in $\abs{\dd\log\ell/\dd v}\le C/v$, on a lower bound for $\ell$ at the level $v=1$ and on an upper bound at all times. For $d=1$ let $1/\ell=(1+v)^{3/4}$ for $v\ge0$, $1/\ell=\epsilon$ for $v\le-1$, with a smooth interpolation. All these universes have $\blur=2$. Yet the mean number of minimal events per unit length tends to zero as $\epsilon\to0$: those with level at most $-1$ contribute at most $\epsilon/2$. The past of any other point has mass at least $c/\epsilon$, and at a level $v\ge1$ at least $c/\epsilon+ce^v(1+v)^{-3/4}$, so by the Mecke formula these contribute $O(e^{-c/\epsilon})$. So the first births escape. What happens before the first events is not seen by $\blur$.

\emph{A mean over sprinklings.} Theorem~\ref{thm:order} is about a ball fixed in advance. It does not bound the best localization that one could obtain by choosing the ball after having seen $X$.

\emph{A comoving length.} The width $\sqrt\blur$ is measured in comoving units. To compare it with a physical length one must multiply by the scale factor at the time considered.

\subsection{A place chosen after seeing the sprinkling}
For a bounded set $K\subset\R^d$ and $r>0$ let $\mathsf L_K=\sup_{z\in K}\sup_mm(\abs{q_1-z}\le r)$, where $m$ runs over the order-invariant measures of $X$.

\begin{proposition}\label{prop:chosen-ball}
Let the expansion belong to the class \textup{(R)} with $\blur<\infty$, and let $r>0$. Almost surely:
\begin{enumerate}
\item for a ball chosen after the sprinkling, over all of space, there is no bound: $\sup_K\mathsf L_K=1$;
\item if $K$ is compact and not empty, $\mathsf L_K$ is attained by some $z$ and $m$, and it is the limit as $n\to\infty$ of the maximum of $p_D(\bar B(z,r))$ over $z\in K$ and the down-sets $D$ with $n$ elements;
\item if there is no horizon, $\mathsf L_K<1$ for every compact $K$, but for a given nonempty $K$ no bound below one that is not random holds almost surely; if there is one and $K$ is compact and not empty, $\mathsf L_K=1$ if and only if there are $z\in K$ and a point $\zeta\in\R^d$ such that every minimal event $y$ with $\zeta\in\mathbb B_y$ has $\abs{x_y-z}\le r$.
\end{enumerate}
\end{proposition}
Part~(1) does not contradict Theorems~\ref{thm:escape} and~\ref{thm:order}, where the ball is fixed in advance. Somewhere in infinite space the sprinkling happens to leave an isolated place to begin. In~(3), $\mathbb B_y$ is the open ball of Proposition~\ref{cor:pure}(3).

\begin{lemma}\label{lem:local-compact}
Let $P$ be as in Lemma~\ref{lem:delete} and let $F$ be a finite set of minimal elements. Then
\[
\sup_mm(x_1\in F)=\lim_{n\to\infty}\sup\{p_D(F):D\text{ a down-set},\ \abs D=n\},
\]
where the left side is zero if there is no order-invariant measure. If the limit is positive, the supremum is attained.
\end{lemma}
\begin{proof}
The suprema on the right are nonincreasing in $n$, because $p_D(F)$ is an average of $p_{D'}(F)$ over the first $n$ elements $D'$ of a uniform linear extension of $D$, $\abs D=n+1$. In the same way $m(x_1\in F)=\EE\,p_{\Xi_n}(F)$, and ``$\le$'' follows. Let the limit be positive. Take nearly optimal sets $D_n$ and a limit $(\xi_i)$ as in Lemma~\ref{lem:delete}. The set $\{\xi_1\in F\}$ is open and closed, so $\PP(\xi_1\in F)$ is the limit. For $\rho>0$ let $m_\rho$ be the law of the sequence of the finite terms given the value of $\rho$. Given this value, the place $1$ is finite with probability $\rho$, independently of this sequence, so
\[
\PP(\xi_1\in F)=\EE\bigl[\rho\,m_\rho(x_1\in F);\rho>0\bigr]\le\sup_mm(x_1\in F)\le\PP(\xi_1\in F).
\]
So equality holds, $\rho=1$ almost surely, and almost every $m_\rho$ attains the supremum.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:chosen-ball}]
\emph{(2)} We check the hypothesis of Lemma~\ref{lem:local-compact}. The successors of level at most $v$, $v\ge1$, of a given event lie over a ball about the origin of radius $C'(1+v)$, as $\ell$ is bounded; here $C'$ depends on the event, but may be chosen the same for all events of a bounded region of spacetime. Countably many such regions suffice. The past of an event of level $v$ contains a region of mass at least $ce^vv^{-C}$ near it. By the Mecke formula the mean number of $y$ of level at least $v_0$, $v$ being the level of $y$, over the ball of radius $C'(1+v)$, whose past has at most $k$ elements is at most $C_k\int_{v_0}^\infty(1+v)^de^{v}\exp(-ce^vv^{-C})\,(e^vv^C)^k\dd v<\infty$. Only finitely many minimal events lie over a bounded set, so for $z\in K$ the set $F_z$ of the minimal events over $\bar B(z,r)$ takes finitely many values, and the lemma applies to each. For given $n$ the maximum exists, because $p_D(F_z)$ is a fraction with denominator at most $n!$. If the limit is zero, every choice attains it; order-invariant measures exist by Theorem~\ref{thm:threshold}.

\emph{(3)} The absence of a bound that is not random follows from the proof of~(1): there we show that for every $\epsilon>0$ and a ball centered at the origin, hence at any given point of $K$, $\mathsf L_K\ge1-\epsilon$ with positive probability. Let $\mathsf L_K=1$. By~(2) there are $z$ and $m$ with $m(x_1\in F_z)=1$. By Lemma~\ref{lem:BL}(3) we may take $m$ extremal. If a minimal event $y$ is born with positive probability under $m$, then $m(x_1=y)>0$: for some $n$ it belongs to $\Xi_n$ with positive probability, and given $\Xi_n$ it is first with probability at least $1/n$, by~\eqref{eq:contraction}. So no minimal event outside $F_z$ is ever born. There are such events, by ergodicity. Without a horizon every event is born (Corollary~\ref{cor:nopartial}), a contradiction. Suppose that there is a horizon. As $m$ is extremal, the set $\mathsf B$ of the events that are born is not random, and $m$ is an order-invariant measure of the ordered set $\mathsf B$. By Lemma~\ref{lem:BL}(2), applied to $\mathsf B$, this set contains an infinite chain. Its positions converge to a point $\zeta$, because its total conformal length is finite, and its heights tend to $\eta_+$: otherwise the chain would be contained in the past of a point of spacetime, which has finitely many events. If $y$ is minimal and $\zeta\in\mathbb B_y$, then late elements of the chain are above $y$, so $y$ is born and $y\in F_z$. Conversely, if $\zeta$ has the stated property, the minimal events outside $F_z$ are never born under $m^{\delta_\zeta}$, by Proposition~\ref{cor:pure}(3), and $m^{\delta_\zeta}(x_1\in F_z)=1$.

\emph{(1)} Let $m=m^{\delta_0}$, let $v$ be large, define $\eta_a$ by $V(\eta_a)=e^v/v$, and put
\[
\mathsf Z=\{\eta\le\eta_a,\ \abs x\le r+\eta_a-\eta\},\qquad\mathsf I=\{\eta>\eta_a,\ \abs x+\eta-\eta_a<r\}.
\]
Let $Q=X\setminus\mathsf Z$. The past of a point of $\mathsf I$ lies in $\mathsf I\cup\mathsf Z$, and that of a point of $\mathsf Z$ in $\mathsf Z$. So $X\cap\mathsf I$ is a down-set of $Q$, over the ball $B(0,r)$. The region $\mathsf Z$ has finite volume, like the integral in~\eqref{eq:lowtail}, so $X\cap\mathsf Z$ is finite. For $Y\ge v$ let $D_Y=D_Y^{\delta_0}$ and $D_Y^-=D_Y\setminus\mathsf Z$. This is an up-set of $D_Y$ and a down-set of $Q$, and it is a function of $Q$ only.

Let $Y\ge v+\frac12$ and $\tau=e^{v-Y}$, and write $A_\tau$ and $A_\tau^-$ for the sets of labels at most $\tau$ under $\PP_{D_Y}$ and $\PP_{D_Y^-}$. We put $p_\varnothing(\mathsf I)=0$. By Lemma~\ref{lem:compare}(4) $\EE\abs{A^-_\tau\cap\mathsf I}\ge\EE\abs{A_\tau\cap\mathsf I}$. By~\eqref{eq:filling} and the bound for $\EE h_v$ before it, $\EE\abs{A_\tau\triangle D_v}\le C\varepsilon_ve^v$ if $v\ge n_X$, uniformly in $Y$. Moreover $\abs{D_v\setminus\mathsf I}=o(e^v)$ in probability as $v\to\infty$. Indeed $\varphi_v$ has mass $1+o(1)$ and all but $o(1)$ of it within distance $r/2$ of the origin, as $\sigma(v)\to0$; the events of $D_v$ there with $\eta\le\eta_a$ have mean number $O(e^v/v)$; and the others exceed $\eta_a$ by at most $C\ell(v)\log v$, which tends to zero because $v\ell(v)^2$ does. Finally $\abs{A^-_\tau}$ is binomial of mean $\tau\abs{D_Y^-}\le(1+o(1))e^v$. So $\EE\abs{A^-_\tau\setminus\mathsf I}=o(e^v)$ and $\abs{A_\tau^-}\ge\frac12e^v$ with probability $1-o(1)$. Where $A_\tau^-$ is not empty, the first birth of $D_Y^-$ is the first one of $A_\tau^-$, whose order is uniform, and $A_\tau^-\cap\mathsf I$ is a down-set of it. By~\eqref{eq:contraction}
\begin{equation}\label{eq:isolated}
p_{D_Y^-}(\mathsf I)\ge1-2e^{-v}\EE\abs{A_\tau^-\setminus\mathsf I}-\PP\bigl(\abs{A^-_\tau}<\tfrac12e^v\bigr)=1-o(1),
\end{equation}
where, for all integers $Y\ge v+\frac12$ at once, $o(1)$ is at most a quantity that does not depend on $Y$ and tends to zero in probability with respect to $X$ as $v\to\infty$: the bounds above have this property.

Given $\epsilon>0$, choose $v$ such that the event $\mathsf S=\{\liminf_{Y\to\infty}p_{D_Y^-}(\mathsf I)\ge1-\epsilon\}$, with $Y\in\N$, has probability at least $\frac12$. It depends on $Q$ only, so it is independent of $X\cap\mathsf Z$, which is empty with positive probability. On the intersection of the two events $D_Y^-=D_Y$, and $p_{D_Y}(\mathsf I)\to m(x_1\in\mathsf I)$ by Theorem~\ref{thm:profile}. So with positive probability $m(\abs{q_1}\le r)\ge1-\epsilon$. By ergodicity under $\Z^d$ there is almost surely a $z\in\Z^d$ about which this holds, with $m^{\delta_z}$ in place of $m$. Take $\epsilon=1/j$, $j=2,3,\dots$
\end{proof}

\subsection{Lines of ancestors diffuse, with the blur as their clock}\label{subsec:lineages}
Two Gaussian laws have been found. For $m^{\delta_z}$ and large $\blur$, finitely many first births, centered at $z$ and divided by $\sqrt{2\blur}$, are nearly independent standard Gaussian vectors. For a given universe, the empirical law of the first $k$ births on the scale $\sqrt{2\blur(\log k,\infty)}$ tends to the same Gaussian law as $k\to\infty$. These are the laws at single times of a diffusion with covariance $2\blur(v,\infty)I$ at level $v$. But the sequence $q_1,q_2,\dots$ is not a path of it: by Theorem~\ref{thm:firstbirths}, $q_1$ and $q_2$ are asymptotically independent and at a distance of order $\sqrt\blur$ from each other. A path is found by following one birth back to its ancestors, once a rule has been fixed that selects one parent for each event.

For $y\in X$ let $n(y)$ be the number of $y'\in X$ with $y'\preceq y$. Fix $0\le\theta<1$. Given $X$, let every non-minimal $x\in X$ choose, independently of the other events and of the births, one \emph{parent} $y\prec x$ with probability proportional to $n(y)^{-\theta}$. For $\theta=0$ the parent is a uniformly random predecessor. \label{ix:lin}The \emph{lineage} of $x$ is the sequence $x,\ \mathrm{parent}(x),\ \mathrm{parent}(\mathrm{parent}(x)),\dots$; it ends at a minimal event, its \emph{root}. Along the lineage of an event that is born, each event was born before the previous one. We read it with the clock of the births: $\pi_u(x)$ is the first event of the lineage of $x$ that is among the first $\lfloor e^u\rfloor$ births (the root if there is none), and $Z_u(x)\in\R^d$ is its position. As functions of the level these positions are step functions. We take them right-continuous in $\tau$ below, and convergence in law of such processes is meant in the Skorokhod $J_1$ topology on compact intervals. Since the limits are continuous, this amounts to uniform convergence on compact intervals.

\begin{theorem}[Lineages diffuse]\label{thm:lineages}
Let the expansion belong to the class \textup{(R)} with $\blur<\infty$. Almost surely, for all $z\in\R^d$, for $m^{\delta_z}$-almost every sequence of births, the following holds. Let $x_1,\dots,x_m$ be chosen uniformly among the first $\lfloor e^w\rfloor$ births, independently of each other and of the choice of the parents, and let $u\to\infty$ and $w\ge w(u)$, where $w(u)$ is large enough, depending on $X$, $z$ and the births. For $\tau\in(0,1]$ let $u_\tau\ge u$ be the level with $\blur(u_\tau,\infty)=\tau\,\blur(u,\infty)$. Then
\[
\Bigl(\frac{Z_{u_\tau}(x_i)-z}{\sqrt{\blur(u,\infty)}}\Bigr)_{0<\tau\le1,\ i\le m}\longrightarrow\Bigl(\frac1{\sqrt{1-\theta}}\,W_i(\tau)\Bigr)_{0<\tau\le1,\ i\le m}
\]
in law, on compact subsets of $(0,1]$, where $W_1,\dots,W_m$ are independent standard Brownian motions of $\R^d$.
\end{theorem}
The only randomness left is the choice of the parents and of the $x_i$. In the limit $u\to\infty$, on the scale $\sqrt{\blur(u,\infty)}$, a lineage seen from level $\infty$ downwards is a diffusion that starts at $z$. Back on the comoving scale, the covariance of the limit law at level $v$ is $(1-\theta)^{-1}\blur(v,\infty)I$. This concerns limit laws at late levels, not the covariance of $Z_v$ at a fixed level.

\begin{corollary}\label{cor:half}
\textup{(1)} For $\theta=\frac12$ the lineage of a typical birth converges, in the sense of the theorem, to the diffusion with covariances $2\blur(v,\infty)I$. \textup{(2)} Among the rules $n(y)^{-\theta}$, $0\le\theta<1$, the value $\theta=\frac12$ is the only one for which ancestors look like births: for which, as $u\to\infty$, $Z_u(x_1)$ has the same limit law on the scale $\sqrt{\blur(u,\infty)}$ as the position of a uniformly random one of the first $\lfloor e^u\rfloor$ births.
\end{corollary}
\begin{proof}
For~(1) put $\theta=\frac12$ in Theorem~\ref{thm:lineages}. For~(2) take $\tau=1$ there and compare with Proposition~\ref{prop:scales}: about the same point $z$, the position of a uniformly random one of the first $n$ births has the covariance $2I$ in the limit, on the scale $\sqrt{\blur(\log n,\infty)}$, and for $n=\lfloor e^u\rfloor$ this is asymptotic to $\sqrt{\blur(u,\infty)}$.
\end{proof}

When $\blur$ is large, one can condition such a path to pass through a given early birth. This is a second experiment. In Theorem~\ref{thm:lineages} the sprinkling and the births are given, the lines share one choice of parents and are cut at a number of births. Here the law is averaged over the sprinkling and the births, the lines are drawn independently, and they are cut at a level of spacetime. Fix $z\in\R^d$. Given $X$ and the births of $m^{\delta_z}$, let $L_1,\dots,L_m$ be independent, $L_j$ being the lineage of a uniformly random one of the first $\lfloor e^w\rfloor$ births, conditioned to contain the $j$-th birth. The \emph{level} of an event $y$ is $\log V(\eta_y)$. For $0<\tau<1$ let $Y_j(\tau)$ be the position of the first event of $L_j$ of level at most $v$, where $\blur(v,\infty)=\tau\blur$, or of the root if there is none. Let $Y_j(0)$ be the position of the starting point, and put $Y_j(1)=q_j$. Again we take $Y_j$ right-continuous on $[0,1)$. (The root is needed only for $\tau$ near $1$: $L_j$ contains the $j$-th birth, whose level is $o(\blur)$ and lies below that of any fixed $\tau<1$ with probability tending to one.)

\begin{theorem}[Lineages through the first birth]\label{thm:through}
Let $\blur\to\infty$ within a class of expansions with $v_1=1$ and fixed constants of the class \textup{(R)}, and let $w\ge w(X,q_1,q_2,\dots)$ be large enough. Then the processes $\bigl((Y_j(\tau)-z)/\sqrt\blur\bigr)_{0\le\tau\le1}$, $j\le m$, converge in law, under the joint law of $X$, the births and the lineages, on compact subsets of $[0,1)$ and jointly with their values at $\tau=1$, to independent copies of
\[
\tau\,\sqrt2\,\mathsf Z+\frac1{\sqrt{1-\theta}}\bigl(W(\tau)-\tau W(1)\bigr),
\]
where $\mathsf Z$ is a standard Gaussian vector independent of the Brownian motion $W$. The covariance at $\tau$ is $\bigl(2\tau^2+\frac{\tau(1-\tau)}{1-\theta}\bigr)I$. For $\theta=\frac12$, and for no other $\theta\in[0,1)$, the limit is $\sqrt2$ times a Brownian motion.
\end{theorem}
So, as $\blur\to\infty$ and on the scale $\sqrt\blur$, a line of ancestors conditioned to pass through the first birth has asymptotically, on every interval $[0,\tau_0]$ with $\tau_0<1$ and jointly with its end point, the law of the diffusion with covariances $2\blur(v,\infty)I$ if $\theta=\frac12$. For the other values of $\theta$ the limit is a Gaussian process that has the covariance of this diffusion at both ends only. The law and the independence of the end points come from Theorem~\ref{thm:firstbirths}; the lines themselves were drawn independently, and we do not treat several lines that share one choice of parents.

\emph{Idea of the proofs}, which are in Appendix~\ref{app:lineages}. A lineage forgets its microscopic surroundings, because each step goes back by a number of levels that stays of order one, with exponential tails, and chooses among an enormous number of predecessors. A step from level $v$ is therefore nearly a step in a continuum in which the density decreases as $e^{-r}$ at $r$ levels below $v$, while the light cone has radius $r\ell(v)$ there. The choice has no preferred direction, and the ratio of the variance of a step to the number of levels is $\ell(v)^2$ times a constant. Summing over levels gives $\blur$. For the second theorem one shows that the probability to pass through a given early event $y$ depends on a distant starting point only through a Gaussian factor, so that conditioning on $y$ produces a Brownian bridge.

\emph{What is and what is not canonical.} The parents are chosen with the causal order alone, but the rule is ours; the births do not impose it. For a uniformly random predecessor ($\theta=0$) the covariance of the limit law is $\blur(v,\infty)I$, with constant one in every dimension: the birth blur is the clock of this limiting diffusion. The rule $\theta=\frac12$ gives the factor $2$ of the births, again in every dimension, and it is the only power that does. Other rules can presumably be tuned to the same constant.

The method is known. The ancestral line of an individual in the stationary discrete-time contact process is a random walk in a random environment, and it satisfies a central limit theorem for almost every environment~\cite{BCDG}; in deterministic scaling limits of models of locally regulated populations, whose density varies in space and time, an ancestral line is a diffusion whose coefficients depend on this density~\cite{EKLRT}. In random recursive trees in which the $i$-th vertex has weight $i^\alpha$, $\alpha>-1$, the logarithm of the age is the clock, and the weights multiply it by $1+\alpha$, because the index of the parent of the $n$-th vertex is close to $nU^{1/(1+\alpha)}$ with $U$ uniform on $[0,1]$; the number of ancestors of the $n$-th vertex is in law a sum of independent indicators, by~\cite[Corollary~8]{MaillerUribe} applied to its parent in the tree with $n-1$ vertices, and clocks for two families of memory kernels are found in the same article. What we use of the present setting is that the clock is $\blur$ and that the lines can be tied to the births.

\part{The limits of the answer}\label{part:limits}
\section{No critical expansion, and no reliable verdict in finite time}\label{sec:limits}
For expansions that are nearly linear at late times the finiteness of $\int^\infty t\,a^{-2}\dd t$ decides whether the universe can be born one event at a time (Proposition~\ref{prop:tdta}). We show that this criterion cannot be replaced by a comparison with one expansion, and that no observation up to a finite time can decide it.

\subsection{No single expansion separates the two cases}
Is there one expansion $f(t)$ that separates the universes that can be born one event at a time from the others? For $t(\log t)^p$ the answer is $p=\frac12$. Among all expansions of the class \textup{(R)}, none exists. This is the counterpart of a classical fact about series: no series separates the convergent ones from the divergent ones; see~\cite{Knopp} for the classical discussion.

For $0<\epsilon\le\frac1{16}$ fix $\ell_0>0$ and let $\mathcal S_\epsilon$ be the class of expansions with $\ell(v)=\ell_0$ for $v\le v_0=4\bar d$ and
\[
\ell(v)=\ell_0\exp\Bigl(-\int_{v_0}^vs(u)\frac{\dd u}u\Bigr)\qquad(v\ge v_0),
\]
where $s$ takes values in $[\frac12-\epsilon,\frac12+\epsilon]$ and is Lipschitz with constant $2\epsilon$. All of them belong to the class \textup{(R)} and have the same beginning. They have no horizon, accelerate for $v>v_0$, and by~\eqref{eq:aequiv} stay, for all large $t$, between $ct(\log t)^{1/2-\epsilon}$ and $Ct(\log t)^{1/2+\epsilon}$; here $t$ is counted from the beginning. For the acceleration, $\bar d\dot a=(1+s/v)/\ell$ is strictly increasing: its logarithm has almost everywhere the derivative $s/v+(s'/v-s/v^2)/(1+s/v)>0$.

\begin{theorem}[No threshold function]\label{thm:noborder}
Let $f:(0,\infty)\to(0,\infty)$ be any function. In $\mathcal S_\epsilon$ there is
\begin{enumerate}
\item either an expansion with $\blur=\infty$ and $a/f\to\infty$, or one with $\blur<\infty$ and $\liminf a/f=0$;
\item either an expansion with $\blur<\infty$ and $a/f\to0$, or one with $\blur=\infty$ and $\limsup a/f=\infty$.
\end{enumerate}
\end{theorem}
Consequently no function $f$ satisfies, for all $a\in\mathcal S_\epsilon$, an equivalence between $\blur<\infty$ and one of the conditions $a/f\to\infty$, $\liminf a/f>0$, or $a\ge f$ eventually; nor between $\blur=\infty$ and $a/f\to0$, $\limsup a/f<\infty$, or $a\le f$ eventually. In words: whatever $f$ is, to lie far above $f$ does not ensure a list, or to have a list does not ensure staying above some multiple of $f$; and the same with the two sides exchanged.

\begin{lemma}\label{lem:dictionary}
Let $\theta=2^{-2\epsilon}$, and let $(c_j)_{j\ge0}$ be positive with $\theta\le c_{j+1}/c_j\le\theta^{-1}$; we call it \emph{slow}. There are $a\in\mathcal S_\epsilon$ and a constant $M$ with $c_j/M\le v\,\ell(v)^2\le Mc_j$ for $v\in B_j=[v_02^j,v_02^{j+1})$. So $\blur<\infty$ if and only if $\sum c_j<\infty$.
\end{lemma}
\begin{proof}
Let $s_j=\frac12-\frac12\log_2(c_{j+1}/c_j)\in[\frac12-\epsilon,\frac12+\epsilon]$. Take $s=s_j$ on $B_j$, except, for $j\ge1$, on the first unit interval of $B_j$, where $s$ goes linearly from $s_{j-1}$ to $s_j$. If $s$ were equal to $s_j$ on all of $B_j$, the quantity $v\ell^2$ would be multiplied by $2^{1-2s_j}=c_{j+1}/c_j$ along $B_j$. The transitions change $\log(v\ell^2)$ by at most $\sum_j4\epsilon/(v_02^j)\le1$ in total. Finally $\int_{B_j}\ell^2\dd v$ is comparable to $c_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:noborder}]
For $t=e^{v/\bar d}$ let $g(v)=v\,t^2/(\bar d\,f(t))^2$. By~\eqref{eq:aequiv}, $(a/f)^2=(1+o(1))g(v)/(v\ell(v)^2)$. Let $m_j$ and $M_j$ be the infimum and the supremum of $g$ on $B_j$. If $a$ corresponds to the slow sequence $c$ as in Lemma~\ref{lem:dictionary}, then $(a/f)^2$ is comparable to $g/c_j$ on $B_j$. Let $j_0$ be large.

(1) If $\liminf m_j>0$, take $c_j=1/(j+j_0)$: it is slow, $\sum c_j=\infty$, and $m_j/c_j\to\infty$. Otherwise there are $j_1<j_2<\cdots$ with $m_{j_k}<16^{-k}$. The sequence $c_j=\sum_k4^{-k}\theta^{\abs{j-j_k}}$ is slow and summable, and $c_{j_k}\ge4^{-k}$, so that $g/c_{j_k}\le4^{-k}$ at some point of $B_{j_k}$.

(2) If $M_j\le(j+1)^{-2}$ for all large $j$, take $c_j=(j+j_0)^{-3/2}$, which is slow and summable; then $M_j/c_j\to0$. Otherwise choose $j_k$ with $M_{j_k}>(j_k+1)^{-2}$, put $u_k=k^{-1}(j_k+1)^{-2}$ and
\[
c_j=\min\Bigl(1,\inf_ku_k\theta^{-\abs{j-j_k}}\Bigr).
\]
If $j_1$ is large and $j_{k+1}$ is large compared with $j_k$, then at the middle $n_k$ of $[j_k,j_{k+1}]$ all the numbers $u_i\theta^{-\abs{n_k-j_i}}$ are at least one: for $i\le k$ by the choice of $j_{k+1}$, and for $i>k$ because $\abs{n_k-j_i}\ge j_i/4$ and $\theta^{-j_i/4}\ge(j_i+1)^3$. So $c_{n_k}=1$ for all $k$ and $\sum c_j=\infty$. The sequence $c$ is slow and positive, and $c_{j_k}\le u_k$, so that $g/c_{j_k}\ge k$ at some point of $B_{j_k}$.
\end{proof}

The class with $\blur=\infty$ is not even stable under the maximum of two expansions. Take slow sequences $c^1$ and $c^2$ that equal one alternately at the squares and decrease geometrically away from these places, so that $\sum\min(c^1_j,c^2_j)<\infty$. The corresponding expansions $a_1,a_2$ both have $\blur=\infty$, and yet $\max(a_1,a_2)$ has $\int t\,a^{-2}\dd t<\infty$. Two expansions can each be too slow, at different epochs, while the faster of the two at each time is fast enough.

\subsection{No observation up to a finite time decides}\label{subsec:nofinite}
Whether a universe can be born one event at a time depends on its far future. We make precise that no observation made at a finite time can tell.

An \emph{observation scheme} attaches to each expansion $a$ of a class $\mathcal K$ a probability $\mathbf P_a$ on a common space with a filtration $(\mathcal G_T)_{T>0}$, in such a way that $\mathbf P_a=\mathbf P_{\tilde a}$ on $\mathcal G_T$ whenever $a=\tilde a$ on $(0,T]$. The field $\mathcal G_T$ may contain the exact values of $a$ up to $T$, all events of the sprinkling up to $T$ in all of space, and any matter whose law up to $T$ depends only on $a$ up to $T$. Information about the future of $a$ given in advance is excluded: it changes the class $\mathcal K$. So is the order of the births itself, whose law may depend on the whole sprinkling.

\begin{theorem}[No finite observation decides]\label{thm:noverdict}
Let $\mathcal K$ be the class \textup{(R)}, or $\mathcal S_\epsilon$.
\begin{enumerate}
\item Let $\tau$ be a stopping time and let $\delta$ be a $\mathcal G_\tau$-measurable answer, ``$\blur<\infty$'' or ``$\blur=\infty$'', given if $\tau<\infty$. If the answer ``$\blur<\infty$'' is given with probability at most $\alpha$ for each $a\in\mathcal K$ with $\blur=\infty$, then it is given with probability at most $\alpha$ for each $a\in\mathcal K$ with $\blur<\infty$, and the same holds with the two answers exchanged. If $\tau<\infty$ almost surely for all $a$, the supremum over $a$ of the probability of error is at least $\frac12$.
\item Even if one answers at each integer time $n$ and may change one's mind forever, no rule that depends at the time $n$ on what is observed up to $n$ only gives, for each $a\in\mathcal S_\epsilon$, almost surely the right answer from some time on.
\end{enumerate}
\end{theorem}
\begin{proof}
For $a\in\mathcal K$ and $T>0$ there is $\tilde a\in\mathcal K$ equal to $a$ up to $T$ and with the other verdict. In $\mathcal S_\epsilon$ bring $s$ linearly to $\frac12+\epsilon$ or $\frac12-\epsilon$ and keep it there; then $\ell^2$ is comparable to $v^{-1-2\epsilon}$ or $v^{-1+2\epsilon}$. For expansions of the class \textup{(R)}, let $1/\ell$ grow linearly in $v$ or remain constant.

(1) Let $r$ be an answer. The event $\{\tau\le T,\delta=r\}$ belongs to $\mathcal G_T$ and has the same probability under $\mathbf P_a$ and $\mathbf P_{\tilde a}$. As $\tilde a$ depends on $T$, one first bounds this probability by the hypothesis for the expansions with the verdict of $\tilde a$, and then lets $T\to\infty$. For the last claim, let $\alpha$ be the supremum of the probability of the answer ``$\blur<\infty$'' over the $a$ with $\blur=\infty$. The probability of error is at least $1-\alpha$ for every $a$ with $\blur<\infty$, and its supremum over the others is $\alpha$.

(2) Suppose that such a rule exists. We construct $a_\infty\in\mathcal S_\epsilon$ in stages. At stage $k$ the expansion is fixed up to a time $T_k$. Continue it to one with $\blur<\infty$. For this one the rule almost surely answers ``$\blur<\infty$'' at some time after $T_k$, hence with probability at least $1-2^{-k}$ at some integer time in $(T_k,T_k']$. Follow this continuation up to $T_k'$, and then one with $\blur=\infty$ until $\int\ell^2\dd v$ has increased by one; call this time $T_{k+1}$. The expansion $a_\infty$ obtained in the limit has $\blur=\infty$. By the Borel--Cantelli lemma the rule almost surely answers ``$\blur<\infty$'' infinitely often, a contradiction.
\end{proof}

The mechanism of~(1) is that of Bahadur and Savage~\cite{BahadurSavage}, and~(2) is the classical argument for questions that can be answered in the limit in one direction only; compare~\cite[Theorems~4.2 and~4.3]{GeninKelly}. That finite observations do not fix the fate of the universe is well known in cosmology~\cite{KraussTurner}, and for the global structure of general spacetimes: unless all of spacetime can be observed from one point, there is another, non-isometric spacetime that none of its observers can rule out, as was conjectured by Malament~\cite{Malament} and proved by Manchak~\cite{Manchak}. Theorem~\ref{thm:noverdict} asks a different question. Here the spacetimes that cannot be told apart give opposite answers about births, even in the narrow class $\mathcal S_\epsilon$, in which one knows in advance that the expansion accelerates from a known level on, that there is no horizon, and that $a/t$ is $(\log t)^{1/2}$ up to a constant factor and a factor $(\log t)^{\pm\epsilon}$. If one knows in advance that $a=t(\log(e+t))^p$ for some $p$, a single exact value of $a$ of course gives the verdict. Such a family is a theory of the future.

\section{What the answer says about growth models and observers}\label{sec:observed}
We have asked in which orders the events of a given universe can be born. What does this say about models in which the causal set itself grows, and what could an observer inside the universe learn about the birth?

\subsection{Sequential growth inside a sprinkling}
In the classical sequential growth models of Rideout and Sorkin~\cite{RideoutSorkin} the causal set is not given: elements are added one at a time, by random transitions. Discrete general covariance requires that the probability of a finite labeled order does not depend on the labeling. The law of the whole growing sequence is then invariant under every admissible reordering of its first $k$ elements.

Suppose that such a sequence is realized inside a sprinkling, that is, as a random sequence $x_1,x_2,\dots$ of distinct elements of $X$ such that each $\{x_1,\dots,x_k\}$ contains all predecessors in $X$ of its elements, and whose law given $X$ has this invariance. Then its conditional law is an order-invariant measure on $X$, and Theorems~\ref{thm:nobirth} and~\ref{thm:threshold} say, for the expansions that they cover, when this is impossible. This is a statement about sequences of events of a given causal set. It does not by itself exclude a covariant growth model whose outcome, regarded without labels, looks like a sprinkling. To pass from unlabeled to labeled orders one must deal with automorphisms, which do occur. For instance, if $d\ge2$ and $a(t)=e^{-t^2}$ at late times, the past and the future of an event have finite volume, so an event has with positive probability neither predecessors nor successors. By ergodicity, almost surely infinitely many events are isolated in this way, and can be exchanged. A general framework for random orders and their symmetries is given in~\cite{BLgeneral}. We do not claim either that a growth model exists when an order-invariant measure does.

\subsection{What an observer inside the universe could learn}\label{subsec:observed}
\emph{Finite or infinite.} Consider an observer who sees the events with position in a box $B$ up to a fixed height, and which of them have already been born at each of $k$ fixed times up to $h$. Suppose that the expansion belongs to the class (F), and that $L\ge1$ is at least the sides of $B$. Then any test based on these data distinguishes the birth of a torus of side $L$ from the volume-following birth of rate one of infinite space with an advantage of at most $Ckh\abs B\varepsilon_L$, with $\varepsilon_L$ from~\eqref{eq:epsL}. For this birth the absence of a first event is invisible locally. For expansions of the class \textup{(R)} with $\blur<\infty$, infinite space has other homogeneous births of rate one, whose local laws may differ from that of the torus. Births that are not homogeneous exist for every expansion of the class \textup{(R)} (Theorem~\ref{thm:tilted}).

\emph{The order of the births.} Can the matter content of the universe reveal the order in which events were born? Let a \emph{world} be a triple $(P,\mathsf m,\omega)$, where $P$ is a random countable order with finite pasts, $\mathsf m$, with values in a standard Borel space, stands for everything that $P$ carries (fields, matter, the content of memories), and $\omega$ is the list of births. The natural extension of order invariance is
\begin{enumerate}
\item[(U$^+$)] conditionally on $(P,\mathsf m)$, the law of $\omega$ is an order-invariant measure of $P$.
\end{enumerate}
This is a hypothesis: matter keeps no trace of a preferred order. It does not follow from the order invariance given $P$ alone.

\begin{proposition}\label{prop:facts}
Let $P$ be infinite.
\begin{enumerate}
\item A law of the pair $(P,\mathsf m)$ is that of a world with \textup{(U$^+$)} if and only if $P$ almost surely carries an order-invariant measure. The same holds for worlds in which every event of $P$ is born, with faithful order-invariant measures.
\item Under \textup{(U$^+$)} let $\mathsf c$ be the extremal component of $\omega$, that is, its conditional law given $\mathcal T_P=\bigcap_n\sigma(P,\Xi_n,x_{n+1},x_{n+2},\dots)$. Then $\omega$ and $\mathsf m$ are conditionally independent given $(P,\mathsf c)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) If $(P,\mathsf m)$ comes from such a world, the conditional law of $\omega$ given $(P,\mathsf m)$ is an order-invariant measure of $P$, so $P$ carries one. For the other direction, let $\mu_P$ be an order-invariant measure of $P$, faithful in the second case, that depends measurably on $P$ (see the end of Section~\ref{subsec:sprinklings}). Draw $(P,\mathsf m)$, and then $\omega$ from $\mu_P$, independently of $\mathsf m$ given $P$. (2) Let $u$ be a word of length $k$ and $n\ge k$. By~(U$^+$), and since order invariance is preserved when the later births are known, the conditional probability that $u$ comes first, given $(P,\mathsf m,\Xi_n,x_{n+1},\dots)$, is $\nu^{\Xi_n}(u\text{ comes first})$. This is a measurable function of $(P,\Xi_n)$, so by the tower property it is also the conditional probability given $(P,\Xi_n,x_{n+1},\dots)$. As $n\to\infty$, both reverse martingales converge, to the same limit. Hence the conditional law of $\omega$ given $\mathsf m$ and $\mathcal T_P$ is $\mathsf c$, and it does not involve $\mathsf m$. As $\mathsf c$ is a function of $P$ and the tail, the claim follows. For given $P$ the law $\mathsf c$ is almost surely extremal~\cite[Theorem~7.3 and Corollary~7.6]{BLgeneral}.
\end{proof}
Under~(U$^+$) the facts are thus constrained by the birth only through its existence. Given the causal order, they carry information about the list of births only through its extremal component. If order invariance holds in this strong sense, a birth one event at a time makes no prediction of its own beyond the exclusion of the universes that cannot be born, such as those with $\lambda\ge\lambda_c$ in Proposition~\ref{prop:slope}. By Theorem~\ref{thm:noverdict} no observation up to a finite time tests this exclusion uniformly over all expansions of the class \textup{(R)}, if the observations form an observation scheme in the sense of that theorem: their law up to a given time depends only on the expansion up to that time. This is an assumption of its own, which does not follow from~(U$^+$). The theorem does not concern inference within a given model, such as that of Proposition~\ref{prop:slope}, whose parameters fix the future.

\section{Open problems}\label{subsec:open}
\begin{enumerate}
\item Replace the given spacetime by a law for the causal set itself.
\item Above the threshold and without a horizon, is an extremal order-invariant measure determined by its limiting distribution? The frequencies of down-sets do not determine it (Proposition~\ref{prop:profile-determines}). If the limiting distribution does, the measures $m^\beta$ of Theorem~\ref{thm:profile} are all the extremal ones, and for an uneven beginning those of Theorem~\ref{thm:every-beginning} are. We leave this open here. With a horizon every order-invariant measure has a limiting distribution too, for every expansion with $V\to\infty$, and we know which limiting distributions occur (Proposition~\ref{prop:horizon-profile}); whether an extremal measure is determined by its limiting distribution is not treated in this article. By~\cite[Theorem~5.1]{BLfixed} every extremal one is the limit of the uniform linear extensions of the finite down-sets $\Xi_k$ of almost every outcome; conversely every limit of uniform linear extensions of finite down-sets with sizes tending to infinity that is an order-invariant measure is extremal~\cite[Theorem~1.2]{VignaliE}.
\item Let $V\to\infty$. Describe all homogeneous Gibbs births when $\blur<\infty$ or when there is a horizon. In the cases that it covers, Theorem~\ref{thm:parallel}(2) exhibits uncountably many and does not classify them. In the class (W) the homogeneous Gibbs birth of rate one is unique if and only if there is no order-invariant measure (Corollary~\ref{cor:equiv-W}). One half of this holds for every expansion with $V\to\infty$ and finite causal pasts: an order-invariant measure entails uncountably many homogeneous births at each rate (Proposition~\ref{prop:lists-births}). The other half is open outside the class (W), for example for $a=t^{-1/d}$ from a positive time. Conjecture~\ref{conj:unique} below concerns the case in which $a$ is nondecreasing at late times.
\item By Theorem~\ref{thm:tori}(1) we know when there is a volume-following birth. When there is none, as in de Sitter space from an initial time, do the births of large tori still have a local limit? For example, do the uniform times on the events of $X_L$ with $V\le \Theta$ converge locally in law when first $\Theta\to\infty$ and then $L\to\infty$?
\item In the class (W) with $\blur=\infty$, can a Gibbs birth that is not homogeneous have a constant positive rate, and is a Gibbs birth determined by asymptotics of the form given in Theorem~\ref{thm:tilted}(1)? Are there tilted births for $a=t^s$ with $-1/d<s<1$? Births of a universe of bounded volume that are not homogeneous are not classified in this article.
\item In Theorem~\ref{thm:lineages} a line of ancestors diffuses, in the scaling limit, with the covariances $(1-\theta)^{-1}\blur(v,\infty)I$. These are the covariances $2\blur(v,\infty)I$ of the births only for $\theta=\frac12$ (Corollary~\ref{cor:half}), and both the rule that selects the parents and this exponent were chosen by us. Is there a rule dictated by the births themselves? One could for instance couple uniform linear extensions of $D$ and of $D$ without one maximal element, for a growing family of down-sets $D$, and follow the place where they differ; for one finite order, couplings of this kind are constructed in~\cite{Aguilera}.
\item Find a necessary and sufficient condition for an order-invariant measure that is valid for every expansion. For expansions that are nearly linear at late times, the question is answered for all beginnings: by Theorem~\ref{thm:every-beginning} if $\blur<\infty$ without a horizon, by Proposition~\ref{prop:horizon-beginning} with a horizon, and by Theorems~\ref{thm:threshold}(1) and~\ref{thm:beginning} if $\blur=\infty$. In the class (W), and without an uneven beginning, Corollary~\ref{cor:equiv-W} answers it. For general expansions it is open even without an uneven beginning. If $a$ is nondecreasing at late times, we expect that no regularity is needed (Conjecture~\ref{conj:list}). In terms of the conformal time $s_j$ during which $\log V$ grows from $j$ to $j+1$, the condition is $\sum_js_j^2<\infty$, because $\ell(v)\le e\int_{v-1}^v\ell$ when $a$ is nondecreasing; an integral of the same kind decides in March's criterion~\cite{March}, discussed after Proposition~\ref{prop:tdta}. A further difficulty is an expansion interrupted by contractions, as in Section~\ref{subsec:contractions}.
\end{enumerate}

We state two of these expectations as conjectures. No result of this article depends on them.
\begin{conjecture}\label{conj:list}
Let $a$ be nondecreasing at late times, let $V\to\infty$, and let causal pasts have finite volume. Then almost surely $X$ carries an order-invariant measure if and only if $\blur<\infty$.
\end{conjecture}
\begin{conjecture}\label{conj:unique}
Under the same hypotheses, if almost surely $X$ carries no order-invariant measure, then for every $c>0$ there is exactly one law of a homogeneous Gibbs birth of rate~$c$.
\end{conjecture}
In the class (W) both are true, by Corollary~\ref{cor:equiv-W}. We plan to treat Conjecture~\ref{conj:list} in a separate article.

\needspace{8\baselineskip}\phantomsection\addcontentsline{toc}{section}{Conclusion}
\subsection*{Conclusion}
How can an infinite universe be born? In the setting of this article, with finite causal pasts, there are two ways. In parallel, with no first event, it can be born whenever the futures of its events have infinite volume. One event at a time it cannot be born if $t$ runs from $0$ to $\infty$ and $\dot a$ stays bounded at late times, and it can if there is an event horizon and $V$ tends to infinity. For the sprinkling of an expansion that is nearly linear at late times the birth blur decides: there is a list if and only if it is finite, that is, if and only if $\int^\infty t\dd t/a^2$ converges. In the class (W), at each constant rate, the homogeneous birth in parallel is unique exactly when there is no list (Corollary~\ref{cor:equiv-W}). For static space, radiation and matter, the births of larger and larger flat tori converge locally to a birth that follows the elapsed volume (Theorem~\ref{thm:tori}(2)).

\appendix
\part*{Appendices: the longer proofs}
\addcontentsline{toc}{part}{Appendices: the longer proofs}
\section{The lattice model: a list only for a single step}\label{app:lattice}
We prove Theorem~\ref{thm:lattice-all}, in the notation of Section~\ref{sec:lattice}. The idea is given there, after the statement.

\begin{proof}[Proof of Theorem~\ref{thm:lattice-all}]
If $E$ has one element, a measure was given after Theorem~\ref{thm:lattice}. If $E=\varnothing$, no two elements are comparable. Under an order-invariant measure the events $\{x_n=x\}$, $n\ge1$, then have the same probability for a given $x$. They are disjoint, so this probability is zero for every $x$, which is absurd. Let $e\ne e'$ be elements of $E$, and suppose that there is an order-invariant measure. By Theorem~\ref{thm:lattice}, $v_j\le CV_j$ for all $j$. The past of an element at level $j$ contains at least $h+1$ full sites on the level $j-h$ and below, so $v_j\ge(h+1)V_{j-h}$ for $1\le h\le j$. Hence there is $H$ with
\begin{equation}\label{eq:lat-double}
V_{j-H}\le\tfrac12V_j\qquad(j\ge H).
\end{equation}

\emph{A clock.} We may take an extremal measure, $m$. The set of the elements that are born is then deterministic. Call it $P'$; it is a down-set, and $m$ is a faithful order-invariant measure on it. By Lemma~\ref{lem:BL}(2) applied to $P'$, every element born has a successor that is born, and this successor lies above all elements at the same site. So $P'$ is a union of full sites. Attach a Poisson clock of rate one to $m$: this gives a Gibbs birth $T$ of $P'$ (Proposition~\ref{prop:clock}), and the number $N(t)$ of births up to time $t$ satisfies $N(t)/t\to1$ almost surely. Let $U_{z,j}$ be the last birth time at the site $(z,j)$, with $U_{z,j}=\infty$ outside $P'$, let $L_{z,j}=\max_{f\in E}U_{z+f,j-1}$, $L_{z,0}=0$, and $M_j=\min_zU_{z,j}$.

\emph{The first completion on a level.} Let $z_0$ be a site at which $x_1$ lies with probability $p>0$. As $m$ is extremal, the probability $p_{\Xi_n}(z_0)$ that a uniform linear extension of $\Xi_n$ begins at $z_0$ converges to $p$ almost surely as $n\to\infty$. The set $D_j$ of the births up to time $M_j$ is one of the sets $\Xi_n$, with a random $n$ that tends to infinity with $j$, and it has no element above level $j$. It is a down-set of $R(E,w)$, because $P'$ is one. By~\eqref{eq:lattice-count} $\abs{D_j}\,p_{D_j}(z_0)\le V_j$. On the other hand, a completed site of level $j$ has in its past, along the direction $e$, a full site on each lower level, so $V_j\le N(M_j)$. Hence almost surely
\begin{equation}\label{eq:lat-first}
1\le\mu\le\frac1p,\qquad\mu:=\liminf_j\frac{M_j}{V_j} .
\end{equation}
Note also that $M_{j-1}\le M_j$.

\emph{A bound for deformations.} Let $j<k\le j+2H$, let $A>0$ and $\delta\in(0,\frac12)$, and put $B=AV_j$ and
\[
\Phi(u)=u+\delta(B-u)^+ ,
\]
an increasing bijection of $\R$, with derivative $1-\delta$ below $B$ and $1$ above. Replace $U_{z,i}$ by $\Phi(U_{z,i})$ for all sites with $j\le i<k$ and keep the other $U_{z,i}$. Let $L'_{z,i}$ be the new values of the $L_{z,i}$, and $U'_{z,i}$ those of the $U_{z,i}$. Let $n_i$ be the number of sites of level $i$ with $U_{z,i}<B$; it is finite. Put
\[
\mathcal R=(1-\delta)^{n_j+\dots+n_{k-1}}\prod_{j\le i\le k}\prod_z\Bigl(\frac{U'_{z,i}-L'_{z,i}}{U_{z,i}-L_{z,i}}\Bigr)^{w_i-1}
\]
if $U'_{z,i}>L'_{z,i}$ for all these sites, and $\mathcal R=0$ otherwise. The products are over the sites of $P'$, and all but finitely many factors are one. We claim that $\EE\mathcal R\le1$.

Let $\Theta$ be a finite set of sites of $P'$ with levels in $[j,k)$, let $\Theta^+$ consist of $\Theta$ and of the sites of $P'$ immediately above it, and let $\mathcal R_\Theta$ be defined like $\mathcal R$, but with a change of the values $U_{z,i}$, $(z,i)\in\Theta$, only; the power of $1-\delta$ in it counts the sites of $\Theta$ with $U_{z,i}<B$ only. Condition on all $U_{z,i}$ with $(z,i)\notin\Theta$, on the elements at which the values $U_{z,i}$, $(z,i)\in\Theta^+$, are attained, and on the times of all elements at sites outside $\Theta^+$. By the Gibbs property the remaining times are uniform on the set of allowed values. The $w_i-1$ elements at a site $(z,i)\in\Theta^+$ that are not the last one have times in the interval $(L_{z,i},U_{z,i})$, and there is no other condition on them. Integrate them out: the values $u=(U_{z,i})_{\Theta}$ have a conditional density proportional to
\[
f(u)=\mathbf 1\{U_{z,i}>L_{z,i}\text{ for all }(z,i)\in\Theta^+\}\prod_{(z,i)\in\Theta^+}(U_{z,i}-L_{z,i})^{w_i-1},
\]
where $U_{z,i}$ is fixed for $(z,i)\in\Theta^+\setminus\Theta$. Indeed the lower bounds, also those from sites outside $\Theta^+$, are contained in the numbers $L_{z,i}$. Upper bounds from sites outside $\Theta^+$ concern only the fixed values at the sites of $\Theta^+\setminus\Theta$, because all sites immediately above $\Theta$ belong to $\Theta^+$. Let $\Phi_\Theta$ apply $\Phi$ to each coordinate of $u$. Then $\mathcal R_\Theta=f(\Phi_\Theta(u))\,\abs{\det D\Phi_\Theta(u)}/f(u)$, so its conditional mean is $\int_{\{f>0\}}f\circ\Phi_\Theta\,\abs{\det D\Phi_\Theta}\big/\!\int f\le1$. As $\Theta$ increases, $\mathcal R_\Theta=\mathcal R$ as soon as $\Theta$ contains the finitely many sites with $U_{z,i}<B$. By Fatou's lemma $\EE\mathcal R\le1$.

So $\PP(\log\mathcal R\ge cV_j)\le e^{-cV_j}$ for $c>0$. As $V_j\ge j+1$, the Borel--Cantelli lemma shows that almost surely, for all rational $A>0$, $\delta\in(0,\frac12)$ and $c>0$,
\begin{equation}\label{eq:lat-BC}
\log\mathcal R<cV_j\qquad\text{for all large }j\text{ and all }k\text{ with }j<k\le j+2H .
\end{equation}
We now fix a realization with~\eqref{eq:lat-first},~\eqref{eq:lat-BC} and $N(t)/t\to1$, and derive a contradiction.

\emph{Two heavy levels.} Let $n\to\infty$ along a sequence with $M_n/V_n\to\mu$, such that the ratios $w_{n+i}/V_{n+i}$, $\abs i\le H$, converge. As $V_{n-H}/V_n=\prod_{i=0}^{H-1}(1-w_{n-i}/V_{n-i})$, by~\eqref{eq:lat-double} one of these ratios with $-H<i\le0$ has a positive limit, and likewise one with $0<i\le H$. Let $j\le n$ be the last level of the first kind, and $k>n$ the first one of the second kind, where we pass to a subsequence on which $n-j$ and $k-n$ are constant. Then $k\le j+2H$ and
\begin{equation}\label{eq:lat-heavy}
\frac{w_j}{V_j}\to\alpha>0,\qquad\frac{w_k}{V_k}\to\beta>0,\qquad\sum_{j<i<k}w_i=o(V_j),\qquad\frac{M_j}{V_j}\to\mu .
\end{equation}
For the last relation use $M_j\le M_n$, $V_n/V_j\to1$ and the definition of $\mu$. From now on $o(1)$ refers to this sequence. Let $A\in(\mu,\mu+1)$ be rational, $B=AV_j$, and for a site $z$ put
\[
h_z=(B-U_{z,j})^+,\quad h_*=\max_zh_z=B-M_j=(A-\mu+o(1))V_j,\quad\Sigma=\sum_zh_z .
\]
There are $n_j\le N(B)/w_j$ sites with $h_z>0$. So $n_j\le C_1$, where $C_1$ depends on $\mu$ and $\alpha$ only, and $\Sigma\le C_1h_*$. If $j\le i<k$, the map $z\mapsto z+(i-j)e$ carries the sites of level $i$ with $U_{z,i}<B$, injectively, to such sites of level $j$, so $n_i\le n_j$. Hence the first factor of $\mathcal R$ is at least $(1-\delta)^{2HC_1}$.

\emph{Gain on level $j$.} There $L_{z,j}$ is not changed. For a site with $h_z>0$ we have $L_{z,j}\ge M_{j-1}\ge(\mu-o(1))V_{j-1}-o(V_j)$, so
\[
U_{z,j}-L_{z,j}\le B-\mu V_{j-1}+o(V_j)=\mu w_j+(A-\mu)V_j+o(V_j) .
\]
As $\log(1+x)\ge x/(1+x)$, the logarithm of its factor is
\[
(w_j-1)\log\Bigl(1+\frac{\delta h_z}{U_{z,j}-L_{z,j}}\Bigr)\ge\delta h_z\,\frac{w_j-1}{\mu w_j+2(A-\mu)V_j+o(V_j)} .
\]
Given $\epsilon>0$, the last fraction is at least $\frac1\mu-\epsilon$ for large $j$, if $A-\mu$ is small enough, depending on $\mu$, $\alpha$ and $\epsilon$.

\emph{Levels between $j$ and $k$.} There $U'-L'=\Phi(U)-\Phi(L)\ge(1-\delta)(U-L)$. A factor different from one has $L_{z,i}<B$. Then all sites immediately below $(z,i)$ are completed before $B$, so there are at most $n_{i-1}\le C_1$ such factors on the level $i$. The logarithm of their product is at least $-C_1\log\frac1{1-\delta}\sum_{j<i<k}w_i=-o(V_j)$.

\emph{Loss on level $k$.} There $U_{z,k}$ is not changed, and $L'_{z,k}=L_{z,k}+\delta h'_z$ with $h'_z=(B-L_{z,k})^+$. If $h'_z>0$, then $h'_z\le B-M_{k-1}\le(A-\mu)V_j+o(V_j)$, and
\[
U_{z,k}-L_{z,k}\ge M_k-B\ge\mu V_k-AV_j-o(V_k)\geq\mu w_k-(A-\mu)V_j-o(V_k) .
\]
For $A-\mu$ small, depending on $\mu$ and $\beta$, this exceeds $\delta h'_z$ for large $j$, so $\mathcal R>0$. As $-\log(1-x)\le x/(1-x)$, the logarithm of the factor of $z$ is at least
\[
-\delta h'_z\,\frac{w_k}{\mu w_k-2(A-\mu)V_k-o(V_k)}\ge-\delta h'_z\Bigl(\frac1\mu+\epsilon\Bigr)
\]
for large $j$, if $A-\mu$ is small enough, depending on $\mu$, $\beta$ and $\epsilon$.

\emph{Fewer sites lose.} We claim that
\begin{equation}\label{eq:lat-comb}
\sum_zh'_z\le\Sigma-h_* .
\end{equation}
For $u>0$ let $F_u=\{z:h_z>u\}$. If $h'_z>u$, all sites of level $j$ below $(z,k)$ are completed before $B-u$. With $q=(k-j)e$ and $q'=(k-j)e'$ this implies $z+q,z+q'\in F_u$. So $\{z:h'_z>u\}$ is contained in $(F_u-q)\cap(F_u-q')$. If $F_u$ is not empty, this set has at most $\abs{F_u}-1$ elements, because a finite nonempty set is not invariant under the translation by $q-q'\ne0$. Integrate over $u>0$: since $F_u\neq\varnothing$ if and only if $u<h_*$, this gives~\eqref{eq:lat-comb}.

\emph{Conclusion.} Altogether, for large $j$ of the sequence,
\[
\log\mathcal R\ge\delta\Bigl[\Bigl(\frac1\mu-\epsilon\Bigr)\Sigma-\Bigl(\frac1\mu+\epsilon\Bigr)(\Sigma-h_*)\Bigr]-o(V_j)\ge\delta\Bigl(\frac1\mu-2\epsilon C_1\Bigr)h_*-o(V_j) .
\]
Take $\epsilon=1/(4\mu C_1)$, then a rational $A>\mu$ as required above, and $\delta=\frac14$. As $h_*=(A-\mu+o(1))V_j$, the right side is at least $cV_j$ for some rational $c>0$ and all large $j$ of the sequence. This contradicts~\eqref{eq:lat-BC}.
\end{proof}

\Needspace*{13\baselineskip}
\section{Volume estimates: the proof of Theorem~\ref{thm:volume}}\label{app:volume}
We prove Theorem~\ref{thm:volume}, with the notation of Section~\ref{subsec:volume-statement}. The idea is given there, after the statement.

\subsection{Scales, insertions, and deletions}
\emph{Scales.} Besides $\alpha$ we use cubes of side $b_0=N^{-120\varepsilon}$, and a mesh $r=N^{-(230+10\bar d)\varepsilon}$, adjusted by a bounded factor so that $1/r$ is an integer. On a torus the sides of the spatial cubes are also adjusted by bounded factors, separately, so that they divide the side of the torus. The \emph{standard box} is $\mathbb B=[0,T_1)\times[0,L_1)^d$ in Minkowski space, with
\[
T_1=N^{1/\bar d-190\varepsilon},\qquad L_1=N^{1/\bar d-170\varepsilon},\qquad \kappa=T_1L_1^d .
\]
Let $\Pi$ be a Poisson process of intensity one and $\alpha_*=\kappa^{-1}\EE\log Z(\Pi\cap\mathbb B)+\log T_1$. Since $-\log n!\le\log Z\le0$, we have $\abs{\alpha_*}\le C\log N$. Consider the image of $\mathbb B$ under the dilation by $\varrho_0^{-1/\bar d}$ followed by a Lorentz transformation that preserves the direction of time, a Poisson process of intensity $\varrho_0$ on it, and labels restricted to an interval of length $w$. The expected logarithm of the volume of labelings is exactly
\begin{equation}\label{eq:box}
\kappa\,(\alpha_*+\log w-\log T_1),
\end{equation}
because the order is preserved, the image is again a Poisson process, and the number of points has mean $\kappa$.

\emph{Insertion.} Let $l\le s$ be nondecreasing functions with values in $r\Z\cap[0,1]$ and $s-l\ge r$, and let $Z_{l,s}(Q)$ be the volume of $\{\lambda\in\mathcal O(Q):l\le\lambda\le s\}$. For $x\notin Q$ and $n=\abs Q$,
\begin{equation}\label{eq:insertion}
\frac r{n+1}\,Z_{l,s}(Q)\le Z_{l,s}(Q\cup\{x\})\le Z_{l,s}(Q).
\end{equation}
The upper bound follows by integrating over $\lambda_x$. For the lower bound, sort labelings by $c_y=\lfloor\lambda_y/r\rfloor$. Then $Z_{l,s}(Q)=\sum_c\prod_kr^{n_k}e(Q_k)/n_k!$, the sum being over nondecreasing integer maps $c$ with $l/r\le c\le s/r-1$, where $Q_k=c^{-1}(k)$ and $n_k=\abs{Q_k}$. Extend $c$ by $c_x=\max(l(x)/r,\max_{y\prec x}c_y)$, where the inner maximum is omitted if $Q$ has no $y\prec x$. The extension is allowed, since $l$ and $s$ are nondecreasing and $s-l\ge r$. The term of $c$ is multiplied by $r\,e(Q_k\cup\{x\})/((n_k+1)e(Q_k))\ge r/(n+1)$ with $k=c_x$. In the same way, $Z(Q\cup\{x\})\ge Z(Q)/(n+1)$, and with labels in an interval of length $w$ the factor becomes $w/(n+1)$.

\emph{Cost of deletions.} All deletions are made first, in the full set of labelings, where~\eqref{eq:insertion} gives their cost; restrictions of labels are then imposed on the remaining points. Let $A\subset R$ be a deterministic region. Deleting the points of $X\cap A$ one by one changes the logarithm of any of the volumes above, with intervals of length at least $N^{-1}$, by at most $\abs{X\cap A}\log(N\abs{X\cap R}+N)$. By the Mecke formula and Jensen's inequality the mean is at most $C\mu(A)\log N$. For $\omega\le N^{-5\varepsilon}$ the $\omega$-neighborhood of $\partial R$ has mass at most $N^{1+O(\delta)}\omega$, since $\partial R$ lies on two Lipschitz graphs, and the $\omega$-neighborhood of the faces of the cubes of side $b_0$ has mass at most $N^{1+O(\delta)}\omega/b_0$.

\subsection{The lower bound: making the boxes independent}\label{subsec:lower}
We show that $\EE\log Z(X\cap R)\ge S[\psi]-\frac12N^{1-\varepsilon}$ for admissible $\psi$.

\emph{Boxes.} Discard the cubes of side $b_0$ that are not contained in $R$. In a cube $\mathcal Q\subset R$ let $F$ be the affine function tangent to $\psi$ at the center and $\varrho^+=\sup_{\mathcal Q}\varrho$. There $\abs{\psi-F}\le\zeta:=N^{-218\varepsilon}$. A box at rest for $\nabla F$ with proper height $T_1(\varrho^+)^{-1/\bar d}$ corresponds to an increment
\[
h=h_{\mathcal Q}=\abs{\nabla F}\,T_1(\varrho^+)^{-1/\bar d}\in[N^{-202\varepsilon},N^{-178\varepsilon}]
\]
of $F$. Cut spacetime into the layers $\{ih\le F<(i+1)h\}$, $i\in\Z$, and pave each layer, in the frame at rest for $\nabla F$, by copies of the standard box for the intensity $\varrho^+$. To the boxes of the layer $i$ assign the interval of labels $\mathsf I=[\mathsf a(ih),\mathsf a((i+1)h))$, where $\mathsf a(t)=(1-4h_*)t+2h_*$ and $h_*=N^{-177\varepsilon}$; the affine map $\mathsf a$ only serves to keep these intervals in $[0,1]$ for all boxes that meet $\mathcal Q$. On a torus $\mathcal Q$ is first lifted to $\R^{\bar d}$, where $F$ is defined; its side is small compared with that of the torus.

\emph{Deletions.} Delete the points at distance less than $w_0=N^{-144\varepsilon}$ from a face of a cube, and the points at lateral distance less than $T_1(\varrho^+)^{-1/\bar d}$, in the frame of the box, from a lateral face of a box. The mass of the first and of the discarded cubes is at most $N^{1-23\varepsilon}$. That of the second is at most a fraction $O(T_1/L_1)=O(N^{-20\varepsilon})$ of the total mass of the boxes, which by the count below is at most $2\mu(R)$ up to lower order terms.

\emph{Labels in different boxes are compatible.} Let $z\prec z'$ be two remaining points in different boxes, with intervals $\mathsf I$ and $\mathsf I'$. We claim that $\sup\mathsf I\le\inf\mathsf I'$. Suppose first that they are in the same cube. Two comparable points of a layer have a lateral separation less than the height of the layer, so they are in the same box after the deletions. So $z$ and $z'$ are in different layers, and the claim holds because $F$ increases along causal curves. If the cubes are different, both points are at distance at least $w_0$ from their faces, so $\abs{z-z'}\ge2w_0$ and the heights differ by at least $\sqrt2\,w_0$. Along the segment from $z$ to $z'$, which lies in $R$, $\psi$ increases at rate at least
\[
\psi_\eta-\abs{\nabla_x\psi}\ge\frac{\abs{\nabla\psi}^2}{2\abs{\nabla\psi}_e}\ge\tfrac12N^{-33\varepsilon}
\]
per unit of $\eta$. So $\psi(z')-\psi(z)\ge0.7N^{-177\varepsilon}\ge2\zeta+h_{\mathcal Q}+h_{\mathcal Q'}$ for large $N$, and
\[
\sup\mathsf I\le\mathsf a(\psi(z)+\zeta+h_{\mathcal Q})\le\mathsf a(\psi(z')-\zeta-h_{\mathcal Q'})\le\inf\mathsf I'.
\]
Hence all labelings that are increasing in each box, with values in its interval, are increasing. Their volume is a product over the boxes.

\emph{One box.} Add independent points to raise the intensity to $\varrho^+$ on the whole of each box that meets $\mathcal Q$. This can only lower the volume. By~\eqref{eq:box} the box contributes
\[
\kappa\Bigl(\alpha_*+\log\abs{\nabla F}-\tfrac1{\bar d}\log\varrho^++\log(1-4h_*)\Bigr).
\]
The bracket is nonpositive, being the mean of the logarithm of a volume at most one. We therefore need only an upper bound for the number $n$ of boxes that meet $\mathcal Q$. The Lorentz factor is at most $2\abs{\nabla F}_e/\abs{\nabla F}\le2N^{22\varepsilon}$, so the boxes have diameter at most $N^{-147\varepsilon}$. They are disjoint and lie in the cube $\mathcal Q^+$ obtained from $\mathcal Q$ by adding one diameter on each side. So $n\kappa/\varrho^+\le\mathrm{Leb}(\mathcal Q^+)\le(1+N^{-26\varepsilon})\mathrm{Leb}(\mathcal Q)$. On $\mathcal Q$ the functions $\log\abs{\nabla\psi}$ and $\log\varrho$ vary by at most $N^{-60\varepsilon}$. Sum over the cubes contained in $R$, whose total mass is at most $N^{1+O(\delta)}$. All terms are $O(\log N)$ per unit of mass, and the claim follows, with an error at most $N^{1-4\varepsilon}$.

\emph{With an upper bound.} The labelings that were used satisfy $\lambda\le\mathsf a(\psi+\zeta+h_{\mathcal Q})\le\psi+N^{-170\varepsilon}$. Let $s$ be a nondecreasing function with values in $(0,1]$ and $\psi\le s-N^{-100\varepsilon}$ on $R$, and let $\tilde s=r\lfloor s/r\rfloor$. Then $\tilde s\ge\psi+N^{-170\varepsilon}$ and $\tilde s\ge r$, and~\eqref{eq:insertion} holds for $Z_{0,\tilde s}$. So $\EE\log Z_{0,\tilde s}(X\cap R)\ge S[\psi]-\frac12N^{1-\varepsilon}$ too. Note that $Z_{0,\tilde s}\le Z_{0,s}$.

\subsection{Codes: finitely many approximate shapes}\label{subsec:codes}
For $\lambda\in\mathcal O(X\cap R)$ and every point $z$ put $\tau_\lambda(z)=\sup\{\lambda_x:x\in X\cap R,\ x\preceq z\}$, with $\sup\varnothing=0$. This function is nondecreasing and equals $\lambda$ on $X\cap R$. Take a grid of cubes of side $r$, and let $\mathcal W$ be the union of the cubes that meet the $4\alpha$-neighborhood of the box $\mathfrak B$. Its diameter and volume are at most $N^{O(\delta)}$. If $z_0$ is the center of a cube and $e$ the unit vector in the direction of time, every point of the cube lies between $z_0-2\sqrt{\bar d}\,re$ and $z_0+2\sqrt{\bar d}\,re$ in the causal order. Record for each cube of $\mathcal W$ the integer parts of $\tau_\lambda/r$ at these two points. They define functions $l_0\le\tau_\lambda\le s_0$ on $\mathcal W$, constant on cubes and with values in $r\Z\cap[0,1]$: round down to at most $1-r$ on one side, round down and add $r$, up to at most $1$, on the other. Outside $\mathcal W$ put $l_0=0$ and $s_0=1$. Let
\[
l(z)=\sup_{z'\preceq z}l_0(z'),\qquad s(z)=\inf_{z'\succeq z}s_0(z').
\]
These are nondecreasing and $l\le\tau_\lambda\le s$. They are Borel functions if the cubes of the grid are half-open: their level sets are given by futures and pasts of finite unions of cubes, that is, of countable unions of compact sets, and the future and the past of a compact set are closed. Moreover $s-l\ge r$: if $z'\preceq z''$ in $\mathcal W$, the point at which $l_0(z')$ is read precedes $z'$, and the one at which $s_0(z'')$ is read is preceded by $z''$, so the integer part recorded at the first is at most the one recorded at the second; and outside $\mathcal W$ it suffices that $l_0\le1-r$ and $s_0\ge r$. We call $(l,s)$ the \emph{code} of $\lambda$. The set of all codes obtained when $\tau_\lambda$ is replaced by an arbitrary nondecreasing function with values in $[0,1]$ depends neither on $X$ nor on $R$. It has at most
\[
\exp\bigl(N^{O(\delta)}r^{-\bar d}\log(1/r)\bigr)\le\exp(N^{0.15})
\]
elements, since $(230+10\bar d)\bar d\varepsilon\le\frac18$ for $\bar d\ge2$. Along each vertical line the increments of a nondecreasing function with values in $[0,1]$ over disjoint intervals add up to at most one, and the intervals between the two points used for the cubes form a bounded number of families of disjoint ones. On $\mathcal W$ we have $s-l\le s_0-l_0$, which is at most $2r$ plus the increment of $\tau_\lambda$ between the two points used for the cube. Hence
\begin{equation}\label{eq:code-width}
\int_{\mathcal W}(s-l)\,\dd\eta\dd x\le N^{O(\delta)}r .
\end{equation}
All convolutions below use $l$ and $s$ on $\mathcal W$ only.
Fix a smooth probability density $k$ supported in the unit ball, put $k_\alpha=\alpha^{-\bar d}k(\cdot/\alpha)$, let
\begin{equation}\label{eq:wA-U0}
U_0=N^{-2\delta}(\eta-\eta_0),
\end{equation}
where $\eta_0=\inf_R\eta-4\alpha$ (if $R=\varnothing$, any height fixed by the box), so that $0\le U_0\le1$ on the $4\alpha$-neighborhood of $R$, and attach to the code the function
\[
\theta=(1-\alpha)\,k_\alpha*l+\alpha U_0 .
\]
The gradient of $k_\alpha*l$ is future-directed causal or zero. By the reverse triangle inequality $\abs{\nabla\theta}\ge\alpha N^{-2\delta}$. The function $\theta$ is defined on the $3\alpha$-neighborhood of $R$, with values in $[0,1]$, since $l$ and $U_0$ have values there, and with $\abs{\nabla\theta}_e\le C\alpha^{-1}$ and $\abs{D^2\theta}\le C\alpha^{-2}$. So it is admissible. Let $\mathcal K$ be the family of these functions, indexed by the codes.

\subsection{The upper bound: forgetting relations}\label{subsec:upper}
The aim is the bound $\EE\log Z_{l,s}(X\cap R)\le S[\theta]+\frac12N^{1-\varepsilon}$ for every code.

\emph{Smoothing.} Let $R''$ be the set of points of $R$ at distance at least $2\alpha$ from $\partial R$. Fix $v$ with $\abs v\le\alpha$. Keep only the points of $X$ in $R''-v\subset R$, translate them by $v$, and thin them to the intensity $\varrho_-=\inf_{\abs{v'}\le\alpha}\varrho(\cdot-v')$. Deleting points does not decrease the volume, by~\eqref{eq:insertion}. Hence
\[
\EE\log Z_{l,s}(X\cap R)\le\EE\log Z_{l(\cdot-v),\,s(\cdot-v)}(X^-),
\]
where $X^-$ is a Poisson process on $R''$ of intensity $\varrho_-$, whose law does not depend on $v$. By the Brunn--Minkowski inequality, $(l,s)\mapsto\log Z_{l,s}(X^-)$ is concave for fixed $X^-$. Averaging over $v$ against $k_\alpha$ yields $\EE\log Z_{l,s}(X\cap R)\le\EE\log Z_{k_\alpha*l,\,k_\alpha*s}(X^-)$. The map $\lambda\mapsto(1-\alpha)\lambda+\alpha U_0$ preserves order and has Jacobian $(1-\alpha)^{\abs{X^-}}$, which costs at most $2\alpha\mu(R)$. After it, labels are within
\[
\varepsilon'=\sup k_\alpha\cdot\int_{\mathcal W}(s-l)\le N^{-229\varepsilon}
\]
of $\theta$, by~\eqref{eq:code-width}.

\emph{Boxes.} Let $\mathcal Q\subset R''$ be a cube of side $b_0$, $F$ tangent to $\theta$ at its center, and $\varrho_{\mathcal Q}=\inf_{\mathcal Q}\varrho_-$. Pave $\mathcal Q$ by standard boxes for the intensity $\varrho_{\mathcal Q}$, at rest for $\nabla F$. Keep those contained in $\mathcal Q$, thin the process to the intensity $\varrho_{\mathcal Q}$ (on a torus, after lifting $\mathcal Q$ as above), and forget the relations between boxes. In one box the labels lie in an interval of length
\[
w=\abs{\nabla F}\,T_1\varrho_{\mathcal Q}^{-1/\bar d}+2N^{-218\varepsilon}+2\varepsilon' .
\]
The first term is at least $N^{-202\varepsilon}$, so its logarithm differs from $\log w$ by at most $N^{-15\varepsilon}$. By~\eqref{eq:box} each box contributes at most
\[
\kappa\Bigl(\alpha_*+\log\abs{\nabla F}-\tfrac1{\bar d}\log\varrho_{\mathcal Q}+N^{-15\varepsilon}\Bigr).
\]
The boxes have diameter at most $N^{-147\varepsilon}$, hence they fill $\mathcal Q$ up to a fraction $N^{-26\varepsilon}$. The terms in the bracket are $O(\log N)$, the oscillations on $\mathcal Q$ are as in the lower bound, and $\varrho_-\ge(1-N^{-9\varepsilon})\varrho$. The part of $R$ not covered by cubes contained in $R''$ has mass at most $N^{1-9\varepsilon}$. Summation gives the claim with an error at most $N^{1-7\varepsilon}$.

\subsection{Deviations, and all regions at once}\label{subsec:deviations}
First fix a region $R$ in $\mathfrak B$ of the form $\{b<\eta<c\}$, on which $N^{1-2\delta}\le\varrho\le N^{1+2\delta}$; nothing else is needed. If $\mu(R)=0$, almost surely $X\cap R$ is empty and there is nothing to show. Let $H$ be $\log Z(X\cap R)$ or one of the variables $\log Z_{l,s}(X\cap R)$, or $\log Z_{0,\tilde s}(X\cap R)$, the last one if $\tilde s\ge r$, which holds as soon as there is an admissible $\psi$ as in the theorem. Let $n_0=\abs{X\cap R}$, of mean $M\le N^{1+O(\delta)}$. Given $n_0=n$ the points are independent with law $\mu/M$. By~\eqref{eq:insertion} the conditional mean $a_n=\EE[H\mid n_0=n]$ satisfies $\abs{a_{n+1}-a_n}\le\log((n+1)/r)$ and $\abs{a_n}\le n\log((n+1)/r)$. We have $\PP(\abs{n_0-M}>N^{0.75})\le2\exp(-N^{0.45})$. By the last bound $\EE a_{n_0}^2\le N^C$, so by the Cauchy--Schwarz inequality this event contributes a negligible amount to $\EE H=\EE a_{n_0}$, and we get $\abs{a_n-\EE H}\le\frac12N^{0.8}$ when $\abs{n-M}\le N^{0.75}$. For such $n$, moving one point changes $H$ by at most $C\log N$. McDiarmid's inequality therefore bounds the probability that $\abs{H-a_n}>\frac12N^{0.8}$ by $2\exp(-N^{0.55})$. 

\emph{All regions.} Let $R=\{b<\eta<c\}$ be tame. Outside the box the values of $b$ and $c$ do not matter, and we truncate them at its two extreme heights. Round $b$ upwards and $c$ downwards to multiples of $r$ on a grid of mesh $r$, and take envelopes of slope at most one. We obtain a region $R'\subset R$, possibly empty, given by two functions that differ by at most $Cr$ from the truncated $b$ and $c$, among at most $\exp(N^{0.15})$ possible ones. The mass of $R\setminus R'$ is at most $N^{1+O(\delta)}r$. By Bernstein's inequality, outside an event of probability at most $\exp(-N^{0.35})$, all layers of thickness $Cr$ around the rounded graphs, restricted to the points where $N^{1-2\delta}\le\varrho\le N^{1+2\delta}$, contain fewer than $N^{1-200\varepsilon}$ points, and the restricted box contains at most $N^2$ points. By~\eqref{eq:insertion}, adding a point to a set of $n$ points changes each of the logarithms by at most $\log((n+1)/r)\le C\log N$, and the same holds for the means by the cost of deletions. So the variables for $R$ and $R'$, and their means, differ by at most $N^{1-199\varepsilon}$. A union bound over the regions $R'$ and the codes shows that, outside an event of probability at most $\exp(-N^{0.3})$, the variables $\log Z(X\cap R)$ and $\log Z_{l,s}(X\cap R)$ are within $2N^{1-199\varepsilon}$ of their means for all tame $R$ and all codes. The event is a finite union, hence measurable.

\begin{proof}[Proof of Theorem~\ref{thm:volume}]
Work outside this event. Part~(1) follows from Section~\ref{subsec:lower}, as does the last statement, for which $R$ and $s$ are fixed and only $\log Z_{0,\tilde s}$ has to be close to its mean. The set of $\lambda$ with a given code $(l,s)$ has volume at most $Z_{l,s}(X\cap R)$. Part~(2) follows from Section~\ref{subsec:upper} by summing over at most $\exp(N^{0.15})$ codes.

For (3), let $(l,s)$ be the code of $\lambda$, so that $l\le\tau_\lambda\le s$. By~\eqref{eq:code-width} the integral of $s-l$ against $\mu$ is at most $N^{1-200\varepsilon}$. For $\abs v\le\alpha$ and $z\in R$,
\[
\abs{l(z-v)-l(z)}\le l(z+2\alpha e)-l(z-2\alpha e),
\]
and the integral of the right side along a vertical line is at most $4\alpha$. Thus $\int_R\abs{\theta-l}\dd\mu\le N^{1-9\varepsilon+O(\delta)}$, and (3) follows.
\end{proof}

\section{A mixture of heat kernels with a heavy tail}\label{subsec:regularenvelope}
The derivatives of a Gaussian kernel, divided by the kernel, grow with the distance. The sinking barrier of Lemma~\ref{lem:sinking} needs a solution of the heat equation for which they stay small everywhere. A mixture of Gaussian kernels with a heavy tail has this property.

Let $G_s(x)=(4\pi s)^{-d/2}e^{-\abs x^2/4s}$ be the heat kernel, $t_0>0$, and for $t\ge t_0$
\[
k_t=\int_0^\infty r^{-2}e^{-1/r}\,G_{t-t_0+rt_0}\dd r .
\]
This is a probability density with $\partial_tk_t=\Delta k_t$, equal to $c_dt_0^{-d/2}(1+\abs x^2/4t_0)^{-1-d/2}$ at $t=t_0$. Its tail, unlike a Gaussian one, has small logarithmic derivatives.

\begin{lemma}\label{lem:kernel}
Let $\Lambda=1+\log(t/t_0)$. For $1\le i\le4$ and all $x$,
\[
\abs{D^ik_t(x)}\le C(\Lambda/t)^{i/2}k_t(x).
\]
Moreover $k_t\le Ct^{-d/2}$, $k_t(x)\ge ct^{-d/2}$ if $\abs x^2\le t$, and $k_t(x)\le Ct\abs x^{-d-2}$ if $x\ne0$.

For $\kappa'\in(0,1)$ and $s\ge\underline t>0$ we have $\abs{D^iG_s}\le C(\Lambda'/\underline t)^{i/2}(G_s+\kappa')$, with $\Lambda'=1+\log^+(\underline t^{-d/2}/\kappa')$.
\end{lemma}
\begin{proof}
We have $\abs{D^iG_s(x)}\le C\Lambda_s^{i/2}G_s(x)$ with $\Lambda_s=s^{-1}(1+\abs x^2/s)$. Let $\xi=\abs x^2/t$. Keeping in the integral the values of $r$ between $r_x$ and $2r_x$, $r_x=1+(t+\abs x^2)/t_0$, we obtain
\begin{equation}\label{eq:kernel-low}
k_t(x)\ge c\,\frac{t_0}t(1+\xi)^{-1-d/2}t^{-d/2}.
\end{equation}
The values of $r$ for which $\Lambda_s\le\mathsf B\Lambda/t$, $s=t-t_0+rt_0$, contribute at most what is claimed. Consider the others, with $\mathsf B$ large.

If $t\ge2t_0$, then $s\ge t/2$, so $\Lambda_s>\mathsf B\Lambda/t$ forces $\abs x^2/s^2\ge\mathsf B\Lambda/(2t)$. Hence $\Theta=\abs x^2/4s$ satisfies $\Theta\ge\frac14(\xi\mathsf B\Lambda/2)^{1/2}$ and $\Theta\ge\mathsf B\Lambda/16$. This part of $D^ik_t$ is at most $Ct^{-(i+d)/2}(1+\xi)^{i/2}e^{-\Theta}$. Since $e^{-\Theta/2}\le t_0/t$ and $e^{-\Theta/2}(1+\xi)^{3+d/2}\le C$, it is at most $Ct^{-i/2}k_t$ by~\eqref{eq:kernel-low}.

If $t_0\le t\le2t_0$, then $rt_0\le s\le(1+r)t_0$. The values $r\le1+\xi$ contribute at most
\[
\begin{split}
Ct_0^{-(i+d)/2}(1+\xi)^{i/2}&\int_0^{1+\xi}r^{-2-i-d/2}e^{-1/r-c\xi/(1+r)}\dd r\\
&\le Ct_0^{-(i+d)/2}(1+\xi)^{-1-(i+d)/2},
\end{split}
\]
and the values $r>1+\xi$ at most $Ct_0^{-(i+d)/2}(1+\xi)^{-1-(i+d)/2}$, because $\Lambda_s\le C/(rt_0)$. Compare with~\eqref{eq:kernel-low}. The bounds $k_t\le Ct^{-d/2}$ and $k_t(x)\ge ct^{-d/2}$ for $\abs x^2\le t$ are immediate from the definition. For the tail, note that $G_s(x)\le Cs\abs x^{-d-2}$. The values $r\le t/t_0$, for which $s\le2t$, thus contribute at most $Ct\abs x^{-d-2}$. For $r>t/t_0$ we have $rt_0\le s\le2rt_0$, and the substitution $u=\abs x^2/(8rt_0)$ gives
\[
\begin{aligned}
\int_{t/t_0}^\infty r^{-2}G_s(x)\dd r&\le C\int_0^\infty r^{-2}(rt_0)^{-d/2}e^{-\abs x^2/(8rt_0)}\dd r\\
&=C\,t_0\abs x^{-d-2}\int_0^\infty u^{d/2}e^{-u}\dd u .
\end{aligned}
\]

For the last assertion we may assume $\abs x^2>8\Lambda's$. Then
\[
G_s\,(1+\abs x^2/s)^2\le Cs^{-d/2}e^{-\abs x^2/8s}\le C\underline t^{-d/2}e^{-\Lambda'}\le C\kappa'.\qedhere
\]
\end{proof}

\section{Why a beginning never creates a list}\label{app:beginning}
We use the notation of the beginning of Section~\ref{sec:histories}, and $\mathcal O(D)$ as in Section~\ref{sec:volume}: $\lambda$ is uniform on $\mathcal O(D)$ under $\PP_D$ and $A_\tau=\{\lambda\le\tau\}$. If $\abs D=K$, the number $\abs{A_\tau}$ is binomial with parameters $K$ and $\tau$, and given $\abs{A_\tau}=n$ the set $A_\tau$ has the law of the first $n$ births. So for an order-invariant measure $m$ and $D=\Xi_K$, the set $A_\tau$ has the law of $\Xi_B$, where $B$ is binomial and independent of the births.

\subsection{A condition for uniform orders to have limits along subsequences}
\begin{lemma}\label{lem:tight}
Let $D_K$ be finite down-sets of $R$, where $R$ is a countable ordered set with finite pasts and $K$ runs through an infinite set of positive integers. Suppose that there are finite sets $F_j$, numbers $\tau_{j,K}\le1$, and $\varepsilon_j\to0$, $n_j\to\infty$ such that for $K\ge K(j)$ we have $\tau_{j,K}\abs{D_K}\ge n_j$ and
\[
\PP_{D_K}\bigl(\abs{A_{\tau_{j,K}}\setminus F_j}>\varepsilon_j\tau_{j,K}\abs{D_K}\bigr)\le\varepsilon_j .
\]
Then a subsequence of $\nu^{D_K}$ converges on initial segments to an order-invariant measure of $R$.
\end{lemma}
\begin{proof}
We may enlarge $F_j$ to a down-set. Let $N=\tau_{j,K}\abs{D_K}$. Except with probability $\varepsilon_j+4/N$, $\abs{A_\tau}\ge N/2$ and $\abs{A_\tau\setminus F_j}\le2\varepsilon_j\abs{A_\tau}$. Given $A_\tau=A$ the order of $A$ is uniform. Let $W$ be the set of the first $i<k$ births, contained in $F_j$. By Lemma~\ref{lem:contraction} for $(A\cap F_j)\setminus W\subset A\setminus W$, the next birth is in $F_j$ with probability at least $1-2\varepsilon_j-2k/N$. So the first $k$ births are in $F_j$ with probability at least $1-(2k+1)\varepsilon_j-(2k^2+4)/n_j$. For each $k$ the laws of the first $k$ births are tight, and Lemma~\ref{lem:BL}(1) applies to a diagonal limit.
\end{proof}

\subsection{A beginning takes a vanishing share of the births}
\emph{Part} (1). Suppose that the claim fails for some order-invariant measure. By Lemmas~\ref{lem:BL}(3) and~\ref{lem:freq} there is then an extremal one, $m$, with $\abs{\Xi_n\cap Z}/n\to c$ almost surely for a constant $c>0$. For every word $u$, $\nu^{\Xi_n}(u\text{ comes first})$ is the conditional probability of $u$ given $\Xi_n$ and the later births. It converges almost surely to $m(u\text{ comes first})$, because the tail $\sigma$-algebra is trivial. Fix a realization for which all this holds, and $k\ge1$. The laws $\mathrm{law}_k(\nu^{\Xi_n})$ converge pointwise to a probability measure on a countable set, hence in total variation. The set $I_n=\Xi_n\cap Z$ is a down-set of $\Xi_n$, and by~\eqref{eq:words}, for every word $u$ of $k$ elements of $Z$,
\[
\nu^{I_n}(u\text{ comes first})\le\prod_{i<k}\frac{n-i}{\abs{I_n}-i}\ \nu^{\Xi_n}(u\text{ comes first}),
\]
where the product tends to $c^{-k}$. So the laws $\mathrm{law}_k(\nu^{I_n})$ are tight for every $k$. By Lemma~\ref{lem:BL}(1) a diagonal limit is an order-invariant measure of $Z$, a contradiction.

\emph{Part} (2), \emph{existence of $m_Q$.} If $Q$ is finite, (1) shows that $P$ has no order-invariant measure. Let $Q$ be infinite. If a finite set $S$ has fewer than $k$ elements, we let $\mathrm{law}_k(\nu^S)$ be the unit mass at an additional symbol; this will happen with small probability only. Let $m$ be an order-invariant measure of $P$. By~(1) and bounded convergence, $\EE_m\abs{\Xi_K\cap Z}/K\to0$, so there is $\delta_N\to0$ with $\EE\abs{\Xi_B\cap Z}\le N\delta_N$ for every $B$ of mean $N$ that is binomial or Poisson and independent of the births. Let $K>N$, $\tau=N/K$, $D=\Xi_K$ and $D'=\Xi_K\cap Q$, an up-set of $D$. Let $A'_\tau$ be the set of the elements with label at most $\tau$ in a uniform order of $D'$, coupled with $A_\tau$ as in Lemma~\ref{lem:compare}(4), so that $A_\tau\cap Q\subset A'_\tau$. By this lemma, averaged over $D$, $\EE\abs{A'_\tau\setminus A_\tau}\le N\delta_N$. Given $A'_\tau$ its order is uniform, and if it has at least $k$ elements its first $k$ births are those of $D'$. Let $N\ge8k$. By the inequalities of Chebyshev and Markov, $\abs{A_\tau}\ge N/2$ and $\abs{A_\tau\cap Z}\le N/4$ except with probability $4/N+4\delta_N$. Then $A_\tau\cap Q$ and $A'_\tau$ have at least $N/4$ elements, and by Lemma~\ref{lem:compare}(3) the laws of their first $k$ births are at distance at most $8k\abs{A'_\tau\setminus A_\tau}/N$. On the exceptional event we bound the distance by one. So
\begin{equation}\label{eq:mq}
\bigl\|\EE_m\mathrm{law}_k(\nu^{\Xi_K\cap Q})-\EE\,\mathrm{law}_k(\nu^{\Xi_B\cap Q})\bigr\|\le C_k(\delta_N+N^{-1}),
\end{equation}
where $B$ is binomial with parameters $K$ and $N/K$. As $K\to\infty$, $B$ converges in total variation to a Poisson variable, so the second term converges. The first terms form a Cauchy sequence in total variation, and the limits are the laws of the first births of an order-invariant measure $m_Q$ of $Q$. The map is affine.

\emph{The limit of the sets.} We keep the pairs $(A_\tau,A'_\tau)$, for which
\begin{equation}\label{eq:ST}
A_\tau\cap Q\subset A'_\tau,\qquad\EE\abs{A'_\tau\setminus A_\tau}\le N\delta_N,\qquad\EE\abs{A_\tau\cap Z}\le N\delta_N .
\end{equation}
As $K\to\infty$ with $N$ fixed, the law of $A'_\tau$ converges in total variation to the law of $\Xi_{B'}$ under $m_Q$, where $B'$ is a Poisson variable of mean $N$, independent of the births. Indeed, given $D'$, $\abs{A'_\tau}$ is binomial with parameters $\abs{D'}$ and $N/K$, and given $D'$ and $\abs{A'_\tau}=n$, $A'_\tau$ is the set of the first $n$ births of $\nu^{D'}$. Conditionally on $D'$, replace the binomial variable by a Poisson variable of mean $N$. This changes its law by at most $N^2/K+N\abs{D\cap Z}/K$ in total variation, whose mean tends to zero. The new variable is independent of $D'$, so for each of its values $n$ we may average over $D'$, and the law of the set of the first $n$ births converges to that of $\Xi_n$ under $m_Q$, by definition of $m_Q$.

\emph{Injectivity.} Let $\tilde m$ be another measure with $\tilde m_Q=m_Q$, with the pairs $(\tilde A_\tau,\tilde A'_\tau)$. For $K$ large the laws of $A'_\tau$ and $\tilde A'_\tau$ are at distance at most $1/N$, so we can glue the two pairs such that $A'_\tau=\tilde A'_\tau$ outside an event of probability at most $1/N$. Let $J$ be the down-set of $P$ generated by $A_\tau\cap\tilde A_\tau\cap Q$. Then $J\subset A_\tau$, and outside this event $A_\tau\setminus J\subset(\tilde A'_\tau\setminus\tilde A_\tau)\cup(A_\tau\cap Z)$, a set of mean size at most $N(\delta_N+\tilde\delta_N)$; the same holds for $\tilde A_\tau$. As before, except with probability at most $C(1/N+\delta_N+\tilde\delta_N)$ the sets $A_\tau$ and $\tilde A_\tau$ have at least $N/2$ elements and lose at most $N/4$ of them when they are replaced by $J$. So by Lemma~\ref{lem:compare}(3) $\mathrm{law}_k(\nu^{A_\tau})$ and $\mathrm{law}_k(\nu^{\tilde A_\tau})$ are both close to $\mathrm{law}_k(\nu^J)$ on average. The mean of $\mathrm{law}_k(\nu^{A_\tau})$ differs from $\mathrm{law}_k(m)$ by at most $\PP(\abs{A_\tau}<k)$. Let $N\to\infty$: $m=\tilde m$.

\emph{Extremality.} Let $m$ be extremal, $w$ a word in $Q$, and $f(A)=\nu^{A\cap Q}(w\text{ comes first})$. Let $\mathcal G_K$ be generated by $\Xi_K$ and the later births. The proof of~\eqref{eq:mq}, before averaging, gives $\EE_m\abs{f(\Xi_K)-\EE[f(\Xi_B)\mid\mathcal G_K]}\le C_k(\delta_N+N^{-1})$. For fixed $N$, $\EE[f(\Xi_n)\mid\mathcal G_K]\to\EE_mf(\Xi_n)$ as $K\to\infty$, because the tail $\sigma$-algebra is trivial. Hence $f(\Xi_K)\to m_Q(w\text{ comes first})$ in $L^1$. The same is true of $f(A_\tau)$ as $N\to\infty$, uniformly in $K>N$, as $A_\tau$ has the law of $\Xi_B$. By~\eqref{eq:ST} and Lemma~\ref{lem:compare}(3), used as for~\eqref{eq:mq}, $\nu^{A'_\tau}(w\text{ comes first})$ tends to the same constant in probability. Let $K\to\infty$: this holds for $\nu^{\Xi_{B'}}(w\text{ comes first})$ under $m_Q$. But under $m_Q$, $\nu^{\Xi_n}(w\text{ comes first})$ converges almost surely to the conditional probability given the tail $\sigma$-algebra. This is therefore constant for every $w$, so the tail $\sigma$-algebra is independent of the whole sequence and is trivial. By Lemma~\ref{lem:BL}(3) $m_Q$ is extremal.\qed

\section{Which beginnings allow a list: the proofs}\label{app:every}
We prove Theorems~\ref{thm:every-profile} and~\ref{thm:every-beginning}, Proposition~\ref{prop:count}, and the statements of Section~\ref{subsec:examples}. The ideas for the two theorems are given in Section~\ref{sec:beginning}, before the proofs that are there. The position of an event $q$ is written $x_q$, and $\eta(v)$ is the height where $\log V=v$.

\emph{What is excluded.} The exceptional events of $Q$ in the proofs are those of Lemmas~\ref{lem:ceiling} and~\ref{lem:counts} and of the departure in the proof of Proposition~\ref{prop:early}. They involve neither $Z$ nor $\beta$. The regions of $Q$ that depend on $Z$ will be covered by small cubes, and (N1) holds for all cubes and all graphs at once; in the same way Lemma~\ref{lem:ceiling} holds for all barriers and all finite down-sets of $Q$ at once. Theorem~\ref{thm:beginning} is a statement about one fixed ordered set. This is why the theorems hold for all $Z$ at once, even if $Z$ depends on $Q$, and why nothing has to be said about the measurability of random beginnings. Relations between lightlike related events, which can occur if $Z$ depends on $Q$, play no role, since the margin in Lemma~\ref{lem:margin} is much larger than $\ell$.

\subsection{Few births leave the neighborhood of the generating events}
We control the births in a window that grows with their number; those farther away are treated separately, in the comparison that follows. For $C\subset\R^d$ and $\varepsilon>0$ let $C^\varepsilon$ be the set of points at distance at most $\varepsilon$ from $C$ in the maximum norm if $C$ is a closed cube, with faces parallel to the axes, and $C^\varepsilon=\{\abs x\ge R-\varepsilon\}$ if $C=\{\abs x\ge R\}$, $R>\varepsilon$. We call these sets $C$ \emph{simple}. A point outside $C^\varepsilon$ has distance at least $\varepsilon$ from $C$.

\begin{lemma}\label{lem:notravel}
Let the expansion belong to the class \textup{(R)} with $\blur<\infty$. Almost surely the following holds for every $\varepsilon>0$. There are $k_0$, a function $n_0(k)$ and numbers $\delta_k\to0$, which depend on $Q$ and $\varepsilon$ but not on $C$, such that for every simple set $C$ (with $R>\varepsilon$ in the second case), $k\ge k_0$, $n\ge n_0(k)$ and every down-set $I$ of $Q$ with at most $n$ elements that is generated by elements with positions in $C\cap\{\abs x\le(\log n)^4\}$,
\[
\EE_I\,\#\bigl\{x\in A_{k/n}:\ x_x\notin C^\varepsilon,\ \abs{x_x}\le(\log k)^4\bigr\}\le\delta_kk .
\]
Moreover, for all large $n$, every element $q$ of a down-set of $Q$ with at most $n$ elements satisfies $\log V(q)\le\abs{x_q}^{1/3}$ if $\abs{x_q}>(\log n)^4$.
\end{lemma}
Here $x_q$ is the position of $q$, and $A_\tau$ is defined with $\PP_I$ as in Section~\ref{subsec:compare}.
\begin{proof}
We fix $Q$ outside the events $\mathcal B_n$ of Lemma~\ref{lem:ceiling} and the exceptional events of (N1), (N2) in Lemma~\ref{lem:counts} for large $n$, and outside those of the departure in the proof of Proposition~\ref{prop:early} for large integers $J$. The latter holds for all down-sets with at most $2e^J$ elements and for every $\kappa\in[J^{-K},1]$, where $K$ is the constant chosen below, with a constant $C_2$ that does not depend on $\kappa$. Indeed, in the Mecke integral there we let the levels $v$ start at $J-K\log J$ for all these $\kappa$; only $\ell(v)\ge v^{-C}$ is used in it, and its bound does not change. Then the number of elements of the down-set, at most $2e^J$, gives $v\le J+C\log J$ for the levels of the elements with $\abs x\le J^4$ and level at least $J+\log\kappa$. So these levels are in $[J-K\log J,J+C\log J]$, where $\ell$ is comparable to $\ell(J)$, and the rest of the argument applies. The elements with $\abs x>J^4$ satisfy $\log V\le\abs x^{1/3}$. With $J=\lceil\log n\rceil$ we get the last claim; for $(\log n)^4<\abs x\le J^4$ use the first bound.

\emph{The departure.} Let $w\in[\log k,\log k+1)$ be defined by $e^{w-J}=k/n$, $J=\lceil\log n\rceil$, let $K>4d$ be large enough for Lemma~\ref{lem:sinking}, and $\kappa=(w/2)^{-K}$. By the departure $I$ is at scale $J$ under a barrier $e^E(\kappa+k_{t(v)}*\nu)$ of Lemma~\ref{lem:sinking}, with $\abs\nu\le C_2$. The measure $\nu$ lives on points at distance at most $C\ell(J)$ from positions of elements $z$ of $I$ with $\abs{x_z}\le J^4$ and level at least $J+\log\kappa$. Such an element $z$ is below or equal to a generator $g$. The level of $g$ is at most $J+C\log J$, so
\[
\abs{x_z-x_g}\le\eta_g-\eta_z\le C\ell(J)\log J .
\]
Hence $\nu$ is carried by the points at distance at most $C\ell(J)\log J$ from $C$. By~\eqref{eq:sigma}, $\ell(J)\log J\to0$, so this distance is less than $\varepsilon/2$ for large $J$.

\emph{The descent.} We go down from $J$ to $w$ as in~\eqref{eq:iterate}; the barrier is used at levels at least $w-L\log w\ge w/2$, where it is defined. So, except with $\PP_I$-probability at most $C\exp(-e^{w/4})$, $A_{k/n}$ is under this barrier at scale $w$. There
\[
t(w)=A\ell(J)^2+\blur(w,J+1)\le C\sigma(w),
\]
by~\eqref{eq:sigma}, since $\sigma$ is nonincreasing. By (N1) and (N2), the number of elements of $Q$ under the barrier at scale $w$, with $\abs x\le w^4$ and $x\notin C^\varepsilon$, is at most
\[
Ce^w\Bigl(\kappa w^{4d}+\int_{\R^d\setminus C^\varepsilon}k_{t(w)}*\nu\dd x\Bigr)+2e^{(1-c)w}\le Ck\Bigl(w^{4d-K}+\frac{\sigma(w)}{\varepsilon^2}+w^{-1}\Bigr).
\]
Here we used $k_t(x)\le Ct\abs x^{-d-2}$ from Lemma~\ref{lem:kernel} and that the points outside $C^\varepsilon$ are at distance at least $\varepsilon/2$ from the support of $\nu$. For (N1), the set $\{\abs x\le w^4\}\setminus C^\varepsilon$ is a ball or the difference between a ball and its intersection with a cube, and the graph of $V=e^{1/w}e^w\varphi_w$ has small slope for $\abs x\le w^4$, by Definition~\ref{def:ceiling}. The exceptional event contributes at most $\EE[\abs{A_{k/n}};\cdot]\le Ck\exp(-\frac12e^{w/4})$ by the Cauchy--Schwarz inequality, as $\abs{A_{k/n}}$ is binomial with mean at most $k$. The bound depends on $k$, $\varepsilon$ and the expansion only, and not on $C$.
\end{proof}

\subsection{The limiting distribution exists}
By Lemma~\ref{lem:BL}(3) and since convergence is a measurable event, it is enough to consider extremal measures. Fix $Q$ as in Lemma~\ref{lem:notravel}, and let $m$ be extremal. Let $\mu_n$ be $1/n$ times the number of the first $n$ births that are in $Q$ and have their position in the given set, a measure of mass $1-\zeta_n$, where $\zeta_n=\abs{\Xi_n\cap Z}/n\le1$ tends to zero almost surely, by Corollary~\ref{cor:beginning-as}, hence also in mean. Put
\[
T_n=\mu_n(\abs x>(\log n)^4).
\]

\emph{Far away.} Almost surely $T_n\to0$. Let $\mathsf M$ be a finite set of minimal elements of $P$. An element $q\in Q$ above $z\in\mathsf M$ satisfies $\abs{x_q}\le\eta_q+C_{\mathsf M}$. If $q\in\Xi_n$ and $\abs{x_q}>(\log n)^4$, then by the last part of Lemma~\ref{lem:notravel}, applied to $\Xi_n\cap Q$, and since $\ell$ is bounded, $\eta_q\le C\abs{x_q}^{1/3}+C$. This is impossible if $n$ is large. So $T_n\le1-f_n(\up{\mathsf M})$ for large $n$, and by Lemma~\ref{lem:freq}(3) $\limsup T_n\le m(x_1\notin\mathsf M)$, which is as small as we like.

\emph{Comparison.} Let $C$ be simple and $\varepsilon>0$. We claim that there are numbers $\delta'_k\to0$ such that almost surely for every $k\ge k_0$
\begin{equation}\label{eq:mass-stays}
\limsup_{n\to\infty}\mu_n(C)\le\EE_m\,\mu_k(C^\varepsilon)+\delta'_k .
\end{equation}
Given $\mathcal G_n$, let $D=\Xi_n$ and $\tau=k/n$. Let $I$ be the down-set of $Q$ generated by the elements of $D\cap Q$ with position in $C\cap\{\abs x\le(\log n)^4\}$, and $\hat I\subset D$ the down-set of $P$ generated by the same elements, so that $\hat I\cap Q=I$ and
\[
\abs I\ge n\bigl(\mu_n(C)-T_n\bigr).
\]
Write $A$, $\hat A$, $A'$ for the sets of elements with label at most $\tau$ under $\PP_D$, $\PP_{\hat I}$ and $\PP_I$. By Lemma~\ref{lem:compare}(1) we can couple $\hat A\subset A$, and by Lemma~\ref{lem:compare}(4) $\hat A\cap Q\subset A'$ with
\[
\EE\abs{A'\setminus\hat A}\le\EE\abs{\hat A\cap Z}\le\EE\abs{A\cap Z}.
\]
Let $\mathsf N(S)$ be the number of elements of $S\cap Q$ with position in $C^\varepsilon$. Then
\begin{align*}
\EE\,\mathsf N(A)&\ge\EE\,\mathsf N(\hat A)\ge\EE\abs{\hat A\cap Q}-\EE\,\#\{q\in\hat A\cap Q:x_q\notin C^\varepsilon\}\\
&\ge\EE\abs{A'}-\EE\abs{A\cap Z}-\EE\,\#\{q\in A':x_q\notin C^\varepsilon,\abs{x_q}\le(\log k)^4\}\\
&\qquad-\EE\,\#\{q\in A\cap Q:\abs{x_q}>(\log k)^4\}.
\end{align*}
Here $\EE\abs{A'}=\tau\abs I\ge k(\mu_n(C)-T_n)$, and the third term is at most $\delta_kk$ by Lemma~\ref{lem:notravel} if $n$ is large. Given $\mathcal G_n$, $A$ is the set of the first $\abs A$ births of $\Xi_n$, where $\abs A$ is binomial of mean $k$ and variance at most $k$, and is independent of their order. So replacing $A$ by $\Xi_k$ changes each count by at most $\sqrt k$ in mean. We obtain
\[
\EE\bigl[\mu_k(C^\varepsilon)+\zeta_k+T_k\mid\mathcal G_n\bigr]\ge\mu_n(C)-T_n-\delta_k-3k^{-1/2}.
\]
Let $n\to\infty$. As the tail $\sigma$-algebra is trivial, the left side tends almost surely to its mean. This is~\eqref{eq:mass-stays} with $\delta'_k=\EE\zeta_k+\EE T_k+\delta_k+3k^{-1/2}$.

\emph{Tightness.} Let $\alpha_k=\EE_m\mu_k$ and $C_R=\{\abs x\ge R\}$. By~\eqref{eq:mass-stays} and Fatou's lemma $\limsup_n\alpha_n(C_R)\le\alpha_k(C_{R-1})+\delta'_k$ for $k\ge k_0$, where $k_0$ and $\delta'_k$ are those for $\varepsilon=1$ and do not depend on $R$. So let $R\to\infty$ and then $k\to\infty$: the measures $\alpha_n$ are tight. Let $\beta$ be a limit point, a probability measure.

\emph{Conclusion.} In~\eqref{eq:mass-stays} let $k\to\infty$ along a sequence for which $\alpha_k\to\beta$, and then $\varepsilon\to0$. Since $C^\varepsilon$ is closed and decreases to $C$, almost surely
\[
\limsup_{n\to\infty}\mu_n(C)\le\beta(C)
\]
for every $C$ in a given countable family of simple sets. For each $j$ choose a grid of closed cubes of side $1/j$ whose faces have $\beta$-measure zero, and let $j'$ be an integer. The cubes of the grid that meet $\{\abs x\le j'\}$, together with $\{\abs x\ge j'\}$, cover $\R^d$, and the $\mu_n$-masses of the sets of this cover have a sum at least $1-\zeta_n$. As the faces have $\beta$-measure zero, the $\beta$-masses of the cubes have a sum at most one. If $B$ is one of these cubes,
\[
\liminf_n\mu_n(B)\ge1-\sum_{B'\ne B}\beta(B')-\beta(\{\abs x\ge j'\})\ge\beta(B)-\beta(\{\abs x\ge j'\}).
\]
Let $j'\to\infty$. So $\mu_n(B)\to\beta(B)$ for all cubes of all these grids. A continuous function with compact support is uniformly close to a function that is constant on the interiors of the cubes of a fine grid, and the faces have a $\mu_n$-mass that tends to zero, since the sum of the $\mu_n(B)$ over the cubes that meet a large ball tends to the $\beta$-mass of their union, while near infinity both measures are small. Hence $\mu_n\to\beta$ weakly, almost surely.\qed

\subsection{Brownian paths do not graze, and leave a margin}\label{subsec:scales}
From now on the setting is that of Section~\ref{subsec:criterion}, with $\eta_0=0$. We write $\mathsf W=\mathsf W^{x_*}$, where $x_*$ is a given point from which the path starts, at the Brownian time $\sigma=0$. 
For large $w$ put $\varpi_w=\sqrt w\,\ell(w)$. By the bound on $\dd\log\ell/\dd v$, $c\,\varpi_w^2\le\blur(w,2w)\le\sigma(w)$, and $\varpi_w\to0$. Constants $c,C$ depend on $d$, the expansion and the number $K$ below, and in Section~\ref{subsec:poisson} also on the parameters that occur there. We use
\[
\begin{gathered}
m_w=\frac{\varpi_w}{(\log w)^4},\quad
\rho_w=\frac{\varpi_w}{(\log w)^5},\quad
r_w=\frac{\varpi_w}{(\log w)^{20}},\\
s_w=\frac{\varpi_w^2}{(\log w)^{42}},\quad
L_w=\Bigl\lfloor\frac w{(\log w)^{12}}\Bigr\rfloor .
\end{gathered}
\]
Then $\ell(w)(\log w)^2=o(r_w)$, $\ell(w)^2(\log w)^{C}=o(s_w)$, and
\begin{equation}\label{eq:gtail}
\begin{gathered}
\text{a Gaussian displacement of time at most $Cs_w$ exceeds $r_w$,}\\
\text{and one of time at most $C L_w\ell(w)^2$ exceeds $\rho_w$,}
\end{gathered}
\end{equation}
each with probability at most $C\exp(-c(\log w)^2)$. Such a bound is smaller than any power of $w^{-1}$; we call it negligible.

\begin{lemma}\label{lem:recede}
With probability tending to one as $u\to\infty$, for all $w\ge v\ge u$
\[
\abs{\mathsf W_v-\mathsf W_w}\le\tfrac12\bigl(\eta(w)-\eta(v)\bigr)+C\ell(w)\log w,
\]
and the last term can be omitted if $w-v\ge C\log w$.
\end{lemma}
\begin{proof}
Let $w\le\frac32v$. Then $\sigma(v)-\sigma(w)\le C\ell(w)^2(w-v)$ and $\eta(w)-\eta(v)\ge c\,\ell(w)(w-v)$. Group the pairs by the integers $i=\lfloor v\rfloor$ and $j=\lfloor w\rfloor$. For given $i,j$ all these times lie in an interval of length at most $C\ell(j)^2(j-i+2)$. By the maximal inequality, applied for each of the at most $Cj$ values of $i$ with failure probability $j^{-4}$, for all such pairs outside an event of probability $u^{-1}$ we have $\abs{\mathsf W_v-\mathsf W_w}\le C\ell(w)\sqrt{(w-v+1)\log w}$, and $C\sqrt{(s+1)\log w}\le\frac c2s+C'\log w$; for $s\ge C''\log w$ the left side is at most $\frac c2s$. If $w>\frac32v$, cut $[v,w]$ into intervals whose ends have ratios between $\frac65$ and $\frac32$ and add. Each is longer than $C''\log w'$, where $w'$ is its upper end, so there is no error term.
\end{proof}

\begin{lemma}[Paths do not graze]\label{lem:graze}
The infimum of an empty family is $+\infty$. Let $n$ be large and let $\mathcal C$ be a countable family of triples $(x_i,\varrho_i,t_i)$ with $x_i\in\R^d$, $\varrho_i\ge c\,n\ell(n)$ and $t_i\ge\sigma(2n)$. Let $\Delta=\inf_i\bigl(\abs{x_*+\sqrt2W(t_i)-x_i}-\varrho_i\bigr)$. For $\abs\alpha\le\varpi_n$ and $a>0$
\[
\PP(\alpha\le\Delta\le\alpha+a)\le C\,\frac a{\varpi_n}.
\]
\end{lemma}
\begin{proof}
We may assume $a\le\varpi_n/8$. Write $\sqrt2W(t_i)=G+R_i$ with $G=\sqrt2W(\sigma(2n))$. The Gaussian vector $G$ is independent of all $R_i$, and its coordinates have variance $2\sigma(2n)\ge c\,\varpi_n^2$. Condition on the $R_i$ and put $c_i=x_i-x_*-R_i$. Then $\Delta=F(G)$ with $F(g)=\inf_i(\abs{g-c_i}-\varrho_i)$. We show that the shell $S=\{\alpha\le F\le\alpha+a\}$ is thin.

Let $\mathcal N$ be a finite set of unit vectors, which depends on $d$ only, such that every unit vector $e$ has $u\cdot e\ge\frac34$ for some $u\in\mathcal N$. Let $x\in S$. For some $i$ the number $r=\abs{x-c_i}$ satisfies $\varrho_i+\alpha\le r\le\varrho_i+\alpha+2a$. It is much larger than $\varpi_n=\sqrt n\,\ell(n)$. Let $u\in\mathcal N$ with $u\cdot(x-c_i)\ge\frac34r$. For $4a<t\le\varpi_n$
\[
\abs{x-tu-c_i}\le r-\frac34t+\frac{t^2}{2r}\le r-\frac t2,\qquad\text{so }F(x-tu)\le\alpha+2a-\frac t2<\alpha ,
\]
and $x-tu\notin S$. Let $S_u$ be the Borel set of the $x\in S$ for which $u$ can be chosen in this way, for some $i$; these sets cover $S$. On a line of direction $u$, two points of $S_u$ at distance at most $\varpi_n$ are at distance at most $4a$. So $S_u$ has volume at most $Ca\varpi_n^{d-1}$ in every ball of diameter $\varpi_n$, and so has $S$. Cover $\R^d$ by such balls, centered at the points of a lattice of mesh $c\,\varpi_n$. As the standard deviation of $G$ is at least $c\,\varpi_n$, the maxima of its density over these balls have a sum at most $C\varpi_n^{-d}$. Hence $\PP(G\in S)\le Ca\varpi_n^{d-1}\varpi_n^{-d}$.
\end{proof}

\begin{lemma}[A margin for free]\label{lem:margin}
Suppose that numbers $v_z$ with $\{z:v_z\le u\}$ finite for every $u$ satisfy the following: with positive probability, for all but finitely many $z$,
\begin{equation}\label{eq:slack}
\eta_z+\abs{\mathsf W_{v_z}-x_z}\ge\eta(v_z)-m_{v_z}.
\end{equation}
Then with probability tending to one as $u\to\infty$, for all $z$ with $v_z\ge u$ and all $v\in[u,v_z]$,
\begin{equation}\label{eq:marginall}
\eta_z+\abs{\mathsf W_v-x_z}\ge\eta(v)+m_v .
\end{equation}
\end{lemma}
\begin{proof}
By the zero--one law~\eqref{eq:slack} holds for all $z$ with $v_z\ge u$, with probability tending to one. For $n=2^k$ apply Lemma~\ref{lem:graze} to the triples $(x_z,\eta(v_z)-\eta_z,\sigma(v_z))$, $v_z\in[n,2n]$; the radii are at least $\eta(n)\ge c\,n\ell(n)$, as $\eta_z\le0$. For the block that contains $u$ we take only the $z$ with $v_z\ge u$. We have $m_v\le C\varpi_n(\log n)^{-4}$ for $v\in[n,2n]$. With $\alpha=-C\varpi_n(\log n)^{-4}$ and $a=4C\varpi_n(\log n)^{-4}$, for the same $C$, we see that the probability that~\eqref{eq:slack} holds for all these $z$, but not $\eta_z+\abs{\mathsf W_{v_z}-x_z}\ge\eta(v_z)+2m_{v_z}$, is at most $C(\log n)^{-4}\le Ck^{-4}$. The sum over $n\ge u/2$ tends to zero. So~\eqref{eq:marginall} holds at $v=v_z$ with $2m_{v_z}$ in place of $m_v$. For $v<v_z$ Lemma~\ref{lem:recede} gives
\[
\eta_z+\abs{\mathsf W_v-x_z}\ge\eta(v)+\tfrac12\bigl(\eta(v_z)-\eta(v)\bigr)+2m_{v_z}-C\ell(v_z)\log v_z .
\]
If $v_z-v\le v^{0.9}$, then $m_{v_z}=(1+o(1))m_v$ and the claim follows. Otherwise $w-v\ge C\log w$ for $w=v_z$, the last term is absent, and $\eta(v_z)-\eta(v)\ge c\,\ell(v)v^{0.9}\ge2m_v$.
\end{proof}
So (E), the same condition with the slack~\eqref{eq:slack}, and the same with the margin~\eqref{eq:marginall}, are equivalent for given $x_*$ and $(v_z)$. For a centered ball of radius $\sqrt t\,\phi(t)$, which the path must not leave, the principle is classical, with a larger margin: Feller showed that the upper and lower classes in the law of the iterated logarithm for sums of bounded independent variables, under a condition on the bounds, do not change if $\phi$ is replaced by $\phi+\mathrm{const}/\phi$~\cite[Theorem~8]{Feller}. We need it for arbitrary families of moving balls, where no integral test is available.

\subsection{Equivalent ways to count the initial events}
\begin{proof}[Proof of Proposition~\ref{prop:count}]
Suppose (E). By Lemma~\ref{lem:margin}, almost surely, for all large $v$ the path sees at level $v$ no $z$ with $v_z\ge v$. So for fixed $u$ and large $v$ the number of initial events that it sees at level $v$ is at most
\begin{equation}\label{eq:seen}
\#\{z:v_z<u\}+e^v\sum_{v_z\ge u}e^{-v_z},\qquad\text{hence it is }o(e^v).
\end{equation}
This is (3), and (3) implies (2), also with $a=0$, that is $x\in\mathsf G_Z$. Suppose (2). For $j$ larger than some constant let $\mathcal Y_j$ be a finite set in $\{\abs y\le j\}$ with at most $j^C$ elements such that every point of this ball is at distance at most $\ell(j)$ from $\mathcal Y_j$. This is possible since $\ell(j)\ge j^{-C}$. Let
\[
\Lambda_j=\bigcup\bigl\{\{z:\eta_z+\abs{x_z-y}<\eta(j)-\ell(j)\}:\ y\in\mathcal Y_j,\ N_y(\eta(j)-\ell(j))\le j^ae^j\bigr\}.
\]
For the other $j$ let $\Lambda_j=\emptyset$. Then $\abs{\Lambda_j}\le j^{a+C}e^j$. Suppose that $\abs{\mathsf W^x_j}\le j$ and $N_{\mathsf W^x_j}(\eta(j))\le j^ae^j$, and let $y\in\mathcal Y_j$ be at distance at most $\ell(j)$ from $\mathsf W^x_j$. Then $N_y(\eta(j)-\ell(j))\le j^ae^j$, and an initial event with $\eta_z+\abs{x_z-\mathsf W^x_j}<\eta(j)-2\ell(j)$ belongs to $\Lambda_j$. So with positive probability, for all integers $j\ge j_0$,
\begin{equation}\label{eq:slackL}
\eta_z+\abs{\mathsf W^x_j-x_z}\ge\eta(j)-2\ell(j)\quad\text{for all }z\notin\Lambda_j .
\end{equation}
Let $u_z$ be the least $j\ge2$ with $z\in\Lambda_j$. It is finite, since otherwise~\eqref{eq:slackL} for $j\to\infty$ is absurd. For all but finitely many $z$ we have $u_z>j_0+1$, and~\eqref{eq:slackL} holds with $j=v^0_z:=u_z-1$. As $\ell(j)=o(m_j)$, where $m_j$ is the margin of Section~\ref{subsec:scales}, this is the hypothesis~\eqref{eq:slack} of Lemma~\ref{lem:margin} for the numbers $v_z^0$. So almost surely $\eta_z+\abs{\mathsf W^x_{v_z^0}-x_z}\ge\eta(v_z^0)+m_{v_z^0}$ for all but finitely many $z$. Put $v_z=v^0_z+(a+C+2)\log(1+v^0_z)$. By Lemma~\ref{lem:recede}, almost surely, for all but finitely many $z$, both $\eta(v_z)-\eta(v_z^0)$ and $\abs{\mathsf W^x_{v_z}-\mathsf W^x_{v^0_z}}$ are $O(\ell(v_z^0)\log v_z^0)=o(m_{v_z^0})$, and the path does not see $z$ at level $v_z$. Finally
\[
\sum_ze^{-v_z}\le\sum_{j\ge2}\abs{\Lambda_j}\,e^{-(j-1)}j^{-a-C-2}\le e\sum_jj^{-2}<\infty .
\]
This is (1). If $\mathsf G_Z\ne\emptyset$, take $a=0$; the sets $\Lambda_j$ and the numbers $u_z$, $v_z$ do not depend on $x$, which enters only through $j_0$ and the finitely many exceptions.
\end{proof}

\subsection{Cutting the barrier}
Let $\psi=\psi_1$ be the function of Lemma~\ref{lem:resting} with $\lambda=1$, and
\[
\mathsf E(v)=B\int_v^\infty\frac{(\log s)^{90}}{s^2}\dd s .
\]

\begin{lemma}\label{lem:localceil}
There are $B$, $K$ and $C$ such that for $w\ge C$, every positive measure $\gamma$ on $\R^d$ of mass at most $C_3$, every $\theta\in[1,3]$ and every $s\ge s_w$,
\[
\varphi_v=\theta e^{\mathsf E(v)}\Bigl(\gamma*G_{s+\blur(v,\infty)-\blur(w,\infty)}+\frac\psi{v^2}\Bigr)
\]
is a barrier with constant $K$ for $\frac12w\le v\le w+1$. Only $B$ and the threshold for $w$ depend on $C_3$.
\end{lemma}
\begin{proof}
The kernel has time at least $s-C\ell(w)^2\ge\frac12s_w$. We repeat the proof of Lemma~\ref{lem:resting} with this lower bound in place of~\eqref{eq:sigma}: by~\eqref{eq:gauss}, applied to $\gamma/\max(1,C_3)$, the first component satisfies $\ell^i\abs{D^iu}\le x^{i/2}(u+\psi/v^2)$ with $x=C(\log v)\,\ell(v)^2/s_w\le C(\log v)^{43}/v$. All errors in~\eqref{eq:ceilgain} are at most $C(x^2+x(\log v)/v)\varphi\le C(\log v)^{86}v^{-2}\varphi$, and $-\mathsf E'=B(\log v)^{90}/v^2$ dominates them. The terms with $\psi$ are as there, since $v\ell(v)^2\to0$. The condition~\eqref{eq:ceilgain} is homogeneous, so the factor $\theta$ is harmless. For $\abs x\le2v^4$, $\varphi_v\ge cv^{-4d-14}$, and $\varphi_v\le Cs_w^{-d/2}\le v^C$; this fixes $K$.
\end{proof}
The constants are chosen in this order: $K$, which may be increased; then $A$ and $C_2$ in Lemma~\ref{lem:sinking}, whose proof allows any large $K$; then $C_3=2C_2$; then $B$; then the thresholds. We take $K$ so large that $v^{-K}\le\psi(x)/(2v^2)$ for $\abs x\le v^4$. The counts (N1) and (N2) of Lemma~\ref{lem:counts} apply to these barriers. Indeed, by the bound on the first derivatives, the graph of $V=e^{1/w}e^w\varphi_w$ over $\{\abs x\le w^4\}$ has slope at most $C((\log w)^{43}/w)^{1/2}<\frac12$. We continue it by its values at the nearest point of the ball. On it $e^{-w}V$ lies between $w^{-C'}$ and $w^{C'}$ if $C'$ in (N1) is large compared with $K$. As (N1) holds for all such graphs at once, it does not matter that these barriers may depend on $Q$ or on the births.

The next lemma is the only thing we do with these barriers. For $H\subset\R^d$ let $H^{+r}$ be its closed $r$-neighborhood.

\begin{lemma}[Cutting]\label{lem:cut}
Let $D$ be a finite down-set of $Q$ under the barrier $\varphi$ of Lemma~\ref{lem:localceil}, with $\theta\le2$, at a scale $y\in[w-2L_w,w]$, and let $H\subset\R^d$ be a closed set such that every $q\in D$ with $\abs{x_q}\le y^4$ and $\log V(q)\ge y-K\log y$ has $x_q\in H$. Let $T=s+\blur(y,\infty)-\blur(w,\infty)$ be the time of the kernel at scale $y$, and put $\theta'=\theta(1+y^{-5})$. Let $C_*$ be a constant, fixed by the expansion, with $\blur(w-2L_w,w)\le C_*L_w\ell(w)^2$ for large $w$.
\begin{enumerate}
\item If $T\le s_w+C_*L_w\ell(w)^2$, then $D$ is under the same barrier with $\theta'$ and $\mathbf 1_{H^{+\rho_w}}\gamma$ in place of $\theta$ and $\gamma$.
\item If $T\ge2s_y$, then $D$ is under the barrier with parameters $\theta'$, $y$ in place of $w$, $s=s_y$, and the measure $\mathbf 1_{H^{+r_y}}\cdot(\gamma*G_{T-s_y})$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $q\in D$, $\abs{x_q}\le y^4$. If $\log V(q)<y-K\log y$, then $V(q)\le e^yy^{-K}\le e^y\psi(x_q)/y^2$, and $q$ is under every such barrier. Otherwise $x_q\in H$. In case (1) the part of $\gamma$ outside $H^{+\rho_w}$ contributes to $\gamma*G_T(x_q)$ at most $C_3\sup_{\abs\zeta\ge\rho_w}G_T(\zeta)$. In case (2) we write $\gamma*G_T=(\gamma*G_{T-s_y})*G_{s_y}$, and the part of $\gamma*G_{T-s_y}$ outside $H^{+r_y}$ contributes at most $C_3\sup_{\abs\zeta\ge r_y}G_{s_y}(\zeta)$. As $\sup_{\abs\zeta\ge\rho}G_T(\zeta)=(4\pi T)^{-d/2}e^{-\rho^2/4T}$ and the first factor is at most a power of $y$, both are negligible by the estimate behind~\eqref{eq:gtail}, hence at most $y^{-6}\psi(x_q)/y^2$, and are paid by the factor $1+y^{-5}$. The condition for $\abs{x_q}>y^4$ does not involve the barrier.
\end{proof}
Nothing is lost in either operation, except the mass that is cut: (1) refers to where the path was at the beginning of the interval, and (2) uses the semigroup property. We shall cut at most once at each integer scale, a second time at the ends of intervals, and at each cut $\theta$ is multiplied by $1+y^{-5}$. So if we start with $\theta=1$, then at all scales $\ge v$ the factor $\theta$ stays below $\Theta_v:=\prod_{y\ge v}(1+y^{-5})^2=1+O(v^{-4})$, wherever we start.

\subsection{If the criterion holds, there is a list}
\begin{proof}[Proof of Theorem~\ref{thm:every-beginning}: existence]
Fix $Q$ as in Theorem~\ref{thm:every-profile}, and outside the exceptional events $\mathcal B_n$ of Lemma~\ref{lem:ceiling} and those of Lemma~\ref{lem:counts} for large $n$. Let $Z$ be any beginning as in the theorem, let $\beta(\mathsf G_Z)=1$, and let $(v_z)$ be the common levels of Proposition~\ref{prop:count}. Let $\xi$ be a random point with law $\beta$, independent of $W$. In this proof $\mathsf W_v=\xi+\sqrt2\,W(\sigma(v))$. For each $x\in\mathsf G_Z$ the margin~\eqref{eq:marginall} holds for the path $\mathsf W^x$ with probability tending to one as $u\to\infty$, by Lemma~\ref{lem:margin}. By dominated convergence this is also true for $\mathsf W$. Lemma~\ref{lem:recede} concerns the increments of the path, and Lemma~\ref{lem:graze} holds with the same constants for all starting points. So both apply to $\mathsf W$. We go down through integer scales only.

\emph{Regions.} For $w\in\N$ let
\[
F_w=\up{\{z\in Z:v_z\ge w\}}\ \cup\ \{(\eta,x):\abs x+\eta\ge\tfrac12w^4\},
\]
an up-set of $P$ that grows when $w$ decreases. The set $Z\setminus F_w$ is contained in $\{z:v_z<w\}$ and is finite.

Let $Y$ be a large integer, $w_0=Y$ and $w_{i+1}=w_i-L_{w_i}$. We write $s_i,r_i,\rho_i,m_i$ for the numbers $s_{w_i}$ and so on of Section~\ref{subsec:scales}. For $\mu>0$ let
\[
H_i(\mu)=\bigl\{x:\ \eta_z+\abs{x-x_z}\ge\eta(\min(v_z,w_i))+\mu\ \text{ for all $z$ with }v_z\ge w_{i+1}\bigr\}
\]
and $H_i=H_i(\tfrac12m_i)$.

\emph{The killed process.} Let $\beta_Y$ be the restriction of $\beta$ to the closed ball $\{\abs x\le\frac18Y^4\}$. Start from $D_Y=D_Y^{\beta}$ of Section~\ref{subsec:profile}, which is under $\varphi^{\beta_Y}\le e^{\mathsf E}(\beta_Y*G_{\sigma}+\psi/v^2)$; for this we take $\lambda=1$ and use the kernel time $\sigma(Y)\ge2s_Y$. Let $\tilde A_Y$ be the down-set of $P$ generated by $D_Y$, minus $F_Y$. When $\tilde A_w$ is given, order it uniformly, let $A$ consist of its elements with label at most $e^{-1}$, and put $\tilde A_{w-1}=A\setminus F_{w-1}$. At the scales $w_i$, $i\ge0$, make a second removal: remove from $\tilde A_{w_i}$ the up-set $U_i$ generated by its elements $q\in Q$ with $\log V(q)\ge w_i-K\log w_i$ and $x_q\notin H_i$. All these sets are down-sets of $P$.

\emph{Barriers.} Let $a_i=\sigma(w_i)$ and $b_i=a_i-s_i$, so that $b_0<b_1<\cdots$, because $a_{i+1}-a_i\ge cL_{w_i}\ell(w_i)^2$ is much larger than $s_{i+1}$. Let $\gamma_i$ be the law of $\xi+\sqrt2W(b_i)$ restricted to the following event, whose probability is its mass:
\[
\mathsf A_i=\bigl\{\abs\xi\le\tfrac18Y^4,\ \xi+\sqrt2W(b_j)\in H_j^{+r_j},\ 0\le j\le i\bigr\}.
\]
For $v\in\N$ let $\mathsf V_v$ be the event that at all scales $w\in[v,Y]$, with $w_{i+1}\le w\le w_i$, the set $\tilde A_w\cap Q$, at $w_i$ after the second removal and at $w_{i+1}$ before it, is under the barrier
\begin{equation}\label{eq:killedceil}
\theta_ie^{\mathsf E(w)}\bigl(\gamma_i*G_{s_i+\sigma(w)-\sigma(w_i)}+\psi/w^2\bigr).
\end{equation}
Here $\theta_i\le\Theta_v$ is the product of the factors of all cuts made so far. For $w<Y$ we require this also of the set $A\cap Q$ from which $\tilde A_w=A\setminus F_w$ is obtained, with the barrier of the interval $w_{i+1}\le w<w_i$. We claim that $\PP(\mathsf V_v^c)\le\sum_{w\ge v}\exp(-e^{w/4})$. Indeed, by Lemma~\ref{lem:compare}(4) the elements of $Q$ with label at most $e^{-1}$ in a down-set $D$ of $P$ are contained, for a suitable coupling, in the corresponding set for $D\cap Q$, to which Lemma~\ref{lem:ceiling} applies. Removing elements does no harm. At $w_{i+1}$, after the second removal, Lemma~\ref{lem:cut}(2) with $H=H_{i+1}$ gives the barrier with the measure $\mathbf 1_{H_{i+1}^{+r_{i+1}}}(\gamma_i*G_{b_{i+1}-b_i})=\gamma_{i+1}$, since $s_i+a_{i+1}-a_i-s_{i+1}=b_{i+1}-b_i$. For $i=0$ the argument is the same, starting from $\beta_Y$ at time $0$.

\emph{What is removed.} If a down-set $I\subset D$ is ordered uniformly instead of $D$, then by Lemma~\ref{lem:compare}(1) the labels of $I$ increase in law as a vector. So by Strassen's theorem there is a coupling in which the sets $\{\lambda\le\tau\}$ for $I$ are contained in those for $D$, and by the same lemma the mean number of additional elements for $D$ is $\tau\abs{D\setminus I}$. Hence, if $\hat D_Y$ is $\tilde A_Y$ after the second removal and $A_v$ is the set of elements with label at most $e^{v-Y}$ in its uniform order, we can couple step by step, drawing at each scale the two sets of labels from this coupling, given the sets $\tilde A_w\subset A_w$ and independently of the past, so that $\tilde A_v\subset A_v$ and
\begin{equation}\label{eq:removed}
e^{-v}\EE\abs{A_v\setminus\tilde A_v}=\sum_{v\le w<Y}e^{-w}\,\EE\,\#\{\text{elements removed at scale }w\}.
\end{equation}
We estimate this sum, and the number of elements removed at the start; let $v$ be large. The scales $w_i$, the sets $H_i$ and the removals do not depend on $v$: we only stop at $v$, which may be inside an interval $[w_{i+1},w_i]$, and then $w_{i+1}\ge\frac12v$. In (b), (c) and (d) we count the elements removed at scale $w$ on the event $\mathsf V_w$. At each scale $w<Y$ at most $\abs{A_w}$ elements are removed, and $\EE\abs{A_w}^2\le Ce^{2w}$, so by the Cauchy--Schwarz inequality the exceptional events add at most $C\sum_{w\ge v}\exp(-\frac13e^{w/4})$ to~\eqref{eq:removed}.

(a) \emph{Initial events.} The removed elements of $Z$ at scale $w-1$ are outside $F_w$, so they have $v_z<w$. An element of $Z$ is not above an element of $Q$, so none is removed with $U_i$. The total is at most
\[
\sum_{w>v}e^{-w+1}\#\{z:v_z<w\}\le C\sum_ze^{-\max(v,v_z)}\longrightarrow0\qquad(v\to\infty).
\]

(b) \emph{Elements of $Q$ in $F_w$, $w_{i+1}\le w<w_i$.} Let $q$ be such an element; before the removal it was under~\eqref{eq:killedceil} at scale $w$, and by the previous removal $\abs{x_q}\le w^4$. So $\log V(q)\le w+K\log w+2$, or $\eta_q\le\eta(w)+C\ell(w)\log w$. Suppose $q\in F_w$ because $q$ is above some $z$ with $v_z\ge w$. Then $\eta_z+\abs{x_q-x_z}\le\eta(w)+C\ell(w)\log w$. If $x\in H_i^{+r_i}$, then
\[
\eta_z+\abs{x-x_z}\ge\eta(\min(v_z,w_i))+\tfrac12m_i-r_i\ge\eta(w)+\tfrac13m_i .
\]
So $x_q$ is at distance at least $\frac14m_i\ge2\rho_i$ from the support of $\gamma_i$, and the kernel in~\eqref{eq:killedceil} at $x_q$ is negligible. By (N1) and (N2), applied to the cubes of side $\ell(w)w^{-C}$ that meet the set of positions in question, there are at most $e^w(Cw^{-2}+w^{-10})$ such elements. Suppose now that $q\in F_w$ because $\abs{x_q}+\eta_q\ge\frac12w^4$. As $q$ was not removed at scale $w+1$, its position is in the annulus $\frac12w^4-Cw\le\abs x\le\frac12(w+1)^4+Cw$. The measure $\gamma_i*G_{s_i+\sigma(w)-\sigma(w_i)}$ in~\eqref{eq:killedceil} is at most $\beta*G_{\sigma(w)}$, so by the counts the number of these $q$ is at most $e^w$ times $C(\beta(\mathcal A_w^+)+w^{-2})$, where $\mathcal A_w^+$ is this annulus enlarged by $w^2$ on both sides, as in the proof of Theorem~\ref{thm:profile}. Each point belongs to a bounded number of these annuli. So the sum over $w\ge v$ is at most $C(\beta^{\mathrm{far}}(v)+v^{-1})$, with $\beta^{\mathrm{far}}(v)=\beta(\{\abs x\ge\frac1{16}v^4\})$ as in Section~\ref{subsec:profile}, and tends to zero as $v\to\infty$.

(c) \emph{The sets $U_{i}$, $i\ge1$.} An element of $U_i\cap Q$ is above some $q$ as in the definition of $U_i$. By~\eqref{eq:killedceil} the heights of both are within $C\ell(w_i)\log w_i=o(r_i)$ of each other, and so are their positions. Hence its position is outside $H_i(\frac12m_i+\frac12r_i)$. By the counts, where the cubes enlarge a set by less than $\ell(w_i)$, the number of these elements is at most $e^{w_i}$ times
\[
(1+o(1))\,\PP(\mathsf R_i)+Cw_i^{-2},\qquad\mathsf R_i=\mathsf A_{i-1}\cap\bigl\{\xi+\sqrt2W(a_i)\notin H_i(\tfrac12m_i+r_i)\bigr\}.
\]
Only the $i$ with $w_i\ge v$ matter, and for them $w_{i+1}\ge\frac12v$. Suppose that~\eqref{eq:marginall} holds for all $z$ with $v_z\ge\frac12v$ and all levels in $[\frac12v,v_z]$, and that $\abs{\mathsf W_{w}-\mathsf W_{w_i}}\le\rho_i$ for $w\in[w_{i+1},w_i]$ and all these $i$. Then $\mathsf W_{w_i}=\xi+\sqrt2W(a_i)\in H_i(m_i-2\rho_i)$ for these $i$, and no $\mathsf R_i$ occurs. So the probability that some $\mathsf R_i$ with $w_i\ge v$ occurs tends to zero as $v\to\infty$, uniformly in $Y$. If several occur, then $\mathsf A_i$ occurs for all of them but the last. Hence
\[
\sum_i\PP(\mathsf R_i)\le\PP\Bigl(\bigcup_i\mathsf R_i\Bigr)+\sum_i\PP(\mathsf R_i\cap\mathsf A_i).
\]
On $\mathsf R_i\cap\mathsf A_i$ the path is within $r_i$ of $H_i(\frac12m_i)$ at time $b_i$ and outside $H_i(\frac12m_i+r_i)$ at time $a_i=b_i+s_i$. So, up to a negligible probability, the number $\Delta$ of Lemma~\ref{lem:graze} for the triples $(x_z,\eta(\min(v_z,w_i))-\eta_z,b_i)$, $v_z\ge w_{i+1}$, lies in $[\frac12m_i-r_i,\frac12m_i+2r_i]$. By that lemma, with $n=\frac34w_i$, $\PP(\mathsf R_i\cap\mathsf A_i)\le C(\log n)^{-20}$. There are at most $Ck^{12}$ indices with $2^k\le w_i<2^{k+1}$, and $\sum_{k}k^{12-20}<\infty$. So the last sum, over $w_i\ge v$, tends to zero.

(d) \emph{The start.} At $w=Y$ there is no earlier cut. The elements of $D_Y$ with $\abs x+\eta\ge\frac12Y^4$ are at most $CY^{-3}e^Y$ in number, and those above some $z$ with $v_z\ge Y$, or in $U_0$, have positions outside $H_0(\frac12m_0+\frac12r_0)$. They are counted as in (c), with $\mathsf A_{-1}=\{\abs\xi\le\frac18Y^4\}$.

Altogether $e^{-v}\EE\abs{A_v\setminus\tilde A_v}\le\epsilon_v$ with $\epsilon_v\to0$, uniformly in $Y$; in the same way $\abs{\hat D_Y}\ge(1-\epsilon_Y)e^Y$, since $\abs{D_Y}\ge(1-\beta^{\mathrm{far}}(Y)-C\varepsilon_Y)e^Y$.

\emph{Conclusion.} On $\mathsf V_v$ the set $\tilde A_v$ is contained in $\mathcal K_v=\{z\in Z:v_z<v\}\cup\mathsf B_v$, where $\mathsf B_v$ is the set of $q\in Q$ with $\abs{x_q}\le v^4$ under $2(\beta*G_{\sigma(v)}+\psi/v^2)$ at scale $v$. This is a finite set that does not depend on $Y$. By the Cauchy--Schwarz inequality
\[
\EE\abs{A_v\setminus\mathcal K_v}\le\EE\abs{A_v\setminus\tilde A_v}+\bigl(\EE\abs{A_v}^2\bigr)^{1/2}\PP(\mathsf V_v^c)^{1/2}=o(e^v)
\]
uniformly in $Y$. So by Markov's inequality and Lemma~\ref{lem:tight} a subsequence of the uniform orders of $\hat D_Y$ converges to an order-invariant measure $m$ of $P$. More precisely, $\mathsf B_v$ can be taken under the barrier $\Theta_ve^{\mathsf E(v)}(\beta*G_{\sigma(v)}+\psi/v^2)$, which is above~\eqref{eq:killedceil} and does not depend on $Y$, and has $(1+o(1))e^v$ elements, while $\abs{A_v}$ is binomial of mean at least $(1-\epsilon_Y)e^v$; and $\#\{z:v_z<v\}=o(e^v)$. Moreover $\abs{\mathsf B_v\triangle D_v^\beta}=o(e^v)$. As in~\eqref{eq:filling}, $\EE\abs{A_v\triangle D_v^{\beta}}=o(e^v)$ uniformly in $Y$, for integers $v$. For real $v$ let $w=\lceil v\rceil+1$, let $Y\ge w$, and go down from $w$ to $v$. As $D_w^{\beta}$ contains no initial event, we compare inside $Q$. By Lemma~\ref{lem:compare}(4) there is a set $A'_v\supset A_v\cap Q$, given by a uniform order of $A_w\cap Q$, with
\[
\EE\abs{A_v\triangle A'_v}\le2\EE\abs{A_v\cap Z}\le2\EE\abs{A_w\cap Z}\le2\EE\abs{A_w\triangle D_w^{\beta}}=o(e^v).
\]
The sets $A_w\cap Q$ and $D_w^{\beta}$ are down-sets of $Q$. So by Lemma~\ref{lem:compare}(2), if we order $D_w^{\beta}$ uniformly instead of $A_w\cap Q$, the mean of $\abs{A'_v\triangle D_v^{\beta}}$ changes by at most $e^{v-w}\EE\abs{A_w\triangle D_w^{\beta}}=o(e^v)$, and for $D_w^{\beta}$ it is $o(e^v)$ by the proof of Theorem~\ref{thm:profile}. 

\emph{From labels to ranks.} Fix $k$ and let $v=\log k$. In the uniform order of $\hat D_Y$ let $\Xi^Y_k$ be the set of the first $k$ elements. One of the sets $A_v$ and $\Xi^Y_k$ contains the other, and $\abs{A_v}$ is binomial with mean $k_Y=e^{v-Y}\abs{\hat D_Y}$, so
\[
\EE\abs{A_v\triangle\Xi^Y_k}\le\sqrt{k_Y}+\abs{k_Y-k} .
\]
As $Y\to\infty$, $k_Y\to k$. The variable $\abs{\Xi_k\triangle D^\beta_{\log k}}$ is a bounded function of the first $k$ births, for fixed $k$. Let $Y\to\infty$ along the subsequence that defines $m$. We obtain $\EE_m\abs{\Xi_k\triangle D^\beta_{\log k}}\le\sqrt k+o(k)=o(k)$, where $o(k)$ refers to $k\to\infty$.

\emph{Uniqueness.} As $A_v$ is always a down-set of $P$ and $\EE\abs{A_v\triangle D_v^\beta}=o(e^v)$, there are finite down-sets $D^*_v$ of $P$ with $\abs{D^*_v\triangle D_v^\beta}=o(e^v)$. Put $I_n=D^*_{\log n}$, so that $\abs{I_n}/n\to1$. Let $m'$ be any order-invariant measure with $\EE_{m'}\abs{\Xi_k\triangle D^\beta_{\log k}}=o(k)$. Then $\EE_{m'}\abs{\Xi_n\triangle I_n}=o(n)$. Given $\Xi_n$, the first $k$ births are those of a uniform linear extension of $\Xi_n$. So by Lemma~\ref{lem:compare}(3), for fixed $k$ their law under $m'$ is at distance $o(1)$, as $n\to\infty$, from the law of the first $k$ elements of a uniform linear extension of $I_n$. The latter does not depend on $m'$. Hence $m'=m$. The property passes to the two parts of a mixture, because the errors are nonnegative; so $m$ is extremal. By Corollary~\ref{cor:as-profile} the limiting distribution of $m$ is $\beta$, and by Corollary~\ref{cor:nopartial} it is faithful.
\end{proof}

\subsection{If there is a list, the criterion holds}
\begin{proof}[Proof of Theorem~\ref{thm:every-beginning}: necessity]
Fix $Q$ as in Theorem~\ref{thm:every-profile} and outside the exceptional events named above, and let $Z$ be any beginning such that $P$ has an order-invariant measure. By Lemma~\ref{lem:BL}(3) it has an extremal one. Let $m$ be extremal. By Theorem~\ref{thm:every-profile} it has a limiting distribution $\beta$, which is not random. We show $\beta(\mathsf G_Z)=1$. In particular $\mathsf G_Z\ne\emptyset$, and with Corollary~\ref{cor:nopartial} and the existence part this proves the theorem. Let $u_0$ be a large integer.

\emph{The births at integer scales.} Let the births occur at the points of an independent Poisson process of rate one, and let $S_w$, $w\in\N$, be the set of events born before the time $e^w$. It is a down-set of $P$, and $\abs{S_w}$ is a Poisson variable of mean $e^w$. Given $S_y$ and the later births, the times of birth divided by $e^y$ are uniform on $\mathcal O(S_y)$. So the sets $S_{y-1},S_{y-2},\dots$ are obtained from $S_y$ by the descent of Section~\ref{sec:nolist}, with steps $h=1$. Moreover $e^{-w}\abs{S_w}\to1$ almost surely, so that $C_S=\sup_we^{-w}\abs{S_w}<\infty$.

\emph{Departure.} Let $J$ be a large integer and $\kappa=(J/2)^{-K}$. By the proof of Proposition~\ref{prop:early}, $S_J\cap Q$ is at scale $J$ under a barrier $e^E(\kappa+k_{t(v)}*\nu)$ of Lemma~\ref{lem:sinking}, where the mass of $\nu$ is at most $C_2$. This is a statement about all down-sets of $Q$ with at most $2e^J$ elements, valid for all large $J$. That proof is written for another value of $\kappa$. Its use of the Mecke formula and its construction of $\nu$ work for every $\kappa\in[J^{-C},1]$, with the same $C_2$: the exceptional events are still of probability at most $\exp(-e^{J/2})$, and $\ell$ at the heights concerned is still comparable to $\ell(J)$. Lemma~\ref{lem:sinking} requires levels above $\kappa^{-1/K}$. For our $\kappa$ this number is $\frac12J$, and the levels used in the next step are at least $w_0-L\log w_0>\frac12J$. On the event $\abs{S_J}>2e^J$, of probability at most $\exp(-ce^J)$, we put $\nu=0$ and count it among the exceptional events. We go down to $w_0=\lfloor\frac34J\rfloor$. By~\eqref{eq:iterate} and Lemma~\ref{lem:compare}(4), $S_{w_0}\cap Q$ is under this barrier, except with probability at most $C\exp(-e^{w_0/4})$. At this scale $\kappa\le Cw_0^{-K}$, which is at most $\frac12\psi/w_0^2$ for $\abs x\le w_0^4$ if $K$ is large. Moreover $k_{t(w_0)}=k_{t_0}*G_{T}$ with $T=\blur(w_0,J+1)\ge c\,J\ell(J)^2\ge2s_{w_0}$. As $e^E\le2$, $S_{w_0}\cap Q$ is under the barrier of Lemma~\ref{lem:localceil} for $w=w_0$, $s=s_{w_0}$, $\theta=1$ and
\[
\gamma_0=2\,\nu*k_{t_0}*G_{T-s_{w_0}},
\]
the measure $2\abs\nu$ times the law at time $T-s_{w_0}$ of $\xi+\sqrt2W$, where $\xi$ has the law $\nu*k_{t_0}/\abs\nu$ and is independent of $W$; if $\nu=0$ we put $\xi=0$. We take $C_3=2C_2$.

\emph{The descent, given the births.} Let $w_{i+1}=w_i-L_{w_i}$ as before, as long as $w_i>u_0$. In the last of these intervals we stop at $u_0$, which may lie inside it, and we do not change the barrier there: the intervals $i$ with $w_{i+1}\le u_0$ need no successor. Only the scales $w\ge u_0$ are considered below. For $u_0\le w\le w_0$ let
\[
\mathsf H_w=\{x_q:\ q\in S_w\cap Q,\ \abs{x_q}\le w^4,\ \log V(q)\ge w-K\log w\},
\]
a finite set that depends on $S_w$. With $b_i=\blur(w_i,J+1)-s_i$ let $\gamma_i$ be $2\abs\nu$ times the law of $\xi+\sqrt2W(b_i)$ restricted, again without normalization, to the event that
\[
\operatorname{dist}\bigl(\xi+\sqrt2W(b_j),\,\mathsf H_w\bigr)\le\rho_{w_j}\quad\text{for all $j<i$ and all integers }w\in(w_{j+1},w_j],
\]
and for $w_{i+1}\le w\le w_i$ let $\gamma_{i,w}$ be the restriction of $\gamma_i$ to the intersection of the sets $\mathsf H_{w'}^{+\rho_{w_i}}$, $w\le w'\le w_i$, where $w'>w_{i+1}$. We claim that for all integers $w\in[u_0,w_0]$ the set $S_w\cap Q$ is under
\[
\theta_we^{\mathsf E(w)}\bigl(\gamma_{i,w}*G_{s_i+\blur(w,w_i)}+\psi/w^2\bigr),
\]
with $\theta_w=\prod_{j=w}^{w_0}(1+j^{-5})^2$, except with probability at most $C\exp(-e^{u_0/4})$, uniformly in $J$. This follows by going down one scale at a time. The barrier at scale $w$ depends on the sets $S_{w'}$ with $w'\ge w$ only. Given these, the next set is covered by Lemma~\ref{lem:ceiling}, which holds for all barriers and all down-sets at once, and by Lemma~\ref{lem:compare}(4). Then we cut with $\mathsf H_{w}$ by Lemma~\ref{lem:cut}(1). If $w_{i+1}>u_0$, at $w_{i+1}$ we first pass from the interval $i$ to the interval $i+1$ by Lemma~\ref{lem:cut}(2) with $H=\R^d$; the new measure is $\gamma_{i,w_{i+1}}*G_{b_{i+1}-b_i}=\gamma_{i+1}$.

So with probability at least $1-C\exp(-e^{u_0/4})$ the claim is true for infinitely many $J$. Letting $u_0\to\infty$ we see that almost surely there is $u_0$ for which it is true for infinitely many $J$. We fix a realization of the births with this property, with $e^{-w}\abs{S_w}\to1$, with $\abs{\Xi_n\cap Z}/n\to0$ (Corollary~\ref{cor:beginning-as}) and with limiting distribution $\beta$. From now on the sets $S_w$ are deterministic. The objects $u_z$, $\alpha$ and $\mathsf G'$ below depend on the realization, but $\beta$ and $\mathsf G_Z$ do not.

\emph{The levels.} For $z\in Z$ let $u_z$ be the least integer $w\ge u_0$ such that $z$ precedes an element of $S_w\cap Q$, or $\infty$. If $u_z=w$, then $z\in S_w$, because $S_w$ is a down-set. So at most $C_Se^w$ elements have $u_z=w$. If $w<u_z$ and $q\in S_w\cap Q$ gives an element of $\mathsf H_w$, then $z\not\prec q$, so
\[
\eta_z+\abs{x_q-x_z}\ge\eta_q\ge\eta(w)-C\ell(w)\log w .
\]
Write $\mathsf W^J_w=\xi+\sqrt2W(\blur(w,J+1))$. For an integer $u\ge u_0$ let $\mathsf S^J_u$ be the event that
\begin{equation}\label{eq:slackJ}
\eta_z+\abs{\mathsf W^J_w-x_z}\ge\eta(w)-\tfrac12m_w\ \ \text{for all integers $w\in(u,w_0]$, $z$ with }u_z>w .
\end{equation}
Suppose that the path satisfies the conditions in the definition of $\gamma_{i,u}$, at all integer scales in $(u,w_0]$, and that for each $i$ with $w_i>u$ it stays within $\rho_{w_i}$ of $\xi+\sqrt2W(b_i)$ from the time $b_i$ to the time $\blur(\max(w_{i+1},u),J+1)$. The conditions refer to the position at the time $b_i$, which precedes the time $\blur(w_i,J+1)$ of the level $w_i$ by $s_i$; this is why the displacement is counted from $b_i$. Then a point of $\mathsf H_w$, $w_{i+1}<w\le w_i$, is within $2\rho_{w_i}$ of $\mathsf W^J_w$, and as $\rho=o(m)$, $\mathsf S^J_u$ occurs if $u$ is large. The length of this time interval is at most $s_i+CL_{w_i}\ell(w_i)^2\le C'L_{w_i}\ell(w_i)^2$, so, as in the proof of Lemma~\ref{lem:recede}, the condition on the displacements fails with probability at most $\epsilon_u\to0$, uniformly in $J$.

\emph{An upper bound at scale $u$.} Let $\alpha_J=2\abs{\nu_J}\pi_J$, where $\nu_J$ is the measure $\nu$ for $S_J$ and $\pi_J$ the law of $\xi$; its mass is at most $2C_2$. Let $B$ be a closed cube. By the definition of $\gamma_{i,u}$, the measure $\gamma_{i,u}*G_{s_i+\blur(u,w_i)}$ gives to $B$ at most $2\abs{\nu_J}$ times the probability that $\mathsf W^J_u\in B$ and that the path satisfies the conditions there at all scales in $(u,w_0]$. By the counts, for our infinitely many $J$,
\begin{equation}\label{eq:upperJ}
\begin{split}
&e^{-u}\#\{q\in S_u\cap Q:x_q\in B\}\\
&\qquad\le(1+o(1))\int\alpha_J(\dd x)\,\PP\bigl(\mathsf S^J_u,\ \mathsf W_u^J\in B\mid\xi=x\bigr)+o(1),
\end{split}
\end{equation}
where $o(1)$ refers to $u\to\infty$ with $B$ fixed, and is uniform in $J$.

\emph{The limit $J\to\infty$.} Choose a subsequence of these $J$, the same for all $u$, along which $\alpha_J$ converges vaguely to a measure $\alpha$ of mass at most $2C_2$. If $\mathsf W^J_u\in B$ and $\abs\xi>R$, the path has moved by at least $R-C_B$ in a bounded time, so the part $\abs\xi>R$ of~\eqref{eq:upperJ} is small if $R$ is large, uniformly in $J$. On $\{\abs\xi\le R\}$, with $\alpha(\{\abs x=R\})=0$, the measures converge weakly. Consider first the conditions in $\mathsf S^J_u$ for finitely many pairs $(w,z)$ only. They are closed, $\blur(w,J+1)\to\sigma(w)$ and $W$ is continuous, so we may pass to the limit. Then let the finite family of pairs increase. We obtain
\[
e^{-u}\#\{q\in S_u\cap Q:x_q\in B\}\le(1+o(1))\!\int\!\alpha(\dd x)\,\PP\bigl(\mathsf S^x_u,\ \mathsf W_u^x\in B\bigr)+o(1),
\]
where $\mathsf S^x_u$ is the event that $\eta_z+\abs{\mathsf W^x_w-x_z}\ge\eta(w)-\frac12m_w$ for all integers $w>u$ and all $z$ with $u_z>w$.

\emph{The limit $u\to\infty$.} The events $\mathsf S^x_u$ increase with $u$. Whether one of them occurs depends on $W$ near time zero only, up to the choice of $u$. So the probability of $\bigcup_u\mathsf S^x_u$ is zero or one. Let $\mathsf G'$ be the set of $x$ for which it is one; it is Borel for the same reason as $\mathsf G_Z$. The first $\abs{S_u}$ births have the limiting distribution $\beta$, and the proportion of elements of $Z$ among them tends to zero, so the lower limit of the left side is at least $\beta(\operatorname{int}B)$. As $\mathsf W^x_u\to x$ and $\alpha$ is finite, we get
\[
\beta(\operatorname{int}B)\le\alpha(B\cap\mathsf G')\qquad\text{for every closed cube }B.
\]
An open set is a disjoint union of countably many half-open cubes of grids whose faces have measure zero for $\alpha$ and $\beta$. So $\beta(O)\le\alpha(O\cap\mathsf G')$ for every open set $O$, and by regularity for every Borel set. In particular $\beta(\R^d\setminus\mathsf G')=0$.

\emph{We show that $\mathsf G'\subset\mathsf G_Z$.} Let $x\in\mathsf G'$. If $u_z=\infty$ for some $z$, then letting $w\to\infty$ in the condition we get a contradiction. So all $u_z$ are finite. Put $v_z=u_z-1$ for $u_z\ge u_0+2$ and $v_z=u_0$ for the others, which are finitely many. Then $\{z:v_z\le v\}$ is finite for every $v$, and almost surely~\eqref{eq:slack} holds for $\mathsf W^x$ and all but finitely many $z$. By Lemma~\ref{lem:margin}, almost surely $\eta_z+\abs{\mathsf W^x_{v_z}-x_z}\ge\eta(v_z)+m_{v_z}$ for all but finitely many $z$.

\emph{The price.} The sum $\sum e^{-v_z}$ may be infinite, but the margin pays for it. Let $v'_z=v_z+2\log v_z$. By Lemma~\ref{lem:recede}, almost surely, for all but finitely many $z$, both $\eta(v'_z)-\eta(v_z)$ and $\abs{\mathsf W^x_{v'_z}-\mathsf W^x_{v_z}}$ are at most $C\ell(v_z)\log v_z=o(m_{v_z})$. Hence the path does not see $z$ at level $v'_z$. For $w\ge u_0+2$ at most $C_Se^w$ elements have $v_z=w-1$, so
\[
\sum_ze^{-v'_z}=\sum_ze^{-v_z}v_z^{-2}\le C'_S+C_S\sum_{w\ge u_0+2}e^{w}e^{-(w-1)}(w-1)^{-2}<\infty .
\]
Here $C'_S$ is the contribution of the finitely many $z$ with $v_z=u_0$. This is (E) for $x$, and $x\in\mathsf G_Z$ by Proposition~\ref{prop:count}.
\end{proof}

\subsection{Poisson beginnings: the examples}\label{subsec:poisson}
We now prove the statements of Section~\ref{subsec:examples}, whose setting we keep. In this subsection $\rho_j$ and $r_j$ are those of that section, not the small scales of Section~\ref{subsec:scales}.

\begin{proof}[Proof of Corollary~\ref{cor:few}]
Suppose~\eqref{eq:unevensum}, let $x\in B(c,R)$, and let $\rho_j$ be increasing for $j\ge j_0$. There is such a $j_0$: as $\sigma(j)\ge cj\ell(j)^2$, the second term of $\rho_j$ decreases by at most $C\ell(j)\sqrt{(\log j)/j}$ from $j$ to $j+1$, while the first increases by at least $c\,\ell(j)$. Let $v_z$ be the largest integer $j\ge j_0$ with $\eta_z+\abs{x_z-c}\ge\rho_j+R$, and $v_z=j_0$ if there is none, which is the case for finitely many $z$. Then $z$ is counted in $N_c(\rho_{v_z+1}+R)$, so $\sum_ze^{-v_z}\le C+e\sum_je^{-j}N_c(\rho_j+R)<\infty$. As $\sigma(v)\ge v^{-C}$, the law of the iterated logarithm gives $\abs{\mathsf W^x_v-x}\le C_0\sqrt{\sigma(v)\log v}$ for large $v$, almost surely. So for all but finitely many $z$, with $v=v_z$,
\[
\eta_z+\abs{\mathsf W^x_v-x_z}\ge\rho_v-C_0\sqrt{\sigma(v)\log v}=\eta(v+C_0\log v)\ge\eta(v).
\]
This is (E), and $x\in\mathsf G_Z$ by Proposition~\ref{prop:count}. The second claim follows from Theorem~\ref{thm:every-beginning}.
\end{proof}

Besides Campbell's formula for means, the following observation is all that is needed about Poisson beginnings.

\begin{lemma}\label{lem:net}
Let $Z$ be a Poisson process on $\{\eta=0\}$ with a locally integrable density $w$. For $y\in\R^d$ and large $j$ let $M_j(y)=\int_{B(y,\eta(j)+\ell(j))}w$ and let $m_j(y)$ be the supremum of $\int_{B(y',\ell(j)/4)}w$ over the balls $B(y',\ell(j)/2)\subset B(y,\eta(j))$. Almost surely, for all large integers $j$ and all $\abs y\le j$: if $M_j(y')\le\frac14e^j$ for all $y'\in B(y,\ell(j))$, then $N_y(\eta(j))\le e^j$; and if $m_j(y)\ge4e^j$, then $N_y(\eta(j))>e^j$.
\end{lemma}
\begin{proof}
Take a net of $j^C$ points of mesh $\frac1{8}\ell(j)$ in $\{\abs y\le j+\eta(j)+1\}$. For $y'$ in the net at distance at most $\ell(j)/8$ from $y$ we have $N_y(\eta(j))\le N_{y'}(\eta(j)+\ell(j))$, a Poisson variable of mean $M_j(y')\le\frac14e^j$. In the second case there is a ball $B(y',\ell(j)/2)\subset B(y,\eta(j))$ with $\int_{B(y',\ell(j)/4)}w\ge3e^j$. A net point $y''$ at distance at most $\ell(j)/8$ from $y'$ satisfies $B(y',\ell(j)/4)\subset B(y'',\ell(j)/2-\ell(j)/8)\subset B(y,\eta(j))$, and the number of initial events in the middle ball is Poisson with mean at least $3e^j$. By Chernoff's bound the exceptional probabilities are at most $j^C\exp(-ce^j)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:confined}]
Let $x\in\mathsf G_Z$. In both cases we show that almost surely $\abs{\mathsf W^x_j}\le C\sqrt{\sigma(j)}$ for all large $j$ in an infinite set of integers. This is impossible: the projection of $\mathsf W^x_j$ on the direction of $x$ (any direction if $x=0$) is Gaussian with mean $\abs x$ and variance $2\sigma(j)$, so for each $j$ the event has probability at most $\Phi(C/\sqrt2)<1$, where $\Phi$ is the distribution function of the standard Gaussian law; but the probability of an event that occurs for all large $j$ tends to one. So $\mathsf G_Z=\emptyset$.

(1) Almost surely, for all large integers $j$ and all $y$ with $\abs y\le j$ there is an event $(\eta,x)$ of $Q$ with
\[
\eta(j)-2\ell(j)\le\eta\le\eta(j)-\ell(j),\qquad\abs{x-y}\le\ell(j),
\]
indeed even $\abs{x-y}\le\frac34\ell(j)$ can be achieved. To see this, choose a net of at most $C(j/\ell(j))^d$ points of mesh $\frac14\ell(j)$ in $\{\abs y\le j\}$, and the balls of radius $\frac12\ell(j)$ about them. The part of the slab over such a ball has volume at least $c\,e^j\ell(j)^d$, so the probability that one of these parts contains no event is at most $C(j/\ell(j))^d\exp(-ce^j\ell(j)^d)$, which is summable. For $y=\mathsf W^x_j$ this event precedes $(\eta(j),\mathsf W^x_j)$. By Proposition~\ref{prop:count}(3) its past contains $o(e^j)$ initial events, and~\eqref{eq:confined} gives $\abs{\mathsf W^x_j}\le r_j+3\ell(j)$ for all large $j\in\mathcal J$, almost surely. The right side is $O(\sqrt{\sigma(j)})$, because $\ell(j)^2\le C\sigma(j)/j$.

(2) Let $h=\eta(j)$ and $L\sqrt j\,\ell(j)\le\abs y\le j$. The ball $B(y,h)$ contains a ball of radius $\ell(j)/2$ all of whose points have norm at least $h+\abs y-\ell(j)\ge\eta(j+(2A_0+2)\sqrt j)$, if $L$ is large. As $s-A_0\sqrt s$ increases, $w\ge\exp(j+\sqrt j)$ there. So $m_j(y)\ge c\,\ell(j)^d\exp(j+\sqrt j)\ge4e^j$, and by Lemma~\ref{lem:net} $\abs{\mathsf W^x_j}\le L\sqrt j\,\ell(j)$ for large $j$. This is $O(\sqrt{\sigma(j)})$ by~\eqref{eq:sigma}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:uneven}]
Write $h_j=\eta(j)$. Integrating $\dd V=a^d\dd t$ gives $\log V=\bar d\log t+dp\log\log t+O(1)$. With $\log t=((1-p)(\eta-A))^q$ we get
\begin{equation}\label{eq:critical}
c_*(h_j-A)^q=j-dp\log j+O(1),\qquad qc_*(h_j-A)^{q-1}\ell(j)\to1,
\end{equation}
and $h_j$, $\ell(j)$, $\sigma(j)$ are of order $j^{1-p}$, $j^{-p}$ and $j^{1-2p}$. In particular $\log V(r)=(1+o(1))c_*r^q$, and $\rho_j=h_j+o(1)$.

(1) If $c>c_*$, the density exceeds $V(\abs x)$ at large distances, and Proposition~\ref{prop:confined}(2) applies. Let $c<c_*$ and $\max(0,c)<c^+<c_*$. The mean of $N_0(r)$ is at most $C\exp(c^+r^q)$, and $\rho_j+R=(1+o(1))(j/c_*)^{1/q}$. So the series in~\eqref{eq:unevensum} has finite mean for every $R$, and Corollary~\ref{cor:few} applies.

(2) Let $\abs y\le j$. The points of $B(y,h_j+\ell(j))$ have norm at most $h_j+\ell(j)+\abs y$. If $\abs y\le-A-\frac12\epsilon$, then by~\eqref{eq:critical} and convexity the density there is at most $\exp(j-c\epsilon/\ell(j))$, and $M_j(y)\le\frac14e^j$ for large $j$; the $\ell(j)$-neighborhood of $\{\abs y\le-A-\epsilon\}$ is contained in this ball. If $\abs x<-A$, then $\abs{\mathsf W^x_j}\le-A-\epsilon$ for large $j$ and some $\epsilon>0$, so $x\in\mathsf G_Z$ by Lemma~\ref{lem:net}. If $\abs y\ge-A+C\ell(j)\log j$, then $B(y,h_j)$ contains a ball of radius $\ell(j)/2$ whose points have norm at least $h_j+\abs y-\ell(j)$, so by~\eqref{eq:critical} and convexity $m_j(y)\ge c\,\ell(j)^d\exp(j-dp\log j+\frac C2\log j)\ge4e^j$ if $C$ is large. So $x\in\mathsf G_Z$ implies that almost surely $\abs{\mathsf W^x_j}\le-A+C\ell(j)\log j$ for large $j$. This is impossible if $A>0$, and it excludes $\abs x>-A$. If $\abs x=-A$, the projection on the direction of $x$, or on any direction if $x=0$, shows that this inequality has probability at most $\Phi(C\ell(j)\log j/\sqrt{2\sigma(j)})\to\frac12$, whereas the probability of an event that occurs for all large $j$ tends to one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:half}]
Write $y=be+y_\perp$ with $y_\perp\perp e$, and $h=h_j$, $\ell=\ell(j)$.

\emph{Existence.} If $A<0$, add to $Z$ an independent Poisson process with the same density on the missing half-space. This does not decrease $N_y$, for any $y$, and gives the isotropic density. So $N_y$ is at most the number for the latter, and $\mathsf G_Z\supset B(0,-A)$ by Corollary~\ref{cor:uneven}. Let $A=0$, $p>\frac34$ and $x=-\Lambda e$, $\Lambda>0$. If $b<0$, $\abs{x'-y}\le r$ and $x'\cdot e\ge0$, then $x'\cdot y\le\abs{x'}\abs{y_\perp}$, so $\abs{x'}^2-2\abs{x'}\abs{y_\perp}+\abs{y_\perp}^2\le r^2-b^2$ and
\[
\abs{x'}\le\abs{y_\perp}+\sqrt{r^2-b^2}\le r+\abs{y_\perp}-\frac{b^2}{2r}.
\]
Let $r=h+\ell$. By the law of the iterated logarithm the perpendicular part of $\mathsf W^x_j$ is almost surely $O(\sqrt{\sigma(j)\log\log j})$, which is $o(1/h)$ because $\sqrt{\sigma(j)}\,h$ is of order $j^{3/2-2p}$. So for $y$ in the $\ell$-neighborhood of $\mathsf W^x_j$ and large $j$, $\abs{x'}\le h+\ell-\Lambda^2/(3h)$, as $\ell h\to0$. By~\eqref{eq:critical} and convexity the density at $x'$ is at most $\exp(j+C-c\Lambda^2/(h\ell))$, where $1/(h\ell)$ is of order $j^{2p-1}$. So $M_j(y)\le Ch^d\exp(j-cj^{2p-1})\le\frac14e^j$, and $x\in\mathsf G_Z$ by Lemma~\ref{lem:net}.

\emph{Nonexistence.} Let $N$ be an integer and $\abs y\le N$. Let $u\perp e$ be the unit vector in the direction of $y_\perp$, or any one if $y_\perp=0$, and $\mathsf R=\abs{y_\perp}+\sqrt{h^2-b^2}\ge h+\abs{y_\perp}-N^2/h$. The point $\mathsf Ru$ is at distance $h$ from $y$, and $y'=(\mathsf R-3\ell)u+\ell e$ satisfies
\[
\abs{y'-y}^2=h^2-6\ell\sqrt{h^2-b^2}-2\ell b+10\ell^2\le(h-2\ell)^2
\]
for large $j$. So $B(y',\ell/2)\subset B(y,h)$ lies in the half-space, and its points have norm at least $\mathsf R-4\ell$. If $\mathsf R\ge h-A+C\ell\log j$ with $C$ large, then $m_j(y)\ge4e^j$ as in the proof of Corollary~\ref{cor:uneven}. Hence, if $x\in\mathsf G_Z$ and $N>\abs x+1$, almost surely for large $j$
\begin{equation}\label{eq:perp}
\abs{(\mathsf W^x_j)_\perp}\le-A+N^2/h_j+C\ell(j)\log j .
\end{equation}
If $A>0$ this is impossible. Let $A=0$. Then $x_\perp=0$. If $p\le\frac34$, the right side is $O(\sqrt{\sigma(j)})$, and as in the proof of Proposition~\ref{prop:confined}, with a coordinate perpendicular to $e$, this is impossible. Let finally $p>\frac34$ and $x=be$ with $b\ge0$. If $y\cdot e\ge0$ and $\abs y\ge C\ell\log j$, the ball of radius $\ell/2$ about $(h+\abs y-3\ell)y/\abs y+\ell e$ is contained in $B(y,h)$ and in the half-space, and its points have norm at least $h+\abs y-5\ell$; so again $m_j(y)\ge4e^j$. The event $\mathsf W^x_j\cdot e\ge C\ell(j)\log j$ has a probability with lower limit at least $\frac12$, as $\ell(j)\log j=o(\sqrt{\sigma(j)})$. So $x\notin\mathsf G_Z$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:onesided}]
Let $\Lambda>0$ and $x_*=-\Lambda e$. If $x\ne0$ and $x\cdot e\ge\varkappa\abs x$, then $\abs{x-x_*}\ge(x-x_*)\cdot\frac x{\abs x}\ge\abs x+\varkappa\Lambda$. Let $\abs{x_z}=\eta(v_z)-\frac12\varkappa\Lambda$ for far $z$. As $\mathsf W^{x_*}_v\to x_*$, almost surely $\abs{\mathsf W^{x_*}_{v_z}-x_z}\ge\abs{x_z}+\varkappa\Lambda-\abs{\mathsf W^{x_*}_{v_z}-x_*}\ge\eta(v_z)$ for all but finitely many $z$. By~\eqref{eq:critical} $\abs{x_z}=(v_z/c_*)^{1/q}+A-\frac12\varkappa\Lambda+o(1)$. If $\Lambda>2\abs A/\varkappa$, then $c_*\abs{x_z}^q\le v_z-c'v_z^p$ for large $v_z$, and the mean of $\sum e^{-v_z}$ over the far $z$ is at most $C\int\eta(v)^{d-1}e^{-c'v^p}\ell(v)\dd v<\infty$. This is (E), and $x_*\in\mathsf G_Z$.
\end{proof}

The integral~\eqref{eq:integral} is that of the $d$-dimensional form of Kolmogorov's test: for nonincreasing $\phi$ with $\phi\le C\sqrt{\log\log(1/t)}$ and $\phi(t)\to\infty$ as $t\to0$, \eqref{eq:integral} implies that almost surely $\abs{W(t)}\le\sqrt t\,(\phi+1/\phi)(t)$ for small $t$, and if the integral is infinite, almost surely $\abs{W(t)}>\sqrt t\,(\phi-1/\phi)(t)$ for arbitrarily small $t$. This follows from the first theorem on p.~27 of~\cite{Motoo}, stated there for $t\to\infty$ with $\sqrt{1+t}$ in place of $\sqrt t$, by the inversion $W(t)\mapsto tW(1/t)$; the terms $\pm1/\phi$ absorb the difference. Indeed $\sqrt{1+s}\,f\le\sqrt s\,(f+1/f)$ if $f^2\le2s$, and if a function of $s$ exceeds $\sqrt{1+s}\,f-1$ for arbitrarily large $s$, it exceeds $\sqrt s\,(f-1/f)$ for such $s$, since $f=o(\sqrt s)$. The functions to which we apply this are continuous, because $g$ and $\phi$ are monotone in opposite senses.
\begin{proof}[Proof of Proposition~\ref{prop:test}]
Put $\epsilon_j=C\ell(j)\log j$ with $C$ large. If $\abs y\le g(j)-\epsilon_j$, the points of $B(y,\eta(j)+\ell(j))$ have norm at most $\eta(j-C'\log j)+g(j-C'\log j)$, since $g$ is nonincreasing, where $C'$ is large with $C$; so $M_j(y)\le C\eta(j)^de^jj^{-C'}\le\frac14e^j$, and the same holds in the $\ell(j)$-neighborhood of $y$ after a change of $C$. If $\abs y\ge g(j)+\epsilon_j$, then $B(y,\eta(j))$ contains a ball of radius $\ell(j)/2$ whose points have norm at least $\eta(j)+g(j)+\epsilon_j-\ell(j)\ge\eta(j+C'\log j)+g(j+C'\log j)$, and $m_j(y)\ge4e^j$. So by Lemma~\ref{lem:net}, for every $x$,
\begin{equation}\label{eq:sandwich}
\begin{gathered}
x\in\mathsf G_Z\ \text{ if almost surely }\abs{\mathsf W^x_j}\le g(j)-\epsilon_j\text{ for large }j,\\
\text{and only if almost surely }\abs{\mathsf W^x_j}\le g(j)+\epsilon_j\text{ for large }j .
\end{gathered}
\end{equation}
As $g\to0$, only $x=0$ is possible. Let $\Psi(t)=2\sqrt{\log\log(1/t)}$. By the law of the iterated logarithm $\abs{W(t)}\le\sqrt t\,\Psi(t)$ for small $t$. Also $\ell(v)\log v/\sqrt{\sigma(v)}\le C\log v/\sqrt v$ by~\eqref{eq:sigma}, and $\log\log(1/\sigma(v))\le C\log\log v$; so $\epsilon_v\Psi(\sigma(v))=o(\sqrt{\sigma(v)})$.

Suppose~\eqref{eq:integral}. Then $\phi\to\infty$ at zero, since $\phi$ is monotone. The function $\phi_1=\min(\phi,\Psi)$ also satisfies~\eqref{eq:integral}, because the integrand is decreasing in $\phi$ for $\phi\ge\sqrt d$ and the integral for $\Psi$ is finite. So does $\phi_2=\phi_1-2/\phi_1$, for which the exponential changes by a bounded factor, and $\phi_2$ is nonincreasing for small $t$. By the test $\abs{\sqrt2W(\sigma(v))}\le\sqrt{2\sigma}\,(\phi_2+1/\phi_2)(\sigma)\le g(v)-\sqrt{2\sigma}/(2\Psi(\sigma))\le g(v)-\epsilon_v$ for large $v$, and $0\in\mathsf G_Z$.

Suppose that the integral is infinite and $0\in\mathsf G_Z$. If $\phi$ is bounded, \eqref{eq:sandwich} gives $\abs{\mathsf W^0_j}\le C\sqrt{\sigma(j)}$ for large $j$, which is impossible as in the proof of Proposition~\ref{prop:confined}. Otherwise $\phi\to\infty$ at zero. Between consecutive integers $\mathsf W^0$ moves by $O(\ell(j)\sqrt{\log j})$ and $g$ is nonincreasing, so almost surely $\abs{\mathsf W^0_v}\le g(v)+2\epsilon_v$ for all large real $v$: for $v\in[j-1,j]$ compare with $j$. With the law of the iterated logarithm, $\abs{W(t)}\le\sqrt t\,(\phi_1+1/\phi_1)(t)$ for small $t$, where $\phi_1=\min(\phi,\Psi)$. The integral for $\phi_3=\phi_1+3/\phi_1$ is infinite, as is that for $\phi_1$, this function is nonincreasing for small $t$, and $\phi_3-1/\phi_3\ge\phi_1+1/\phi_1$. This contradicts the test.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lil}]
As $\sigma\ge v^{-C}$ and $\ell^2/\sigma\le C/v$ we have
\[
\abs{g_\theta'(v)}\le C\ell(v)^2\sqrt{\frac{\log\log(1/\sigma(v))}{\sigma(v)}}=o(\ell(v)),
\]
so $\eta+g_\theta$ is increasing for large $v$. This is the case $\phi(t)=\theta\sqrt{2\log\log(1/t)}$ of Proposition~\ref{prop:test}. With $y=\log(1/t)$ the integral~\eqref{eq:integral} is that of a constant times $(\log y)^{d/2}y^{-\theta^2}\dd y$ near $y=\infty$, which converges if and only if $\theta>1$.
\end{proof}

\section{Concentration of births if symmetries exchange the places}\label{sec:concentration}
We prove Theorem~\ref{thm:concentration}, in the setting of Section~\ref{subsec:slab}. The idea of the proof is explained there.

By a change of the unit of time we take $\Theta=1$ from now on. For a finite ordered set $Q$ with $n$ elements let
\[
\mathcal P_Q=\{\lambda\in[0,1]^Q:\lambda_i\le\lambda_j\text{ if }i\prec j\},
\]
let $\mu_Q$ be the uniform law on this polytope, and $\EE_Q$, $\operatorname{Var}_Q$, $\operatorname{Cov}_Q$ the corresponding moments. We write $Q-i$ for $Q\setminus\{i\}$ with the induced order. Letters $C$ denote numerical constants.

\subsection{The effect of deleting an element}
For $i\in Q$ let
\[
a_i=\max_{j\prec i}\lambda_j,\qquad b_i=\min_{j\succ i}\lambda_j,\qquad L_i=b_i-a_i,
\]
with $a_i=0$ if $i$ is minimal and $b_i=1$ if it is maximal. These are functions of the labels of $Q-i$. On $\mathcal P_{Q-i}$ the functions $b_i$ and $L_i$ are concave and nonnegative, and given the other labels $\lambda_i$ is uniform on $[a_i,b_i]$. So the restriction to $Q-i$ of $\mu_Q$ has the density $L_i/\EE_{Q-i}L_i$ with respect to $\mu_{Q-i}$. With
\[
c_i=\frac1{\EE_{Q-i}L_i},\qquad r_i=\frac1{c_iL_i}
\]
this gives, for every function $f\ge0$ of the labels of $Q-i$,
\begin{equation}\label{eq:delete}
\EE_{Q-i}f=\EE_Q[r_if] .
\end{equation}

\begin{lemma}\label{lem:concave}
Let $Z\ge0$ be a concave function, not identically zero, on a compact convex set with uniform law $\PP$. Then $\PP(Z\le u)\le u/\EE Z$ for $u\ge0$, and $\EE Z^2\le C(\EE Z)^2$. Consequently, for all $i\in Q$ and $R\ge1$,
\begin{equation}\label{eq:r-tail}
\begin{gathered}
\mu_Q(r_i>R)\le R^{-2},\qquad \EE_Q[r_i;r_i>R]\le R^{-1},\\
\EE_Q[(r_i\wedge R)^2]\le1+2\log R,\qquad \EE_Q\bigl[r_i^{3/2}\bigr]\le4 .
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
By the Brunn--Minkowski inequality $S(u)=\PP(Z>u)$ is log-concave, and $S(0)=1$. If $S(u)=1$, the first claim is trivial; let $S(u)<1$. Then $S(ku)\le S(u)^k$ for $k\in\N$. Hence $\EE Z=\int_0^\infty S\le u\sum_{k\ge0}S(u)^k=u/(1-S(u))$, which is the first claim. By Markov's inequality $S(2\EE Z)\le\frac12$, so $S(2k\,\EE Z)\le2^{-k}$, and the second claim follows by integration.

Apply the first claim to $L_i$ on $\mathcal P_{Q-i}$: $\PP_{Q-i}(r_i>R)=\PP_{Q-i}(L_i<\EE_{Q-i}L_i/R)\le1/R$. By~\eqref{eq:delete} this is the second inequality in~\eqref{eq:r-tail}, and it implies the first, since $R\,\mu_Q(r_i>R)\le\EE_Q[r_i;r_i>R]$. The other two follow from the first by integration of the tail.
\end{proof}

The logarithm is there: in a chain of three elements $r_2$ is not square integrable.

\subsection{Two variance inequalities}
\begin{lemma}\label{lem:bessel}
For every finite ordered set $Q$, every bounded measurable $f$ on $\mathcal P_Q$ and every $R\ge1$,
\[
\sum_{i\in Q}\operatorname{Cov}_Q(f,\,r_i\wedge R)^2\le3\,(1+2\log R)\operatorname{Var}_Qf .
\]
\end{lemma}
\emph{Idea.} We solve a Neumann problem on the polytope of labelings, whose convexity controls the second derivatives of the solution, and bound the covariances by integrating along the direction of one label.
\begin{proof}
We write $P=\mathcal P_Q$; it is a convex polytope with nonempty interior.

\emph{A Neumann problem.} There is a function $u$ in the Sobolev space $H^2(P)$ with
\begin{equation}\label{eq:neumann}
\int_P\nabla u\cdot\nabla g=\int_P(f-\EE_Qf)\,g\quad(g\in H^1(P)),\qquad \EE_Q\sum_{j,k}\abs{\partial_{jk}u}^2\le\operatorname{Var}_Qf .
\end{equation}
This is well known for convex domains. Here is the argument. Let $F=f-\EE_Qf$ on $P$ and $F=0$ outside, and let $\Omega_k$ be bounded convex domains with smooth boundary that decrease to $P$. As $\int_{\Omega_k}F=0$, there is $u_k\in H^2(\Omega_k)$ of mean zero with $-\Delta u_k=F$ and zero normal derivative on $\partial\Omega_k$. For smooth $F$, integration by parts gives
\[
\int_{\Omega_k}(\Delta u_k)^2-\int_{\Omega_k}\sum_{j,l}\abs{\partial_{jl}u_k}^2=\int_{\partial\Omega_k}\mathrm{II}(\nabla u_k,\nabla u_k)\ge0,
\]
where $\mathrm{II}$ is the second fundamental form of the boundary, which is nonnegative by convexity; the inequality between the two integrals extends to all $F\in L^2$ by density. By the Poincaré inequality for convex domains of bounded diameter the norms of $u_k$ in $H^1(\Omega_k)$ are bounded. So a subsequence converges weakly in $H^2(P)$ to a function $u$ that satisfies the second part of~\eqref{eq:neumann}. For $g\in H^1(\R^Q)$ we have $\int_{\Omega_k}\nabla u_k\cdot\nabla g=\int_PFg$, and the part of the left side over $\Omega_k\setminus P$ tends to zero by the Cauchy--Schwarz inequality. As functions in $H^1(P)$ have extensions to $\R^Q$, the first part follows.

\emph{Boundary values.} Let $v_j=\partial_ju\in H^1(P)$. By~\eqref{eq:neumann} and integration by parts, with test functions $g$ that vanish near all faces but one, the trace of the normal component of $\nabla u$ vanishes almost everywhere on each facet of $P$. The facets are contained in the hyperplanes $\lambda_j=\lambda_k$ with $j\prec k$, on which this means $v_j=v_k$, and in $\lambda_j=0$ and $\lambda_j=1$, on which it means $v_j=0$.

\emph{One fiber.} Fix $i$. For almost every choice of the labels other than $\lambda_i$, the following holds. These labels are distinct and lie in $(0,1)$; in particular the two ends of the fiber avoid the faces of codimension two. So the maximum $a_i$ is attained at a single $j$ or is the constant $0$, and the minimum $b_i$ is attained at a single $k$ or is the constant $1$. The functions $v_i,v_j,v_k$ are absolutely continuous in $\lambda_i\in(a_i,b_i)$ with square integrable derivative. Their limits at the end points are the traces on the facets that contain them, because these facets are transversal to the direction of $\lambda_i$. Put $v_j=0$ if $a_i$ is the constant $0$, and $v_k=0$ if $b_i$ is the constant $1$. Then $v_i=v_j$ at $a_i$ and $v_i=v_k$ at $b_i$. For $z\in(a_i,b_i)$ we write
\[
v_k(z)-v_j(z)=[v_k(z)-v_k(b_i)]+[v_i(b_i)-v_i(a_i)]+[v_j(a_i)-v_j(z)]
\]
and obtain
\begin{equation}\label{eq:fiber}
\begin{gathered}
\abs{v_k(z)-v_j(z)}\le\int_{a_i}^{b_i}\bigl(\abs{\partial_iv_k}+\abs{\partial_iv_i}+\abs{\partial_iv_j}\bigr)\dd\lambda_i\le\sqrt3\int_{a_i}^{b_i}G_i\dd\lambda_i,\\
G_i=\Bigl(\sum_l\abs{\partial_{il}u}^2\Bigr)^{1/2}.
\end{gathered}
\end{equation}

\emph{Conclusion.} The function $g=r_i\wedge R=\min(1/(c_iL_i),R)$ is Lipschitz. It does not depend on $\lambda_i$. Where $r_i<R$, its derivative with respect to $\lambda_k$ is $-1/(c_iL_i^2)$ and the one with respect to $\lambda_j$ is $1/(c_iL_i^2)$, as far as $j$ and $k$ exist; the others vanish. By~\eqref{eq:neumann} and~\eqref{eq:fiber}, and since $\lambda_i$ is uniform on an interval of length $L_i$ given the other labels,
\begin{align*}
\abs{\operatorname{Cov}_Q(f,r_i\wedge R)}&\le\EE_Q\Bigl[\mathbf 1_{\{r_i<R\}}\frac{\abs{v_k-v_j}}{c_iL_i^2}\Bigr]\\
&\le\sqrt3\,\EE_Q\Bigl[\mathbf 1_{\{r_i<R\}}\frac1{c_iL_i^2}\int_{a_i}^{b_i}G_i\dd\lambda_i\Bigr]=\sqrt3\,\EE_Q\bigl[\mathbf 1_{\{r_i<R\}}r_iG_i\bigr] .
\end{align*}
By the Cauchy--Schwarz inequality and~\eqref{eq:r-tail} the square of this is at most $3(1+2\log R)\,\EE_QG_i^2$. Sum over $i$ and use~\eqref{eq:neumann}.
\end{proof}

By duality the lemma says that $\operatorname{Var}_Q\bigl(\sum_i\gamma_i(r_i\wedge R)\bigr)\le3(1+2\log R)\sum_i\gamma_i^2$. The use of the Neumann problem to bound variances on convex sets is that of Klartag~\cite{Klartag09}; what is particular to order polytopes is the boundary condition $v_j=v_k$ on the faces $\lambda_j=\lambda_k$.

The second inequality has weights that are small at early times. It is a case of a theorem of Klartag.

\begin{lemma}[Klartag]\label{lem:weighted}
For every locally Lipschitz function $f$ on $\mathcal P_Q$ with $f\in L^2(\mu_Q)$,
\[
\operatorname{Var}_Qf\le4\,\EE_Q\sum_{i\in Q}\lambda_i^2\abs{\partial_if}^2 .
\]
\end{lemma}
\begin{proof}
The map $\lambda\mapsto(\sqrt{\lambda_i})_i$ sends $\mathcal P_Q$ onto itself, because the conditions $\lambda_i\le\lambda_j$ and $0\le\lambda_i\le1$ do not change if all coordinates are replaced by their square roots. So the interior of $\mathcal P_Q$ is $\frac12$-convex in the sense of~\cite{KlartagMoment}. The boundary is a null set, and the claim is~\cite[Corollary~1.2]{KlartagMoment} with $\ell=2$, applied to $f-\EE_Qf$.
\end{proof}

If $\partial_if$ vanishes wherever $\lambda_i>2s$, each weight $\lambda_i^2$ in this sum can be replaced by $4s^2$, however low $s$ is compared with the final time.

\subsection{Increments along scales}
Let $0<\epsilon\le1$, and let $\phi:[0,\infty)\to[0,1]$ be nonincreasing and Lipschitz, zero on $[2,\infty)$, with
\begin{equation}\label{eq:phi}
\abs{\phi'}^2\le\kappa\,\phi\quad\text{almost everywhere},\qquad\kappa=4\epsilon^{-2}\ge4 .
\end{equation}
Let $0<s\le1$, let $Q$ be a finite ordered set with $n\geq 1$ elements, divided into $b$ sets, some of them possibly empty, and for each of these sets $B$ let
\[
Z_B=\sum_{i\in B}\phi(\lambda_i/s),\qquad F_B=\sqrt{1+Z_B},\qquad k_0=\frac{ns}b .
\]

\emph{Moments.} Let $\sum_B\gamma_B^2\le1$ and $Y=\sum_B\gamma_B(F_B-\EE_QF_B)$. For $i\in B$ we have $\partial_iF_B=\phi'(\lambda_i/s)/(2s\sqrt{1+Z_B})$, which vanishes if $\lambda_i>2s$. So
\begin{equation}\label{eq:W}
\sum_i\lambda_i^2\abs{\partial_iY}^2\le\sum_B\gamma_B^2\sum_{i\in B}\frac{\phi'(\lambda_i/s)^2}{1+Z_B}\le\kappa .
\end{equation}
Lemma~\ref{lem:weighted}, applied to $Y$ and to $\abs Y^p$, gives $\EE_QY^2\le4\kappa$ and $\EE_QY^{2p}\le(\EE_Q\abs Y^p)^2+4\kappa p^2\,\EE_QY^{2p-2}$. With $p=2,4,8$ and H\"older's inequality we obtain
\begin{equation}\label{eq:L16}
\norm Y_{16}\le C\sqrt\kappa .
\end{equation}
In particular, with $\gamma$ a unit vector, $\operatorname{Var}_QF_B\le4\kappa$ for each $B$. Without the coefficients, Lemma~\ref{lem:weighted} also gives
\begin{equation}\label{eq:first-inc}
\sum_B\operatorname{Var}_QF_B\le4\kappa\,\EE_Q\sum_BZ_B\le8\kappa ns ,
\end{equation}
because the labels are as a multiset $n$ independent uniform variables.

\emph{Later times.} For $0<t\le1$ let $A_t=\{i:\lambda_i\le t\}$, let $\mathcal G_t$ be generated by $A_t$ and the labels greater than $t$, and $P_tf=\EE_Q[f\mid\mathcal G_t]$. Given $\mathcal G_t$, the labels in $A_t$ have law $u^t_{A_t}$. Let $2s\le t\le1$. Then the labels outside $A_t$ do not contribute to $F_B$, and $P_tF_B=g_B(A_t)$, where $g_B(I)$ is the mean of $F_B$ under $u_I^t$ for a down-set $I$. Let $I\subset J$ be down-sets. By Lemma~\ref{lem:compare}(1) and Strassen's theorem there are labels of $I$ of law $u^t_I$ and labels of $J$ of law $u^t_J$ such that the former are at least as large on $I$. So $g_B(I)\le g_B(J)$. As $\sqrt{1+z'}-\sqrt{1+z}\le\frac12(z'-z)$ for $0\le z\le z'$ and $Z_B\ge0$, the function $g=\sum_Bg_B$ satisfies
\[
g(J)-g(I)\le\tfrac12\,\frac{\abs J-\abs I}t\int_0^t\phi(z/s)\dd z\le\frac st\,\abs{J\setminus I} .
\]
Hence $g_B(A_t)$, for each $B$, and $\frac st\abs{A_t}-g(A_t)$ are nonincreasing functions of the labels. By the FKG inequality their covariances are nonnegative. So
\[
\sum_B\operatorname{Var}_Q(P_tF_B)\le\operatorname{Var}_Qg(A_t)\le\operatorname{Cov}_Q\bigl(g(A_t),\tfrac st\abs{A_t}\bigr),
\]
and the Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:late-var}
\sum_B\operatorname{Var}_Q(P_tF_B)\le\frac{s^2}{t^2}\operatorname{Var}_Q\abs{A_t}\le\frac{ns^2}t .
\end{equation}
The same comparison with the total number of labels, for single truncated labels, is used in~\cite[(7)]{AiresKS}.

\emph{Increments.} Let $t_j=\min(2^{j+1}s,1)$ and let $J$ be the first index with $t_J=1$; if $s\ge\frac12$, then $J=0$ and only the first of the following increments occurs. Put
\[
D_{0,B}=F_B-P_{t_0}F_B,\qquad D_{j,B}=P_{t_{j-1}}F_B-P_{t_j}F_B\quad(1\le j\le J).
\]
As $P_1=\EE_Q$, we have $F_B-\EE_QF_B=\sum_{j\le J}D_{j,B}$, and $\EE_Q[D_{j,B}\mid\mathcal G_{t_j}]=0$. By~\eqref{eq:L16},~\eqref{eq:first-inc} and~\eqref{eq:late-var}
\begin{equation}\label{eq:increments}
\sum_B\operatorname{Var}_QD_{j,B}\le8\kappa\,b\min(1,k_02^{-j}),\qquad\sup_{\norm\gamma_2\le1}\Bigl\lVert\sum_B\gamma_BD_{j,B}\Bigr\rVert_{16}\le C\sqrt\kappa .
\end{equation}

\subsection{Deletions change little on average}
\begin{lemma}\label{lem:deletion}
Let $F_B^{(-i)}$ be the statistic $F_B$ of the ordered set $Q-i$, divided into the sets $B\setminus\{i\}$. Then
\[
\sum_{i\in Q}\sum_B\bigl(\EE_QF_B-\EE_{Q-i}F_B^{(-i)}\bigr)^2\le C\,\kappa\,b\,\log^3(2+k_0) .
\]
\end{lemma}
\begin{proof}
Let $d_i=F_B-F_B^{(-i)}$ for the set $B$ that contains $i$. By~\eqref{eq:delete}
\begin{equation}\label{eq:two-terms}
\EE_QF_B-\EE_{Q-i}F_B^{(-i)}=-\operatorname{Cov}_Q(F_B,r_i)+\mathbf 1_{\{i\in B\}}\,\EE_Q[r_id_i] .
\end{equation}

\emph{Late labels.} Let $m_i=\EE_Q\lambda_i$. For $u>0$
\begin{equation}\label{eq:early-count}
\#\{i:m_i\le u\}\le4nu .
\end{equation}
Indeed $\mu_Q(\lambda_i\le2u)\ge\frac12$ for such $i$, and the sum of these probabilities over $i\in Q$ is $n\min(2u,1)$. Next, $m_i\le\EE_Qb_i=c_i\,\EE_{Q-i}[L_ib_i]$, so by the Cauchy--Schwarz inequality and Lemma~\ref{lem:concave} for the two concave functions $L_i$ and $b_i$ we have $m_i\le C\,\EE_{Q-i}b_i$, and by the same lemma $\PP_{Q-i}(b_i\le u)\le Cu/m_i$. Integration gives, for $t>0$,
\begin{equation}\label{eq:b-late}
\EE_{Q-i}\min(1,t/b_i)=\int_0^1\PP_{Q-i}(b_i<t/y)\dd y\le C\min\bigl(1,(t/m_i)^{12/13}\bigr) .
\end{equation}

\emph{The large values of $r_i$ are almost known from the later labels.} Let $R\ge1$, $w_i=(r_i-R)^+$ and $0<t\le1$. We claim that there is a function $\widehat w_i$, measurable with respect to $\mathcal G_t$, with
\begin{equation}\label{eq:what}
\norm{w_i-\widehat w_i}_{16/15}\le C\min\bigl(R^{-3/4},(t/m_i)^{3/4}\bigr) .
\end{equation}
Put $\widehat w_i=w_i$ if $a_i>t$, $\widehat w_i=(1/(c_ib_i)-R)^+$ if $a_i\le t<b_i$, and $\widehat w_i=0$ if $b_i\le t$. The three cases can be told apart from $A_t$ and the later labels. If $a_i>t$, these also determine $a_i$ and $b_i$, and if $a_i\le t<b_i$ they determine $b_i$. So $\widehat w_i$ is $\mathcal G_t$-measurable. We have $0\le w_i-\widehat w_i\le w_i\leq r_i$. If $a_i\le t<b_i$, then
\[
w_i-\widehat w_i\le\frac1{c_i(b_i-a_i)}-\frac1{c_ib_i}=r_i\frac{a_i}{b_i}\le r_i\frac t{b_i} .
\]
So in all cases $w_i-\widehat w_i\le r_i\min(1,t/b_i)$, and by~\eqref{eq:delete} and~\eqref{eq:b-late} its mean is at most $C\min(1,(t/m_i)^{12/13})$. By~\eqref{eq:r-tail} the mean is also at most $1/R$. Since $\frac{15}{16}=\frac{13}{16}+\frac3{16}\cdot\frac23$, H\"older's inequality gives $\norm g_{16/15}\le\norm g_1^{13/16}\norm g_{3/2}^{3/16}$. With $\norm{r_i}_{3/2}\le4^{2/3}$ this proves~\eqref{eq:what}.

\emph{The covariances.} Let $R_j=16^j(2+k_0)^2$. As $\operatorname{Cov}_Q(F_B,r_i)=\sum_j\EE_Q[D_{j,B}r_i]$, we split $r_i=(r_i\wedge R_j)+(r_i-R_j)^+$ in the term with index $j$. By Lemma~\ref{lem:bessel}, applied to each $D_{j,B}$, and by~\eqref{eq:increments},
\begin{equation}\label{eq:frob1}
\sum_{i,B}\operatorname{Cov}_Q(D_{j,B},r_i\wedge R_j)^2\le C\kappa\,b\,\bigl(j+\log(2+k_0)\bigr)\min(1,k_02^{-j}) .
\end{equation}
For the second part we may subtract $\widehat w_i$, for the levels $R=R_j$ and $t=t_j$, because $D_{j,B}$ has conditional mean zero given $\mathcal G_{t_j}$. By duality in $\R^b$,~\eqref{eq:increments} and~\eqref{eq:what}, for each $i$,
\begin{align*}
\Bigl(\sum_B\EE_Q[D_{j,B}(r_i-R_j)^+]^2\Bigr)^{1/2}&=\sup_{\norm\gamma_2\le1}\EE_Q\Bigl[\sum_B\gamma_BD_{j,B}\,(w_i-\widehat w_i)\Bigr]\\
&\le C\sqrt\kappa\,\min\bigl(R_j^{-3/4},(t_j/m_i)^{3/4}\bigr).
\end{align*}
To sum the squares over $i$ we use, for $R\ge1$ and $t>0$,
\begin{equation}\label{eq:sum-late}
\sum_i\min\bigl(R^{-3/2},(t/m_i)^{3/2}\bigr)\le C\,n\,t\,R^{-1/2} .
\end{equation}
This follows from~\eqref{eq:early-count}: at most $4nRt$ elements have $m_i\le Rt$, and at most $4n2^{k+1}Rt$ have $2^kRt<m_i\le2^{k+1}Rt$ and contribute at most $(2^kR)^{-3/2}$ each. As $t_j\le2^{j+1}s$ and $ns=bk_0$, the sum over $i$ and $B$ of the squares is at most
\begin{equation}\label{eq:frob2}
C\kappa\,b\,k_02^{j+1}\cdot4^{-j}(2+k_0)^{-1}\le C\kappa\,b\,2^{-j}.
\end{equation}
By the triangle inequality in $\R^{Q\times b}$ the square root of $\sum_{i,B}\operatorname{Cov}_Q(F_B,r_i)^2$ is at most the sum over $j\ge0$ of the square roots of~\eqref{eq:frob1} and~\eqref{eq:frob2}. The second sum is at most $C\sqrt{\kappa b}$. In the first one there are at most $C\log(2+k_0)$ indices $j$ with $2^j\le2(2+k_0)$, each of them contributes at most $C\sqrt{\kappa b\log(2+k_0)}$, and beyond them the terms decrease geometrically. So
\[
\sum_{i,B}\operatorname{Cov}_Q(F_B,r_i)^2\le C\kappa\,b\,\log^3(2+k_0).
\]

\emph{The direct term.} Let $i\in B$ and $\phi_i=\phi(\lambda_i/s)$. Then $0\le d_i\le\phi_i/\sqrt{1+Z_B}\le1$, so $\sum_{i\in Q}d_i^2\le\sum_BZ_B/(1+Z_B)\le b$. Let $R=(2+k_0)^2$. By the Cauchy--Schwarz inequality and~\eqref{eq:r-tail}
\[
\sum_i\EE_Q[(r_i\wedge R)d_i]^2\le(1+2\log R)\,\EE_Q\sum_id_i^2\le C\,b\log(2+k_0) .
\]
On the other hand $\EE_Q[(r_i-R)^+d_i]\le1/R$. As $d_i$ vanishes for $\lambda_i>2s$, and $\lambda_i$ is uniform on $[a_i,b_i]$ given the other labels, we also have
\begin{align*}
\EE_Q[(r_i-R)^+d_i]&\le\EE_Q\bigl[r_i\,\mu_Q(\lambda_i\le2s\mid\lambda_l,\,l\ne i)\bigr]\\
&\le\EE_{Q-i}\min(1,2s/b_i)\le C\min\bigl(1,(2s/m_i)^{3/4}\bigr)
\end{align*}
by~\eqref{eq:delete} and~\eqref{eq:b-late}. By~\eqref{eq:sum-late} with $t=2s$ the sum of the squares over $i$ is at most $Cns/(2+k_0)\le Cb$. With~\eqref{eq:two-terms} this proves the lemma, since $\kappa\ge4$.
\end{proof}

\subsection{The end of the proof}
We have $\Theta=1$ and $K=ms/b$. As $\EE\abs{N_s(B)-K}\le2K$, the claim is clear for $K<1$. Let $K\ge1$. Let $\phi$ satisfy~\eqref{eq:phi}, let $n=\abs X$, and let $Z_B$ and $F_B$ be formed with $Q=X$ and the given parts; if $X$ is empty, all sums below are zero and $F_B=1$. The random variable $G_B=\EE[F_B\mid X]$ is a function of the Poisson process, at most $\sqrt{1+n}$. The Poincaré inequality for Poisson processes~\cite[Theorem~18.7]{LastPenrose} bounds its variance by the mean of $\int(G_B(X\cup\{x\})-G_B(X))^2\nu(\dd x)$. By the Mecke formula this is the mean of the sum over $x\in X$ of the squares of $G_B(X)-G_B(X\setminus\{x\})$. So Lemma~\ref{lem:deletion} gives
\[
\sum_B\operatorname{Var}G_B\le C\kappa\,b\,\EE\log^3\Bigl(2+\frac{ns}b\Bigr)\le C\kappa\,b\log^3(2+K).
\]
For the second inequality note that $x\mapsto\log^3(e^2+x)$ is concave on $[0,\infty)$ and apply Jensen's inequality. As noted after~\eqref{eq:L16}, the conditional variance of $F_B$ given $X$ is at most $4\kappa$. By symmetry all $F_B$ have the same variance, hence
\begin{equation}\label{eq:varF}
\operatorname{Var}F_B\le C\kappa\log^3(2+K).
\end{equation}
By symmetry also $\EE Z_B=\frac mb\int_0^1\phi(z/s)\dd z\le2K$, so $\EE F_B\le(1+2K)^{1/2}$. We write $Z_B-\EE Z_B=(F_B-\EE F_B)^2+2\,\EE F_B\,(F_B-\EE F_B)-\operatorname{Var}F_B$ and obtain
\begin{equation}\label{eq:Zdev}
\EE\abs{Z_B-\EE Z_B}\le C\bigl(\kappa\log^3(2+K)+\sqrt{\kappa K}\,\log^{3/2}(2+K)\bigr).
\end{equation}

Now let $0<\epsilon\le1$, and let $\phi^+$ be one on $[0,1]$, $((1+\epsilon-z)/\epsilon)^2$ on $[1,1+\epsilon]$ and zero beyond. Let $\phi^-$ be one on $[0,1-\epsilon]$, $((1-z)/\epsilon)^2$ on $[1-\epsilon,1]$ and zero beyond. Both satisfy~\eqref{eq:phi} with $\kappa=4\epsilon^{-2}$. Denote the corresponding sums by $Z_B^\pm$. Then $Z_B^-\le N_s(B)\le Z_B^+$ and $K-\epsilon K\le\EE Z_B^-\le K\le\EE Z_B^+\le K+\epsilon K$. So by~\eqref{eq:Zdev}
\[
\EE\abs{N_s(B)-K}\le C\bigl(\epsilon K+\epsilon^{-1}\sqrt K\,\log^{3/2}(2+K)+\epsilon^{-2}\log^3(2+K)\bigr).
\]
Take $\epsilon=K^{-1/4}\log^{3/4}(2+K)$ if this is at most one. The first two terms are then equal to $K^{3/4}\log^{3/4}(2+K)$, and the third is $K^{1/2}\log^{3/2}(2+K)=\epsilon\cdot K^{3/4}\log^{3/4}(2+K)$. If $\epsilon>1$, then $K$ is bounded and the bound $\EE\abs{N_s(B)-K}\le2K$ is enough.\qed

\section{Nearly linear expansions, finite blur: an explicit family of births in parallel}\label{app:many}
We now treat the other side of the threshold. In this appendix the expansion is nearly linear at late times, $\blur<\infty$ and causal pasts have finite volume. If there is an event horizon, Theorem~\ref{thm:horizon-parallel} applies and gives more. We therefore assume that $\eta_+=\infty$. The initial time $\eta_-$ may be finite or not. By Proposition~\ref{thm:hombeginning} there are order-invariant measures, so Proposition~\ref{prop:lists-births} already gives uncountably many homogeneous births. Here is an explicit family, which one can tell apart by looking at late times.

\begin{proposition}\label{thm:many}
Under these hypotheses for every constant $c>0$ there is an uncountable family of laws of homogeneous Gibbs births of rate $c$, ergodic under translations and pairwise mutually singular. For each pair of them and almost every $X$, where the exceptional set may depend on the pair, the conditional laws of the times given $X$ are mutually singular as well.
\end{proposition}

\emph{Idea.} By Theorem~\ref{thm:profile}, and by Proposition~\ref{thm:hombeginning} if the expansion is nearly linear at late times only, the births can be spread over space according to any probability measure. Let them follow a density $f$ of infinite total mass, a wave of period one with a uniformly random phase. The birth is then homogeneous. At late times the number of births over a bounded box $B$, divided by the time, tends in $L^1$ to $\int_Bf$. The wave can thus be read off from the birth, and waves of different amplitudes give different laws. If $\int^\infty\ell^2\dd v=\infty$, such a wave would be flattened out on the way down from late times.

Let $U$ be uniform on $[0,1]$ and independent of $X$. For $0\le\theta<1$ put
\[
f(x)=f_{\theta,U}(x)=1+\theta\cos\bigl(2\pi(x_1+U)\bigr),\qquad\nu(B)=\int_Bf(x)\dd x .
\]
The law of $f$ is invariant under translations, $\EE\nu(B)=\abs B$, and $\nu(B)=1$ for every translate $B$ of the unit cube. A ball, a box or a cube below is always a region of space. Let $Q_n=[-n,n)^d$ and $f_n=f\mathbf 1_{Q_n}$.

\subsection{Finite down-sets with a prescribed limiting distribution}
For a probability measure $\beta$ on $\R^d$ we need finite down-sets of $X$ whose uniform linear extensions converge to an order-invariant measure with limiting distribution $\beta$. If the expansion belongs to the class \textup{(R)}, these are the sets $D_Y^\beta=X\cap R_\beta(Y)$ of Section~\ref{subsec:profile}, and the measure is $m^\beta$. In general choose $\eta_0$ late and write $X=Z\cup\mathsf Q$ as in the proof of Proposition~\ref{thm:hombeginning}, where $\mathsf Q$ is the sprinkling of an expansion of the class \textup{(R)} with $\blur<\infty$. That proof shows that almost surely $\mathsf G_Z=\R^d$. Let $D_Y^\beta\subset\mathsf Q$ be the sets of Section~\ref{subsec:profile} for $\mathsf Q$. By the proof of existence in Theorem~\ref{thm:every-beginning} there are an extremal order-invariant measure $\hat m^\beta$ of $X$ with $\EE\abs{\Xi_k\triangle D^\beta_{\log k}}=o(k)$ and finite down-sets $\hat D_Y^\beta$ of $X$ with
\begin{equation}\label{eq:hatD}
\abs{\hat D_Y^\beta\triangle D_Y^\beta}=o(e^Y).
\end{equation}
We choose them measurably in $X$ and $\beta$: enumerate the finite subsets of a measurable enumeration of $X$, and let $\hat D_Y^\beta$ be the first finite down-set for which $\abs{\hat D_Y^\beta\triangle D_Y^\beta}$ is minimal. The bound~\eqref{eq:hatD} holds for this choice, since it holds for some choice: with $k=\lfloor e^Y\rfloor$ take for the down-set a value of $\Xi_k$ for which $\abs{\Xi_k\triangle D^\beta_{\log k}}$ is at most its mean, and note that $D^\beta_{\log k}\subset D^\beta_Y\subset D^\beta_{\log(k+1)}$, where the first and the last set differ by $o(k)$ elements. It is needed because $\beta$ will depend on the random phase $U$. By Lemma~\ref{lem:compare}(3), as in the proof of Proposition~\ref{cor:pure}(1), the uniform linear extensions of $\hat D_Y^\beta$ converge to $\hat m^\beta$. This measure is faithful, the positions of its births have the limiting distribution $\beta$ almost surely, and it is the only order-invariant measure of $X$ with $\EE\abs{\Xi_k\triangle D^\beta_{\log k}}=o(k)$. It is equivariant under a fixed translation almost surely: the choice of $\eta_0$ is invariant, and the regions $R_\beta(v)$ of a translated measure and the translated regions differ, up to $o(e^v)$ events, only through the term $\psi_\lambda/v^2$ of the barrier and the restriction of $\beta$ to a ball of radius $\frac18v^4$, and the masses concerned tend to zero. If the expansion belongs to the class \textup{(R)} we take $\hat D=D$ and $\hat m^\beta=m^\beta$.

\subsection{Births that follow a density}
Let $g\ge0$ be a bounded function with compact support and mass $b=\int g>0$. Let the successive births of the measure $\hat m^{g/b}$ occur at the points of an independent Poisson process of rate $b$. We call this birth $T^g$. Its times are finite: a positive proportion of the births occurs over some bounded region, and all but finitely many events over it lie above a given event, since $\eta_+=\infty$. Given that $k$ events are born before $t$, given their set, and given the later births, the order of these $k$ events is uniform, and their times are $k$ ordered uniform points of $[0,t]$. So $T^g$ is Gibbs up to time $t$ (Section~\ref{sec:tori}) for every $t$, and finitely many events are born before $t$.

\begin{lemma}\label{lem:mass-order}
Let $\hat D_Y^g=\hat D^{g/b}_{Y+\log b}$ and $\Theta=e^Y$. Almost surely, as $Y\to\infty$ through the integers, the uniform law $u^\Theta_{\hat D_Y^g}$, extended by $\infty$ outside $\hat D_Y^g$, converges to the law of $T^g$ on $[0,\infty]^X$. If $g\le g'$, then $T^{g'}\preceq_{\mathrm{st}}T^g$ almost surely.
\end{lemma}
\begin{proof}
By~\eqref{eq:hatD} the size of $\hat D_Y^g$ divided by $\Theta$ tends to $b$. Under $u^\Theta_{\hat D^g_Y}$ the order is a uniform linear extension, which converges to $\hat m^{g/b}$ on initial segments. The set of times is independent of the order and formed of $\abs{\hat D^g_Y}$ uniform points of $[0,\Theta]$; it converges to a Poisson process of rate $b$. The number of births before a fixed time is tight, so that events concerning finitely many $x$ and times at most $t$ depend, up to a small probability, on finitely many births. This proves the first claim.

Let $g\le g'$ and let $b'$ be the mass of $g'$. By definition, for large $Y$, $D^g_Y=D^{g/b}_{Y+\log b}$ is the set of events, of $\mathsf Q$ in general, with
\[
V\le \Theta e^{E(w)}\Bigl(g*G_{\sigma(w)}+\frac{b}{w^2}\,\psi_\lambda\Bigr),\qquad w=Y+\log b,\quad\sigma(w)=\blur(w,\infty),
\]
where $E(w)\to0$, by the definition of $\varphi^{g/b}$ in Lemma~\ref{lem:resting}.
By~\eqref{eq:sigma} the ratio of $\sigma(Y+\log b)$ and $\sigma(Y+\log b')$ tends to one, so $G_{\sigma(Y+\log b)}-G_{\sigma(Y+\log b')}$ tends to zero in $L^1$. Hence the region defining $D^g_Y$ exceeds the one defining $D^{g'}_Y$ by a volume $o(\Theta)$, and almost surely $\abs{D^g_Y\setminus D^{g'}_Y}=o(\Theta)$ along the integers, since the probability that a Poisson variable of mean $m$ exceeds $2m+\Theta^{1/2}$ is at most $\exp(-c\Theta^{1/2})$. By~\eqref{eq:hatD} the same is true for $\hat D$.

Put $I=\hat D^g_Y\cap \hat D^{g'}_Y$, a down-set of both. As in Lemma~\ref{lem:compare}(1), $u^\Theta_{\hat D_Y^{g'}}\preceq_{\mathrm{st}}u^\Theta_I$ on $I$, and $u^\Theta_{\hat D_Y^{g}}\preceq_{\mathrm{st}}u^\Theta_I$ on $I$ with
\[
\sum_{x\in I}\bigl[u^\Theta_{\hat D^g_Y}(T_x\le h)-u^\Theta_I(T_x\le h)\bigr]+\sum_{x\in \hat D^g_Y\setminus I}u^\Theta_{\hat D^g_Y}(T_x\le h)=\frac h\Theta\abs{\hat D_Y^g\setminus I}\longrightarrow0
\]
for each $h\le \Theta$. The second sum shows that the events outside $I$, which have the value $\infty$ in the second law, are not born before $h$ except with a probability that tends to zero. In a monotone coupling of the last two laws, the probability that one of finitely many thresholds separates the two times of one of finitely many events tends to zero. So $u^\Theta_I$ and $u^\Theta_{\hat D^g_Y}$ have the same limit, the law of $T^g$, and the first inequality passes to the limit.
\end{proof}

Write $T^{(n)}=T^{f_n}$, given $X$ and $U$. By the lemma its law decreases stochastically with $n$. As $[0,\infty]^X$ is compact and the expectations of increasing continuous functions of finitely many coordinates determine a law, $T^{(n)}$ converges in law. Let $T$ be the limit. For every $n$ we have $T\preceq_{\mathrm{st}}T^{(n)}$. Let $w\in\R^d$ and let $j$ be an integer that is at least $\abs w$. Then $Q_{n-j}\subset Q_n+w\subset Q_{n+j}$ for $n>j$, so the cubes $Q_n+w$ lead to the same limit. The laws $u^\Theta_Q$ with $Q=\hat D_Y^{f_n}$ depend measurably on $X$ and $U$, and so do their limits. Hence the joint law of $X$, $U$ and $T$ is invariant under translations of $\R^d$, with $U$ translated modulo one. All times of $T$ are finite, since those of $T^{(n)}$ are.

\needspace{12\baselineskip}
\subsection{Late births reveal the density}
\begin{lemma}\label{lem:count-many}
Let $N^{(n)}_t$ and $N_t$ be the numbers of births before $t$ in $T^{(n)}$ and $T$. For every Borel set $B$ and all $n$ and $t$, $\EE N^{(n)}_t(B)\le t\abs B$ and $\EE N_t(B)\le t\abs B$. For every bounded box $B$, almost surely $\liminf_{t\to\infty}N_t(B)/t\ge\nu(B)$, and $N_t(B)/t\to\nu(B)$ in $L^1$.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:means} to $\beta_n(B)=\EE N_t^{(n)}(B)$. The total mass is $t\,\EE\nu(Q_n)=t(2n)^d$. If $\abs w_\infty\le n-m$, then $f_n$ is at least the restriction of $f$ to $Q_m+w$, so Lemma~\ref{lem:mass-order} and the invariance of the law of $(X,U)$ give $\beta_n(B+w)\ge\beta_m(B)$. This proves the first bound. The condition $T_x<t'$ is open, so $\EE N_t(B)\le t'\abs B$ for every $t'>t$.

Let $B$ be a box and $B\subset Q_n$. The frequency of births over $B$ in the list of $T^{(n)}$ and the law of large numbers for the Poisson process give $N_t^{(n)}(B)/t\to\nu(B)$ almost surely. In a monotone coupling $N_t(B)\ge N_t^{(n)}(B)$ for all $t$ at once. This is the second assertion. So the negative part of $N_t(B)/t-\nu(B)$, which is at most $\nu(B)$, tends to zero in $L^1$. The mean of the difference is at most $\abs B-\EE\nu(B)=0$. Hence its positive part tends to zero in $L^1$ too.
\end{proof}

\subsection{Different amplitudes, different laws}
\begin{proof}[Proof of Proposition~\ref{thm:many}]
\emph{A Gibbs birth.} We apply Proposition~\ref{prop:construct} to $X_i=X$ and $T^{(i)}$, with $U$ as further variable. Its hypotheses hold by Lemma~\ref{lem:count-many}, and since $V\to\infty$ and $\eta_+=\infty$ futures have infinite volume. The limit is $T$, whose times are finite. Condition~(3) of Lemma~\ref{lem:gibbs-limit} is Lemma~\ref{lem:late} with $\widetilde T^{(i)}=T$ for all $i$. So $T$ is a Gibbs birth of $X$. Its joint law with $X$ is invariant under translations and its intensity is finite, so it is homogeneous.

\emph{Rate.} The joint law of $(X,U,T)$ is invariant under translations and $\nu(C+z)=1$ for all $z\in\Z^d$. So $T$ has rate one, by Lemmas~\ref{lem:count-many} and~\ref{lem:rate-one}.

\emph{Different laws.} By Lemma~\ref{lem:count-many} the pair $(X,T)$ has almost surely the following property $\mathsf E_\theta$: for some $u\in[0,1]$,
\begin{equation}\label{eq:liminf}
\liminf_{t\to\infty}N_t(B)/t\ge\int_Bf_{\theta,u}(x)\dd x\qquad\text{for all boxes $B$ with rational corners.}
\end{equation}
The right side is continuous in $u$ and $[0,1]$ is compact, so $\mathsf E_\theta$ is measurable. Hence almost every ergodic component of the law of $(X,T)$ has it. By Lemma~\ref{lem:components} we can choose for each $\theta\in[0,1)$ a component $\mathsf Q_\theta$ with this property that is the law of an ergodic homogeneous Gibbs birth of rate one. Suppose that $\mathsf Q_\theta=\mathsf Q_{\theta'}$ with $\theta\ne\theta'$. Then almost surely~\eqref{eq:liminf} holds for some $f_{\theta,u}$ and for some $f_{\theta',u'}$. Cut the unit cube $C$ into rational boxes $B$ of side $1/k$. By Fatou's lemma
\[
1=\EE\frac{N_t(C)}t\ge\min_{u,u'\in[0,1]}\ \sum_B\max\Bigl(\int_Bf_{\theta,u}\dd x,\int_Bf_{\theta',u'}\dd x\Bigr).
\]
As $k\to\infty$ the sum tends to $\int_C\max(f_{\theta,u},f_{\theta',u'})\dd x$, uniformly in $u$ and $u'$. This integral exceeds one, because $f_{\theta,u}$ and $f_{\theta',u'}$ are two different continuous functions of integral one over $C$, and by compactness its minimum over $u,u'$ exceeds one too. This is a contradiction. So the laws $\mathsf Q_\theta$, $0\le\theta<1$, are pairwise different, and being ergodic they are pairwise mutually singular. The last assertion of the proposition follows as in the proof of Theorem~\ref{thm:horizon-parallel}. Divide the times by $c$ to obtain the rate $c$.
\end{proof}

For $\theta>0$ these births are modulated in space. They show that there are infinitely many; a description of all homogeneous Gibbs births above the threshold is left open (Section~\ref{subsec:open}).

\section{Infinite blur in the class (W): one homogeneous birth at each rate}\label{app:unique-W}
We prove that in the class (W) of Definition~\ref{def:classW} the birth blur alone decides whether the homogeneous birth of given rate is unique, and whether the universe can be born one event at a time. Recall that a homogeneous Gibbs birth has a rate $\Gamma$ (Theorem~\ref{thm:rate}), which may be random. It is \emph{of rate} $c$ if $\Gamma=c$ almost surely. The mean of $\Gamma$ would not be enough: mixtures of births of two different rates have the same mean rate for different laws.

We prove Theorems~\ref{thm:unique-W} and~\ref{thm:list-W}.

\emph{Order of the proof.} We first show that mean relative differences between two places do not grow on the way down in time, up to errors that are small at late times (Proposition~\ref{prop:wA-mono}). So it is enough that they are small at some arbitrarily late times (Proposition~\ref{prop:wA-crit}). If $\ell\to\infty$ this is easy. In general we show that the variation of a convex functional of the height controls the slopes, and that the sum of these bounds over all late times is finite; this is done in the proof of Proposition~\ref{thm:wD-D}. This requires that no mass escapes to very high points, which is Proposition~\ref{prop:wF-F}. Section~\ref{sec:wG-statement} treats $\blur<\infty$, in infinite and in finite space.

\emph{Notation.} $\bar d=d+1$ and $\mu=\varrho\dd\eta\dd x$. We put $V=0$ below the beginning $\eta_-$ of conformal time, if it is finite, and $V(-\infty)=0$; so $V(\sup\varnothing)=0$. The letters $c,C$ denote positive constants that may change. The numbers $v_*$, $C_0$ and $C_\delta$ are those of~(W).

\subsection{Up to small errors, differences are not created on the way down: statements}\label{sec:wA-mono}
\label{ix:Ht}For a homogeneous Gibbs birth $T$ let $A_t=\{x:T_x\le t\}$, $H_t(x)=\sup_{z\in A_t}(\eta_z-\abs{x-x_z})$, and
\[
\Delta_w(t)=\frac1t\,\EE\bigl|V(H_t(w))-V(H_t(0))\bigr|,\qquad w\in\R^d .
\]
\begin{proposition}[Differences are not created, up to small errors]\label{prop:wA-mono}
Let the expansion be in the class \textup{(W)}. There are $c,C,h_0>0$, depending only on the expansion, such that for every homogeneous Gibbs birth $T$ of rate one, all $w\in\R^d$ and all $t\ge h\ge h_0$,
\[
\Delta_w(h)\le\Delta_w(t)+Ch^{-c}.
\]
\end{proposition}
\begin{proposition}[Criterion]\label{prop:wA-crit}
Let the expansion be in the class \textup{(W)}, and let $T$ be a homogeneous Gibbs birth of rate one with $\liminf_{t\to\infty}\Delta_w(t)=0$ for every $w\in\R^d$. Then $\Delta_w(h)\le Ch^{-c}$ for all $w$ and $h\ge h_0$, $T$ satisfies~\eqref{eq:flat-rate}, and it has the law of the unique volume-following homogeneous Gibbs birth of rate one. The constants depend only on the expansion.
\end{proposition}

\emph{Idea.} Go down from $A_t$ to $A_{t/e}$. The volume estimates of Section~\ref{sec:volume} say that $A_{t/e}$ is, up to a small power, a \emph{deterministic} function of the region below $A_t$. One therefore may redraw the sprinkling at each step, and compare a region with its translate inside the same sprinkling. There the mean difference is multiplied by at most the factor by which the volume is. So, up to errors that are small at late times, relative differences between two places can only be inherited from arbitrarily late times. The times in the criterion may be any sequence, and may depend on $w$.

\subsection{Uniform labelings are nearly deterministic}
We use the notation of Section~\ref{sec:volume}: $\varepsilon=1/(1000\bar d^2)$, tame regions, admissible functions, $\mathcal K$, $S$, $\tau_\lambda$. The letter $\delta$ is the small parameter there. Recall from Theorem~\ref{thm:volume} that every $\theta\in\mathcal K$ satisfies $\abs{\nabla\theta}_e\le CN^{10\varepsilon}$ and $\abs{D^2\theta}\le CN^{20\varepsilon}$, which is better than what admissibility requires.

The function $U_0$ is that of~\eqref{eq:wA-U0}, and $s^*=\sup S[\psi]$ over all admissible $\psi$. By~\eqref{eq:near-max} most labelings have $S[\theta(\lambda)]\ge s^*-4N^{1-\varepsilon}$. If this holds for $\theta$, then the assumption on $S[\theta]$ in Lemma~\ref{lem:near-max} is satisfied.
\begin{lemma}\label{lem:wA-stab}
Let $\delta$ be small and $N$ large. Let $R$ be tame. If $\theta,f\in\mathcal K$ and $S[\theta],S[f]\ge s^*-4N^{1-\varepsilon}$, then $\int_R\abs{\theta-f}\dd\mu\le N^{1-\varepsilon/9}$.
\end{lemma}
\begin{proof}
Let $u=\frac12(\theta+f)$. As $\log\abs{\cdot}$ is concave on future timelike vectors, $u$ is admissible and $S[u]\ge s^*-4N^{1-\varepsilon}$. Let $\psi$ be one of $\theta,f,u$ and $\sigma_\psi=2\psi-1\in[-1,1]$. For $\abs a\le\frac14$ the map $p_a(\sigma)=\sigma+a(\sigma-\sigma^3)$ is an increasing bijection of $[-1,1]$ with derivative $1+a(1-3\sigma^2)\in[\frac12,\frac32]$. Let $\psi_a=\frac12(1+p_a(\sigma_\psi))$ and
\[
\hat\psi=(1-N^{-5\varepsilon})\psi_a+N^{-5\varepsilon}U_0 .
\]
Then $\hat\psi$ is admissible: $\abs{\nabla\hat\psi}\ge N^{-5\varepsilon-2\delta}$ by the reverse triangle inequality, $\abs{\nabla\hat\psi}_e\le CN^{10\varepsilon}$, and $\abs{D^2\hat\psi}\le CN^{20\varepsilon}$. Since $\abs{\nabla\hat\psi}\ge(1-N^{-5\varepsilon})\abs{\nabla\psi_a}$ and $\log(1+y)\ge y-y^2$ for $\abs y\le\frac12$,
\[
s^*\ge S[\hat\psi]\ge S[\psi]+aI_\psi-4a^2\mu(R)-2N^{-5\varepsilon}\mu(R),\qquad I_\psi=\int_R(1-3\sigma_\psi^2)\dd\mu .
\]
With $a=\pm\frac14N^{-\varepsilon/2}$ and $\mu(R)\le N^{1+O(\delta)}$ we get $\abs{I_\psi}\le N^{1-\varepsilon/3}$. So $\int\sigma_\psi^2\dd\mu$ is within $N^{1-\varepsilon/3}$ of $\frac13\mu(R)$ for $\psi=\theta,f,u$. As $\sigma_u=\frac12(\sigma_\theta+\sigma_f)$,
\[
\int(\sigma_\theta-\sigma_f)^2\dd\mu=2\int\sigma_\theta^2\dd\mu+2\int\sigma_f^2\dd\mu-4\int\sigma_u^2\dd\mu\le8N^{1-\varepsilon/3}.
\]
The Cauchy--Schwarz inequality concludes.
\end{proof}

For $\lambda\in\mathcal O(X\cap R)$ let $\Gamma_s(\lambda)=\{z\in R:\tau_\lambda(z)\le s\}$, so that $X\cap\Gamma_s(\lambda)=\{x\in X\cap R:\lambda_x\le s\}$. We say that $\Gamma\subset R$ is \emph{down-closed in} $R$ if $z\in\Gamma$, $z'\in R$ and $z'\preceq z$ imply $z'\in\Gamma$.
\begin{lemma}\label{lem:wA-cell}
There is $c_1=c_1(\bar d)>0$ such that for small $\delta$ and large $N$, and for a fixed box of diameter at most $N^\delta$, the following holds outside an event for $X$ of probability at most $\exp(-N^{0.2})$.
\begin{enumerate}
\item If $g_1\le g_2$ are functions of slope at most one and $S=\{g_1<\eta<g_2\}$ lies in the part of the box where $N^{1-\delta}\le\varrho\le N^{1+\delta}$, then $\bigl|\abs{X\cap S}-\mu(S)\bigr|\le N^{1-c_1}$. The same holds with $\le$ in place of $<$, and for every set $S$ that is down-closed in a tame region of the box.
\item For every tame $R$ in the box there is a nondecreasing function $f_R$ on $R$, not depending on $X$, such that for $\lambda$ uniform on $\mathcal O(X\cap R)$, for every $s\in[0,1]$ and $F_R=\{f_R\le s\}$
\[
\EE_\lambda\,\bigl|X\cap(\Gamma_s(\lambda)\triangle F_R)\bigr|\le N^{1-c_1}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The functions $g_i$ are defined on the base of the box, and only the part of a cube that lies in the box counts. Divide the box into cubes of side $N^{-\varepsilon}$. Outside such an event all counts in cubes, restricted to the given range of $\varrho$, are within $N^{0.7}$ of their means, which are at most $N$. The number of cubes is $N^{\bar d\varepsilon+O(\delta)}$ and at most $N^{d\varepsilon+O(\delta)}$ of them meet one of the two graphs; these have total mass $N^{1-\varepsilon+O(\delta)}$. The event does not depend on $g_1,g_2$, which may therefore depend on $X$.

Let $\Gamma$ be down-closed in $R=\{b<\eta<c\}$, and let $g(x)=\sup_{z\in\Gamma}(\eta_z-\abs{x-x_z})$, a function of slope at most one. Then $R\cap\{\eta<g\}\subset\Gamma\subset R\cap\{\eta\le g\}$. The two outer sets have the same measure. The count above applies to both, since a small cube that is neither contained in such a set nor disjoint from it meets the graph of $b$, $c$ or $g$. This gives the bound for $\Gamma$. If $\Gamma=\varnothing$ there is nothing to show.

(2) Work outside the event of Theorem~\ref{thm:volume}. Let $f_R$ maximize $S$ over $\mathcal K$ (the first maximizer in some order). By~\eqref{eq:near-max} $S[\theta(\lambda)]\ge s^*-4N^{1-\varepsilon}$, except with probability at most $\exp(-2N^{1-\varepsilon})$, and then $S[f_R]\ge s^*-4N^{1-\varepsilon}$ too. By Lemma~\ref{lem:wA-stab} and part (3) of the theorem,
\[
\int_R\abs{\tau_\lambda-f_R}\dd\mu\le2N^{1-\varepsilon/9}
\]
for these $\lambda$. Let $\rho=N^{-\varepsilon/20}$. The set $\Gamma_s(\lambda)\triangle F_R$ is contained in $\{\abs{\tau_\lambda-f_R}>\rho\}\cup\{\abs{\tau_\lambda-s}\le\rho\}$. The first set has measure at most $2N^{1-\varepsilon/9}/\rho$. The second is the difference of the two sets $\{\tau_\lambda\le s+\rho\}$ and $\{\tau_\lambda<s-\rho\}$, which are down-closed in $R$. By (1) its measure is at most $N^{1-c}$ plus the number of labels in $[s-\rho,s+\rho]$. As a set, the labels are $\abs{X\cap R}\le N^{1+O(\delta)}$ independent uniform variables, so this number is at most $N^{1-\varepsilon/30}$, except with probability $\exp(-N^{1/2})$. Finally pass from measure to counts by (1), applied to $\Gamma_s(\lambda)$, $F_R$ and their intersection, which are down-closed in $R$. The event for $X$ is the same for all $s$; the exceptional set of labelings may depend on $s$, which is harmless, because the claim is about the mean for each $s$. We decrease $c_1$ to absorb constants. The exceptional labelings contribute at most $N^2\exp(-N^{1/2})$.
\end{proof}

\begin{lemma}[Layers]\label{lem:layers}
Let $R$ be tame in the box and $X$ outside the event of Lemma~\ref{lem:wA-cell}. Let $f:R\to[0,1]$ and $W:R\to[0,\infty)$ be nondecreasing and $0<\mathsf r\le\min(1,\mathsf a)$. Then
\[
\#\{x\in X\cap R:f\le W-\mathsf a\}\le C\mathsf r^{-1}\bigl(\mu\{f\le W-\mathsf a+\mathsf r\}+N^{1-c_1}\bigr),
\]
and the same holds with $\#$ and $\mu$ exchanged, or with all sets restricted to $\{v\ge v_c\}$ or to $\{v<v_c\}$ for some $v_c$.
\end{lemma}
\begin{proof}
For $0\le j\le\mathsf r^{-1}+1$ let $S_j=\{f\le j\mathsf r\}\setminus\{W<\mathsf a+(j-1)^+\mathsf r\}$. If $f(z)\le W(z)-\mathsf a$, then $z\in S_j$ for $j=\lceil f(z)/\mathsf r\rceil$. On $S_j$ we have $f\le W-\mathsf a+\mathsf r$. Each $S_j$ is the difference of a set that is down-closed in $R$ and of a down-closed part of it, also after the restriction. So by Lemma~\ref{lem:wA-cell}(1) $\mu(S_j)$ and $\abs{X\cap S_j}$ differ by at most $2N^{1-c_1}$.
\end{proof}

\subsection{One step down, in all of space}
Choose the origin of $\eta$ so that $V(0)=e^{v_*}$, and enlarge $v_*$ if necessary. For $y\ge e^{v_*}$ let $\eta[y]$ be the conformal time at which $V=y$, and write $\ell(\log y)$ as $\ell[y]$; square brackets mark a volume and round ones a level. Let $Y_R=\{(\eta,x):\abs x+\eta\le R\}$. A \emph{region} is a set $G=\{\eta\le g(x)\}\subset Y_R$ with $g$ of slope at most one and $\sup V(g)<\infty$; the empty set, $g=-\infty$, is allowed. Intersections and unions of two regions are regions. A set is \emph{down-closed} if it contains the causal past of each of its points; regions are down-closed. For a finite set $A$ let $\Gamma(A)$ be the union of the causal pasts of its elements. If $A$ is a down-set of $X$, then $X\cap\Gamma(A)=A$. A random region may depend on $X$. Under $\PP_{D}$ the labels $\lambda$ are uniform on $\mathcal O(D)$ and $A_s=\{x\in D:\lambda_x\le s\}$. Put
\[
\mathsf e_t(G)=\EE\abs{X\cap G}+\EE\mu(G)+tR^d .
\]
\begin{proposition}\label{prop:wA-step}
Let the expansion be in the class \textup{(W)}. There are $c>0$, $t_{\min}$ and a nondecreasing function $R_0(t)$ such that for $t\ge t_{\min}$, $R\ge R_0(t)$ and $s\in[0,1]$ the following holds for every random region $G\subset Y_R$ with $\mathsf e_t(G)<\infty$.
\begin{enumerate}
\item For every random region $G_1\subset G$, $\EE\bigl|\abs{X\cap G_1}-\mu(G_1)\bigr|\le t^{-c}\mathsf e_t(G)$.
\item Let $X'$ be a sprinkling independent of $(X,G)$. Given $(X,X',G)$, let $\Gamma=\Gamma(A_s)$ under $\PP_{X\cap G}$ and $\Gamma'=\Gamma(A_s)$ under $\PP_{X'\cap G}$. Then, for every coupling,
\[
\EE\mu(\Gamma\triangle\Gamma')+\EE\abs{X\cap(\Gamma\triangle\Gamma')}\le t^{-c}\mathsf e_t(G).
\]
\end{enumerate}
\end{proposition}
The constants do not depend on $s$. In (1) the proof gives more: there is one random variable $Z_X\ge0$ with $\EE Z_X\le t^{-c}\mathsf e_t(G)$ and $\bigl|\abs{X\cap G_1}-\mu(G_1)\bigr|\le Z_X$ for all down-closed sets $G_1\subset G$ at once, measurable or not, if $\mu$ denotes the completed measure.

\emph{Idea.} We partition space into randomly shifted cells, use the volume estimates on the good cells, and bound the contribution of the other cells and of the boundaries.
\begin{proof}
\emph{Scales.} Fix $\delta$ as in Lemma~\ref{lem:wA-cell}, then $\delta'\ll\delta$, $\delta_2=\delta'/(2d)$ and $\delta_1\ll\delta_2,c_1$, depending on $\bar d,C_0$ only. Here $c_1$ may be decreased beforehand. We take it at most $\varepsilon$ and at most the exponent $c$ of Lemma~\ref{lem:wD-diss}, which depends on $\bar d$ and $\delta$ only. Let
\[
\begin{aligned}
&t_k=t^{(1+\delta_1)^{k+1}},\qquad v_k=\log t_k,\qquad L_k=\sup_{v_*\le v\le v_k}\ell(v),\\
&b_k=\eta[t_k^{1-\delta'}],\qquad W_k=\eta[t_k]\le v_kL_k .
\end{aligned}
\]
Choose $r_k\in[L_kt_k^{\delta_2},2L_kt_k^{\delta_2}]$ such that $r_{k+1}/r_k$ is an integer; this is possible because $L_{k+1}t_{k+1}^{\delta_2}/r_k$ is large. By (W1) and (W2) with $\delta_1$,
\begin{equation}\label{eq:wA-L}
L_k\le Ct_k^{\delta_1}\ell[t_k],\qquad L_k\le Ct_k^{2C_0\delta'+\delta_1}\ell(v)\quad\text{for }(1-2\delta')v_k\le v\le v_k+2 .
\end{equation}
Put $N_k=t_kL_k^d$. Then $t_k^{1/2}\le N_k\le t_k^{C}$.

\emph{Cells.} Take nested tilings of $\R^d$ by cubes of side $r_0,r_1,\dots$, shifted by $\mathsf u_0,\mathsf u_1,\dots$, where $\mathsf u_0$ is uniform in $[0,r_0)^d$ and $\mathsf u_{k+1}=\mathsf u_k+r_kJ_k$ with $J_k$ uniform in $\{0,\dots,r_{k+1}/r_k-1\}^d$, all independent and independent of the rest. Then the tiling of each generation $k$ is uniformly shifted modulo $r_k$, and the tilings are nested. We call $(\mathsf u_k)$ the shift. Let $Q_k(x)$ be the cube of generation $k$ containing $x$. Given $G$, let $k(x)$ be the largest $k\ge1$ with $\sup_{Q_k(x)}V(g)\ge t_{k-1}$, and $k(x)=0$ if there is none. The \emph{final} cells $Q_{k(x)}(x)$ form a partition, and
\[
V(g)<t_k\text{ on a final cell }Q\text{ of generation }k,\quad\sup_QV(g)\ge t_{k-1}\text{ if }k\ge1 .
\]
The first claim holds because the parent of the cell fails the test.

\emph{Good cells.} A cube $Q$ of generation $k$ is \emph{good} if $X$ is outside the two events that are excluded in the proof of Lemma~\ref{lem:wA-cell}, for the box $Q\times[\eta[\frac12t_k^{1-\delta'}],\eta[2t_k]]$ in the coordinates $(\eta,x)/L_k$ with $N=N_k$: the event that one of the counts in small cubes is not within $N_k^{0.7}$ of its mean, and the event of Theorem~\ref{thm:volume}. Then the conclusions of the lemma hold for all $s$ and all tame regions of the box. We define these events in coordinates relative to the corner of the box, so that they are measurable in $X$ and the shift jointly. We also require that $X$ have at most $C r_k^dt_k^{1-\delta'}$ points with $0\le\eta\le b_k$ and at distance at most $r_k$ from $Q$. Let us check that the lemma applies. In these coordinates the density is $VL_k^{\bar d}/\ell=N_k(V/t_k)(L_k/\ell)$, which by~\eqref{eq:wA-L} is between $N_k^{1-\delta/2}$ and $N_k^{1+\delta/2}$; the derivative of its logarithm is $L_k(1-\dd\log\ell/\dd v)/\ell$ almost everywhere, at most $N_k^{\delta/2}$ in absolute value; the box has diameter at most $C(r_k+W_k)/L_k\le N_k^{\delta}$. These bounds hold also at the levels $v$ at distance at most one from those of the box. There one unit of $v$ is at least $cN_k^{-\delta/2}$ units of rescaled conformal time, which is more than $N_k^{-5\varepsilon}$. So the neighborhood in Definition~\ref{def:tame}, stays at these levels, and in particular inside the spacetime. The probability that $Q$ is not good is at most $\exp(-t_k^{c})$. Let $n_Q$ be the number of points of $X$ with $0\le\eta\le\eta[t_k]$ and at distance at most $r_k$ from $Q$; its second moment is at most $(Ct_kr_k^d)^2+Ct_kr_k^d$. By Cauchy--Schwarz, the sum of $n_Q$, and of its mean, over all cubes that are not good, of all generations, and meet $B_{R+r_k}$, has mean at most
\begin{equation}\label{eq:wA-bad}
\sum_kC\Bigl(1+\frac R{r_k}\Bigr)^dt_kr_k^d\exp(-\tfrac12t_k^c)\le R^d .
\end{equation}

\emph{The cost of good cells.} Let $e_k=r_k^dt_k^{1-\delta'}+N_k^{1-c_1}$. We claim that
\begin{equation}\label{eq:wA-sum}
\sum_{Q}e_{k(Q)}\le t^{-c}(\mu(G)+tR^d),
\end{equation}
the sum being over the final cells of generation $k\ge1$ and the cells of generation $0$ that meet $B_{R+r_0}$. For $k=0$ there are at most $C(R/r_0)^d$ cells, if $R\ge R_0(t):=2L_0t_0^{\delta_2}\ge r_0$, and $e_0/r_0^d\le t_0^{1-\delta'}+t_0N_0^{-c_1}\le t^{1-c}$. Let $k\ge1$ and let $y$ be in the closure of $Q$ with $V(g(y))\ge\frac12t_{k-1}=:e^{v}$. The past of $(g(y),y)$ is in $G$. Between the levels $v-1$ and $v-\frac12$ it contains a ball of radius $c\,\ell(v)$ at each time, so
\[
\mu\bigl(G\cap\{\mathrm{dist}(x,Q)\le r_k\}\bigr)\ge c\,t_{k-1}\ell[t_{k-1}]^d .
\]
Almost every point is within $r_k$ of at most $3^d$ cubes of generation $k$. Hence the cells of generation $k$ contribute at most $C\mu(G)\,e_k/(t_{k-1}\ell[t_{k-1}]^d)$. By~\eqref{eq:wA-L} and (W1), $t_kL_k^d\le t_{k-1}\ell[t_{k-1}]^d\,t_k^{C\delta_1}$, while $e_k\le t_kL_k^d(2^dt_k^{d\delta_2-\delta'}+N_k^{-c_1})$ and $d\delta_2=\delta'/2$. The ratio is at most $t_k^{-c}$, and the sum over $k$ converges.

\emph{Part (1).} Let $G_1\subset G$ be down-closed. Split $G_1$ along the final cells, which depend on $G$ and not on $G_1$. The points with $\eta<0$ are at most those of $Y_R$, whose mean number is $\int_{\eta<0}\varrho\,\abs{B_{R+\abs\eta}}\dd\eta\le CR^d$, since pasts have finite volume. The other points of $G$ have $\abs x\le R$. In a good final cell of generation $k$ the points below $b_k$ number at most $Ce_k$, and so does their mean; those above are controlled by Lemma~\ref{lem:wA-cell}(1), since $V(g)<t_k$; as in the proof of that lemma, $G_1$ lies between the open and the closed set below a function of slope at most one. The other cells are covered by~\eqref{eq:wA-bad}. The sum of these bounds is $Z_X$. It is measurable and does not depend on $G_1$. With~\eqref{eq:wA-sum} this proves (1), as $R^d\le t^{-c}tR^d$.

\emph{Decoupling the cells.} Let $\partial$ be the union of the boundaries of the final cells, let $k(y)$ be extended to $\partial$ by the largest of the values around, and
\[
\beta(x)=\sup_y\bigl(b_{k(y)}-\abs{x-y}\bigr),\qquad\bar\beta(x)=\inf_{y\in\partial}\bigl(\beta(y)+\abs{x-y}\bigr).
\]
The supremum is attained, both functions have slope at most one, $b_{k(x)}\le\beta(x)\le\bar\beta(x)$, and $\bar\beta=\beta$ on $\partial$. Two points $z\preceq z'$ with $\eta_z>\beta(x_z)$ and $\eta_{z'}\le\bar\beta(x_{z'})$ are over the same final cell: otherwise the segment from $z$ to $z'$ passes over some $y\in\partial$ at a time that is at least $\eta_z+\abs{y-x_z}>\beta(y)$ and at most $\eta_{z'}-\abs{y-x_{z'}}\le\beta(y)$. Let $D=X\cap G$ and
\[
I=\{x\in D:\eta_x\le\bar\beta\},\qquad E=\{x\in D:\eta_x\le\beta\},\qquad J=I\setminus E .
\]
The set $I$ is a down-set of $D$, and $E$ is a down-set of $I$. The cells, $\beta$, $\bar\beta$, $D$, $I$ and $E$ are now fixed. If $G=\varnothing$ there is nothing to show. Otherwise we choose $\xi>0$ as follows. The generations of the final cells are bounded, by $\mathsf k$ say, since $\sup V(g)<\infty$. Let $\xi<b_0$ and $\xi<\eta[2t_k]-\eta[t_k]$ for $0\le k\le\mathsf k$. Let also $\xi\le L_kN_k^{-10\varepsilon}$ for these $k$; this is used only in Proposition~\ref{prop:wF-step}. Then $V(g+\xi)<2t_k$ on the final cells of generation $k$. Where $g+\xi>\beta$ we have $g>b_0-\xi>0$, hence $\abs x\le R$. As $X$ has finitely many points with $0\le\eta\le\eta[2t_{\mathsf k}]$ and $\abs x\le R$, we may require in addition that none of them satisfies $g<\eta\le g+\xi$. We take the first $\xi$ of the sequence $2^{-j}$ with these properties. For a final cell $Q$ let $R_Q=\{x\in Q^\circ,\ \beta<\eta<\min(g+\xi,\bar\beta)\}$. Almost surely no point of $X$ is on $\partial$ or on the graphs of $\beta$ and $\bar\beta$: given the shift, only countably many functions can occur. So $J$ is the disjoint union of the sets $X\cap R_Q$, and elements of different ones are not comparable. In the coordinates above $R_Q$ is tame. For its lower face take $\beta$, and for its upper face $\max(\beta,\min(g+\xi,\bar\beta))$ in $Q$ and $\beta$ outside; as $\bar\beta=\beta$ on $\partial$, this function is continuous and has slope at most one. If $Q$ is good, Lemma~\ref{lem:wA-cell}(2) gives $f_Q$ and $F_Q\subset R_Q$. If not, put $F_Q=\varnothing$. Let
\[
G^*=G\cap\Bigl(\{\eta\le\beta\}\cup\bigcup_QF_Q\Bigr).
\]
By the remark on $z\preceq z'$ and the monotonicity of $f_Q$, $G^*$ is down-closed. (If $z\in F_Q\cap G$ and $z'\preceq z$ with $\eta_{z'}>\beta(x_{z'})$, then $\eta_{z'}<\bar\beta(x_{z'})$, so $x_{z'}\notin\partial$ and $z'\in R_Q$.) It depends on $G$ and the shift, and on $X$ only through $\xi$ and the set of good cells.

\emph{Three comparisons.} Let $F=X\cap G^*\subset I$. By Lemma~\ref{lem:compare}\textup{(2)}, $\EE_D\abs{A_s\triangle F}\le\EE_I\abs{A_s\triangle F}+\abs{D\setminus I}$. Next, $J$ is an up-set of $I$. By Lemma~\ref{lem:compare}(4) $\EE_I\abs{A_s\triangle F}\le2\abs E+\EE_J\abs{A_s\triangle(F\cap J)}$. Finally $\PP_J$ is the product of the laws $\PP_{X\cap R_Q}$. Altogether
\begin{equation}\label{eq:wA-three}
\EE_{X\cap G}\abs{A_s\triangle(X\cap G^*)}\le\abs{D\setminus I}+2\abs E+\sum_{Q\text{ good}}N_{k(Q)}^{1-c_1}+\sum_{Q\text{ not good}}n_Q ,
\end{equation}
the sums being over final cells that meet $B_R$.

\emph{The set $D\setminus I$.} Let $z\in D$ with $\eta_z>\bar\beta(x_z)$, over a final cell $Q$ of generation $k$. There is $y\in\partial$ with $\abs{x_z-y}\le\eta_z-\beta(y)\le W_k$, because $\beta\ge b_0>0$ and $V(z)<t_k$. So $x_z$ is at distance at most $W_k$ from the boundary of $Q=Q_k(x_z)$. For given $X$ and $G$ the probability, for the shift, that this happens for some $k$ is at most $\sum_k2dW_k/r_k\le\sum_k2dv_kt_k^{-\delta_2}\le t^{-c}$. Hence $\EE\abs{D\setminus I}\le t^{-c}\EE\abs{X\cap G}$.

\emph{The set $E$.} Its points with $\eta<0$ have mean number at most $CR^d$. Let $z\in E$ with $\eta_z\ge0$. There is $y$ with $\eta_z\le b_{k(y)}-\abs{x_z-y}$. So $z$ is one of the points with $0\le\eta\le b_k$ at distance at most $W_k\le r_k$ from a final cell of generation $k=k(y)$, and this cell meets $B_{R+r_k}$. If it is good, it accounts for at most $Cr_k^dt_k^{1-\delta'}$ points. The mean of $\abs E$ is therefore bounded by~\eqref{eq:wA-bad} and~\eqref{eq:wA-sum}.

So the mean of the right side of~\eqref{eq:wA-three} is at most $t^{-c}\mathsf e_t(G)$.

\emph{Regions.} Since $X\cap\Gamma(A_s)=A_s$, the mean over the labels of $\abs{X\cap(\Gamma(A_s)\triangle G^*)}$ is at most the right side of~\eqref{eq:wA-three}. The sets $\Gamma(A_s)$, $G^*$ and their intersection are down-closed, so $\mu(\Gamma(A_s)\triangle G^*)\le\abs{X\cap(\Gamma(A_s)\triangle G^*)}+4Z_X$. Hence for each $s\in[0,1]$, writing $G^*_s$ for $G^*$,
\begin{equation}\label{eq:wA-star}
\EE\mu(\Gamma(A_s)\triangle G^*_s)+\EE\abs{X\cap(\Gamma(A_s)\triangle G^*_s)}\le t^{-c}\mathsf e_t(G).
\end{equation}

\emph{Part (2).} Call a cell good if it is good for $X$ and for $X'$, choose $\xi$ for $X\cup X'$, and define $G^*_s$ with this notion. The bad cells of both kinds are covered by~\eqref{eq:wA-bad}, with $n_Q$ the sum of the numbers for $X$ and $X'$. So~\eqref{eq:wA-star} holds for $X$ and, with the same $G^*_s$, for $X'$; note that $\EE\abs{X'\cap G}=\EE\mu(G)$. By the triangle inequality $\EE\mu(\Gamma\triangle\Gamma')\le t^{-c}\mathsf e_t(G)$ for every coupling, and $\abs{X\cap(\Gamma\triangle\Gamma')}\le\mu(\Gamma\triangle\Gamma')+4Z_X$ gives the other bound.
\end{proof}

\subsection{Differences are not created, up to small errors: the proof}
\begin{proof}[Proof of Proposition~\ref{prop:wA-mono}]
Let $T$ have rate one and $t>h\ge h_0$. If $t<eh$ put $m=1$; otherwise write $\log(t/h)$ as a sum of $m$ numbers in $[1,2]$. This gives $t=t_0>t_1>\dots>t_m=h$ with $s_i=t_{i+1}/t_i\in[e^{-2},1)$, and $s_i\le e^{-1}$ if $m\ge2$. In all cases $\sum_{i<m}t_i^{-c}\le Ch^{-c}$. Constants do not depend on $T,t,w$. The limit $R\to\infty$ is taken first, with $t$ and $w$ fixed; $o(R^d)$ refers to it, and $R\ge R_0(t)+\abs w$.

\emph{The chain.} Let $D_0=A_t\cap Y_R$, which is almost surely finite (see the proof of Theorem~\ref{thm:rate}). Given $(X,D_i)$ let $D_{i+1}=A_{s_i}$ under $\PP_{D_i}$, with new labels. So $D_m$ has the law of $A_{h/t}$ under $\PP_{D_0}$. The set $G_i=\Gamma(D_i)$ is a region, because $Y_R$ contains pasts, and $X\cap G_i=D_i$.

\emph{Sizes.} We have $\EE\abs{D_0}\le t\abs{B_R}+CR^d$ and $\EE\abs{D_i}=(t_i/t)\EE\abs{D_0}\le Ct_iR^d$. Proposition~\ref{prop:wA-step}(1) with $G_1=G=G_i\cap\{V\le K\}$ gives $\EE\mu(G)\le\EE\abs{D_i}+t_i^{-c}\mathsf e_{t_i}(G)$, hence $\EE\mu(G)\le Ct_iR^d$, and $K\to\infty$ gives $\EE\mu(G_i)\le Ct_iR^d$. So $\mathsf e_{t_i}(G_i)\le Ct_iR^d$, for $X$ and for any sprinkling independent of $G_i$.

\emph{The birth.} By Lemma~\ref{lem:gibbs} with $Y=Y_R$, given $\mathcal G_t$ the times on $D_0$ are stochastically smaller than under $u^t_{D_0}$. So we may couple with $D_m\subset A_h\cap Y_R$, and
\[
\EE\abs{(A_h\cap Y_R)\setminus D_m}=\EE\abs{A_h\cap Y_R}-\tfrac ht\EE\abs{A_t\cap Y_R}=o(R^d).
\]
Indeed the mean number of births over $B_R$ before $s$ is $s\abs{B_R}$. The points of $Y_R$ not over $B_R$ have $\eta<0$ and mean number $\int_{\eta<0}\varrho(\abs{B_{R+\abs\eta}}-\abs{B_R})\dd\eta=o(R^d)$. The points of $A_s$ over $B_R$ and not in $Y_R$ have $\eta>R-\abs x$; by stationarity and dominated convergence their mean number is $o(R^d)$. Let $\Gamma_h=\Gamma(A_h\cap Y_R)$. Then $G_m\subset\Gamma_h$ and $\EE\abs{X\cap(\Gamma_h\setminus G_m)}=o(R^d)$. The sizes of $\Gamma_h$ are bounded as those of $G_0$, and Proposition~\ref{prop:wA-step}(1) at level $h$ gives
\begin{equation}\label{eq:wA-Gm}
\EE\mu(\Gamma_h\triangle G_m)\le Ch^{1-c}R^d+o(R^d).
\end{equation}

\emph{Translates.} Let $\phi_i=\EE\mu(G_i\triangle(G_i+w))$. Let $Y$ be a sprinkling independent of $X$, $T$ and the labels, and let $\Gamma_1$, $\Gamma_2$ be the sets $\Gamma(A_{s_i})$ under $\PP_{Y\cap G_i}$ and $\PP_{Y\cap(G_i+w)}$, coupled by Lemma~\ref{lem:compare}(2). Then
\[
\EE\abs{Y\cap(\Gamma_1\triangle\Gamma_2)}\le s_i\EE\abs{Y\cap(G_i\triangle(G_i+w))}=s_i\phi_i ,
\]
and by Proposition~\ref{prop:wA-step}(1), for $Y$ and the region $G_i\cup(G_i+w)$, $\EE\mu(\Gamma_1\triangle\Gamma_2)\le s_i\phi_i+Ct_i^{1-c}R^d$. (All regions are in $Y_{R+\abs w}$.) By Proposition~\ref{prop:wA-step}(2), for the sprinkling $X$, the region $G_i$ and $X'=Y$, $\EE\mu(G_{i+1}\triangle\Gamma_1)\le Ct_i^{1-c}R^d$. For the sprinkling $X+w$, the region $G_i+w=\Gamma(D_i+w)$ and $X'=Y$ it gives the same bound for $\EE\mu((G_{i+1}+w)\triangle\Gamma_2)$. Therefore
\[
\phi_{i+1}\le s_i\phi_i+Ct_i^{1-c}R^d,\qquad\text{so}\qquad\phi_m\le\tfrac ht\phi_0+Ch^{1-c}R^d,
\]
because $\sum_i(h/t_{i+1})t_i^{1-c}\le e^2h\sum_it_i^{-c}\le Ch^{1-c}$.

\emph{Return to $\Delta_w$.} Let $g_s$ be the function that bounds $\Gamma(A_s\cap Y_R)$, $s\in\{h,t\}$. Then $g_s\le H_s$. For $\abs x\le R/2$ it is at least the function obtained with $x+Y_{R/2}$ in place of $Y_R$. So $\EE V(g^{(R/2)}_s(0))\,\abs{B_{R/2}}\le\EE\mu(\Gamma(A_s\cap Y_R))\le CsR^d$, and monotone convergence gives $\EE V(H_s(0))\le Cs$. By~\eqref{eq:flat}, the supremum defining $H_s(0)$ is finite and attained, at a point $z(0)$; so
\[
\begin{aligned}
&\int_{B_R}\EE\bigl[V(H_s(x))-V(g_s(x))\bigr]\dd x\\
&\qquad\le\int_{B_R}\EE\bigl[V(H_s(0));\ 2\abs{x_{z(0)}}+H_s(0)>R-\abs x\bigr]\dd x=o(R^d).
\end{aligned}
\]
For $\abs x>R$, $g_s(x)\le R-\abs x$, and $\int_{\abs x>R}V(R-\abs x)\dd x=o(R^d)$ because pasts have finite volume. Hence $\EE\mu(\Gamma(A_s\cap Y_R)\triangle(\Gamma(A_s\cap Y_R)+w))=s\Delta_w(s)\abs{B_R}+o(R^d)$. Combine with~\eqref{eq:wA-Gm} and the bound for $\phi_m$, divide by $h\abs{B_R}$ and let $R\to\infty$.
\end{proof}

\subsection{A criterion for following the volume, and the case $\ell\to\infty$}\label{sec:wA-proof}
\begin{proof}[Proof of Proposition~\ref{prop:wA-crit}]
In Proposition~\ref{prop:wA-mono} let $t\to\infty$ along times with $\Delta_w(t)\to0$. This gives $\Delta_w(h)\le Ch^{-c}$ for every $w\in\R^d$, with $C$ independent of $w$.

\emph{Following the volume.} Average over $w\in B_\rho$ and let $\rho\to\infty$. By the ergodic theorem in $L^1$, $\EE\abs{V(H_h(0))-\mathsf m}\le Ch^{1-c}$, where $\mathsf m$ is the limit of the averages of $V(H_h(\cdot))$ over large balls. It is also the limit in $L^1$ of $\mu(\Gamma_h)/\abs{B_R}$, by ``Return to $\Delta_w$'' in the preceding proof, while $\abs{A_h\cap Y_R}/\abs{B_R}\to h$ in $L^1$ because the rate is one. Proposition~\ref{prop:wA-step}(1) gives $\EE\abs{\mathsf m-h}\le Ch^{1-c}$. This is the first estimate. For the second let $S_h=\{V\le h\}$. As the measure of the difference of two sets below graphs is the integral of the difference of the values of $V$,
\[
\EE\mu(\Gamma_h\triangle(S_h\cap Y_R))\le\abs{B_R}\,\EE\abs{V(H_h(0))-h}+o(R^d)\le Ch^{1-c}R^d+o(R^d).
\]
By Proposition~\ref{prop:wA-step}(1), applied to $\Gamma_h$, $S_h\cap Y_R$ and their intersection, $\EE\abs{(A_h\triangle(X\cap S_h))\cap Y_R}\le Ch^{1-c}R^d+o(R^d)$. Divide by $\abs{B_R}$ and let $R\to\infty$; by stationarity the limit of the left side is the mean number over the unit cube. So $T$ is volume-following, and there is at most one volume-following homogeneous Gibbs birth of rate one (Proposition~\ref{prop:one-flat}).
\end{proof}

\emph{If $\ell(v)\to\infty$ as $v\to\infty$}, Theorem~\ref{thm:unique-W} follows already. Fix $w$ and $m\ge1$, and let $\underline\ell=\inf\{\ell(v):v\ge\log t-m\}$. Above the level $\log t-m$, $v$ is a function of $\eta$ with derivative at most $1/\underline\ell$, and $\abs{H_t(w)-H_t(0)}\le\abs w$. So for $\abs w\le\underline\ell$ either both values of $V$ are at most $e^{1-m}t$, or both logarithms are above $\log t-m$ and differ by at most $\abs w/\underline\ell$. With $\EE V(H_t(0))\le Ct$ we get $\Delta_w(t)\le2e^{1-m}+2C\abs w/\underline\ell$, which tends to zero as $t\to\infty$ and then $m\to\infty$.

\subsection{Infinite blur makes a birth follow the volume if no mass escapes}\label{sec:wD-statement}
For a homogeneous Gibbs birth of rate one let $F_t(x)=V(H_t(x))/t$. It was shown in the proof of Proposition~\ref{prop:wA-mono} that $\EE F_t(0)$ is bounded. As before, $\ell[y]=\ell(\log y)$. The letter $c$ denotes positive constants that may decrease from line to line and depend on $d$ and the expansion only.
\begin{proposition}\label{thm:wD-D}
Let the expansion be in the class \textup{(W)}, and $\blur=\int^\infty\ell^2\dd v=\infty$. Let $T$ be a homogeneous Gibbs birth of rate one, and suppose that no mass escapes:
\begin{equation}\label{eq:wD-ui}
\lim_{M\to\infty}\limsup_{t\to\infty}\EE(F_t(0)-M)^+=0 .
\end{equation}
Then $T$ is volume-following. Hence it has the law of the unique volume-following homogeneous Gibbs birth of rate one.
\end{proposition}
No comparison between $\ell$ at different levels is assumed beyond (W), and $\blur$ may diverge arbitrarily slowly. For ergodic births~\eqref{eq:wD-ui} follows from Proposition~\ref{prop:wF-F}, and Theorem~\ref{thm:unique-W} is reduced to them by decomposition into ergodic components (Lemma~\ref{lem:components}).

\emph{Idea.} Formally, the relative height $f=V(H_s)/s$ follows a nonlinear diffusion equation in the limit, so for convex $\Lambda$ the mean of $\Lambda(f)$ should increase with $s$. No such limit is proved or used here. We show directly that a weighted average of this mean over neighboring times, with weights of integral zero, bounds the mean of $f\abs{\nabla h}^2$ where $1/M\le f\le M$, up to an error term; here $h$ is the function that approximates $H$ in one of the cells of the proof of Proposition~\ref{prop:wA-step}. We take $\Lambda$ equal to $f\log f$, up to linear terms, between $1/M$ and $M$, and linear for $f\ge2M$. The mean stays bounded and the weight has integral zero, so the sum of these bounds over all times is finite. A surface with small slope varies little: over a distance $w$ the value of $\log f$ changes by about $\abs w\abs{\nabla h}/\ell$. As $\int\ell^2\dd v=\infty$, there are arbitrarily late times at which the slopes are small compared with $\ell$. By Proposition~\ref{prop:wA-mono}, differences do not reappear below.

Section~\ref{sec:wD-tail} is not needed for Proposition~\ref{thm:wD-D}. It is used in the proof of Proposition~\ref{prop:wF-F}.

\subsection{High points are rare}\label{sec:wD-tail}
\begin{lemma}\label{lem:wD-tail}
Let the expansion be in the class \textup{(W)}, $T$ a homogeneous Gibbs birth of rate one and $\delta'>0$. Then $\EE[V(H_t(0));\,V(H_t(0))>t^{1+\delta'}]=o(t)$ as $t\to\infty$, and the elements $y$ of $A_t$ with $V(y)>t^{1+\delta'}$ have density $o(t)$.
\end{lemma}
\begin{proof}
Here ``density'' means mean number, or mean volume, per unit volume of space. Let $t=e^n$, call $y\in A_t$ \emph{tall} if $V(y)>t^{1+\delta'}$, and let $P$ be the set of all $x\in X$ that precede or equal a tall point. It is a down-set, contained in $A_t$ and determined by $\mathcal G_t$. A tall point forces the birth of all events in a cube just below it. As $A_t$ has density $t$ only, such cubes are rare. Fix $\rho_0\ge1$, and $\delta''>0$ with $\delta''(1+\delta')<\frac12\delta'$.

\emph{Touched cubes.} Let $u\ge u_t:=\lfloor(1+\delta')n\rfloor$ be an integer. Divide space into cubes $q$ of side $c_0\ell(u)$, $c_0=e^{-C_0}/\sqrt d$, with a uniform random shift. Let $B_q$ be the set of events of $X$ over $q$ with $u-2\le v<u-1$. By (W1) every element of $B_q$ precedes every point over $q$ with $u\le v<u+1$. By (W2) $\EE\abs{B_q}=ce^u\abs q\ge e^{u/2}$ for large $u$. Call $q$ \emph{defective} if $\abs{B_q}<\frac12\EE\abs{B_q}$, which has probability at most $\exp(-ce^{u/2})$, and \emph{touched} if $A_t$ has a point over $q$ with $u\le v<u+1$. If $q$ is touched and not defective, then $B_q\subset A_t$. As the density of $A_t$ is $t$, this has probability at most $Cte^{-u}$.

\emph{The shadow of the tall points.} Let $y$ be tall, $u\le\log V(y)<u+1$, over the cube $q$ of this level. The points of $J^-(y)$ with $\eta\ge-\rho_0$ are over the neighborhood of $q$ of radius $\rho_0+\eta[e^{u+1}]$. Let $\mathcal D$ be the union, over $u\ge u_t$, of these neighborhoods of the cubes that are touched or defective. By (W2) $\eta[e^{u+1}]/\ell(u)$ and $1/\ell(u)$ are at most $C\exp(\delta''u/(2d))$, so the number of cubes of level $u$ whose neighborhood may meet the unit cube $\mathsf Q$ is at most $C_{\rho_0}e^{\delta''u}$. Hence
\[
\PP(\mathcal D\cap\mathsf Q\ne\varnothing)\le\sum_{u\ge u_t}C_{\rho_0}e^{\delta''u}\bigl(Cte^{-u}+\exp(-ce^{u/2})\bigr)\longrightarrow0\qquad(t\to\infty),
\]
because $(1-\delta'')(1+\delta')>1+\frac12\delta'$.

\emph{Conclusion.} We claim that the density of the elements of $P$ born before time $1$ is at least $1/t$ times the density of $P$. As $P$ depends on $A_t$ and not only on $X$, Lemma~\ref{lem:gibbs} does not apply to it directly. Let $F$ run through the countably many finite down-sets of $X$, in an enumeration determined by $X$. By the lemma with $Y=F$, on the event $\{F\subset A_t\}$ the conditional mean, given $\mathcal G_t$, of the number of elements of $F$ born before time $1$ is at least $\abs F/t$. The event $\{P\cap Y_R=F\}$ is in $\mathcal G_t$ and is contained in $\{F\subset A_t\}$. Sum over $F$, divide by $\abs{B_R}$ and let $R\to\infty$. An element of $P$ lies over $\mathcal D$ or has $\eta<-\rho_0$. So, $N_1(\mathsf Q)$ being the number of births over $\mathsf Q$ before time $1$, the density of $P$ is at most $t$ times
\[
\EE[N_1(\mathsf Q);\mathcal D\cap\mathsf Q\ne\varnothing]+\int_{\eta<-\rho_0}\varrho\,\dd\eta .
\]
As $N_1(\mathsf Q)$ is integrable, this tends to zero if first $t\to\infty$ and then $\rho_0\to\infty$. This is the second claim. Let $P^R$ be the set of all $x\in X$ that precede or equal a tall $y\in Y_R$. Then $\Gamma(P^R)$ is a region in $Y_R$, and Proposition~\ref{prop:wA-step}\textup{(1)} gives $\EE\mu(\Gamma(P^R))\le\EE\abs{P^R}+t^{-c}\mathsf e_t(\Gamma(P^R))$, where $\mathsf e_t\le Ct R^d$, as for $\Gamma(A_t\cap Y_R)$ in the proof of Proposition~\ref{prop:wA-mono}. If $V(H_t(x))>t^{1+\delta'}$, the point $y$ of $A_t$ at which $H_t(x)$ is attained is tall, and $\Gamma(\{y\})$ reaches the height $H_t(x)$ over $x$. Divide by $\abs{B_R}$ and let $R\to\infty$ as in ``Return to $\Delta_w$'' in the proof of Proposition~\ref{prop:wA-mono}.
\end{proof}

\subsection{Dissipation in one cell}\label{sec:wD-cell}
\emph{Test functions.} Fix $M\ge5$. Let $\omega=\omega_M:[0,\infty)\to[0,1]$ be a fixed smooth function, one for each $M$, with $\omega=1$ on $[1/M,M]$, $\omega=0$ outside $[\frac1{2M},2M]$, and
\[
\varphi(f)=\int_0^f\omega,\qquad\psi(f)=\int_0^f\frac{\omega(r)}r\dd r,\qquad\Lambda(f)=\int_0^f\psi=f\psi(f)-\varphi(f).
\]
So $\varphi$ is $1$-Lipschitz and at most $2M$, $0\le\psi\le C_M$, and $\Lambda$ is convex with Lipschitz constant $C_M$. As $f-\varphi(f)=\int_0^f(1-\omega)$,
\begin{equation}\label{eq:wD-phi}
0\le f-\varphi(f)\le\tfrac1M+(f-M)^+ .
\end{equation}
Let $\chi\ge0$ be a fixed smooth function with support in $[s_1,s_2]\subset(e^{-2},e^{-1})$ and $\int\chi=1$. Constants $C_M$ depend on $M$, through $\omega_M$ too, on $\chi$ and on the expansion; in Section~\ref{sec:wD-region} also on the constant $C_*$ there.

\emph{Setting.} Let $R=\{\beta<\eta<\gamma\}$ be tame for the parameter $N$, where $\beta\le\gamma$ are functions of slope at most one on a cube $Q$ of space ($\beta=\gamma$ is allowed at some $x$). Let $V$ and $\ell$ be positive functions of $\eta$ with $\partial_\eta\log V=1/\ell$, $\dd\mu=\dd V\dd x$, and suppose that on the $2\alpha$-neighborhood of $R$ the first and second derivatives of $\log V$ are at most $N^{C\delta_0}$. From here on $\delta_0$ is the value of the small parameter $\delta$ that was fixed in the proof of Proposition~\ref{prop:wA-step}. The $\varepsilon$ of Section~\ref{sec:volume} is written $\varepsilon_0$. Suppose also that $\abs Q\le N^{C\delta_0}$ and $1\le t\le3N$. For $\theta$ in the family $\mathcal K$ of Lemma~\ref{lem:wA-stab}, and $0<s<1$ let
\[
h_s(x)=\sup\bigl(\{\beta(x)\}\cup\{\eta\in(\beta(x),\gamma(x)):\theta(\eta,x)\le s\}\bigr),\quad f_s(x)=\frac{V(h_s(x))}{ts} .
\]
The function $h_s$ has slope at most one.
\begin{lemma}\label{lem:wD-diss}
Let $S[\theta]\ge s^*-4N^{1-\varepsilon_0}$, with $s^*$ as in Lemma~\ref{lem:wA-stab}. There is $c>0$ such that, for $N$ large depending on $M$,
\[
\mathfrak g:=\int_Q\int_0^1s(s\chi)''\Lambda(f_s)\dd s\dd x+\frac{N^{1-c}}t\ \ge0
\]
and
\[
\int_Q\int_0^1\chi(s)\,\omega(f_s)f_s\,\abs{\nabla h_s}\dd s\dd x\le C\mathfrak g^{1/2}\Bigl(\int_Q\int_{s_1}^{s_2}f_s\dd s\dd x\Bigr)^{1/2}.
\]
\end{lemma}
\begin{proof}
\emph{The perturbation.} Let $F=V/(t\theta)$, $\zeta=\theta\,\chi(\theta)\,\psi(F)$, with $\zeta=0$ where $\theta=0$, and $\kappa=N^{-\varepsilon_0/2}$. As a function of $V/t$ and $\theta$, $\zeta$ has the partial derivatives
\[
\mathsf b=\chi(\theta)\psi'(F)=\frac{\chi(\theta)\omega(F)}F\ge0,\qquad \mathsf a=(\theta\chi)'(\theta)\,\psi(F)-\chi(\theta)\omega(F),
\]
and $\zeta,\abs{\mathsf a},\mathsf b,\mathsf bF\le C_M$. Let
\[
\hat\theta=(1-N^{-5\varepsilon_0})(\theta+\kappa\zeta)+N^{-5\varepsilon_0}U_0
\]
with $U_0$ as in~\eqref{eq:wA-U0}. This function is admissible. Indeed $\zeta$ vanishes unless $\theta\in[s_1,s_2]$, and $\kappa\zeta\le C_M\kappa$ is small, so the values are in $[0,1]$. As a function of $\log V$ and $\theta$, $\zeta$ has derivatives of order one and two bounded by $C_M$; hence $\abs{\nabla\zeta}_e\le C_MN^{C\delta_0+10\varepsilon_0}$ and $\abs{D^2\zeta}\le C_MN^{C\delta_0+20\varepsilon_0}$, and with the factor $\kappa$ these are harmless. Finally $\nabla(\theta+\kappa\zeta)=(1+\kappa\mathsf a)\nabla\theta+\kappa\mathsf b\,\nabla V/t$ is a sum of future timelike or zero vectors, and the lower bound on $\abs{\nabla\hat\theta}$ comes from $U_0$.

\emph{The gain.} For timelike future $p,q$ and $a'>0$, $b'\ge0$ we have $\abs{a'p+b'q}^2\ge a'^2\abs p^2(1+2\frac{b'}{a'}\frac{p\cdot q}{\abs p^2})$ with the Lorentzian product. Let
\[
\mathsf X=\frac{\nabla\theta\cdot\nabla V}{t\abs{\nabla\theta}^2}=\frac{V_\eta}{t\,\theta_\eta(1-\mathsf s^2)},\qquad\mathsf s=\frac{\abs{\nabla_x\theta}}{\theta_\eta}<1,\qquad \mathsf y=\mathsf b\mathsf X .
\]
Since $S[\hat\theta]\le s^*\le S[\theta]+4N^{1-\varepsilon_0}$, division by $\kappa$ gives
\begin{equation}\label{eq:wD-firstvar}
\int_R\bigl(\mathsf a+\mathsf T\bigr)\dd\mu\le N^{1-c},\qquad\mathsf T=\frac1{2\kappa}\log\Bigl(1+\frac{2\kappa\mathsf y}{1+\kappa\mathsf a}\Bigr).
\end{equation}

\emph{Fibers.} For fixed $x$ use $s=\theta(\eta,x)$ as a variable. Let $q_s=\partial_s(sf_s)=\partial_sV(h_s)/t$, which exists for almost every $(s,x)$ and is zero for $s$ outside the range of $\theta(\cdot,x)$ on $(\beta,\gamma)$. As $\partial_\eta\theta\ge\abs{\nabla\theta}$ is bounded below, $h_s(x)$ is a Lipschitz function of $s$, so $sf_s$ is absolutely continuous in $s$ and has no singular part. All identities and inequalities on fibers are meant for almost every $(s,x)$. Then $\dd\mu=\dd V\dd x=t\,q_s\dd s\dd x$, and on the range of $\theta$
\[
F=f_s,\qquad \mathsf X=\frac{q_s}{1-\mathsf s^2},\qquad\mathsf s=\abs{\nabla h_s}.
\]
Put $\mathsf b_s=\chi(s)\omega(f_s)/f_s$ and $\mathsf a_s=(s\chi)'\psi(f_s)-\mathsf b_sf_s$ for all $s$. We claim that for almost all $s$, with the convention that $q\mathsf T=0$ where $q=0$,
\begin{equation}\label{eq:wD-pointwise}
q(\mathsf a+\mathsf T)\ \ge\ \mathsf aq+\mathsf b(2fq-f^2)+\chi\omega f\,\mathsf s^2-C_M\kappa(\chi\omega f+q).
\end{equation}
Let $q>0$ and $\mathcal D=(1-\mathsf s^2)(1+\kappa\mathsf a)+\kappa\mathsf bq>0$. As $\log(1+r)\ge\frac{2r}{2+r}$ for $r\ge0$, we have $\mathsf T\ge\mathsf y/(1+\kappa\mathsf a+\kappa\mathsf y)$, that is, $q\mathsf T\ge\mathsf bq^2/\mathcal D$, and $q^2/\mathcal D\ge2fq-f^2\mathcal D$. So $q\mathsf T\ge\mathsf b(2fq-f^2)+\mathsf bf^2(1-\mathcal D)$. Here $\mathsf bf^2=\chi\omega f$, $\mathsf bf=\chi\omega\le C$, and $1-\mathcal D\ge\mathsf s^2-\kappa\abs{\mathsf a}-\kappa\mathsf bq$. This is the claim. Where $q=0$ the right side is at most $-\chi\omega f(1-\mathsf s^2)\le0$. This includes the $s$ outside the range of $\theta(\cdot,x)$, where $h_s$ is $\beta$ or $\gamma$, and the fibers with $\beta=\gamma$.

\emph{An exact derivative.} As $s\partial_sf=q-f$ and $\varphi'=\omega=f\psi'$,
\[
\mathsf aq+\mathsf b(2fq-f^2)=(s\chi)'\psi(f)q+\chi\,s\,\partial_s\varphi(f),\qquad\psi(f)q=\partial_s\bigl(s\Lambda(f)\bigr)+\varphi(f).
\]
Hence
\[
\begin{aligned}
\int_0^1\bigl[\mathsf aq+\mathsf b(2fq-f^2)\bigr]\dd s&=\int_0^1\Bigl[(s\chi)'\partial_s(s\Lambda)+\partial_s\bigl(s\chi\varphi(f)\bigr)\Bigr]\dd s\\
&=-\int_0^1s(s\chi)''\Lambda(f_s)\dd s .
\end{aligned}
\]
\emph{Integration.} By~\eqref{eq:wD-firstvar}, divided by $t$, the integral of the left side of~\eqref{eq:wD-pointwise} over $s$ and $x$ is at most $N^{1-c}/t$. The errors are small: $\int\int q\dd s\dd x=\mu(R)/t\le N^{1+C\delta_0}/t$, and $\omega(f)f\le2M$, so that $\kappa\int\int\chi\omega f\dd s\dd x\le C_M\kappa\abs Q\le N^{-c}\le3N^{1-c}/t$. After a change of $c$ we get
\[
\int_Q\int_0^1\chi(s)\,\omega(f_s)f_s\,\abs{\nabla h_s}^2\dd s\dd x\le\mathfrak g .
\]
In particular $\mathfrak g\ge0$, and the Cauchy--Schwarz inequality concludes.
\end{proof}
\subsection{Dissipation in all of space}\label{sec:wD-region}
Let $G=\{\eta\le g\}\subset Y_R$ be a random region, which may depend on $X$, $R\ge R_0(t)$, and $\lambda$ uniform under $\PP_{X\cap G}$ given $(X,G)$. Let $\Gamma_s=\Gamma(A_s)$, $g_s$ the function that bounds it, and
\[
F_s(x)=\frac{V(g_s(x))}{ts},\qquad\mathcal L_s=\EE\int_{\R^d}\Lambda(F_s)\dd x .
\]
For $\abs x>R$ only negative $\eta$ occur in $Y_R$, so $V(g_s)\le e^{v_*}$, and $\Lambda(F_s)=\varphi(F_s)=0$ for $s\ge e^{-2}$ if $t$ is large depending on $M$. We may take $R_0(t)\ge t$.
\begin{proposition}\label{prop:wD-diss}
Suppose $\mathsf e_t(G)\le C_*tR^d$. For $t$ large, depending on $M$ and $C_*$, and $w\in\R^d$, let $\mathfrak g=R^{-d}\int_0^1s(s\chi)''\mathcal L_s\dd s+t^{-c}$. Then $\mathfrak g\ge0$ and
\[
\begin{aligned}
&R^{-d}\,\EE\int_0^1\chi(s)\int_{\R^d}\abs{\varphi(F_s(x+w))-\varphi(F_s(x))}\dd x\dd s\\
&\qquad\le C_M\Bigl(\frac{\abs w}{\ell[t]}\,\mathfrak g^{1/2}+(1+\abs w)t^{-c}\Bigr).
\end{aligned}
\]
\end{proposition}
\begin{proof}
\emph{Cells.} Use the scales, cells and notation of the proof of Proposition~\ref{prop:wA-step}: final cells $Q$ of generation $k=k(Q)$, functions $\beta\le\bar\beta$, sets $D=X\cap G\supset I\supset E$, $J=I\setminus E=\bigsqcup_QX\cap R_Q$. Let $\mathcal C$ be the finite set of the final cells that occur in the sum~\eqref{eq:wA-sum}: those of generation $k\ge1$ and those of generation $0$ that meet $B_{R+r_0}$. They cover $B_R$, and
\begin{equation}\label{eq:wD-cost}
\EE\sum_{Q\in\mathcal C}\bigl(r_{k(Q)}^dt_{k(Q)}^{1-\delta'}+N_{k(Q)}^{1-c}\bigr)\le t^{-c}\cdot tR^d .
\end{equation}
For a good cell $X$ is by definition outside the exceptional event of Theorem~\ref{thm:volume}, for the box.

\emph{Measurability.} The maximizers of Lemma~\ref{lem:wA-cell} are built from codes. By Section~\ref{subsec:codes} there is one finite family of codes for the box, which serves for all tame regions in it. We number it in a fixed order, in coordinates relative to the corner of the box. For a given code the function $\theta$ depends on the region only through the number $\eta_0$ in~\eqref{eq:wA-U0}, and $S[\theta]$ is an integral over the region. Both are Borel functions of the two functions that bound the region; for the infimum in $\eta_0$ note that it is taken over the rational points of an open set. So the set of regions for which a given code is the first one that maximizes $S$ is a Borel set, and all functions below are measurable in $(X,G)$ and the shift jointly. The labels are independent of the shift given $(X,G)$.

\emph{The part below $\beta$.} Let $x\in Q\in\mathcal C$, and let $y$ attain the supremum that defines $\beta(x)$. Then $\beta(x)=b_{k(y)}-\abs{x-y}$, so $V(\beta(x))\le t_{k(y)}^{1-\delta'}$ and $\abs{x-y}\le b_{k(y)}\le r_{k(y)}$. As $b_{k(x)}\le\beta(x)\le b_{k(y)}$, we have $k(y)\ge k(x)$. So $x$ is within $r_{k(y)}$ of a final cell of generation $k(y)$. If $k(y)\ge1$ this cell is in $\mathcal C$. If $k(y)=0$, then $k(x)=0$, and it is one of the $C(R/r_0)^d$ cells of generation $0$ that meet $B_{R+Cr_0}$, with $C$ depending on $d$ only. By~\eqref{eq:wD-cost}
\begin{equation}\label{eq:wD-below}
\EE\int_{\bigcup\mathcal C}V(\beta)\dd x\le Ct^{-c}\,tR^d .
\end{equation}

\emph{Profiles.} For $Q\in\mathcal C$ let $\gamma=\max(\beta,\min(g+\xi,\bar\beta))$ in $Q$, which has slope at most one when it is continued by $\beta$. If $Q$ is good let $\theta_Q=f_Q$ be the function of Lemma~\ref{lem:wA-cell}(2); by its proof $S[f_Q]\ge s^*-4N_k^{1-\varepsilon_0}$. Take $h^Q_s$ and $f_s$ as in Section~\ref{sec:wD-cell}. If $Q$ is not good, let $h^Q_s=\beta$ and $f_s=V(\beta)/(ts)$ on $Q$. All this depends on $X$, $G$ and the shift only. We claim that for $s\in[s_1,s_2]$
\begin{equation}\label{eq:wD-replace}
\EE\int_{\bigcup\mathcal C}\abs{F_s-f_s}\dd x\le Ct^{-c}R^d .
\end{equation}
By~\eqref{eq:wA-star} $\EE\mu(\Gamma_s\triangle G^*_s)\le Ct^{1-c}R^d$. In a good cell $\{f_Q\le s\}$ and $G^*_s\cap R_Q=\{f_Q\le s\}\cap\{\eta\le g\}$ are down-closed in $R_Q$ and contain the same points of $X$, since no point has $g<\eta\le g+\xi$. By Lemma~\ref{lem:wA-cell}\textup{(1)} they differ by at most $2N_k^{1-c_1}$ in measure. On the fiber over $x\in Q$ the values $V(g_s(x))$ and $V(h^Q_s(x))$ differ at most by the measure on this fiber of $\Gamma_s\triangle G^*_s$ and of the last difference, and by $V(\beta(x))$. Use~\eqref{eq:wD-cost} and~\eqref{eq:wD-below}. In the cells that are not good both values are at most $V(g)+V(\beta)$, with $V(g)<t_k$, and as in~\eqref{eq:wA-bad}
\begin{equation}\label{eq:wD-bad}
\EE\sum_{Q\text{ not good}}\int_QV(g)\dd x\le\sum_kC\Bigl(1+\frac R{r_k}\Bigr)^dt_kr_k^de^{-t_k^c}\le R^d .
\end{equation}
This proves~\eqref{eq:wD-replace}. In the same way the mean volume of the part of $B_R$ in cells that are not good is at most $e^{-t^c}R^d$.

\emph{Sum over the cells.} In the coordinates $(\eta,x)/L_k$ the measure is $\dd\tilde V\dd\tilde x$ with $\tilde V=L_k^dV$. Lemma~\ref{lem:wD-diss} applies to a good cell with $N=N_k$, $\tilde V$, $\tilde t=L_k^dt$ and $\tilde\ell=\ell/L_k$: by (W1) and~\eqref{eq:wA-L} the derivatives of $\log V$ of order one and two are at most $C(L_k/\ell)^2\le N_k^{C\delta_0}$, $\abs Q\le(2t_k^{\delta_2})^d$ and $\tilde t\le N_k$. After multiplication by $L_k^d$ to return to the original $x$, its error term is $N_k^{1-c}/t$. Let $\mathfrak g_Q\ge0$ be the quantity of the lemma in the original coordinates. Since $\Lambda$ has Lipschitz constant $C_M$, \eqref{eq:wD-replace}, \eqref{eq:wD-cost} and $\Lambda(F_s)=0$ outside $B_R$ give
\[
0\le\EE\sum_{Q\text{ good}}\mathfrak g_Q\le\int_0^1s(s\chi)''\mathcal L_s\dd s+C_Mt^{-c}R^d\le R^d\mathfrak g,
\]
if the constant $c$ in the definition of $\mathfrak g$ is small. On the cells that are not good $\Lambda(f_s)\le C_Mf_s$ was estimated by~\eqref{eq:wD-below}. By~\eqref{eq:wD-replace} $\EE\int_{\bigcup\mathcal C}f_s\dd x\le CR^d$. Sum the second estimate of the lemma and use the Cauchy--Schwarz inequality:
\[
\EE\sum_{Q\text{ good}}\int_Q\int\chi\,\omega(f_s)f_s\abs{\nabla h^Q_s}\dd s\dd x\le C_MR^d\,\mathfrak g^{1/2}.
\]
\emph{Translates.} If $\abs w>R$, the left side of the claim is at most $C_M$, since $\varphi(F_s)\le2M$ vanishes outside $B_R$, and $\abs w\,t^{-c}\ge R_0(t)t^{-c}\ge1$. Let $\abs w\le R$. In a good cell $\nabla\varphi(f_s)=\omega(f_s)f_s\nabla h^Q_s/\ell(\log V(h^Q_s))$, and where $\omega(f_s)\ne0$ the level $\log V(h^Q_s)$ is within $\log(2M)+2$ of $\log t$. There $\ell\ge c_M\ell[t]$ by (W1). If $x$ and $x+w$ are in the same good cell, integrate along the segment. The other $x\in B_{R+\abs w}$ are in a cell that is not good, or at distance at most $\abs w$ from the boundary of their final cell, or $x$ or $x+w$ is outside $B_R$. For given $(X,G)$ the second case has probability at most $\sum_kC\abs w/r_k\le C\abs wt^{-c}$ for the random shift, and the third a volume at most $C\abs wR^{d-1}(1+\abs w/R)^{d-1}$, which is at most $C\abs wt^{-c}R^d$ if $R_0(t)$ is large. As $\varphi\le2M$ these cases contribute at most $C_M(1+\abs w)t^{-c}R^d$. Finally replace $f_s$ by $F_s$ with~\eqref{eq:wD-replace}.
\end{proof}

\subsection{Infinite blur makes births follow the volume: the proof}
\begin{proof}[Proof of Proposition~\ref{thm:wD-D}]
\emph{Total dissipation.} Fix $M\ge5$ and let $\mathsf L(t)=\EE\Lambda(F_t(0))$. For large $t$ it is at most $C_M$, and it is a Borel function, since $V(H_t(0))$ is nondecreasing in $t$. Apply Proposition~\ref{prop:wD-diss} to $G=\Gamma(A_t\cap Y_R)$, for which $\mathsf e_t(G)\le CtR^d$ by ``Sizes'' in the proof of Proposition~\ref{prop:wA-mono}. By ``The birth'' in that proof, with one step, the set $A_s$ under $\PP_{X\cap G}$ can be coupled with $A_{st}\cap Y_R$, with a mean difference $o(R^d)$. With Proposition~\ref{prop:wA-step}\textup{(1)}, and ``Return to $\Delta_w$'' there, in which $V(H_{st})$ is compared with the function that bounds $\Gamma(A_{st}\cap Y_R)$,
\begin{equation}\label{eq:wD-LL}
\EE\int_{B_R}\Bigl|F_s(x)-\frac{V(H_{st}(x))}{st}\Bigr|\dd x\le Ct^{-c}R^d+o(R^d),\qquad s\in[e^{-2},1].
\end{equation}
So $\mathcal L_s=\mathsf L(st)\abs{B_R}+O(C_Mt^{-c}R^d)+o(R^d)$, where the last term, divided by $R^d$, is bounded uniformly in $s$ and may be integrated over $s$. Hence for all large real $t$ the limit superior of $\mathfrak g$ as $R\to\infty$ is at most
\[
\gamma(t):=\abs{B_1}\int_0^1s(s\chi)''\,\mathsf L(st)\dd s+C_Mt^{-c},\qquad\text{and}\quad\gamma(t)\ge0 .
\]
With $s=e^\sigma$ and $\mathsf k(\sigma)=s^2(s\chi)''(s)$ we have
\begin{equation}\label{eq:kernel-zero}
\begin{aligned}
\int_0^1s(s\chi)''\,\mathsf L(e^\rho s)\dd s&=\int\mathsf k(\sigma)\mathsf L(e^{\rho+\sigma})\dd\sigma,\\
\int\mathsf k\dd\sigma&=\int_0^1s(s\chi)''\dd s=-\int_0^1(s\chi)'\dd s=0 .
\end{aligned}
\end{equation}
Integrate over $\rho\in[\rho_0,\rho_1]$. The function $\sigma'\mapsto\int_{\rho_0}^{\rho_1}\mathsf k(\sigma'-\rho)\dd\rho$ is bounded and vanishes unless $\sigma'$ is within $2$ of $\rho_0$ or of $\rho_1$. Hence $\int_{\rho_0}^\infty\gamma(e^\rho)\dd\rho\le C_M$.

\emph{Good times.} By (W1) $\int^\infty\min(1,\ell(\rho)^2)\dd\rho=\infty$. So there are $\rho_j\to\infty$, which may depend on $M$, with $\gamma(e^{\rho_j})=o(\min(1,\ell(\rho_j)^2))$. Let $t_j=e^{\rho_j}$. By Proposition~\ref{prop:wD-diss}, \eqref{eq:wD-LL} and stationarity, for every $w$,
\[
\int\chi(s)\,\EE\bigl|\varphi(F_{st_j}(w))-\varphi(F_{st_j}(0))\bigr|\dd s\le C_M\Bigl(\abs w\frac{\gamma(t_j)^{1/2}}{\ell(\rho_j)}+(1+\abs w)t_j^{-c}\Bigr)\to0 .
\]
\emph{Conclusion.} By~\eqref{eq:wD-phi}, for this $M$,
\[
\liminf_{t\to\infty}\Delta_w(t)\le\limsup_j\int\chi(s)\Delta_w(st_j)\dd s\le\frac2M+2\limsup_{t\to\infty}\EE(F_t(0)-M)^+ .
\]
The left side does not depend on $M$, and by~\eqref{eq:wD-ui} the right side tends to zero as $M\to\infty$. Proposition~\ref{prop:wA-crit} applies.
\end{proof}

\subsection{No mass escapes: the statement}\label{sec:wF-statement}
To complete the case $\blur=\infty$ it remains to prove Theorem~\ref{thm:unique-W}. In this theorem $\ell$ may have arbitrarily deep and long minima at late times, within (W2), and $\blur$ may diverge arbitrarily slowly. By Proposition~\ref{thm:wD-D}, it is enough to show that no mass escapes:
\begin{proposition}\label{prop:wF-F}
Under the hypotheses of Theorem~\ref{thm:unique-W} there are $\Theta,C,c>0$ such that for every ergodic homogeneous Gibbs birth of rate one and all large $h$
\[
\EE\Bigl(\frac{V(H_h(0))}h-\Theta\Bigr)^+\le Ch^{-c}.
\]
\end{proposition}

\emph{Idea.} One wants a barrier, that is, a function $m$ with $V\le t\,m$ on the births before $t$, which spreads like heat towards the past. If one starts from the tops of the peaks at a given time, their width $\ell$ is the one at the top, and it can be much smaller than $\ell$ a little below; to make the barrier smooth there one has to pay for the ratio. Three changes remove this difficulty.
\begin{itemize}
\item We do not look at the tops. We fix a height, $V=e^w$, and record the \emph{first arrivals} at this height. A first arrival at time $S$ is given the weight $e^w/S$. The mean total weight per unit volume of space is bounded (Lemma~\ref{lem:wF-flux}), whatever happens above.
\item The height $w$ is chosen where the heat equation started at $w$ is smooth at all lower levels, with a cost that does not depend on $w$ (Lemma~\ref{lem:wF-select}). Such $w$ are arbitrarily high as soon as $\blur=\infty$.
\item The barrier is defined below the height $w$ only. The births above $w$ stay in the variational problem. They force births below, but not more than the barrier allows, because the barrier at the height $w$ was made from the times of the first arrivals (Section~\ref{sec:wF-step}).
\end{itemize}

\subsection{First arrivals and their flux}\label{sec:wF-first}
\begin{lemma}[Flux]\label{lem:wF-flux}
Let $D$ be a finite ordered set and $B_i,C_i\subset D$, with every element of $B_i$ below every element of $C_i$, and suppose that no element of $B_i$ is equal or comparable to an element of $B_j$ if $i\ne j$. Let $\lambda$ be uniform on $\mathcal O(D)$, and $\lambda_i=\min(\{1\}\cup\{\lambda_y:y\in C_i\})$. Then for $0<s\le1$
\[
\EE\sum_i\abs{B_i}\min\Bigl(\frac1s,\frac1{\lambda_i}\Bigr)\le\abs D,\qquad\text{and so}\qquad\EE\sum_i\frac{\abs{B_i}}{\lambda_i}\le\abs D .
\]
\end{lemma}
\begin{proof}
We may suppose that no $B_i$ is empty. Let $H$ be the up-set of $D$ generated by $\bigcup B_i$; it contains the $C_i$. By Lemma~\ref{lem:compare}(4) the labels on $H$ are smaller under $\PP_H$ than under $\PP_D$, in a coupling, so we may replace $\PP_D$ by $\PP_H$. Let $\tilde B_i$ be the set of $x\in H$ with $x\preceq b$ for some $b\in B_i$. It is a down-set of $H$ that contains $B_i$ and is below every element of $C_i$. These sets are disjoint: if $x\in\tilde B_i\cap\tilde B_j$, there is $b'\in B_k$ with $b'\preceq x$, and $b'$ is equal or comparable to an element of $B_i$ and to one of $B_j$, so $i=k=j$. Under $\PP_H$, given the labels outside $\tilde B_i$, those in $\tilde B_i$ are uniform on the nondecreasing maps to $[0,\lambda_i]$, conditioned on upper bounds, which is a decreasing event. By the FKG inequality the mean number of labels at most $s$ in $\tilde B_i$ is at least $\abs{\tilde B_i}\min(1,s/\lambda_i)$. Sum over $i$:
\[
s\abs H=\EE_H\#\{x\in H:\lambda_x\le s\}\ge s\,\EE_H\sum_i\abs{\tilde B_i}\min\Bigl(\frac1s,\frac1{\lambda_i}\Bigr).
\]
Divide by $s$, and let $s\to0$ for the last claim.
\end{proof}
The lemma can also be deduced from an inequality of Chan and Pak~\cite[Theorem~3.4]{ChanPak}. Equality holds for one element below two others with a common successor, for instance. A bound for $\PP(\lambda_i\le s)$ that is linear in $s$ would lose a logarithm here.

\emph{Application.} Let $w$ be large and $t=e^w$. Divide $\R^d$ into cubes $q$ of side $c_0\ell(w)$. Let $B_q$ and $C_q$ be the sets of events of $X$ over $q$ with $w-6\le v\le w-5$ and $w-3\le v\le w$. By (W1), if $c_0$ is small, all elements of $B_q$ precede all of $C_q$. Divide each $q\times[w-3,w]$ into a bounded number of boxes, whose sides in $\eta$ and in $x$ are between $\frac12c_0^2\ell(w)$ and $c_0^2\ell(w)$. Call $q$ \emph{defective} if one of these boxes contains no event of $X$ or if $\abs{B_q}\le\frac12\EE\abs{B_q}$. By (W1) and (W2) this has probability at most $\exp(-e^{cw})$.

Let $D$ be a finite down-set of $X$ and $\lambda$ uniform on $\mathcal O(D)$. Let $s\in(0,1)$. Put $U_q=1/s$ if $q$ is defective, $U_q=0$ if $q$ is not defective and $C_q\cap D=\varnothing$, and otherwise
\begin{equation}\label{eq:wF-U}
U_q=\min\Bigl(\frac1s,\max_{y\in C_q\cap D}\frac1{\lambda_y}\Bigr).
\end{equation}
In the last case $B_q\subset D$. If an element of $B_q$ and one of $B_{q'}$ are comparable, their positions are at distance at most $\int_{w-6}^{w-5}\ell\dd v\le e^{6C_0}\ell(w)$. So the cubes can be colored periodically, with a number of colors that depends on $d$, $C_0$ and $c_0$ only, such that no element of $B_q$ is comparable to an element of $B_{q'}$ if $q\ne q'$ have the same color. We apply the lemma to each color and add. Lemma~\ref{lem:wF-flux} and $\ell(w)^d\le Ct^{-1}\abs{B_q}$ for the cubes that are not defective, give
\begin{equation}\label{eq:wF-intensity}
\EE\Bigl[\sum_{q\text{ not defective}}U_q\,\ell(w)^d\,\Big|\,X,D\Bigr]\le C\,\frac{\abs D}t .
\end{equation}

\subsection{A starting height and a kernel}\label{sec:wF-kernel}
Put $b(v)=\int_{v_0}^v\ell^2$. For $w>v_0$ and a large constant $L$ let
\[
{\mathsf T}(v)={\mathsf T}_w(v)=L\ell(w)^2+b(w)-b(v),\qquad r(v)=\frac{\ell(v)^2}{{\mathsf T}(v)}\qquad(v_0\le v\le w).
\]
\begin{lemma}[Selection]\label{lem:wF-select}
Assume \textup{(W1)} and $\int^\infty\ell^2\dd v=\infty$. There is $C$, depending on $C_0$ only, such that for $L\ge1$ there are arbitrarily large $w$ with
\[
\sup_{v_0\le v\le w}r\le\frac1L,\qquad\int_{v_0}^wr^{3/2}\dd v\le C\sqrt L .
\]
\end{lemma}
\begin{proof}
Use $b$ as a coordinate, and let $a(b)=\ell^2$; $b$ runs over $[0,\infty)$, and $\abs{\dd a/\dd b}\le2C_0$. Let $g(B)=\max_{0\le b\le B}(a(b)-(B-b)/L)$ and $\mathsf E=\{B:g(B)=a(B)\}$. The function $g$ is Lipschitz, positive, $g'=-1/L$ outside $\mathsf E$ and $g'\le2C_0$ almost everywhere on $\mathsf E$. Hence $0\le g(M)\le g(0)+2C_0\abs{\mathsf E\cap[0,M]}-\frac1L\abs{[0,M]\setminus\mathsf E}$, so $\abs{\mathsf E\cap[0,M]}\ge(M-Lg(0))/(1+2C_0L)$. If $B=b(w)\in\mathsf E$, then $La(b)\le La(B)+B-b={\mathsf T}$ for $b\le B$, which is the first claim, and ${\mathsf T}\ge\max(La(b),B-b)$. As $r^{3/2}\dd v=a^{1/2}{\mathsf T}^{-3/2}\dd b$,
\[
\int_{\mathsf E\cap[0,M]}\int_0^B\frac{a(b)^{1/2}}{{\mathsf T}^{3/2}}\dd b\dd B\le\int_0^M\int_b^\infty\frac{a(b)^{1/2}}{\max(La(b),B-b)^{3/2}}\dd B\dd b=\frac{3M}{\sqrt L}.
\]
For large $M$ the mean over $\mathsf E\cap[0,M]$ of the inner integral is thus at most $C\sqrt L$, and it is at most $2C\sqrt L$ on half of this set.
\end{proof}
From now on $w$ is as in the lemma. We write $n=w-v$, and a prime is $\dd/\dd n$. So ${\mathsf T}'=\ell^2$, ${\mathsf T}(0)=L\ell(w)^2=:{\mathsf T}_0$, and by (W1)
\begin{equation}\label{eq:wF-logr}
\abs{(\log r)'}\le2C_0+1 .
\end{equation}
\emph{The kernel.} Let $P_\tau(x)=c_d\tau^{-d/2}(1+\abs x^2/\tau)^{-1-d/2}$, a probability density. Let $\mathsf r_k$ be the supremum of $r$ over the levels with $2^k{\mathsf T}_0\le {\mathsf T}<2^{k+1}{\mathsf T}_0$, $k\ge0$, and $0$ if there are none. Put
\[
K_v=G_{{\mathsf T}(v)-{\mathsf T}_0}*\Bigl(P_{{\mathsf T}_0}+\sum_{k\ge0}\mathsf r_k^2P_{2^k{\mathsf T}_0}\Bigr),\qquad {\Xi}=r(1+\abs{\log r}),
\]
with the convention $G_0*f=f$, here and below.
\begin{lemma}\label{lem:wF-kernel}
For $v_0\le v\le w$, $K'=\ell^2\Delta K$. The mass of $K$ is at most a constant $C_L$, and $K_v(x)\ge c_L{\mathsf T}_0^{-d/2}$ if $w-3\le v\le w$ and $\abs x^2\le {\mathsf T}_0$. For $1\le i\le4$
\[
\ell^i\abs{D^iK}\le C{\Xi}^{i/2}K,
\]
with $C$ independent of $w$ and $L$. Moreover $\sup {\Xi}\le C\log(eL)/L$ and $\int {\Xi}^2\dd n\le C_L$.
\end{lemma}
\begin{proof}
The equation is clear. By~\eqref{eq:wF-logr} each nonzero $\mathsf r_k$ is attained, up to a constant, on an interval of $n$ of length at least $c$. As $(\log {\mathsf T})'=r\le1/L$, a level belongs to a bounded number of these intervals. So $\sum\mathsf r_k^2\le C\int r^2\dd n+C/L^2$, where the second term is for a last interval that is cut at $v_0$. This is at most $C_L$ by Lemma~\ref{lem:wF-select}. The lower bound follows from ${\mathsf T}\le C{\mathsf T}_0$ for $n\le3$. The bounds on ${\Xi}$ follow from $u^2(1+\abs{\log u})^2\le Cu^{3/2}$ for $0<u\le1$.

Let ${\mathsf T}={\mathsf T}(v)$, $2^k{\mathsf T}_0\le {\mathsf T}<2^{k+1}{\mathsf T}_0$ and $\tau={\mathsf T}-{\mathsf T}_0$. We show $\abs{D^iK}\le C((1+\abs{\log r})/{\mathsf T})^{i/2}K$. We have $\abs{D^iP_\sigma}\le C\sigma^{-i/2}P_\sigma$. So the terms with $2^j{\mathsf T}_0\ge {\mathsf T}/4$ are bounded as claimed, by differentiating $P$; if ${\mathsf T}\le4{\mathsf T}_0$ these are all terms. Let ${\mathsf T}>4{\mathsf T}_0$. Then $\tau\ge\frac34{\mathsf T}$. For $\Lambda\ge1$ we have $\abs{D^iG_\tau}\le C(\Lambda/\tau)^{i/2}G_\tau+Ce^{-\Lambda/2}\tau^{-i/2}G_{4\tau}$; consider $\abs x^2\le4\Lambda\tau$ and $\abs x^2>4\Lambda\tau$ separately. The first part gives the claim if $\Lambda=C(1+\abs{\log r})$. For the second part, if $2^j{\mathsf T}_0\le {\mathsf T}/4$, then $G_{4\tau}*P_{2^j{\mathsf T}_0}\le CP_{\mathsf T}$, and the sum over $j$ of the weights is at most $1+C_L$. On the other hand, since $G_\tau*P_{2^k{\mathsf T}_0}\ge cP_{\mathsf T}$, we have $K\ge c\,\mathsf r_k^2P_{\mathsf T}\ge cr^2P_{\mathsf T}$. So the second part is at most $C(1+C_L)e^{-\Lambda/2}r^{-2}\tau^{-i/2}K$. As $r\le1/L$ and $C_L$ is at most a power of $L$, this is at most $C{\mathsf T}^{-i/2}K$ for $\Lambda=C(1+\abs{\log r})$.
\end{proof}

\subsection{The barrier}\label{sec:wF-ceiling}
The barrier is made from a solution of the heat equation read towards the past. We state what is needed of this solution, since two different ones will be used. Let $1\le v_0\le w-1$, $n=w-v$ and $n_0=w-v_0$; a prime is $\dd/\dd n$. Let $\mathcal K(n,x)>0$, four times continuously differentiable in $x$ up to the ends of the interval of $n$, with derivatives in $x$ that may be exchanged with $\dd/\dd n$ up to order two, and $\mathsf A(n)\ge0$ be such that for $0\le n\le n'\le n_0$ and $1\le i\le4$
\begin{equation}\label{eq:U-hyp}
\mathcal K'=\ell^2\Delta\mathcal K,\qquad\abs{D^i\mathcal K(n)}\le C_1\mathsf A(n)^{i/2}\mathcal K(n),\qquad\mathsf A(n')\le C_1(1+n'-n)\mathsf A(n).
\end{equation}
Let $\Xi=\ell^2\mathsf A$ and
\[
\bar \Xi(n)=\sup_{0\le n'\le n_0}e^{-\abs{n-n'}/20}\bigl(\Xi(n')+1/v(n')\bigr),
\]
so that $\bar{\Xi}\ge {\Xi}+1/v$ and $\abs{(\log\bar{\Xi})'}\le\frac1{20}$. For a constant $\mathsf K$ put
\begin{equation}\label{eq:wF-ceil}
\begin{aligned}
u&=e^{E}\mathcal K,\qquad E'=\mathsf K\bar{\Xi}^2,\quad E(0)=0,\\
g&=\frac{\ell^2\abs{\nabla u}^2}u,\qquad m(n)=\int_0^\infty e^{-s}(u-g)(n+s)\dd s ,
\end{aligned}
\end{equation}
where $u$ and $g$ are defined by the first formulas for $0\le n\le n_0$, and are continued by their values at $n_0$ for $n>n_0$. For $W=V/(Nm)$ put
\[
p=\frac{m'}m,\qquad y=\frac{\ell^2\abs{\nabla m}^2}{m^2},\qquad q=(1+p)^2-y .
\]
Then $W_\eta=\ell^{-1}W(1+p)$ and $\nabla W=-W\nabla m/m$, and a direct computation gives, where $q>0$,
\begin{equation}\label{eq:super}
\operatorname{div}(\varrho Y_W)=\frac N\ell\,\mathcal G[m],\qquad
\mathcal G[m]=-\Bigl(\frac{m(1+p)}q\Bigr)'+\ell^2\nabla\cdot\Bigl(\frac{\nabla m}q\Bigr).
\end{equation}
If $\abs p,y\le\frac1{10}$, the gradient of $W$ is timelike and future-directed.
\begin{lemma}[Barrier]\label{lem:wF-ceil}
Let $\ell$ satisfy \textup{(W1)} on $[v_0,w]$ and assume~\eqref{eq:U-hyp}. There are $\mathsf K$, $\varepsilon_*>0$ and $C$, depending on $d$, $C_0$ and $C_1$ only, such that if $\sup\bar\Xi\le\varepsilon_*$, then at the levels $v_0\le v\le w$: $\frac12u\le m\le2u$, $\abs{m-u}\le C\bar\Xi u$, $\abs p,y\le\frac1{10}$, $m$ is of class $C^{1,1}$ locally, with
\[
\ell\abs{\nabla m}\le m,\qquad\abs{m'}\le m,\qquad\abs{m''}+\ell\abs{\nabla m'}+\ell^2\abs{D^2m}\le Cm,
\]
and almost everywhere $\mathcal G[m]\le-v^{-2}m$.
\end{lemma}
\begin{proof}
In the averages over $s$ no comparison between $\ell(n)$ and $\ell(n+s)$ is needed. We first bound $u(n+s)$, $g(n+s)$ and their derivatives when $n+s\le n_0$. We have $u'=\ell^2\Delta u+E'u$, so $\abs{u'}\le C\bar{\Xi}u$ if $\mathsf K\bar{\Xi}\le1$, hence $u(n+s)\le e^{s/20}u(n)$ if $\varepsilon_*$ is small; also $\bar\Xi(n+s)\le e^{s/20}\bar\Xi(n)$. By~\eqref{eq:U-hyp}, for $1\le i\le4$,
\[
\ell(n)^i\abs{D^iu(n+s)}\le C\bigl(\ell(n)^2\mathsf A(n+s)\bigr)^{i/2}u(n+s)\le C(1+s)^{i/2}\Xi(n)^{i/2}u(n+s).
\]
So $\ell(n)^iD^i$ may be applied under the integral, although $\ell(n)/\ell(n+s)$ is not bounded. For $i\le2$
\[
\begin{aligned}
\ell(n)^i\bigl|D^i(\ell^2\Delta u)(n+s)\bigr|&+\ell(n)^i\abs{D^ig(n+s)}\\
&\le C{\Xi}(n+s)(1+s)^{i/2}{\Xi}(n)^{i/2}u(n+s)\\
&\le C(1+s)e^{s/10}\bar{\Xi}(n)^{1+i/2}u(n).
\end{aligned}
\]
If $n+s>n_0$, then $u(n+s)$ and $g(n+s)$ are the values at $n_0$ and their derivatives in $s$ are zero. The same bounds hold, because the right sides, with $\bar\Xi$ and $u$ taken at $n$, increase with $s$. As $u-g$ is Lipschitz in $n$, we have $m'=m-(u-g)$ for $n<n_0$.

Write $O(k)$ for a quantity at most $C\bar{\Xi}^{k/2}$, with $C$ independent of $\mathsf K$ as long as $\mathsf K\bar{\Xi}\le1$; so $E'=O(2)$, and in the spatial derivatives $\ell^iD^i(E'u)=O(2+i)u$. We obtain $m-u=O(2)u$, $\ell^i D^i(m-u)=O(2+i)u$ for $i\le2$, $m'=m-u+g=O(2)u$, $\ell\nabla m'=O(3)u$ and, with (W1), $m''=m'-u'+g'=O(2)u$. These give the bounds on $m$. Since $\frac{1+p}q=1-p+y+\mathsf R$ and $m-m'=u-g$, we have $\frac{m(1+p)}q=u-g+my+m\mathsf R$, hence exactly
\[
\mathcal G[m]+E'u=\ell^2\Delta(m-u)+(g-my)'-(m\mathsf R)'+\ell^2\nabla\cdot\bigl((q^{-1}-1)\nabla m\bigr),
\]
where $\mathsf R$ is analytic and of order two in $(p,y)$. All terms on the right are $O(4)u$: the first by the bounds above; $p,y=O(2)$ and $p',y'=O(2)$, so $\mathsf R,\mathsf R'=O(4)$; $g-my=\ell^2\bigl(\frac{\abs{\nabla u}^2}u-\frac{\abs{\nabla m}^2}m\bigr)$ is $O(4)u$ together with its derivative, because $\ell\nabla(m-u)=O(3)u$, $(m-u)'=O(2)u$, $\ell\nabla(m-u)'=O(3)u$ and $\abs{(\ell^2)'}\le2C_0\ell^2$; and $q^{-1}-1=O(2)$, $\ell\nabla q^{-1}=O(3)$. Hence $\mathcal G[m]\le-\mathsf K\bar{\Xi}^2u+C\bar{\Xi}^2u\le-\frac12\mathsf K\bar{\Xi}^2u\le-v^{-2}m$, if $\mathsf K$ is large and then $\varepsilon_*$ small.
\end{proof}

\emph{The barrier when $\blur=\infty$.} Let $w$ be as in Lemma~\ref{lem:wF-select}, $\nu$ a positive measure on $\R^d$ for which $K*\nu$ is finite, and
\begin{equation}\label{eq:wF-choice}
\mathcal K=4+K*\nu,\qquad\mathsf A=\frac{1+\abs{\log r}}{\mathsf T},\qquad\text{so that}\quad\Xi=r(1+\abs{\log r}).
\end{equation}
The mass of $\nu$ may be infinite, but one may differentiate under the integral sign. Indeed, for fixed $w$, $L$ and $v_0$, Lemma~\ref{lem:wF-kernel} and the equation for $K$ give $\abs{D^iK}\le C_wK$ for $i\le4$ and $\abs{\partial_nD^iK}\le C_wK$ for $i\le2$. In particular $\log K$ is Lipschitz, so for $(n,x)$ near $(n_*,x_*)$ all these derivatives at $(n,x-y)$ are at most $C_w'K(n_*,x_*-y)$, which is integrable against $\nu(\dd y)$. So $\mathcal K$ has the regularity required above, up to the ends of the interval of $n$, and satisfies the heat equation. The constants $C_w,C_w'$ are not used for anything else. The second condition in~\eqref{eq:U-hyp} is Lemma~\ref{lem:wF-kernel}, with $C_1$ independent of $w$ and $L$. The third holds because ${\mathsf T}(n')\ge {\mathsf T}(n)$, and $\abs{\log r(n')}\le\abs{\log r(n)}+C(n'-n)$ by~\eqref{eq:wF-logr}. By the same lemma $\bar\Xi$ is small if $L$ and then $v_0$ are large, so Lemma~\ref{lem:wF-ceil} applies, and $m\ge\frac12u\ge2$. By~\eqref{eq:wF-logr} $\bar\Xi$ is at most a constant times the integral of $e^{-\abs{n-n'}/20}({\Xi}+1/v)(n')$ over $n'$, so by Young's inequality $\int\bar{\Xi}^2\dd n\le C_L$ and $E\le C_L$.

\subsection{One step under a truncated barrier}\label{sec:wF-step}
Let $D\subset Y_R$ be a random finite down-set of $X$, $G=\Gamma(D)$, and suppose that $\EE\abs D+\EE\mu(G)\le C_*tR^d$. Given $X$, $D$ let $\lambda$ be uniform on $\mathcal O(D)$. As always $R$ is large depending on $t$. Let $m$ be as in Lemma~\ref{lem:wF-ceil}, $t\le N\le8t$, $v_c\in[\log t-1,w]$ a deterministic level, so that almost surely $X$ has no point at this level, and
\[
\begin{aligned}
&W=0\ \ (v<v_0),\qquad W=\frac V{Nm}\ \ (v_0\le v\le v_c),\\
&W(z)=\sup\{W(z'):z'\preceq z,\ v_{z'}\le v_c\}\ \ (v_z>v_c).
\end{aligned}
\]
As $\abs p,y\le\frac1{10}$, $W$ increases along causal curves for $v_0\le v\le v_c$, so $W$ is nondecreasing everywhere, and it is locally Lipschitz above the level $v_0$. Hence the supremum may be restricted to the level $v_c$: with $\eta_c$ the time of this level,
\begin{equation}\label{eq:wF-ball}
W(\eta,x)=\sup\{W(\eta_c,x'):\abs{x'-x}\le\eta-\eta_c\}\qquad(\eta>\eta_c).
\end{equation}
\begin{proposition}\label{prop:wF-step}
There are $c,\kappa>0$, depending on $\bar d=d+1$ and $C_0$, such that the following holds for large $t$ and $t^{-\kappa}\le\varepsilon_1\le\frac14$. The function $m$ may be any random function with $m\ge2$ for which the conclusions of Lemma~\ref{lem:wF-ceil} hold; it may depend on $X$, $D$, $\lambda$ and on further randomness, as long as $\lambda$ is uniform given $(X,D)$. The constant in these conclusions is fixed, and the shift of the tilings is independent of $(X,D,\lambda,m)$. The constant $C$ and the bound for $t$ depend on $C_*$ too, and the bound for $t$ also on $v_0$. Suppose that $W\le1$ on $G$ and that
\begin{equation}\label{eq:wF-above}
\lambda_x\ge2W(x)\quad\text{for all }x\in D\text{ with }v_x\ge v_c\text{ and }W(x)>\tfrac12\varepsilon_1 ,
\end{equation}
and that either $V\le t^{3/2}$ on $D$, or $v\le v_c$ on $D$.
Then
\[
\EE\,\#\{x\in D:\ v_x<v_c,\ W(x)\ge\lambda_x+3\varepsilon_1\}\le Ct^{1-c}R^d .
\]
\end{proposition}
\begin{proof}
Take the proof of Proposition~\ref{prop:wA-step}, with $\delta_2=\delta'/(8d)$ (any $\delta_2\le\delta'/(2d)$ is allowed there), for the region $G$. We use its scales $t_k$, cells $Q$ of generation $k=k(Q)$, sets $D\supset I\supset E$, $J=I\setminus E$, regions $R_Q$ with lower face $\beta$, and costs $e_k=r_k^dt_k^{1-\delta'}+N_k^{1-c_1}$, for which
\begin{equation}\label{eq:wF-cost}
\EE\sum_Qe_{k(Q)}\le t^{-c_2}\cdot CtR^d .
\end{equation}
All regions $R_Q$, and their neighborhoods that occur below, are above the level $(1-2\delta')\log t>v_0$. The factors $t^{C\kappa}$ and $\log t$ that appear below are absorbed if $\kappa$ is small compared with $c_1,c_2,\delta',\varepsilon$; in a cell of generation $k$ also factors $t_k^{C\kappa}$ are, since~\eqref{eq:wF-cost} comes from bounds for $e_k/(t_{k-1}\ell[t_{k-1}]^d)$ and, for $k=0$, $e_0/(tr_0^d)$, by negative powers of $t_k$, so that it also holds with $e_kt_k^{C\kappa}$.

\emph{Labels are nearly deterministic.} In a good cell let $f_Q$ be the function of Lemma~\ref{lem:wA-cell}: the maximizer of $S$ over $\mathcal K$, which satisfies $S[f_Q]\ge s^*-4N_k^{1-\varepsilon}$, $s^*$ being the supremum of $S$ over all admissible functions on $R_Q$. It depends on $X$, $G$ and the shift, not on $\lambda$, and measurably so, as shown under ``Measurability'' in Section~\ref{sec:wD-region}. The estimate~\eqref{eq:wA-three} holds for every $s\in[0,1]$ with $F_Q=\{f_Q\le s\}$. As $\int_0^1\abs{\mathbf 1_{a\le s}-\mathbf 1_{b\le s}}\dd s=\abs{a-b}$ for $a,b\in[0,1]$, integration over $s$ gives
\begin{equation}\label{eq:wF-L1}
\EE\sum_{Q\text{ good}}\ \sum_{x\in X\cap R_Q}\abs{\lambda_x-f_Q(x)}\le Ct^{1-c}R^d .
\end{equation}
The points of $D$ that are in $E$, in $D\setminus I$ or over cells that are not good have mean number at most $Ct^{1-c}R^d$.

\emph{Above the cut.} Let $Z_Q=\{z\in R_Q:v_z\ge v_c,\ f_Q\le W-\frac34\varepsilon_1\}$. Let $x\in X\cap R_Q$ with $v_x\ge v_c$ and $f_Q(x)\le W(x)-\frac58\varepsilon_1$. Then $W(x)>\frac12\varepsilon_1$, so by~\eqref{eq:wF-above} $\lambda_x-f_Q(x)\ge2W(x)-f_Q(x)\ge W(x)+\frac58\varepsilon_1\ge\varepsilon_1$. By Lemma~\ref{lem:layers}, with $\mathsf a=\frac34\varepsilon_1$ and $\mathsf r=\frac18\varepsilon_1$,
\begin{equation}\label{eq:wF-ZQ}
\mu(Z_Q)\le C\varepsilon_1^{-2}\sum_{x\in X\cap R_Q}\abs{\lambda_x-f_Q(x)}+C\varepsilon_1^{-1}N_k^{1-c_1}.
\end{equation}
If $v\le v_c$ on $D$, we add the level $v_c$ to the upper faces, $R_Q=\{\beta<\eta<\min(g+\xi,\bar\beta,\eta_c)\}$, before $f_Q$ is chosen. Almost surely no point of $D$ is lost, the regions remain tame, and there is no $Z_Q$.

\emph{Below the cut.} Only good cells with $R_Q^-:=R_Q\cap\{v<v_c\}\ne\varnothing$ matter. We use the coordinates $(\eta,x)/L_k$. Let $U_0$ be the function~\eqref{eq:wA-U0}, which depends on $\eta$ only and increases with $\eta$, and let $\tau=N_k^{-5\varepsilon}$. Put
\[
U=(1-\tau)W\quad(v\le v_c),\qquad U=(1-\tau)W+\tau\bigl(U_0-U_0(\eta_c)\bigr)\quad(v>v_c).
\]
This function is continuous across $v_c$. We apply Lemma~\ref{lem:near-max} to it, with $\theta=f_Q$, $R=R_Q$ and $R^\circ=R_Q^-$. Only the places where $U>\varepsilon_1$ matter. There $W\ge\frac12\varepsilon_1$. For $v\le v_c$ the derivatives of $\log V$ and $\log m$ in these coordinates are at most $C(L_k/\ell)\le N_k^\delta$, those of second order at most $N_k^{\delta}$, and $\abs{\nabla W}\ge c\,W\ge c\varepsilon_1$, since $\abs p,y\le\frac1{10}$ and $L_k\ge c\ell$. Now let the $4\alpha$-neighborhood of $R_Q$, the only one that is used, have points above $v_c$; $R_Q$ itself may lie below. As $R_Q^-\ne\varnothing$, the level $v_c$ is one of those in~\eqref{eq:wA-L}, so $L_k/\ell(v_c)\le N_k^\delta$. By Lemma~\ref{lem:wF-ceil}, which is global in $x$, $\abs{\nabla_xW}\le W/\ell(v_c)$ on the whole level $v_c$. So by~\eqref{eq:wF-ball} $\log W$ is Lipschitz above $v_c$, with constant $CN_k^\delta$. As $W\le1$ on $G$, and every point of this neighborhood is within $5\alpha$ of $G$, because $\xi\le L_kN_k^{-10\varepsilon}$ by the choice of $\xi$ in the proof of Proposition~\ref{prop:wA-step}, which depends on $X$, $G$ and the shift only, we have $W\le1+N_k^{-9\varepsilon}$ on it. This holds below $v_c$ too, by the bound for $\nabla\log W$ there. Above $v_c$ the gradient of $U$ is almost everywhere the sum of the future causal or zero covector $(1-\tau)\nabla W$ and of $\tau\nabla U_0$. So $\abs{\nabla U}\ge\tau\abs{\nabla U_0}\ge N_k^{-6\varepsilon}$ there, $U$ is Lipschitz with constant $N_k^{2\delta}$, and $U-\varepsilon_1\le(1-\tau)(1+N_k^{-9\varepsilon})+\tau-\varepsilon_1\le1$. This is condition~(1) of the lemma. If $\omega=(U-\varepsilon_1-f_Q)^+$ is positive at a point with $v\ge v_c$, the point is in $Z_Q$, because $U\le W+\tau$. For $v<v_c$ we have $U=(1-\tau)W$, and by Lemma~\ref{lem:wF-ceil} $\operatorname{div}(\varrho Y_W)\le-\frac{\varrho}{v^2W}\le-cv_k^{-2}\varrho$. Hence
\begin{equation}\label{eq:wF-gain}
cv_k^{-2}\int_{R_Q^-}\omega\dd\mu\le\Phi_Q+C\log N_k\,\mu(Z_Q)+6N_k^{1-\varepsilon},
\end{equation}
where $\Phi_Q$ is the integral of $\omega\varrho\abs{Y_U\cdot\nu}$ over the lower face of $R_Q^-$. \emph{Nothing is required of $W$ at the cut.} On the lower face $\eta=\beta(x)$, $\omega>0$ implies $\varepsilon_1<W=V(\beta)/(Nm)$. There $0\le\omega\le1$, and as $\abs p,y\le\frac1{10}$, $\abs{Y_W}\le C\ell/W$, so that
\[
\varrho\abs{Y_W}\le\frac V\ell\cdot\frac{C\ell}W=CNm\le C\varepsilon_1^{-1}V(\beta).
\]
Let $y$ attain the supremum that defines $\beta(x)$, and let $Q'$ be a cell of generation $k(y)$ with $y$ in its closure. Then $0<\beta(x)\le b_{k(y)}$, so $V(\beta(x))\le t_{k(y)}^{1-\delta'}$, and $x$ is within $r_{k(y)}$ of $Q'$. The integral $\Phi_Q$ has to be multiplied by $Cv_{k(Q)}^2$, because of the factor $v_k^{-2}$ above. As $b_{k(x)}\le\beta(x)\le b_{k(y)}$, we have $k(y)\ge k(x)$, so this factor is at most $Cv_{k(y)}^2$. The sum over all cells of the integrals over the lower faces, with these factors, is therefore at most $C\varepsilon_1^{-1}\sum_{Q'}v_{k(Q')}^2r_{k(Q')}^dt_{k(Q')}^{1-\delta'}$; the cells $Q'$ are among those summed in~\eqref{eq:wF-cost}. The replacement of $U$ by $W$ in $\omega$ costs at most $(1+N_k^{-9\varepsilon})\,\tau\mu(R_Q)\le N_k^{1-4\varepsilon}$ in each cell. Together,
\[
\begin{aligned}
\sum_{Q\text{ good}}\int_{R_Q^-}(W-\varepsilon_1-f_Q)^+\dd\mu&\le\sum_Qt_{k(Q)}^{C\kappa}\Bigl(e_{k(Q)}+N_{k(Q)}^{1-\varepsilon}\Bigr)\\
&\quad+C\varepsilon_1^{-2}\sum_{Q\text{ good}}v_{k(Q)}^3\sum_{x\in X\cap R_Q}\abs{\lambda_x-f_Q(x)} .
\end{aligned}
\]
The last sum is absent if $v\le v_c$ on $D$. Otherwise $V\le t^{3/2}$ on $D$, only a bounded number of generations occur, and the factors $v_k$ in it are at most $2\log t$. By~\eqref{eq:wF-cost} and~\eqref{eq:wF-L1} the mean of the right side is at most $t^{1-c}R^d$, with a smaller $c$.

\emph{Conclusion.} If $x\in X\cap R_Q$, $v_x<v_c$ and $W(x)\ge\lambda_x+3\varepsilon_1$, then either $\abs{\lambda_x-f_Q(x)}\ge\frac12\varepsilon_1$, or $W(x)-\varepsilon_1-f_Q(x)\ge\frac32\varepsilon_1$. The mean number of the first is bounded by~\eqref{eq:wF-L1}, that of the second by Lemma~\ref{lem:layers}, with $\mathsf a=\frac52\varepsilon_1$ and $\mathsf r=\varepsilon_1$, and the last estimate.
\end{proof}

\subsection{No mass escapes: the proof, and the end of the proof of Theorem~\ref{thm:unique-W}}
\begin{proof}[Proof of Proposition~\ref{prop:wF-F}]
Let $T$ be ergodic of rate one and $h$ large. The parameters are chosen in this order: $h$; a radius $\rho$, large depending on $h$; $w$ as in Lemma~\ref{lem:wF-select}, large depending on $h$ and $\rho$; then $R\to\infty$. Constants $C,c$ do not depend on $h,\rho,w,R$. We write $o_w(1)$ for a quantity that tends to zero as $w\to\infty$ with $h$ fixed, and $o(R^d)$ refers to $R\to\infty$ with the rest fixed.

\emph{The start.} Let $t=e^w$, $s\in[t^{-\kappa'},e\,t^{-\kappa'}]$ such that $\log(st/h)$ is an integer, with $\kappa'$ small, and $t'=st$. Let $D=A_t\cap Y_R$ and $D'=\{x\in D:V(x)\le t^{3/2}\}$. By Lemma~\ref{lem:wD-tail}, with $\delta'=\frac12$, the number of elements of $D\setminus D'$ has mean at most $o_w(1)tR^d$. Let $\lambda$ be uniform on $\mathcal O(D')$, define $U_q$ by~\eqref{eq:wF-U} for $D'$, and
\[
\nu=C'_L\sum_{q\cap B_{2R}\ne\varnothing}U_q\,\ell(w)^d\,\delta_{x_q},
\]
$x_q$ being the center of $q$. By~\eqref{eq:wF-intensity}, and since a cube is defective with probability at most $\exp(-e^{cw})$, $\EE\,\nu(\R^d)\le C_LR^d$. Let $m$ be the barrier~\eqref{eq:wF-ceil}. By Lemma~\ref{lem:wF-kernel}, if $C'_L$ is large, $m\ge2U_q$ at the points with $w-3\le v\le w$ over $q$, for each $q$ that occurs in this sum; here $c_0$ is so small that $2\sqrt d\,c_0\le\sqrt L$.

We apply Proposition~\ref{prop:wF-step} to $D'$, with $N=t$, $v_c=w-1$ and $\varepsilon_1=s$. As $m\ge2$ we have $W\le\frac12$. Let us check~\eqref{eq:wF-above}. Let $x\in D'$ with $v_x\ge w-1$. The supremum that defines $W(x)$ is attained at a point $z\preceq x$ at the level $w-1$, since $W$ increases along causal curves below this level. Let $z$ be over $q$; as $z\in Y_R$ has a positive height, $q$ occurs in the sum. If $q$ is defective, $m(z)\ge2/s$ and $W(x)=e^{-1}/m(z)\le\frac s2$. If not, one of the boxes of Section~\ref{sec:wF-first} over $q$ lies in the past of $z$ and at levels in $[w-3,w-1]$. So there is $x'\in C_q$ with $x'\preceq z\preceq x$; then $x'\in D'$ and $\lambda_{x'}\le\lambda_x$. Either $U_q=1/s$, and again $W(x)\le\frac s2$, or $U_q\ge1/\lambda_{x'}\ge1/\lambda_x$, and $W(x)=e^{-1}/m(z)\le\frac12\lambda_x$. This is~\eqref{eq:wF-above}.

Let $D_0=A_s$ under $\PP_{D'}$. If $x\in D_0$, $v_0\le v_x<w-1$ and $W(x)<\lambda_x+3s$, then $V(x)\le4stm=:N_0m$. So, if $\kappa'$ is small, the mean number of $x\in D_0$ with $v_0\le v_x<w-1$ and $V(x)>N_0m(x)$ is at most $Ct^{1-c}R^d\le t'^{1-c'}R^d$.

\emph{What is above.} By Lemma~\ref{lem:gibbs}, as in ``The birth'' in the proof of Proposition~\ref{prop:wA-mono}, we may couple with $D_0\subset A_{t'}$. The elements of $D_0$ with $v\ge w-1$ have $V\ge e^{-1}t\ge t'^{1+\kappa'/2}$. By Lemma~\ref{lem:wD-tail}, applied at the time $t'$, their mean number is at most $o_w(1)t'R^d$. No rate is needed.

Let $K_0=\{v<v_0\}\cup\{v_0\le v\le w-1,\ V\le N_0m\}$. As $V/m$ increases along causal curves above the level $v_0$, $K_0$ is down-closed. We have shown
\begin{equation}\label{eq:wF-start}
\EE\abs{D_0\setminus K_0}\le o_w(1)\,t'R^d .
\end{equation}

\emph{The way down.} Let $t_i=e^{-i}t'$, so that $t_k=h$ for some $k$. Given $(X,D',m,D_i)$ let $D_{i+1}=A_{1/e}$ under $\PP_{D_i}$. Here one has to note that $m$ is determined by $X$, $D'$, $D_0$ and the labels larger than $s$, because of the truncation in~\eqref{eq:wF-U}. Given these, the labels on $D_0$, divided by $s$, are uniform on $\mathcal O(D_0)$. So the $D_i$ may be taken from the same labels, and $D_k$ has the law of $A_{h/t}$ under $\PP_{D'}$. Let $\varepsilon_i=t_i^{-\kappa}$ and
\[
N_{i+1}=(e^{-1}+3\varepsilon_i)N_i,\qquad K_i=\{v<v_0\}\cup\{v_0\le v\le w-1,\ V\le N_im\}.
\]
Then $4t_i\le N_i\le8t_i$, as $h$ is large, and $K_{i+1}\subset K_i$. Let $D_i^\circ=D_i\cap K_i$, a down-set of $D_i$. By Lemma~\ref{lem:compare}\textup{(1)}, $A_{1/e}(D_i^\circ)$ and $A_{1/e}(D_i)$ can be coupled so that the first is contained in the second, and the difference has mean $\frac1e\abs{D_i\setminus D_i^\circ}$. Proposition~\ref{prop:wF-step} applies to $D_i^\circ$, with $N=N_i$, for which $W\le1$, and nothing above the cut $w-1$. (The sizes are bounded as in ``Sizes'' in the proof of Proposition~\ref{prop:wA-mono}.) It shows that the mean number of elements of $A_{1/e}(D_i^\circ)$ that are not in $K_{i+1}$ is at most $Ct_i^{1-c}R^d$. Hence $\mathsf e_i=\EE\abs{D_i\setminus K_i}/(t_iR^d)$ satisfies
\[
\mathsf e_{i+1}\le\mathsf e_i+Ct_i^{-c},\qquad\text{and}\qquad\EE\abs{D_k\setminus K_k}\le(o_w(1)+Ch^{-c})\,hR^d .
\]
\emph{Return to the birth.} As in ``The birth'' in the proof of Proposition~\ref{prop:wA-mono}, $D_k\subset A_h\cap Y_R$ after a coupling, and the difference has mean $h\abs{B_R}-\frac ht\EE\abs{D'}+o(R^d)\le o_w(1)hR^d+o(R^d)$. Let $\Gamma_h=\Gamma(A_h\cap Y_R)$. By Proposition~\ref{prop:wA-step}\textup{(1)}, applied to $\Gamma_h$ and to $\Gamma_h\cap K_k$,
\begin{equation}\label{eq:wF-final}
\EE\mu(\Gamma_h\setminus K_k)\le(o_w(1)+Ch^{-c})hR^d+o(R^d).
\end{equation}

\emph{The barrier at a fixed level.} The mass of $K*\nu$ has mean at most $CC_L^2R^d$. So there is a constant $M$, independent of $h,\rho,w,R$, such that at each level $v$ the mean proportion of $y\in B_{R/2}$ with $u(v,y)>M$ is at most $\frac14$. Let $\Theta=64M$ and $v_1=\log(\Theta h)$. As $w\to\infty$, $\mathsf T_w(v_1)\to\infty$ and $\abs{\nabla\log u(v_1,\cdot)}\le C\bigl((1+\abs{\log r})/\mathsf T\bigr)^{1/2}\to0$. So for large $w$, if $u(v_1,y)\le M$, then $m(v_1,\cdot)\le4M$ on $B(y,\rho)$. There $V/(N_km)\ge\Theta h/(32Mh)>1$ at the level $v_1$, and hence above it. So $K_k$ is contained in $\{V\le\Theta h\}$ over $B(y,\rho)$.

\emph{Conclusion.} Let $F(x)=V(H_h(x))/h$ and $\mathsf q=\EE(F(0)-\Theta)^+<\infty$. By the ergodic theorem, if $\rho$ is large the mean of $(F-\Theta)^+$ over $B(y,\rho)$ is at least $\frac12\mathsf q$ with probability at least $\frac34$, for each $y$. (This $\rho$ depends on the law of $T$ and on $h$, not on $w$ or $R$.) So the mean proportion of $y\in B_{R/2}$ for which this holds and $u(v_1,y)\le M$ is at least $\frac12$. For these $y$
\[
\tfrac12\mathsf qh\abs{B_\rho}\le\int_{B(y,\rho)}(V(H_h(x))-\Theta h)^+\dd x,
\]
and up to $o(R^d)$ after integration over $y$ (``Return to $\Delta_w$'' in the proof of Proposition~\ref{prop:wA-mono}) the right side is at most $\mu\bigl((\Gamma_h\setminus K_k)\cap\{x\in B(y,\rho)\}\bigr)$. Integrate over $y$, use~\eqref{eq:wF-final}, divide by $hR^d\abs{B_\rho}$, let $R\to\infty$ and then $w\to\infty$ along the sequence of Lemma~\ref{lem:wF-select}: $\mathsf q\le Ch^{-c}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unique-W}]
Existence is Theorem~\ref{thm:tori}(2), since (W) is contained in (F) by Lemma~\ref{lem:W-examples}(1). By Lemmas~\ref{lem:components} and~\ref{rem:normalize} it suffices to show that an ergodic homogeneous Gibbs birth $T$ of rate one is the volume-following one. A component of a birth of rate one has rate one, and the property of following the volume is not affected by a change of the unit of time. By Proposition~\ref{prop:wF-F}, $\limsup_{t\to\infty}\EE(F_t(0)-M)^+=0$ for $M\ge\Theta$, which is~\eqref{eq:wD-ui}. So Proposition~\ref{thm:wD-D} applies, and $T$ is volume-following. The rates~\eqref{eq:flat-rate} are those found in the proof of Proposition~\ref{prop:wA-crit}, by which that theorem is proved.
\end{proof}

\subsection{Finite blur: a list for each density of a class}\label{sec:wG-statement}
Let $\blur<\infty$. We construct order-invariant measures of a fixed sprinkling with a prescribed distribution of births in space. For expansions that are nearly linear at late times the existence of a measure is Theorem~\ref{thm:threshold}\textup{(1)}. There $\ell$ is comparable to itself on $[v/2,v]$; here it may have deep and long minima. If $\eta_+<\infty$, existence is contained in Theorem~\ref{thm:threshold}\textup{(2)}, and it also follows from~\cite[Theorem~7.1]{BLfixed} (Section~\ref{sec:horizon}).

\emph{Setting.} Let (W1) and (W2) hold. Space is $\R^d$, and then causal pasts have finite volume, or a flat torus $\mathbb T$ of volume one, and then only $V<\infty$ is needed. On $\R^d$ let $P(x)=(1+\abs x^2)^{-2d}$, on $\mathbb T$ let $P=1$. Let $\mathcal P$ be the set of probability densities $p$ of class $C^4$ with $C_p^{-1}P\le p\le C_pP$ and $\abs{D^ip}\le C_pp$, $1\le i\le4$, for some $C_p$. It is uncountable: take mixtures of the normalized $P$ and one of its translates, or smooth positive densities on the torus. By (W1) and $\blur<\infty$ we have $\ell(v)\to0$ as $v\to\infty$, and by (W2) $\ell\ge c_\delta e^{-\delta v}$ for all $\delta>0$. For $p\in\mathcal P$ let $v_0(p)$ be an integer with $\ell\abs{\nabla p}\le\frac12p$ at the levels $v\ge v_0(p)$, let $R_r=r^{1/(2d)}$, and
\[
\mathsf Y_r^p=Y_{R_r}\cap\bigl(\{v<v_0(p)\}\cup\{v\ge v_0(p),\ V\le rp\}\bigr),\qquad S_r^p=X\cap\mathsf Y_r^p ;
\]
on the torus $Y_{R_r}$ is omitted.
\begin{proposition}\label{thm:density}
In this setting let $\blur<\infty$. Almost surely the following holds for every $p\in\mathcal P$. As $r\to\infty$, the laws $\nu^{S^p_r}$ converge in total variation on the first $k$ births, for every $k$, to an order-invariant measure $m_p$ of $X$, and
\begin{equation}\label{eq:profile}
\EE_{m_p}\abs{\Xi_n\triangle S^p_n}=o(n)\qquad(n\to\infty).
\end{equation}
Each $m_p$ is faithful and extremal, and $m_p\ne m_{p'}$ if $p\ne p'$.
\end{proposition}
Theorem~\ref{thm:list-W} follows, since $\mathcal P$ is not empty.

\emph{Idea.} Give the events of $S^p_{e^w}$ uniform random birth times in $[0,e^w]$, compatible with the order. For every $\epsilon>0$ the births before the time $e^v$ lie below $(1+\epsilon)e^vm_v$, except for $o(e^v)$ of them on average. Here $m_v$ is a barrier constructed from the solution of the heat equation that starts at $p$ and runs for a time slightly longer than $\int_v^w\ell^2$. As $\blur<\infty$, this time is small if $v$ is large, so $m_v$ is close to $p$, uniformly in $w$. A barrier of total volume close to $e^v$ over $e^v$ births must be full. So the births before the time $r$ are those of $S^p_r$, up to $o(r)$, uniformly in $w\ge\log r+1$.

\emph{Three facts.} Let $r$ be large, depending on $p$ and $K$.
\begin{enumerate}
\item[(a)] If $v\ge v_*$ and $V\le KrP(x)$, then $\abs x\le Cr^{1/(4d)}$ and $\eta\le C(1+\log r)$, because $\ell$ is bounded at late times. So the point is in $Y_{R_{r/e^2}}$.
\item[(b)] $\mathsf Y^p_r$ is down-closed, because $V/p$ increases along future causal curves at the levels $v\ge v_0(p)$, and a causal segment between two such levels stays at such levels.
\item[(c)] $\mu(Y_{KR_r}\cap\{v<K\})\le C_K(1+R_r)^d\le C_Kr^{1/2}$, because pasts have finite volume, and $\int\min(rP,K)\dd x\le C_Kr^{1/4}$. So $\mu(\mathsf Y^p_r)=r+O(r^{1/2})$.
\end{enumerate}

\emph{Good sprinklings.} Let $\varepsilon$ and $\delta$ be the parameters of Section~\ref{sec:volume}, and $\delta\gg\delta'\gg\kappa\gg\delta''>0$, each small compared with the preceding one, with $\varepsilon$ and with the number $c_1$ of Lemma~\ref{lem:wA-cell}, and depending on $d$ only. For an integer $j$ let $N=e^j$, and let $\mathsf B_j$ be the cube $\{\abs x_\infty\le N^{\delta/2}\}$, or the torus, at the levels between $(1-2\delta')j$ and $(1+\delta')j$. For large $j$ its diameter is at most $N^\delta$, the density $V/\ell$ is between $N^{1-\delta}$ and $N^{1+\delta}$ there, and the derivatives of $\log V$ and $\log\varrho$ are at most $C/\ell\le N^{\delta''}$, that of $\log V$ of order two at most $N^{2\delta''}$. On the torus the volume estimates, and Lemmas~\ref{lem:wA-stab} to~\ref{lem:layers}, hold with the same proofs; the sides of the small cubes are adjusted so that they divide the side of the torus. Almost surely the following hold for all large $j$:
\begin{enumerate}
\item[(X1)] $X$ is outside the exceptional events of Theorem~\ref{thm:volume} and of Lemma~\ref{lem:wA-cell}, for the box $\mathsf B_j$;
\item[(X2)] for each integer $K$ and $j\ge j(K,X)$ there are at most $C_KN^{1/2}$ points of $X$ in $Y_{KR_N}$ with $v<K$, and at most $N^{1-\delta'/2}$ with $v_*\le v\le(1-\delta')j$ and $V\le KNP(x)$.
\end{enumerate}
For the last claim note that the mean number is at most
\[
\begin{aligned}
\int\min(N^{1-\delta'},KNP)\dd x&\le C_KN^{1-\delta'}N^{\delta'/4}+C_KN\int_{\abs x>N^{\delta'/(4d)}}\abs x^{-4d}\dd x\\
&\le C_KN^{1-3\delta'/4}
\end{aligned}
\]
on $\R^d$, and at most $N^{1-\delta'}$ on the torus. The probabilities are summable. \emph{We fix such an $X$; from now on means are over the labels only.} By (X1), (X2), (a) and (c) there is $c>0$ such that for each $K$ and all large $r$
\begin{equation}\label{eq:profile-count}
\bigl|\abs{X\cap S}-\mu(S)\bigr|\le r^{1-c}
\end{equation}
for every down-closed $S\subset Y_{KR_r}\cap(\{v<K\}\cup\{V\le KrP\})$: above the level $(1-\delta')j$, $j=\lfloor\log r\rfloor$, such a set is in $\mathsf B_j$ and lies between the open and the closed set below a function of slope at most one. In particular $\abs{S^p_r}=r+O(r^{1-c})$.

\emph{The barrier.} Let $p\in\mathcal P$, $\epsilon\in(0,\frac14)$, and $w_+=w+C$, where $C$ is so large that $e^{C-1}\ge4\max p$ and $C\ge1$. Apply Lemma~\ref{lem:wF-ceil}, with $w_+$ in place of $w$, to
\[
\mathcal K_v=G_{\tau(v)}*p,\qquad\tau(v)=\int_v^{w_+}\ell^2\dd v',\qquad\mathsf A=\max(1,C_p^2).
\]
The conditions~\eqref{eq:U-hyp} hold because $\abs{D^i(G_\tau*p)}\le G_\tau*\abs{D^ip}\le C_p\,G_\tau*p$. Since the derivatives of $p$ up to order four are continuous and bounded, $\mathcal K$ has the regularity required in Lemma~\ref{lem:wF-ceil} up to $\tau=0$. As $\ell\to0$, $\bar\Xi$ is small if $v_0$ is large. Since $\partial_\tau(G_\tau*p)=G_\tau*\Delta p$, the function $\mathcal K_v$ is between $e^{-C\tau(v)}p$ and $e^{C\tau(v)}p$. By (W1) and Young's inequality $E\le C\int_{v_0}^\infty(\ell^4+v^{-2})\dd v$. So there is an integer $v_0=v_0(p,\epsilon)\ge v_0(p)$ such that for all $w\ge v_0+1$
\begin{equation}\label{eq:profile-ceil}
(1-\epsilon)p\le m\le(1+\epsilon)p\qquad(v_0\le v\le w_+).
\end{equation}
Conditions such as $V\le\varsigma m$ below include $v\le w_+$.

\begin{proposition}[One step]\label{prop:wG-step}
There are $c>0$, and $C$ and $t_*$ that depend on $X,p,\epsilon$ and not on $w$, such that the following holds for $t_*\le t\le e^w$, $t\le\varsigma\le2t$ and $\varepsilon_1=t^{-\kappa}$. Let $D$ be a finite down-set of $X$ contained in $Y_{R_t}\cap(\{v<v_0\}\cup\{v\ge v_0,V\le\varsigma m\})$, and $W=V/((1+\varepsilon_1)\varsigma m)$. Then
\[
\EE_D\,\#\{x\in D:\ v_x\ge v_0,\ W(x)\ge\lambda_x+3\varepsilon_1\}\le Ct^{1-c}.
\]
\end{proposition}
\begin{proof}
Let $j=\lfloor\log t\rfloor$, $N=e^j$, let $b_*$ be the time of the level $(1-\delta')j$, and $J=\{x\in D:\eta_x>b_*\}$, an up-set of $D$. By (X2) at most $N^{1-\delta'/2}$ points of $D\setminus J$ have $v\ge v_0$.

\emph{The region.} Let $g$ be the function of slope at most one with $\Gamma(D)=\{\eta\le g\}$. As $V/m$ increases along causal curves, $W\le(1+\varepsilon_1)^{-1}$ on $\Gamma(D)$ at the levels $v\ge v_0$. Choose $\xi\in(0,t^{-1})$ such that no point of $X$ has $\max(b_*,g)<\eta\le g+\xi$ and $W\le1$ on $R=\{b_*<\eta<g+\xi\}$. Then $J=X\cap R$. Over a point $x$ of the base of $R$ the set $\Gamma(D)$ reaches the time $b_*-\xi$. So $\frac12N^{1-\delta'}\le\varsigma m(x)\le CtP(x)$ at that level, and $\abs x\le CN^{\delta'/(4d)}$ on $\R^d$. The levels of $R$ and of its neighborhoods are between $(1-2\delta')j$ and $\log t+\log(4\max p)\le w_+-1$. So $R$ is a tame region in $\mathsf B_j$. There $V\ge ct^{1-\delta'}$ and $ct^{-\delta''}\le\ell\le C$, hence $\abs{\nabla W}\ge cW/\ell\ge ct^{-\delta'}$, $\abs{\nabla W}_e\le CW/\ell$ and $\abs{D^2W}\le CW/\ell^2$ by Lemma~\ref{lem:wF-ceil}, and $W$ satisfies the conditions of Proposition~\ref{prop:onestep}.

\emph{Equation and flux.} We have $\operatorname{div}(\varrho Y_W)\le-v^{-2}\varrho/W\le-e_1\varrho$ with $e_1=(2\log t)^{-2}$. On the lower face, where $W>\varepsilon_1$, $\varrho\abs{Y_W\cdot\nu}\le2\varrho\ell/W=2V(b_*)/W\le2\varepsilon_1^{-1}N^{1-\delta'}$, and the base has volume at most $CN^{\delta'/4}$. So the flux $\Phi$ in the proposition is at most $Ct^{\kappa+1-3\delta'/4}\le t^{1-\delta'/2}$.

\emph{Conclusion.} By (X1) Proposition~\ref{prop:onestep} holds for our $X$ and this region: outside an event of $\PP_J$-probability $\exp(-N^{1-\varepsilon})$ we have $\int_R(W-\varepsilon_1-\tau_\lambda)^+\dd\mu\le t^{1-2c}$. Then Lemma~\ref{lem:layers} with $f=\tau_\lambda$, $\mathsf a=3\varepsilon_1$ and $\mathsf r=\varepsilon_1$ gives $\#\{x\in J:\lambda_x\le W(x)-3\varepsilon_1\}\le t^{1-c}$. As $W$ does not depend on $\lambda$, and $\PP_D(\lambda_x\le a)\le\PP_J(\lambda_x\le a)$ for $x\in J$ by Lemma~\ref{lem:compare}(4), the mean of this number under $\PP_D$ is not larger than under $\PP_J$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:density}]
\emph{The way down.} Let $r$ be large and $w\ge\log r+1$. Put $t_0=e^w$ and $t_{i+1}=q_it_i$ with $q_i\in[e^{-2},e^{-1}]$ and $t_k=r$. Let $\lambda$ be uniform on $\mathcal O(S^p_{e^w})$, $D_i=\{x:\lambda_x\le t_ie^{-w}\}$, $\varepsilon_i=t_i^{-\kappa}$,
\[
\begin{gathered}
\varsigma_0=\frac{e^w}{1-\epsilon},\qquad\varsigma_{i+1}=(q_i+5\varepsilon_i)\varsigma_i,\\
K_i=Y_{R_{t_i}}\cap\bigl(\{v<v_0\}\cup\{v\ge v_0,\ V\le\varsigma_im\}\bigr).
\end{gathered}
\]
We have $t_i\le\varsigma_i\le(1+2\epsilon)t_i$ if $r$ is large, the sets $K_i$ are down-closed, and $D_0\subset K_0$ by~\eqref{eq:profile-ceil}. Given $D_i$, $D_{i+1}$ has the law of $A_{q_i}$ under $\PP_{D_i}$. By Lemma~\ref{lem:compare}(1) $A_{q_i}(D_i\cap K_i)$ can be coupled so that it is contained in $D_{i+1}$, with a mean difference $q_i\abs{D_i\setminus K_i}$. Let $x\in A_{q_i}(D_i\cap K_i)$ be not in $K_{i+1}$. If $v_x<v_0$, it is one of at most $Ct_i^{1/2}$ points, by (X2). If $v_x\ge v_0$, then $V(x)>\varsigma_{i+1}m(x)$ by (a), so for $W=V/((1+\varepsilon_i)\varsigma_im)$
\[
W(x)\ge\frac{q_i+5\varepsilon_i}{1+\varepsilon_i}\ge q_i+3\varepsilon_i\ge\lambda_x+3\varepsilon_i,
\]
$\lambda$ being here the label in $D_i\cap K_i$, and Proposition~\ref{prop:wG-step} applies. Hence $\EE\abs{D_{i+1}\setminus K_{i+1}}\le q_i\EE\abs{D_i\setminus K_i}+Ct_i^{1-c}$, and $\EE\abs{D_k\setminus K_k}\le Cr^{1-c}$, uniformly in $w$.

\emph{The barrier is full.} Let $A_r=D_k$, the set of births before the time $r$, and
\[
Z=X\cap Y_{R_r}\cap\bigl(\{v<v_0\}\cup\{V\le(1+4\epsilon)rp\}\bigr).
\]
Then $X\cap K_k\subset Z$, $S^p_r\subset Z$ and $\abs Z\le(1+4\epsilon)r+O(r^{1-c})$ by~\eqref{eq:profile-count}, while $\EE\abs{A_r}=re^{-w}\abs{S^p_{e^w}}=r(1+O(r^{-c}))$. As $\EE\abs{Z\setminus A_r}=\abs Z-\EE\abs{A_r}+\EE\abs{A_r\setminus Z}$,
\[
\EE\abs{A_r\triangle S^p_r}\le2\EE\abs{A_r\setminus Z}+\bigl(\abs Z-\EE\abs{A_r}\bigr)+\bigl(\abs Z-\abs{S^p_r}\bigr)\le9\epsilon r
\]
for $r\ge r_0(\epsilon)$ and all $w\ge\log r+1$. Since $\epsilon$ is arbitrary,
\begin{equation}\label{eq:profile-full}
\varpi(r):=\sup_{w\ge\log r+1}\tfrac1r\EE\abs{A_r\triangle S^p_r}\longrightarrow0\qquad(r\to\infty).
\end{equation}

\emph{The limit.} The first $k$ births are those of $A_r$ if $\abs{A_r}\ge k$, and given $A_r$ their order is uniform. Use Lemma~\ref{lem:compare}(3) if $\abs{A_r}\ge\frac12\abs{S^p_r}$, and otherwise the trivial bound $1\le2\abs{A_r\triangle S^p_r}/\abs{S^p_r}$: the laws of the first $k$ births under $\nu^{S^p_{e^w}}$ and $\nu^{S^p_r}$ are at distance at most $Ck\,\varpi(r)$ for $w\ge\log r+1$. So these laws form a Cauchy family in total variation, no mass is lost, and by Lemma~\ref{lem:BL}(1) and the remark after it the limits define an order-invariant measure $m_p$. The number $\abs{A_n}$ is binomial of mean $n(1+O(n^{-c}))$, so $\EE\abs{\Xi_n\triangle S^p_n}\le Cn^{1-c}+n\varpi(n)$ under $\nu^{S^p_{e^w}}$, and then under $m_p$. This is~\eqref{eq:profile}.

\emph{Extremality.} Let $u$ be a word of length $k$. Under $m_p$, $\nu^{\Xi_n}(u\text{ comes first})$ converges almost surely to the conditional probability of $u$ given the tail $\sigma$-algebra. By~\eqref{eq:profile} and Lemma~\ref{lem:compare}(3), used as above, it differs from the number $\nu^{S^p_n}(u\text{ comes first})$ by $o(1)$ in mean. So the conditional probability is constant for every $u$, the tail $\sigma$-algebra is trivial, and $m_p$ is extremal by Lemma~\ref{lem:BL}(3).

\emph{Different densities.} By~\eqref{eq:profile-count}, for $S^p_n$, $S^{p'}_n$ and their intersection, $\abs{S^p_n\triangle S^{p'}_n}=n\int\abs{p-p'}\dd x+o(n)$. By~\eqref{eq:profile} $m_p\ne m_{p'}$ if $p\ne p'$.

\emph{Faithfulness.} Let $x\in X$. The future $J^+(x)$ contains all sufficiently late points over a small ball around $x$. As $p>0$, $\mu(\mathsf Y^p_n\cap J^+(x))\ge c_xn$ for large $n$. As $\mathsf Y^p_n\setminus J^+(x)$ is down-closed, $\abs{S^p_n\cap J^+(x)}\ge\frac12c_xn$ by~\eqref{eq:profile-count}. If $x$ is never born, none of its successors is, and $\abs{\Xi_n\triangle S^p_n}\ge\frac12c_xn$. By~\eqref{eq:profile} this has probability $o(1)$, that is, zero.
\end{proof}

\section{Finite space: the proof of Theorem~\ref{thm:torus-W}}\label{app:torus-W}
We use the notation of Section~\ref{subsec:torus-W} and of Appendix~\ref{app:unique-W}. The idea is given in the former, after the statement.

\subsection{The region of a down-set}\label{sec:wT-region}
\emph{Large $\ell$.} Let $\ell$ be unbounded at late times, $\ell(v_i)\to\infty$, $v_i\to\infty$. By (W1) $\ell\ge e^{-C_0}\ell(v_i)$ on $[v_i-1,v_i]$, so light crosses the torus while $v$ grows by at most $C/\ell(v_i)$ below the level $v_i$; this gives~\eqref{eq:thin-top}, and $\int\ell\dd v=\infty$. Also $\blur=\infty$. By Proposition~\ref{prop:one-torus} there is exactly one order-invariant measure, faithful and extremal. Its proof compares $\nu^D$, $\abs D=n_i$, with $\nu^{S_i}$ uniformly in $D$; as $\nu^D$ is a mixture of such laws if $\abs D\ge n_i$, the last claim of (1) follows as well. From now on $\ell\le\ell_0$ for $v\ge v_0$.

\emph{Constants.} Let $\varepsilon$ and $\delta$ be the parameters of Section~\ref{sec:volume}, and
\[
\delta\gg\delta'\gg\kappa\gg\delta''>0,
\]
each small compared with the preceding one, and depending on $d$ and $C_0$ only. Let $c_*\le\frac14\varepsilon$ be a lower bound for the exponents $c$ in (G3) and in Lemma~\ref{lem:wT-det} below, which depend on $d,C_0,\delta,\delta'$ only; we take $\kappa<\frac1{10}c_*$, so that a bounded number of factors $t^\kappa$ is absorbed by $t^{-c_*}$ each time. The letters $c,C$ are constants that may change and may depend on the expansion. For an integer $j$ let $N=e^j$, and
\[
\mathsf B_j=\mathbb T\times\{(1-2\delta')j\le v\le(1+2\delta')j\},\qquad b_j=\eta\text{ at the level }(1-\delta')j.
\]
For large $j$ all tame regions below are in $\mathsf B_j$. Its diameter is at most $C j\le N^\delta$. The density $\varrho=e^v/\ell$ is between $N^{1-\delta}$ and $N^{1+\delta}$ there, and the derivatives in $\eta$ of $\log\varrho$ and those of order one and two of $\log V$ are at most $C\ell^{-2}\le N^{\delta}$, by (W1) and $\ell\ge c\,e^{-\delta'v}$. The side of the torus is one. So the volume estimates hold in $\mathsf B_j$, and with them Lemmas~\ref{lem:wA-stab} and~\ref{lem:wA-cell}, whose proofs use nothing else; in the second one the sides of the small cubes are adjusted so that they divide the side of the torus, and distances are those of the torus.

\emph{Good sprinklings.} For a finite $A\subset X$ let $\Gamma(A)$ be the union of the causal pasts of its elements.
\begin{lemma}\label{lem:wT-good}
For large $j$ the following hold outside an event for $X$ of probability at most $\exp(-N^{c})$.
\begin{enumerate}
\item[(G1)] For every $n\ge N$, a down-set of $X$ with at most $60n$ elements has $V\le n^{1+\delta''}$ on it.
\item[(G2)] There are at most $2N^{1-\delta'}$ events with $v\le(1-\delta')j$.
\item[(G3)] $\bigl|\abs{X\cap S}-\mu(S)\bigr|\le N^{1-c}$ for every down-closed $S\subset\{v\le(1+2\delta')j\}$.
\item[(G4)] $X$ is outside the exceptional event of Theorem~\ref{thm:volume}, for the box $\mathsf B_j$, and outside that of Lemma~\ref{lem:wA-cell}.
\end{enumerate}
\end{lemma}
\begin{proof}
Property (G2) is a Poisson bound, (G4) is in the proofs of Theorem~\ref{thm:volume} and Lemma~\ref{lem:wA-cell}, and (G3) is Lemma~\ref{lem:wA-cell}\textup{(1)}, for $S\cap\mathsf B_j$, with (G2) and its analogue for the mean. For (G1) let $u\ge j$ be an integer. Divide $\mathbb T$ into cubes of side comparable to $c'\ell(u)$. By (W1), if $c'$ is small, the past of every point with $u\le v\le u+1$ contains the part with $u-1\le v\le u-\frac12$ over one of them. This part has mean at least $c\,e^u\ell(u)^d\ge e^{(1-\delta''/4)u}$. There are at most $e^{u}$ cubes, so outside an event of probability $\exp(-e^{cu})$ all these parts contain at least $\frac12e^{(1-\delta''/4)u}$ events. Sum over $u\ge j$. If $V(z)>n^{1+\delta''}$ for some $z$ in the down-set, then it has at least $c\,n^{(1+\delta'')(1-\delta''/4)}>60n$ elements.
\end{proof}
The probabilities are summable. Let $\mathcal G_{j_1}$ be the event that (G1) to (G4) of Lemma~\ref{lem:wT-good} hold for all $j\ge j_1$. We work with a fixed $X\in\mathcal G_{j_1}$, where $j_1$ is large; expectations are over the labels only.

\emph{The region of a down-set.} Let $D$ be a down-set with at most $60N$ elements and let $g$ be the function of slope at most one with $\Gamma(D)=\{\eta\le g\}$. Put
\[
E=\{x\in D:\eta_x\le b_j\},\quad J=D\setminus E,\quad R=R_D=\{b_j<\eta<g+\xi\},
\]
where $\xi>0$ is so small that no event of $X$ has $g<\eta\le g+\xi$; it is fixed by a rule that depends on $X$, $D$ and the barrier in use only, and may be as small as we please. The function $f$ below is chosen after $\xi$. Then $J=X\cap R$, $\abs E\le2N^{1-\delta'}$, and $R$ is tame with all neighborhoods used below in $\mathsf B_j$, by (G1). Let $\mathcal K$ and $S$ be as in Theorem~\ref{thm:volume}, and $s^*=\sup S[\psi]$ over all admissible $\psi$. Let $\PP_J$ and $\PP_D$ be the laws of uniform labels on $\mathcal O(J)$ and $\mathcal O(D)$.
\begin{lemma}\label{lem:wT-det}
There is $c>0$ such that for $X\in\mathcal G_{j_1}$, $j\ge j_1$ and all $D$ as above there is $f\in\mathcal K$, depending on $X$, $D$ and the barrier in use only, with $S[f]\ge s^*-4N^{1-\varepsilon}$ and
\[
\begin{gathered}
\EE_D\bigl|\{x\in J:\lambda_x\le s\}\triangle\{x\in J:f(x)\le s\}\bigr|\le N^{1-c}\qquad(0\le s\le1),\\
\EE_D\sum_{x\in J}\abs{\lambda_x-f(x)}\le N^{1-c}.
\end{gathered}
\]
\end{lemma}
\begin{proof}
For $\PP_J$ in place of $\PP_D$ the first bound is Lemma~\ref{lem:wA-cell}\textup{(2)}, where $f$ maximizes $S$ over $\mathcal K$. By Lemma~\ref{lem:compare}(4) the change of the law costs at most $\abs E$. Integrate over $s$.
\end{proof}

\subsection{No mass escapes}\label{sec:wT-mass}
In this section and the next $\ell\le\ell_0$ at late levels and $\blur=\infty$; the definitions, Lemma~\ref{lem:wT-count} and the use of Lemma~\ref{lem:compare}\textup{(3)} do not need the second condition. For a finite nonempty down-set $D$, with labels $\lambda$ uniform on $\mathcal O(D)$, let
\[
\begin{aligned}
\mathcal L_s(D)&=\{x\in D:\lambda_x\le s\}&&(0\le s\le1),\\
A_t(D)&=\mathcal L_{t/\abs D}(D)&&(0<t\le\abs D).
\end{aligned}
\]
We put $\mathcal L_s(\varnothing)=\Gamma(\varnothing)=\varnothing$, and write $A_t$ if $D$ is clear. The cardinality of $A_t$ is binomial with mean $t$. Given $A_t$, the labels on it, multiplied by $\abs D/t$, are uniform on $\mathcal O(A_t)$. So for $r\le t$ the set $A_r(D)$ has the law of $\mathcal L_{r/t}(A_t(D))$, where the labels on $A_t(D)$ are new. We write $n_w=\lceil e^w\rceil$.

\begin{lemma}\label{lem:wT-count}
Let $X\in\mathcal G_{j_1}$ and $\abs D\ge r\ge e^{j_1}$. Then
\[
\EE\bigl[\abs{A_r}+\mu(\Gamma(A_r));\ \abs{A_r}>3r\bigr]\le Ce^{-cr},\quad
\EE\,\bigl|\mu(\Gamma(A_r)\cap S)-\abs{A_r\cap S}\bigr|\le Cr^{1-c}
\]
for every down-closed set $S$, with $C,c$ independent of $S$ and $D$. In particular $\EE\abs{\mu(\Gamma(A_r))-r}\le Cr^{1-c}$.
\end{lemma}
\begin{proof}
Let $n=\abs{A_r}$. If $n>3r$, (G1) gives $\mu(\Gamma(A_r))\le n^{1+\delta''}\le n^2$, and $\EE[n^2;n>3r]\le Ce^{-cr}$ because $\EE e^{an}\le\exp(r(e^a-1))$ for $a>0$. Let $n\le3r$ and $N=e^{\lfloor\log r\rfloor}$. Then $n\le60N$, so by (G1) $\Gamma(A_r)$ is in the range of (G3) at the scale $N$. Apply (G3) to $\Gamma(A_r)\cap S$, whose events are those of $A_r\cap S$. The last claim is the case where $S$ is everything, with $\EE\abs{\abs{A_r}-r}\le r^{1/2}$.
\end{proof}

\begin{proposition}\label{prop:wT-mass}
There are $\Theta,C,c>0$ and arbitrarily large $w$, with levels $w'=w'(w)<w$ such that $\int_{v}^{w'}\ell^2\dd v\to\infty$ for each fixed $v$ as $w\to\infty$ along these $w$, with the following property. For $j_1$ large and almost every $X\in\mathcal G_{j_1}$, apart from finitely many $w$ that depend on $X$, every down-set $D$ of $X$ with $n_w$ elements satisfies
\[
\EE\,\#\{x\in A_r(D):V(x)>\Theta r\}\le Cr^{1-c}\qquad(j_1+1\le\log r\le w').
\]
\end{proposition}
\begin{proof}
We follow the proof of Proposition~\ref{prop:wF-F}. The main changes are these: the sprinkling is fixed and $D$ is any down-set with $n_w$ elements, not the beginning of a birth, so that (G1) replaces the bound for what lies high above; there is one region instead of cells; the measure $\nu$ is replaced by its mean over the labels, so that the barrier depends on $X$ and $D$ only; on the way down Proposition~\ref{prop:onestep} is used instead of Proposition~\ref{prop:wF-step}; and the last two paragraphs of the proof of Proposition~\ref{prop:wF-F} (``The barrier at a fixed level'' and ``Conclusion'') are replaced by a uniform bound for the kernel on the torus.

\emph{Choice of $w$.} Let $w$ run through a sequence given by Lemma~\ref{lem:wF-select}, with gaps at least one. Put $t=e^w$. Divide $\mathbb T$ into cubes $q$ of side between $\frac12c_0\ell(w)$ and $c_0\ell(w)$, with $c_0$ small, in particular $c_0\le1/\ell_0$. As in Section~\ref{sec:wF-first} let $B_q$ and $C_q$ be the sets of events over $q$ with $w-6\le v\le w-5$ and $w-3\le v\le w$; all elements of $B_q$ precede all of $C_q$. Divide $q\times[w-3,w]$ into a bounded number of boxes with sides, in $\eta$ and in $x$, between $\frac12c_0^2\ell(w)$ and $c_0^2\ell(w)$. The probability that one of these boxes is empty, or that $\abs{B_q}\le\frac12\EE_X\abs{B_q}$ for some $q$ ($\EE_X$ is the mean over the sprinkling), is at most $\exp(-e^{cw})$. So for almost every $X$ this happens for finitely many $w$ only, which we exclude.

\emph{First arrivals.} Let $D$ have $n_w$ elements and $s=t^{-\kappa}$. For $C_q\cap D=\varnothing$ let $U_q=0$, otherwise $U_q=\min(\frac1s,\max_{y\in C_q\cap D}\frac1{\lambda_y})$; then $B_q\subset D$. Let $\bar U_q=\EE_DU_q$. An element of $B_q$ is comparable to elements of $B_{q'}$ for a bounded number of $q'$ only, so the cubes can be colored with a bounded number of colors such that elements of $B_q$ and $B_{q'}$ are incomparable if $q\ne q'$ have the same color. Lemma~\ref{lem:wF-flux}, for each color, and $\ell(w)^d\le Ct^{-1}\abs{B_q}$ give
\begin{equation}\label{eq:wT-mass}
\sum_q\bar U_q\,\ell(w)^d\le C\,\frac{\abs D}t\le C .
\end{equation}
Let $\nu=C'\sum_q\bar U_q\ell(w)^d\delta_{x_q}$, $x_q$ being the center of $q$, a measure on $\mathbb T$ of mass at most $CC'$.

\emph{The barrier.} Let $K$ be the kernel of Section~\ref{sec:wF-kernel}, for this $w$, and $K*\nu$ its convolution with the periodic lift of $\nu$. The lift has infinite mass, but $P_\tau$ decreases like $\abs x^{-d-2}$, so the sums over the periodic copies, with their derivatives, converge uniformly for $\tau$ in compact subsets of $(0,\infty)$, and Lemma~\ref{lem:wF-kernel}, which bounds $\ell^i\abs{D^iK}$ pointwise by a multiple of $K$, passes to $K*\nu$. Define $u$ and $m$ by~\eqref{eq:wF-ceil}, with $\mathcal K$ and $\mathsf A$ as in~\eqref{eq:wF-choice}. Lemma~\ref{lem:wF-ceil} and its proof hold without change. We need two more facts.
\begin{itemize}
\item[(a)] If $C'$ is large, $m\ge8\bar U_q$ over $q$ and its neighbors at the levels in $[w-3,w]$. This is the lower bound for $K$ in Lemma~\ref{lem:wF-kernel}, with $\mathsf T_0=L\ell(w)^2$, where $L$ is the large constant of Lemma~\ref{lem:wF-select}, not the side of the torus.
\item[(b)] $m\le C(1+\mathsf T_w(v)^{-d/2})$ at the level $v$. Indeed, for $\sigma\ge\mathsf T_0$ the function $G_{\mathsf T-\mathsf T_0}*P_\sigma$ is at most $C P_{\sigma'}$ with $\sigma'=\max(\sigma,\mathsf T-\mathsf T_0)\ge\frac12\mathsf T$, and the periodization of $P_{\sigma'}$ is at most $C(1+\sigma'^{-d/2})$. The weights $\mathsf r_k^2$ have a bounded sum, $E\le C$ and $m\le2u$.
\end{itemize}
Since $\mathsf T_w(v)\ge L\ell(v)^2$ by Lemma~\ref{lem:wF-select}, (b) implies $m\le C(1+\ell(v)^{-d})\le e^{\delta'v}$. Let $w_1$ be the level with $\int_{w_1}^w\ell^2=1$. There is $M_1$, independent of $w$, with $2\le m\le M_1$ at the levels $v_0\le v\le w_1$.

\emph{The first step.} Let $v_c=w-1$, and let $W=V/(tm)$ for $v_0\le v\le v_c$, $W=0$ for $v<v_0$, and for $v_z>v_c$ let $W(z)$ be the supremum of $W$ over the points of the past of $z$ at the level $v_c$. As $\abs p,y\le\frac1{10}$ in Lemma~\ref{lem:wF-ceil}, $W$ increases along future causal curves for $v_0\le v\le v_c$. As $m\ge2$, $W\le\frac12$ everywhere. We claim that
\begin{equation}\label{eq:wT-first}
\EE_D\,\#\{x\in D:\ v_x<v_c,\ W(x)\ge\lambda_x+3s\}\le Ct^{1-c}.
\end{equation}
Let $j=\lfloor w\rfloor$, $N=e^j$, and take $R$, $J$, $f$ from Section~\ref{sec:wT-region}. On $\{\eta\le b_j\}$ we have $W\le t^{-\delta'/2}<s$, so elements of $E$ do not occur in~\eqref{eq:wT-first}.

\emph{Above the cut.} Let $x\in J$ with $v_x\ge v_c$ and $W(x)>\frac12s$, and suppose that $\PP_D(\lambda_x\le f(x)+\frac s8)\ge\frac12$. We show that
\begin{equation}\label{eq:wT-above}
f(x)\ge2W(x)-\tfrac18s .
\end{equation}
Let $z\preceq x$ be at the level $v_c$ with $W(x)=W(z)=e^{-1}/m(z)$, over $q$. One of the boxes over $q$ lies in the past of $z$, so there is $x'\in C_q$ with $x'\preceq x$. Then $x'\in D$ and $\lambda_{x'}\le\lambda_x$, so $U_q\ge\min(\frac1s,\frac1{\lambda_x})$ and $\bar U_q\ge\frac12\min(\frac1s,\frac1{f(x)+s/8})$. By (a) $W(x)\le\frac1{4e}\max(s,f(x)+\frac s8)$. As $W(x)>\frac12s$, the maximum is $f(x)+\frac s8$, and~\eqref{eq:wT-above} follows. By Lemma~\ref{lem:wT-det} and Chebyshev's inequality,~\eqref{eq:wT-above} holds for all $x\in J$ with $v_x\ge v_c$ and $W(x)>\frac12s$, except for at most $Cs^{-1}N^{1-c}$ of them.

Let $Z=\{z\in R:v_z\ge v_c,\ f(z)\le W(z)-\frac34s\}$. If $x\in X\cap R$, $v_x\ge v_c$ and $f(x)\le W(x)-\frac58s$, then $W(x)>\frac12s$ and~\eqref{eq:wT-above} fails, so $x$ is one of the exceptions. By Lemma~\ref{lem:layers} $\mu(Z)\le Cs^{-2}N^{1-c}$.

\emph{Below the cut.} Suppose that $R^-=R\cap\{v<v_c\}$ is not empty. Let $\eta_c$ be the time of the level $v_c$, $\tau=N^{-5\varepsilon}$,
\[
U=(1-\tau)W\quad(v\le v_c),\qquad U=(1-\tau)W+\tau\bigl(U_0-U_0(\eta_c)\bigr)\quad(v>v_c),
\]
and apply Lemma~\ref{lem:near-max} to $U$, with $\theta=f$, $\varepsilon_1=s$ and $R^\circ=R^-$. Only the places where $U>s$ matter. There $W\ge\frac12s$. Below $v_c$ the first and second derivatives of $\log W$ are at most $N^{\delta}$ and $\abs{\nabla W}\ge cW\ge cs$. Above $v_c$, $W(\eta,x)=\sup\{W(\eta_c,x'):\abs{x'-x}\le\eta-\eta_c\}$ is Lipschitz with constant $N^{\delta}$, $\nabla W$ is almost everywhere future causal or zero, and $\abs{\nabla U}\ge\tau\abs{\nabla U_0}\ge N^{-6\varepsilon}$. Also $U\le1$. This is condition~(1). By Lemma~\ref{lem:wF-ceil}, $\operatorname{div}(\varrho Y_W)\le-\varrho/(v^2W)\le-w^{-2}\varrho$, which gives~(2). On the lower face $\eta=b_j$, $W<s$, so $\Phi=0$. Above $v_c$, $U-s>f$ implies $z\in Z$. Therefore
\[
\int_{R^-}(W-s-f)^+\dd\mu\le Cw^2\bigl(N^{1-\varepsilon}+\log N\,\mu(Z)\bigr)+\tau\mu(R)\le Cs^{-3}N^{1-c}.
\]
If $x\in J$, $v_x<v_c$ and $W(x)\ge\lambda_x+3s$, then $\abs{\lambda_x-f(x)}\ge\frac12s$ or $W(x)-f(x)\ge\frac52s$. The mean number of the first is at most $Cs^{-1}N^{1-c}$. The number of the second is bounded by Lemma~\ref{lem:layers}, with $\mathsf a=\frac52s$ and $\mathsf r=s$. As $s=t^{-\kappa}$ and $10\kappa<c_*$, this proves~\eqref{eq:wT-first}, with a constant $c>\kappa$ on the right.

\emph{The way down.} Let $t_i=e^{-i}st$, $D_i=A_{t_i}(D)$, $\varepsilon_i=t_i^{-\kappa}$, $\varsigma_0=4st$, $\varsigma_{i+1}=(e^{-1}+5\varepsilon_i)\varsigma_i$ and
\[
K_i=\{v<v_0\}\cup\{v_0\le v\le v_c,\ V\le\varsigma_im\}.
\]
As long as $\log t_i\ge j_1$, with $j_1$ large, $4t_i\le\varsigma_i\le8t_i$. The sets $K_i$ are down-closed. Let $\mathsf e_i=t_i^{-1}\EE\abs{D_i\setminus K_i}$. We have $\lambda_x\le t_0/\abs D\le s$ on $D_0$. If $\abs{D_0}\le20t_0$, then $V\le t_0^{1+\delta''}<e^{v_c}$ on $D_0$ by (G1), as $\delta''$ is small compared with $\kappa$. So an element of $D_0\setminus K_0$ is counted in~\eqref{eq:wT-first}, and $\mathsf e_0\le Ct_0^{-c}$; the event $\abs{D_0}>20t_0$ contributes at most $e^{-ct_0}$.

Given $D_i$ let $D_i^\circ=D_i\cap K_i$, a down-set. By Lemma~\ref{lem:compare}\textup{(1)}, $\mathcal L_{1/e}(D_i^\circ)$ can be coupled with $D_{i+1}$ so that it is contained in it and the difference has mean $e^{-1}\abs{D_i\setminus K_i}$. Let $\abs{D_i}\le20t_i$; the other case contributes at most $e^{-ct_i}$. Apply Proposition~\ref{prop:onestep}, to the region $R$ of $D_i^\circ$, with $j=\lfloor\log t_i\rfloor$, $W=V/((1+\varepsilon_i)\varsigma_im)$ and $\varepsilon_1=\varepsilon_i$. Its hypotheses hold: $W\le1$ on $R$ if $\xi$ is small; $R$ and its neighborhoods are at levels between $v_0$ and $v_c$ by (G1); the bounds on $W$ and its derivatives follow from Lemma~\ref{lem:wF-ceil}, and $2\le m\le e^{\delta'v}$; $\operatorname{div}(\varrho Y_W)\le-v^{-2}\varrho/W$; and $W\le t_i^{-\delta'/2}\le\varepsilon_i$ on the lower face. By (G4) the conclusion holds for our fixed $X$, for all $D$ and hence for all barriers, with $\Phi=0$. So, by Lemma~\ref{lem:layers} with $f=\tau_\lambda$, the number of $x\in J$ with $W(x)\ge\lambda_x+3\varepsilon_i$ is at most $CN^{1-c}$, except with $\PP_J$-probability $\exp(-N^{1-\varepsilon})$. By Lemma~\ref{lem:compare}(4) its mean under $\PP_{D_i^\circ}$ is not larger than under $\PP_J$. Elements of $E$ do not count, since $W\le\varepsilon_i$ there. If $x\in\mathcal L_{1/e}(D_i^\circ)$ is not in $K_{i+1}$, then $V(x)>\varsigma_{i+1}m(x)$, so $W(x)\ge(e^{-1}+5\varepsilon_i)/(1+\varepsilon_i)\ge e^{-1}+3\varepsilon_i\ge\lambda_x+3\varepsilon_i$. Hence $\mathsf e_{i+1}\le\mathsf e_i+Ct_i^{-c}$, and $\mathsf e_i\le Ct_i^{-c}$ for all $i$ with $\log t_i\ge j_1$.

\emph{Conclusion.} Let $w'=\min(w_1,\log t_0)-\log(8eM_1)-1$. As $w\to\infty$ we have $\int_v^{w'}\ell^2\to\infty$ for each $v$, because $\blur=\infty$, $\ell\le\ell_0$ and $\log t_0=(1-\kappa)w$. Let $\log r\le w'$ and choose $i$ with $r\le t_i<er$. Let $z\in K_i$ with $v_z\ge v_0$. If $v_z>w_1$, the past of $z$ contains a point at the level $w_1$, which is in $K_i$ since $V/m$ increases along causal curves; so $e^{w_1}\le8t_iM_1<8erM_1$, which is false. So $v_z\le w_1$ and $V(z)\le8t_iM_1\le\Theta r$ with $\Theta=8eM_1$. As $A_r\subset A_{t_i}$, the claim follows.
\end{proof}

\subsection{Infinite blur: a common time that follows the volume, and exactly one list}\label{sec:wT-one}
Let $\chi$, $M$, $\omega$, $\varphi$, $\Lambda$ be as in Section~\ref{sec:wD-cell}. So $\chi\ge0$ is smooth with support in $(e^{-2},e^{-1})$, $\int\chi=1$, $\varphi$ is $1$-Lipschitz, $0\le f-\varphi(f)\le\frac1M+(f-M)^+$ and $0\le\Lambda(f)\le C_Mf$. For a finite down-set $D$ let $H_r$ be the function that bounds $\Gamma(A_r(D))$ and $F_r=V(H_r)/r$, so that $\int_{\mathbb T} F_r\dd x=\mu(\Gamma(A_r))/r$.
\begin{lemma}\label{lem:wT-diss}
Let $X\in\mathcal G_{j_1}$, $\abs D\ge t\ge e^{j_1+1}$, $j_1$ large depending on $M$, and
\[
\gamma_D(t)=\int_0^1s(s\chi)''\,\EE\int_{\mathbb T}\Lambda(F_{st})\dd x\dd s+t^{-c}.
\]
Then $\gamma_D(t)\ge0$, and for all $z\in\mathbb T$
\[
\int\chi(s)\,\EE\int_{\mathbb T}\abs{\varphi(F_{st}(x+z))-\varphi(F_{st}(x))}\dd x\dd s\le C_M\Bigl(\frac{\gamma_D(t)^{1/2}}{\ell(\log t)}+t^{-c}\Bigr).
\]
\end{lemma}
\begin{proof}
We condition on $A=A_t(D)$. Given $A$, let $\Gamma_s$ be the region generated by $\mathcal L_s(A)$, $V_s(x)$ the value of $V$ on its upper boundary over $x$, and $F^A_s=V_s/(ts)$, with the denominator $ts$ whatever $\abs A$ is. For the mean over $A$ this has the law of $F_{st}$. Let
\[
\gamma_{A|t}=\int_0^1s(s\chi)''\,\EE_A\int_{\mathbb T}\Lambda(F^A_s)\dd x\dd s+t^{-c'},
\]
with $c'$ larger than the $c$ of the lemma. Suppose first that $\abs A\le3t$. Let $j=\lfloor\log t\rfloor$ and take $R$, $E$, $J$ from Section~\ref{sec:wT-region}, for $A$. Lemma~\ref{lem:wD-diss} applies to the function $f$ of Lemma~\ref{lem:wT-det}, with $Q=\mathbb T$, $\beta=b_j$ and $\gamma=\max(b_j,g+\xi)$: its proof works on each vertical line and integrates over $x$ at the end, with no boundary term in $x$. Let $h_s$ and $f_s=V(h_s)/(ts)$ be as there; they do not depend on the labels. We claim that for $s\in(e^{-2},e^{-1})$
\begin{equation}\label{eq:wT-replace}
\EE_A\int_{\mathbb T}\abs{F^A_s-f_s}\dd x\le Ct^{-c}.
\end{equation}
The set $\{\eta\le b_j\}\cup\{z\in R:f(z)\le s\}$ is down-closed, and by Lemma~\ref{lem:wT-det} and (G2) its events differ from $\mathcal L_s(A)$ in mean by at most $CN^{1-c}$ elements. By (G3), applied to this set, to $\Gamma_s$ and to their intersection, its symmetric difference with $\Gamma_s$ has mean measure at most $CN^{1-c}$. As $V(b_j)\le N^{1-\delta'}$, this proves~\eqref{eq:wT-replace}.

As $\Lambda$ is Lipschitz, Lemma~\ref{lem:wD-diss}, and~\eqref{eq:wT-replace} give $\gamma_{A|t}\ge0$ if $c'$ is small, and
\[
\int_{\mathbb T}\int\chi\,\omega(f_s)f_s\abs{\nabla h_s}\dd s\dd x\le C_M\gamma_{A|t}^{1/2},
\]
because $\int f_s\dd x\le C$. Since $\nabla\varphi(f_s)=\omega(f_s)f_s\nabla h_s/\ell(\log V(h_s))$, and $\ell\ge c_M\ell(\log t)$ where $\omega(f_s)\ne0$, integration along a shortest segment from $x$ to $x+z$ gives the claim for $f_s$, and~\eqref{eq:wT-replace} gives it for $F^A_s$. Average over $A$, with the Cauchy--Schwarz inequality for $\gamma^{1/2}$. If $\abs A=n>3t$, then by (G1) $\int F^A_s\dd x\le Cn^{1+\delta''}$, and as in Lemma~\ref{lem:wT-count} this event contributes at most $C_Me^{-c''t}$. This is absorbed by the difference between $t^{-c}$ and $t^{-c'}$, since $c<c'$.
\end{proof}

\emph{Total dissipation.} Let $w$, $w'$ and $\Theta$ be as in Proposition~\ref{prop:wT-mass}, $\abs D=n_w$, $M\ge\Theta$, and $\mathsf L(\sigma)=\EE\int_{\mathbb T}\Lambda(F_{e^\sigma})\dd x$. By Lemma~\ref{lem:wT-count} $\EE\int F_r\dd x\le2$ for $j_1\le\log r\le\log\abs D$, if $j_1$ is large, so $0\le\mathsf L\le C_M$ for $j_1\le\sigma\le\log\abs D$. Only such times occur below. Let $v_1\ge j_1+3$. As in~\eqref{eq:kernel-zero} and the lines after it, with $\mathsf L(\rho+\sigma)$ in place of $\mathsf L(e^{\rho+\sigma})$, integration over $\rho\in[v_1,w']$ gives
\begin{equation}\label{eq:wT-total}
\int_{v_1}^{w'}\gamma_D(e^\rho)\dd\rho\le C_M .
\end{equation}

\emph{A common time.} Let $D,D'$ be two down-sets with $n_w$ elements, and $\mathsf I=\int_{v_1}^{w'}\ell^2\dd v$. By~\eqref{eq:wT-total} there is $\rho\in[v_1,w']$ with $\gamma_D(e^\rho)+\gamma_{D'}(e^\rho)\le C_M\mathsf I^{-1}\ell(\rho)^2$. Let $t=e^\rho$. By Lemma~\ref{lem:wT-diss}, for $\mathsf I\ge1$ and all $z$,
\[
\int\chi(s)\,\EE\int_{\mathbb T}\abs{\varphi(F_{st}(x+z))-\varphi(F_{st}(x))}\dd x\dd s\le C_M(\mathsf I^{-1/2}+t^{-c})
\]
for $D$ and for $D'$; recall that $\ell\le\ell_0$. By Proposition~\ref{prop:wT-mass} and Lemma~\ref{lem:wT-count}, applied to the whole space and to $\{V\le\Theta r\}$, for $r=st$,
\[
\EE\int_{\mathbb T}(F_r-M)^+\dd x\le\tfrac1r\EE\mu\bigl(\Gamma(A_r)\cap\{V>\Theta r\}\bigr)\le Cr^{-c}.
\]
Finally $\EE\abs{\int_{\mathbb T} F_r\dd x-1}\le Cr^{-c}$ by Lemma~\ref{lem:wT-count}. Average over $z\in\mathbb T$. As $0\le F-\varphi(F)\le\frac1M+(F-M)^+$,
\[
\int\chi(s)\,\EE\int_{\mathbb T}\abs{F_{st}-1}\dd x\dd s\le\epsilon:=\tfrac2M+C_M\bigl(\mathsf I^{-1/2}+e^{-cv_1}\bigr)
\]
for both sets. So there is one $r\in(e^{-2}t,e^{-1}t)$ with $\EE\int\abs{F_r-1}\dd x\le2\epsilon$ for both. Let $S_r=\{x\in X:V(x)\le r\}$. As $r\int\abs{F_r-1}\dd x=\mu(\Gamma(A_r)\triangle\{V\le r\})$, Lemma~\ref{lem:wT-count} and (G3) give
\[
\EE\abs{A_r(D)\triangle S_r}\le(2\epsilon+Cr^{-c})\,r,\qquad\EE\abs{A_r(D')\triangle S_r}\le(2\epsilon+Cr^{-c})\,r .
\]
Given $A_r(D)$, its order is uniform, and the first $k$ elements of $D$ are those of $A_r(D)$ if $\abs{A_r(D)}\ge k$. By Lemma~\ref{lem:compare}\textup{(3)}, $d_k(\nu^D,\nu^{S_r})\le Ck(\epsilon+e^{-cv_1})$ if $e^{v_1}$ is large compared with $k$, and the same for $D'$; where $\abs{A_r(D)}<\frac12\abs{S_r}$ we use the trivial bound one, which is at most $2\abs{A_r(D)\triangle S_r}/\abs{S_r}$. So
\begin{equation}\label{eq:wT-cauchy}
d_k(\nu^D,\nu^{D'})\le Ck\bigl(\tfrac1M+C_M\mathsf I^{-1/2}+C_Me^{-cv_1}\bigr).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:torus-W}(1)]
Almost surely $X\in\mathcal G_{j_1}$ for some $j_1$, and this remains true if $j_1$ is increased. In~\eqref{eq:wT-cauchy} choose $M\ge\Theta$ large, then $j_1$ large depending on $M$ with $X\in\mathcal G_{j_1}$, then $v_1\ge j_1+3$, then $w$ in the sequence of Proposition~\ref{prop:wT-mass}: the right side is as small as we please, for all $D,D'$ with $n_w$ elements. If $D$ has at least $n_w$ elements, $\nu^D$ is the mean of the laws $\nu^{D_*}$, where $D_*$ is the set of the first $n_w$ elements. So~\eqref{eq:wT-cauchy} holds for all $D,D'$ with at least $n_w$ elements. This is the last claim of (1). Under an order-invariant measure the law of the first $k$ births is the mean over $D=\Xi_n$ of the laws under $\nu^D$, for every $n\ge k$. So any two order-invariant measures agree. By Corollary~\ref{cor:finite} there is a faithful one. It is extremal, since every order-invariant measure is a mixture of extremal ones.
\end{proof}

\subsection{Finite blur: uncountably many lists}
\begin{proof}[Proof of Theorem~\ref{thm:torus-W}(2)]
This is Proposition~\ref{thm:density} for the torus: the measures $m_p$, $p\in\mathcal P$, are extremal and pairwise different, and $\mathcal P$ is uncountable. They are also faithful.
\end{proof}

\section{Tilted births: the construction}\label{app:tilted}
We prove Theorem~\ref{thm:tilted}, Proposition~\ref{cor:tilted-many} and Corollary~\ref{cor:asfirst}. The idea is given in Section~\ref{sec:tilted}, after the statements. As in Section~\ref{sec:tilted} the expansion belongs to the class \textup{(R)}, $v=\log V$ is the coordinate, and $v_z$, $x_z$ are the level and the position of an event $z$. The construction works for a class of functions that contains $\Phi_\xi$, and this generality costs nothing.

\subsection{Exact solutions and other profiles}
For a function $S(v,x)$ put $q_0=\partial_vS$, $q=-\ell\nabla S$ and, where $q_0>\abs q$,
\begin{equation}\label{eq:bracket}
\gamma=\frac{q_0}{q_0^2-\abs q^2},\qquad\vec\gamma=\frac{q}{q_0^2-\abs q^2},\qquad\mathcal B[S]=\gamma+\partial_v\gamma+\ell\nabla\cdot\vec\gamma-1 .
\end{equation}

\begin{lemma}\label{lem:bracket}
Let $S$ be locally of class $C^{1,1}$ with $q_0>\abs q$. If $W=e^S$, then $\operatorname{div}(\varrho Y_W)=\varrho\,e^{-S}\,\mathcal B[S]$ almost everywhere, with $Y_W$ as in Proposition~\textup{\ref{prop:onestep}}. Moreover $\mathcal B[\log\Phi_\xi]=0$.
\end{lemma}
\begin{proof}
Since $\partial_\eta=\ell^{-1}\partial_v$, we have $Y_W=e^{-S}\ell(\gamma,\vec\gamma)$, and $\varrho\ell=V=e^v$. Hence
\[
\operatorname{div}(\varrho Y_W)=\ell^{-1}\partial_v(e^{v-S}\gamma)+e^v\nabla\cdot(e^{-S}\vec\gamma)
=\frac{e^{v-S}}\ell\Bigl(\gamma+\partial_v\gamma+\ell\nabla\cdot\vec\gamma-(q_0\gamma-q\cdot\vec\gamma)\Bigr),
\]
and the last bracket is $1$. For $S=\log\Phi_\xi$ we have $q_0=\pi_\xi$ and $q=\ell\xi$, which depend on $v$ only, and $\pi_\xi^2-\pi_\xi=\abs\xi^2\ell^2$. So $\gamma=1$ and $\nabla\cdot\vec\gamma=0$.
\end{proof}

\begin{definition}\label{def:profile}
A \emph{profile} is a function $\Phi=e^{S}$ on $[v_1,\infty)\times\R^d$, with $S$ of class $C^{1,1}$ locally, for which there are $A\ge1$, a function $\epsilon_1(v)\to0$, and a function $\epsilon_2\ge0$ with $\int^\infty\epsilon_2\dd v<\infty$ and $\epsilon_2(u)\le A\epsilon_2(v)$ for $\frac v2\le u\le2v$, such that for all $x$ and almost all $v\ge v_1$, with $Q=(q_0,q)$,
\begin{enumerate}
\item[(P1)] $q_0\le A$, $q_0-\abs q\ge1/A$ and $\abs{\nabla S}\le A$;
\item[(P2)] $\abs{\partial_vQ}+\ell\abs{\nabla Q}\le\epsilon_1(v)$;
\item[(P3)] $\abs{\mathcal B[S]}\le\epsilon_2(v)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:examples}
$\Phi_\xi$ is a profile, with $\epsilon_2=0$.
\end{lemma}
\begin{proof}
Let $y=\ell\abs\xi$, which is bounded. Then $\pi_\xi-y\ge\frac12$, because $\sqrt{1+4y^2}\ge2y$. By the bound on $\dd\log\ell/\dd v$, $\abs{\partial_v\ell}\le C\ell/v$, which gives (P2). As $\ell$ is bounded and locally Lipschitz, $S=\log\Phi_\xi$ is of class $C^{1,1}$ locally and $q_0=\pi_\xi$ is bounded; moreover $\abs{\nabla S}=\abs\xi$. This gives (P1), and Lemma~\ref{lem:bracket} gives (P3).
\end{proof}

Part~(1) of Theorem~\ref{thm:tilted} follows from the next statement; parts~(2) and~(3) are proved at the end.

\begin{proposition}\label{thm:realize}
Let the expansion belong to the class \textup{(R)} and $\Phi$ a profile. There is a Gibbs birth $T$ of $X$ and there are numbers $\varepsilon_j\to0$, $c>0$ and $j_0$ such that for $j\ge j_0$, with probability at least $1-\exp(-e^{cj})$,
\begin{equation}\label{eq:asymp}
\abs{\log T_z-\log\Phi(z)}\le\varepsilon_j\quad\text{for all }z\in X\text{ with }v_z\ge j,\ \abs{x_z}\le\bigl(\lfloor v_z\rfloor+1\bigr)^3 .
\end{equation}
\end{proposition}

\begin{proposition}[Other profiles]\label{rem:mixtures}
Let the expansion belong to the class \textup{(R)} with $\int^\infty\ell^4\dd v<\infty$, for example $a=t(\log t)^p$ at late times with $p>\frac14$. For every finite positive measure $\nu\ne0$ on $\R^d$ with compact support,
\[
\Phi=\frac{e^v}m,\qquad m(v,x)=\int e^{\xi\cdot x-\abs\xi^2\blur(0,v)}\,\nu(\dd\xi),
\]
is a profile, on the levels $v\ge v_1$ for some $v_1$, and there is thus a Gibbs birth with~\eqref{eq:asymp}, by Proposition~\ref{thm:realize}. If $\nu$ and $\nu'$ are not proportional, two births with~\eqref{eq:asymp}, for the profiles of $\nu$ and of $\nu'$, are not related by a change of the unit of time, random or not.
\end{proposition}
\begin{proof}
The function $m$ satisfies $-\partial_vm=\ell^2\Delta m$. To verify the definition, let $\langle\cdot\rangle$ be the mean with respect to the probability measure proportional to $e^{\xi\cdot x-\abs\xi^2\blur(0,v)}\nu(\dd\xi)$, and $s=\langle\abs\xi^2\rangle$, $w=\langle\xi\rangle$. As $\ell$ varies slowly and $\ell^4$ is integrable, $\ell\to0$. With $S=v-\log m$ we have $q_0=1+\ell^2s$ and $q=\ell w$. The derivatives $\nabla s$ and $\nabla w$ are covariances, hence bounded, $\partial_vs$ and $\partial_vw$ are $O(\ell^2)$, and $\nabla\cdot w=s-\abs w^2$. All bounds are uniform in $x$, because the support of $\nu$ is compact. This gives (P1) and, as $\abs{\partial_v\ell}\le C\ell/v$, (P2) for large $v$. Expanding~\eqref{eq:bracket} we find
\[
\begin{gathered}
\gamma=1-\ell^2s+\ell^2\abs w^2+O(\ell^4),\qquad\ell\nabla\cdot\vec\gamma=\ell^2(s-\abs w^2)+O(\ell^4),\\
\partial_v\gamma=O(\ell^2/v+\ell^4).
\end{gathered}
\]
The terms of order $\ell^2$ cancel, and $\abs{\mathcal B[S]}\le C(\ell^4+\ell^2/v)$. The right side varies slowly in the sense of the definition, and it is integrable, by the Cauchy--Schwarz inequality for the second term. This is (P3). This proves the first claim. For the second let $m$ and $m'$ be the two functions. If the births were related by a change of the unit of time, the quotient of $m$ and $m'$ would tend to a constant uniformly on $\{\abs x\le v^3\}$ as $v\to\infty$. Here we pass from the events to all points of space as follows: the gradients of $\log m$ and $\log m'$ in $x$ are bounded by the radius $R$ of a ball that contains the supports, and by a union bound every point of $\{\abs x\le v^3\}$ is, for large $v$, close to the position of an event of level between $v$ and $v+1$; the change of level costs nothing, since $\abs{\partial_v\log m}=\ell^2s\le R^2\ell^2\to0$, and the same holds for $m'$. The heat equation, solved from level $v$ down to a fixed level, would then show that the two functions are proportional. The values at $\abs x>v^3$ contribute a negligible amount, because $m\le Ce^{R\abs x}$, whereas the heat kernel has a variance of order at most $v$. Finally, $m$ determines $\nu$.
\end{proof}
If $\blur=\infty$, every nonnegative solution $m$ of $-\partial_vm=\ell^2\Delta m$ on the levels $v\ge0$ is of the form in the proposition, with a measure $\nu\ge0$ whose support need not be compact, but for which the integral converges for all $x$ at $v=0$: this is the representation of the ancient solutions of the heat equation, due to Widder~\cite[Theorem~8.1]{Widder} for $d=1$, and proved for all $d$ in~\cite[Theorem~1.1]{LinZhang}. If $\blur<\infty$ there are others, for example the Gaussian density $G_{\blur(v,\infty)}$. A point mass at $\xi$ gives $\Phi_\xi$, up to a factor that converges as $v\to\infty$.

Two properties of profiles are used repeatedly. By (P1), $\Phi$ is increasing along the causal order, and more precisely
\begin{equation}\label{eq:growth}
\log\Phi(z')-\log\Phi(z)\ge\frac1A(v_{z'}-v_z)\qquad(z\preceq z',\ v_z\ge v_1),
\end{equation}
since along a causal curve $\dd S\ge(q_0-\abs q)\dd v$. And $\gamma=1+O(\epsilon_1+\epsilon_2)$ by (P2) and (P3), so that
\begin{equation}\label{eq:F}
F(Q):=q_0^2-q_0-\abs q^2\quad\text{is }O(\epsilon_1+\epsilon_2)\text{ at }Q=(q_0,q),\qquad q_0\ge1-O(\epsilon_1+\epsilon_2).
\end{equation}
The function $\epsilon_2$ tends to zero because it is integrable and varies slowly.

\subsection{Walls that shut out distant space}
We modify a profile so that it becomes a strict super- or subsolution that is not influenced by what happens far away in space. Fix a place $i\in\R^d$ and an integer $m$, large. Put
\[
\ell_*=\ell(m),\qquad E=C_E\Bigl(\sup_{[m/2,2m]}\epsilon_2+m^{-2}\Bigr),\qquad\langle x\rangle=\bigl(\ell_*^2\omega^{-2}+\abs{x-i}^2\bigr)^{1/2},
\]
\begin{equation}\label{eq:wallL}
L(v,x)=\frac{\vartheta}{\ell_*}\bigl(\langle x\rangle-r\bigr)+\sigma(m-v),\qquad h=\frac1\omega\log\bigl(1+e^{\omega L}\bigr)+E\,(m-v),
\end{equation}
with positive constants $\vartheta,\sigma,\omega$, and $r\ge1$ of order at most $\log m$. Let $\delta'>0$ be a small constant, so small that $\ell$ varies by a factor at most $2$ on $[(1-2\delta')m,(1+2\delta')m]$ for $m$ large. The constant $C_E$ is the larger of the two that the two parts of the next lemma require. The sum of the $E=E_m$ over $m$ is finite, and $E_m\to0$.

\begin{lemma}\label{lem:walls}
\textup{(1)} Let $\vartheta\ge1$ and $\sigma\ge16A\vartheta$. If $\omega$ is small, $C_E$ large and then $m$ large, $S^-=S-h$ satisfies $\mathcal B[S^-]\le-m^{-2}$ on the levels in $[(1-\delta')m,m+1]$, for every $r$.

\textup{(2)} There is $\vartheta_0(A)>0$ such that, for $\vartheta\le\vartheta_0$ and $\sigma=16A\vartheta$, if $\omega$ is small, $C_E$ large and then $m$ large, $S^+=S+h$ satisfies $\mathcal B[S^+]\ge m^{-2}$ on the same levels, for every $r$.

In both cases $q_0-\abs q$ is bounded below by a positive constant and $q_0$ is bounded, for $S^\pm$.
\end{lemma}
\begin{proof}
Let $g=e^{\omega L}/(1+e^{\omega L})\in(0,1)$, $e=\nabla\langle x\rangle$, a vector of length at most one, and $\vartheta'=\vartheta\ell/\ell_*\in[\frac12\vartheta,2\vartheta]$. Since $\partial_vh=-\sigma g-E$ and $\ell\nabla h=\vartheta'ge$, the vector $Q=(q_0,q)$ becomes
\[
Q^-=Q+(E+\sigma g,\ \vartheta'ge),\qquad Q^+=Q-(E+\sigma g,\ \vartheta'ge)
\]
for $S^-$ and $S^+$. Write $Q^\pm=Q+\delta$. In case (1), $\delta$ is a future causal vector, so $q_0-\abs q$ does not decrease. In case (2), $\abs\delta$ is small if $\vartheta_0$ is small and $m$ large. So in both cases $Q^\pm$ remains in a fixed compact subset of the open cone $\{q_0>\abs q\}$, on which $\gamma,\vec\gamma$ are smooth functions of $Q$.

\emph{Derivatives of $\delta$.} We have $\partial g=\omega g(1-g)\,\partial L$, $\ell\abs{\nabla e}\le2\omega$ and $\abs{\partial_v\vartheta'}\le C\vartheta/v$. Hence $\abs{\partial_v\delta}+\ell\abs{\nabla\delta}\le C(\omega+m^{-1})g$, where $C$ depends on $\vartheta$, $\sigma$. The terms $\partial_v\gamma$ and $\ell\nabla\cdot\vec\gamma$ in $\mathcal B$ therefore change by at most
\[
C(\omega+m^{-1})g+C\abs\delta\,\epsilon_1\le C(\omega+m^{-1}+\epsilon_1)(g+E).
\]

\emph{The main term.} Let $N(Q)=q_0^2-\abs q^2$, so that $\gamma-1=-F/N$. Then
\[
\gamma(Q^\pm)-\gamma(Q)=-\frac{F(Q^\pm)-F(Q)}{N(Q^\pm)}+F(Q)\Bigl(\frac1{N(Q)}-\frac1{N(Q^\pm)}\Bigr),
\]
and the last term is $O((\epsilon_1+\epsilon_2)\abs\delta)$ by~\eqref{eq:F}. In case (1), with $\delta_0=E+\sigma g$,
\[
F(Q^-)-F(Q)=(2q_0-1)\delta_0+\delta_0^2-2\vartheta'g\,q\cdot e-\vartheta'^2g^2\abs e^2\ge\tfrac34\delta_0-4A\vartheta g\ge\tfrac12\delta_0,
\]
because $\sigma\ge2\vartheta\ge\vartheta'$ and $\sigma\ge16A\vartheta$. In case (2)
\[
\begin{aligned}
F(Q^+)-F(Q)&=-(2q_0-1)\delta_0+\delta_0^2+2\vartheta'g\,q\cdot e-\vartheta'^2g^2\abs e^2\\
&\le-\tfrac34\delta_0+\delta_0^2+4A\vartheta g\le-\tfrac14\delta_0
\end{aligned}
\]
if $\vartheta_0$ is small and $m$ large. As $N(Q^\pm)$ is bounded above, there is $c>0$, independent of $\omega$, with $\mathcal B[S^-]\le\mathcal B[S]-c(E+\sigma g)+C(\omega+m^{-1}+\epsilon_1+\epsilon_2)(g+E)$ and the opposite inequality, with opposite signs, for $S^+$. If $\omega$ is small and $m$ large the last term is at most half of the preceding one. Finally $\abs{\mathcal B[S]}\le\epsilon_2\le E/C_E$, and $E\ge C_Em^{-2}$.
\end{proof}

\subsection{One level down}
In this subsection $\varepsilon_0=1/(1000\bar d^2)$ is the number called $\varepsilon$ in Section~\ref{sec:volume}, and $\mathsf S[\psi]$ is the functional called $S[\psi]$ there; here $S=\log\Phi$ denotes the logarithm of the profile.

Let $J$ be a large integer, and for $n\in\N$ let
\[
Y_n=\{z\in X:v_z<J,\ \abs{x_z}\le n+\eta(J)-\eta_z\},
\]
where $\eta(J)$ is the conformal time of level $J$. This is a finite down-set. Give the events of level at least $J$ the deterministic times $T_z=\Phi(z)$, and let the times in $Y_n$ be uniform on the increasing labelings $T$ of $Y_n$ with
\begin{equation}\label{eq:topdata}
0\le T_z\le c_J(z):=\inf\{\Phi(y):y\in X,\ y\succ z,\ v_y\ge J\}.
\end{equation}
Almost surely $0<c_J(z)<\infty$: the future of $z$ contains events above level $J$, and by~\eqref{eq:growth} $\Phi$ is bounded below there by its positive minimum over the bounded part of level $J$ in this future. Events below level $J$ outside $Y_n$ are ignored. Call the result $T^{J,n}$. For an integer $m\le J$ and a number $\varepsilon\ge0$ let $\mathcal A_m(\varepsilon)$ be the event that $\abs{\log T_z-\log\Phi(z)}\le\varepsilon$ for all $z$ with $v_z\ge m$ and $\abs{x_z}\le(\lfloor v_z\rfloor+1)^3$. Let $n_0(J)=(J+1)^3+C_6J$ with a large constant $C_6$. For $n\ge n_0(J)$ all such $z$ below level $J$ are in $Y_n$, and so are all events of level in $[\frac m2,J)$ at a distance at most $C_6m$ from them, for $m\le J$. Let $\mathcal G^m$ be the $\sigma$-algebra generated by $X$ and the times of events of level at least $m$. By construction $\mathcal A_J(0)$ always occurs.

\begin{proposition}\label{prop:level}
There are $m_0$, $c>0$ and $C$, which depend only on the expansion and the profile, such that for $m_0\le m\le J$, $n\ge n_0(J)$ and $0\le\varepsilon\le1$ there is an event $\mathcal X_m$ for $X$ with $\PP(\mathcal X_m^c)\le\exp(-e^{cm})$ and, on $\mathcal A_m(\varepsilon)\cap\mathcal X_m$,
\[
\PP\bigl(\mathcal A_{m-1}(\varepsilon+CE_m)\mid\mathcal G^m\bigr)\ge1-\exp(-e^{cm}).
\]
The event $\mathcal X_m$ does not depend on $\varepsilon$, $J$ or $n$.
\end{proposition}
\emph{Idea.} In one more layer the times are trapped between a lower and an upper comparison profile. The errors $E_m$ must be summable over the layers.
\begin{proof}
Put $N=e^m$. The ball $\{\abs x\le m^3\}$ is covered by $Cm^{3d}$ unit balls with centers $i$. It suffices to treat the events $z$ over one of these balls with $m-1\le v_z<m$, with exceptional probabilities at most $\exp(-N^{c})$. The parameter $\delta$ of Theorem~\ref{thm:volume} is a small constant, and $\delta'$ is small compared with it. Constants $C$ below do not depend on $\delta'$. By the bound on $\dd\log\ell/\dd v$, $\ell\ge v^{-C}$, and $\ell\le\ell_0$ for the constant $\ell_0$ of Definition~\ref{def:regular}. If there is a horizon, then $\eta_+-\eta(m)\ge\int_m^{m+1}\ell\dd v\ge m^{-C}$, so the small neighborhoods of the regions $R$ below stay in the domain.

\medskip
\emph{Lower bound for the times.} Use Lemma~\ref{lem:walls}(1) with $\vartheta=2A(\ell_0+2)$, $\sigma=16A\vartheta$, a suitable $\omega$, and
\begin{equation}\label{eq:r}
r=1+\frac{\ell_*}\omega+\frac{\ell_*}\vartheta\Bigl(\sigma+\frac{5\log m}\omega\Bigr).
\end{equation}
For $\abs{x-i}\le1$ and $v\ge m-1$ we have $\langle x\rangle\le1+\ell_*/\omega$, hence $e^{\omega L}\le m^{-5}$ and $h\le CE$. Let $\eta_m=\eta(m)$ and $\eta_b=\eta(m-C_0\log m)$, with a constant $C_0$, and
\[
b(x)=\eta_b+\tfrac12(\abs{x-i}-r)^+,\qquad H=\{\eta>b(x)\},\qquad R=\{b(x)<\eta<\eta_m\}.
\]
The set $H$ is an up-set, and $R$ has diameter $O(\log m)$.

\emph{Comparison.} Let $z\in X\cap R$. An element $y\succ z$ of $X$ outside $R$ is in $H$, hence $v_y\ge m$. Moreover $\abs{x_y}\le m^3+C\log m+2\ell_0(v_y-m)\le(\lfloor v_y\rfloor+1)^3$. So on $\mathcal A_m(\varepsilon)$ we have $T_y\ge e^{-\varepsilon}\Phi(y)\ge e^{-\varepsilon}\Phi(z)$. Given the times outside $R$, those in $R$ are uniform on the increasing labelings between a lower bound, given by predecessors outside $R$, and an upper bound that is at least $e^{-\varepsilon}\Phi$. Let $\nu$ be the uniform law on $\{\lambda\in\mathcal O(X\cap R):\lambda\le\hat\Phi\}$, where $\hat\Phi=e^{-k}\Phi$ and $k$ is the supremum of $S+1$ on the $4\alpha$-neighborhood of $R$, $\alpha=N^{-10\varepsilon_0}$. Both laws are obtained from the uniform law of the labelings below the upper bound, the first by conditioning on an increasing event and the second, after multiplication by $e^{k-\varepsilon}$, on a decreasing one. By the FKG inequality the times in $R$ dominate stochastically $e^{k-\varepsilon}\lambda$, $\lambda$ of law $\nu$.

\emph{Labels under $\nu$.} Let $U=e^{-k}e^{S-h}$. On $R$ we have $h\ge0$ and $U\le\hat\Phi$. On the $4\alpha$-neighborhood of $R$, $U\le(1+N^{-9\varepsilon_0})\hat\Phi$. On $R$ we have $(\abs{x-i}-r)^+\le2(\eta_m-\eta_b)\le C\ell_*\log m$ and $\langle x\rangle\le\abs{x-i}+\ell_*/\omega$, so $L\le C\log m$ and $h\le C\log m$; near $R$ this changes by a negligible amount. Hence all of $\varrho/N$, $1/U$, $1/\hat\Phi$, $1/\ell$, and the derivatives of $U$ of order at most two are bounded by $m^C$ near $R$. So $R$ is tame and $U$ has the regularity required in Proposition~\ref{prop:onestep}. By Lemmas~\ref{lem:bracket} and~\ref{lem:walls},
\begin{equation}\label{eq:divU}
\operatorname{div}(\varrho Y_U)\le-m^{-2}\varrho .
\end{equation}
Let $\varkappa_1=m^{-3}\hat\Phi(m,i)$. \emph{On the lower face $U\le\varkappa_1$.} Let first $\abs{x-i}\le r$. The level is $m-C_0\log m$, and by (P1) $\log(U/\hat\Phi(m,i))\le Ar-C_0A^{-1}\log m$, because $U\le\hat\Phi$. As $r\le C\log m$, this is at most $-3\log m$ if $C_0$ is large. Let now $\abs{x-i}=r+u$. The face is higher by $u/2$ in conformal time, hence by at most $u/\ell_*$ levels, so $S$ exceeds the value just considered by at most $Au+Au/\ell_*$, whereas $h\ge L\ge\vartheta u/\ell_*\ge(A\ell_*+A)u/\ell_*$. The claim follows.

Let $U'=(1-N^{-5\varepsilon_0})U$, let $\lambda$ have the law $\nu$ and $\theta=\theta(\lambda)$, and let $\psi$ be the competitor in Lemma~\ref{lem:near-max} for $U'$ and $\varkappa_1$. We have $\tau_\lambda\le\hat\Phi$, and by the construction of $\theta(\lambda)$ in Section~\ref{subsec:codes}, $\theta\le\hat\Phi+N^{-9\varepsilon_0}$ on the $3\alpha$-neighborhood of $R$. Hence $\psi\le\hat\Phi-N^{-6\varepsilon_0}$ on $R$, since $\hat\Phi\ge m^{-C}$. By~\eqref{eq:near-max} for the labelings below $s=\hat\Phi$, $\mathsf S[\theta]\ge\mathsf S[\psi]-4N^{1-\varepsilon_0}$, except with $\nu$-probability at most $\exp(-2N^{1-\varepsilon_0})$. As in the proof of Proposition~\ref{prop:onestep}, with $\Phi=0$ and $e_1=m^{-2}$ in the lemma, this gives, outside an event for $X$ of probability at most $2\exp(-N^{0.3})$,
\[
\nu\Bigl(\int_R(U-\varkappa_1-\tau_\lambda)^+\dd\mu>N^{1-\varepsilon_0/4}\Bigr)\le\exp(-N^{1-\varepsilon_0}).
\]
Suppose that the integral is smaller, and that some $z\in X\cap R$ over the unit ball around $i$, with $m-1\le v_z<m$, has $\lambda_z<(1-C_5E)\hat\Phi(z)$. In the past of $z$ and close to $z$ there is a cube of side $m^{-C}$ contained in $R$, on which $U\ge(1-C'E)\hat\Phi(z)$ and $\tau_\lambda\le\lambda_z$. Since $\abs{S(z)-S(m,i)}\le2A$, we have $\varkappa_1\le Cm^{-3}\hat\Phi(z)\le E\hat\Phi(z)$ for large $m$, and $U-\varkappa_1-\tau_\lambda\ge E\hat\Phi(z)\ge m^{-C}$ on the cube if $C_5$ is large. The integral would then be at least $m^{-C}N$, a contradiction. Hence $T_z\ge e^{-\varepsilon}(1-C_5E)\Phi(z)$ for all these $z$, with the required probability.

\medskip
\emph{Upper bound for the times.} Now use Lemma~\ref{lem:walls}(2) with $\vartheta=\vartheta_0$, and $r$ given by~\eqref{eq:r} with the new constants. Let $\zeta=\min(1,\vartheta/(4A))$, $\eta_b=\eta((1-\delta')m)$, let $r_b=r+(\eta_m-\eta_b)/\zeta$, and define
\[
c(x)=\begin{cases}\eta_m-\zeta(\abs{x-i}-r)^+,&\abs{x-i}\le r_b,\\ \eta_b-(\abs{x-i}-r_b),&\abs{x-i}\ge r_b.\end{cases}
\]
This graph has slope at most one, so $\{\eta<c(x)\}$ contains its causal past. Let $Y$ be the set of events $z$ with $\eta_z<c(x_z)$ that are present, that is, in $Y_n$. It is a finite down-set. Let $R=\{\eta_b<\eta<c(x)\}$ and $Y_0=Y\setminus R$. As $R$ lies over $\{\abs{x-i}\le r_b\}$ and $r_b\le Cm$, all events in $R$ are present. By~(P1) all levels being in $[(1-\delta')m,m]$, $\abs{S-S(m,i)}\le C\delta'm+C\log m$ on $R$ and on $\{v=m,\abs{x-i}\le 3r_b\}$; note that $\eta_m-\eta_b\le2\ell_*\delta'm$, so $r_b\le r+C\delta'm$.

\emph{Comparison.} The infimum of $\Phi(m,\cdot)$ over the points of level $m$ in the future of $z$,
\[
\bar c(z)=\inf\{\Phi(m,x'):\abs{x'-x_z}\le\eta_m-\eta_z\},
\]
is a nondecreasing, locally Lipschitz function of $z$, equal to $\Phi$ at level $m$. Outside an event for $X$ of probability at most $\exp(-N^{1/4})$, for each $x'$ with $\abs{x'-i}\le m^2$ there is $y\in X$ in the future of $(m,x')$ at distance at most $r_N:=N^{-1/(2\bar d)}$. To see this, take the points $x''$ of a grid of mesh $c\,r_N$ in this ball, with a small constant $c$. Above each $(m,x'')$ there is a ball of radius $c\,r_N$ that lies in the future of $(m,x')$, and within distance $r_N$ of it, for all $x'$ within distance $c\,r_N\sqrt d$ of $x''$. Its mass is at least $N^{1/3}$, and there are at most $m^CN^{d/(2\bar d)}$ points $x''$. If $\abs{x'}\le m^3+Cm$, which covers all $x'$ needed below, then $\abs{x_y}\le(m+1)^3$ and $T_y\le e^\varepsilon\Phi(y)\le e^\varepsilon(1+N^{-c})\Phi(m,x')$ on $\mathcal A_m(\varepsilon)$. It follows that $T_z\le e^\varepsilon(1+N^{-c})\bar c(z)$ for $z\in X\cap R$. For $z\in Y_0$, there is $x'$ with $\abs{x'-i}\le r_b$ and $(\eta_b,x')\succeq z$, so $T_z\le2e^{\varepsilon}\Phi(m,x')$. As $Y$ is a down-set, the times in $Y$ given those outside are uniform on increasing labelings with an upper bound and no lower bound. Let $\hat\Phi=e^{-k}\Phi$ where now $k=S(m,i)+C\delta'm+C\log m$ is so large that $\hat\Phi$ and $U=e^{-k}e^{S+h}$ are at most $\frac14$ on the neighborhood of $R$ and $\hat\Phi\le\frac14$ on $\{v=m,\abs{x-i}\le3r_b\}$. Let $\nu$ be the uniform law on
\[
\{\lambda\in\mathcal O(Y):\lambda\le\hat c\text{ on }X\cap R\},\qquad\hat c=e^{-k}\bar c .
\]
By the FKG inequality the times in $Y$ are dominated by $e^{k+\varepsilon}(1+N^{-c})\lambda$, $\lambda$ of law $\nu$.

\emph{Labels under $\nu$.} On the neighborhood of $R$ the numbers $1/\hat c$, $1/\hat\Phi$, and the derivatives of $U$ of order at most two are bounded by $N^{C\delta'}$, because $L\le C\delta'm$. The intensity $\varrho=V/\ell$ is at least $N^{1-2\delta'}$. If $\delta'$ is small compared with $\delta$, $R$ is tame and $U$ is as regular as before. (We use Lemma~\ref{lem:walls} with $2\delta'$ in place of $\delta'$, so that it holds on a neighborhood of $R$.) By Lemmas~\ref{lem:bracket} and~\ref{lem:walls}(2), $\operatorname{div}(\varrho Y_U)\ge m^{-2}\varrho\,U^{-1}$. \emph{On the upper face $\hat c\le U$.} Where $\abs{x-i}\le r$ the face is at level $m$, and $\hat c=\hat\Phi\le U$. Let $\abs{x-i}=r+u$. The face is lower than $\eta_m$ by $\zeta u$, which is at most $2\zeta u/\ell_*$ levels. So $\hat c\le\hat\Phi(m,x)\le\hat\Phi(z)e^{2A\zeta u/\ell_*}\le\hat\Phi(z)e^{\vartheta u/\ell_*}\le\hat\Phi(z)e^{L}\le U$.

\emph{The volume of the allowed set.} The events of $Y_0$ are few: their number has mean at most
\[
\int_{\eta_-}^{\eta_b}C(r_b+\eta_b-\eta)^d\varrho\dd\eta\le Cm^CN^{1-\delta'},
\]
since $V\le e^{v_b-(\eta_b-\eta)/(2\ell_0)}$ below $\eta_b$, and it is at most $N^{1-\delta'/2}$, even if the events of $X$ below the graph of $c$ that are not in $Y_n$ are counted, outside an event of probability at most $\exp(-N^{1/2})$. Insert them one by one, in any order, into the labelings of $X\cap R$ with $\lambda\le\rho_0\lfloor\hat c/\rho_0\rfloor$, where $\rho_0$ is the mesh called $r$ in Appendix~\ref{app:volume}; Theorem~\ref{thm:volume} for $s=\hat c$, whose proof concerns this smaller set, bounds its volume from below. The upper bound, equal to $1$ on $Y_0$, is not monotone on $Y$, but the proof of~\eqref{eq:insertion} still applies. All predecessors of a new element $x\in Y_0$ are in $Y_0$, because $R$ is an up-set in $Y$. Sort labelings into classes as in that proof and give $x$ the largest class of its predecessors present, or $0$. This is compatible with the successors of $x$, and there is no other condition on $x$. Hence the volume of the allowed set in $\mathcal O(Y)$ is at least $\exp(-N^{1-\delta'/3})$ times this lower bound. Conversely, the labels of $Y_0$ contribute at most a factor one to the volume of a set defined by the restriction to $R$.

\emph{The integral.} Let $\varepsilon_2'=N^{-8\varepsilon_0}$, $w=(\theta-U-\varepsilon_2')^+$, $\delta''=\frac14\delta'$, and let $\mathcal K'$ be the set of $\theta=\theta(\lambda|_R)$, $\lambda$ in the allowed set, with $\int_Rw\,U^{-1}\dd\mu\ge N^{1-\delta''}$. The weight $U^{-1}$, which is at most $N^{C\delta'}$, compensates for the normalization. As before $\theta\le\hat c+N^{-9\varepsilon_0}$ on the $3\alpha$-neighborhood of $R$, if $\bar c$ is extended above the level $m$ by $\sup\{\Phi(m,x'):\abs{x'-x}\le\eta-\eta_m\}$. The competitor is
\[
\psi_\theta=(1-N^{-5\varepsilon_0})\,k_\alpha*\min(\theta,U+\varepsilon_2'),
\]
which is admissible, for the same reasons as the one in Lemma~\ref{lem:near-max}, and at most $\hat c-N^{-6\varepsilon_0}$ on $R$. If $\mathcal K'$ is empty there is nothing to prove. Otherwise compare the volumes by Theorem~\ref{thm:volume}, and use Jensen's inequality for $k_\alpha$ as in Lemma~\ref{lem:near-max}. The $\nu$-probability of $\{\theta(\lambda|_R)\in\mathcal K'\}$ is at most $e^{A+M}$, where $A=CN^{1-4\varepsilon_0}+2N^{1-\varepsilon_0}+N^{1-\delta'/3}$ and $M$ is the maximum over $\mathcal K'$ of the first integral in
\begin{align*}
\int_{\{w>0\}}\log\frac{\abs{\nabla\theta}}{\abs{\nabla U}}\dd\mu&\le\int_{\{w>0\}}\bigl(\dd\theta(Y_U)-1\bigr)\dd\mu=\int_R\varrho\,\dd w(Y_U)\\
&=-\int_Rw\operatorname{div}(\varrho Y_U)+\int_{\partial R}w\varrho\,Y_U\cdot\mathbf n ,
\end{align*}
where $\mathbf n$ is the outer normal. On the upper face $w=0$, because $\theta\le\hat c+N^{-9\varepsilon_0}\le U+\varepsilon_2'$ there. On the lower face $\mathbf n$ is past directed, and $Y_U\cdot\mathbf n\le0$. So the integral is at most $-m^{-2}N^{1-\delta''}$, which dominates the other terms. Outside an event of $\nu$-probability at most $\exp(-N^{1/2})$ we therefore have $\int_R(\theta-U-\varepsilon_2')^+U^{-1}\dd\mu\le N^{1-\delta''}$. By Theorem~\ref{thm:volume}(3), replacing $\theta$ by $\tau_\lambda$ changes the integral by at most $N^{1-\varepsilon_0+C\delta'}\le N^{1-\delta''}$, if $\delta'$ is small.

Suppose that this holds and that $z\in X\cap R$ over the unit ball around $i$, with $m-1\le v_z<m$, has $\lambda_z>(1+C_5E)\hat\Phi(z)$. If $\eta_m-\eta_z\le m^{-C'}$ with a large constant $C'$, this contradicts $\lambda_z\le\hat c(z)\le\hat\Phi(m,x_z)\le(1+m^{-3})\hat\Phi(z)$. Otherwise a cube of side $m^{-C}$ in the future of $z$ and close to $z$ lies in $R$. There $\tau_\lambda\ge\lambda_z$ and $U\le(1+C''E)\hat\Phi(z)$. As $\varepsilon_2'\le N^{-8\varepsilon_0+C\delta'}\hat\Phi(z)$, we get $(\tau_\lambda-U-\varepsilon_2')U^{-1}\ge E\ge m^{-2}$ on the cube if $C_5$ is large, and the integral is at least $m^{-C}N$, a contradiction. Hence $T_z\le e^\varepsilon(1+N^{-c})(1+C_5E)\Phi(z)$.
\end{proof}

\subsection{The limit, and the proofs of the statements}
\begin{proof}[Proof of Proposition~\ref{thm:realize}]
Let $\varepsilon_j=C\sum_{m>j}E_m$, which tends to zero. Let $j\ge m_0$ be so large that $\varepsilon_j\le1$. Start from $\mathcal A_J(0)$ and apply Proposition~\ref{prop:level} for $m=J,J-1,\dots,j+1$. For $n\ge n_0(J)$ the event $\mathcal A_j(\varepsilon_j)$ has probability at least $1-2\sum_{m>j}\exp(-e^{cm})\ge1-\exp(-e^{c'j})$ under the law of $(X,T^{J,n})$, uniformly in $J$ and $n$.

\emph{Bounds at low levels.} Fix a finite set of events of $X$, chosen measurably, and let $K\subset X$ be the finite set of all events that precede or equal one of them. It is a down-set. We show that for every $\varepsilon'>0$ there is a random variable $\kappa>0$, a function of $X$, such that for all large $J$ and all $n\ge n_0(J)$, up to an event of probability at most $\varepsilon'$, all elements of $K$ are in $Y_n$ and
\begin{equation}\label{eq:lowbounds}
\kappa\le\inf\{T_y:y\notin K,\ y\succ z\text{ for some }z\in K\},\qquad\max_KT\le\kappa^{-1}.
\end{equation}
Take $j$ so large that all levels in $K$ are below $j$, that $\mathcal A_j(1)$ has probability close to one, and that all events of level at least $j$ above an element of $K$ satisfy $\abs{x_y}\le(\lfloor v_y\rfloor+1)^3$; this holds with probability close to one for large $j$, since $\eta(v)\le\eta(0)+\ell_0v$. The second bound follows from $T_z\le T_y\le e\,\Phi(y)$ for one $y\succ z$ with $v_y\ge j$. If $v_y\ge j$ in the infimum, then $T_y\ge e^{-1}\Phi(y)$, which is bounded below by~\eqref{eq:growth}, since the part of level $j$ in the future of $K$ is bounded. Let $v_y<j$. The set $Q_y$ of events above or equal to $y$ of level less than $j$ is finite and an up-set among the events of level less than $j$. Given the times outside $Q_y$, those in $Q_y$ are uniform between lower bounds and an upper bound that is at least $\kappa_y=e^{-1}\inf\{\Phi(y'):y'\succeq y,v_{y'}\ge j\}$. By the FKG inequality $T_y$ is stochastically larger than the smallest of $\abs{Q_y}$ independent uniform points of $[0,\kappa_y]$. So $\PP(T_y\le\kappa\mid\mathcal G^j)\le\abs{Q_y}\kappa/\kappa_y$ on $\mathcal A_j(1)$, which is in $\mathcal G^j$, and there are finitely many such $y$. For fixed $j$ the events of $K$, of the sets $Q_y$ and the successors used here lie, up to a small probability, in a fixed bounded region. For large $J$ they are in $Y_n$. So the bounds hold for all large $J$.

Given the times outside $K$, those in $K$ are uniform on a set of increasing labelings that contains all those with values in $[0,\kappa]$, by~\eqref{eq:lowbounds}. Its volume is at least $\kappa^{\abs K}/\abs K!$. Suppose that the infimum in~\eqref{eq:lowbounds} is at least $\kappa$; this depends on the times outside $K$ only. Then the conditional law of $T|_K$, restricted to $[0,\kappa^{-1}]^K$ and not renormalized, has a density bounded by $\abs K!\,\kappa^{-\abs K}$.

\emph{Convergence.} Give the ignored events $z$, those of level less than $J$ outside $Y_n$, the times $c_J(z)$ in~\eqref{eq:topdata}. As $c_J$ and $\Phi$ are nondecreasing and $Y_n$ is a down-set, $T^{J,n}$ is nondecreasing along the order. Choose $n(J)\ge n_0(J)$. By the compactness argument in the proof of Proposition~\ref{prop:construct}, along a sequence of values of $J$ the times $T^{J,n(J)}$ converge to random times $T$ on $X$ in the sense of Condition~(1) of Lemma~\ref{lem:gibbs-limit}, also with bounded functions of $X$ in place of $\phi(X\cap K)$.

The bounds above pass to $T$. For $K$ as above and $\varepsilon'>0$ there is a number $M$ such that for all large $J$ the law of $(X,T|_K)$ is, up to a part of mass at most $2\varepsilon'$, dominated by $M$ times the product of the law of $X$ and the Lebesgue measure on $[0,M]^K$. This inequality, tested with bounded nonnegative functions $g(X,T|_K)$ that are continuous in $T$, holds for the limit as well. As $\varepsilon'$ is arbitrary, the times in $K$ are finite and have an absolutely continuous joint law given $X$. This is Condition~(4) of the lemma. Finally~\eqref{eq:asymp} passes to the limit, because it is a countable intersection of conditions on single times that are closed for fixed $X$.

\emph{The Gibbs property.} It remains to check Conditions~(2) and~(3) of Lemma~\ref{lem:gibbs-limit}; as $V\to\infty$, $X$ has no maximal element. Let $K_0$ be a window. For large $J$ the events of $K_0$ are in $Y_{n(J)}$. The times in $Y_n$ are uniform below the upper bound $c_J$, which is the constraint from the successors of level at least $J$, and the ignored successors of an event $x$ add no constraint, since their times are at least $c_J(x)$. This gives~(2). For~(3) let $j$ be large. The events $y$ of level at least $j$ above an event of $K_0$ satisfy $\abs{x_y}\le(\lfloor v_y\rfloor+1)^3$. So on $\mathcal A_j(1)$ we have $T_y\ge e^{-1}\Phi(y)$ for them, and by~\eqref{eq:growth} this exceeds $t$ if the level of $y$ is large. Hence $\lim_h\epsilon_h$ is at most the supremum over $J$ of the probability that $\mathcal A_j(1)$ fails, for every large $j$, and so it is zero. Therefore $T$ is a Gibbs birth.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tilted}]
By Lemma~\ref{lem:examples}, Proposition~\ref{thm:realize} applies to $\Phi_\xi$. By the Borel--Cantelli lemma~\eqref{eq:asymp} holds for all large $j$, which is~(1).

\emph{Covariance.} Fix $J$. For given $X$, the restriction of $T^{J,n+1}$ to the down-set $Y_n$ is stochastically smaller than $T^{J,n}$, since the events of $Y_{n+1}\setminus Y_n$ only add upper bounds to the times in $Y_n$. So the conditional laws of $T^{J,n}$ given $X$ decrease with $n$ and converge to a law on $[0,\infty)^X$, that of $T^{J,\infty}$ say. The same is true for every other increasing sequence of finite down-sets with union $\{z:v_z<J\}$, with the same limit. The translate of $Y_n$ by $w$ contains the corresponding set for $n-\abs w$ and is contained in that for $n+\abs w$. If space is translated by $w$, then $\Phi_\xi$, and hence the data~\eqref{eq:topdata}, are multiplied by $e^{-\xi\cdot w}$ at corresponding events. Therefore the joint law of $X$ and $T^{J,\infty}$ has the invariance~(2). In the proof of Proposition~\ref{thm:realize} choose $n(J)$ so large that the laws of $(X,T^{J,n(J)})$ and $(X,T^{J,\infty})$ have the same limits: for a countable family of test functions that determines the convergence, let the means of the first $J$ of them differ by at most $1/J$. Then the limit has the invariance~(2).

\emph{Finite means.} Let $B$ be bounded and $h>0$. If an event over $B$ of level at least $j$ is born before $h$ and $j$ is large, then~\eqref{eq:asymp} fails for $j$. So the number of births over $B$ before $h$ is at most $\abs{\{z\in X:x_z\in B,v_z\le j\}}$ except with probability at most $\exp(-e^{cj})$. This number has second moment at most $C_Be^{2j}$ for large $j$. Sum over $j$ and use the Cauchy--Schwarz inequality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:asfirst}]
Let $T$ be the birth of Theorem~\ref{thm:tilted} for $\xi=0$. By~(2) and~(3) it is homogeneous. Let $B$ be a unit cube and $N_h$ the number of births over $B$ before $h$. By~(1), $N_h/h\to1$ almost surely as $h\to\infty$, because the number of events over $B$ with $V\le h$ is asymptotic to $h$. The family $N_h/h$, $h\ge1$, is bounded in $L^2$. Indeed, let $n_j$ be the number of events over $B$ of level at most $j$. As in the proof of~(3), $N_h\le n_j$ for all $j\ge\log h+C$ except with probability at most $\exp(-e^{cj})$. Since $\EE n_j^4\le Ce^{4j}$, the Cauchy--Schwarz inequality and a sum over $j\ge\log h+C$ give $\EE N_h^2\le C'h^2$. Hence $N_h/h\to1$ in $L^1$, and $T$ has rate one by Lemma~\ref{lem:rate-one}, with $\nu$ the Lebesgue measure.

It is volume-following. Let $\epsilon>0$ and let $S_h=\{V\le h\}$. By~(1), almost surely all but finitely many events $z$ over $B$ satisfy $T_z\le(1+\epsilon)V(z)$. So for large $h$ the elements of $S_h\setminus A_h$ over $B$ satisfy $V(z)>h/(1+\epsilon)$, except for a number that does not depend on $h$. Their number divided by $h$ is at most $\abs{S_h\cap B}/h$, which is bounded in $L^2$. Hence the upper limit of its mean is at most $\epsilon$. As $A_h$ and $S_h$ have the same mean number of elements over $B$, the mean number of elements of $A_h\triangle S_h$ over $B$ is $o(h)$. By Theorem~\ref{thm:tori}(1) $T$ is the volume-following birth of rate one. The last assertion is Theorem~\ref{thm:parallel}(1).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cor:tilted-many}]
We first let $\xi$ be random, with a positive density and independent of $X$; for a fixed $\xi$ the argument is the same, and simpler. The estimates are uniform for $\xi$ in a bounded set, so the construction can be carried out jointly, for $\xi$ in each of countably many balls that cover $\R^d$, with the pair $(X,\xi)$, whose law does not depend on $J$, in place of $X$. The proof of Lemma~\ref{lem:gibbs-limit} holds with this pair: given $X$ and $\xi$ the approximating times satisfy its condition~(2) in every window for large $J$, and the test functions there may be multiplied by a bounded function of $\xi$. Conditioning on $X$ and $\xi$ we obtain, for almost every $(X,\xi)$, a Gibbs birth of $X$ with the asymptotics~(1). It remains to pass to an extremal one. Fix $X$ and such a birth, with law $Q$, let $F_1\subset F_2\subset\cdots$ be finite sets with union $X$, let $\mathcal T_n$ be the $\sigma$-algebra of the times outside $F_n$, and $\mathcal T=\bigcap_n\mathcal T_n$. For a bounded function $\varphi$ of finitely many times let $\gamma_n\varphi$ be its mean when the times in $F_n$ are resampled uniformly on the allowed set. It is a fixed function of the times outside $F_n$, and for every Gibbs birth it is the conditional expectation of $\varphi$ given $\mathcal T_n$. By the backward martingale theorem $\gamma_n\varphi\to Q(\varphi\mid\mathcal T)$ almost surely. Disintegrate $Q$ over $\mathcal T$. Since $\mathcal T\subset\mathcal T_n$, we have $\EE_Q[H(\varphi-\gamma_n\varphi)\mid\mathcal T]=0$ for every bounded $\mathcal T_n$-measurable $H$. For each $n$ it is enough to know this for countably many $\varphi$ and countably many $H$ that generate $\mathcal T_n$. So almost every conditional law $Q'$ has the uniform conditional laws on every $F_n$, hence, by further conditioning, on every finite set. It is again the law of a Gibbs birth, and $\gamma_n\varphi\to Q'(\varphi)$ almost surely under $Q'$, for all $\varphi$ in a countable determining family. Such a $Q'$ is extremal: if $Q'=\alpha Q_1+(1-\alpha)Q_2$ with $0<\alpha<1$ and Gibbs births $Q_1$, $Q_2$, then $Q_1(\varphi)=Q_1(\gamma_n\varphi)\to Q'(\varphi)$, so $Q_1=Q'$. The property~(1) has probability one under $Q$, hence under almost every $Q'$.

Let $\xi\ne\xi'$, and let $T$, $T'$ have the asymptotics~(1) for $\xi$ and $\xi'$. Choose $w$ with $(\xi-\xi')\cdot w=1$. Almost surely, for all $w$ at once, there are events $z_k,z_k'$ with $v_{z_k}=v_{z'_k}+o(1)\to\infty$, $x_{z_k}\to0$ and $x_{z'_k}\to w$: by the Borel--Cantelli lemma each of the countably many balls with rational centers and radii contains, for all large $k$, the position of an event with level in $[k,k+\frac1k]$. For a constant $C$, possibly random, suppose that $T_z\sim\Phi_\xi(z)$ and $CT_z\sim\Phi_{\xi'}(z)$ along both sequences. Then the quotient of the values of $\Phi_\xi/\Phi_{\xi'}$ at $z'_k$ and at $z_k$ tends to one. But it tends to $e^{-1}$. So the two laws are mutually singular, also after a change of the unit of time.
\end{proof}

\section{Lines of ancestors: the proofs}\label{app:lineages}
We prove Theorems~\ref{thm:lineages} and~\ref{thm:through}, with the notation of Section~\ref{subsec:lineages}. The idea is given there, after the statements. As before, $D_u$ is the set of Theorem~\ref{thm:profile}, here for $\beta=\delta_z$, and $\varphi_u$ is its barrier. The symbols $\EE_X$ and $\PP_X$ refer to the choice of the parents, and of the starting points where these are random, for a given $X$.

\subsection{The lineage of a typical birth}
\begin{proof}[Proof of Theorem~\ref{thm:lineages}]
Write $v_y=\log V(\eta_y)$. Constants $C,c>0$ depend on $\theta$, $d$ and the constants of the class \textup{(R)}. Put $\alpha=\frac{1-\theta}2$, $\gamma=\frac1{8d}$.

\emph{Number of predecessors.} The past of an event of level $v$ has mean number of points
\[
\bar n(v)=\int_{\R^d}V(\eta-\abs q)\dd q=d!\,\omega_d\,e^v\ell(v)^d\bigl(1+O(\tfrac1v)\bigr),
\]
$\omega_d$ being the volume of the unit ball: at $r$ levels below $v$ the radius of the cone is $h_v(r)=\int_{v-r}^v\ell$, which is $r\ell(v)(1+O(r/v))$ for $r\le v/2$ and at most $\ell_0r$ always, and the mass per unit volume of the levels $\dd r$ is $e^{v-r}\dd r$. As $\ell\ge v^{-C}$, Chernoff's bound and the Mecke formula show that almost surely, for all large $j$,
\begin{equation}\label{eq:npast}
\abs{n(y)/\bar n(v_y)-1}\le e^{-v_y/4}\qquad\text{for all }y\in X\text{ with }v_y\ge j,\ \abs{q_y}\le e^{\gamma v_y}.
\end{equation}

\emph{One step.} Let $x\in X$ have a large level $v$ and $\abs{q_x}\le\frac12e^{\gamma\alpha v}$. Let $y$ be its parent, $r=v-v_y$ and $\Delta=q_y-q_x$. We claim that almost surely, for all such $x$ with $v$ large, given $X$,
\begin{align}
&\abs{\EE_X\Delta}\le e^{-cv},\qquad\EE_X\Delta\Delta^{\mathsf T}=\frac{d+1}{(1-\theta)^2}\,\ell(v)^2\bigl(I+O(\tfrac1v)\bigr),\notag\\
&\EE_X\abs\Delta^4\le C\ell(v)^4,\label{eq:step1}\\
&\EE_Xr=\frac{d+1}{1-\theta}+O(\tfrac1v),\qquad\EE_Xr^2\le C,\qquad\PP_X(r\ge1)\ge c,\notag\\
&\PP_X(r>v/2)\le e^{-cv},\qquad\max_y\PP_X(\mathrm{parent}(x)=y)\le e^{-cv}.\label{eq:step2}
\end{align}
These are ratios of sums $\sum_{y\prec x}n(y)^{-\theta}f(y)$ with $f$ equal to $1$, $\Delta_i$, $\Delta_i\Delta_j$, $\abs\Delta^4$, $r$, $r^2$, $1_{r\ge1}$ or $1_{r>v/2}$. Predecessors with $v_y<\alpha v$ number at most $e^{\alpha v}v^C$, have $r\le v^2$ and $\abs\Delta\le\ell_0r$, and $n(y)^{-\theta}\le1$; so they contribute at most $e^{\alpha v}v^C$. (Almost surely, for $v$ large, no $x$ considered has a predecessor more than $v^2$ levels below it, since the mean number of such pairs is at most $e^{Cv-v^2}$.) The others satisfy $\abs{q_y}\le e^{\gamma v_y}$, and by~\eqref{eq:npast} $n(y)^{-\theta}$ may be replaced by $\bar n(v_y)^{-\theta}$ with a relative error $e^{-c v}$. The resulting sums are linear functionals of the Poisson process $X$, with means
\[
\int_0^{(1-\alpha)v}\!\!\int_{\abs q\le h_v(r)}f\,\bar n(v-r)^{-\theta}\,e^{v-r}\dd q\dd r .
\]
For $f=1$ this is at least $e^{(1-\theta)v}v^{-C}$. Their terms are at most $v^C$ and their variances at most $v^C\max(e^{(1-2\theta)v},1)$. By Bernstein's inequality and the Mecke formula, all these sums differ from their means by at most $e^{(1-\theta)v-cv}$, for all $x$ considered with $v$ large. As $\alpha<1-\theta$, all errors so far are exponentially small relative to the sum for $f=1$. The mean vanishes for $f=\Delta_i$ and for $f=\Delta_i\Delta_j$, $i\ne j$. For the others, $\bar n(v-r)^{-\theta}$ is proportional to $e^{\theta r}(1+O((1+r)/v))$ for $r\le v/2$, and $\ell(v-r)\asymp\ell(v)$ for $r\le(1-\alpha)v$. The part $r>v/2$ is at most $v^Ce^{(1-\theta)v/2}$ for each of these functions. So the nonzero moments for $f\ne1_{r>v/2}$ are, up to relative errors $O(1/v)$, and the vanishing ones up to an exponentially small absolute error, those of a continuous model in which $r$ has the density $\propto r^de^{-(1-\theta)r}$, of mean $(d+1)/(1-\theta)$ and second moment $(d+1)(d+2)/(1-\theta)^2$, and given $r$ the vector $\Delta/(r\ell(v))$ is uniform in the unit ball, with covariance $\frac1{d+2}I$. This proves \eqref{eq:step1} and \eqref{eq:step2}; for the last bound, $n(y)^{-\theta}\le1$ and the sum for $f=1$ is at least $e^{(1-\theta)v}v^{-C}$.

\emph{The clock.} Consider a lineage $y_0,y_1,\dots$ with levels $v_i$, stopped at the first index $i=i_*$ with $v_i\le u$ or $\abs{q_{y_i}}>\frac12e^{\gamma\alpha u}$; let $\sigma=\blur(u,\infty)$. All sums over $i$ below run over the steps from $y_i$ to $y_{i+1}$ with $i<i_*$, the last one included. For these steps \eqref{eq:step1} and \eqref{eq:step2} apply. By the bound on $\dd\log\ell/\dd v$
\begin{equation}\label{eq:ellb}
v\,\ell(v)^2\le C\blur(v,\infty).
\end{equation}
As $\PP_X(r\ge1)\ge c$, each step from a level in $[j,j+1)$ leaves this interval for good with probability at least $c$, so the mean number of $i<i_*$ with $v_i\in[j,j+1)$ is at most $C$, and it is zero if $j+1\le u$. Hence, for $f\ge0$,
\[
\EE_X\sum_{i<i_*}f(v_i)\le C\sum_{j\ge\lfloor u\rfloor}\sup_{[j,j+1]}f\le C\int_{u-1}^\infty f ,
\]
where the second inequality holds if the values of $f$ on an interval of length one differ at most by a constant factor. This is so for $f(v)=\ell(v)^2$, $\ell(v)^2/v$, $\ell(v)^4$ and $e^{-cv}$, the functions used below, because $\abs{\dd\log\ell/\dd v}\le C/v$. Let $\EE_i$ be the conditional mean given $X,y_0,\dots,y_i$. By~\eqref{eq:step1}, \eqref{eq:step2},
\begin{equation}\label{eq:clock}
\EE_i\,\Delta_{i+1}\Delta_{i+1}^{\mathsf T}=\EE_i\bigl[\blur(v_{i+1},v_i)\bigr]\Bigl(\frac1{1-\theta}I+O(\tfrac1{v_i})\Bigr),
\end{equation}
because $\EE_i\blur(v_{i+1},v_i)=\ell(v_i)^2\bigl(\frac{d+1}{1-\theta}+O(1/v_i)\bigr)$. The sum of the errors in~\eqref{eq:clock} has mean at most $C\sigma/u$. The martingale with increments $\blur(v_{i+1},v_i)-\EE_i\blur(v_{i+1},v_i)$ has variance at most $C\,\EE_X\sum_i\ell(v_i)^4\le C\sigma^2/u$, by~\eqref{eq:ellb}. Hence, uniformly over the indices $k$ up to the stopping time,
\[
\sum_{i<k}\EE_i\,\Delta_{i+1}\Delta_{i+1}^{\mathsf T}=\frac{\blur(v_k,v_0)}{1-\theta}\,I+o(\sigma)\quad\text{in probability.}
\]
Moreover $\EE_X\sum_i\abs{\Delta_{i+1}}^4\le C\sigma^2/u$, and $\sum_i\abs{\EE_i\Delta_{i+1}}\le Ce^{-cu}$ in mean, which is $o(\sqrt\sigma)$ since $\sigma\ge u^{-C}$. By Doob's inequality the lineage leaves the ball of radius $\frac14e^{\gamma\alpha u}$ about its starting point with probability tending to zero, so that the second stopping rule is irrelevant if the start is close to $z$. For $w$ large, all but a proportion $o(1)$ of the first $\lfloor e^w\rfloor$ births have level at least $w/2$ and position within $o(\sqrt\sigma)$ of $z$, because $\abs{\Xi_k\triangle D_{\log k}}=o(k)$ and the frequencies converge to $\delta_z$ (Theorem~\ref{thm:profile}), while a bounded region of space contains only $O(e^{w/2})$ events of level at most $w/2$; and $\blur(v_0,\infty)=o(\sigma)$. 

We now apply the martingale central limit theorem. Let $\mathcal F_k$ be generated by $X$, the births and $y_0,\dots,y_k$, let $\xi_{i+1}=\Delta_{i+1}-\EE_i\Delta_{i+1}$, and for $0\le\tau\le1$ let $k(\tau)$ be the first index $k$ with $\blur(v_k,\infty)>\tau \sigma$, or the index at which the lineage is stopped if that comes first. Each $k(\tau)$ is a stopping time of $(\mathcal F_k)$, and $k(\cdot)$ is nondecreasing and right-continuous, with jumps of size one because the levels decrease strictly. Put
\[
\mathsf M(\tau)=\sum_{i<k(\tau)}\xi_{i+1},\qquad\mathsf A(\tau)=\sum_{i<k(\tau)}\EE_i\,\xi_{i+1}\xi_{i+1}^{\mathsf T}.
\]
Given $X$ and the starting point the number of steps is bounded, so by optional stopping $\mathsf M$ and $\mathsf M\mathsf M^{\mathsf T}-\mathsf A$ are martingales for the filtration $(\mathcal F_{k(\tau)})_\tau$. The increments of $\mathsf A$ are nonnegative matrices. The last step overshoots the level $u_\tau$ by an amount of clock that is $o(\sigma)$ in probability, uniformly in $\tau$, since the squares of the increments of the clock have a sum of mean at most $C\sigma^2/u$. By the last display $\mathsf A(\tau)/\sigma\to\frac\tau{1-\theta}I$ in probability for each $\tau$. The jumps of $\mathsf A/\sigma$ are at most $C\max_i\ell(v_i)^2/\sigma\le C/u$, and those of $\mathsf M/\sqrt\sigma$ satisfy
\[
\EE_X\max_i\abs{\xi_{i+1}}^2/\sigma\le\Bigl(\EE_X\sum_i\abs{\xi_{i+1}}^4\Bigr)^{1/2}/\sigma\le Cu^{-1/2}.
\]
The jump of $\mathsf A$ at the end of the $k$-th stage, when $k(\tau)$ passes from $k$ to $k+1$, is a function of $\mathcal F_k$, and so is the time $\tau=\blur(v_k,\infty)/\sigma$ at which it occurs. So $\mathsf A$ is predictable: it is the predictable quadratic covariation of $\mathsf M$. The hypotheses of the functional central limit theorem for martingales are satisfied, in the form~\cite[Theorem~2.1(ii)]{Whitt}, which concerns all times $\tau\ge0$, if we continue $\mathsf M/\sqrt\sigma$ after $\tau=1$ by an independent Brownian motion with covariance $\frac1{1-\theta}I$ per unit of time. So $\mathsf M/\sqrt\sigma$ converges in law to $W/\sqrt{1-\theta}$ on $[0,1]$. This is the convergence of the theorem for one lineage read with the clock of the levels, that is, when $\pi_{u'}(x)$ is replaced by the first ancestor $\pi'_{u'}(x)$ of level at most $u'$ (or the root). Reading the position at the first level at most $u_\tau$ or strictly below it differs by one jump at most. Starting from the level $u'$ with $\blur(u',\infty)=2\sigma$ instead of $u$, we have it for $\tau\in[0,2]$.

\emph{Several lineages.} Move $m$ lineages together, always making the one of highest level take the next step. By the last bound in~\eqref{eq:step2}, two of them that start at distinct points of the region considered there meet above level $u$ before one of them leaves it with probability at most $C\sum_{j\ge u-1}e^{-cj}\to0$, and other starts and exits have probability $o(1)$; the $x_i$ are distinct with probability tending to $1$. (We use this down to the first event below the level $u'$ with $\blur(u',\infty)=2\sigma$, the last step included; the bound is the same with $u'$ in place of $u$.) As long as they have not met, the choices are independent, so up to that moment the $m$ lineages can be coupled with $m$ lineages drawn with independent choices of parents. For the latter the convergence of each one gives the joint convergence, with independent limits.

\emph{The clock of the births.} It remains to compare $\pi_{u}$ and $\pi'_{u}$. Fix a sequence of births with $\abs{\Xi_k\triangle D_{\log k}}=o(k)$ and frequencies converging to $\delta_z$; $k=\lfloor e^u\rfloor$.

(a) If $y$ is among the first $k$ births, all its predecessors are too, so $n(y)\le k$. By~\eqref{eq:npast}, $v_y\le u+C\log u$ for the events $y$ in a fixed ball.

(b) Let $0<\epsilon\le1$ and $R>0$, and let $u^-<u$ be the level with $\blur(u^-,\infty)=(1+\epsilon)\sigma$. We claim that for $u$ large every $y\in X$ with $v_y\le u^-$ and $\abs{q_y-z}\le R\sqrt\sigma$ is among the first $k$ births. On the cube of center $z$ and side $\sqrt{\sigma/d}$ the barrier $\varphi_u$ is at least $c\sigma^{-d/2}\ge c$. So by~(N1) of Lemma~\ref{lem:counts} at least $c\,e^u$ points of $D_u$ have a position in this cube and a level at least $u-C$. By~\eqref{eq:ellb}, $\ell^2\le C\sigma/u^-$ on $[u^-,\infty)$, and $u^-\to\infty$. Therefore the difference of height between such a point and $y$ is at least
\[
\int_{u^-}^{u-C}\ell\dd v\ge\Bigl(\frac{C\sigma}{u^-}\Bigr)^{-1/2}\int_{u^-}^{u-C}\ell^2\dd v\ge\Bigl(\frac{C\sigma}{u^-}\Bigr)^{-1/2}\Bigl(\epsilon \sigma-\frac{C\sigma}{u^-}\Bigr)\ge c\,\epsilon\sqrt{u^-}\sqrt\sigma ,
\]
which exceeds $(R+1)\sqrt\sigma$. All these points are successors of $y$. If $y$ were not among the first $k$ births, none of them would be, and $\abs{D_u\setminus\Xi_k}\ge c\,k$. This is a contradiction: $D_{\log k}\subset D_u$, both sets have $(1+o(1))k$ elements by~\eqref{eq:size}, and so $\abs{D_u\triangle\Xi_k}=o(k)$ too.

By (a) and (b), with probability close to one $\pi_u(x)$ lies on the lineage between $\pi'_{u+C\log u}(x)$ and $\pi'_{u^-}(x)$. By~\eqref{eq:ellb} $\blur(u+C\log u,\infty)=(1-o(1))\sigma$, and $\blur(u^-,\infty)=(1+\epsilon)\sigma$. Apply this at the levels $u_\tau$ for finitely many $\tau$. Since the lineage is run through monotonically by both clocks, and $\epsilon$ is arbitrary, the two clocks agree in the limit, uniformly on compact subsets of $(0,1]$. The limit process is continuous, and the theorem follows.
\end{proof}

\subsection{A lineage through an early birth}
\begin{proof}[Proof of Theorem~\ref{thm:through}]
We may take $z=0$. Let $u_0=\blur^{3/10}$; all constants are uniform over the class. We say that $x$ is \emph{admissible} if $v_x\ge u_0$ and $\abs{q_x}\le\frac12e^{\gamma\alpha v_x}$, and that $y$ is a \emph{target} if $v_y\ge u_0$ and $\abs{q_y}\le\frac14e^{\gamma\alpha v_y}$. If $x\succ y$ and $y$ is a target, then $\abs{q_x}\le\abs{q_y}+\ell_0(v_x-v_y)$, so $x$ is admissible. Outside an event of probability at most $Ce^{-cu_0}$ the following hold: \eqref{eq:npast} for $j=\alpha u_0$; \eqref{eq:step1} and \eqref{eq:step2} for all admissible $x$; no event with $\abs{q_y}\le\blur+\ell_0(u_0+r)$ has level $-r<-u_0$; and every $x'\in X$ with $-u_0\le v_{x'}\le u_0$ and $\abs{q_{x'}}\le2\blur$ has at least $u_0^{-C}e^{u_0}$ successors with level in $[u_0+1,u_0+2]$, by the Mecke formula and Chernoff's bound. We write $\mathsf g_t=G_{t/(2-2\theta)}$ for the Gaussian density with covariance $\frac t{1-\theta}I$. By~\eqref{eq:ellb}, $\ell(v)^2\le C\blur/v$.

\emph{Hitting probabilities and the continuum.} For $x\in X$ let $\Sigma(x)=\sum_{y\prec x}n(y)^{-\theta}$, and let $\tilde\Sigma(v)$ be the mean of the same sum with $\bar n(v_y)$ in place of $n(y)$, over $v_y\ge\alpha v$. As above, $\Sigma(x)=\tilde\Sigma(v_x)(1+O(e^{-cv_x}))$ for admissible $x$. For $x\ne y$ let $g(x\to y)$ be the probability, given $X$, that the lineage of $x$ contains $y$, and put $g(y\to y)=1$. For $x\ne y$ let $\tilde g(x\to y)$ be the density, with respect to the mean measure $e^v\dd v\dd q$ of $X$, of the mean number of visits to $y$, after its start at $x$, of the Markov chain in the continuum with transition density $\tilde Q(x,y)=\bar n(v_y)^{-\theta}/\tilde\Sigma(v_x)$, $y\prec x$, $v_y\ge\alpha v_x$. Let $y$ be a target. For $x\ne y$ both quantities vanish unless $x\succ y$, and then all events between $x$ and $y$ are admissible. Since the mean number of visits per unit of level is bounded and $\tilde\Sigma(v)\ge e^{(1-\theta)v}v^{-C}$, a decomposition according to the last step gives
\begin{equation}\label{eq:gbound}
g(x\to y)+\tilde g(x\to y)\le v_y^C\,e^{-v_y}.
\end{equation}
We claim that, outside a further event of probability at most $Ce^{-cu_0}$, for all targets $y\in X$ and all $x\in X$ with $x\succ y$
\begin{equation}\label{eq:gg}
\abs{g(x\to y)-\tilde g(x\to y)}\le C\,e^{-cv_y}\,e^{-v_y}.
\end{equation}
For fixed $y$ let $f(x)=\tilde g(x\to y)$ for $x\ne y$ and $f(y)=0$, and let $\tilde Q(x,x)=0$. Then $f(x)=\tilde Q(x,y)+\int\tilde Q(x,x')f(x')e^{v'}\dd v'\dd q'$. By~\eqref{eq:gbound} the sum $\sum_{x'\in X}\tilde Q(x,x')f(x')$ has terms at most $e^{-(1-\theta)v_x}v_x^Ce^{-v_y}$ and variance at most
\[
v_x^Ce^{-2v_y}\int_{v_y}^{v_x}e^{-2(1-\theta)v_x-2\theta v'}e^{v'}\dd v'\le v_x^Ce^{-2v_y}e^{-\min(1,2-2\theta)v_x}.
\]
By Bernstein's inequality it differs from its mean by at most $e^{-cv_x}e^{-v_y}$, outside an event of probability $\exp(-e^{cv_x})$. By the Mecke formula for pairs of points this holds for all pairs $x\succ y$ at once, since the mean number of pairs $x\succ y$ with $y$ a target and $v_x\in[j,j+1]$ is at most $e^{Cj}$. Replacing $\tilde Q(x,\cdot)$ by the true transition probabilities changes it by at most $e^{-cv_x}e^{-v_y}$ more, and changes the term $\tilde Q(x,y)$ by at most $e^{-cv_y}v_x^Ce^{-v_y}e^{-(1-\theta)(v_x-v_y)}$ if $v_y\ge\alpha v_x$; if $v_y<\alpha v_x$, where $\tilde Q(x,y)=0$, the true transition probability is at most $e^{-cv_x}e^{-v_y}$. So $f$ satisfies the equation of $g(\cdot\to y)$ up to these errors. We sum the errors along the lineage of $x$, which visits a bounded mean number of events per unit of level; this gives~\eqref{eq:gg}. We add its validity to the good event.

\emph{A local limit theorem.} Let $\delta>0$. Uniformly for $u_0\le v_y\le2u_0$, $\abs{q_y}\le2\blur$ and $\blur(v_y,v_x)\ge\delta\blur$,
\begin{equation}\label{eq:llt}
e^{v_y}\,\tilde g(x\to y)=\frac{1-\theta}{d+1}\,\mathsf g_{\blur(v_y,v_x)}(q_y-q_x)+o(\blur^{-d/2}).
\end{equation}
In its proof constants may also depend on $\delta$. The idea is that, given its levels, the chain has independent steps that are uniform in balls, so that its displacement has a radial log-concave density. For such densities the central limit theorem is a uniform statement.

\emph{(i) Radial log-concave densities.} Let $f$ be a radial log-concave probability density on $\R^d$ with covariance $T I$. It is nonincreasing in $\abs q$, and
\begin{equation}\label{eq:radial}
f\le f(0)\le C_dT^{-d/2}.
\end{equation}
Indeed, let $r_0$ be the supremum of the $\abs q$ with $f(q)\ge f(0)/e$. Then $1\ge cf(0)r_0^d$, and by concavity $f(q)\le f(0)e^{-\abs q/r_0}$ for $\abs q>r_0$, so $dT=\int\abs q^2f\le Cf(0)r_0^{d+2}\le Cf(0)^{-2/d}$. Moreover, for every $\eta>0$ there is $\kappa>0$ such that, if $f$ is the density of $\sum_ih_iU_i$, a finite sum with independent $U_i$ that are uniform in the unit ball, and $\sum_ih_i^4\le\kappa T^2$, then
\begin{equation}\label{eq:radialclt}
\sup_q\bigl|T^{d/2}f(\sqrt T\,q)-\mathsf g(q)\bigr|\le\eta,
\end{equation}
where $\mathsf g$ is the standard Gaussian density. Here $T=\frac1{d+2}\sum_ih_i^2$, and $f$ is radial and log-concave because convolutions of log-concave functions are log-concave~\cite[Proposition~3.5]{SaumardWellner}. If the claim fails, there are such sums with $T=1$, $\sum h_i^4\to0$ and a distance larger than $\eta$. Their numbers of terms tend to infinity, so their densities $f_n$ are continuous, and by Lyapunov's theorem their laws converge to the Gaussian one. For $\abs q>0$, comparing $f_n(q)$ with its means over thin shells on both sides of $q$, we get $f_n(q)\to\mathsf g(q)$. At $0$ we have $f_n(0)\ge f_n(q)$ and $f_n(q)^2\ge f_n(0)f_n(2q)$; let $n\to\infty$ and then $q\to0$. Pointwise convergence of monotone functions of $\abs q\in[0,\infty]$ to a continuous limit is uniform, a contradiction.

\emph{(ii) The levels alone.} The levels of the chain are themselves a Markov chain. Let $p_v(r)$ be the density of its gap $r$ from the level $v$, and let $p(r)=\frac{(1-\theta)^{d+1}}{d!}\,r^de^{-(1-\theta)r}$. The estimates of the first proof give, for all $v\ge u_0$,
\begin{equation}\label{eq:gap}
p_v(r)\le C\,r^de^{-(1-\theta)r},\qquad\sup_r\abs{p_v(r)-p(r)}+\int_0^\infty\abs{p_v(r)-p(r)}\dd r\le\frac Cv .
\end{equation}
Let $\rho_v(s)$ be the density at $s$ of the levels visited by the chain after its start at $v>s$, where $s\ge u_0$, and $\rho(t)$ the same density at distance $t$ for the renewal process with gaps of density $p$. Splitting according to the last level visited above $s$, and using that the mean number of visits in $[s+n,s+n+1]$ is at most $C$, we get
\begin{equation}\label{eq:rhobound}
\rho_v(s)\le C\sum_{n\ge0}(1+n)^de^{-(1-\theta)n}\le C ,\qquad\rho(t)\le C .
\end{equation}
Now let $v-s\le\sqrt{u_0}$, and let $P$ and $P^\circ$ be the two transition operators on bounded functions on $[s,v]$, killed below $s$. A gap is at least $1$ with probability bounded below, so the number of steps before the killing has an exponential tail, uniformly on this bounded interval, and the series $\sum_nP^n$ and $\sum_n(P^\circ)^n$ converge in norm. Their sums are $(1-P)^{-1}$ and $(1-P^\circ)^{-1}$, and
\[
(1-P)^{-1}-(1-P^\circ)^{-1}=(1-P)^{-1}(P-P^\circ)(1-P^\circ)^{-1}.
\]
The densities of arrival are taken in the version given at every $s$ by the last step, that is, by the mean of $p_{v_i}(v_i-s)$ summed over the visited levels $v_i>s$, and in the same way for $p$. Expanding the difference according to the step at which $p_{v_i}$ is replaced by $p$, we get from~\eqref{eq:gap} and~\eqref{eq:rhobound}
\begin{equation}\label{eq:renewal}
\begin{aligned}
\abs{\rho_v(s)-\rho(v-s)}&\le\EE\sum_{i:\,v_i>s}\Bigl(\abs{p_{v_i}-p}(v_i-s)\\
&\qquad\qquad{}+\int\abs{p_{v_i}-p}(r)\,\rho(v_i-r-s)\dd r\Bigr)\\
&\le\frac C{u_0}\bigl(1+\sqrt{u_0}\bigr),
\end{aligned}
\end{equation}
where $\rho(t)=0$ for $t<0$. By the renewal theorem $\rho(t)\to\frac{1-\theta}{d+1}$ as $t\to\infty$.

\emph{(iii) The measure on chains of levels.} Let $s=v_y$ and $v=v_x$. As $\blur(s,v)\ge\delta\blur$ and $\ell^2\le C\blur/u_0$ at levels at least $u_0$, we have $v-s\ge cu_0$. For a chain of levels $\mathsf c=(v=v_0>v_1>\dots>v_k=s)$ let $h_i$ be the radius $h_{v_i}(v_i-v_{i+1})$ of the ball for the step from $v_i$, let $T_{\mathsf c}=\frac1{d+2}\sum_{i<k}h_i^2$, and let $f_{\mathsf c}$ be the density of the sum of the steps. Let $\mu_s$ be the measure on the chains that visit $s$, with the density $p_{v_{k-1}}(v_{k-1}-s)$ for the last gap; its mass is $\rho_v(s)\le C$. Then
\begin{equation}\label{eq:mixchains}
e^{v_y}\,\tilde g(x\to y)=\int f_{\mathsf c}(q_y-q_x)\dd\mu_s(\mathsf c).
\end{equation}
Let $v_*$ be the first level of the chain below $s+\sqrt{u_0}$. A chain with $v_*<s+\frac12\sqrt{u_0}$ has a gap that starts in $[s+\sqrt{u_0}+n,s+\sqrt{u_0}+n+1]$ for some $n\ge0$ and is longer than $\frac12\sqrt{u_0}+n$. Each of these intervals is visited at most $C$ times in mean, so by~\eqref{eq:gap} and~\eqref{eq:rhobound} such chains have probability and $\mu_s$-mass at most $Ce^{-c\sqrt{u_0}}$. For the others~\eqref{eq:renewal} and the renewal theorem give $\rho_{v_*}(s)=\frac{1-\theta}{d+1}+o(1)$. So, uniformly for functions $0\le\Phi\le1$ of the chain down to $v_*$,
\begin{equation}\label{eq:mus}
\int\Phi\dd\mu_s=\frac{1-\theta}{d+1}\,\EE\,\Phi+o(1),
\end{equation}
where $\EE$ refers to the free chain of levels started at $v$.

\emph{(iv) The variance is nearly deterministic.} The estimates~\eqref{eq:step1} and~\eqref{eq:step2} hold for the chain in the continuum at all levels above $u_0$. Consider the sums over the steps down to $v_*$. First, $\EE\sum h_i^4\le C\,\EE\sum\ell(v_i)^4\le C\int_{u_0}^\infty\ell^4\dd v\le C\blur^2/u_0$. Second, given $v_i$, the means of $\frac1{d+2}h_i^2$ and of $\frac1{1-\theta}\blur(v_{i+1},v_i)$ differ by at most $C\ell(v_i)^2/v_i$, as in~\eqref{eq:clock}, and the sum of these errors has mean at most $C\blur/u_0$. Third, the martingale formed by the deviations of the differences from their means has variance at most $C\,\EE\sum\ell(v_i)^4\le C\blur^2/u_0$. After $v_*$ the chain adds at most $(\ell_0\sqrt{u_0})^2=o(\blur)$ to $T_{\mathsf c}$ and at most $\ell_0^4u_0^2=o(\blur^2)$ to $\sum h_i^4$, and $\blur(s,v_*)\le C\blur/\sqrt{u_0}$. So by~\eqref{eq:mus}, for every $\epsilon>0$ the set
\[
\mathcal G=\Bigl\{\Bigl|T_{\mathsf c}-\frac{\blur(s,v)}{1-\theta}\Bigr|\le\epsilon\blur,\ \ \sum_ih_i^4\le\epsilon\blur^2\Bigr\}
\]
has $\mu_s(\mathcal G^c)\to0$, uniformly. As $\blur(s,v)\ge\delta\blur$, on $\mathcal G$ the bound~\eqref{eq:radialclt} and the continuity of the Gaussian density in its variance give $\abs{f_{\mathsf c}-\mathsf g_{\blur(s,v)}}\le o_\epsilon(1)\blur^{-d/2}$ everywhere, where $o_\epsilon(1)\to0$ as $\epsilon\to0$. For a constant $c_2>0$, on $\mathcal G^c\cap\{T_{\mathsf c}\ge c_2\blur\}$ we have $f_{\mathsf c}\le C\blur^{-d/2}$ by~\eqref{eq:radial}, so this part contributes $o(\blur^{-d/2})$ to~\eqref{eq:mixchains}.

\emph{(v) Small variances.} It remains to bound the part with $T_{\mathsf c}<c_2\blur$. The maximum of a convolution is at most that of each factor. The last step starts below the level $s/\alpha$, where $\ell\ge u_0^{-C}$, so $f_{\mathsf c}\le u_0^Cr^{-d}$ with $r=v_{k-1}-s$, and the factor $r^d$ in~\eqref{eq:gap} compensates $r^{-d}$. With $T_i=\frac1{d+2}\sum_{j<i}h_j^2$, which is nondecreasing in $i$ and at most $T_{\mathsf c}$,
\[
\int_{T_{\mathsf c}<c_2\blur}f_{\mathsf c}(0)\dd\mu_s\le u_0^C\sum_{n\ge0}e^{-(1-\theta)n}\,\EE\,\#\{i:\ v_i\in[s+n,s+n+1],\ T_i<c_2\blur\}.
\]
Let $c_3>0$ be small. The terms with $n+1>c_3u_0$ have a sum at most $Ce^{-cu_0}$. For the others let $\iota$ be the first index with $v_\iota\le s+n+1$; only the case $v_\iota\ge s+n$ matters, since otherwise the interval is never visited. As $T_i\ge T_\iota$ for the later visits to this interval, the mean number is at most $C\,\PP(T_\iota<c_2\blur)$. Let $\Lambda=\kappa u_0/\blur$ with a small constant $\kappa$, and $\mathsf a=\Lambda\ell^2$, which is at most $C\kappa$ at the levels considered. Then for a small constant $c_1$
\[
N_i=\exp\Bigl(c_1\int_{v_i}^v\mathsf a\dd v'-\Lambda\sum_{j<i}h_j^2\Bigr),
\]
stopped at the index $\iota$, is a supermartingale. Indeed, let $i<\iota$, so that $v_i>s+n+1>u_0$. As $1\le r\le2$ has a probability bounded below, $\EE_i(1-e^{-\Lambda h_i^2})\ge c\,\mathsf a(v_i)$. A step of length $r\le(1-\alpha)v_i$ adds at most $C'r\,\mathsf a(v_i)$ to the integral, by the bound on $\dd\log\ell/\dd v$, and $\EE_i(e^{c_1C'r\mathsf a(v_i)}-1)\le C''c_1\mathsf a(v_i)$. Since $e^{a-b}\le e^a-(1-e^{-b})$ for $a,b\ge0$, the claim follows if $c_1C''\le c$. If $c_3$ is small, $\blur(s+n+1,v)\ge\delta\blur-C(n+1)\blur/u_0\ge\frac\delta2\blur$, and $\EE[N_\iota;\iota<\infty]\le N_0=1$ gives, with $c_2=c_1\delta/(4(d+2))$,
\[
\PP(T_\iota<c_2\blur)\le\exp\bigl((d+2)c_2\Lambda\blur-\tfrac12c_1\delta\Lambda\blur\bigr)=\exp\bigl(-\tfrac14c_1\delta\kappa u_0\bigr).
\]
So this part contributes at most $u_0^Ce^{-cu_0}=o(\blur^{-d/2})$, since $u_0=\blur^{3/10}$. By~\eqref{eq:mus} with $\Phi=1$ the mass of $\mu_s$ is $\frac{1-\theta}{d+1}+o(1)$. Let $\epsilon\to0$: this proves~\eqref{eq:llt}.

\emph{Passing through an early birth.} Let $y\in X$ with $-u_0\le v_y\le\alpha u_0$ and $\abs{q_y}\le\blur$, and let $x_0\in X$ with $\blur(v_{x_0},\infty)\le(1-\delta)\blur$ and $x_0$ admissible. Decompose the lineage of $x_0$ according to its first event $x'$ of level at most $u_0$ and the event $x$ before it:
\[
g(x_0\to y)=\sum_{x'\succeq y,\ v_{x'}\le u_0}\PP_X(y\in\text{lineage of }x')\,n(x')^{-\theta}\sum_{x\succ x',\ v_x>u_0}\frac{g(x_0\to x)}{\Sigma(x)},
\]
where the lineage of $x'$ includes $x'$ itself. All $x$ in the inner sum are targets, because $\abs{q_x}\le\blur+\ell_0(v_x+u_0)$. We have $v_{x_0}>2u_0$, since $\delta\blur\le\blur(0,v_{x_0})\le\ell_0^2v_{x_0}$. The events $x$ with $v_x>2u_0$, including $x_0$ itself, contribute to the inner sum at most the mean of $\sum_i1/\Sigma(y_i)$ over the events $y_i\succ x'$ of the lineage of $x_0$ with these levels, which is at most $u_0^Ce^{-2(1-\theta)u_0}$. For the others $\abs{q_x-q_y}\le3\ell_0u_0=o(\sqrt\blur)$ and $\blur(v_x,v_{x_0})=\blur(0,v_{x_0})+o(\blur)$, so by~\eqref{eq:gg} and~\eqref{eq:llt}
\[
g(x_0\to x)=e^{-v_x}\Bigl(\frac{1-\theta}{d+1}\,\mathsf g_{\blur(0,v_{x_0})}(q_y-q_{x_0})+o(\blur^{-d/2})\Bigr).
\]
By the last property of the good event, the sum of $e^{-v_x}/\Sigma(x)$ over $x\succ x'$ with $u_0<v_x\le2u_0$ is at least $u_0^{-C}e^{-(1-\theta)u_0}$, and the contribution of the higher levels is at most $u_0^Ce^{-(1-\theta)u_0}=o(\blur^{-d/2})$ times this sum. Put
\[
\Psi(y)=\frac{1-\theta}{d+1}\sum_{\substack{x'\succeq y\\v_{x'}\le u_0}}\PP_X(y\in\text{lineage of }x')\,n(x')^{-\theta}\sum_{\substack{x\succ x'\\u_0<v_x\le2u_0}}\frac{e^{-v_x}}{\Sigma(x)}>0,
\]
which does not depend on $x_0$. Then
\begin{equation}\label{eq:pass}
g(x_0\to y)=\Psi(y)\bigl(\mathsf g_{\blur(0,v_{x_0})}(q_y-q_{x_0})+o(\blur^{-d/2})\bigr)
\end{equation}
uniformly in $x_0$.

\emph{Conclusion.} By Theorem~\ref{thm:firstbirths} the vectors $q_j/\sqrt\blur$, $j\le m$, converge to independent copies of $\sqrt2\,\mathsf Z$. So with probability close to one $\abs{q_j}\le R\sqrt\blur$ for a large constant $R$, and then $y=q_j$ has $v_y\ge-u_0$; as it has at most $j$ predecessors, \eqref{eq:npast} gives $v_y\le\alpha u_0$ if $\blur$ is large. (We write $q_j$ for the event and for its position.) Let $x$ be uniform among the first $\lfloor e^w\rfloor$ births. Call $x$ \emph{typical} if $v_x\ge w/2$ and $\abs{q_x}\le1$. As $w\to\infty$ with $X$ and the births fixed, the proportion of the $x$ that are not typical tends to $0$, as in the first proof. As $\Psi(q_j)>0$ does not depend on $w$, we may take $w(X,q_1,\dots)$ so large that for all $w$ beyond it this proportion is at most $\blur^{-1}\min(1,\Psi(q_j)\blur^{-d/2})$ for every $j\le m$, and that typical $x$ are admissible with $\blur(v_x,\infty)\le1$. For typical $x$, \eqref{eq:pass} gives $g(x\to y)=\Psi(y)(\mathsf g_\blur(q_y)+o(\blur^{-d/2}))$. As $g\le1$, the others change the mean over $x$ by $o(\Psi(y)\blur^{-d/2})$ only, and
\[
\EE_X\,g(x\to y)=\Psi(y)\bigl(\mathsf g_\blur(q_y)+o(\blur^{-d/2})\bigr),
\]
where $\mathsf g_\blur(q_y)\ge c_R\blur^{-d/2}$. So the start is typical with probability tending to one, both under the unconditioned and under the conditioned law.

Fix $\tau_0<1$. Let $x_0$ be the first event of the lineage with $\blur(v_{x_0},\infty)>\tau_0\blur$ and put $\mathsf t=\blur(v_{x_0},\infty)/\blur>\tau_0$. Let $\delta=\frac12(1-\tau_0)$, and let $\mathcal G$ be the set of lineages with a typical start for which $x_0$ exists, $x_0$ is admissible and $\mathsf t\le1-\delta$. On $\mathcal G$ the event $y$ is not visited before $x_0$, since $v_{x_0}>2u_0>v_y$. So by the Markov property the law of the lineage up to $x_0$, conditioned to contain $y$, has on $\mathcal G$ with respect to the unconditioned law the density
\begin{equation}\label{eq:density}
\begin{aligned}
\frac{g(x_0\to y)}{\EE_X\,g(x\to y)}&=\frac{\mathsf g_{(1-\mathsf t)\blur}(q_y-q_{x_0})+o(\blur^{-d/2})}{\mathsf g_{\blur}(q_y)+o(\blur^{-d/2})}\\
&=F\Bigl(\mathsf t,\frac{q_{x_0}}{\sqrt\blur},\frac{q_y}{\sqrt\blur}\Bigr)+o(1),\qquad F(t,p,q)=\frac{\mathsf g_{1-t}(q-p)}{\mathsf g_1(q)} .
\end{aligned}
\end{equation}
The function $F$ is bounded and uniformly continuous for $t\le1-\delta$, $\abs q\le R$ and $p\in\R^d$. The random time $\mathsf t$ may exceed $\tau_0$ by a fixed amount, but rarely: we use the proof of Theorem~\ref{thm:lineages} down to the level $u_0$ with $\blur$ in place of $\sigma$, the levels with $\tau\le\tau_0$ being far above $u_0$. It shows that under the unconditioned law the lineage on the scale $\sqrt\blur$ converges to $W/\sqrt{1-\theta}$, and that the overshoot satisfies $\mathsf t\to\tau_0$ in probability, because the squares of the increments of the clock have a sum of mean at most $C\blur^2/u_0$. In particular $\mathcal G$ has unconditioned probability tending to one. Let $\Phi$ be a bounded continuous function of the path on $[0,\tau_0]$. As $F$ is bounded on $\mathcal G$, the integral over $\mathcal G$ of $\Phi$ times the density~\eqref{eq:density} differs by $o(1)$, uniformly in $\abs{q_y}\le R\sqrt\blur$, from
\[
\EE\Bigl[\Phi\Bigl(\frac W{\sqrt{1-\theta}}\Bigr)F\Bigl(\tau_0,\frac{W(\tau_0)}{\sqrt{1-\theta}},\frac{q_y}{\sqrt\blur}\Bigr)\Bigr].
\]
This is the mean of $\Phi$ under the law of $W/\sqrt{1-\theta}$ conditioned to be at $q_y/\sqrt\blur$ at time $1$. For $\Phi=1$ it equals $1$, so $\mathcal G$ has conditioned probability $1-o(1)$ and the complement of $\mathcal G$ may be neglected under the conditioned law too. Hence the conditioned lineage on $[0,\tau_0]$ has the limit $\tau q_y/\sqrt\blur$ plus a bridge $\frac1{\sqrt{1-\theta}}(W(\tau)-\tau W(1))$. (The value at $\tau_0$ itself is the position of $x_0$, and the convention of the root plays no role here.) Given $X$ and the births the lines $L_1,\dots,L_m$ are independent, and the limit laws depend continuously on the end points $q_j/\sqrt\blur$, which are asymptotically independent. Averaging over $X$ and the births gives the theorem. The last assertion follows from the formula for the covariance.
\end{proof}

\section{Scalar fields at the threshold: the proof of Proposition~\ref{prop:slope}, and beyond}\label{app:potentials}
We first prove Proposition~\ref{prop:slope}, and then examine other potentials and fluids at the threshold.

\begin{proof}[Proof of Proposition~\ref{prop:slope}]
The equations are $\frac12d(d-1)H^2=\frac12\dot\phi^2+U+\sum\rho_i$, $(d-1)\dot H=-\dot\phi^2-\sum(1+w_i)\rho_i$ and $\ddot\phi+dH\dot\phi=\lambda U$, with $\rho_i$ proportional to $a^{-d(1+w_i)}$. As $U>0$, $H$ never vanishes, and it is nonincreasing. Let $N=\log a$. As $\abs{\dd\phi/\dd N}\le\sqrt{d(d-1)}$, a bounded $N$ would keep $U$, and then $H$, away from zero. So $N\to\infty$.

\emph{Below the threshold.} Let $u_*=\lambda(d-1)/2$ and $g=a^dH$. Then $\dot g=a^d(2U+\sum(1-w_i)\rho_i)/(d-1)\ge0$, and
\[
\frac{\dd}{\dd t}\bigl[a^d(\dot\phi-u_*H)\bigr]=-\frac\lambda2a^d\sum(1-w_i)\rho_i\le0 .
\]
\begin{sloppypar}So $\dd\phi/\dd N\le u_*+C/g$. Moreover $g\to\infty$. Otherwise $\int a^dU\dd t<\infty$, whereas $\abs{\dd\phi/\dd N}\le\sqrt{d(d-1)}$ gives $\int a^dU\dd t=\int a^{2d}U g^{-1}\dd N\ge c\int\exp\bigl((2d-\lambda\sqrt{d(d-1)})N\bigr)\dd N=\infty$, since $\lambda\sqrt{d(d-1)}<2\sqrt d$. Hence $U\ge a^{-\lambda u_*-o(1)}$ and $\dot a^2\ge ca^2U\ge a^{2(1-\lambda^2/\lambda_c^2)-o(1)}$. The exponent is positive, so $\int\dd a/(a\dot a)<\infty$. This is an event horizon, and $V\to\infty$. Theorem~\ref{thm:threshold}(2) applies.\end{sloppypar}

\emph{At the threshold and above.} Put $s=(d-1)^{-1/2}\dd\phi/\dd N$, $f=2\sum\rho_i/(d(d-1)H^2)$, $\epsilon=-\dot H/H^2$ and $\theta=\lambda/\lambda_c\ge1$, and let a prime denote $\dd/\dd N$ in this proof. Then $(\log\dot a)'=1-\epsilon\le1-s^2-f$, since $1+w_i>2/d$, and
\[
s'=-(d-\epsilon)s+\theta\bigl(d(1-f)-s^2\bigr),\qquad d(1-f)-s^2>0,\qquad\epsilon\le s^2+df\le d .
\]
Let $h$ be the locally Lipschitz function with $h(0)=0$ and derivative $1/d$ for $s<0$, $(1+s)/(d-s^2)$ for $0<s<1$, and $0$ for $s>1$. It is bounded on $\abs s\le\sqrt d$. Let $\Lambda=\log\dot a-h(s)$. The following inequalities hold for almost every $N$; on the set where $s=1$ we have $s'=0$ almost everywhere. If $s\ge1$, $\Lambda'\le0$. If $s<0$, $s'\ge d(1-f)-s^2\ge d(1-s^2-f)\ge d(\log\dot a)'$, so $\Lambda'\le0$. If $0\le s<1$, then $s'\ge(1-s)(d-s^2)-f(d-s)$ and
\[
\Lambda'\le1-s^2-f-(1-s^2)+f\,\frac{(d-s)(1+s)}{d-s^2}=f\,\frac{(d-1)s}{d-s^2}\le f .
\]
Finally $f\dot a^2\le Ca^{-\delta}$ with $\delta=\min_id(1+w_i)-2>0$ (any $\delta>0$ if there is no fluid). Hence $(e^{2\Lambda})'\le Ce^{-\delta N}$, so $\Lambda$ and $\dot a$ are bounded above. Theorem~\ref{thm:nobirth} applies.
\end{proof}

In the rest of this appendix $N$ is the number of e-folds and $\theta$ a normalized slope, as in the proof of Proposition~\ref{prop:slope}, where $\theta$ was constant. The setting is that of the proposition: $8\pi G=1$, spatially flat space of dimension $d\ge2$, a canonical field $\phi$ of potential $\mathcal U$, and finitely many fluids without interaction, of constant equations of state $w_i$ and densities $\rho_i\ge0$ proportional to $a^{-d(1+w_i)}$. Put $\lambda_c=2/\sqrt{d-1}$, $N=\log a$ (not to be confused with $N_t$), $'=\dd/\dd N$, and
\[
\begin{gathered}
s=\frac{\phi'}{\sqrt{d-1}},\qquad f_i=\frac{2\rho_i}{d(d-1)H^2},\qquad f=\sum f_i,\\
\Omega=\frac{2\,\mathcal U}{d(d-1)H^2},\qquad\epsilon=-\frac{\dot H}{H^2},\qquad\theta=-\frac1{\lambda_c}\frac{\dd\log\mathcal U}{\dd\phi}.
\end{gathered}
\]
The field equations become
\begin{equation}\label{eq:field}
\begin{gathered}
s^2+d\Omega+df=d,\qquad\epsilon=s^2+\frac d2\sum(1+w_i)f_i,\qquad s'=-(d-\epsilon)s+\theta d\Omega,\\
\Omega'=2(\epsilon-\theta s)\Omega,\qquad f_i'=\bigl(2\epsilon-d(1+w_i)\bigr)f_i,\qquad(\log\dot a)'=1-\epsilon .
\end{gathered}
\end{equation}
For $w_i\le1$ we have $\epsilon\le d$. As in Proposition~\ref{prop:slope}, if the universe is expanding at one time and $t$ ranges over $(0,\infty)$, then $N\to\infty$.

\needspace{11\baselineskip}
\subsection{Exponentials times a power}
\begin{proposition}\label{prop:logpotential}
Let $d\ge2$, let $\mathcal U\in C^2(\R)$ with $\mathcal U>0$, $\dd\mathcal U/\dd\phi<0$ and
\[
\mathcal U(\phi)=\mathcal U_0\,\phi^pe^{-\lambda_c\phi}\qquad\text{for large }\phi,\qquad p\in\R,\ \mathcal U_0>0,
\]
and let $w_i\in(-1+\frac2d,1]$. Suppose that the universe is expanding at one time, that $t$ ranges over $(0,\infty)$ and that causal pasts have finite volume. There is $C_1>0$ with
\[
\dot a\sim C_1(\log a)^p .
\]
Almost surely $X$ carries an order-invariant measure if and only if $p>\frac12$. There is an event horizon if and only if $p>1$.
\end{proposition}
So the interval between the two criteria, which exact exponentials do not visit, is visited by potentials with a power of the field in front. One has $\dd\log\mathcal U/\dd\phi\to-\lambda_c$ for all $p$: at the critical slope the slope alone does not decide. Potentials of this form go back to Barrow~\cite{Barrow93}. For $p=1$, $a$ is of order $t\log t$ and there is no horizon, as Andriot noted for this expansion~\cite[(3.19)]{Andriot26}. For every $p$ we have $\ddot a\to0$. With $p>1$ this gives, for a field with a potential, what Andriot observed there on powers $t^{1+\varepsilon}$ with $0<\varepsilon<1$: an acceleration that tends to zero does not exclude a horizon, contrary to a remark of Boya, Per and Segu\'i~\cite[Section~3.3, after Eq.~(32)]{BoyaPerSegui}.
\begin{proof}
\emph{The field runs to infinity.} If $s\le0$ then $s'\ge\theta d\Omega>0$. So if $s$ is positive once, it remains so. Suppose that $s\le0$ for all large $N$. Then $\Omega'\ge0$ and $\Omega\le1$, so $\int(\epsilon-\theta s)\dd N<\infty$, where both terms are nonnegative, and $\int\epsilon\,\dd N<\infty$. From $\abs s'\le-(d-\epsilon)\abs s$ we see that $\abs s$ decays exponentially, so $\phi$ converges to a finite limit. Then $\theta$ is bounded below, $s'\ge c>0$, which is absurd. So $s>0$ for large $N$ and $\phi$ increases. If it had a finite limit, then $\int s\,\dd N<\infty$, $\theta$ would be bounded above and below, $\log\Omega\ge2\int(\epsilon-\theta s)\dd N-C$ would be bounded below, and then, as $\Omega\le1$, $\int\epsilon\,\dd N<\infty$; but $s'\ge-ds+c$ with $c>0$ makes $\int s\,\dd N$ infinite. So $\phi\to\infty$, and
\[
\theta=1-\frac p{\lambda_c\phi}\longrightarrow1 .
\]
\emph{Fluids are negligible.} Averages are over $[N_0,N]$, as $N\to\infty$. Since $\log\Omega\le0$, $\int\epsilon\le\int\theta s+C$, so the average of $\epsilon$ is at most that of $s$ up to $o(1)$. As $\epsilon\ge s^2$, the average $\bar s$ satisfies $\bar s^2\le\bar s+o(1)$, so $\bar s\le1+o(1)$, and so is the average of $\epsilon$. With $\delta=\min_id(1+w_i)-2>0$ (any $\delta>0$ if there is no fluid), $f_i\le Ce^{(2+o(1))N-(2+\delta)N}$, so $f=O(e^{-\delta N/2})$.

\emph{The field approaches scaling.} By~\eqref{eq:field},
\begin{equation}\label{eq:s}
s'=(d-s^2)(\theta-s)+O(f).
\end{equation}
Let $0<\kappa<\frac14$. If $s\ge1+\kappa$ for all large $N$, then $\Omega'\ge2(s^2-\theta s)\Omega\ge\kappa\Omega$ eventually and $\Omega$ is unbounded, which is absurd. So $s<1+\kappa$ at arbitrarily late times. At $s=1+\kappa$ the right side of~\eqref{eq:s} is negative for large $N$, because $(1+\kappa)^2<2\le d$. Hence $s\le1+\kappa$ from some time on. Where $0<s\le1-\kappa$, $s'\ge(d-1)\kappa/2$ for large $N$, so eventually $s\ge1-\kappa$. Thus $s\to1$.

\emph{Second order.} Put $u=\frac12\lambda_c\phi=\phi/\sqrt{d-1}$, so that $u'=s\to1$, $u\sim N$, $\theta=1-p/(2u)$ and $\theta'=O(N^{-2})$. By~\eqref{eq:s}, $z=s-\theta$ satisfies $z'=-(d-1+o(1))z+O(N^{-2})$, hence $z=O(N^{-2})$ and $s=1-p/(2u)+O(N^{-2})$. Then $u'=1+O(1/N)$, $u=N+O(\log N)$, and
\[
(\log\dot a)'=1-s^2+O(f)=\frac pu+O(N^{-2})=\frac pN+O\Bigl(\frac{\log N}{N^2}\Bigr).
\]
The error is integrable, and $\dot a\sim C_1N^p$.

\emph{Conclusion.} $\dd V=a^d\dd a/\dot a$ gives $V\to\infty$. If $p\le0$, $\dot a$ is bounded, and Theorem~\ref{thm:nobirth} applies; $\int\dd\eta=\int\dd N/\dot a=\infty$. If $p>0$, the hypotheses of Lemma~\ref{lem:reading} hold. The expansion is nearly linear at late times, and $\blur<\infty$ if and only if $\int^\infty N^{-2p}\dd N<\infty$. Apply Theorem~\ref{thm:threshold}(1). A horizon means $\int^\infty N^{-p}\dd N<\infty$.
\end{proof}

\subsection{Fluids at the edge}
A fluid with $w=-1+\frac2d$ has density $\rho=Ka^{-2}$. This is the term that spatial curvature would add to the equations; here space is flat.

\begin{proposition}\label{prop:edge}
Let $d\ge2$ and $\mathcal U=\mathcal U_0e^{-\lambda\phi}$, $\mathcal U_0>0$, $\lambda\ge0$. In Proposition~\ref{prop:slope} one can allow all $w_i\in[-1+\frac2d,1]$: under the other hypotheses made there, almost surely $X$ carries an order-invariant measure if and only if $\lambda<\lambda_c$, and this is also the condition for an event horizon. For $\lambda\ge\lambda_c$ the derivative $\dot a$ is bounded at late times, with one exception: if $\lambda=\lambda_c$ and the fluids with $w_i=-1+\frac2d$ have total density $Ka^{-2}$ with $K>0$, then
\[
\dot a^2\sim\frac{4K}{d(d-1)}\log a .
\]
\end{proposition}
In the exceptional case $a$ is of the order of $t(\log t)^{1/2}$, exactly the critical expansion for births one at a time, and on the side where there is none. The degeneracy at this slope is classical~\cite{ColeyIvdH}, and for $d=3$ and the field alone with curvature the reduced equation $W'=-2W^2+\cdots$ on the center manifold, whose integration gives the logarithm, is due to Cotsakis~\cite[(6.36) and (6.97)]{Cotsakis26}.
\begin{proof}
\emph{The subcritical case, $\lambda<\lambda_c$.} The proof in Proposition~\ref{prop:slope} uses only $w_i\le1$ and $2d-\lambda\sqrt{d(d-1)}>2d-2\sqrt d>0$.

Let $\theta=\lambda/\lambda_c\ge1$, now a constant. As $1+w_i\ge2/d$, $\epsilon\ge s^2+f$. Let $Ka^{-2}$ be the total density of the fluids with $w_i=-1+\frac2d$. If $K=0$, the proof in Proposition~\ref{prop:slope} applies for $d\ge2$. Let $K>0$ and let $f_0=\kappa_0\dot a^{-2}$, $\kappa_0=2K/(d(d-1))$, be the sum of their terms $f_i$; the others satisfy $f_i\le Ce^{-\delta N}f_0$ with $\delta>0$. So $f=f_0(1+O(e^{-\delta N}))$.

\emph{$\lambda>\lambda_c$.} Let $h$ be the function in the proof of Proposition~\ref{prop:slope}, which is bounded on $\abs s\le\sqrt d$, with $h(0)=0$ and derivative $\frac1d$ for $s<0$, $(1+s)/(d-s^2)$ for $0<s<1$ and $0$ for $s>1$, and $\Lambda=\log\dot a-h(s)$. For $s\ge1$, $\Lambda'\le1-s^2-f\le0$. For $s<0$, $s'\ge\theta d\Omega\ge d\Omega=d-s^2-df$ and $\Lambda'\le1-s^2-f-(1-s^2/d-f)\le0$. For $0\le s<1$ the computation there, with the additional term $(\theta-1)d\Omega$ in $s'$, gives
\[
\Lambda'\le f\,\frac{(d-1)s}{d-s^2}-(\theta-1)\,\frac{d(1+s)}{d-s^2}\,\Omega\le f-(\theta-1)\Omega ,
\]
and $\Omega=1-s^2/d-f\ge\frac12-f$. So $\Lambda'>0$ is possible only if $\theta f>(\theta-1)/2$, that is, where $\dot a$ is below some constant. As $h$ is bounded, $\Lambda$ is bounded above, and so is $\dot a$. Theorem~\ref{thm:nobirth} applies, and there is no horizon.

\emph{$\lambda=\lambda_c$.} Now $\theta=1$. If $s\le0$ for all $N$, then $\Omega'\ge0$ and $s'\ge d\Omega\ge c>0$, which is absurd; and $s$ remains positive once it is. For $s\ge1$, \eqref{eq:field} gives
\[
s'\le-(d-\epsilon)+d-df-s^2=-\frac d2\sum(1-w_i)f_i\le-(d-1)f_0<0 .
\]
So $s$ remains below $1$ once it is. If $s\ge1$ for all $N$, then $s$ decreases to a limit $s_\infty\ge1$ and $\int f_0\dd N<\infty$. If $s_\infty>1$, $\Omega'\ge2(s^2-s)\Omega$ makes $\Omega$ unbounded. If $s_\infty=1$, $(\log\dot a)'\le1-s^2\le0$ makes $\dot a$ bounded and $f_0$ bounded below, so $\int f_0\dd N=\infty$. Both are absurd. So $0<s<1$ for large $N$.

Let $q=f_0/\Omega$. By~\eqref{eq:field} $(\log q)'=-2(1-s)<0$, so $q$ decreases to some $q_\infty\ge0$. Suppose $q_\infty>0$. Then $\int(1-s)\dd N<\infty$, and as $s'$ is bounded, $s\to1$. From $\Omega+f=1-s^2/d$ we get $f_0\to c>0$, and then $s'\to-(d-1)c<0$, which is absurd. So $q\to0$ and $f\to0$. By~\eqref{eq:s}, with $\theta=1$, $s\to1$.

Put $\sigma=1-s>0$. As $\frac d2(1+w_0)=1$, \eqref{eq:field} reads
\[
\begin{gathered}
\sigma'=-(d-s^2)\sigma+(d-s)f_0+O(e^{-\delta N}f_0),\\
f_0'=-2(1-\epsilon)f_0,\qquad1-\epsilon=2\sigma-\sigma^2-f_0+O(e^{-\delta N}f_0).
\end{gathered}
\]
In particular $f_0'=o(1)f_0$, and $y=\sigma/f_0$ satisfies $y'=-(d-1+o(1))y+(d-1+o(1))$. So $y\to1$, $1-\epsilon\sim f_0$, $f_0'\sim-2f_0^2$ and $f_0\sim1/(2N)$. Hence $\dot a^2=\kappa_0/f_0\sim2\kappa_0N$, as asserted. Moreover $(\log\dot a)'=1-\epsilon\sim1/(2N)$. By Lemma~\ref{lem:reading} the expansion is nearly linear at late times, and $\blur=\infty$ because $\int^\infty\dd N/\dot a^2=\infty$. By Theorem~\ref{thm:threshold}(1) there is no order-invariant measure. As $\int^\infty\dd N/\dot a=\infty$, there is no horizon. The relation $\dd t=a\,\dd N/\dot a$ gives $t\sim a/\dot a$, hence $a\sim\sqrt{2\kappa_0}\,t(\log t)^{1/2}$.
\end{proof}

\section*{Index of terms and symbols}\label{sec:index}
\addcontentsline{toc}{section}{Index of terms and symbols}
The right-hand column gives the page of the definition, which alone is binding; the words here are a reminder. Only what is used in several sections is listed.

\subsection*{Terms}
{\footnotesize\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}\setlength{\LTpre}{3pt}\setlength{\LTpost}{3pt}\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}L{92pt}L{246pt}r@{}}
\emph{barrier} & a function $\varphi_v(x)$ such that, with high probability, the first $e^v$ births, approximately, stay where $V\le e^v\varphi_v(x)$; the conditions, and what it means to be \emph{under} it, are on the later pages & \pageref{ix:phi}, \pageref{def:ceiling}, \pageref{def:under}\\
\emph{beginning} & a down-set, in general infinite, that carries no order-invariant measure & \pageref{ix:beg}\\
\emph{birth blur} & $\blur(v,w)=\int_v^w\ell(u)^2\dd u$, and $\blur=\blur(0,\infty)$; a squared comoving length & \pageref{ix:blur}\\
\emph{causal cell} & the past of an event restricted to the last unit of the level & \pageref{ix:cell}\\
\emph{defect} & mean number of events of $A_t\triangle S_t$ per unit of comoving volume, divided by $t$ & \pageref{ix:def}\\
\emph{down-set} & a set of events that contains the predecessors of its elements & \pageref{ix:down}\\
\emph{extremal} & said of an order-invariant measure that is not a nontrivial mixture of two others & \pageref{ix:ext}\\
\emph{faithful} & said of an order-invariant measure under which almost surely every event is born & \pageref{ix:faith}\\
\emph{Gibbs birth} & random finite positive times that increase along the causal order and, given $X$ and the times outside any finite set of events, are uniform there among the values that the order allows & \pageref{ix:gb}\\
\emph{Gibbs up to time $t$} & the same condition for the times that are at most $t$; used for finite approximations & \pageref{ix:upto}\\
\emph{height} & the conformal time of a point & \pageref{ix:height}\\
\emph{homogeneous} & said of a Gibbs birth: its joint law with $X$ is invariant under translations of space, and its mean number of births per unit of comoving volume before each time is finite & \pageref{ix:hom}\\
\emph{horizon} & always a cosmological event horizon, $\eta_+<\infty$ & \pageref{ix:hor}\\
\emph{initial events} & the events that replace the beginning of the sprinkling, all at or before a fixed date & \pageref{ix:init}\\
\emph{level} & $v=\log V$, used as a clock; in the lattice model, a floor of the lattice & \pageref{ix:level}, \pageref{sec:lattice}\\
\emph{limiting distribution} & limit $\beta$ of the empirical law of the positions of the first $k$ births as $k\to\infty$ & \pageref{ix:lim}\\
\emph{lineage} & an event, its parent, the parent of its parent, and so on, for a random choice of the parents & \pageref{ix:lin}\\
\emph{list} & a random sequence of births $x_1,x_2,\dots$ whose law is an order-invariant measure; it may leave events out & \pageref{ix:list}\\
\emph{nearly linear at late times} & $V\to\infty$ and $\abs{\dd\log\ell/\dd v}\le C/v$ for almost every large level $v$ & \pageref{ix:nl}\\
\emph{order-invariant measure} & law of a random sequence of distinct events in which each initial segment contains all predecessors of its elements and, given the set of the first $k$, their order is uniform among those that causality allows & \pageref{ix:oim}\\
\emph{pole} & with a horizon, the limit position $p(x)$ of the chain that starts at an event $x$ and goes on, each time, with the lowest event in the future of the last one & \pageref{ix:pole}\\
\emph{rate} & the constant $c$ such that the births before time $s$ have density $cs$ in space, for unbounded $V$; not a mean & \pageref{ix:rate}\\
\emph{slab} & the events with $V\le t$ & \pageref{ix:St}\\
\emph{sprinkling} & a Poisson process of events whose intensity is the spacetime volume & \pageref{ix:spr}\\
\emph{static space, radiation, matter} & $a=1$, $a=t^{1/2}$, $a=t^{2/3}$, in $3+1$ dimensions unless another one is named & \pageref{ix:words}\\
\emph{tame} & said of a bounded region with faces of slope at most one, over which the density varies little enough for the volume estimates & \pageref{ix:tame}\\
\emph{tilted birth} & a Gibbs birth that is not homogeneous and advances in a direction $\xi\ne0$ of space & \pageref{ix:tilt}\\
\emph{uniform linear extension} & a uniformly random order of a finite set, among those compatible with causality & \pageref{ix:ule}\\
\emph{up-set} & a set of events that contains the successors of its elements & \pageref{ix:down}\\
\emph{volume-following} & said of a homogeneous Gibbs birth of rate one whose defect tends to zero, and of its multiples & \pageref{ix:vf}\\
\emph{width} & of the birth blur: $\sqrt\blur$ & \pageref{ix:width}\\
(F), (R), (W) & classes of expansions, $(\mathrm R)\subset(\mathrm W)\subset(\mathrm F)$; compared in Table~\ref{tab:families} & \pageref{ix:F}, \pageref{ix:R}, \pageref{ix:W}\\
(U) & expansions without a horizon whose density lies, at late times, between two powers of conformal time; $(\mathrm U)\subset(\mathrm W)$ & \pageref{ix:U}\\
(B) & expansions with $\ell$ between two positive constants at late times & \pageref{ix:B}\\
\end{longtable}}

\subsection*{Symbols}
{\footnotesize\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}\setlength{\LTpre}{3pt}\setlength{\LTpost}{3pt}\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}L{56pt}L{282pt}r@{}}
$a$, $\dot a$ & scale factor, and its derivative in cosmic time $t$ & \pageref{eq:frw}\\
$A_s$ & set of the events born up to time $s$ in a birth in parallel & \pageref{ix:As}\\
$\blur$, $\blur(v,w)$ & birth blur; also $\sigma(v)=\blur(v,\infty)$ & \pageref{ix:blur}, \pageref{ix:sigma}\\
$\beta$, $m^\beta$ & a probability measure on $\R^d$, and the order-invariant measure constructed with this limiting distribution & \pageref{ix:mb}\\
$\mathbb B_x$ & with a horizon, the open ball of radius $\eta_+-\eta_x$ about $x$, which contains the positions of all successors of $x$ & \pageref{ix:ball}\\
$d$, $\bar d$ & dimension of space, and $\bar d=d+1$ & \pageref{ix:dbar}\\
$D$ & a finite down-set; $D_v^\beta$ is the one that the first $e^v$ births fill under $m^\beta$, up to a small proportion & \pageref{ix:down}, \pageref{ix:sig}\\
$\delta(t)$ & defect & \pageref{ix:def}\\
$\eta$, $\eta_\pm$ & conformal time, and the ends of its interval; $\eta(v)$ is its value at the level $v$ & \pageref{ix:eta}\\
$\eta[s]$ & conformal time at which $V=s$: the argument is a volume & \pageref{ix:etas}\\
$G_s$ & heat kernel, the Gaussian law with covariance $2sI$ & \pageref{ix:Gs}\\
$\mathsf G_Z$ & points $x$ from which the auxiliary Brownian path sees few initial events of $Z$ & \pageref{ix:GZ}\\
$\Gamma$ & random rate of a homogeneous Gibbs birth & \pageref{ix:Gam}\\
$h$ & $V/a^d$, a physical length & \pageref{ix:h}\\
$H$, $H_t(x)$ & $H=\dot a/a$; $H_t(x)$ is the height reached over $x$ by the births before time $t$ & \pageref{eq:nec}, \pageref{ix:Ht}\\
$\ell$, $\ell_0$ & $\ell=V/a^{\bar d}=\dd\eta/\dd\log V$, a comoving length; $\ell_0$ is a bound of $\ell$ in the class (R) & \pageref{ix:ell}, \pageref{ix:R}\\
$\lambda$ & uniform labels of a finite ordered set; elsewhere the exponent of a potential (Proposition~\ref{prop:slope}), or a length & \pageref{ix:lam}\\
$\mathsf M$ & $V\ell^d$, at late levels and under (F1), up to a constant factor, the mean number of events in a causal cell & \pageref{ix:M}\\
$N_t(B)$ & number of births over $B$ before the time $t$ & \pageref{ix:Nt}\\
$\nu^D$ & law of a uniform linear extension of $D$ & \pageref{ix:nu}\\
$\mathcal O(Q)$, $\PP_D$ & increasing labelings of $Q$ with values in $[0,1]$, and the uniform law on them for $Q=D$ & \pageref{ix:OQ}, \pageref{ix:PD}\\
$p_D$, $r_D$ & law of the first event of a uniform linear extension of $D$, and $r_D=\abs D\,p_D$ & \pageref{ix:pD}\\
$q_i$ & comoving position of the $i$-th birth & \pageref{ix:q}\\
$\varrho$ & $a^{\bar d}$, the density of the sprinkling in the coordinates $(\eta,x)$ & \pageref{ix:rho}\\
$S_t$ & slab of the events with $V\le t$ & \pageref{ix:St}\\
$t$ & cosmic time; in Part~\ref{part:parallel} mostly a birth time or a value of $V$ & \pageref{ix:one}\\
$T_x$ & birth time of the event $x$ & \pageref{ix:T}\\
$u_Q^t$ & uniform law on the increasing labelings of $Q$ with values in $[0,t]$ & \pageref{ix:u}\\
$V$, $v$, $V_\infty$ & spacetime volume elapsed per unit of comoving space, $v=\log V$, and $V_\infty=\sup V$ & \pageref{ix:V}, \pageref{ix:Nt}\\
$\mathcal V(y)$ & volume of the past of a point at height $y$ & \pageref{ix:calV}\\
$X$, $X_L$ & the sprinkling over $\R^d$, and over the flat torus of side $L$ & \pageref{ix:spr}, \pageref{ix:XL}\\
$\Xi_k$ & set of the first $k$ births of a list & \pageref{ix:Xi}\\
$\varphi_v$ & barrier & \pageref{ix:phi}\\
$\Phi_\xi$ & function that replaces $V$ for a birth tilted in the direction $\xi$ & \pageref{eq:Phixi}\\
\end{longtable}}

\section*{Use of AI tools}
\addcontentsline{toc}{section}{Use of AI tools}
The results, the proofs, the figures and the text were produced with an AI system (Claude Opus~5.6, Anthropic) under the direction and responsibility of the author. A second AI system (ChatGPT, OpenAI) was used to check the proofs; it found errors in auxiliary statements, which were corrected. It also proposed shorter proofs, first versions of several arguments, among them those for Theorem~\ref{thm:lattice-all} and Propositions~\ref{prop:profile-determines}, \ref{prop:lists-births}, \ref{prop:nolist}, \ref{prop:moments} and~\ref{prop:chosen-ball}, the statement of the converse part of Theorem~\ref{thm:distribution}, parts of the introduction, and the design of Figure~\ref{fig:two}. In the last check, ChatGPT and separate sessions of Claude (Opus~5.6 and Fable~5.2) read the proofs. ChatGPT then read the passages changed as a result, and a separate session of Claude most of them; a few sentences corrected after that were not reviewed again. Theorems~\ref{thm:nobirth} and~\ref{thm:threshold} are also proved in Lean~4~\cite{LEAN}, by variants of the proofs given here; the Lean code was written with Claude. The article has not been reviewed by a human specialist.

\needspace{10\baselineskip}\section*{References}
\addcontentsline{toc}{section}{References}
When an arXiv version is given, the numbers of statements and sections cited in the text are those of that version.
\begingroup
\renewcommand{\section}[2]{}

\endgroup

\end{document}